%% file: main.tex
\documentclass[11pt,a4paper,leqno]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[german,english,shorthands=off]{babel}
\usepackage{amsmath,amssymb}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{tikz,adjustbox,graphicx}
\usepackage[a4paper,left=20.5mm,right=20.5mm,top=17.5mm,bottom=17.5mm]{geometry}
\usepackage{xcolor,booktabs,longtable,array,multicol,xurl}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\definecolor{Reading}{HTML}{A04119}
\colorlet{FlowBlue}{Sea}\colorlet{FlowInk}{Ink}\colorlet{FlowRule}{Hairline}
\usepackage[unicode,bookmarksopen=true,bookmarksopenlevel=0,colorlinks=true,linkcolor=Sea,urlcolor=Sea,plainpages=false,pdfpagelabels,hypertexnames=false,hyperfootnotes=false,pdfpagemode=UseOutlines]{hyperref}
\usepackage{bookmark}

\pdftrailerid{}
\input{glyphtounicode}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Book}[3]{\hypertarget{#1}{}\RecordPage{#1}\bookmark[dest=Lie-II-bilingual-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .45pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[100]{#1}}}
\newcommand{\Banner}[2]{\noindent\Series{#1}\par\vspace{7pt}\noindent{\huge\color{Ink}#2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\ReadingChoice}[4]{%
  \par\vskip 12pt\noindent
  \Go{#1}{\hbox to\linewidth{%
    \vbox{\hbox{\fontsize{21}{25}\selectfont #2}%
          \kern 5pt\hbox{\large\color{Ink}#3}}%
    \hfil\raisebox{10pt}{\large\sffamily PDF p.~#4\enspace{\Large\(\longrightarrow\)}}}}%
  \par\vskip 12pt\Rule}
\input{flow.tex}
\input{lie-macros.tex}

\newcommand{\LieAbtheilung}[4]{%
  \par\addvspace{15pt}\Book{#1-Abth-#2}{1}{#4}\nobreak
  {\centering\large\sffamily\bfseries\color{Ochre}\PartWord\ #2.\par}\nobreak
  \if\relax\detokenize{#3}\relax\else
   \vskip5pt{\centering\Large\color{Ink}#3\par}\nobreak\fi
  \smallskip\nopagebreak}
\newcommand{\LieKapitel}[4]{%
  \par\addvspace{13pt}\Book{#1-Kap-#2}{2}{#4}\nobreak
  {\centering\sffamily\bfseries\color{Ochre}\ChapterWord\ #2.\par}\nobreak
  \vskip4pt{\centering\large\bfseries\color{Ink}#3\par}\nobreak
  \medskip\nopagebreak}

\newcommand{\ParHead}[3]{\par\addvspace{9pt}\Book{#1-Par-#2}{3}{\S\ #2}\nobreak
  {\centering\bfseries\color{Ink}\S~#2#3.\par}\nobreak\smallskip\nopagebreak}
\newcommand{\LiePar}[2]{\ParHead{#1}{#2}{}}
\newcommand{\LieTheorem}[2]{\par\medskip\noindent
  \hypertarget{#1-Thm-#2}{}\textsc{Theorem #2.}\nobreakspace}
\newcommand{\LieSatz}[3]{\par\medskip\noindent
  \hypertarget{#1-Kap-#2-Satz-#3}{}\textsc{\PropWord\ #3.}\nobreakspace}
\newcommand{\EDMark}[2]{\hyperlink{note-\ThisPrefix#1}{\textsuperscript{#2}}}
\newcommand{\EDNote}[4]{\EDMark{#1}{#3}\PrintNote{#1}{#2\,#3}{#4}}
\newcommand{\GuideRow}[4]{%
 \noindent\makebox[.083\linewidth][l]{\color{Ochre}\sffamily\small #1}%
 \parbox[t]{.678\linewidth}{\raggedright #2\strut}\hfill
 \makebox[.10\linewidth][r]{#3}\makebox[.109\linewidth][r]{#4}\par\vspace{4.4pt}}

\newcommand{\GP}[1]{\Go{#1}{\PageFor{#1}}}
\newcommand{\IndexBottom}{\par\vfill\Rule\medskip\noindent{\small\sffamily\Go{\FrontKey}{Title}\quad\Go{\GuideOne}{Contents}\quad\Go{\GuideTwo}{Later chapters}\quad\Go{\NotesKey}{Notation}\quad\Go{\GlossKey}{Glossary}\quad\Go{lie-II-misprints}{Misprints}\quad\Go{lie-II-translation}{Translation}\hfill\thepage\par}}
\newcommand{\SetBookLanguage}[7]{%
 \def\ThisPrefix{#1-S-}\def\Twin{#2}\def\LangName{#3}\def\TwinName{#4}%
 \def\ChapterWord{#5}\def\PartWord{#6}\def\PropWord{#7}}

\newcommand{\TermLine}[5]{\par\addvspace{6pt}\Needspace{3\baselineskip}\noindent
 \hypertarget{#1}{}\RecordPage{#1}\textbf{\color{Ink}#2}\quad #3\hfill\mbox{#4}\par\nobreak
 {\raggedright\small\noindent#5\par}}

\hypersetup{pdftitle={Sophus Lie with Friedrich Engel, Theorie der Transformationsgruppen (Theory of Transformation Groups), volume II (1890). AI-transcribed original text with an AI translation into English},
 pdfauthor={Sophus Lie, with the collaboration of Friedrich Engel},
 pdfsubject={B. G. Teubner, Leipzig, 1890. German original, transcribed by AI, and English AI translation. Generated under the coordination of Floris Alderliefste.},
 pdfcreator={pdfLaTeX},pdfdisplaydoctitle=true,pdfstartview=FitH}
\def\BookName{LIE \& ENGEL\enspace II}
\def\FrontKey{lie-II-title}\def\GuideOne{lie-II-contents}\def\GuideTwo{lie-II-later}
\def\NotesKey{lie-II-notation}\def\GlossKey{lie-II-terms}
\usepackage{onepass}
\begin{document}
\frenchspacing
\pdflinkmargin=0.25pt\relax
\Book{lie-II-title}{0}{Sophus Lie with Friedrich Engel}
\noindent\Series{GERMAN AND ENGLISH}\hfill{\small\sffamily\color{Sea}LEIPZIG\enspace 1890}\par
\vspace*{16mm}
\noindent{\LARGE\color{Ink}Sophus Lie}\par\smallskip
\noindent{\large With the collaboration of Friedrich Engel}\par
\vspace{8mm}
\noindent{\fontsize{30}{35}\selectfont\color{Ink}Theory of Transformation Groups\par}
\vspace{4mm}
\noindent\Series{VOLUME II}\par\medskip
\noindent{\Large\raggedright Contact transformations and groups of contact transformations\par}
\vspace{10mm}\Rule
\ReadingChoice{lie-tg-II-de-S-I}{German original}{B.\ G.\ Teubner, 1890. Transcribed by AI.}{\PageFor{lie-tg-II-de-S-I}}
\ReadingChoice{lie-tg-II-en-S-I}{English translation}{Translated by AI}{\PageFor{lie-tg-II-en-S-I}}
\vspace{9pt}\noindent Select a printed number in the margin to switch languages at that passage.\par\vspace{11mm}
\noindent\begin{minipage}[t]{.53\linewidth}\Series{CONTENTS}\par\medskip
\large\raggedright
\Go{\GuideOne}{Preface and chapters 1--13}\par\smallskip
\Go{\GuideTwo}{Chapters 14--26 and corrections}
\end{minipage}\hfill\begin{minipage}[t]{.41\linewidth}
\Series{EDITORIAL APPENDIX}\par\medskip
\large\raggedright\Go{\NotesKey}{Notation}\par\smallskip
\Go{\GlossKey}{German--English glossary}\par\smallskip
\Go{lie-II-misprints}{Misprints and remarks}\par\smallskip
\Go{lie-II-translation}{How the English was made}\par\smallskip
\Go{lie-II-sources}{Text, sources and credits}\end{minipage}\par
\vfill\Rule\medskip
\begingroup\small\noindent
The English follows the terms and the notation of Joël Merker's English translation of Volume~I (arXiv:1003.3202; Springer, 2015), so that the three volumes can be read as one work. It is a separate translation, made by AI, and Merker has neither made nor reviewed it. The German keeps the notation and the misprints of the print; a small circle {\color{Ochre}\raisebox{.72ex}{\scalebox{.62}{$\circ$}}} in either text leads to the list of misprints and remarks.\par\medskip
\noindent Generated under the coordination of Floris Alderliefste.\par\endgroup
\clearpage\Book{lie-II-contents}{0}{Chapters 1--13}\Banner{VOLUME II \enspace / \enspace CONTENTS}{Chapters 1--13}
\noindent{\small\sffamily\color{Ink}The numbers give PDF pages.\hfill\bfseries ORIGINAL\hspace{14pt} ENGLISH}\par\smallskip\Rule\medskip
\GuideRow{}{\Go{lie-tg-II-en-S-I}{Title page}}{\GP{lie-tg-II-de-S-I}}{\GP{lie-tg-II-en-S-I}}
\GuideRow{}{\Go{lie-tg-II-en-S-III}{Preface}}{\GP{lie-tg-II-de-S-III}}{\GP{lie-tg-II-en-S-III}}
\GuideRow{}{\Go{lie-tg-II-en-S-V}{Printed table of contents}}{\GP{lie-tg-II-de-S-V}}{\GP{lie-tg-II-en-S-V}}

\vskip3pt \GuideRow{I}{{\bfseries \Go{lie-tg-II-en-Abth-I}{The Concept of a Contact Transformation}}}{\GP{lie-tg-II-de-Abth-I}}{\GP{lie-tg-II-en-Abth-I}}\nopagebreak
\GuideRow{1}{\Go{lie-tg-II-en-Kap-1}{Contact Transformations in the Plane}}{\GP{lie-tg-II-de-Kap-1}}{\GP{lie-tg-II-en-Kap-1}}
\GuideRow{2}{\Go{lie-tg-II-en-Kap-2}{Some Definitions and General Propositions}}{\GP{lie-tg-II-de-Kap-2}}{\GP{lie-tg-II-en-Kap-2}}
\GuideRow{3}{\Go{lie-tg-II-en-Kap-3}{The Contact Transformations of Ordinary Space}}{\GP{lie-tg-II-de-Kap-3}}{\GP{lie-tg-II-en-Kap-3}}
\GuideRow{4}{\Go{lie-tg-II-en-Kap-4}{A Generalization of the Problem of Integrating a Partial Differential Equation of First Order}}{\GP{lie-tg-II-de-Kap-4}}{\GP{lie-tg-II-en-Kap-4}}
\GuideRow{5}{\Go{lie-tg-II-en-Kap-5}{Contact Transformations in Any Number of Variables}}{\GP{lie-tg-II-de-Kap-5}}{\GP{lie-tg-II-en-Kap-5}}
\GuideRow{6}{\Go{lie-tg-II-en-Kap-6}{Determination of All Contact Transformations without Integration. Their Characteristic Properties}}{\GP{lie-tg-II-de-Kap-6}}{\GP{lie-tg-II-en-Kap-6}}
\GuideRow{7}{\Go{lie-tg-II-en-Kap-7}{Poisson's Theorem, the Jacobi Identity and Jacobi's Method of Integration}}{\GP{lie-tg-II-de-Kap-7}}{\GP{lie-tg-II-en-Kap-7}}

\vskip3pt \GuideRow{II}{{\bfseries \Go{lie-tg-II-en-Abth-II}{The Invariant Theory of Contact Transformations}}}{\GP{lie-tg-II-de-Abth-II}}{\GP{lie-tg-II-en-Abth-II}}\nopagebreak
\GuideRow{8}{\Go{lie-tg-II-en-Kap-8}{Function Groups and Their Excellent Functions}}{\GP{lie-tg-II-de-Kap-8}}{\GP{lie-tg-II-en-Kap-8}}
\GuideRow{9}{\Go{lie-tg-II-en-Kap-9}{The Canonical Forms and the Invariant Properties of Function Groups}}{\GP{lie-tg-II-de-Kap-9}}{\GP{lie-tg-II-en-Kap-9}}
\GuideRow{10}{\Go{lie-tg-II-en-Kap-10}{Solution of a General Transformation Problem}}{\GP{lie-tg-II-de-Kap-10}}{\GP{lie-tg-II-en-Kap-10}}
\GuideRow{11}{\Go{lie-tg-II-en-Kap-11}{Homogeneous Function Groups and Their Excellent Functions}}{\GP{lie-tg-II-de-Kap-11}}{\GP{lie-tg-II-en-Kap-11}}
\GuideRow{12}{\Go{lie-tg-II-en-Kap-12}{The Canonical Forms and the Invariant Properties of Homogeneous Function Groups. Solution of a General Transformation Problem}}{\GP{lie-tg-II-de-Kap-12}}{\GP{lie-tg-II-en-Kap-12}}
\GuideRow{13}{\Go{lie-tg-II-en-Kap-13}{The Composition of a Function Group}}{\GP{lie-tg-II-de-Kap-13}}{\GP{lie-tg-II-en-Kap-13}}
\IndexBottom
\clearpage\Book{lie-II-later}{0}{Chapters 14--26}\Banner{VOLUME II \enspace / \enspace CONTENTS}{Chapters 14--26}
\noindent{\small\sffamily\color{Ink}The numbers give PDF pages.\hfill\bfseries ORIGINAL\hspace{14pt} ENGLISH}\par\smallskip\Rule\medskip

\vskip3pt \GuideRow{III}{{\bfseries \Go{lie-tg-II-en-Abth-III}{Infinitesimal Contact Transformations}}}{\GP{lie-tg-II-de-Abth-III}}{\GP{lie-tg-II-en-Abth-III}}\nopagebreak
\GuideRow{14}{\Go{lie-tg-II-en-Kap-14}{The Form of the Infinitesimal Contact Transformations}}{\GP{lie-tg-II-de-Kap-14}}{\GP{lie-tg-II-en-Kap-14}}
\GuideRow{15}{\Go{lie-tg-II-en-Kap-15}{Calculating with Infinitesimal Contact Transformations}}{\GP{lie-tg-II-de-Kap-15}}{\GP{lie-tg-II-en-Kap-15}}
\GuideRow{16}{\Go{lie-tg-II-en-Kap-16}{A Generalization of the Theory of Homogeneous Function Groups. Function Groups Regarded as Infinite Transformation Groups}}{\GP{lie-tg-II-de-Kap-16}}{\GP{lie-tg-II-en-Kap-16}}

\vskip3pt \GuideRow{IV}{{\bfseries \Go{lie-tg-II-en-Abth-IV}{General Theory of the Finite Continuous Groups of Contact Transformations}}}{\GP{lie-tg-II-de-Abth-IV}}{\GP{lie-tg-II-en-Abth-IV}}\nopagebreak
\GuideRow{17}{\Go{lie-tg-II-en-Kap-17}{Proof That Groups with a Given Composition Exist}}{\GP{lie-tg-II-de-Kap-17}}{\GP{lie-tg-II-en-Kap-17}}
\GuideRow{18}{\Go{lie-tg-II-en-Kap-18}{Generalities on Finite Continuous Groups of Contact Transformations}}{\GP{lie-tg-II-de-Kap-18}}{\GP{lie-tg-II-en-Kap-18}}
\GuideRow{19}{\Go{lie-tg-II-en-Kap-19}{The Group Dualistic to the Adjoint Group}}{\GP{lie-tg-II-de-Kap-19}}{\GP{lie-tg-II-en-Kap-19}}
\GuideRow{20}{\Go{lie-tg-II-en-Kap-20}{Determination of All Groups of Contact Transformations That Have a Given Composition}}{\GP{lie-tg-II-de-Kap-20}}{\GP{lie-tg-II-en-Kap-20}}
\GuideRow{21}{\Go{lie-tg-II-en-Kap-21}{Reducible and Irreducible Groups of Contact Transformations}}{\GP{lie-tg-II-de-Kap-21}}{\GP{lie-tg-II-en-Kap-21}}
\GuideRow{22}{\Go{lie-tg-II-en-Kap-22}{Prolongation of Contact Transformations and of Groups of Contact Transformations. Differential Invariants of Such Groups}}{\GP{lie-tg-II-de-Kap-22}}{\GP{lie-tg-II-en-Kap-22}}

\vskip3pt \GuideRow{V}{{\bfseries \Go{lie-tg-II-en-Abth-V}{Special Investigations on Groups of Contact Transformations}}}{\GP{lie-tg-II-de-Abth-V}}{\GP{lie-tg-II-en-Abth-V}}\nopagebreak
\GuideRow{23}{\Go{lie-tg-II-en-Kap-23}{Determination of All Irreducible Groups of Contact Transformations of the Plane}}{\GP{lie-tg-II-de-Kap-23}}{\GP{lie-tg-II-en-Kap-23}}
\GuideRow{24}{\Go{lie-tg-II-en-Kap-24}{A Closer Look at the Irreducible Groups of Contact Transformations of the Plane}}{\GP{lie-tg-II-de-Kap-24}}{\GP{lie-tg-II-en-Kap-24}}
\GuideRow{25}{\Go{lie-tg-II-en-Kap-25}{A Class of Irreducible Groups of Contact Transformations of $(n + 1)$-Times Extended Space}}{\GP{lie-tg-II-de-Kap-25}}{\GP{lie-tg-II-en-Kap-25}}
\GuideRow{26}{\Go{lie-tg-II-en-Kap-26}{Generalities on the Determination of Finite Continuous Groups of Contact Transformations of the Space $z, x_1, \dots, x_n$}}{\GP{lie-tg-II-de-Kap-26}}{\GP{lie-tg-II-en-Kap-26}}
\medskip\Rule\smallskip
\GuideRow{}{\Go{lie-tg-II-en-S-[555]}{Printed corrections}}{\GP{lie-tg-II-de-S-[555]}}{\GP{lie-tg-II-en-S-[555]}}
\IndexBottom
\ReadBegin{24}
\selectlanguage{german}
\SetBookLanguage{lie-tg-II-de}{lie-tg-II-en-S-}{German}{English}{Kapitel}{Abtheilung}{Satz}
\input{de.tex}
\ReadEnd
\ReadBegin{24}
\selectlanguage{english}
\SetBookLanguage{lie-tg-II-en}{lie-tg-II-de-S-}{English}{German}{Chapter}{Part}{Proposition}
\input{en.tex}
\ReadEnd
\input{appendix.tex}
\end{document}

%% file: lie-macros.tex
\newcommand{\gesperrt}[1]{\emph{#1}}

\newcommand{\deutsch}[1]{ [\textsc{#1}]}

\NewDocumentCommand{\satz}{s m}{\IfBooleanTF{#1}{\textsc{#2}\ }{\textsc{\PropWord\ #2.}\ }}
\NewDocumentCommand{\theorem}{s m}{\IfBooleanTF{#1}{\textsc{#2}\ }{\textsc{Theorem #2.}\ }}
\NewDocumentCommand{\proposition}{s m}{\IfBooleanTF{#1}{\textsc{#2}\ }{\textsc{Proposition #2.}\ }}
\newcommand{\range}[1]{\qquad{\scriptstyle(#1)}}
\newcommand{\tablenumber}[1]{(#1)\quad}
\newcommand{\unclear}[1]{{\color{Reading}#1}}
\newcommand{\dbl}[1]{\={#1}}
\newenvironment{kleindruck}{\par\small}{\par}

\newcommand{\SicMark}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Sic}[1]{\ifmmode\hbox{\SicMark{#1}}\else\SicMark{#1}\fi}

\newcommand{\Dest}[1]{\hypertarget{#1}{}}
\newcommand{\ListPage}[1]{\Go{lie-tg-II-de-S-#1}{#1}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\footnotesize\Dest{sic-#1}\parbox[t]{.075\linewidth}{\sffamily\strut\ListPage{#2}}\parbox[t]{.31\linewidth}{\Rag\strut #3\strut}\hspace{.012\linewidth}\parbox[t]{.31\linewidth}{\Rag\strut #4\strut}\hfill\parbox[t]{.27\linewidth}{\Rag\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\Remark}[3]{\par\addvspace{7pt}\noindent\begin{minipage}{\linewidth}\small\Dest{sic-#1}\Go{lie-tg-II-en-S-#2}{\sffamily p.~#2}\enspace #3\end{minipage}\par}
\newcommand{\pg}[1]{\Go{lie-tg-II-en-S-#1}{p.~#1}}

\newcommand{\Subhead}[1]{\par\bigskip\Needspace{5\baselineskip}\noindent{\Large\color{Ink}#1}\par\nobreak\medskip}

%% file: de.tex
\bookmark[level=0,dest=Lie-II-bilingual-lie-tg-II-de-S-I]{AI-transcribed German original}

\bookmark[level=1,dest={Lie-II-bilingual-lie-tg-II-de-S-I}]{Title}

\Folio{I}{Title}{lie-II-contents}{\PrintNumber{I}{I}\,\PrintNumber{II}{II}}
\begin{center}
{\LARGE THEORIE}\\[1.2\baselineskip]
{\small DER}\\[1.2\baselineskip]
{\LARGE TRANSFORMATIONSGRUPPEN}\\[1.5\baselineskip]
\rule{2.5cm}{0.4pt}\\[1.2\baselineskip]
{\large ZWEITER ABSCHNITT}\\[1.2\baselineskip]
\rule{2.5cm}{0.4pt}\\[1.5\baselineskip]
{\normalsize UNTER MITWIRKUNG VON \textsc{Prof.\ Dr.} FRIEDRICH ENGEL}\\[2\baselineskip]
{\small BEARBEITET}\\[0.8\baselineskip]
{\footnotesize VON}\\[0.8\baselineskip]
{\large\textbf{SOPHUS LIE,}}\\[0.4\baselineskip]
{\scriptsize PROFESSOR DER GEOMETRIE AN DER UNIVERSITÄT LEIPZIG}\\[3\baselineskip]
{\normalsize LEIPZIG}\\[0.6\baselineskip]
{\footnotesize DRUCK UND VERLAG VON B. G. TEUBNER}\\[0.4\baselineskip]
{\small 1890}
\end{center}

\clearpage

\bookmark[level=1,dest={Lie-II-bilingual-lie-tg-II-de-S-III}]{Preface}

\Folio{III}{Preface}{lie-II-contents}{\PrintNumber{III}{III}}
\begin{center}
{\large Vorrede.}\\[0.4em]
\rule{1.2cm}{0.4pt}
\end{center}

Ursprünglich war beabsichtigt, den zweiten und den dritten Abschnitt der Theorie der Transformationsgruppen in einem Bande zu vereinigen (s.~S.~VII der Vorrede zum ersten Abschnitt); schliesslich hat sich das doch als unthunlich herausgestellt, deshalb erscheint hiermit der zweite Abschnitt als ein besonderer Band; der dritte und letzte Abschnitt wird erst später folgen, ihm soll dann auch ein Sachregister über das ganze Werk beigegeben werden, in ihm wird sich zugleich Gelegenheit finden, \textit{Schurs} neuere sehr wichtige Untersuchungen zu berücksichtigen.

Der vorliegende zweite Abschnitt enthält die Theorie der Berührungstransformationen und der Gruppen von solchen Transformationen; er zerfällt in fünf Abtheilungen: in den beiden ersten werden der Begriff und die Eigenschaften der Berührungstransformationen entwickelt, die dritte Abtheilung beschäftigt sich mit den infinitesimalen Berührungstransformationen, die beiden letzten schliesslich geben die Theorie der endlichen continuirlichen Gruppen von Berührungstransformationen. Uebrigens vergleiche man die Einleitungen zu den einzelnen Abtheilungen.

Um dem Leser das Verständniss möglichst zu erleichtern, sind verschiedene Vorkehrungen getroffen.

Vor allen Dingen muss erwähnt werden, dass in den beiden ersten Abtheilungen des gegenwärtigen Abschnitts, also in den \hyperlink{lie-tg-II-de-Kap-1}{Kapiteln 1}---\hyperlink{lie-tg-II-de-Kap-13}{13} (\hyperlink{lie-tg-II-de-S-1}{S.~1}---\hyperlink{lie-tg-II-de-S-249}{249}) die Ergebnisse des ersten Abschnitts überhaupt nicht benutzt werden; es wird also auch solchen Lesern, welche den ersten Abschnitt gar nicht kennen, möglich sein, diese beiden ersten Abtheilungen zu verstehen.

Ferner wird in den \hyperlink{lie-tg-II-de-Kap-1}{Kapiteln 1} und \hyperlink{lie-tg-II-de-Kap-3}{3} der Begriff der Berührungstransformationen zunächst für die beiden einfachsten Fälle, für die Ebene und für den gewöhnlichen Raum entwickelt, erst von \hyperlink{lie-tg-II-de-Kap-4}{Kapitel 4} an bewegen sich die Untersuchungen im Raume von beliebig vielen Dimensionen.

Entwickelungen, die man beim erstmaligen Lesen überschlagen kann, ohne das Verständniss des Folgenden zu beeinträchtigen, sind wie im ersten Abschnitte durch kleineren Druck gekennzeichnet.

Schliesslich mag noch auf die beiden \hyperlink{lie-tg-II-de-Kap-23}{Kapitel 23} und \hyperlink{lie-tg-II-de-Kap-24}{24} aufmerksam gemacht werden; dieselben erscheinen ganz besonders geeignet, in die allgemeine Theorie der Gruppen von Berührungstransformationen einzuführen, da sie die wichtigsten Gruppen von Berührungstransformationen der Ebene behandeln und da zu ihrem Verständniss nur erforderlich ist, dass man sich mit dem hauptsächlichsten Inhalte der \hyperlink{lie-tg-II-de-Kap-1}{Kapitel 1}, \hyperlink{lie-tg-II-de-Kap-14}{14}, \hyperlink{lie-tg-II-de-Kap-15}{15}, \hyperlink{lie-tg-II-de-Kap-18}{18} und \hyperlink{lie-tg-II-de-Kap-21}{21} bekannt gemacht hat.

\Folio{IV}{Preface}{lie-II-contents}{\PrintNumber{IV}{IV}}
Wie im ersten so sind auch im zweiten Abschnitt die darin eingeführten neuen Begriffe und die dargestellten neuen Theorien fast durchweg \textit{Lies} Eigenthum; die wenigen Ausnahmen sind jedesmal ausdrücklich hervorgehoben. Desgleichen rühren die neueingeführten Benennungen fast ohne Ausnahme von \textit{Lie} her. Die Mitwirkung \textit{Engels} hat sich auf den zweiten Abschnitt in demselben Masse erstreckt wie auf den ersten.

\medskip
Zum Schlusse noch einige besondere Bemerkungen.

Bei der Begründung, welche in \hyperlink{lie-tg-II-de-Kap-4}{Kapitel 4} und \hyperlink{lie-tg-II-de-Kap-5}{5} für die Theorie der Berührungstransformationen des Raums von $n + 1$ Dimensionen gegeben wird, ist in der Hauptsache der Gedankengang befolgt, welcher \textit{Lie} seinerzeit zuerst zu den betreffenden Sätzen über Berührungstransformationen geführt hat. Aus diesem Grunde ist \textit{A.~Mayers} schöne und einfache Begründung des Hauptsatzes aus der Theorie der Berührungstransformationen nicht aufgenommen worden.

Die Ueberschrift des \hyperlink{lie-tg-II-de-Kap-13}{Kapitels 13} bedarf einer Erklärung, welche leider in dem Kapitel selbst nicht gegeben ist. Es muss daher an dieser Stelle erläutert werden, was unter der „Zusammensetzung einer Functionengruppe“ zu verstehen ist.

Im ersten Abschnitt haben wir den Begriff der Zusammensetzung einer $r$-gliedrigen Transformationsgruppe eingeführt und haben gesagt, dass die Zusammensetzung einer solchen Gruppe: $X_1 f \cdots X_r f$ durch die Constanten $c_{i\varkappa s}$ in den Relationen:
\begin{gather*}
X_i(X_\varkappa(f)) - X_\varkappa(X_i(f)) = \sum_1^r {}_s c_{i\varkappa s} X_s f \\
\range{i, \varkappa = 1 \cdots r}
\end{gather*}
bestimmt wird. Der Begriff der Zusammensetzung einer $r$-gliedrigen Functionengruppe ist nun vollständig analog; wir sagen einfach, dass die Zusammensetzung einer solchen Functionengruppe:
\[
\varphi_1(x, p) \cdots \varphi_r(x, p)
\]
durch die Functionen $\Omega_{i\varkappa}$ in den Relationen:
\[
(\varphi_i \varphi_\varkappa)_{xp} = \Omega_{i\varkappa}(\varphi_1 \cdots \varphi_r) \range{i, \varkappa = 1 \cdots r}
\]
bestimmt ist. Für diese Auffassung kann der Inhalt des \hyperlink{lie-tg-II-de-Kap-13}{Kapitels 13} kurz folgendermassen bezeichnet werden: \textit{Erstens} wird darin entschieden, unter welchen Bedingungen $r^2$ vorgelegte Functionen:
\[
\Omega_{i\varkappa}(\varphi_1 \cdots \varphi_r)
\]
die Zusammensetzung einer $r$-gliedrigen Functionengruppe:
\[
\varphi_1(x, p) \cdots \varphi_r(x, p)
\]
bestimmen können und \textit{zweitens} wird darin eine Methode entwickelt um alle $r$-gliedrigen Functionengruppen von gegebener Zusammensetzung zu bestimmen.

\medskip
Leipzig, im Januar 1890.

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-II-bilingual-lie-tg-II-de-S-V}]{Printed contents}

\Folio{V}{Printed contents}{lie-II-contents}{\PrintNumber{V}{V}}
\begin{center}
{\Large Inhaltsverzeichniss.}

\medskip
\rule{2cm}{0.4pt}

\medskip
{\large\textbf{Zweiter Abschnitt.}}

\smallskip
\textbf{Theorie der Berührungstransformationen und der Gruppen von Berührungstransformationen.}
\end{center}

\medskip
\begin{center}
\hyperlink{lie-tg-II-de-Abth-I}{\textbf{Abtheilung I.}}
\end{center}
\noindent\hfill{\small Seite}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Abth-I}{\makebox[2.2cm][l]{}\gesperrt{Begriff der Berührungstransformationen}}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-1}{1}---\hyperlink{lie-tg-II-de-S-176}{176}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-1}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{1.}}Die Berührungstransformationen in der Ebene}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-1}{1}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-2}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{2.}}Einige Definitionen und allgemeine Sätze}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-35}{35}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-3}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{3.}}Die Berührungstransformationen des gewöhnlichen Raumes}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-44}{44}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-4}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{4.}}Verallgemeinerung des Problems der Integration einer partiellen Differentialgleichung erster Ordnung}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-77}{77}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-5}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{5.}}Die Berührungstransformationen in beliebig vielen Veränderlichen}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-114}{114}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-6}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{6.}}Bestimmung aller Berührungstransformationen ohne Integration. Charakteristische Eigenschaften derselben}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-146}{146}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-7}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{7.}}Das Poissonsche Theorem, die Jacobische Identität und die Jacobische Integrationsmethode}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-171}{171}}

\medskip
\begin{center}
\hyperlink{lie-tg-II-de-Abth-II}{\textbf{Abtheilung II.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Abth-II}{\makebox[2.2cm][l]{}\gesperrt{Invariantentheorie der Berührungstransformationen}}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-176}{176}---\hyperlink{lie-tg-II-de-S-249}{249}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-8}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{8.}}Functionengruppen und ihre ausgezeichneten Functionen}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-178}{178}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-9}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{9.}}Die kanonischen Formen und die invarianten Eigenschaften der Functionengruppen}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-193}{193}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-10}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{10.}}Erledigung eines allgemeinen Transformationsproblems}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-207}{207}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-11}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{11.}}Homogene Functionengruppen und ihre ausgezeichneten Functionen}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-213}{213}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-12}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{12.}}Die kanonischen Formen und die invarianten Eigenschaften der homogenen Functionengruppen. Erledigung eines allgemeinen Transformationsproblems}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-220}{220}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-13}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{13.}}Die Zusammensetzung einer Functionengruppe}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-233}{233}}

\medskip
\begin{center}
\hyperlink{lie-tg-II-de-Abth-III}{\textbf{Abtheilung III.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Abth-III}{\makebox[2.2cm][l]{}\gesperrt{Infinitesimale Berührungstransformationen}}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-250}{250}---\hyperlink{lie-tg-II-de-S-292}{292}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-14}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{14.}}Die Form der infinitesimalen Berührungstransformationen}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-250}{250}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-15}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{15.}}Rechnungen mit infinitesimalen Berührungstransformationen}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-265}{265}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-16}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{16.}}Verallgemeinerung der Theorie der homogenen Functionengruppen. Auffassung der Functionengruppen als unendlicher Transformationsgruppen}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-282}{282}}

\par\Needspace{5\baselineskip}
\Folio{VI}{Printed contents}{lie-II-contents}{\PrintNumber{VI}{VI}}
\begin{center}
\hyperlink{lie-tg-II-de-Abth-IV}{\textbf{Abtheilung IV.}}
\end{center}
\noindent\hfill{\small Seite}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Abth-IV}{\makebox[2.2cm][l]{}\gesperrt{Allgemeine Theorie der endlichen continuirlichen Gruppen von Berührungstransformationen}}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-292}{292}---\hyperlink{lie-tg-II-de-S-388}{388}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-17}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{17.}}Beweis der Existenz von Gruppen mit gegebener Zusammensetzung}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-294}{294}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-18}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{18.}}Allgemeines über endliche continuirliche Gruppen von Berührungstransformationen}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-298}{298}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-19}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{19.}}Die dualistische der adjungirten Gruppe}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-327}{327}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-20}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{20.}}Bestimmung aller Gruppen von Berührungstransformationen, welche eine gegebene Zusammensetzung haben}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-336}{336}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-21}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{21.}}Reducible und irreducible Gruppen von Berührungstransformationen}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-369}{369}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-22}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{22.}}Erweiterung der Berührungstransformationen und der Gruppen von solchen. Differentialinvarianten derartiger Gruppen}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-378}{378}}

\medskip
\begin{center}
\hyperlink{lie-tg-II-de-Abth-V}{\textbf{Abtheilung V.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Abth-V}{\makebox[2.2cm][l]{}\gesperrt{Specielle Untersuchungen über Gruppen von Berührungstransformationen}}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-389}{389}---\hyperlink{lie-tg-II-de-S-554}{554}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-23}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{23.}}Bestimmung aller irreducibeln Gruppen von Berührungstransformationen der Ebene}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-389}{389}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-24}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{24.}}Nähere Besprechung der irreducibeln Gruppen von Berührungstransformationen der Ebene}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-434}{434}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-25}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{25.}}Eine Klasse von irreducibeln Berührungstransformationsgruppen des $(n + 1)$-fach ausgedehnten Raumes}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-461}{461}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-de-Kap-26}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{26.}}Allgemeines über die Bestimmung von endlichen continuirlichen Berührungstransformationsgruppen des Raumes $z, x_1 \cdots x_n$}~\dotfill~\mbox{\hyperlink{lie-tg-II-de-S-523}{523}}

\begin{center}\rule{2cm}{0.4pt}\end{center}

\clearpage

\bookmark[level=1,dest={Lie-II-bilingual-lie-tg-II-de-S-[VII]}]{Half-title}

\Folio{[VII]}{Half-title}{lie-II-contents}{\PrintNumber{[VII]}{[VII]}\,\PrintNumber{[VIII]}{[VIII]}}
\begin{center}
{\Large\gesperrt{Zweiter Abschnitt.}}

\bigskip
\rule{2cm}{0.4pt}

\bigskip
{\Large\textbf{Theorie der Berührungstransformationen}}\\[0.5\baselineskip]
{\Large\textbf{und der Gruppen von Berührungstransformationen.}}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{1}{Kapitel 1}{lie-II-contents}{\PrintNumber{1}{1}}
\LieAbtheilung{lie-tg-II-de}{I}{Begriff der Berührungstransformationen.}{Abtheilung I. Begriff der Berührungstransformationen.}

In dieser ersten Abtheilung soll der allgemeine Begriff der \textit{Berührungstransformationen} eingeführt und sollen die hervorragendsten Eigenschaften dieser Transformationen abgeleitet werden.

Will man in das Wesen dieser wichtigen Transformationen tiefer eindringen, so ist es nothwendig oder jedenfalls wünschenswerth, dass man sich des Zusammenhangs bewusst ist, welcher zwischen der Theorie der Berührungstransformationen und der Integrationstheorie der partiellen Differentialgleichungen erster Ordnung besteht. Aus diesem Grunde ist in den Kapiteln~\hyperlink{lie-tg-II-de-Kap-4}{4} und \hyperlink{lie-tg-II-de-Kap-7}{7} die Theorie der partiellen Differentialgleichungen erster Ordnung in aller Kürze dargestellt. Dabei legen wir das Hauptgewicht auf die Entwickelung der Begriffe; wir suchen diese \textit{Begriffe} in ihrer \textit{wahren Allgemeinheit} zu geben. Eine vollständige Integrationstheorie der partiellen Differentialgleichungen erster Ordnung wird keineswegs gegeben, wenn auch von der Theorie der partiellen Differentialgleichungen mehr gebracht wird, als streng genommen erforderlich sein würde.

Um das Verständniss des äusserst wichtigen, aber abstrakten \mbox{\hyperlink{lie-tg-II-de-Kap-4}{Kapitels~4}} zu erleichtern, entwickeln wir zuerst in \mbox{\hyperlink{lie-tg-II-de-Kap-1}{Kapitel~1}} kurz die Theorie der Berührungstransformationen einer Ebene und ebenso in \mbox{\hyperlink{lie-tg-II-de-Kap-3}{Kapitel~3}} die Theorie der Berührungstransformationen des dreifach ausgedehnten Raumes.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{1}{Die Berührungstransformationen in der Ebene.}{Kapitel 1. Die Berührungstransformationen in der Ebene.}

Wir entwickeln in diesem Kapitel den Begriff der Berührungstransformationen einer Ebene und leiten eine Reihe von einfachen Sätzen über derartige Transformationen ab. Unsere Einsicht in das
\Folio{2}{Kapitel 1}{lie-II-contents}{\PrintNumber{2}{2}}Wesen der Berührungstransformationen wird dabei besonders gefördert durch die Einführung eines andern wichtigen Begriffs, welcher die Begriffe: Punkt und Curve der Ebene als Specialfälle und zwar als einzige Specialfälle umfasst.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{1}

In zwei Veränderlichen sei eine Transformation:
\hypertarget{lie-tg-II-de-Kap-1-Eq-1}{}
\begin{equation}
x_1 = X(x, y), \quad y_1 = Y(x, y) \tag{1}
\end{equation}
vorgelegt; $x, y$ und $x_1, y_1$ mögen in ein und derselben Ebene, in ein und demselben rechtwinkligen Coordinatensysteme als die Coordinaten zweier Punkte gedeutet werden, so dass also die Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)} als eine Operation erscheint, welche den Punkt mit den Coordinaten $x, y$ in einen Punkt mit den Coordinaten $x_1, y_1$ überführt.

Bei dieser Auffassung werden alle Punkte einer Curve: $y - \varphi(x) = 0$ von der Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)} in die Punkte einer neuen Curve übergeführt, oder kürzer: es geht jede Curve: $y - \varphi(x) = 0$ in eine neue Curve über. Die Gleichung dieser neuen Curve ergiebt sich, wenn man vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)} die Veränderlichen $x, y$ aus $y - \varphi(x) = 0$ fortschafft; sie kann offenbar im Allgemeinen die analoge Form: $y_1 - \varphi_1(x_1) = 0$ erhalten; von den Fällen, wo dies nicht möglich ist, sehen wir hier ab.

Zu jedem Punkte $x, y$ der Curve: $y - \varphi(x) = 0$ gehört ein gewisser Werth des Differentialquotienten:
\[
\frac{dy}{dx} = y'
\]
und zu dem entsprechenden Punkte: $x_1 = X$, $y_1 = Y$ der transformirten Curve: $y_1 - \varphi_1(x_1) = 0$ gehört ein gewisser Werth des Differentialquotienten:
\[
\frac{dy_1}{dx_1} = y_1'.
\]
Zwischen den Grössen $y_1'$ und $y'$ besteht ein Zusammenhang, den wir entwickeln wollen.

Ist $x + dx$, $y + dy$ ein Punkt der Curve: $y - \varphi(x) = 0$, welcher dem Punkte $x, y$ derselben unendlich benachbart ist, so besteht die Gleichung: $dy - y' dx = 0$; für den entsprechenden Punkt $x_1 + dx_1$, $y_1 + dy_1$ der transformirten Curve gilt ebenso: $dy_1 - y_1' dx_1 = 0$. Drücken wir in dieser letzten Gleichung $x_1$ und $y_1$ vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)} durch $x$ und $y$ aus, so bekommen wir:
\[
dY - y_1' dX = \left(\frac{\partial Y}{\partial x} - y_1' \frac{\partial X}{\partial x}\right) dx + \left(\frac{\partial Y}{\partial y} - y_1' \frac{\partial X}{\partial y}\right) dy = 0.
\]
\Folio{3}{Kapitel 1}{lie-II-contents}{\PrintNumber{3}{3}}Nun aber sind $dx$ und $dy$ unter der gemachten Voraussetzung nur durch die Relation: $dy - y' dx = 0$ verknüpft und sonst ganz willkürlich; folglich muss die eben gefundene Gleichung zwischen $dx$ und $dy$ die Form: $dy - y' dx = 0$ erhalten können; es muss also eine solche Grösse $\varrho$ geben, dass die Gleichung:
\[
\left(\frac{\partial Y}{\partial x} - y_1' \frac{\partial X}{\partial x}\right) dx + \left(\frac{\partial Y}{\partial y} - y_1' \frac{\partial X}{\partial y}\right) dy = \varrho(dy - y' dx)
\]
für alle Werthe von $dx$ und $dy$ besteht. Durch Vergleichung der Coefficienten von $dx$ und $dy$ erhalten wir hieraus:
\hypertarget{lie-tg-II-de-Kap-1-Eq-2}{}
\begin{equation}
\left\{\begin{aligned}
\frac{\partial Y}{\partial y} - y_1' \frac{\partial X}{\partial y} &= \varrho, \\
\frac{\partial Y}{\partial x} - y_1' \frac{\partial X}{\partial x} &= -\varrho y',
\end{aligned}\right. \tag{2}
\end{equation}
mithin durch Wegschaffung von $\varrho$ und Auflösung nach $y_1'$:
\hypertarget{lie-tg-II-de-Kap-1-Eq-3}{}
\begin{equation}
y_1' = \frac{\frac{\partial Y}{\partial x} + y' \frac{\partial Y}{\partial y}}{\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}}, \tag{3}
\end{equation}
eine sehr bekannte Formel.

Wir haben hiermit $y_1'$ durch $x, y, y'$ ausgedrückt; da nun die Gleichung \hyperlink{lie-tg-II-de-Kap-1-Eq-3}{(3)} offenbar nach $y'$ auflösbar ist, so lässt sich mit Hülfe von \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)} auch umgekehrt $y'$ durch $x_1, y_1, y_1'$ ausdrücken; wir sehen also, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)} und \hyperlink{lie-tg-II-de-Kap-1-Eq-3}{(3)} zusammengeno\dbl{m}en:
\hypertarget{lie-tg-II-de-Kap-1-Eq-4}{}
\begin{equation}
\left\{\begin{aligned}
x_1 &= X(x, y), \quad y_1 = Y(x, y) \\
y_1' &= \frac{\frac{\partial Y}{\partial x} + y' \frac{\partial Y}{\partial y}}{\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}} = P(x, y, y')
\end{aligned}\right. \tag{4}
\end{equation}
eine Transformation in den drei Veränderlichen $x, y, y'$ darstellen.

Die Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)} transformirt zugleich mit $x$ und $y$ auch die Grösse $y'$ und zwar so, wie es die Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} angiebt. Wir sagen deshalb, dass die Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} in den Veränderlichen $x, y, y'$ aus der Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)} durch \textit{Erweiterung} entstanden ist, und wir bezeichnen \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} einfach \textit{als die zu \textup{\hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)}} gehörige erweiterte Transformation.}

Ihrer Herleitung zufolge ist die erweiterte Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} so beschaffen, dass eine Identität von der Form:
\hypertarget{lie-tg-II-de-Kap-1-Eq-5}{}
\begin{equation}
dY - P dX \equiv \varrho(dy - y' dx) \tag{5}
\end{equation}
besteht, wo $\varrho$ den Werth:
\[
\varrho = \frac{\frac{\partial X}{\partial x} \frac{\partial Y}{\partial y} - \frac{\partial X}{\partial y} \frac{\partial Y}{\partial x}}{\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}}
\]
\Folio{4}{Kapitel 1}{lie-II-contents}{\PrintNumber{4}{4}}besitzt und demnach eine ganz bestimmte Function von $x, y, y'$ ist. Hierin liegt, dass die Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} die \textit{Pfaffsche} Gleichung: $dy - y' dx = 0$ invariant lässt. Ausserdem zeigen die obigen Entwickelungen, dass bei gegebenen $X(x, y)$ und $Y(x, y)$ die Grössen $\varrho$ und $P$ durch die Identität \hyperlink{lie-tg-II-de-Kap-1-Eq-5}{(5)} eindeutig als Functionen von $x, y, y'$ bestimmt sind; also können wir sagen:

\textit{Die zu \textup{\hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)}} gehörige erweiterte Transformation \textup{\hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)}} ist die einzige Transformation von der Form:}
\hypertarget{lie-tg-II-de-Kap-1-Eq-6}{}
\begin{equation}
x_1 = X(x, y), \quad y_1 = Y(x, y), \quad y_1' = \Pi(x, y, y'), \tag{6}
\end{equation}
\textit{welche die Pfaffsche Gleichung: $dy - y' dx = 0$ invariant lässt.}

Die Tangente der Curve: $y - \varphi(x) = 0$ im Punkte $x, y$ ist durch die zu diesem Punkte gehörigen Werthe von $x, y, y'$ bestimmt, ihre Gleichung ist ja:
\[
\mathfrak{y} - y = y'(\mathfrak{x} - x).
\]
Die Tangente der transformirten Curve im Punkte: $x_1 = X$, $y_1 = Y$ lautet:
\[
\mathfrak{y} - y_1 = y_1'(\mathfrak{x} - x_1),
\]
wo der Werth von $y_1'$ aus \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} zu entnehmen ist. Hieraus folgt, \textit{dass alle Curven, welche mit der Curve: $y - \varphi(x) = 0$ den Punkt $x, y$ und die zugehörige Tangente gemein haben, bei der Transformation \textup{\hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)}} in solche Curven übergehen, welche mit der Curve: $y_1 - \varphi_1(x_1) = 0$ den Punkt: $x_1 = X$, $y_1 = Y$ und die zugehörige Tangente gemein haben.} Kürzer ausgedrückt: \textit{Die Transformation \textup{\hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)}} verwandelt solche Curven der Ebene, welche sich in einem gemeinsamen Punkte berühren, in Curven, die sich in einem gemeinsamen Punkte berühren.}

Das System der beiden Grössen $x, y$ wird in der Ebene durch einen Punkt dargestellt. Nehmen wir noch die dritte Grösse $y'$ hinzu, so erhalten wir zu dem Punkte $x, y$ eine gewisse hindurchgehende Gerade zugeordnet, nämlich die gemeinsame Tangente:
\hypertarget{lie-tg-II-de-Kap-1-Eq-7}{}
\begin{equation}
\mathfrak{y} - y = y'(\mathfrak{x} - x) \tag{7}
\end{equation}
aller Curven, welche durch den Punkt $x, y$ hindurchgehen und für welche die Grösse $\frac{dy}{dx}$ in diesem Punkte gerade den Werth $y'$ hat. Es liegt daher nahe den Punkt $x, y$ im Verein mit der hindurchgehenden Geraden \hyperlink{lie-tg-II-de-Kap-1-Eq-7}{(7)} als das geometrische Bild des Werthsystems $x, y, y'$ aufzufassen. Die so definirte Figur, also den \textit{Inbegriff des Punktes $x, y$ und der hindurchgehenden Geraden \textup{\hyperlink{lie-tg-II-de-Kap-1-Eq-7}{(7)}}} bezeichnen wir als ein \textit{Linienelement} oder noch kürzer als ein \textit{Element} der Ebene $x, y$. Die Grössen $x, y, y'$ fassen wir als die \textit{Coordinaten} dieses Linienelementes auf.

\Folio{5}{Kapitel 1}{lie-II-contents}{\PrintNumber{5}{5}}
Nach Einführung des Begriffes Linienelement können wir die Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} als eine \textit{Linienelement}transformation der Ebene $x, y$ bezeichnen im Gegensatz zu der Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)}, welche eine \textit{Punkt}transformation dieser Ebene ist. Da überdies \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} die zu \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)} gehörige erweiterte Transformation ist, so sehen wir:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{1}{1} \textit{Jede Punkttransformation:}
\begin{equation}
x_1 = X(x, y), \quad y_1 = Y(x, y) \tag{1}
\end{equation}
\textit{der Ebene $x, y$ bestimmt eine Transformation der Linienelemente dieser Ebene; der analytische Ausdruck dieser letzteren Transformation ist die zu \textup{\hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)}} gehörige erweiterte:}
\begin{equation}
x_1 = X(x, y), \quad y_1 = Y(x, y), \quad y_1' = \frac{\frac{\partial Y}{\partial x} + y' \frac{\partial Y}{\partial y}}{\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}}, \tag{4}
\end{equation}
\textit{welche dadurch charakterisirt ist, dass sie die Pfaffsche Gleichung: $dy - y' dx = 0$ invariant lässt.}

Wählen wir die Punkttransformation \hyperlink{lie-tg-II-de-Kap-1-Eq-1}{(1)} ganz allgemein, so wird doch die Linienelementtransformation \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} keine allgemeine, sie besitzt vielmehr offenbar die folgenden beiden besonderen Eigenschaften: \textit{Erstens} verwandelt sie solche Linienelemente, welche den Punkt gemein haben, stets in Linienelemente mit gemeinsamem Punkt und \textit{zweitens} lässt sie nach \mbox{\hyperlink{lie-tg-II-de-Kap-1-Satz-1}{Satz~1}} die \textit{Pfaff}sche Gleichung:
\[
dy - y' dx = 0
\]
invariant.

Man überzeugt sich leicht, dass diese beiden Eigenschaften zusammen nur den Transformationen von der Form \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} zukommen. In der That, jede Linienelementtransformation, welche die erste jener zwei Eigenschaften besitzt, hat augenscheinlich die Gestalt:
\begin{equation}
x_1 = X(x, y), \quad y_1 = Y(x, y), \quad y_1' = \Pi(x, y, y'); \tag{6}
\end{equation}
lässt aber eine Transformation von dieser Art die Pfaffsche Gleichung: $dy - y' dx = 0$ invariant, so ist sie nach \mbox{\hyperlink{lie-tg-II-de-S-4}{S.~4}} die zu
\[
x_1 = X(x, y), \quad y_1 = Y(x, y)
\]
gehörige erweiterte Transformation, sie besitzt also die Form \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)}.

\textit{Wir sehen hieraus, dass die Transformationen von der Form \textup{\hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)}} durch ihre vorhin angegebenen beiden Eigenschaften vollständig definirt sind.}

Nun liegt auf der Hand, dass die zweite der genannten beiden Eigenschaften keine Folge der ersten ist; dagegen ist keineswegs unmittelbar klar, ob nicht etwa die erste Eigenschaft eine Folge der zweiten ist; es wäre ja denkbar, dass die erweiterten Punkttransformationen \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} die einzigen Transformationen in $x, y, y'$ wären, welche die
\Folio{6}{Kapitel 1}{lie-II-contents}{\PrintNumber{6}{6}}Pfaffsche Gleichung: $dy - y'dx = 0$ invariant lassen. Wir werden zeigen, dass eine solche Vermuthung der Wahrheit \textit{nicht} entspricht, dass es vielmehr ausser den erweiterten Punkttransformationen \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} noch unbegränzt viele Transformationen in $x, y, y'$ giebt, welche jene Pfaffsche Gleichung invariant lassen. Es ist naturgemäss für diese Transformationen und für die erweiterten Punkttransformationen eine gemeinsame Benennung zu benutzen. \textit{Wir bezeichnen daher jede Transformation in $x, y, y'$, welche die Pfaffsche Gleichung:}
\[
dy - y'dx = 0
\]
\textit{invariant lässt, als eine \gesperrt{Berührungstransformation}\EDNote{fn1}{6}{*)}{Sophus Lie, Göttinger Nachrichten Februar 1870 und October 1872; Comptes rendus de l'Académie des sciences, Paris, October 1870; Verhandlungen der Gesellschaft der Wissenschaften zu Christiania 1870---1873; Mathematische Annalen Bd. V und Bd. VIII.} der Ebene $x, y$.} Die erweiterten Punkttransformationen \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} können einfach als diejenigen Berührungstransformationen charakterisirt werden, welche Linienelemente mit demselben Punkte stets wieder in Linienelemente mit demselben Punkte überführen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{2}

Unsere nächste Aufgabe ist jetzt, alle Transformationen in $x, y, y'$ zu bestimmen, welche Berührungstransformationen der Ebene $x, y$ sind.

Wir betrachten eine beliebige Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-1-Eq-8}{}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y'). \tag{8}
\end{equation}
Da dieselbe die Pfaffsche Gleichung: $dy - y'dx = 0$ invariant lässt, so befriedigt sie eine Identität von der Form:
\[
dY - PdX \equiv \varrho(dy - y'dx),
\]
wo $\varrho$ eine Function von $x, y, y'$ bezeichnet.

Die Function $\varrho$ kann nicht identisch verschwinden; die Identität:
\[
dY - PdX \equiv 0
\]
würde nämlich die folgenden drei:
\[
\frac{\partial Y}{\partial x} - P\frac{\partial X}{\partial x} = \frac{\partial Y}{\partial y} - P\frac{\partial X}{\partial y} = \frac{\partial Y}{\partial y'} - P\frac{\partial X}{\partial y'} \equiv 0
\]
nach sich ziehen; folglich wären alle zweireihigen Determinanten der Matrix:
\[
\begin{vmatrix}
\frac{\partial X}{\partial x} & \frac{\partial X}{\partial y} & \frac{\partial X}{\partial y'} \\
\frac{\partial Y}{\partial x} & \frac{\partial Y}{\partial y} & \frac{\partial Y}{\partial y'}
\end{vmatrix}
\]
identisch null, so dass $X, Y$ keine unabhängigen Functionen von $x, y, y'$ wären und die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} gar keine Transformation darstellten.

\Folio{7}{Kapitel 1}{lie-II-contents}{\PrintNumber{7}{7}}
Denken wir uns jetzt aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} unsrer Berührungstransformation $y_1'$ und $y'$ weggeschafft, so müssen wir mindestens eine Relation zwischen $x, y, x_1, y_1$ allein erhalten; es ist aber auch denkbar, dass sich zwei unabhängige Relationen dieser Art ergeben.

Der zweite Fall kann nur eintreten, wenn $X$ und $Y$ von $y'$ frei sind, wenn also \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} die Form hat:
\[
x_1 = X(x, y), \quad y_1 = Y(x, y), \quad y_1' = P(x, y, y').
\]
Diese Transformation aber lässt nach \mbox{\hyperlink{lie-tg-II-de-S-4}{S.~4}} die Pfaffsche Gleichung: $dy - y'dx = 0$ dann und nur dann invariant, wenn sie aus der Punkttransformation:
\[
x_1 = X(x, y), \quad y_1 = Y(x, y)
\]
durch Erweiterung entstanden ist. Also:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{1}{2} \textit{Jede Berührungstransformation:}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y') \tag{8}
\end{equation}
\textit{der Ebene $x, y$, aus deren Gleichungen zwei unabhängige Relationen zwischen $x, y, x_1, y_1$ allein folgen, besitzt die Form:}
\[
x_1 = X(x, y), \quad y_1 = Y(x, y), \quad y_1' = \frac{\frac{\partial Y}{\partial x} + y'\frac{\partial Y}{\partial y}}{\frac{\partial X}{\partial x} + y'\frac{\partial X}{\partial y}}
\]
\textit{und ist daher eine erweiterte Punkttransformation dieser Ebene.}

Betrachten wir nunmehr den Fall, dass sich aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} unsrer Berührungstransformation blos eine Relation zwischen $x, y, x_1, y_1$ allein ergiebt, etwa die folgende:
\[
\Omega(x, y, x_1, y_1) = 0.
\]

Es ist klar, dass in diesem Falle aus \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} nur eine einzige von $y'$ und $y_1'$ freie Relation zwischen $dx, dy, dx_1, dy_1$ folgen kann, nämlich die Relation:
\[
\frac{\partial \Omega}{\partial x}\,dx + \frac{\partial \Omega}{\partial y}\,dy + \frac{\partial \Omega}{\partial x_1}\,dx_1 + \frac{\partial \Omega}{\partial y_1}\,dy_1 = 0.
\]
Nun aber soll \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} eine Berührungstransformation der Ebene $x, y$ sein, es soll also eine Gleichung von der Form:
\[
dy_1 - y_1'dx_1 - \varrho(x, y, y')\{dy - y'dx\} = 0
\]
bestehen. Drücken wir in derselben, was unter der gemachten Voraussetzung möglich ist, $y_1'$ und $y'$ vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} durch $x, y, x_1, y_1$ aus, so erhalten wir eine von $y'$ und $y_1'$ freie Relation zwischen $dx, dy, dx_1, dy_1$, welche mit der vorhin gefundenen identisch sein muss. Mit andern Worten: es müssen die Gleichungen:
\Folio{8}{Kapitel 1}{lie-II-contents}{\PrintNumber{8}{8}}\[
\frac{\partial \Omega}{\partial x} : \frac{\partial \Omega}{\partial y} : \frac{\partial \Omega}{\partial x_1} : \frac{\partial \Omega}{\partial y_1} = \varrho y' : -\varrho : -y_1' : 1
\]
eine Folge der Transformationsgleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} sein. Dabei ist es leicht nachzuweisen, dass unter den Differentialquotienten von $\Omega$ keiner vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} verschwindet; andernfalls verschwänden nämlich alle vier Differentialquotienten von $\Omega$, und das ist offenbar unmöglich.

Wir ersehen hieraus, dass die drei Gleichungen:
\[
\Omega(x, y, x_1, y_1) = 0, \quad \frac{\partial \Omega}{\partial x} + y'\frac{\partial \Omega}{\partial y} = 0, \quad \frac{\partial \Omega}{\partial x_1} + y_1'\frac{\partial \Omega}{\partial y_1} = 0
\]
vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} identisch bestehen; da aber dieselben von einander unabhängig sind, so muss das von ihnen gebildete Gleichungensystem mit \hyperlink{lie-tg-II-de-Kap-1-Eq-8}{(8)} äquivalent sein. Also:

\textit{Jede Berührungstransformation der Ebene $xy$, aus deren Gleichungen $(8)$ nur eine Relation $\Omega(x,\allowbreak{} y,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ zwischen $x, y, x_1, y_1$ allein folgt, wird bestimmt durch die drei Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-1-Eq-8p}{}
\begin{equation}
\Omega = 0, \quad \frac{\partial \Omega}{\partial x} + y'\frac{\partial \Omega}{\partial y} = 0, \quad \frac{\partial \Omega}{\partial x_1} + y_1'\frac{\partial \Omega}{\partial y_1} = 0. \tag{8$'$}
\end{equation}

Ist umgekehrt irgend eine Function $\Omega$ von $x, y, x_1, y_1$ vorgelegt, welche so beschaffen ist, dass die drei Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$} sowohl nach $x_1, y_1, y_1'$ als nach $x, y, y'$ auflösbar sind, so definiren diese drei Gleichungen eine Berührungstransformation der Ebene $x, y$. In der That, vermöge der Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$} verwandelt sich die Gleichung:
\[
\frac{\partial \Omega}{\partial x}\,dx + \frac{\partial \Omega}{\partial y}\,dy + \frac{\partial \Omega}{\partial x_1}\,dx_1 + \frac{\partial \Omega}{\partial y_1}\,dy_1 = 0
\]
in:
\[
\frac{\partial \Omega}{\partial y_1}\{dy_1 - y_1'dx_1\} + \frac{\partial \Omega}{\partial y}\{dy - y'dx\} = 0,
\]
also lässt die Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$} wirklich die Pfaffsche Gleichung: $dy - y'dx = 0$ invariant. Die zugehörige Function $\varrho(x, y, y')$ hat den Werth:
\[
\varrho = -\frac{\frac{\partial \Omega}{\partial y}}{\frac{\partial \Omega}{\partial y_1}}.
\]

Wünscht man daher zu entscheiden, ob ein vorgelegtes Gleichungensystem von der Form \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$} eine Berührungstransformation bestimmt, so hat man nur festzustellen, ob sich dasselbe sowohl nach $x_1, y_1, y_1'$ als nach $x, y, y'$ auflösen lässt.

Soll das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$} diese beiden Auflösungen zulassen, so ist jedenfalls nothwendig, dass die vier Veränderlichen $x, y, x_1, y_1$ sämmtlich in $\Omega$ vorkommen. Ist diese Bedingung erfüllt, so wird \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$}
\Folio{9}{Kapitel 1}{lie-II-contents}{\PrintNumber{9}{9}}jedenfalls die Grössen $x_1, y_1, y_1'$ als Functionen von $x, y, y'$ bestimmen, sobald die beiden Gleichungen:
\[
\Omega = 0, \quad \frac{\partial \Omega}{\partial x} + y'\frac{\partial \Omega}{\partial y} = 0
\]
nach $x_1, y_1$ auflösbar sind, oder was auf dasselbe hinauskommt, sobald die drei Gleichungen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-9}{}
\begin{equation}
\Omega = 0, \quad -y' + \lambda\frac{\partial \Omega}{\partial x} = 0, \quad 1 + \lambda\frac{\partial \Omega}{\partial y} = 0 \tag{9}
\end{equation}
nach $x_1, y_1, \lambda$ aufgelöst werden können. Um darüber Auskunft zu erhalten, ob das der Fall ist, bildet man nach einer bekannten Regel die Determinante:
\[
\begin{vmatrix}
0 & \frac{\partial \Omega}{\partial x} & \frac{\partial \Omega}{\partial y} \\
\frac{\partial \Omega}{\partial x_1} & \lambda\frac{\partial^2 \Omega}{\partial x \partial x_1} & \lambda\frac{\partial^2 \Omega}{\partial y \partial x_1} \\
\frac{\partial \Omega}{\partial y_1} & \lambda\frac{\partial^2 \Omega}{\partial x \partial y_1} & \lambda\frac{\partial^2 \Omega}{\partial y \partial y_1}
\end{vmatrix}
\]
welche durch $\lambda$ dividirt in die Determinante:
\[
\Delta = \begin{vmatrix}
0 & \frac{\partial \Omega}{\partial x} & \frac{\partial \Omega}{\partial y} \\
\frac{\partial \Omega}{\partial x_1} & \frac{\partial^2 \Omega}{\partial x \partial x_1} & \frac{\partial^2 \Omega}{\partial y \partial x_1} \\
\frac{\partial \Omega}{\partial y_1} & \frac{\partial^2 \Omega}{\partial x \partial y_1} & \frac{\partial^2 \Omega}{\partial y \partial y_1}
\end{vmatrix}
\]
übergeht, und hat nun zu untersuchen, ob $\Delta$ vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-9}{(9)} oder, was auf dasselbe hinauskommt, ob es vermöge $\Omega = 0$ verschwindet. Ist das nicht der Fall, so sind die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$} sicher nach $x_1, y_1, y_1'$ auflösbar.

Die Determinante $\Delta$ ist augenscheinlich in Bezug auf die beiden Grössenpaare $x, y$ und $x_1, y_1$ symmetrisch. Verschwindet daher $\Delta$ vermöge $\Omega = 0$ nicht, so sind die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$} nothwendig auch nach $x, y, y'$ auflösbar, und da sie, wie wir eben gesehen haben, zugleich nach $x_1, y_1, y_1'$ aufgelöst werden können, so stellen sie eine Transformation dar; diese Transformation ist nach der oben gemachten Bemerkung eine Berührungstransformation.

Aus dem Vorangehenden folgt, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$} dann und nur dann eine Berührungstransformation bestimmen, wenn $\Omega$ alle vier Veränderlichen $x, y, x_1, y_1$ enthält und wenn $\Delta$ nicht vermöge $\Omega = 0$ verschwindet. Es ist aber leicht zu erkennen, dass die letztere Bedingung für sich allein genügt; enthält nämlich $\Omega$ nicht die Grössen $x, y, x_1, y_1$ alle vier, so wird $\Delta$ identisch null.

\Folio{10}{Kapitel 1}{lie-II-contents}{\PrintNumber{10}{10}}
Man könnte auch fragen, ob die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$} nicht etwa schon immer dann eine Berührungstransformation liefern, wenn $\Omega$ alle vier Veränderlichen $x, y, x_1, y_1$ enthält. Diese Frage wäre aber mit nein zu beantworten, denn ist zum Beispiel:
\[
\Omega = \alpha(x, y) + \beta(x_1, y_1),
\]
so verschwindet die Determinante $\Delta$ identisch, welche Functionen ihrer Argumente auch $\alpha$ und $\beta$ sein mögen.

Das gewonnene Ergebniss können wir folgendermassen aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{1} \gesperrt{\textit{Ist die Function $\Omega$ der vier Veränderlichen $x, y, x_1, y_1$ so beschaffen, dass die Determinante:}}
\[
\Delta = \begin{vmatrix}
0 & \frac{\partial \Omega}{\partial x} & \frac{\partial \Omega}{\partial y} \\
\frac{\partial \Omega}{\partial x_1} & \frac{\partial^2 \Omega}{\partial x \partial x_1} & \frac{\partial^2 \Omega}{\partial y \partial x_1} \\
\frac{\partial \Omega}{\partial y_1} & \frac{\partial^2 \Omega}{\partial x \partial y_1} & \frac{\partial^2 \Omega}{\partial y \partial y_1}
\end{vmatrix}
\]
\gesperrt{\textit{nicht vermöge $\Omega = 0$ verschwindet, so sind die Gleichungen:}}
\begin{equation}
\Omega(x, y, x_1, y_1) = 0, \quad \frac{\partial \Omega}{\partial x} + y'\frac{\partial \Omega}{\partial y} = 0, \quad \frac{\partial \Omega}{\partial x_1} + y_1'\frac{\partial \Omega}{\partial y_1} = 0 \tag{8$'$}
\end{equation}
\gesperrt{\textit{sowohl nach $x_1, y_1, y_1'$ als nach $x, y, y'$ auflösbar und bestimmen eine Berührungstransformation der Ebene $xy$. Wählt man $\Omega$ in allgemeinster Weise so, dass $\Delta$ nicht vermöge $\Omega = 0$ verschwindet, so liefert \hyperlink{lie-tg-II-de-Kap-1-Eq-8p}{$(8')$} die allgemeinste Berührungstransformation:}}
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y'),
\]
\gesperrt{\textit{aus deren Gleichungen sich nur eine Relation zwischen $x, y, x_1, y_1$ allein ergiebt. Alle übrigen Berührungstransformationen der Ebene $xy$ sind erweiterte Punkttransformationen derselben.\EDNote{fn2}{10}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. der W. zu Christiania 1871, Math. Ann. Bd. V, S. 159, Bd. VIII und XI; Archiv for Mathematik og Naturvidenskab, Bd. I, Christiania 1876.}}}

\gesperrt{Beispiele}. Setzt man:
\[
\Omega = y + y_1 - xx_1,
\]
so findet man $\Delta = 1$, so dass $\Delta$ vermöge $\Omega = 0$ nicht verschwindet, demnach müssen die Gleichungen:
\[
y + y_1 - xx_1 = 0, \quad -x_1 + y' = 0, \quad -x + y_1' = 0
\]
eine Berührungstransformation bestimmen. In der That ergiebt sich aus ihnen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-10}{}
\begin{equation}
x_1 = y', \quad y_1 = xy' - y, \quad y_1' = x \tag{10}
\end{equation}
\Folio{11}{Kapitel 1}{lie-II-contents}{\PrintNumber{11}{11}}und andererseits:
\[
x = y_1', \quad y = x_1 y_1' - y_1, \quad y' = x_1
\]
und zugleich wird:
\[
dy_1 - y_1' dx_1 = d(x y' - y) - x dy' = - (dy - y' dx).
\]
Die Function $\varrho(x, y, y')$ hat demnach für die betreffende Berührungstransformation den Werth: $- 1$.

Für:
\[
\Omega = (x - x_1) x_1 + (y - y_1) y_1
\]
hat $\Delta$ den Werth:
\[
\Delta = (2 x_1 - x) x_1 + (2 y_1 - y) y_1,
\]
welcher vermöge $\Omega = 0$ nicht verschwindet. Folglich müssen die Gleichungen:
\begin{gather*}
(x - x_1) x_1 + (y - y_1) y_1 = 0 \\
x_1 + y' y_1 = 0, \quad x - 2 x_1 + (y - 2 y_1) y_1' = 0
\end{gather*}
eine Berührungstransformation bestimmen. Dieselbe lautet in aufgelöster Form:
\hypertarget{lie-tg-II-de-Kap-1-Eq-11}{}
\begin{equation}
x_1 = y' \frac{x y' - y}{y^{\prime 2} + 1}, \quad y_1 = - \frac{x y' - y}{y^{\prime 2} + 1}, \quad y_1' = \frac{x + 2 y y' - x y^{\prime 2}}{y - 2 x y' - y y^{\prime 2}}. \tag{11}
\end{equation}

Die versprochene Bestimmung aller Berührungstransformationen einer Ebene $x, y$ ist jetzt geleistet. Insbesondere zeigt das \mbox{\hyperlink{lie-tg-II-de-Thm-1}{Theorem~1}}, dass es wirklich, wie auf \mbox{\hyperlink{lie-tg-II-de-S-6}{S.~6}} behauptet, ausser den erweiterten Punkttransformationen noch eine ausgedehnte Kategorie von Elementtransformationen giebt, welche die Pfaffsche Gleichung: $dy - y' dx = 0$ invariant lassen.

Aus der Definition der Berührungstransformationen ergiebt sich leicht der wichtige

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{1}{3} \textit{Führt man zwei Berührungstransformationen:}
\hypertarget{lie-tg-II-de-Kap-1-Eq-12}{}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y') \tag{12}
\end{equation}
\textit{und:}
\hypertarget{lie-tg-II-de-Kap-1-Eq-12p}{}
\begin{equation}
x_2 = \Xi(x_1, y_1, y_1'), \quad y_2 = H(x_1, y_1, y_1'), \quad y_2' = \Pi(x_1, y_1, y_1') \tag{12$'$}
\end{equation}
\textit{der Ebene $x, y$ nach einander aus, so ist die entstehende Transformation:}
\hypertarget{lie-tg-II-de-Kap-1-Eq-12pp}{}
\begin{equation}
x_2 = A(x, y, y'), \quad y_2 = B(x, y, y'), \quad y_2' = C(x, y, y') \tag{12$''$}
\end{equation}
\textit{wieder eine Berührungstransformation dieser Ebene.}

In der That, unter den Voraussetzungen dieses Satzes besteht vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-12}{(12)} eine Relation von der Gestalt:
\[
dy_1 - y_1' dx_1 = \varrho(x, y, y') \cdot (dy - y' dx)
\]
\Folio{12}{Kapitel 1}{lie-II-contents}{\PrintNumber{12}{12}}und vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-12p}{$(12')$} eine von der Gestalt:
\[
dy_2 - y_2' dx_2 = \sigma(x_1, y_1, y_1') \cdot (dy_1 - y_1' dx_1').
\Sic{2-K001}\]
Schafft man aus diesen beiden Gleichungen mit Hülfe von \hyperlink{lie-tg-II-de-Kap-1-Eq-12}{(12)} die Veränderlichen $x_1, y_1, y_1'$ fort, so erhält man eine Relation:
\[
dy_2 - y_2' dx_2 = \sigma(X, Y, P) \cdot \varrho(x, y, y') \cdot (dy - y' dx),
\]
die vermöge derjenigen Gleichungen besteht, welche sich aus \hyperlink{lie-tg-II-de-Kap-1-Eq-12}{(12)} und \hyperlink{lie-tg-II-de-Kap-1-Eq-12p}{$(12')$} durch Fortschaffung von $x_1, y_1, y_1'$ ergeben. Nun aber liefern \hyperlink{lie-tg-II-de-Kap-1-Eq-12}{(12)} und \hyperlink{lie-tg-II-de-Kap-1-Eq-12p}{$(12')$} bei Wegschaffung von $x_1, y_1, y_1'$ gerade die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-12pp}{$(12'')$}, also ist wirklich auch \hyperlink{lie-tg-II-de-Kap-1-Eq-12pp}{$(12'')$} eine Berührungstransformation.

Es ist andererseits selbstverständlich, dass \textit{die aus einer vorgelegten Berührungstransformation $(12)$ durch Auflösung entstehende \gesperrt{inverse} Transformation}
\[
x = U(x_1, y_1, y_1'), \quad y = V(x_1, y_1, y_1'), \quad y' = W(x_1, y_1, y_1')
\]
\textit{selbst eine Berührungstransformation ist.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{3}

In diesem Paragraphen wird ein wichtiger Begriff eingeführt, welcher die Begriffe Curve und Punkt als besondere Fälle umfasst.

Jede Curve: $y - f(x) = 0$ zeichnet unter den $\infty^{3}$ Linienelementen $x, y, y'$ der Ebene $x, y$ gewisse $\infty^{1}$ aus, die wir geradezu als \textit{die Linienelemente der Curve} bezeichnen wollen; es sind das diejenigen Linienelemente, welche aus je einem Punkte der Curve und der zugehörigen Tangente bestehen; dieselben sind offenbar durch die beiden Gleichungen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-13}{}
\begin{equation}
y - f(x) = 0, \quad y' - f'(x) = 0 \tag{13}
\end{equation}
bestimmt, wo $f'(x)$ die Ableitung von $f(x)$ nach $x$ bedeutet.

Differentiirt man \hyperlink{lie-tg-II-de-Kap-1-Eq-13}{(13)} einmal und fügt man die erhaltenen beiden Gleichungen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-13p}{}
\begin{equation}
dy - f'(x) \cdot dx = 0, \quad dy' - f''(x) \cdot dx = 0 \tag{13$'$}
\end{equation}
zu \hyperlink{lie-tg-II-de-Kap-1-Eq-13}{(13)} hinzu, so findet man ein System von vier Gleichungen: \hyperlink{lie-tg-II-de-Kap-1-Eq-13}{(13)} \hyperlink{lie-tg-II-de-Kap-1-Eq-13p}{$(13')$}, welches offenbar so beschaffen ist, dass alle Werthsysteme $x,\allowbreak{} y,\allowbreak{} y',\allowbreak{} dx,\allowbreak{} dy,\allowbreak{} dy'$, die \hyperlink{lie-tg-II-de-Kap-1-Eq-13}{(13)} \hyperlink{lie-tg-II-de-Kap-1-Eq-13p}{$(13')$} befriedigen, auch der Pfaffschen Gleichung: $dy - y' dx = 0$ genügen. Mit andern Worten: die Pfaffsche Gleichung: $dy - y' dx = 0$ besteht vermöge der vereinigten Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-13}{(13)} und \hyperlink{lie-tg-II-de-Kap-1-Eq-13p}{$(13')$}.

Besitzt ein Gleichungensystem:
\[
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0
\]
die Eigenschaft, dass die Pfaffsche Gleichung: $dy - y' dx = 0$ vermöge der vier Gleichungen:
\[
\Phi = 0, \quad \Psi = 0, \quad d\Phi = 0, \quad d\Psi = 0
\]
\Folio{13}{Kapitel 1}{lie-II-contents}{\PrintNumber{13}{13}}besteht, so wollen wir einfach sagen, \textit{dass das betreffende Gleichungensystem: $\Phi = 0$, $\Psi = 0$ der Pfaffschen Gleichung: $dy - y' dx = 0$ \gesperrt{genügt}, oder dass es sie \gesperrt{befriedigt}, oder \gesperrt{erfüllt}.}

Bei Anwendung dieser Ausdrucksweise können wir unser obiges Ergebniss einfach folgendermassen ausdrücken:

\textit{Das Gleichungensystem:}
\begin{equation}
y - f(x) = 0, \quad y' - f'(x) = 0, \tag{13}
\end{equation}
\textit{welches die $\infty^{1}$ Linienelemente der Curve: $y - f(x) = 0$ bestimmt, genügt der Pfaffschen Gleichung: $dy - y' dx = 0$.}

Leicht zu erkennen ist, dass es ausser den Gleichungensystemen von der Form \hyperlink{lie-tg-II-de-Kap-1-Eq-13}{(13)}, deren jedes alle Linienelemente einer Curve darstellt, noch andere Gleichungensysteme:
\[
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0
\]
giebt, welche die Pfaffsche Gleichung: $dy - y' dx = 0$ erfüllen.

In der That, man betrachte die Schaar aller Linienelemente $x, y, y'$, welche denselben Punkt $x_0, y_0$ haben, oder kürzer \textit{die Linienelemente des Punktes $x_0, y_0$}. Die Gleichungen dieser Schaar lauten:
\hypertarget{lie-tg-II-de-Kap-1-Eq-14}{}
\begin{equation}
x = x_0, \quad y = y_0 \tag{14}
\end{equation}
und ergeben einmal differentiirt:
\hypertarget{lie-tg-II-de-Kap-1-Eq-14p}{}
\begin{equation}
dx = 0, \quad dy = 0, \tag{14$'$}
\end{equation}
sodass die Gleichung: $dy - y' dx = 0$ vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-14}{(14)} und \hyperlink{lie-tg-II-de-Kap-1-Eq-14p}{$(14')$} besteht. Also befriedigt auch jedes Gleichungensystem von der Form \hyperlink{lie-tg-II-de-Kap-1-Eq-14}{(14)} die Pfaffsche Gleichung: $dy - y' dx = 0$.

Wir werden jetzt beweisen, dass die Gleichungensysteme von der Form \hyperlink{lie-tg-II-de-Kap-1-Eq-13}{(13)} und \hyperlink{lie-tg-II-de-Kap-1-Eq-14}{(14)} die einzigen sind, welche der Pfaffschen Gleichung: $dy - y' dx = 0$ genügen. Wir thun das, indem wir direkt alle Gleichungensysteme:
\hypertarget{lie-tg-II-de-Kap-1-Eq-15}{}
\begin{equation}
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0 \tag{15}
\end{equation}
bestimmen, welche diese Eigenschaft besitzen.

Aus \hyperlink{lie-tg-II-de-Kap-1-Eq-15}{(15)} ergeben sich entweder zwei Relationen zwischen $x, y$ allein, oder es ergiebt sich nur eine solche. Im ersten Falle kann \hyperlink{lie-tg-II-de-Kap-1-Eq-15}{(15)} die Form: $x = a$, $y = b$ erhalten und stellt daher alle Linienelemente eines Punktes dar. Im zweiten Falle kann die eine vorhandene Relation zwischen $x$ und $y$ offenbar nicht von $y$ frei sein; sie lässt sich also auf die Form: $y - f(x) = 0$ bringen. Durch Differentiation erhalten wir hieraus: $dy - f'(x) dx = 0$; soll daher das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-1-Eq-15}{(15)} die Pfaffsche Gleichung: $dy - y' dx = 0$ erfüllen; so muss\Sic{2-R1.5} der Ausdruck: $(f' - y') dx$
\Folio{14}{Kapitel 1}{lie-II-contents}{\PrintNumber{14}{14}}für jedes $dx$ vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-15}{(15)} verschwinden. Mithin kann unser Gleichungensystem \hyperlink{lie-tg-II-de-Kap-1-Eq-15}{(15)} die Form \hyperlink{lie-tg-II-de-Kap-1-Eq-13}{(13)}:
\[
y - f(x) = 0, \quad y' - f'(x) = 0
\]
erhalten. Also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{2} \gesperrt{\textit{Wenn ein Gleichungensystem:}}
\[
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0
\]
\gesperrt{\textit{die Pfaffsche Gleichung: $dy - y' dx = 0$ erfüllt, so sind die $\infty^{1}$ Linienelemente, welche es definirt, entweder die Linienelemente einer Curve: $y - f(x) = 0$ oder diejenigen eines Punktes: $x = x_0$, $y = y_0$.}}\EDNote{fn3}{14}{*)}{\gesperrt{Lie}, Göttinger Nachrichten, October 1872; Verhandlungen der Gesellsch. d. W. zu Christiania 1871, Mai 1872 und Novbr. 1874; Math. Ann. Bd. V und IX.}

Es ist naturgemäss für die so definirten Schaaren von Linienelementen eine \textit{gemeinsame} Bezeichnung zu benutzen. \textit{Wir nennen deshalb eine Schaar von $\infty^{1}$ Linienelementen $x, y, y'$ dann eine \gesperrt{Element-Mannigfaltigkeit}\EDMark{fn3}{*)} oder kürzer eine \gesperrt{Element}-$M_1$ der Ebene $xy$, wenn das Gleichungensystem:}
\[
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0
\]
\textit{dieser Schaar der Pfaffschen Gleichung: $dy - y' dx = 0$ genügt.}

Damit ist der oben (\mbox{\hyperlink{lie-tg-II-de-S-2}{S.~2}} und \hyperlink{lie-tg-II-de-S-12}{12}) angekündigte allgemeine Begriff gewonnen, der die Begriffe „Curve“ und „Punkt“ als besondere Fälle umfasst.

Jede Element-$M_1$ ist eine \textit{Linienelement}figur; da sie aber entweder aus allen Linienelementen eines Punktes oder aus allen einer Curve besteht, so kann sie auch als eine \textit{Punkt}figur aufgefasst werden und zwar ist sie als Punktfigur \textit{entweder} ein Punkt \textit{oder} eine Curve.

Bemerkenswerth ist, dass unter den soeben gefundenen Element-$M_1$ der Ebene $x, y$ zwar alle Punkte enthalten sind, nicht aber alle Curven; die Curven von der Form: $x = a$, also die zur $y$-Axe parallelen Geraden haben wir bei der Bestimmung aller Element-$M_1$ nicht mit erhalten. Es hat das seinen Grund in den hier benutzten Coordinaten: $x, y, y'$ der Linienelemente; für alle Linienelemente, deren Gerade zur $y$-Axe parallel ist, werden nämlich diese Coordinaten unbrauchbar, da für sie $y'$ unendlich gross wird. Später, wenn wir diese Untersuchungen für beliebig viele Veränderliche durchführen, werden wir Elementcoordinaten kennen lernen, denen ein solcher Mangel nicht anhaftet.

Man kann fragen, ob es ausser der Gleichung: $dy - y' dx = 0$ noch andere Pfaffsche Gleichungen giebt, welche von allen Element-$M_1$
\Folio{15}{Kapitel 1}{lie-II-contents}{\PrintNumber{15}{15}}der Ebene $x, y$ befriedigt werden. Die Beantwortung dieser Frage bietet keine Schwierigkeit.

Wird die Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-1-Eq-16}{}
\begin{equation}
\mathfrak{a}(x, y, y') \cdot dx + \mathfrak{b}(x, y, y') \cdot dy + \mathfrak{c}(x, y, y') \cdot dy' = 0 \tag{16}
\end{equation}
von allen Element-$M_1$ der Ebene $x, y$ befriedigt, so genügen ihr insbesondere alle Gleichungensysteme von der Form:
\[
y - f(x) = 0, \quad y' - f'(x) = 0.
\]
Hieraus folgt, dass die Gleichung \hyperlink{lie-tg-II-de-Kap-1-Eq-16}{(16)} vermöge der Gleichungen:
\begin{gather*}
y - f(x) = 0, \quad y' - f'(x) = 0, \quad dy - f'(x) dx = 0, \\
dy' - f''(x) dx = 0
\end{gather*}
besteht, welche Function von $x$ auch $f$ sein mag, oder was auf dasselbe hinauskommt, dass die Gleichung:
\[
\{\mathfrak{a}(x, f, f') + f' \cdot \mathfrak{b}(x, f, f') + f'' \cdot \mathfrak{c}(x, f, f')\} dx = 0
\]
für alle Werthe von $dx$ und für jede Function $f(x)$ identisch erfüllt ist. Das aber ist nur möglich, wenn die beiden Gleichungen:
\[
\mathfrak{c}(x, f, f') = 0, \quad \mathfrak{a}(x, f, f') + f' \cdot \mathfrak{b}(x, f, f') = 0
\]
für alle Zahlenwerthe der Grössen $x, f, f'$ identisch bestehen, also wenn \hyperlink{lie-tg-II-de-Kap-1-Eq-16}{(16)} die Form:
\[
\mathfrak{b}(x, y, y') \cdot (dy - y' dx) = 0
\]
besitzt und demnach mit der Gleichung: $dy - y' dx = 0$ äquivalent ist.

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{1}{4} \textit{Die Gleichung: $dy - y' dx = 0$ ist die einzige Pfaffsche Gleichung, welche von \gesperrt{allen} Element-$M_1$ der Ebene $x, y$ erfüllt wird; sie ist sogar die einzige Pfaffsche Gleichung, welcher \gesperrt{alle} Element-$M_1$ von der besonderen Form:}
\[
y - f(x) = 0, \quad y' - f'(x) = 0
\]
\textit{genügen.}

Dieser Satz wird uns bald nützlich sein.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{4}

Die Entwickelungen des vorigen Paragraphen führen zu einer neuen Eigenschaft der Berührungstransformationen, welche für dieselben charakteristisch ist und welche daher eine neue Definition der Berührungstransformationen enthält.

Die betreffende Eigenschaft besteht einfach darin, \textit{dass bei Ausführung einer Berührungstransformation jede Element-$M_1$ der Ebene $xy$ in eine Element-$M_1$ übergeht.}

Stellen nämlich die Gleichungen:
\[
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0
\]
\Folio{16}{Kapitel 1}{lie-II-contents}{\PrintNumber{16}{16}}eine Element-$M_1$ dar, so besteht, wie wir wissen, die Gleichung: $dy - y'dx = 0$ vermöge der vier:
\hypertarget{lie-tg-II-de-Kap-1-Eq-17}{}
\begin{equation}
\Phi = 0, \qquad \Psi = 0, \qquad d\Phi = 0, \qquad d\Psi = 0. \tag{17}
\end{equation}
Führen wir nun an Stelle von $x, y, y'$ durch eine Berührungstransformation die neuen Veränderlichen $x_1, y_1, y_1'$ ein, so gehen $\Phi$ und $\Psi$ in gewisse Functionen $\Phi_1$ und $\Psi_1$ von $x_1, y_1, y_1'$ über; das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-1-Eq-17}{(17)} verwandelt sich also in:
\hypertarget{lie-tg-II-de-Kap-1-Eq-17p}{}
\begin{equation}
\Phi_1 = 0, \qquad \Psi_1 = 0, \qquad d\Phi_1 = 0, \qquad d\Psi_1 = 0; \tag{17$'$}
\end{equation}
dagegen erhalten wir aus: $dy - y'dx = 0$ die neue Gleichung: $dy_1 - y_1'dx_1 = 0$, welche nun augenscheinlich ihrerseits vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-17p}{(17')} besteht. Mithin stellen auch die Gleichungen: $\Phi_1 = 0$, $\Psi_1 = 0$ immer eine Element-$M_1$ dar.

Ist andererseits eine Transformation:
\hypertarget{lie-tg-II-de-Kap-1-Eq-18}{}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P_1(x, y, y') \tag{18}
\end{equation}
so beschaffen, dass sie jede Element-$M_1$ der Ebene $xy$ in eine Element-$M_1$ überführt, so ist sie eine Berührungstransformation.

Um das zu beweisen, denken wir uns die Transformation \hyperlink{lie-tg-II-de-Kap-1-Eq-18}{(18)} auf eine beliebige Element-$M_1$ von der Form
\hypertarget{lie-tg-II-de-Kap-1-Eq-19}{}
\begin{equation}
y - f(x) = 0, \qquad y' - f'(x) = 0 \tag{19}
\end{equation}
ausgeführt; wir müssen dann, wie auch die Function $f(x)$ gewählt sein mag, aus \hyperlink{lie-tg-II-de-Kap-1-Eq-19}{(19)} ein Gleichungensystem:
\[
\Phi_1(x_1, y_1, y_1') = 0, \qquad \Psi_1(x_1, y_1, y_1') = 0
\]
erhalten, welches der Pfaffschen Gleichung: $dy_1 - y_1'dx_1 = 0$ genügt. Führen wir daher mit Hülfe von \hyperlink{lie-tg-II-de-Kap-1-Eq-18}{(18)} rückwärts an Stelle von $x_1, y_1, y_1'$ die alten Veränderlichen $x, y, y'$ ein, so verwandelt sich: $dy_1 - y_1'dx_1 = 0$ in eine gewisse Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-1-Eq-20}{}
\begin{equation}
dy_1 - y_1'dx_1 = A(x, y, y')dx + B(x, y, y')dy + C(x, y, y')dy' = 0, \tag{20}
\end{equation}
welcher nun offenbar alle Gleichungensysteme von der Form \hyperlink{lie-tg-II-de-Kap-1-Eq-19}{(19)} genügen. Aber nach \mbox{\hyperlink{lie-tg-II-de-Kap-1-Satz-4}{Satz~4}}, \mbox{\hyperlink{lie-tg-II-de-S-15}{S.~15}} ist $dy - y'dx = 0$ die einzige Pfaffsche Gleichung von dieser Beschaffenheit, folglich muss der Ausdruck:
\[
A(x, y, y')dx + B(x, y, y')dy + C(x, y, y')dy'
\]
die Form $B(dy - y'dx)$ besitzen; es besteht daher vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-18}{(18)} eine Relation von der Form:
\[
dy_1 - y_1'dx_1 = B(x, y, y') \cdot (dy - y'dx),
\]
das heisst \hyperlink{lie-tg-II-de-Kap-1-Eq-18}{(18)} ist wirklich eine Berührungstransformation.

Damit ist bewiesen, dass die oben angegebene Eigenschaft für die Berührungstransformationen der Ebene charakteristisch ist, wir können daher sagen:

\par\Needspace{4\baselineskip}
\Folio{17}{Kapitel 1}{lie-II-contents}{\PrintNumber{17}{17}}
\LieSatz{lie-tg-II-de}{1}{5} \textit{Die Berührungstransformationen der Ebene $x, y$ lassen sich auch definiren als diejenigen Linienelementtransformationen dieser Ebene, welche jede Element-$M_1$ in eine Element-$M_1$ überführen.}

Eine Element-$M_1$ der Ebene besteht, wie wir wissen, entweder aus den $\infty^1$ Elementen einer Curve oder aus den $\infty^1$ Elementen eines Punktes. Aus der neuen Definition der Berührungstransformationen folgt daher, dass die $\infty^1$ Elemente einer Curve bei Ausführung einer Berührungstransformation entweder in die $\infty^1$ Elemente einer Curve oder in die eines Punktes übergehen; kürzer ausgedrückt: bei einer Berührungstransformation verwandelt sich eine Curve entweder in eine Curve oder in einen Punkt; andererseits verwandelt sich auch ein Punkt entweder in eine Curve oder in einen Punkt.

Es ist klar, dass die erweiterten Punkttransformationen \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} die einzigen Berührungstransformationen der Ebene sind, welche jeden Punkt wieder in einen Punkt überführen.

Betrachten wir ferner eine Berührungstransformation, welche keine erweiterte Punkttransformation ist, also eine, deren Gleichungen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-21}{}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y') \tag{21}
\end{equation}
blos eine Relation:
\[
\Omega(x, y, x_1, y_1) = 0
\]
zwischen $x, y, x_1, y_1$ allein ergeben.

Die betreffende Berührungstransformation führt die $\infty^1$ Linienelemente des Punktes: $x = a$, $y = b$ in $\infty^1$ Linienelemente über, deren Punkte die Curve: $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ erfüllen. Da nun diese neuen $\infty^1$ Linienelemente eine Element-$M_1$ bilden, so sind sie (\mbox{\hyperlink{lie-tg-II-de-Thm-2}{Theorem~2}}, \mbox{\hyperlink{lie-tg-II-de-S-14}{S.~14}}) eben die Linienelemente der besprochenen Curve; wir sehen also, dass \textit{unsere Berührungstransformation den Punkt: $x = a$, $y = b$ in die Curve: $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ verwandelt.} In derselben Weise erkennen wir, dass \textit{sie die Curve: $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ in den Punkt: $x_1 = a_1$, $y_1 = b_1$ überführt.}\EDNote{fn4}{17}{*)}{\textit{Plücker} betrachtet in seinen Analytisch-geometrischen Entwickelungen, Abth. 2 eine beliebige Gleichung: $\Omega(x,\allowbreak{} y,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ und deutet darin $x, y$ als Coordinaten eines Punktes und $x_1, y_1$ als diejenigen eines zweiten Punktes. Für diese Auffassung ordnet die Gleichung: $\Omega = 0$ jedem Punkte: $x = a$, $y = b$ die Curve: $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ zu und dementsprechend jedem Punkte: $x_1 = a_1$, $y_1 = b_1$ die Curve: $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$; ferner bemerkt \textit{Plücker} ausdrücklich, dass die Curven, welche den Punkten $x_1, y_1$ der Curve: $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ zugeordnet sind, sämmtlich durch einen gemeinsamen Punkt gehen. \textit{Wahrscheinlich} hatte \textit{Plücker} die \textit{Absicht}, in späteren Arbeiten zu zeigen, dass die Gleichung: $\Omega = 0$ oder wie er sich ausdrückt „die aequatio directrix: $\Omega = 0$“ überhaupt zwischen \textit{allen} Curven der Ebene ein Entsprechen herstellt, welches solchen Curven, die sich in einem Punkte berühren, Curven von derselben Beschaffenheit zuordnet. Man braucht in der That zu Plücker's Ausführungen nur wenig hinzuzufügen, um den Ausgangspunkt für die geometrische Theorie der Berührungstransformationen einer Ebene zu gewinnen; dabei ist jedoch zu bemerken, dass genau dasselbe auch von \textit{Lagrange}'s Untersuchungen über singuläre Lösungen gesagt werden kann. \textit{Lagrange} war dem Begriff Berührungstransformation der \textit{Ebene} fast ebenso nahe wie \textit{Plücker}. (Vgl. Lagrange's Leçons sur le calcul des fonctions.)}

\Folio{18}{Kapitel 1}{lie-II-contents}{\PrintNumber{18}{18}}
\gesperrt{Beispiele}. Nach \mbox{\hyperlink{lie-tg-II-de-S-10}{S.~10}} ist durch die Gleichung:
\[
y + y_1 - xx_1 = 0
\]
eine Berührungstransformation definirt. Bei dieser geht der Punkt: $x = a$, $y = b$ in die Gerade: $y_1 - ax_1 + b = 0$ über, also in seine \textit{Polare} in Bezug auf den Kegelschnitt: $2y - x^2 = 0$; die Gerade: $y - a_1 x + b_1 = 0$ verwandelt sich in den Punkt: $x_1 = a_1$, $y_1 = b_1$ also in ihren \textit{Pol} in Bezug auf diesen Kegelschnitt.

Die Berührungstransformation, welche durch die Gleichung:
\[
(x - x_1)x_1 + (y - y_1)y_1 = 0
\]
definirt ist, verwandelt jeden Punkt: $x = a$, $y = b$ in einen Kreis, welcher durch den betreffenden Punkt und durch den Coordinatenanfang geht und die Verbindungslinie dieser beiden Punkte zum Durchmesser hat. Jede Gerade führt sie in einen Punkt über, nämlich in den \textit{Fusspunkt} des Lothes, welches man vom Coordinatenanfang auf sie fällt.

Wir fügen hier noch einige allgemeine Bemerkungen an.

Definirt die Gleichung:
\[
\Omega(x, y, x_1, y_1) = 0
\]
eine Berührungstransformation, so geht jede Curve: $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ bei dieser Berührungstransformation in den Punkt $x_1 = a_1$, $y_1 = b_1$ über; das sahen wir oben.

Wünscht man andererseits zu wissen, ob eine vorgelegte Gleichung von der Form:
\[
\Omega(x, y, x_1, y_1) = 0,
\]
eine Berührungstransformation bestimmt, so hat man nach \mbox{\hyperlink{lie-tg-II-de-S-9}{S.~9}} zu untersuchen, ob sich die beiden Gleichungen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-22}{}
\begin{equation}
\Omega(x, y, x_1, y_1) = 0, \qquad y' = -\frac{\frac{\partial\Omega}{\partial x}}{\frac{\partial\Omega}{\partial y}} \tag{22}
\end{equation}
nach $x_1$ und $y_1$ auflösen lassen oder ob sie eine Relation:
\[
V(x, y, y') = 0
\]
\Folio{19}{Kapitel 1}{lie-II-contents}{\PrintNumber{19}{19}}zwischen $x, y, y'$ allein liefern. Nur im ersten Falle bestimmt $\Omega = 0$ eine Berührungstransformation.

Nun definiren die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-22}{(22)}, wenn man in ihnen den Grössen $x_1$ und $y_1$ die festen Werthe $x_1 = a_1$, $y_1 = b_1$ ertheilt, die Linienelemente einer Curve, welche der Curvenschaar: $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ angehört. Verbinden wir diese Bemerkung mit dem oben Gesagten, so erhalten wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{1}{6} \textit{Ist die Curvenschaar $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ mit den Parametern $a_1, b_1$ so beschaffen, dass die Linienelemente $x, y, y'$ aller Curven der Schaar keine Relation: $V(x, y, y') = 0$ befriedigen, so giebt es eine und nur eine Berührungstransformation:}
\[
x_1 = X(x, y, y'), \qquad y_1 = Y(x, y, y'), \qquad y_1' = P(x, y, y'),
\]
\textit{welche jede Curve: $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ in den Punkt: $x_1 = a_1$, $y_1 = b_1$ überführt; die Gleichungen dieser Berührungstransformation erhält man durch Auflösung der Gleichungen:}
\[
\Omega(x, y, x_1, y_1) = 0, \qquad \frac{\partial\Omega}{\partial x} + y'\frac{\partial\Omega}{\partial y} = 0, \qquad \frac{\partial\Omega}{\partial x_1} + y_1'\frac{\partial\Omega}{\partial y_1} = 0
\]
\textit{nach $x_1, y_1, y_1'$.}

Genügen die Linienelemente $x, y, y'$ aller Curven der Schaar: $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ einer Relation: $V(x, y, y') = 0$, so sind alle Curven dieser Schaar Integralcurven der Differentialgleichung erster Ordnung:
\[
V\left(x, y, \frac{dy}{dx}\right) = 0,
\]
und da diese Differentialgleichung nur $\infty^1$ Integralcurven besitzt, so enthält auch die Schaar: $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ nicht, wie es den Anschein hat, $\infty^2$ verschiedene Curven, sondern blos $\infty^1$. Dass die Linienelemente aller Curven einer Schaar $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ keine Relation von der Form: $V(x, y, y') = 0$ befriedigen, ist also damit gleichbedeutend, dass die Schaar $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ $\infty^2$ verschiedene Curven enthält. Diese Bemerkung giebt eine Deutung und führt zu einer Verallgemeinerung des vorhin aufgestellten Satzes.

Es sei irgend eine Schaar von $\infty^2$ verschiedenen Curven vorgelegt, etwa die folgende:
\[
W(x, y, \alpha, \beta) = 0.
\]
Wir ordnen die Curven dieser Schaar den Punkten der Ebene nach irgend einem Gesetze so zu, dass jeder Curve der Schaar ein Punkt der Ebene und jedem Punkte eine Curve der Schaar entspricht. Verstehen wir also unter $a, b$ die Coordinaten des Punktes, welcher der Curve $W(x,\allowbreak{} y,\allowbreak{} \alpha,\allowbreak{} \beta) = 0$ mit den Parametern $\alpha, \beta$ entspricht, so setzen wir:
\hypertarget{lie-tg-II-de-Kap-1-Eq-23}{}
\begin{equation}
a = A(\alpha, \beta), \qquad b = B(\alpha, \beta), \tag{23}
\end{equation}
\Folio{20}{Kapitel 1}{lie-II-contents}{\PrintNumber{20}{20}}wo $A$ und $B$ beliebige von einander unabhängige Functionen ihrer Argumente bezeichnen.

Lösen wir die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-23}{(23)} nach $\alpha$ und $\beta$ auf:
\[
\alpha = \mathfrak{A}(a, b), \qquad \beta = \mathfrak{B}(a, b)
\]
und setzen wir die gefundenen Ausdrücke für $\alpha, \beta$ in die Gleichung: $W(x,\allowbreak{} y,\allowbreak{} \alpha,\allowbreak{} \beta) = 0$ ein, so erhalten wir eine Gleichung:
\[
W(x, y, \mathfrak{A}, \mathfrak{B}) = \Omega(x, y, a, b) = 0,
\]
welche genau dieselbe Schaar von $\infty^2$ Curven der Ebene $x, y$ darstellt. Es giebt daher nach \mbox{\hyperlink{lie-tg-II-de-Kap-1-Satz-6}{Satz~6}} eine Berührungstransformation, welche jede Curve $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ in den Punkt: $x_1 = a$, $y_1 = b$ überführt.

Damit haben wir die angekündigte Verallgemeinerung des \mbox{\hyperlink{lie-tg-II-de-Kap-1-Satz-6}{Satzes~6}} gewonnen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{1}{7} \textit{Hat man in der Ebene $x, y$ irgend eine Schaar von $\infty^2$ Curven: $W(x,\allowbreak{} y,\allowbreak{} \alpha,\allowbreak{} \beta) = 0$ und hat man diese Curven nach irgend einem Gesetze den Punkten der Ebene so zugeordnet, dass jeder Curve der Schaar ein Punkt und jedem Punkte eine Curve entspricht, so giebt es immer eine und nur eine Berührungstransformation der Ebene $x, y$, welche die Curven der Schaar in die Punkte der Ebene und zwar jede Curve in den ihr zugeordneten Punkt überführt.}

\gesperrt{Beispiel}. Der Inbegriff aller Kreise von gleichem Halbmesser $r_0$ bildet eine zweifach unendliche Curvenschaar:
\hypertarget{lie-tg-II-de-Kap-1-Eq-24}{}
\begin{equation}
(x - a)^2 + (y - b)^2 = r_0^2. \tag{24}
\end{equation}
Ordnet man jedem dieser $\infty^2$ Kreise seinen Mittelpunkt zu, so entspricht jedem Punkte der Ebene einer von den Kreisen, man hat also eine Zuordnung von der in \mbox{\hyperlink{lie-tg-II-de-Kap-1-Satz-7}{Satz~7}} beschriebenen Beschaffenheit. Die Berührungstransformation, welche jeden der $\infty^2$ Kreise \hyperlink{lie-tg-II-de-Kap-1-Eq-24}{(24)} in seinen Mittelpunkt überführt, ist durch die Gleichungen:
\begin{gather*}
(x - x_1)^2 + (y - y_1)^2 = r_0^2, \qquad x - x_1 + (y - y_1)y' = 0, \\
x - x_1 + (y - y_1)y_1' = 0
\end{gather*}
definirt, in aufgelöster Form lautet sie:
\hypertarget{lie-tg-II-de-Kap-1-Eq-25}{}
\begin{equation}
x_1 = x + \frac{r_0 y'}{\sqrt{1 + y'^2}}, \qquad y_1 = y - \frac{r_0}{\sqrt{1 + y'^2}}, \qquad y_1' = y', \tag{25}
\end{equation}
sie führt also jedes Linienelement in ein \textit{paralleles} über.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{5}

Wir wollen jetzt die Entwickelungen der beiden letzten Paragraphen dadurch vervollständigen, dass wir der Pfaffschen Gleichung: $dy - y'dx = 0$
\Folio{21}{Kapitel 1}{lie-II-contents}{\PrintNumber{21}{21}}eine begriffliche Deutung geben; auf diese Weise erhalten wir auch eine tiefere Einsicht in das Wesen der Element-$M_1$.

Es sei eine beliebige Schaar von $\infty^1$ Elementen $x, y, y'$ der Ebene vorgelegt, etwa in der Weise, dass $x, y, y'$ als Functionen einer unabhängigen Veränderlichen $t$ dargestellt sind.

Wir betrachten irgend zwei unendlich benachbarte Werthe $t_0$ und $t_0 + \Delta t$ von $t$ und setzen nur voraus, dass die drei Differentialquotienten $\frac{dx}{dt},\allowbreak{} \frac{dy}{dt},\allowbreak{} \frac{dy'}{dt}$ nicht sämmtlich für $t = t_0$ verschwinden. Den Werthen $t_0$ und $t_0 + \Delta t$ entsprechen zwei unendlich benachbarte Elemente: $x_0, y_0, y_0'$ und $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y,\allowbreak{} y_0' + \Delta y'$ unsrer Schaar. Die Punkte: $x_0, y_0$ und $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y$ weichen von einander um eine Grösse von der Ordnung des $\Delta t$ ab\Sic{2-K003}. Um eine Grösse von derselben Ordnung weicht im Allgemeinen auch der Punkt $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y$ von der Geraden:
\[
\mathfrak{y} - y_0 = y_0'(\mathfrak{x} - x_0)
\]
des Elementes $x_0, y_0, y_0'$ ab; denn der Ausdruck:
\[
\Delta y - y_0' \Delta x,
\]
welcher als Mass dieser Abweichung aufgefasst werden kann, ist im Allgemeinen von erster Ordnung in $\Delta t$. Es kann jedoch vorkommen, dass der Ausdruck: $\Delta y - y_0' \Delta x$ von der zweiten Ordnung in $\Delta t$ wird. Dann weicht der Punkt: $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y$ von der Geraden des Elements $x_0, y_0, y_0'$ nur um eine Grösse ab, welche unendlich klein ist im Vergleich zu der Abweichung der beiden Punkte $x_0, y_0$ und $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y$ von einander. Wir sagen in diesem Falle, \textit{dass die beiden Elemente: $x_0, y_0, y_0'$ und $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y,\allowbreak{} y_0' + \Delta y'$ unsrer Schaar vereinigt liegen.}

Diese Definition kann präciser folgendermassen gefasst werden:

\textit{In der Schaar der $\infty^1$ Elemente:}
\[
x = \alpha(t), \qquad y = \beta(t), \qquad y' = \gamma(t)
\]
\textit{liegt das Element $t_0$ mit dem unendlich benachbarten Elemente $t_0 + \Delta t$ der Schaar \gesperrt{vereinigt}\EDNote{fn5}{21}{*)}{\gesperrt{Lie}, Göttinger Nachrichten, October 1872.}, wenn der Ausdruck:}
\[
\frac{dy}{dt} - y' \frac{dx}{dt}
\]
\textit{für $t = t_0$ verschwindet, ohne dass $\frac{dx}{dt},\allowbreak{} \frac{dy}{dt},\allowbreak{} \frac{dy'}{dt}$ alle drei für $t = t_0$ den Werth Null annehmen.}

Verschwindet der Ausdruck: $\frac{dy}{dt} - y' \frac{dx}{dt}$ für alle Werthe von $t$,
\Folio{22}{Kapitel 1}{lie-II-contents}{\PrintNumber{22}{22}}so bildet die in Rede stehende Schaar von $\infty^1$ Elementen eine Element-$M_1$; demnach liegt in einer Element-$M_1$ jedes Element mit dem unendlich benachbarten vereinigt. Diese Eigenschaft kann geradezu zur Definition des Begriffes einer Element-$M_1$ benutzt werden.

Dass alle Elemente einer Curve eine Element-$M_1$ bilden, beruht darauf, dass die Tangente der Curve im Punkte $x, y$ von dem unendlich benachbarten Punkte $x + dx, y + dy$ der Curve nur um eine Grösse abweicht, welche unendlich klein ist im Vergleich zu der Abweichung der Punkte $x, y$ und $x + dx, y + dy$ von einander. Die Elemente eines Punktes $x_0, y_0$ bilden eine Element-$M_1$, weil sie alle denselben Punkt haben, und weil in Folge dessen der Punkt des Elementes $x_0,\allowbreak{} y_0,\allowbreak{} y_0' + dy_0'$ auf der Geraden des Elementes $x_0, y_0, y_0'$ liegt, welchen Werth auch $y_0'$ haben mag.

Mit Benutzung des Begriffs der vereinigten Lage zweier unendlich benachbarten Elemente kann man die Berührungstransformationen der Ebene $x, y$ geradezu als diejenigen \textit{Elementtransformationen dieser Ebene definiren, welche unendlich benachbarte, vereinigt liegende Elemente in eben solche überführen.} Da nun in einer Element-$M_1$ jedes Element mit dem unendlich benachbarten der Element-$M_1$ vereinigt liegt, so erscheint eine früher bewiesene Eigenschaft der Berührungstransformationen jetzt selbstverständlich, die Eigenschaft nämlich, dass bei einer Berührungstransformation jede Element-$M_1$ in eine Element-$M_1$ übergeht.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{6}

Wir haben gesehen, dass eine Berührungstransformation der Ebene $x, y$ jede Element-$M_1$ der Ebene in eine Element-$M_1$ verwandelt. Da sich die Element-$M_1$ auch als Punktgebilde auffassen lassen, so können wir auch sagen, dass eine Berührungstransformation jede Curve entweder in eine Curve oder in einen Punkt überführt und jeden Punkt ebenfalls entweder in eine Curve oder in einen Punkt. Nebenbei bemerkt ist hierbei an und für sich klar, dass eine Curve im Allgemeinen wieder in eine Curve übergeht, denn die Gleichung aller Curven der Ebene hängt von einer willkürlichen Function mit einem Argumente ab, die allgemeinen Gleichungen eines Punktes dagegen nur von zwei willkürlichen \textit{Parametern}.

Zwei Curven, die sich in einem gemeinsamen Punkte berühren, haben als Element-$M_1$ aufgefasst ein Linienelement gemein. \textit{Nun verwandeln sich zwei Element-$M_1$ mit einem gemeinsamen Linienelement bei einer Berührungstransformation in zwei Element-$M_1$, welche in derselben Beziehung stehen.} Folglich erkennen wir, dass \textit{zwei sich berührende}
\Folio{23}{Kapitel 1}{lie-II-contents}{\PrintNumber{23}{23}}\textit{Curven bei einer Berührungstransformation im Allgemeinen wieder in zwei sich berührende Curven übergehen. Daher der Name \gesperrt{Berührungs}transformation. Doch kann es auch vorkommen, dass sich die eine der beiden Curven in einen Punkt verwandelt, dieser liegt dann auf der Curve, in welche die andere übergeht.}

Ist die Berührungstransformation aus einer Punkttransformation durch Erweiterung entstanden, so transformirt sie natürlich die Punkte und die Curven der Ebene $x, y$ genau so wie diese Punkttransformation. Dazu ist weiter nichts zu bemerken.

Betrachten wir andererseits eine Berührungstransformation, die keine erweiterte Punkttransformation ist und sehen wir zu, wie gegebene Punkte und gegebene Curven von derselben transformirt werden.

Die Gleichung zwischen $x, y, x_1, y_1$, durch welche unsre Berührungstransformation bestimmt ist, sei:
\[
\Omega(x, y, x_1, y_1) = 0
\]
Dann wissen wir schon (vgl. \mbox{\hyperlink{lie-tg-II-de-S-17}{S.~17}}), dass bei der Berührungstransformation jeder Punkt: $x = a, y = b$ in die Curve: $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ übergeht und jede Curve: $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ in den Punkt: $x_1 = a_1, y_1 = b_1$. Wir können hinzufügen, dass die $\infty^2$ Curven: $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ die einzigen Curven der Ebene sind, welche in Punkte verwandelt werden; das ist unmittelbar klar.

Denken wir uns jetzt eine beliebige Curve: $\varphi(x, y) = 0$ vorgelegt, welche nicht zu den Curven: $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ gehört, welche also sicher in eine Curve und nicht in einen Punkt übergeht.

Zu der Curve, in welche sich $\varphi(x, y) = 0$ verwandelt, können wir folgendermassen gelangen:

Die $\infty^1$ Punkte der Curve $\varphi(x, y) = 0$ gehen in $\infty^1$ Curven über, deren allgemeine Gleichung man erhält, wenn man in
\[
\Omega(x^0, y^0, x_1, y_1) = 0
\]
die Grössen $x^0, y^0$ als Parameter auffasst, welche der Gleichung: $\varphi(x^0,\allowbreak{} y^0) = 0$ genügen. Jeder Punkt der Curve: $\varphi(x, y) = 0$ hat mit dieser ein Linienelement gemein, folglich verwandelt sich die Curve: $\varphi(x, y) = 0$ in eine Curve, welche mit jeder der $\infty^1$ Curven:
\[
\Omega(x^0, y^0, x_1, y_1) = 0
\]
ein Linienelement gemein hat, kurz sie verwandelt sich in die Einhüllende dieser $\infty^1$ Curven. Um diese Einhüllende zu finden, bildet man nach bekannten Regeln die Gleichungen:
\[
\frac{\partial \Omega^0}{\partial x^0}\, dx^0 + \frac{\partial \Omega^0}{\partial y^0}\, dy^0 = 0, \qquad \frac{\partial \varphi^0}{\partial x^0}\, dx^0 + \frac{\partial \varphi^0}{\partial y^0}\, dy^0 = 0,
\]
\Folio{24}{Kapitel 1}{lie-II-contents}{\PrintNumber{24}{24}}in welchen $\Omega^0$ und $\varphi^0$ der Kürze wegen für: $\Omega(x^0,\allowbreak{} y^0,\allowbreak{} x_1,\allowbreak{} y_1)$ und $\varphi(x^0, y^0)$ geschrieben sind. Durch Fortschaffung von $dx^0$ und $dy^0$ ergiebt sich:
\[
\frac{\partial \Omega^0}{\partial x^0} \frac{\partial \varphi^0}{\partial y^0} - \frac{\partial \Omega^0}{\partial y^0} \frac{\partial \varphi^0}{\partial x^0} = 0
\]
und wenn man hieraus mit Hülfe von: $\Omega^0 = 0$ und $\varphi^0 = 0$ die Parameter $x^0, y^0$ entfernt, so erhält man die Gleichung der gesuchten Curve.

Ein anderer Weg ist dieser: \textit{Jede Curve $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$, welche die Curve $\varphi(x, y) = 0$ berührt, geht bei der Berührungstransformation in einen Punkt $x_1 = a, y_1 = b$ über, welcher offenbar auf der gesuchten Curve liegt.} Man hat daher nur die Gleichung: $\psi(a, b) = 0$ zu bestimmen, welche zwischen $a, b$ bestehen muss, damit die Curve $\varphi(x, y) = 0$ von der Curve: $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ berührt wird; dann ist $\psi(x_1, y_1) = 0$ ohne Weiteres die Gleichung der gesuchten Curve. Zur Bestimmung von $\psi(a, b) = 0$ gelangt man aber offenbar durch Bildung der Gleichungen:
\begin{gather*}
\Omega(x, y, a, b) = 0, \qquad \varphi(x, y) = 0 \\
\frac{\frac{\partial \Omega(x, y, a, b)}{\partial x}}{\frac{\partial \Omega(x, y, a, b)}{\partial y}} = \frac{\frac{\partial \varphi(x, y)}{\partial x}}{\frac{\partial \varphi(x, y)}{\partial y}}
\end{gather*}
und durch nachherige Elimination von $x$ und $y$. Das stimmt mit der ersten Methode.

Wir können endlich rein analytisch verfahren. Unsere Berührungstransformation ist nach \mbox{\hyperlink{lie-tg-II-de-S-8}{S.~8}} durch die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-26}{}
\begin{equation}
\Omega(x, y, x_1, y_1) = 0, \quad y' = - \frac{\frac{\partial \Omega}{\partial x}}{\frac{\partial \Omega}{\partial y}}, \quad y_1' = - \frac{\frac{\partial \Omega}{\partial x_1}}{\frac{\partial \Omega}{\partial y_1}} \tag{26}
\end{equation}
definirt. Die Linienelemente $x, y, y'$ der Curve $\varphi(x, y) = 0$ sind gegeben durch:
\hypertarget{lie-tg-II-de-Kap-1-Eq-27}{}
\begin{equation}
\varphi(x, y) = 0, \qquad \frac{\partial \varphi}{\partial x} + y' \frac{\partial \varphi}{\partial y} = 0. \tag{27}
\end{equation}
Wünscht man daher die Linienelemente der transformirten Curve zu finden, so hat man nur $x, y$ und $y'$ aus den fünf Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-26}{(26)} und \hyperlink{lie-tg-II-de-Kap-1-Eq-27}{(27)} fortzuschaffen. Die Gleichung der transformirten Curve selbst findet man, wenn man ausserdem noch $y_1'$ eliminirt.

Die Elimination von $y'$ und $y_1'$ liefert die schon oben erhaltenen Gleichungen:
\[
\frac{\partial \Omega}{\partial x} \frac{\partial \varphi}{\partial y} - \frac{\partial \Omega}{\partial y} \frac{\partial \varphi}{\partial x} = 0, \qquad \Omega = 0, \qquad \varphi = 0
\]
aus welchen noch $x$ und $y$ fortzuschaffen sind. Also führt die direkte analytische Methode zu denselben Rechnungen wie die oben durchgeführten Betrachtungen.

\Folio{25}{Kapitel 1}{lie-II-contents}{\PrintNumber{25}{25}}
Um diese Ergebnisse kurz aussprechen zu können, wollen wir eine Berührungstransformation, welche nicht durch Erweiterung einer Punkttransformation entstanden ist, als eine \textit{eigentliche} Berührungstransformation bezeichnen. Dann können wir sagen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{3} \gesperrt{\textit{Bestimmt eine eigentliche Berührungstransformation der Ebene $x, y$ die Relation $\Omega(x,\allowbreak{} y,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ zwischen den Grössen $x, y, x_1, y_1$, so kann der Zusammenhang zwischen einer Curve $\varphi(x, y) = 0$ und der transformirten Curve $\varphi_1(x_1,\allowbreak{} y_1) = 0$ in den beiden folgenden Weisen definirt werden: Durchläuft der Punkt $x = a, y = b$ die Curve $\varphi = 0$, so umhüllt die zugeordnete Curve $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ die transformirte Curve $\varphi_1 = 0$; durchläuft andererseits der Punkt $x_1 = a_1, y_1 = b_1$ die Curve $\varphi_1 = 0$, so umhüllt die zugeordnete Curve $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ die Curve $\varphi = 0$.\EDNote{fn6}{25}{*)}{Dieser Satz wurde zum ersten Male aufgestellt in der Abhandlung: Over en Classe geometriske Transformationer af \gesperrt{Sophus Lie}, Verhandl. der Ges. d. W. zu Christiania 1871; vgl. auch Math. Ann. Bd. V, S. 149.}}}

\gesperrt{Beispiele}. Die Berührungstransformation, welche durch die Gleichung:
\[
y + y_1 - x x_1 = 0
\]
definirt ist, führt nach \mbox{\hyperlink{lie-tg-II-de-S-18}{S.~18}} jeden Punkt $x = a, y = b$ in seine Polare: $y_1 - a x_1 + b = 0$ in Bezug auf den Kegelschnitt: $2y - x^2 = 0$ über; demnach verwandelt sie augenscheinlich jede Curve in ihre Polarcurve in Bezug auf den Kegelschnitt. Die einzigen Curven, welche nicht in Curven sondern in Punkte übergehen sind die Geraden.

Man sieht, dass diese Berührungstransformation mit der \textit{Poncelet}schen
Transformation durch reciproke Polaren identisch ist.

Die Gleichung:
\[
(x - x_1) x_1 + (y - y_1) y_1 = 0
\]
definirte eine Berührungstransformation, welche jede Gerade in den Punkt des Lothes\Sic{2-R1.8} verwandelte, welches vom Coordinatenanfang auf sie gefällt werden kann. Eine beliebige Curve wird von dieser Berührungstransformation in ihre \textit{Fusspunktcurve} in Bezug auf den Coordinatenanfang übergeführt; man sieht das sofort, wenn man bedenkt, dass die betreffende Bildcurve aus allen den Punkten bestehen muss, in welche die Tangenten der ursprünglichen Curve übergehen.

Auch diese Transformation ist längst betrachtet worden.

Die Gleichung:
\[
(x - x_1)^2 + (y - y_1)^2 = r_0^2
\]
endlich definirt eine Berührungstransformation, welche jede Curve in eine \textit{Parallelcurve} überführt.

\par\Needspace{5\baselineskip}
\Folio{26}{Kapitel 1}{lie-II-contents}{\PrintNumber{26}{26}}
\LiePar{lie-tg-II-de}{7}

Bestimmen die Gleichungen:
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y')
\]
eine Berührungstransformation, so besteht eine Identität von der Form:
\hypertarget{lie-tg-II-de-Kap-1-Eq-28}{}
\begin{equation}
dY - PdX = \varrho(x, y, y') \mathbin{.} (dy - y'dx), \tag{28}
\end{equation}
oder, was damit gleichbedeutend ist, es bestehen die drei Identitäten:
\hypertarget{lie-tg-II-de-Kap-1-Eq-29}{}
\begin{equation}
\left\{
\begin{aligned}
\frac{\partial Y}{\partial x} - P \frac{\partial X}{\partial x} &= -\varrho y', \\
\frac{\partial Y}{\partial y} - P \frac{\partial X}{\partial y} &= \varrho, \\
\frac{\partial Y}{\partial y'} - P \frac{\partial X}{\partial y'} &= 0.
\end{aligned}
\right. \tag{29}
\end{equation}
Schafft man aus diesen die Grössen $\varrho$ und $P$ fort, so erkennt man, dass identisch ist:
\[
\frac{\partial X}{\partial y'} \left(\frac{\partial Y}{\partial x} + y' \frac{\partial Y}{\partial y}\right) - \frac{\partial Y}{\partial y'} \left(\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}\right) \equiv 0.
\]

Mit der Benutzung der gebräuchlichen Abkürzung:
\[
\frac{\partial F}{\partial y'} \left(\frac{\partial \Phi}{\partial x} + y' \frac{\partial \Phi}{\partial y}\right) - \frac{\partial \Phi}{\partial y'} \left(\frac{\partial F}{\partial x} + y' \frac{\partial F}{\partial y}\right) = [F\Phi]
\]
können wir daher den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{1}{8} \textit{Bestimmen die Gleichungen:}
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y')
\]
\textit{eine Berührungsformation\Sic{2-K004}, so besteht zwischen den Functionen $X$ und $Y$ die Identität: $[XY] \equiv 0$.}

Es seien andererseits zwei unabhängige Functionen $X$ und $Y$ vorgelegt, welche in der Beziehung $[XY] \equiv 0$ stehen. Dann sind die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-29}{(29)} offenbar mit einander verträglich; sie bestimmen überdies $\varrho$ und $P$ in eindeutiger Weise.

In der That durch Fortschaffung von $\varrho$ ergeben sich aus \hyperlink{lie-tg-II-de-Kap-1-Eq-29}{(29)} die beiden mit einander verträglichen Gleichungen:
\begin{gather*}
\frac{\partial Y}{\partial x} + y' \frac{\partial Y}{\partial y} - P\left(\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}\right) = 0 \\
\frac{\partial Y}{\partial y'} - P \frac{\partial X}{\partial y'} = 0.
\end{gather*}
Diese würden jedenfalls nur dann die Grösse $P$ nicht bestimmen, wenn die beiden Ausdrücke:
\[
\frac{\partial X}{\partial y'}, \; \frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}
\]
identisch verschwänden, wenn also $X$ von allen drei Veränderlichen $x, y, y'$ frei wäre; das aber ist ausgeschlossen. Demnach ist $P$ \Folio{27}{Kapitel 1}{lie-II-contents}{\PrintNumber{27}{27}}eindeutig bestimmt; eine analoge Betrachtung zeigt, dass $P$ nicht identisch verschwindet. Die Grösse $\varrho$ ist eindeutig bestimmt durch
\[
\frac{\partial Y}{\partial y} - P \frac{\partial X}{\partial x} = \varrho
\Sic{2-K005}\]
und offenbar kann $\varrho$ nicht identisch verschwinden; denn aus:
\[
\frac{\partial Y}{\partial x} - P \frac{\partial X}{\partial x} = \frac{\partial Y}{\partial y} - P \frac{\partial X}{\partial y} = \frac{\partial Y}{\partial y'} - P \frac{\partial X}{\partial y'} \equiv 0
\]
würde in der bekannten Weise (vgl. \mbox{\hyperlink{lie-tg-II-de-S-6}{S.~6}}) folgen, dass $X$ und $Y$ nicht von einander unabhängig wären.

Sind $P$ und $\varrho$ so bestimmt, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-29}{(29)} zu Identitäten werden, so ist auch die Gleichung:
\[
dY - PdX = \varrho(dy - y'dx)
\]
identisch befriedigt und die Gleichungen:
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y')
\]
stellen daher eine Berührungstransformation dar, wenn nur die drei Functionen $X, Y, P$ von einander unabhängig sind. Das sind sie aber; wäre nämlich $P = \Omega(XY)$, so liesse sich $dY - PdX$ auf die Form $V(XY) dU(XY)$ bringen; es wäre also $dy - y'dx = \frac{V}{\varrho} dU$, was nicht der Fall ist.

Damit haben wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{4} \gesperrt{\textit{Stehen zwei von einander unabhängige Functionen $X$ und $Y$ der Veränderlichen $x, y, y'$ in der Beziehung: $[XY] \equiv 0$, so ist es immer, aber nur in einer einzigen Weise möglich, eine solche Function $P$ von $x, y, y'$ anzugeben, dass die Gleichungen:}}
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y')
\]
\gesperrt{\textit{eine Berührungstransformation der Ebene $xy$ darstellen. Ist andererseits eine Berührungstransformation durch die Gleichungen: $x_1 = X$, $y_1 = Y$, $y_1' = P$ bestimmt, so ist $[XY] \equiv 0$.}}\EDNote{fn7}{27}{*)}{\gesperrt{Lie}, Kurzes Résumé mehrerer neuen Theorien, Verh. d. Ges. d. W. zu Christiania, April 1871 und Zur analytischen Theorie der Berührungstransformationen, dieselben Verhandlungen, Juni 1873.}

\begin{kleindruck}
Betrachtet man zwei beliebige Gleichungen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-30}{}
\begin{equation}
x_1 = A(x, y, y'), \quad y_1 = B(x, y, y'), \tag{30}
\end{equation}
indem man unter $A$ und $B$ unabhängige Functionen ihrer Argumente versteht, so erkennt man leicht, dass dieselben jeder Curve: $y - f(x) = 0$ der Ebene in gewissem Sinne eine andere Curve dieser Ebene zuordnen. In der That, jedem Linienelement $x, y, y'$ der Curve $y - f(x) = 0$ entspricht vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-30}{(30)} ein gewisser Punkt $x_1, y_1$; die Punkte, welche
\Folio{28}{Kapitel 1}{lie-II-contents}{\PrintNumber{28}{28}}auf diese Weise den $\infty^1$ Linienelementen unserer Curve entsprechen, bilden im Allgemeinen eine Curve, welche der Curve: $y - f(x) = 0$ durch die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-30}{(30)} zugeordnet ist.

Wenn die von einander unabhängigen Functionen $A$ und $B$ insbesondere in der Beziehung $[AB] \equiv 0$ stehen, so giebt es nach \mbox{\hyperlink{lie-tg-II-de-Thm-4}{Theorem~4}} stets eine und nur eine Berührungstransformation von der Gestalt:
\[
x_1 = A(x, y, y'), \quad y_1 = B(x, y, y'), \quad y_1' = C(x, y, y').
\]
Es leuchtet ein, dass diese Berührungstransformation die Curve: $y - f(x) = 0$ gerade in die Curve überführt, welche ihr nach dem Vorstehenden schon durch die beiden Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-30}{(30)} zugeordnet ist.

Wir kehren zu dem Falle zurück, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-30}{(30)} ganz beliebig sind und wollen zunächst angeben, in welcher Weise man zu einer vorgelegten Curve: $y - f(x) = 0$ die von den Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-30}{(30)} zugeordnete Curve findet.

Die $\infty^1$ Linienelemente der Curve: $y - f(x) = 0$ werden nach \mbox{\hyperlink{lie-tg-II-de-S-12}{S.~12}} durch die Gleichungen:
\[
y - f(x) = 0, \quad y' - f'(x) = 0
\]
dargestellt. Der Ort der $\infty^1$ Punkte $x_1, y_1$, welche vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-30}{(30)} diesen $\infty^1$ Linienelementen entsprechen, ist die gesuchte Curve; die Gleichung dieser Curve erhalten wir daher, wenn wir $x$ aus den beiden Gleichungen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-31}{}
\begin{equation}
x_1 = A(x, f(x), f'(x)), \quad y_1 = B(x, f(x), f'(x)) \tag{31}
\end{equation}
fortschaffen. Im Allgemeinen wird sich die betreffende Gleichung auf die Form: $y_1 - f_1(x_1) = 0$ bringen lassen.

Jedem Werthe von $x$ entspricht in Folge der Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-31}{(31)} ein gewisser Punkt der Curve: $y_1 - f_1(x_1) = 0$. In diesem Punkte hat der Differentialquotient:
\[
y_1' = \frac{dy_1}{dx_1} = f_1'(x_1)
\]
den Werth:
\hypertarget{lie-tg-II-de-Kap-1-Eq-32}{}
\begin{equation}
y_1' = \frac{\frac{dB}{dx}}{\frac{dA}{dx}} = \frac{\frac{\partial B}{\partial x} + y' \frac{\partial B}{\partial y} + y'' \frac{\partial B}{\partial y'}}{\frac{\partial A}{\partial x} + y' \frac{\partial A}{\partial y} + y'' \frac{\partial A}{\partial y'}}, \tag{32}
\end{equation}
wo $y''$ für $\frac{dy'}{dx}$ geschrieben ist und wo man sich rechter Hand die Substitution:
\[
y = f(x), \quad y' = f'(x), \quad y'' = f''(x)
\]
ausgeführt zu denken hat.

Wir sehen hieraus, dass $y_1'$ im Allgemeinen keine Function von $x, y, y'$ allein ist, sondern dass es auch von der Grösse $y''$ abhängt. Geometrisch betrachtet kommt das darauf hinaus: wenn zwei Curven: $y - f(x) = 0$ und $y - \varphi(x) = 0$ sich in einem gemeinsamen Punkte $\bar{x}, \bar{y}$ berühren, wenn sie also ein Linienelement $\bar{x},\allowbreak{} \bar{y},\allowbreak{} \bar{y}'$ gemein haben, so haben die beiden Curven: $y_1 - f_1(x_1) = 0$ und $y_1 - \varphi_1(x_1) = 0$, welche ihnen vermöge \hyperlink{lie-tg-II-de-Kap-1-Eq-30}{(30)} entsprechen, zwar den Punkt:
\[
\bar{x}_1 = A(\bar{x}, \bar{y}, \bar{y}'), \quad \bar{y}_1 = B(\bar{x}, \bar{y}, \bar{y}')
\]
\Folio{29}{Kapitel 1}{lie-II-contents}{\PrintNumber{29}{29}}gemein, aber sie haben in diesem Punkte im Allgemeinen verschiedene Tangenten. Nur dann, wenn die beiden Curven: $y - f(x) = 0$, $y - \varphi(x) = 0$ sich im Punkte: $\bar{x}, \bar{y}$ osculiren, ist es von vornherein sicher, dass die entsprechenden Curven: $y_1 - f_1(x_1) = 0$, $y_1 - \varphi_1(x_1) = 0$ einander im Punkte: $\bar{x}_1, \bar{y}_1$ berühren.

Wie müssen nun die Functionen $A$ und $B$ beschaffen sein, damit die Gleichungen:
\begin{equation}
x_1 = A(x, y, y'), \quad y_1 = B(x, y, y') \tag{30}
\end{equation}
zwei solchen Curven, die sich einfach berühren, jedenfalls im Allgemeinen zwei sich berührende Curven zuordnen? anders ausgesprochen: unter welchen Umständen wird der Ausdruck \hyperlink{lie-tg-II-de-Kap-1-Eq-32}{(31)} für $y_1'$\Sic{2-K006} eine Function von $x, y, y'$ allein und von $y''$ frei?
Nothwendig und hinreichend ist offenbar, dass $A$ und $B$ der Gleichung:
\[
\frac{\frac{\partial B}{\partial x} + y' \frac{\partial B}{\partial y}}{\frac{\partial A}{\partial x} + y' \frac{\partial A}{\partial y}} = \frac{\frac{\partial B}{\partial y'}}{\frac{\partial A}{\partial y'}}
\]
oder der äquivalenten:
\[
\frac{\partial A}{\partial y'} \left(\frac{\partial B}{\partial x} + y' \frac{\partial B}{\partial y}\right) - \frac{\partial B}{\partial y'} \left(\frac{\partial A}{\partial x} + y' \frac{\partial A}{\partial y}\right) = [AB] = 0
\]
identisch genügen. Also tritt der betreffende Fall dann und nur dann ein, wenn die Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-30}{(30)} sich durch Hinzufügung einer Gleichung von der Form:
\[
y_1' = C(x, y, y')
\]
zu einer Berührungstransformation vervollständigen lassen.

Dieses Ergebniss sprechen wir aus, wie folgt:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{1}{9} \textit{Sind $A$ und $B$ unabhängige Functionen von $x, y, y'$, so ordnen die Gleichungen:}
\begin{equation}
x_1 = A(x, y, y'), \quad y_1 = B(x, y, y') \tag{30}
\end{equation}
\textit{den $\infty^1$ Linienelementen einer Curve im Allgemeinen $\infty^1$ Punkte $x_1, y_1$ zu, welche eine neue Curve bilden und es entspricht auf diese Weise jeder Curve der Ebene eine neue Curve. Berühren sich zwei gegebene Curven, so berühren sich die beiden ihnen entsprechenden Curven im Allgemeinen nicht; sie berühren sich dann und nur dann immer, wenn der Ausdruck $[AB]$ identisch verschwindet; in diesem Falle werden alle Curven der Ebene in die ihnen vermöge} \hyperlink{lie-tg-II-de-Kap-1-Eq-30}{(30)} \textit{zugeordneten durch eine Berührungstransformation übergeführt.}
\end{kleindruck}

Zwischen den Functionen $X, Y$ und $P$ einer Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-1-Eq-33}{}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y') \tag{33}
\end{equation}
der Ebene $xy$ besteht ausser der Identität: $[X, Y] \equiv 0$ noch eine andere ähnliche Identität, die wir leicht finden können.

Da \hyperlink{lie-tg-II-de-Kap-1-Eq-33}{(33)} eine Berührungstransformation ist, so gilt:
\[
dY - PdX \equiv \varrho(x, y, y') \cdot (dy - y'dx).
\]
\Folio{30}{Kapitel 1}{lie-II-contents}{\PrintNumber{30}{30}}Nun aber ist identisch:
\[
dY - PdX \equiv d(Y - PX) + XdP
\]
also gilt zugleich:
\[
d(Y - PX) + XdP \equiv \varrho(x, y, y') \cdot (dy - y'dx),
\]
das heisst es müssen auch die Gleichungen:
\[
x_2 = -P, \quad y_2 = Y - PX, \quad y_2' = X
\]
eine Berührungstransformation der Ebene $xy$ darstellen. Nach dem obigen \mbox{\hyperlink{lie-tg-II-de-Kap-1-Satz-8}{Satze~8}}, \mbox{\hyperlink{lie-tg-II-de-S-26}{S.~26}} ist daher auch:
\hypertarget{lie-tg-II-de-Kap-1-Eq-34}{}
\begin{equation}
[P, Y - PX] \equiv 0. \tag{34}
\end{equation}

\begin{kleindruck}
Ein paar Anwendungen werden die Fruchtbarkeit dieser Bemerkung erkennen lassen.

Man kann nach allen Berührungstransformationen fragen, welche die Richtung eines jeden Elements ungeändert lassen.

Die betreffenden Transformationen haben offenbar die Form:
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = y'.
\]
Aus der Identität \hyperlink{lie-tg-II-de-Kap-1-Eq-34}{(34)} folgt nun, dass $Y - PX$ der partiellen Differentialgleichung erster Ordnung
\[
[Pf] = [y'f] = 0
\]
in den drei Veränderlichen $x, y, y'$ genügt; da aber von dieser Differentialgleichung zwei unabhängige Lösungen bekannt sind, nämlich: $y'$ und $y - xy'$, so haben wir:
\[
Y - PX = y_1 - y_1' x_1 = \Omega(y', y - xy').
\]
Setzen wir diesen Werth zusammen mit $P = y'$ in die Gleichung:
\[
d(Y - PX) + XdP = \varrho(dy - y'dx)
\]
ein, so bekommen wir durch Nullsetzen des Faktors von $dy'$:
\[
X = -\frac{\partial}{\partial y'} \Omega(y', y - xy').
\]
Demnach haben die gesuchten Transformationen die Gestalt:
\hypertarget{lie-tg-II-de-Kap-1-Eq-35}{}
\begin{equation}
\left\{
\begin{aligned}
x_1 &= -\frac{\partial}{\partial y'} \Omega(y', y - xy'), \quad y_1' = y', \\
y_1 &= \Omega(y', y - xy') - y' \cdot \frac{\partial}{\partial y'} \Omega(y', y - xy').
\end{aligned}
\right. \tag{35}
\end{equation}
Hier ist die Function $\Omega$ vollkommen willkürlich, denn vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-1-Eq-35}{(35)} wird:
\[
dy_1 - y_1' dx_1 = \frac{\partial \Omega}{\partial y} (dy - y'dx),
\]
welche Function seiner Argumente auch das $\Omega$ sein mag.

In ganz ähnlicher Weise findet man alle Berührungstransformationen, welche parallele Linienelemente in parallele überführen. Ihre allgemeine Form ist:
\end{kleindruck}
\Folio{31}{Kapitel 1}{lie-II-contents}{\PrintNumber{31}{31}}
\begin{align*}
x_1 &= - \frac{\frac{\partial}{\partial y'} \Omega(y', y - xy')}{F'(y')}, \qquad y_1' = F(y'), \\
y_1 &= \Omega(y', y - xy') - \frac{F(y')}{F'(y')} \cdot \frac{\partial}{\partial y'} \Omega(y', y - xy'),
\end{align*}
wo $F(y')$ und $\Omega(y', y - xy')$ beliebige Functionen ihrer Argumente bedeuten.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{8}

Die im Vorangehenden entwickelte Theorie der Berührungstransformationen einer Ebene ist von Bedeutung für die Theorie der gewöhnlichen Differentialgleichungen in zwei Veränderlichen.

Zunächst veranlasst die Einführung der Begriffe Linienelement und Element-$M_1$ zu einer Verallgemeinerung des Problems eine gewöhnliche Differentialgleichung \textit{erster} Ordnung:
\[
W(x, y, y') = 0
\]
zu integriren. Wir können nämlich diese Aufgabe offenbar durch die folgende etwas allgemeinere ersetzen: \textit{es sollen alle Element-$M_1$ gefunden werden, deren Linienelemente $x, y, y'$ die Gleichung $W(x, y, y') = 0$ befriedigen.}\EDNote{fn8}{31}{*)}{\gesperrt{Lie}, Göttinger Nachrichten, October 1872; vgl. auch die Verhandlungen der Ges. d. W. zu Christiania 1871 und 1874, sowie Math. Ann. Bd. V und IX.}

Für diese Auffassung sind nicht blos Curven als Lösungen der Differentialgleichung $W = 0$ zulässig; es gilt vielmehr auch jeder Punkt, dessen Linienelemente die Gleichung: $W = 0$ erfüllen, als eine Lösung derselben.

Ferner sieht man leicht ein, dass jede bekannte Berührungstransformation eine unbegränzte Anzahl von unmittelbar integrabeln Differentialgleichungen erster Ordnung aufzustellen erlaubt.

Eine Berührungstransformation ist bestimmt durch zwei unabhängige Functionen: $X(x, y, y')$ und $Y(x, y, y')$, welche in der Beziehung: $[X, Y] \equiv 0$ stehen. Es ist nun klar, dass die Gleichungen: $X = a$, $Y = b$ diejenigen Linienelemente $x, y, y'$ definiren, welche von der betreffenden Berührungstransformation in Linienelemente des Punktes: $x_1 = a$, $y_1 = b$ übergeführt werden; diese Linienelemente bilden natürlich eine Element-$M_1$, folglich haben wir zunächst den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{1}{10} \textit{Sind $X$ und $Y$ solche unabhängige Functionen von $x, y, y'$, welche in der Beziehung: $[XY] \equiv 0$ stehen, so stellen die beiden Gleichungen: $X = a$, $Y = b$ für jedes Werthsystem $a, b$ die Linienelemente einer Element-$M_1$ dar.}

\Folio{32}{Kapitel 1}{lie-II-contents}{\PrintNumber{32}{32}}
Es sei jetzt irgend eine Differentialgleichung vorgelegt, welche die Form: $Y - \Omega(X) = 0$ besitzt. Dann ist offenbar auch:
\[
[Y - \Omega(X), X] \equiv 0;
\]
also stellen die Gleichungen:
\[
Y - \Omega(X) = 0, \qquad X = a
\]
für jeden Werth von $a$ eine Element-$M_1$ dar und zwar eine, deren Linienelemente die Gleichung $Y - \Omega(X) = 0$ befriedigen. Eliminiren wir daher aus den zuletzt geschriebenen Gleichungen die Grösse $y'$, so erhalten wir eine Gleichung zwischen $x, y$ und $a$, welche für jeden Werth der willkürlichen Constanten $a$ eine Integralcurve der Differentialgleichung: $Y - \Omega(X) = 0$ darstellt, wir erhalten $\infty^1$ Integralcurven dieser Differentialgleichung und damit eine vollständige Lösung.

Selbstverständlich ist hierbei vorausgesetzt, dass $X$ und also auch $Y$ die Grösse $y'$ enthält, dass also die Berührungstransformation:
\[
x_1 = X, \qquad y_1 = Y, \qquad y_1' = \frac{\frac{\partial Y}{\partial y'}}{\frac{\partial X}{\partial y'}}
\]
nicht blos eine erweiterte Punkttransformation ist. Mit Rücksicht auf diese Voraussetzung können wir daher den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{1}{11} \textit{Stehen die Functionen $X(x, y, y')$ und $Y(x, y, y')$, welche beide $y'$ wirklich enthalten, in der Beziehung: $[X, Y] \equiv 0$, so ist jede Differentialgleichung von der Form: $Y - \Omega(X) = 0$ ohne Weiteres integrabel; ihre vollständige Lösung wird erhalten, wenn man $y'$ aus den beiden Gleichungen:}
\[
Y - \Omega(X) = 0, \qquad X = a
\]
\textit{fortschafft und $a$ als Integrationsconstante betrachtet.}

Der vorstehende Satz hat einen sehr einfachen Sinn: Bei Ausführung der Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-1-Eq-36}{}
\begin{equation}
x_1 = X, \qquad y_1 = Y, \qquad y_1' = \frac{\frac{\partial Y}{\partial y'}}{\frac{\partial X}{\partial y'}} \tag{36}
\end{equation}
geht die Differentialgleichung: $Y - \Omega(X) = 0$ über in die von $y_1'$ freie Differentialgleichung: $y_1 - \Omega(x_1) = 0$; diese letztere definirt die Schaar der $\infty^2$ Linienelemente, deren Punkte auf der Curve: $y_1 - \Omega(x_1) = 0$ liegen; es ist daher ohne Weiteres möglich $\infty^1$ Element-$M_1$ anzugeben, welche der Gleichung: $y_1 - \Omega(x_1) = 0$ genügen: jeder Punkt der Curve: $y_1 - \Omega(x_1) = 0$ ist eben eine solche Element-$M_1$. Indem man nun die $\infty^1$ Curven aufsucht, welche bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-1-Eq-36}{(36)} in die $\infty^1$ Punkte der Curve: $y_1 - \Omega(x_1) = 0$
\Folio{33}{Kapitel 1}{lie-II-contents}{\PrintNumber{33}{33}}übergehen, findet man die im Satze angegebenen $\infty^1$ Integralcurven der Differentialgleichung: $Y - \Omega(X) = 0$.

\textit{Das Problem eine Differentialgleichung erster Ordnung: $W(x, y, y') = 0$ zu integriren, lässt sich daher dadurch erledigen, dass man eine Berührungstransformation aufsucht, welche die Gleichung: $W(x, y, y') = 0$ auf die Form: $w(x_1, y_1) = 0$ oder, wenn man will, auf die Form: $y_1 = 0$ bringt.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{9}

Endlich noch eine Anwendung der Berührungstransformationen auf die gewöhnlichen Differentialgleichungen zweiter Ordnung in $x$ und $y$.

Eine gewöhnliche Differentialgleichung zweiter Ordnung:
\[
y'' = u(x, y, y')
\]
hat $\infty^2$ Integralcurven:
\[
U(x, y, a, b) = 0.
\]
Nun wissen wir nach \mbox{\hyperlink{lie-tg-II-de-S-19}{S.~19}}, \mbox{\hyperlink{lie-tg-II-de-Kap-1-Satz-6}{Satz~6}}, dass die Gleichung:
\[
U(x, y, x_1, y_1) = 0
\]
eine gewisse Berührungstransformation der Ebene $xy$ definirt, welche durch Auflösung der Gleichungen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-37}{}
\begin{equation}
U(x, y, x_1, y_1) = 0, \quad \frac{\partial U}{\partial x} + y' \frac{\partial U}{\partial y} = 0, \quad \frac{\partial U}{\partial x_1} + y_1' \frac{\partial U}{\partial y_1} = 0 \tag{37}
\end{equation}
nach $x, y_1, y_1'$\Sic{2-K009}
erhalten wird. Diese Berührungstransformation führt die Curve: $U(x, y, a, b) = 0$ mit den Parametern $a, b$ in den Punkt: $x_1 = a$, $y_1 = b$ über. Also sehen wir:

\textit{Zu jeder gewöhnlichen Differentialgleichung zweiter Ordnung:}
\[
y'' = u(x, y, y')
\]
\textit{lässt sich eine Berührungstransformation angeben, welche die $\infty^2$ Integralcurven dieser Differentialgleichung in die $\infty^2$ Punkte der Ebene $x, y$ überführt.}

Aus den Entwickelungen auf \mbox{\hyperlink{lie-tg-II-de-S-19}{S.~19}} f. geht übrigens hervor, dass es ausser der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-1-Eq-37}{(37)} noch unbegränzt viele leicht angebbare Berührungstransformationen giebt, welche diese Ueberführung leisten.

Ist nun eine beliebige andere Differentialgleichung zweiter Ordnung vorgelegt, etwa:
\[
y'' = v(x, y, y')
\]
mit den $\infty^2$ Integralcurven:
\[
V(x, y, a, b) = 0,
\]
so können wir sofort eine Berührungstransformation angeben, welche
\Folio{34}{Kapitel 1}{lie-II-contents}{\PrintNumber{34}{34}}die Punkte der Ebene in die Integralcurven von $y'' = v(x, y, y')$ überführt, wir finden dieselbe, wenn wir die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-1-Eq-38}{}
\begin{equation}
V(x_2, y_2, x_1, y_1) = 0, \quad \frac{\partial V}{\partial x_2} + y_2' \frac{\partial V}{\partial y_2} = 0, \quad \frac{\partial V}{\partial x_1} + y_1' \frac{\partial V}{\partial y_1} = 0 \tag{38}
\end{equation}
nach $x_2, y_2, y_2'$ auflösen.

Wir haben jetzt zwei Berührungstransformationen, von denen die erste die Integralcurven der Gleichung: $y'' = u(x, y, y')$ in die Punkte der Ebene überführt, während die zweite die Punkte der Ebene in die Integralcurven von: $y'' = v(x, y, y')$ verwandelt. Wenden wir diese beiden Berührungstransformationen nach einander an, so erhalten wir nach \mbox{\hyperlink{lie-tg-II-de-S-11}{S.~11}} wieder eine Berührungstransformation und zwar offenbar eine, welche die Integralcurven von: $y'' = u(x, y, y')$ in die Integralcurven von: $y'' = v(x, y, y')$ überführt. Da aber jede Differentialgleichung zweiter Ordnung durch ihre $\infty^2$ Integralcurven vollständig definirt ist, so leuchtet ein, dass die so gefundene Berührungstransformation zugleich die Differentialgleichung: $y'' = u(x, y, y')$ in die Gleichung: $y'' = v(x, y, y')$ verwandelt. Hier kann noch die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-1-Eq-37}{(37)} durch jede andere Berührungstransformation ersetzt werden, welche die Integralcurven der Differentialgleichung: $y'' = u(x, y, y')$ in die Punkte der Ebene überführt.

Die Gleichungen der besprochenen Berührungstransformation, welche die Differentialgleichung: $y'' = u(x, y, y')$ in die: $y'' = v(x, y, y')$ überführt, ergeben sich natürlich, wenn man $x_1, y_1, y_1'$ aus \hyperlink{lie-tg-II-de-Kap-1-Eq-37}{(37)} und \hyperlink{lie-tg-II-de-Kap-1-Eq-38}{(38)} eliminirt und die erhaltenen Gleichungen nach $x_2, y_2, y_2'$ auflöst.

Da die beiden Differentialgleichungen: $y'' = u(x, y, y')$ und $y'' = v(x, y, y')$ vollständig beliebig sind, so haben wir das folgende wichtige

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{5} \gesperrt{\textit{Jede gewöhnliche Differentialgleichung zweiter Ordnung: $y'' - \varphi(x,\allowbreak{} y,\allowbreak{} y') = 0$ der Ebene lässt sich durch eine \gesperrt{Berührungstransformation} in jede andere derartige Gleichung überführen; es giebt sogar unbegränzt viele Berührungstransformationen, welche diese Ueberführung leisten}}\EDNote{fn9}{34}{*)}{Vgl. \gesperrt{Lie}, Gött. Nachr. 1874, S.~538--539, sowie auch Okt. 1872. Nach den Entwickelungen des Textes, die mit den soeben citirten Noten im Einklange stehen, ist eine Behauptung abzuändern, welche in \textit{Clebsch}'s Vorlesungen über Geometrie, bearbeitet und herausgegeben von \textit{Lindemann} 1876 auf S. 1029 in der Anmerkung aufgestellt ist. Bei dieser Gelegenheit mag daran erinnert werden, dass die Ausführungen über Berührungstransformationen, welche dieses in vieler Beziehung vortreffliche Werk bringt, \textit{nicht} von \textit{Clebsch} herrühren, sondern erst mehrere Jahre nach dessen Tod mit Benutzung der inzwischen entstandenen Literatur abgefasst sind. Obgleich der verdiente Bearbeiter die Sachlage im Wesentlichen richtig dargestellt hat, sind doch durch den nicht zutreffenden \textit{Titel} des Werkes mehrfache Missverständnisse hervorgerufen worden. Insbesondere ist es \textit{unrichtig}, wenn einige Verfasser \textit{Clebsch} den wichtigen Begriff Element-Mannigfaltigkeit zuschreiben (vgl. \mbox{\hyperlink{lie-tg-II-de-S-14}{S.~14}}, die Anmerkung).}.

\Folio{35}{Kapitel 2}{lie-II-contents}{\PrintNumber{35}{35}}
Hierin liegt, dass eine gewöhnliche Differentialgleichung zweiter Ordnung keine Eigenschaft besitzt, welche sich allen Berührungstransformationen gegenüber invariant verhält. Dagegen hat jede gewöhnliche Differentialgleichung dritter Ordnung: $y''' - w(x,\allowbreak{} y,\allowbreak{} y',\allowbreak{} y'') = 0$ und auch jede von höherer Ordnung derartige Eigenschaften.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{2}{Einige Definitionen und allgemeine Sätze.}{Kapitel 2. Einige Definitionen und allgemeine Sätze.}

Wir stellen in diesem Kapitel einige Definitionen zusammen, von welchen in den nachfolgenden Untersuchungen vielfach Gebrauch gemacht wird. Dazu kommen, ohne Beweis, einige bekannte Sätze, welche in der Lehre von den Differentialgleichungen häufig Anwendung finden und welche auch im Folgenden fortwährend benutzt werden.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{10}

Wenn wir ein Gleichungensystem:
\hypertarget{lie-tg-II-de-Kap-2-Eq-1}{}
\begin{equation}
\Phi_1(x_1 \cdots x_n) = 0, \cdots \Phi_q(x_1 \cdots x_n) = 0 \tag{1}
\end{equation}
zwischen gewissen Veränderlichen $x_1 \cdots x_n$ betrachten, setzen wir wie im ersten Abschnitt (vgl. daselbst S.~108) jederzeit voraus, \textit{dass die $q$-reihigen Determinanten der Matrix:}
\hypertarget{lie-tg-II-de-Kap-2-Eq-2}{}
\begin{equation}
\begin{vmatrix}
\frac{\partial \Phi_1}{\partial x_1} & \cdots & \frac{\partial \Phi_1}{\partial x_n} \\[1ex]
\cdot & \cdots & \cdot \\[1ex]
\frac{\partial \Phi_q}{\partial x_1} & \cdots & \frac{\partial \Phi_q}{\partial x_n}
\end{vmatrix} \tag{2}
\end{equation}
\textit{nicht alle vermöge des Gleichungensystems} \hyperlink{lie-tg-II-de-Kap-2-Eq-1}{(1)} \textit{verschwinden.} Genügt ein Gleichungensystem dieser Forderung, so enthält es gerade $q$ von einander unabhängige Gleichungen; wir bezeichnen es daher auch wohl kurz als \textit{$q$-gliedrig}. Gleichungensysteme, welche unsrer Forderung nicht genügen, schliessen wir im Allgemeinen von der Untersuchung aus.

Es möge zum Beispiel die Determinante:
\[
\sum \pm \frac{\partial \Phi_1}{\partial x_1} \cdots \frac{\partial \Phi_q}{\partial x_q}
\]
nicht vermöge \hyperlink{lie-tg-II-de-Kap-2-Eq-1}{(1)} verschwinden. Dann können die Differentialgleichungen:
\Folio{36}{Kapitel 2}{lie-II-contents}{\PrintNumber{36}{36}}\[
\sum_{1}^{n}{}^{i} \frac{\partial \Phi_1}{\partial x_i} dx_i = 0, \cdots \sum_{1}^{n}{}^{i} \frac{\partial \Phi_q}{\partial x_i} dx_i = 0
\]
nach $dx_1 \cdots dx_q$ aufgelöst werden, und die Coefficienten in diesen Auflösungen verhalten sich für die Werthsysteme $x_1 \cdots x_n$ von \hyperlink{lie-tg-II-de-Kap-2-Eq-1}{(1)} im Allgemeinen regulär. Daraus aber folgt bekanntlich, dass sich die endlichen Gleichungen \hyperlink{lie-tg-II-de-Kap-2-Eq-1}{(1)} nach den Veränderlichen $x_1 \cdots x_q$ auflösen lassen. Ist:
\[
x_1 = \varphi_1(x_{q+1} \cdots x_n), \cdots x_q = \varphi_q(x_{q+1} \cdots x_n)
\]
diese Auflösung, so bestehen die Gleichungen:
\[
\Phi_1(\varphi_1 \cdots \varphi_q, x_{q+1} \cdots x_n) = 0, \cdots \Phi_q(\varphi_1 \cdots \varphi_q, x_{q+1} \cdots x_n) = 0
\]
identisch für alle Werthe von $x_{q+1} \cdots x_n$.

Wird ein Gleichungensystem:
\[
\Omega_1(x_1 \cdots x_n) = 0, \cdots \Omega_m(x_1 \cdots x_n) = 0 \range{m \leqq q}
\]
von allen Werthsystemen $x_1 \cdots x_n$ befriedigt, welche dem $q$-gliedrigen Gleichungensysteme $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$ genügen, so sagen wir, dass es vermöge dieses letzteren Gleichungensystems besteht oder auch dass es eine Folge desselben ist.

Zwei $q$-gliedrige Gleichungensysteme: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$ und $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_q = 0$ heissen \textit{äquivalent}, wenn jedes Werthsystem $x_1 \cdots x_n$, welches dem einen genügt, auch das andere befriedigt, wenn also jedes der beiden Gleichungensysteme eine Folge des andern ist. Zur Aequivalenz ist nothwendig und hinreichend, dass \textit{eine} Auflösung: $x_1 = \varphi_1,\allowbreak{} \allowbreak{}\cdots x_q = \varphi_q$ des ersten Gleichungensystems das zweite identisch befriedigt; ist diese Bedingung erfüllt, so befriedigt überhaupt jede Auflösung eines jeden der beiden Systeme auch das andere identisch; man kann daher von zwei äquivalenten Gleichungensystemen das eine durch das andere ersetzen.

Genügt ein vorgelegtes Gleichungensystem:
\begin{equation}
\Phi_1(x_1 \cdots x_n) = 0, \cdots \Phi_q(x_1 \cdots x_n) = 0 \tag{1}
\end{equation}
in den $n$ Veränderlichen $x_1 \cdots x_n$ der Forderung, dass nicht alle $q$-reihigen Determinanten der zugehörigen Matrix \hyperlink{lie-tg-II-de-Kap-2-Eq-2}{(2)} vermöge desselben verschwinden sollen, so ist auch das \textit{erweiterte} Gleichungensystem:
\hypertarget{lie-tg-II-de-Kap-2-Eq-3}{}
\begin{equation}
\left\{
\begin{gathered}
\Phi_1(x_1 \cdots x_n) = 0, \cdots \Phi_q(x_1 \cdots x_n) = 0 \\
\sum_{1}^{n}{}^{i} \frac{\partial \Phi_1}{\partial x_i} dx_i = 0, \cdots \sum_{1}^{n}{}^{i} \frac{\partial \Phi_q}{\partial x_i} dx_i = 0
\end{gathered}
\right. \tag{3}
\end{equation}
in den $2n$ Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} dx_1 \allowbreak{}\cdots dx_n$ so beschaffen, dass vermöge desselben nicht alle $2q$-reihigen Determinanten der zugehörigen
\Folio{37}{Kapitel 2}{lie-II-contents}{\PrintNumber{37}{37}}Matrix verschwinden; unter diesen $2q$-reihigen Determinanten befinden sich ja die Quadrate der $q$-reihigen Determinanten der Matrix \hyperlink{lie-tg-II-de-Kap-2-Eq-2}{(2)}.

\textit{Sind die beiden Gleichungensysteme: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$} und \textit{$\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_q = 0$ in den Veränderlichen $x_1 \cdots x_n$ äquivalent, so sind auch die erweiterten Gleichungensysteme:}
\begin{equation}
\Phi_1 = 0, \cdots \Phi_q = 0, \sum_{1}^{n}{}^{i} \frac{\partial \Phi_1}{\partial x_i} dx_i = 0, \cdots \sum_{1}^{n}{}^{i} \frac{\partial \Phi_q}{\partial x_i} dx_i = 0 \tag{3}
\end{equation}
\textit{und:}
\hypertarget{lie-tg-II-de-Kap-2-Eq-3p}{}
\begin{equation}
\Psi_1 = 0, \cdots \Psi_q = 0, \sum_{1}^{n}{}^{i} \frac{\partial \Psi_1}{\partial x_i} dx_i = 0, \cdots \sum_{1}^{n}{}^{i} \frac{\partial \Psi_q}{\partial x_i} dx_i = 0 \tag{3$'$}
\end{equation}
\textit{in den $2n$ Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} dx_1 \allowbreak{}\cdots dx_n$ mit einander äquivalent;} mit andern Worten: \textit{unter der gemachten Voraussetzung befriedigt jedes Werthsystem: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} dx_1 \allowbreak{}\cdots dx_n$, welches \textup{\hyperlink{lie-tg-II-de-Kap-2-Eq-3}{(3)}} erfüllt auch \textup{\hyperlink{lie-tg-II-de-Kap-2-Eq-3p}{(3')}} und umgekehrt.}

Wird daher das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-2-Eq-3}{(3)} nach Ausführung der Substitution:
\hypertarget{lie-tg-II-de-Kap-2-Eq-4}{}
\begin{equation}
dx_1 = \xi_1(x_1 \cdots x_n) \cdot dt, \cdots dx_n = \xi_n(x_1 \cdots x_n) \cdot dt \tag{4}
\end{equation}
von allen Werthsystemen $x_1 \cdots x_n$ befriedigt, welche die Gleichungen: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$ erfüllen, so wird das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-2-Eq-3p}{(3')} seinerseits nach Ausführung der Substitution \hyperlink{lie-tg-II-de-Kap-2-Eq-4}{(4)} von allen Werthsystemen $x_1 \cdots x_n$ befriedigt, welche $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_q = 0$ erfüllen. Das können wir auch so ausdrücken:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{2}{1} \textit{Sind die beiden $q$-gliedrigen Gleichungensysteme: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$ und: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_q = 0$ in den Veränderlichen $x_1 \cdots x_n$ mit einander äquivalent und bestehen die $q$ Gleichungen:}
\[
\sum_{1}^{n}{}^{i} \xi_i(x_1 \cdots x_n) \frac{\partial \Phi_\varkappa}{\partial x_i} = 0 \range{\varkappa = 1 \cdots q}
\]
\textit{sämmtlich vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$, so bestehen auch die $q$ Gleichungen:}
\[
\sum_{1}^{n}{}^{i} \xi_i(x_1 \cdots x_n) \frac{\partial \Psi_\varkappa}{\partial x_i} = 0 \range{\varkappa = 1 \cdots q}
\]
\textit{sämmtlich vermöge: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_q = 0$.}

Von diesem selbstverständlichen Satze werden wir im Folgenden wichtige Anwendungen machen, doch wollen wir zu grösserer Bequemlichkeit den Satz noch in eine andere Form kleiden. Dazu gelangen wir durch Einführung des \textit{Ausdrucks}: „\textit{infinitesimale Transformation}“.

Wir sagen (ebenso wie im ersten Abschnitt S. 53 ff.), dass $n$ Gleichungen von der Form:
\[
dx_1 = \xi_1(x_1 \cdots x_n) \cdot dt, \cdots dx_n = \xi_n(x_1 \cdots x_n) \cdot dt,
\]
\Folio{38}{Kapitel 2}{lie-II-contents}{\PrintNumber{38}{38}}\textit{in denen $dt$ irgend eine unendlich kleine Grösse bezeichnet, eine \gesperrt{infinitesimale Transformation} der Veränderlichen $x_1 \cdots x_n$ bestimmen.}

Wir machen dabei ausdrücklich darauf aufmerksam, dass wir in dieser ersten Abtheilung des vorliegenden Abschnitts den \textit{Ausdruck} „infinitesimale Transformation“ \textit{nur zur Abkürzung der Sprache} benutzen. Der Zusammenhang des \textit{Begriffes} „infinitesimale Transformation“ mit dem im ersten Abschnitte eingeführten Begriffe der eingliedrigen Gruppe wird erst in der dritten Abtheilung dieses Abschnitts als bekannt vorausgesetzt.

Ferner sagen wir (in Uebereinstimmung mit dem ersten Abschnitt): \textit{Das $q$-gliedrige Gleichungensystem:}
\[
\Omega_1(x_1 \cdots x_n) = 0, \cdots \Omega_q(x_1 \cdots x_n) = 0
\]
\textit{\gesperrt{gestattet} die infinitesimale Transformation:}
\[
dx_1 = \xi_1(x_1 \cdots x_n) \mathbin{.} dt, \cdots dx_n = \xi_n(x_1 \cdots x_n) \mathbin{.} dt,
\]
\textit{wenn es so beschaffen ist, dass die $q$ Gleichungen}
\[
\xi_1(x_1 \cdot\cdot x_n) \frac{\partial \Omega_\varkappa}{\partial x_1} + \cdots + \xi_n(x_1 \cdots x_n) \frac{\partial \Omega_\varkappa}{\partial x_n} = 0 \range{\varkappa = 1 \cdots q}
\]
\textit{sämmtlich vermöge: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ bestehen.} Für gestatten brauchen wir auch wohl das Wort: \textit{zulassen}.

Bei Benutzung dieser Ausdrucksweisen lässt sich der oben angegebene Satz folgendermassen aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{2}{2} \textit{Gestattet ein $q$-gliedriges Gleichungensystem: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ in den Veränderlichen $x_1 \cdots x_n$ die infinitesimale Transformation:}
\[
dx_1 = \xi_1(x_1 \cdots x_n) \mathbin{.} dt, \cdots dx_n = \xi_n(x_1 \cdots x_n) \mathbin{.} dt,
\]
\textit{so gestattet auch jedes äquivalente Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$ diese infinitesimale Transformation.}

In vielen Fällen wäre es umständlich, die $n$ Gleichungen:
\begin{equation}
dx_1 = \xi_1(x_1 \cdots x_n) \mathbin{.} dt, \cdots dx_n = \xi_n(x_1 \cdots x_n) \mathbin{.} dt, \tag{4}
\end{equation}
durch welche eine infinitesimale Transformation bestimmt ist, wirklich hinzuschreiben. Diese Unbequemlichkeit vermeiden wir wie in Abschnitt I. dadurch, dass wir für die infinitesimale Transformation \hyperlink{lie-tg-II-de-Kap-2-Eq-4}{(4)} ein Symbol einführen.

Verstehen wir nämlich unter $f$ eine willkürliche Function von $x_1 \cdots x_n$, so können wir aus dem Ausdruck:
\[
\xi_1(x_1 \cdots x_n) \frac{\partial f}{\partial x_1} + \cdots + \xi_n(x_1 \cdots x_n) \frac{\partial f}{\partial x_n} = Xf
\]
die $n$ Functionen $\xi_1 \cdots \xi_n$ ohne Weiteres ablesen, so dass der eine
\Folio{39}{Kapitel 2}{lie-II-contents}{\PrintNumber{39}{39}}Ausdruck $Xf$ die $n$ Gleichungen \hyperlink{lie-tg-II-de-Kap-2-Eq-4}{(4)} vollständig bestimmt und in Folge dessen auch vollständig ersetzt. Deshalb führen wir wie in Abschnitt I. den Ausdruck $Xf$ als Symbol für die infinitesimale Transformation \hyperlink{lie-tg-II-de-Kap-2-Eq-4}{(4)} ein und reden geradezu von der infinitesimalen Transformation: $Xf$.

Jetzt können wir sagen: \textit{Das $q$-gliedrige Gleichungensystem: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ gestattet die infinitesimale Transformation $Xf$, wenn die $q$ Ausdrücke: $X\Omega_1,\allowbreak{} \allowbreak{}\cdots X\Omega_q$ vermöge: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ verschwinden.}

Wir wollen zur Erläuterung des eben Gesagten den Fall $n = 3$ etwas näher betrachten.

Deuten wir $x_1, x_2, x_3$ als rechtwinklige Coordinaten eines dreifach ausgedehnten Raumes, so \textit{ordnet die infinitesimale Transformation:}
\hypertarget{lie-tg-II-de-Kap-2-Eq-5}{}
\begin{equation}
dx_i = \xi_i(x_1, x_2, x_3) \cdot dt \range{i = 1, 2, 3} \tag{5}
\end{equation}
\textit{jedem Punkte $x_1, x_2, x_3$, für welchen $\xi_1, \xi_2, \xi_3$ nicht sämmtlich verschwinden, eine ganz bestimmte Richtung: $dx_1 : dx_2 : dx_3$ zu.}

\textit{Gestattet nun die Gleichung: $\Omega(x_1,\allowbreak{} x_2,\allowbreak{} x_3) = 0$ die infinitesimale Transformation \textup{\hyperlink{lie-tg-II-de-Kap-2-Eq-5}{(5)}}, so verschwinden entweder $\xi_1, \xi_2, \xi_3$ sämmtlich für alle Punkte der Fläche: $\Omega(x_1,\allowbreak{} x_2,\allowbreak{} x_3) = 0$ oder diese Fläche wird in jedem ihrer Punkte von der Richtung: $dx_1 : dx_2 : dx_3$ berührt, welche die infinitesimale Transformation \textup{\hyperlink{lie-tg-II-de-Kap-2-Eq-5}{(5)}} dem betreffenden Punkte zuordnet. In dieser geometrischen Deutung des Umstandes, dass die Gleichung: $\Omega = 0$ die infinitesimale Transformation \textup{\hyperlink{lie-tg-II-de-Kap-2-Eq-5}{(5)}} gestattet, liegt zugleich der obige Satz, dass auch jede mit $\Omega = 0$ äquivalente Gleichung die infinitesimale Transformation \textup{\hyperlink{lie-tg-II-de-Kap-2-Eq-5}{(5)}} zulässt.}

Gestattet ein zweigliedriges Gleichungensystem:
\[
\Omega_1(x_1, x_2, x_3) = 0, \qquad \Omega_2(x_1, x_2, x_3) = 0
\]
die infinitesimale Transformation \hyperlink{lie-tg-II-de-Kap-2-Eq-5}{(5)}, so verschwinden entweder $\xi_1, \xi_2, \xi_3$ für alle Punkte der Curve: $\Omega_1 = 0,\allowbreak{} \Omega_2 = 0$ oder die Richtungen: $dx_1 : dx_2 : dx_3$, welche die infinitesimale Transformation \hyperlink{lie-tg-II-de-Kap-2-Eq-5}{(5)} den Punkten der Curve: $\Omega_1 = 0,\allowbreak{} \Omega_2 = 0$ zuordnen,
fallen\Sic{2-R1.11} stets mit den zugehörigen Tangenten der Curve zusammen.

Gestattet endlich ein dreigliedriges Gleichungensystem:
\[
x_1 = a_1, \qquad x_2 = a_2, \qquad x_3 = a_3
\]
die infinitesimale Transformation \hyperlink{lie-tg-II-de-Kap-2-Eq-5}{(5)}, so verschwinden $\xi_1, \xi_2, \xi_3$ für den Punkt: $x_1 = a_1,\allowbreak{} x_2 = a_2,\allowbreak{} x_3 = a_3$ sämmtlich.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{11}

Eine Gleichung von der Form:
\hypertarget{lie-tg-II-de-Kap-2-Eq-6}{}
\begin{equation}
\alpha_1(x_1 \cdots x_n) dx_1 + \cdots + \alpha_n(x_1 \cdots x_n) dx_n = 0 \tag{6}
\end{equation}
\Folio{40}{Kapitel 2}{lie-II-contents}{\PrintNumber{40}{40}}nennen wir eine \textit{Pfaffsche \gesperrt{Gleichung}}, ihre linke Seite bezeichnen wir als einen \textit{Pfaffschen \gesperrt{Ausdruck}}.

Führt man in die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-6}{(6)} vermöge einer Transformation:
\[
x_i' = f_i(x_1 \cdots x_n) \range{i = 1 \cdots n}.
\]
an Stelle der $x$ die neuen Veränderlichen $x'$ ein, so erhält man in den $x'$ eine neue Pfaffsche Gleichung:
\[
\bar{\alpha}_1(x_1' \cdots x_n') dx_1' + \cdots + \bar{\alpha}_n(x_1' \cdots x_n') dx_n' = 0.
\]
Es kann vorkommen, dass diese Gleichung dieselbe Form besitzt wie die ursprüngliche, indem sie sich von der Gleichung:
\[
\alpha_1(x_1' \cdots x_n') dx_1' + \cdots + \alpha_n(x_1' \cdots x_n') dx_n' = 0
\]
nur durch einen Faktor unterscheidet, der eine Function von $x_1' \cdots x_n'$ ist. In diesem Falle sagen wir, dass die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-6}{(6)} bei der betreffenden Transformation \textit{invariant bleibt}, dass sie diese Transformation \textit{gestattet} oder \textit{zulässt}.

Nothwendige und hinreichende Bedingung für die Invarianz der Pfaffschen \textit{Gleichung} \hyperlink{lie-tg-II-de-Kap-2-Eq-6}{(6)} bei der Transformation:
\[
x_1' = f_1, \cdots x_n' = f_n
\]
ist daher, dass eine Gleichung von der Form:
\[
\sum_{1}^{n}{}^{i} \alpha_i(x_1' \cdots x_n') dx_i' = \varrho \sum_{1}^{n}{}^{i} \alpha_i(x_1 \cdots x_n) dx_i
\]
identisch besteht, in welcher $\varrho$ eine Function von $x_1 \cdots x_n$ bezeichnet. Soll insbesondere der Pfaffsche \textit{Ausdruck}: $\Sigma \alpha_i dx_i$ invariant bleiben, so muss die Function $\varrho$ den speciellen Werth $1$ haben.

Wird die Pfaffsche Gleichung:
\begin{equation}
\alpha_1(x_1 \cdots x_n) dx_1 + \cdots + \alpha_n(x_1 \cdots x_n) dx_n = 0 \tag{6}
\end{equation}
von allen Werthsystemen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} dx_1 \allowbreak{}\cdots dx_n$ befriedigt, welche sowohl dem Gleichungensystem:
\hypertarget{lie-tg-II-de-Kap-2-Eq-7}{}
\begin{equation}
\Phi_1(x_1 \cdots x_n) = 0, \cdots \Phi_q(x_1 \cdots x_n) = 0 \tag{7}
\end{equation}
genügen als auch dem daraus durch Differentiation entstandenen:
\hypertarget{lie-tg-II-de-Kap-2-Eq-7p}{}
\begin{equation}
\sum_{1}^{n}{}^{i} \frac{\partial \Phi_1}{\partial x_i} dx_i = 0, \cdots \sum_{1}^{n}{}^{i} \frac{\partial \Phi_q}{\partial x_i} dx_i = 0, \tag{7$'$}
\end{equation}
besteht also mit andern Worten die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-6}{(6)} vermöge der vereinigten Gleichungen \hyperlink{lie-tg-II-de-Kap-2-Eq-7}{(7)} und \hyperlink{lie-tg-II-de-Kap-2-Eq-7p}{(7')}, so sagen wir, \textit{dass das Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$ die Pfaffsche Gleichung} \hyperlink{lie-tg-II-de-Kap-2-Eq-6}{(6)} \textit{\gesperrt{erfüllt}} oder auch dass es dieselbe \textit{\gesperrt{befriedigt}}, dass es \textit{\gesperrt{ihr genügt}}.

\Folio{41}{Kapitel 2}{lie-II-contents}{\PrintNumber{41}{41}}
In dieser Definition liegt, dass auch jedes mit \hyperlink{lie-tg-II-de-Kap-2-Eq-7}{(7)} äquivalente Gleichungensystem die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-6}{(6)} erfüllt, sobald das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-2-Eq-7}{(7)} dies thut. Ist daher:
\[
x_1 - \varphi_1(x_{q+1} \cdots x_n) = 0, \cdots x_q - \varphi_q(x_{q+1} \cdots x_n) = 0
\]
irgend eine aufgelöste Form von \hyperlink{lie-tg-II-de-Kap-2-Eq-7}{(7)}, so wird \hyperlink{lie-tg-II-de-Kap-2-Eq-7}{(7)} der Pfaffschen Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-6}{(6)} dann und nur dann genügen, wenn der Ausdruck:
\[
\alpha_1(x_1 \cdots x_n) dx_1 + \cdots + \alpha_n(x_1 \cdots x_n) dx_n
\]
bei der Substitution:
\[
x_1 = \varphi_1, \cdots x_q = \varphi_q, \quad dx_1 = \sum_{q+1}^{n}{}^{\varkappa} \frac{\partial \varphi_1}{\partial x_\varkappa} dx_\varkappa, \cdots dx_q = \sum_{q+1}^{n}{}^{\varkappa} \frac{\partial \varphi_q}{\partial x_\varkappa} dx_\varkappa
\]
für alle Werthe von $x_{q+1} \cdots x_n$, $dx_{q+1} \cdots dx_n$ identisch verschwindet.

Ferner überzeugt man sich leicht, dass der folgende Satz gilt:

\textit{Führt man in ein Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$, welches die Pfaffsche Gleichung: $\alpha_1 dx_1 + \cdots + \alpha_n dx_n = 0$ erfüllt, an Stelle von $x_1 \cdots x_n$ neue Veränderliche $x_1' \cdots x_n'$ ein, so befriedigt das entstehende Gleichungensystem in $x_1' \cdots x_n'$ diejenige Pfaffsche Gleichung, welche aus: $\alpha_1 dx_1 + \cdots + \alpha_n dx_n = 0$ durch Einführung der neuen Veränderlichen erhalten wird.}

Erfüllt das Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$ die Pfaffsche Gleichung: $\alpha_1 dx_1 + \cdots + \alpha_n dx_n = 0$, so gehören zu jedem Werthsystem $x_1 \cdots x_n$, welches $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$ befriedigt, $q$ solche Zahlen $\lambda_1 \allowbreak{}\cdots \lambda_q$, dass für das betreffende Werthsystem $x_1 \cdots x_n$ die Gleichung:
\[
\sum_{1}^{n}{}^{i} \alpha_i(x) dx_i = \lambda_1 \sum_{1}^{n}{}^{i} \frac{\partial \Phi_1}{\partial x_i} dx_i + \cdots + \lambda_q \sum_{1}^{n}{}^{i} \frac{\partial \Phi_q}{\partial x_i} dx_i
\]
erfüllt ist, welche Werthe man auch den $dx_1 \cdots dx_n$ ertheilen mag. Die eben geschriebene Gleichung zerfällt offenbar in die folgenden $n$:
\[
\alpha_i(x) = \lambda_1 \frac{\partial \Phi_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Phi_q}{\partial x_i} \range{i = 1 \cdots n};
\]
eliminirt man aus diesen die $q$ Grössen $\lambda_1 \allowbreak{}\cdots \lambda_q$, so erhält man lauter Gleichungen, die für alle Werthsysteme $x_1 \cdots x_n$ erfüllt sind, welche: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$ befriedigen, also lauter Gleichungen, die aus dem Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_q = 0$ folgen.

Die $n + s$ Veränderlichen: $x_1 \cdots x_n$, $y_1 \cdots y_s$ seien durch $m + q$ unabhängige Relationen verknüpft, welche nach gerade $m$ von den $y$ auflösbar sind und welche daher gerade $q$ unabhängige Relationen
\Folio{42}{Kapitel 2}{lie-II-contents}{\PrintNumber{42}{42}}zwischen den $x$ allein liefern, so dass die betreffenden $m + q$ Relationen auf die Form gebracht werden können:
\hypertarget{lie-tg-II-de-Kap-2-Eq-8}{}
\begin{equation}\tag{8}
\left\{\begin{gathered}
y_1 - \omega_1(y_{m+1} \cdots y_s, x_1 \cdots x_n) = 0, \cdots y_m - \omega_m(y_{m+1} \cdots y_s, x_1 \cdots x_n) = 0 \\
\Omega_1(x_1 \cdots x_n) = 0, \cdots \Omega_q(x_1 \cdots x_n) = 0.
\end{gathered}\right.
\end{equation}

Unter diesen Voraussetzungen sind auch die $n + s$ Differentiale: $dx_1 \cdots dx_n$, $dy_1 \cdots dy_s$ gerade durch $m + q$ unabhängige Relationen verknüpft, welche sich in der folgenden Form darstellen lassen:
\hypertarget{lie-tg-II-de-Kap-2-Eq-8p}{}
\begin{equation}\tag{8$'$}
\left\{\begin{gathered}
dy_1 - d\omega_1 = 0, \cdots dy_m - d\omega_m = 0 \\
\sum_{1}^{n}{}^{i} \frac{\partial \Omega_1}{\partial x_i} dx_i = 0, \cdots \sum_{1}^{n}{}^{i} \frac{\partial \Omega_q}{\partial x_i} dx_i = 0,
\end{gathered}\right.
\end{equation}
also aufgelöst nach $m$ von den $dy$, während $q$ unabhängige unter ihnen von den $dy$ frei sind und nur die $dx$ enthalten.

Erfüllt nun das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-2-Eq-8}{(8)} irgend eine von den $dy$ freie Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-2-Eq-9}{}
\begin{equation}\tag{9}
\alpha_1(x_1 \cdots x_n, y_1 \cdots y_s) dx_1 + \cdots + \alpha_n(x_1 \cdots x_n, y_1 \cdots y_s) dx_n = 0,
\end{equation}
so besteht nach dem Früheren die Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-9}{(9)} vermöge der vereinigten Gleichungen \hyperlink{lie-tg-II-de-Kap-2-Eq-8}{(8)} und \hyperlink{lie-tg-II-de-Kap-2-Eq-8p}{(8')}. In unserem Falle muss aber \hyperlink{lie-tg-II-de-Kap-2-Eq-9}{(9)} augenscheinlich schon vermöge der vereinigten Gleichungen \hyperlink{lie-tg-II-de-Kap-2-Eq-8}{(8)} und
\hypertarget{lie-tg-II-de-Kap-2-Eq-8pp}{}
\begin{equation}\tag{8$''$}
\sum_{1}^{n}{}^{i} \frac{\partial \Omega_1}{\partial x_i} dx_i = 0, \cdots \sum_{1}^{n}{}^{i} \frac{\partial \Omega_q}{\partial x_i} dx_i = 0
\end{equation}
bestehen. Folglich müssen zu jedem Werthsysteme $x_1 \cdots x_n$, $y_1 \cdots y_s$, welches das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-2-Eq-8}{(8)} befriedigt, $q$ solche Zahlen $\lambda_1 \allowbreak{}\cdots \lambda_q$ gehören, dass die Gleichung
\[
\sum_{1}^{n}{}^{i} \alpha_i(x, y) dx_i = \lambda_1 \sum_{1}^{n}{}^{i} \frac{\partial \Omega_1}{\partial x_i} dx_i + \cdots + \lambda_q \sum_{1}^{n}{}^{i} \frac{\partial \Omega_q}{\partial x_i} dx_i
\]
für das betreffende Werthsystem erfüllt ist, welche Werthe man auch den $dx$ ertheilen mag.

Die letzte Gleichung zerfällt offenbar in die $n$ folgenden:
\[
\alpha_i(x, y) = \lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i} \range{i = 1 \cdots n}.
\]
\textit{Eliminirt man aus diesen die Grössen $\lambda_1 \allowbreak{}\cdots \lambda_q$, so muss man lauter Gleichungen erhalten, die für alle Werthsysteme $x_1 \cdots x_n$, $y_1 \cdots y_s$ befriedigt sind, welche \hyperlink{lie-tg-II-de-Kap-2-Eq-8}{(8)} genügen, also lauter Gleichungen, die eine Folge des Gleichungensystems \hyperlink{lie-tg-II-de-Kap-2-Eq-8}{(8)} sind.}

Es ist nun leicht zu erkennen, dass \textit{jedes Gleichungensystem in den Veränderlichen $x_1 \cdots x_n$, $y_1 \cdots y_s$, welches die Pfaffsche Gleichung:}
\Folio{43}{Kapitel 2}{lie-II-contents}{\PrintNumber{43}{43}}
\begin{equation}\tag{9}
\alpha_1(x_1 \cdots x_n, y_1 \cdots y_s) dx_1 + \cdots + \alpha_n(x_1 \cdots x_n, y_1 \cdots y_s) dx_n = 0
\end{equation}
\textit{befriedigt, entweder die $n$ Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-2-Eq-10}{}
\begin{equation}\tag{10}
\alpha_1(x, y) = 0, \cdots \alpha_n(x, y) = 0
\end{equation}
\textit{umfasst oder eine Relation zwischen $x_1 \cdots x_n$ allein liefert.} Ergiebt nämlich das betreffende Gleichungensystem keine Relation zwischen $x_1 \cdots x_n$ allein, so sind auch die Differentiale: $dx_1 \cdots dx_n$ unter einander durch keine Relation verknüpft; das Gleichungensystem kann daher die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-9}{(9)} nur dann befriedigen, wenn die $n$ Functionen: $\alpha_1(x,\allowbreak{} y) \allowbreak{}\cdots \alpha_n(x,\allowbreak{} y)$ vermöge desselben verschwinden. Das kann natürlich nur dann eintreten, wenn es überhaupt Werthsysteme $x, y$ giebt, welche alle $n$ Functionen $\alpha$ zum Verschwinden bringen.

Fügt man zu den Gleichungen \hyperlink{lie-tg-II-de-Kap-2-Eq-10}{(10)} beliebige weitere Gleichungen: $W_1(x, y) = 0$, $W_2(x,\allowbreak{} y) = 0,\allowbreak{} \cdots$ hinzu, die unter einander und mit den Gleichungen \hyperlink{lie-tg-II-de-Kap-2-Eq-10}{(10)} verträglich sind, so erhält man immer ein Gleichungensystem:
\[
\alpha_1 = 0, \cdots \alpha_n = 0, \quad W_1 = 0, \quad W_2 = 0, \cdots,
\]
welches die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-9}{(9)} erfüllt.

\textit{Wählt man andrerseits $q$ ganz beliebige unabhängige Gleichungen zwischen den $x$:}
\hypertarget{lie-tg-II-de-Kap-2-Eq-11}{}
\begin{equation}\tag{11}
\Omega_1(x_1 \cdots x_n) = 0, \cdots \Omega_q(x_1 \cdots x_n) = 0
\end{equation}
\textit{und fügt man zu diesen die aus}
\hypertarget{lie-tg-II-de-Kap-2-Eq-12}{}
\begin{equation}\tag{12}
\alpha_i(x, y) = \lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i} \range{i = 1 \cdots n}
\end{equation}
\textit{durch Fortschaffung der $\lambda$ entstehenden unabhängigen Gleichungen:}
\[
U_1(x, y) = 0, \cdots U_l(x, y) = 0,
\]
\textit{so bekommt man jedesmal, wenn die Gleichungen \hyperlink{lie-tg-II-de-Kap-2-Eq-11}{(11)} und \hyperlink{lie-tg-II-de-Kap-2-Eq-12}{(12)} mit einander verträglich sind, ein Gleichungensystem}
\hypertarget{lie-tg-II-de-Kap-2-Eq-13}{}
\begin{equation}\tag{13}
\Omega_1 = 0, \cdots \Omega_q = 0, \quad U_1 = 0, \cdots U_l = 0,
\end{equation}
\textit{welches die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-9}{(9)} erfüllt.} Zu bemerken ist dabei, dass das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-2-Eq-13}{(13)} keineswegs immer $n$ unabhängige Gleichungen enthält, und dass andererseits die Gleichungen: $U_1 = 0,\allowbreak{} \allowbreak{}\cdots U_l = 0$ sehr gut neue Relationen zwischen den $x$ allein nach sich ziehen können.

Fügt man endlich zu den Gleichungen \hyperlink{lie-tg-II-de-Kap-2-Eq-13}{(11)}\Sic{2-K011}
beliebig viele weitere Gleichungen: $V_1(x, y) = 0$, $V_2(x,\allowbreak{} y) = 0,\allowbreak{} \cdots$ hinzu, die unter einander und mit \hyperlink{lie-tg-II-de-Kap-2-Eq-13}{(13)} verträglich sind, so erfüllt das entstehende Gleichungensystem:
\Folio{44}{Kapitel 3}{lie-II-contents}{\PrintNumber{44}{44}}\[
\Omega_1 = 0, \cdots \Omega_q = 0, \quad U_1 = 0, \cdots U_l = 0, \quad V_1 = 0, \quad V_2 = 0, \cdots
\]
wiederum die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-9}{(9)}.

Es wäre leicht nachzuweisen, dass auf dem angegebenen Wege \textit{alle} Gleichungensysteme erhalten werden, welche die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-2-Eq-9}{(9)} erfüllen. Jedoch ist wohl zu beachten, dass es im Allgemeinen nicht möglich ist, ohne Integration alle \textit{kleinsten} Gleichungensysteme dieser Art auszuscheiden. Wendet man z. B. das geschilderte Verfahren auf die allgemeine Pfaffsche Gleichung:
\[
X_1(x_1 \cdots x_n) dx_1 + \cdots + X_n(x_1 \cdots x_n) dx_n = 0
\]
an, so haben die Gleichungensysteme, welche man findet, im Allgemeinen die triviale Form:
\[
x_1 = \mathrm{Const.}, \cdots x_n = \mathrm{Const.}
\]

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{3}{Die Berührungstransformationen des gewöhnlichen Raumes.}{Kapitel 3. Die Berührungstransformationen des gewöhnlichen Raumes.}

Um zu den Berührungstransformationen des gewöhnlichen Raumes zu gelangen, verfahren wir ganz ähnlich wie in \mbox{\hyperlink{lie-tg-II-de-Kap-1}{Kapitel~1}}, bei den Berührungstransformationen der Ebene.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{12}

In der Transformation:
\hypertarget{lie-tg-II-de-Kap-3-Eq-1}{}
\begin{equation}\tag{1}
x_1 = X(x, y, z), \quad y_1 = Y(x, y, z), \quad z_1 = Z(x, y, z)
\end{equation}
deuten wir die Grössen $x, y, z$ als rechtwinklige Coordinaten eines Punktes des dreifach ausgedehnten Raumes, die Grössen $x_1, y_1, z_1$ als rechtwinklige Coordinaten eines zweiten Punktes, und zwar benutzen wir beide Male dasselbe Coordinatensystem.

Für diese Auffassung erscheint die Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} als eine Operation, welche jedem Punkte des Raumes eine neue Lage ertheilt: den Punkt mit den Coordinaten $x, y, z$ führt sie in den Punkt über, welcher die Coordinaten $x_1, y_1, z_1$ besitzt.

Die Punkte einer Fläche: $z - \varphi(x,\allowbreak{} y) = 0$ gehen bei der Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} in Punkte über, welche ihrerseits eine Fläche bilden; wir können daher sagen, dass unsere Transformation jede Fläche: $z - \varphi(x,\allowbreak{} y) = 0$ in eine neue Fläche überführt. Die Gleichung dieser neuen Fläche ergiebt sich, wenn man $x, y, z$ mit Hülfe von \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} aus: $z - \varphi(x,\allowbreak{} y) = 0$ fortschafft; sie kann offenbar im Allgemeinen --- auf diesen Fall beschränken wir uns hier --- die analoge Form:
\[
z_1 - \varphi_1(x_1, y_1) = 0
\]
erhalten.

\Folio{45}{Kapitel 3}{lie-II-contents}{\PrintNumber{45}{45}}
Zu jedem Punkte $x, y, z$ der Fläche: $z - \varphi(x,\allowbreak{} y) = 0$ gehören gewisse Werthe der partiellen Differentialquotienten:
\[
\frac{\partial z}{\partial x} = p, \quad \frac{\partial z}{\partial y} = q;
\]
zu dem entsprechenden Punkte: $x_1 = X$, $y_1 = Y$, $z_1 = Z$ der transformirten Fläche: $z_1 - \varphi_1(x_1,\allowbreak{} y_1) = 0$ gehören ebenso gewisse Werthe der Differentialquotienten:
\[
\frac{\partial z_1}{\partial x_1} = p_1, \quad \frac{\partial z_1}{\partial y_1} = q_1.
\]
Wir werden den analytischen Zusammenhang zwischen den Grössen $p_1, q_1$ und $p, q$ entwickeln.

Verstehen wir unter $x + dx$, $y + dy$, $z + dz$ einen beliebigen, dem Punkte $x, y, z$ unendlich benachbarten Punkt der Fläche: $z - \varphi = 0$, so gilt die Gleichung: $dz - pdx - qdy = 0$, und für den entsprechenden Punkt: $x_1 + dx_1$, $y_1 + dy_1$, $z_1 + dz_1$ der Fläche: $z_1 - \varphi_1 = 0$ haben wir ebenso: $dz_1 - p_1 dx_1 - q_1 dy_1 = 0$. Drücken wir hierin $x_1, y_1, z_1$ vermöge \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} durch $x, y, z$ aus, so ergiebt sich:
\[
dZ - p_1 dX - q_1 dY = 0
\]
oder ausführlicher:
\begin{gather*}
\left(\frac{\partial Z}{\partial x} - p_1 \frac{\partial X}{\partial x} - q_1 \frac{\partial Y}{\partial x}\right) dx + \left(\frac{\partial Z}{\partial y} - p_1 \frac{\partial X}{\partial y} - q_1 \frac{\partial Y}{\partial y}\right) dy + \\
+ \left(\frac{\partial Z}{\partial z} - p_1 \frac{\partial X}{\partial z} - q_1 \frac{\partial Y}{\partial z}\right) dz = 0.
\end{gather*}
Nun aber sollte $x + dx$, $y + dy$, $z + dz$ ein beliebiger dem Punkte $x, y, z$ unendlich benachbarter Punkt der Fläche: $z - \varphi = 0$ sein; es sind also $dx, dy, dz$ nur der Bedingung: $dz - pdx - qdy = 0$ unterworfen, sonst aber vollständig willkürlich. Folglich muss die eben gefundene Relation zwischen $dx, dy, dz$ die Form: $dz - pdx - qdy = 0$ erhalten können, dass heisst,
es muss\Sic{2-R1.13} eine Grösse $\varrho$ geben von solcher Beschaffenheit, dass die Gleichung:
\[
dZ - p_1 dX - q_1 dY = \varrho (dz - pdx - qdy)
\]
für alle Werthe von $dx, dy, dz$ besteht.

Vergleichen wir hier die Coefficienten von $dx, dy, dz$ auf beiden Seiten, so erhalten wir:
\hypertarget{lie-tg-II-de-Kap-3-Eq-2}{}
\begin{equation}\tag{2}
\left\{\begin{aligned}
\frac{\partial Z}{\partial z} - p_1 \frac{\partial X}{\partial z} - q_1 \frac{\partial Y}{\partial z} &= \varrho \\
\frac{\partial Z}{\partial x} - p_1 \frac{\partial X}{\partial x} - q_1 \frac{\partial Y}{\partial x} &= -\varrho p \\
\frac{\partial Z}{\partial y} - p_1 \frac{\partial X}{\partial y} - q_1 \frac{\partial Y}{\partial y} &= -\varrho q,
\end{aligned}\right.
\end{equation}
\Folio{46}{Kapitel 3}{lie-II-contents}{\PrintNumber{46}{46}}mithin durch Elimination von $\varrho$:
\hypertarget{lie-tg-II-de-Kap-3-Eq-3}{}
\begin{equation}
\left\{
\begin{aligned}
p_1\left(\frac{\partial X}{\partial x} + p\frac{\partial X}{\partial z}\right) + q_1\left(\frac{\partial Y}{\partial x} + p\frac{\partial Y}{\partial z}\right) &= \frac{\partial Z}{\partial x} + p\frac{\partial Z}{\partial z} \\
p_1\left(\frac{\partial X}{\partial y} + q\frac{\partial X}{\partial z}\right) + q_1\left(\frac{\partial Y}{\partial y} + q\frac{\partial Y}{\partial z}\right) &= \frac{\partial Z}{\partial y} + q\frac{\partial Z}{\partial z}.
\end{aligned}
\right.
\tag{3}
\end{equation}

Hier kann die Determinante:
\[
\begin{vmatrix}
\frac{\partial X}{\partial x} + p\frac{\partial X}{\partial z} & \frac{\partial Y}{\partial x} + p\frac{\partial Y}{\partial z} \\[1ex]
\frac{\partial X}{\partial y} + q\frac{\partial X}{\partial z} & \frac{\partial Y}{\partial y} + q\frac{\partial Y}{\partial z}
\end{vmatrix}
\]
nur für specielle Flächen: $z - \varphi(x,\allowbreak{} y) = 0$ den Werth Null haben; verschwände sie nämlich für jede Fläche: $z - \varphi = 0$, so müsste sie überhaupt für alle Werthe von $x, y, z, p, q$ verschwinden; das aber ist unmöglich, da sonst alle zweireihigen Determinanten der Matrix:
\[
\begin{vmatrix}
\frac{\partial X}{\partial x} & \frac{\partial X}{\partial y} & \frac{\partial X}{\partial z} \\[1ex]
\frac{\partial Y}{\partial x} & \frac{\partial Y}{\partial y} & \frac{\partial Y}{\partial z}
\end{vmatrix}
\]
identisch null wären und also die Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} gar keine Transformation darstellten. Somit bestimmen die Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-3}{(3)} die Grössen $p_1$ und $q_1$ als Functionen von $x, y, z, p$ und $q$:
\[
p_1 = P(x, y, z, p, q), \qquad q_1 = Q(x, y, z, p, q);
\]
zugleich wird wegen \hyperlink{lie-tg-II-de-Kap-3-Eq-2}{(2)} auch $\varrho$ eine Function von $x, y, z, p, q$. Beachten wir jetzt noch, dass die Gleichungen: $p_1 = P$, $q_1 = Q$ nach $p$ und $q$ auflösbar sind --- man erkennt das sofort an den äquivalenten Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-2}{(2)} ---, so sehen wir, dass die fünf Gleichungen:
\hypertarget{lie-tg-II-de-Kap-3-Eq-4}{}
\begin{equation}
\left\{
\begin{gathered}
x_1 = X(x, y, z), \quad y_1 = Y(x, y, z), \quad z_1 = Z(x, y, z) \\
p_1 = P(x, y, z, p, q), \quad q_1 = Q(x, y, z, p, q)
\end{gathered}
\right.
\tag{4}
\end{equation}
zusammengenommen eine Transformation in den fünf Veränderlichen $x, y, z, p, q$ darstellen.

Die Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} transformirt demnach zugleich mit $x, y, z$ auch noch die Grössen $p, q$ und zwar so, wie es die Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} angiebt. Wir sagen deshalb, dass die Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} in den Veränderlichen $x, y, z, p, q$ aus der Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} durch \textit{Erweiterung} entstanden ist, und wir bezeichnen \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} einfach als \textit{die zu} \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} \textit{gehörige \gesperrt{erweiterte} Transformation}.

Ihrer Herleitung zufolge ist \textit{die erweiterte Transformation} \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} \textit{so beschaffen, dass eine Identität von der Form:}
\hypertarget{lie-tg-II-de-Kap-3-Eq-5}{}
\begin{equation}
dZ - PdX - QdY = \varrho(dz - pdx - qdy)
\tag{5}
\end{equation}
\Folio{47}{Kapitel 3}{lie-II-contents}{\PrintNumber{47}{47}}\textit{besteht}, wo $\varrho$ eine ganz bestimmte Function von $x, y, z, p, q$ ist; \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} lässt also die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ invariant. Ausserdem zeigen unsere obigen Entwickelungen, dass bei gegebenen $X, Y, Z$ die Functionen $\varrho, P, Q$ durch die Identität \hyperlink{lie-tg-II-de-Kap-3-Eq-5}{(5)} eindeutig bestimmt sind. Also können wir sagen:

\textit{Die zu} \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} \textit{gehörige erweiterte Transformation} \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} \textit{ist die einzige Transformation von der Form:}
\hypertarget{lie-tg-II-de-Kap-3-Eq-6}{}
\begin{equation}
\left\{
\begin{gathered}
x_1 = X(x, y, z), \quad y_1 = Y(x, y, z), \quad z_1 = Z(x, y, z) \\
p_1 = \Pi(x, y, z, p, q), \quad q_1 = K(x, y, z, p, q)
\end{gathered}
\right.
\tag{6}
\end{equation}
\textit{welche die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ invariant lässt.}

Die zum Punkte $x, y, z$ gehörige Tangentialebene der Fläche: $z - \varphi(x,\allowbreak{} y) = 0$ ist durch die Werthe von $x, y, z, p, q$ bestimmt, welche diesem Punkte entsprechen; ihre Gleichung ist ja:
\hypertarget{lie-tg-II-de-Kap-3-Eq-7}{}
\begin{equation}
\mathfrak{z} - z = p(\mathfrak{x} - x) + q(\mathfrak{y} - y).
\tag{7}
\end{equation}
Die Gleichung der Tangentialebene an die transformirte Fläche: $z_1 - \varphi_1(x_1,\allowbreak{} y_1) = 0$ im Punkte: $x_1 = X$, $y_1 = Y$, $z_1 = Z$ lautet:
\[
\mathfrak{z} - z_1 = p_1(\mathfrak{x} - x_1) + q_1(\mathfrak{y} - y_1),
\]
wo $p_1, q_1$ aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} zu berechnen sind; mithin ist auch sie vollkommen bestimmt, wenn man die Grössen $x, y, z, p, q$ kennt. Hieraus folgt, \textit{dass alle Flächen, welche mit der Fläche: $z - \varphi = 0$ den Punkt $x, y, z$ und in diesem Punkte die Tangentialebene gemein haben, bei der Transformation} \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} \textit{in Flächen übergehen, welche die Fläche: $z_1 - \varphi_1 = 0$ im Punkte: $x_1 = X$, $y_1 = Y$, $z_1 = Z$ berühren. Also führt die Transformation} \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} \textit{solche Flächen, die sich in einem gemeinsamen Punkte berühren, stets in Flächen über, welche sich in einem gemeinsamen Punkte berühren.}

Das Werthsystem $x, y, z$ wird durch einen Punkt des Raumes dargestellt; das Werthsystem $x, y, z, p, q$ ordnet nach dem Vorhergehenden diesem Punkte eine gewisse hindurchgehende Ebene zu, nämlich die folgende:
\begin{equation}
\mathfrak{z} - z = p(\mathfrak{x} - x) + q(\mathfrak{y} - y).
\tag{7}
\end{equation}
Es liegt daher nahe den Punkt $x, y, z$ im Verein mit dieser Ebene durch ihn als das geometrische Bild des Werthsystems: $x, y, z, p, q$ aufzufassen. Die so definirte Figur --- also den \textit{Inbegriff des Punktes $x, y, z$ und der hindurchgehenden Ebene} \hyperlink{lie-tg-II-de-Kap-3-Eq-7}{(7)}
bezeichnen wir als ein \textit{Flächenelement} oder kurz als ein \textit{Element} des Raumes $x, y, z$. Die Grössen $x, y, z, p, q$ betrachten wir als die \textit{Coordinaten} dieses Elements.

Nunmehr erscheint die Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} im Gegensatz zu der
\Folio{48}{Kapitel 3}{lie-II-contents}{\PrintNumber{48}{48}}\textit{Punkt}transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} als eine \textit{Element}transformation. Den Zusammenhang aber, der zwischen beiden Transformationen besteht, können wir folgendermassen kennzeichnen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{1} \textit{Eine jede Punkttransformation:}
\begin{equation}
x_1 = X(x, y, z), \quad y_1 = Y(x, y, z), \quad z_1 = Z(x, y, z)
\tag{1}
\end{equation}
\textit{des Raumes $xyz$ bestimmt zugleich eine Transformation der \gesperrt{Flächenelemente} $x, y, z, p, q$; der analytische Ausdruck dieser Elementtransformation ist die zu} \hyperlink{lie-tg-II-de-Kap-3-Eq-1}{(1)} \textit{gehörige erweiterte Transformation:}
\begin{equation}
\left\{
\begin{gathered}
x_1 = X(x, y, z), \quad y_1 = Y(x, y, z), \quad z_1 = Z(x, y, z) \\
p_1 = P(x, y, z, p, q), \quad q_1 = Q(x, y, z, p, q),
\end{gathered}
\right.
\tag{4}
\end{equation}
\textit{welche dadurch charakterisirt ist, dass sie die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ invariant lässt.}

Die aus Punkttransformationen durch Erweiterung entstandenen Transformationen \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} bilden unter den Elementtransformationen des Raumes eine besondere Klasse, welche offenbar durch die folgenden beiden Eigenschaften definirt ist:

\textit{Erstens} verwandelt jede Transformation der betreffenden Klasse solche Flächenelemente, welche den Punkt gemein haben, stets wieder in Flächenelemente mit gemeinsamem Punkt.

\textit{Zweitens} lassen alle derartigen Transformationen die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ invariant.

Es liegt auf der Hand, dass Elementtransformationen existiren, welche zwar die erste, nicht aber die zweite dieser beiden Eigenschaften besitzen; doch spielen derartige Transformationen im Folgenden keine Rolle. Nicht so selbstverständlich ist es, dass Elementtransformationen vorhanden sind, denen die erste Eigenschaft fehlt, während sie die zweite besitzen. Wir werden jetzt zeigen, dass es solcher Transformationen eine unbegränzte Anzahl giebt, und werden sie alle bestimmen. Dieselben bilden mit den oben definirten Transformationen \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} zusammen eine wichtige Klasse von Elementtransformationen des Raumes, nämlich die Klasse aller Elementtransformationen, welche die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ invariant lassen. Wir wollen alle Transformationen, welche diese Eigenschaft besitzen, kurz als \textit{Berührungstransformationen}\EDNote{fn10}{48}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1870 und 1871; Math. Ann. Bd. V und VIII; Göttinger Nachrichten 1870 und 1872.} des Raumes bezeichnen und stellen daher die folgende Definition auf:

\textit{Die Elementtransformation:}
\Folio{49}{Kapitel 3}{lie-II-contents}{\PrintNumber{49}{49}}
\hypertarget{lie-tg-II-de-Kap-3-Eq-8}{}
\begin{equation}
\left\{
\begin{gathered}
x_1 = X(x, y, z, p, q), \quad y_1 = Y(x, y, z, p, q), \quad z_1 = Z(x, y, z, p, q) \\
p_1 = P(x, y, z, p, q), \quad q_1 = Q(x, y, z, p, q)
\end{gathered}
\right.
\tag{8}
\end{equation}
\textit{des Raumes $x, y, z$ ist dann eine \gesperrt{Berührungstransformation} dieses Raumes, wenn sie die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ invariant lässt.}

Demzufolge ist die Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} \textit{eine Berührungstransformation dann und nur dann, wenn eine Identität von der Form:}
\hypertarget{lie-tg-II-de-Kap-3-Eq-9}{}
\begin{equation}
dZ - PdX - QdY \equiv \varrho(dz - pdx - qdy)
\tag{9}
\end{equation}
\textit{besteht, in welcher $\varrho$ eine gewisse Function von $x, y, z, p, q$ bezeichnet.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{13}

Unsere Aufgabe ist es jetzt, alle Berührungstransformationen des Raumes $x, y, z$ zu bestimmen; dabei müssen wir natürlich insbesondere die Transformationen \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)} wieder finden.

Die Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} sei eine Berührungstransformation, es bestehe also eine Identität von der Form \hyperlink{lie-tg-II-de-Kap-3-Eq-9}{(9)}.

Vor allen Dingen bemerken wir, dass die Function $\varrho$ nicht identisch null sein kann. Wäre sie es nämlich, so zerlegte sich die Identität:
\[
dZ - PdX - QdY \equiv 0
\]
in fünf verschiedene, aus denen folgte, dass alle dreireihigen Determinanten der Matrix:
\[
\begin{vmatrix}
\frac{\partial Z}{\partial x} & \frac{\partial Z}{\partial y} & \frac{\partial Z}{\partial z} & \frac{\partial Z}{\partial p} & \frac{\partial Z}{\partial q} \\[1ex]
\frac{\partial X}{\partial x} & \frac{\partial X}{\partial y} & \frac{\partial X}{\partial z} & \frac{\partial X}{\partial p} & \frac{\partial X}{\partial q} \\[1ex]
\frac{\partial Y}{\partial x} & \frac{\partial Y}{\partial y} & \frac{\partial Y}{\partial z} & \frac{\partial Y}{\partial p} & \frac{\partial Y}{\partial q}
\end{vmatrix}
\]
identisch verschwänden; das aber ist ausgeschlossen, da das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} eine Transformation und mithin nach $x, y, z, p, q$ auflösbar sein soll.

Wir denken uns ferner die vier Grössen $p_1, q_1, p, q$ aus den fünf Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} eliminirt. Da muss sich mindestens eine Relation zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein ergeben; es können aber auch zwei, unter Umständen sogar drei unabhängige Relationen dieser Art hervorgehen, niemals jedoch mehr als drei. Liefern nun die Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} gerade drei unabhängige Relationen zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein, so sind die Functionen $X, Y, Z$ nothwendig von $p$ und $q$ frei; die Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} ist daher nichts anderes als eine erweiterte Punkttransformation des Raumes $x, y, z$ und gehört zu der oben besprochenen
\Folio{50}{Kapitel 3}{lie-II-contents}{\PrintNumber{50}{50}}Klasse der Transformationen \hyperlink{lie-tg-II-de-Kap-3-Eq-4}{(4)}. Folglich muss jede Berührungstransformation \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)}, welche nicht blos eine erweiterte Punkttransformation ist, entweder eine oder zwei Relationen zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ ergeben.

Wir betrachten zunächst den Fall, dass aus \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} blos eine Relation:
\[
\Omega(x, y, z, x_1, y_1, z_1) = 0
\]
zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein folgt.

In diesem Falle sind offenbar auch die sechs Differentiale $dx,\allowbreak{} dy,\allowbreak{} dz,\allowbreak{} dx_1,\allowbreak{} dy_1,\allowbreak{} dz_1$ nur durch eine Relation verknüpft, nämlich durch:
\hypertarget{lie-tg-II-de-Kap-3-Eq-10}{}
\begin{equation}
\frac{\partial \Omega}{\partial x}dx + \frac{\partial \Omega}{\partial y}dy + \frac{\partial \Omega}{\partial z}dz + \frac{\partial \Omega}{\partial x_1}dx_1 + \frac{\partial \Omega}{\partial y_1}dy_1 + \frac{\partial \Omega}{\partial z_1}dz_1 = 0.
\tag{10}
\end{equation}
Andererseits wissen wir aber aus der Identität \hyperlink{lie-tg-II-de-Kap-3-Eq-9}{(9)}, dass zwischen diesen Differentialen die Relation:
\hypertarget{lie-tg-II-de-Kap-3-Eq-11}{}
\begin{equation}
dz_1 - p_1dx_1 - q_1dy_1 - \varrho(dz - pdx - qdy) = 0
\tag{11}
\end{equation}
besteht. Drücken wir daher mit Hülfe von \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} die vier Grössen $p, q, p_1, q_1$ durch $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ aus, was in dem vorliegenden Falle sicher möglich ist, und setzen wir die betreffenden Werthe in \hyperlink{lie-tg-II-de-Kap-3-Eq-11}{(11)} ein, so müssen wir bis auf einen Faktor genau die Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-10}{(10)} erhalten. Wir sehen also, dass vermöge \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} die fünf Gleichungen:
\hypertarget{lie-tg-II-de-Kap-3-Eq-12}{}
\begin{equation}
\frac{\frac{\partial \Omega}{\partial z_1}}{1} = \frac{\frac{\partial \Omega}{\partial x_1}}{-p_1} = \frac{\frac{\partial \Omega}{\partial y_1}}{-q_1} = \frac{\frac{\partial \Omega}{\partial z}}{-\varrho} = \frac{\frac{\partial \Omega}{\partial x}}{\varrho p} = \frac{\frac{\partial \Omega}{\partial y}}{\varrho q}
\tag{12}
\end{equation}
bestehen. Wir erkennen überdies, dass die sechs Differentialquotienten der Function $\Omega$ alle von Null verschieden sein müssen.

Aus \hyperlink{lie-tg-II-de-Kap-3-Eq-12}{(12)} schaffen wir $\varrho$ fort und fügen zu den gewonnenen vier Gleichungen noch $\Omega = 0$ hinzu; so erhalten wir die fünf Gleichungen:
\hypertarget{lie-tg-II-de-Kap-3-Eq-13}{}
\begin{equation}
\left\{
\Omega = 0, \qquad
\begin{aligned}
p_1 &= -\frac{\frac{\partial \Omega}{\partial x_1}}{\frac{\partial \Omega}{\partial z_1}}, & \quad q_1 &= -\frac{\frac{\partial \Omega}{\partial y_1}}{\frac{\partial \Omega}{\partial z_1}} \\[1ex]
p &= -\frac{\frac{\partial \Omega}{\partial x}}{\frac{\partial \Omega}{\partial z}}, & \quad q &= -\frac{\frac{\partial \Omega}{\partial y}}{\frac{\partial \Omega}{\partial z}}.
\end{aligned}
\right.
\tag{13}
\end{equation}
Dieselben bestehen vermöge \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)}; sie sind ausserdem offenbar von einander unabhängig; mithin ersetzen sie die Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} vollständig.

Hiermit ist bewiesen, dass jede Berührungstransformation \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)}, welche nur eine Relation zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ liefert, auf die Form \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)} gebracht werden kann.

\Folio{51}{Kapitel 3}{lie-II-contents}{\PrintNumber{51}{51}}
Es sei jetzt umgekehrt $\Omega$ irgend eine Function von $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$, nur so beschaffen, dass die fünf Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)} sowohl nach $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ als nach $x, y, z, p, q$ auflösbar sind und in Folge dessen eine Elementtransformation des Raumes $x, y, z$ darstellen. Dann lässt sich die Gleichung: $d\Omega = 0$ offenbar schreiben:
\[
dz_1 - p_1 dx_1 - q_1 dy_1 + \frac{\frac{\partial\Omega}{\partial z}}{\frac{\partial\Omega}{\partial z_1}} (dz - p dx - q dy) = 0.
\]
Hier aber können wir den Faktor von $dz - p dx - q dy$ durch $x, y, z, p, q$ ausdrücken; wir sehen also, dass die Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)} die Pfaffsche Gleichung: $dz - p dx - q dy = 0$ invariant lässt, dass sie eine Berührungstransformation des Raumes $x, y, z$ ist.

Giebt es denn aber Functionen $\Omega$ von der eben vorausgesetzten Beschaffenheit?

Die Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)} sind dann und nur dann nach $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ auflösbar, wenn die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-3-Eq-14}{}
\begin{equation}
\Omega = 0, \qquad p = - \frac{\frac{\partial\Omega}{\partial x}}{\frac{\partial\Omega}{\partial z}}, \qquad q = - \frac{\frac{\partial\Omega}{\partial y}}{\frac{\partial\Omega}{\partial z}} \tag{14}
\end{equation}
sich nach $x_1, y_1, z_1$ auflösen lassen. Hierzu ist nothwendig und hinreichend, dass eine gewisse Determinante, die man nach bekannten Regeln bilden kann, nicht vermöge $\Omega = 0$ verschwindet. Da nun diese Determinante nicht für jedes $\Omega$ identisch null ist, wie man sich leicht überzeugt, so sind die Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)} im Allgemeinen sicher nach $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ auflösbar. In derselben Weise erkennt man, dass sie im Allgemeinen auch nach $x, y, z, p, q$ auflösbar sind.

Später bei den entsprechenden Untersuchungen für beliebig viele Veränderliche werden wir auf die Frage nach der Auflösbarkeit der Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)} genauer eingehen und werden ähnlich wie in der Ebene (vgl. \mbox{\hyperlink{lie-tg-II-de-S-8}{S.~8}} f.) zeigen, dass Gleichungen von der Form \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)}, welche nach $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ auflösbar sind, auch nach $x, y, z, p, q$ aufgelöst werden können.

Jedenfalls haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{2} \textit{Es giebt eine unbegränzte Anzahl von Berührungstransformationen:}
\[
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q
\]
\textit{des Raumes $x, y, z$, aus deren Gleichungen nur \gesperrt{eine} Relation $\Omega = 0$ zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein folgt. Alle diese \Folio{52}{Kapitel 3}{lie-II-contents}{\PrintNumber{52}{52}}Berührungstransformationen lassen sich auf die Form} \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)} \textit{bringen, wo $\Omega$ eine gewisse Function von $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ bezeichnet.}

\gesperrt{Beispiele}. Ist $\Omega = z + z_1 + xx_1 + yy_1$, so erhält man aus \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)} die Transformation:
\hypertarget{lie-tg-II-de-Kap-3-Eq-15}{}
\begin{equation}
\left\{
\begin{gathered}
x_1 = - p, \quad y_1 = - q, \quad z_1 = xp + yq - z \\
p_1 = - x, \quad q_1 = - y,
\end{gathered}
\right. \tag{15}
\end{equation}
welche \textit{Legendre} zur Integration der partiellen Differentialgleichung der Minimalflächen benutzte.

Ebenso liefert: $\Omega = (x - x_1) x_1 + (y - y_1) y_1 + (z - z_1) z_1$ die Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-3-Eq-16}{}
\begin{equation}
\left\{
\begin{gathered}
z_1 = \frac{z - xp - yq}{p^2 + q^2 + 1}, \quad x_1 = - pz_1, \quad y_1 = - qz_1 \\
p_1 = \frac{x + 2pz_1}{2z_1 - z}, \quad q_1 = \frac{y + 2qz_1}{2z_1 - z}
\end{gathered}
\right. \tag{16}
\end{equation}

Dass übrigens nicht jede Function $\Omega$ auflösbare Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)} liefert, ist leicht zu sehen; ist zum Beispiel $\Omega$ von $x_1$ frei, so kommt $x_1$ in den Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-13}{(13)} überhaupt gar nicht vor und dieselben können daher jedenfalls nicht nach $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ aufgelöst werden.

Nunmehr wenden wir uns zur Bestimmung aller Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)}, aus deren Gleichungen gerade zwei unabhängige Relationen:
\[
\Omega_1(x, y, z, x_1, y_1, z_1) = 0, \qquad \Omega_2(x, y, z, x_1, y_1, z_1) = 0
\]
zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein hergeleitet werden können.

In diesem Falle sind die sechs Differentiale $dx,\allowbreak{} dy,\allowbreak{} dz,\allowbreak{} dx_1,\allowbreak{} dy_1,\allowbreak{} dz_1$ durch gerade zwei unabhängige Relationen verknüpft, nämlich durch die beiden:
\hypertarget{lie-tg-II-de-Kap-3-Eq-17}{}
\begin{equation}
\left\{
\begin{aligned}
\frac{\partial\Omega_1}{\partial x} dx + \frac{\partial\Omega_1}{\partial y} dy + \frac{\partial\Omega_1}{\partial z} dz + \frac{\partial\Omega_1}{\partial x_1} dx_1 + \frac{\partial\Omega_1}{\partial y_1} dy_1 + \frac{\partial\Omega_1}{\partial z_1} dz_1 &= 0 \\
\frac{\partial\Omega_2}{\partial x} dx + \frac{\partial\Omega_2}{\partial y} dy + \frac{\partial\Omega_2}{\partial z} dz + \frac{\partial\Omega_2}{\partial x_1} dx_1 + \frac{\partial\Omega_2}{\partial y_1} dy_1 + \frac{\partial\Omega_2}{\partial z_1} dz_1 &= 0;
\end{aligned}
\right. \tag{17}
\end{equation}
daher muss es möglich sein drei Grössen $\varrho$, $\lambda_1$ und $\lambda_2$ derart als Functionen von $x, y, z, p, q$ zu bestimmen, dass die Coefficienten entsprechender Differentiale in den beiden Gleichungen:
\[
\lambda_1 \left(\frac{\partial\Omega_1}{\partial x} dx + \cdots\right) + \lambda_2 \left(\frac{\partial\Omega_2}{\partial x} dx + \cdots\right) = 0
\]
und:
\[
dz_1 - p_1 dx_1 - q_1 dy_1 - \varrho(dz - p dx - q dy) = 0
\]
vermöge \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} einander proportional werden. Das giebt fünf Gleichungen,
\Folio{53}{Kapitel 3}{lie-II-contents}{\PrintNumber{53}{53}}aus denen wir $\varrho$ fortschaffen können; fügen wir dann noch die beiden: $\Omega_1 = 0$ und $\Omega_2 = 0$ hinzu, so erhalten wir:
\hypertarget{lie-tg-II-de-Kap-3-Eq-18}{}
\begin{equation}
\left\{
\begin{aligned}
\Omega_1 &= 0, & p_1 &= - \frac{\lambda_1 \frac{\partial\Omega_1}{\partial x_1} + \lambda_2 \frac{\partial\Omega_2}{\partial x_1}}{\lambda_1 \frac{\partial\Omega_1}{\partial z_1} + \lambda_2 \frac{\partial\Omega_2}{\partial z_1}}, & q_1 &= - \frac{\lambda_1 \frac{\partial\Omega_1}{\partial y_1} + \lambda_2 \frac{\partial\Omega_2}{\partial y_1}}{\lambda_1 \frac{\partial\Omega_1}{\partial z_1} + \lambda_2 \frac{\partial\Omega_2}{\partial z_1}} \\
\Omega_2 &= 0, & p &= - \frac{\lambda_1 \frac{\partial\Omega_1}{\partial x} + \lambda_2 \frac{\partial\Omega_2}{\partial x}}{\lambda_1 \frac{\partial\Omega_1}{\partial z} + \lambda_2 \frac{\partial\Omega_2}{\partial z}}, & q &= - \frac{\lambda_1 \frac{\partial\Omega_1}{\partial y} + \lambda_2 \frac{\partial\Omega_2}{\partial y}}{\lambda_1 \frac{\partial\Omega_1}{\partial z} + \lambda_2 \frac{\partial\Omega_2}{\partial z}},
\end{aligned}
\right. \tag{18}
\end{equation}
ein Gleichungensystem, welches durch Elimination des Quotienten $\frac{\lambda_1}{\lambda_2}$ in ein mit \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} äquivalentes übergeht.

Wir sehen hieraus, dass jede Berührungstransformation \hyperlink{lie-tg-II-de-Kap-3-Eq-8}{(8)} von der hier untersuchten Art sich in der Form \hyperlink{lie-tg-II-de-Kap-3-Eq-18}{(18)} darstellen lässt.

Umgekehrt leuchtet ein: sind zwei unabhängige Functionen $\Omega_1$ und $\Omega_2$ so beschaffen, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-18}{(18)} sich sowohl nach $\frac{\lambda_1}{\lambda_2},\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ als nach $\frac{\lambda_1}{\lambda_2},\allowbreak{} x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} p,\allowbreak{} q$ auflösen lassen, so stellen die durch Auflösung erhaltenen Gleichungen eine Berührungstransformation dar; vermöge \hyperlink{lie-tg-II-de-Kap-3-Eq-18}{(18)} erhält ja die Gleichung:
\[
\lambda_1 \left(\frac{\partial\Omega_1}{\partial x} dx + \cdots\right) + \lambda_2 \left(\frac{\partial\Omega_2}{\partial x} dx + \cdots\right) = 0
\]
die charakteristische Form:
\[
dz_1 - p_1 dx_1 - q_1 dy_1 - \varrho(dz - p dx - q dy) = 0,
\]
wo $\varrho$ den Werth hat:
\[
\varrho = - \frac{\lambda_1 \frac{\partial\Omega_1}{\partial z} + \lambda_2 \frac{\partial\Omega_2}{\partial z}}{\lambda_1 \frac{\partial\Omega_1}{\partial z_1} + \lambda_2 \frac{\partial\Omega_2}{\partial z_1}}.
\]

Nicht jedes Paar von unabhängigen Functionen $\Omega_1, \Omega_2$ liefert auflösbare Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-18}{(18)}, denn sind zum Beispiel $\Omega_1$ und $\Omega_2$ beide von $x_1$ frei, so kommt $x_1$ in den Gleichungen, welche man aus \hyperlink{lie-tg-II-de-Kap-3-Eq-18}{(18)} durch Elimination von $\frac{\lambda_1}{\lambda_2}$ erhält, gar nicht vor und eine Auflösung nach $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ ist daher nicht möglich.

Andrerseits kann man aber auch Functionenpaare $\Omega_1, \Omega_2$ angeben, welche in \hyperlink{lie-tg-II-de-Kap-3-Eq-18}{(18)} eingesetzt wirklich Berührungstransformationen liefern. Später werden wir zeigen, dass dies auf unbegränzt viele Weisen möglich ist; hier genüge ein Beispiel:

Setzt man $\Omega_1 = z + z_1 + xx_1$, $\Omega_2 = y - y_1$, so erhält man aus \hyperlink{lie-tg-II-de-Kap-3-Eq-18}{(18)} die schon von \textit{Euler} und später von \textit{Ampère} betrachtete Transformation:
\hypertarget{lie-tg-II-de-Kap-3-Eq-19}{}
\begin{equation}
x_1 = - p, \quad y_1 = y, \quad z_1 = xp - z, \quad p_1 = - x, \quad q_1 = - q. \tag{19}
\end{equation}

\Folio{54}{Kapitel 3}{lie-II-contents}{\PrintNumber{54}{54}}
Wir können daher den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{3} \textit{Jede Berührungstransformation:}
\[
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q
\]
\textit{des Raumes $x, y, z$, aus deren Gleichungen gerade \gesperrt{zwei} unabhängige Relationen: $\Omega_1 = 0$ und $\Omega_2 = 0$ zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein folgen, kann dadurch erhalten werden, dass man aus den Gleichungen} \hyperlink{lie-tg-II-de-Kap-3-Eq-18}{(18)} \textit{die Grösse $\frac{\lambda_1}{\lambda_2}$ eliminirt und die entstandenen Gleichungen nach $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ auflöst.}

Endlich können wir nach \mbox{\hyperlink{lie-tg-II-de-S-49}{S.~49}} hinzufügen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{4} \textit{Jede Berührungstransformation:}
\[
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q
\]
\textit{des Raumes $x, y, z$, aus deren Gleichungen gerade \gesperrt{drei} unabhängige Relationen zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein folgen, ist aus einer Punkttransformation des Raumes $x, y, z$ durch Erweiterung entstanden.}

Durch Zusammenfassung der \hyperlink{lie-tg-II-de-Kap-3-Satz-2}{Sätze 2}, \hyperlink{lie-tg-II-de-Kap-3-Satz-3}{3}, \hyperlink{lie-tg-II-de-Kap-3-Satz-4}{4} erhalten wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{6} \gesperrt{\textit{Es giebt drei verschiedene Arten von Berührungstransformationen:}}
\[
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q
\]
\gesperrt{\textit{des Raumes $x, y, z$, erstens solche, aus deren Gleichungen drei unabhängige Relationen zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein folgen, dieselben werden aus den Punkttransformationen des Raumes $x, y, z$ durch Erweiterung erhalten, zweitens solche, welche gerade zwei unabhängige Relationen und drittens solche, welche nur eine Relation zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein liefern.}}\EDNote{fn11}{54}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1870 und 1871; Math. Ann. Bd. V.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{14}

Bei Untersuchung der Berührungstransformationen in der Ebene erwies es sich als zweckmässig den allgemeinen Begriff Elementmannigfaltigkeit einzuführen; wir bezeichneten mit diesem Namen jede Schaar von Linienelementen, welche entweder aus allen Elementen eines Punktes oder aus allen Elementen einer Curve bestand. Dadurch wurden wir der Nothwendigkeit überhoben in der Ebene zwischen den beiden Arten von Punktmannigfaltigkeiten, den Punkten und den Curven einen Unterschied machen zu müssen: Punkte und Curven erschienen nur als die beiden Specialfälle des allgemeinen Begriffs Elementmannigfaltigkeit.

Aehnliches gilt im gewöhnlichen Raume. Auch hier ist es \Folio{55}{Kapitel 3}{lie-II-contents}{\PrintNumber{55}{55}}zweckmässig den Begriff Elementmannigfaltigkeit einzuführen. Die drei Arten von Punktmannigfaltigkeiten des Raumes: Punkte, Curven und Flächen sind besondere Fälle dieses allgemeinen Begriffs.

\textit{Eine continuirliche Schaar von Flächenelementen des gewöhnlichen Raumes heisst eine Elementmannigfaltigkeit, wenn das Gleichungensystem zwischen $x, y, z, p, q$, durch welches die Schaar dargestellt wird, der Pfaffschen Gleichung: $dz - p dx - q dy = 0$ genügt.} Enthält die betreffende Schaar gerade $\infty^q$ verschiedene Flächenelemente, so reden wir wohl auch kurz von einer \textit{Element-$M_q$}.\EDNote{fn12}{55}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1871 und 1874; Math. Ann. Bd. V und IX; Göttinger Nachrichten 1872.}

Was giebt es nun für verschiedene Arten von Elementmannigfaltigkeiten?

Ein Gleichungensystem: $W_1(x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} p,\allowbreak{} q) = 0$, $W_2 = 0, \cdots$, welches der Pfaffschen Gleichung: $dz - p dx - q dy = 0$ genügt, muss mindestens eine Relation zwischen $x, y, z$ allein liefern (vgl. Seite 42 f.).

Betrachten wir zunächst den Fall, dass aus: $W_1 = 0, \cdots$ nur \textit{eine} Relation: $\Phi(x, y, z) = 0$ zwischen $x, y, z$ allein folgt. Hier sind $dx, dy, dz$ nur durch die eine Relation:
\[
\frac{\partial\Phi}{\partial x} dx + \frac{\partial\Phi}{\partial y} dy + \frac{\partial\Phi}{\partial z} dz = 0
\]
verknüpft; diese Relation muss daher für alle Werthsysteme $x, y, z, p, q$, welche $W_1 = 0, \cdots$ befriedigen, mit der Pfaffschen Gleichung: $dz - p dx - q dy = 0$ äquivalent sein, das heisst es müssen vermöge: $W_1 = 0, \cdots$ die Gleichungen:
\[
- \frac{\frac{\partial\Phi}{\partial z}}{1} = \frac{\frac{\partial\Phi}{\partial x}}{p} = \frac{\frac{\partial\Phi}{\partial y}}{q}
\]
bestehen, welche wir auch schreiben können:
\hypertarget{lie-tg-II-de-Kap-3-Eq-20}{}
\begin{equation}
p = - \frac{\frac{\partial\Phi}{\partial x}}{\frac{\partial\Phi}{\partial z}}, \qquad q = - \frac{\frac{\partial\Phi}{\partial y}}{\frac{\partial\Phi}{\partial z}}; \tag{20}
\end{equation}
es ist ja nämlich einleuchtend, dass $\Phi$ nicht von $z$ frei sein kann. Nun aber kann das System: $W_1 = 0, \cdots$ in unsrem Falle höchstens drei von einander unabhängige Gleichungen enthalten, es muss daher mit den vereinigten Gleichungen: $\Phi = 0$ und \hyperlink{lie-tg-II-de-Kap-3-Eq-20}{(20)} äquivalent sein; wirklich bilden $\Phi = 0$ und \hyperlink{lie-tg-II-de-Kap-3-Eq-20}{(20)} zusammengenommen ein Gleichungensystem, welches die Pfaffsche Gleichung: $dz - p dx - q dy = 0$ erfüllt,
\Folio{56}{Kapitel 3}{lie-II-contents}{\PrintNumber{56}{56}}und zwar thun sie das, welche Function von $x, y, z$ man auch für $\Phi$ einsetzen mag; nur darf $\Phi$ nicht von $z$ frei sein.

Die Elementmannigfaltigkeit, welche durch die vereinigten Gleichungen: $\Phi = 0$ und \hyperlink{lie-tg-II-de-Kap-3-Eq-20}{(20)} dargestellt wird, besteht aus den $\infty^2$ Elementen $x, y, z, p, q$, deren Punkte auf der Fläche $\Phi = 0$ liegen, während ihre Ebenen:
\[
\mathfrak{z} - z = p(\mathfrak{x} - x) + q(\mathfrak{y} - y)
\]
die zugehörigen Tangentialebenen dieser Fläche sind, \textit{sie besteht}, so können wir uns kürzer ausdrücken, \textit{aus allen Elementen der Fläche $\Phi = 0$}. Diese Ausdrucksweise entspricht vollständig derjenigen, welche wir in der Ebene benutzten, als wir von den Linienelementen einer Curve sprachen (vgl. \mbox{\hyperlink{lie-tg-II-de-S-12}{S.~12}}).

Demnach gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{5} \textit{Ergeben die Gleichungen einer Elementmannigfaltigkeit des Raumes $x, y, z$ nur \gesperrt{eine} Relation: $\Phi(x, y, z) = 0$ zwischen $x, y, z$ allein, so können sie die Form erhalten:}
\hypertarget{lie-tg-II-de-Kap-3-Eq-21}{}
\begin{equation}
\Phi(x, y, z) = 0, \qquad p = -\frac{\frac{\partial\Phi}{\partial x}}{\frac{\partial\Phi}{\partial z}}, \qquad q = -\frac{\frac{\partial\Phi}{\partial y}}{\frac{\partial\Phi}{\partial z}}; \tag{21}
\end{equation}
\textit{die betreffende Elementmannigfaltigkeit besteht aus den $\infty^2$ Elementen der Fläche: $\Phi = 0$.}

Die Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-21}{(21)} werden, wie oben bemerkt, unbrauchbar, wenn die Function $\Phi$ von $z$ frei ist; also bleiben unter den Flächen des Raumes $x, y, z$ alle Cylinder ausgeschlossen, deren Erzeugende zur $z$-Axe parallel sind. Es hat das seinen Grund in der Beschaffenheit der hier benutzten Elementcoordinaten $x, y, z, p, q$; dieselben werden nämlich für alle Elemente, deren Ebenen zur $z$-Axe parallel sind, unbrauchbar. Später werden Elementcoordinaten eingeführt, denen dieser Mangel nicht anhaftet.

Jetzt zur Bestimmung aller Elementmannigfaltigkeiten, aus deren Gleichungen sich gerade \textit{zwei} unabhängige Relationen zwischen $x, y, z$ allein ergeben.

Befriedigt das Gleichungensystem: $W_1 = 0,\ W_2 = 0,\allowbreak{} \cdots$ die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ und liefert es zwischen $x, y, z$ gerade zwei unabhängige Relationen, etwa:
\[
\Psi_1(x, y, z) = 0, \qquad \Psi_2(x, y, z) = 0,
\]
so sind $dx, dy, dz$ auch durch gerade zwei unabhängige Relationen verknüpft, nämlich durch:
\Folio{57}{Kapitel 3}{lie-II-contents}{\PrintNumber{57}{57}}
\begin{align*}
\frac{\partial\Psi_1}{\partial x} dx + \frac{\partial\Psi_1}{\partial y} dy + \frac{\partial\Psi_1}{\partial z} dz &= 0 \\
\frac{\partial\Psi_2}{\partial x} dx + \frac{\partial\Psi_2}{\partial y} dy + \frac{\partial\Psi_2}{\partial z} dz &= 0.
\end{align*}
Diese beiden Gleichungen müssen in Verbindung mit: $W_1 = 0,\ W_2 = 0,\allowbreak{} \cdots$ die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ nach sich ziehen; also muss das Gleichungensystem: $W_1 = 0,\ W_2 = 0,\allowbreak{} \cdots$ ausser: $\Phi_1 = 0,\ \Phi_2 = 0$\Sic{2-K013}
jedenfalls noch diejenigen Gleichungen umfassen, welche sich aus:
\hypertarget{lie-tg-II-de-Kap-3-Eq-22}{}
\begin{equation}
\left\{
\begin{gathered}
p = \lambda_1 \frac{\partial\Psi_1}{\partial x} + \lambda_2 \frac{\partial\Psi_2}{\partial x}, \qquad q = \lambda_1 \frac{\partial\Psi_1}{\partial y} + \lambda_2 \frac{\partial\Psi_2}{\partial y} \\
- 1 = \lambda_1 \frac{\partial\Psi_1}{\partial z} + \lambda_2 \frac{\partial\Psi_2}{\partial z}
\end{gathered}
\right. \tag{22}
\end{equation}
durch Fortschaffung von $\lambda_1$ und $\lambda_2$ ergeben (vgl. \mbox{\hyperlink{lie-tg-II-de-S-41}{S.~41}}).

Es seien nun umgekehrt zwei beliebige unabhängige Relationen:
\[
\Phi_1(x, y, z) = 0, \qquad \Phi_2(x, y, z) = 0
\]
zwischen $x, y, z$ allein gegeben. Sind dann die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-3-Eq-22p}{}
\begin{equation}
\left\{
\begin{gathered}
p = \lambda_1 \frac{\partial\Phi_1}{\partial x} + \lambda_2 \frac{\partial\Phi_2}{\partial x}, \qquad q = \lambda_1 \frac{\partial\Phi_1}{\partial y} + \lambda_2 \frac{\partial\Phi_2}{\partial y} \\
- 1 = \lambda_1 \frac{\partial\Phi_1}{\partial z} + \lambda_2 \frac{\partial\Phi_2}{\partial z}
\end{gathered}
\right. \tag{22$'$}
\end{equation}
unter einander und mit: $\Phi_1 = 0,\ \Phi_2 = 0$ verträglich, so ergiebt sich aus: $\Phi_1 = 0,\ \Phi_2 = 0$ und \hyperlink{lie-tg-II-de-Kap-3-Eq-22p}{$(22')$} durch Fortschaffung der $\lambda$ sicher ein Gleichungensystem, welches die Pfaffsche Gleichung:
\[
dz - pdx - qdy = 0
\]
befriedigt (vgl. \mbox{\hyperlink{lie-tg-II-de-S-43}{S.~43}}).

Wenn die Determinante:
\[
\Delta_1 = \begin{vmatrix}
\frac{\partial\Phi_1}{\partial x} & \frac{\partial\Phi_1}{\partial z} \\
\frac{\partial\Phi_2}{\partial x} & \frac{\partial\Phi_2}{\partial z}
\end{vmatrix}
\]
nicht vermöge: $\Phi_1 = 0,\ \Phi_2 = 0$ verschwindet, so lassen sich die Gleichungen: $\Phi_1 = 0,\ \Phi_2 = 0$ und \hyperlink{lie-tg-II-de-Kap-3-Eq-22p}{$(22')$} offenbar nach $z,\allowbreak{} x,\allowbreak{} \lambda_1,\allowbreak{} \lambda_2$ und $q$ auflösen und sind daher jedenfalls mit einander verträglich. Aehnliches gilt, wenn die Determinante:
\[
\Delta_2 = \begin{vmatrix}
\frac{\partial\Phi_1}{\partial y} & \frac{\partial\Phi_1}{\partial z} \\
\frac{\partial\Phi_2}{\partial y} & \frac{\partial\Phi_2}{\partial z}
\end{vmatrix}
\]
nicht vermöge: $\Phi_1 = 0,\ \Phi_2 = 0$ verschwindet. In beiden Fällen ergiebt sich aus: $\Phi_1 = 0,\ \Phi_2 = 0$ und \hyperlink{lie-tg-II-de-Kap-3-Eq-22p}{$(22')$} durch Fortschaffung der $\lambda$ ein dreigliedriges Gleichungensystem:
\Folio{58}{Kapitel 3}{lie-II-contents}{\PrintNumber{58}{58}}
\hypertarget{lie-tg-II-de-Kap-3-Eq-22pp}{}
\begin{equation}
\left\{
\begin{gathered}
\Phi_1(x, y, z) = 0, \qquad \Phi_2(x, y, z) = 0 \\
D(x, y, z, p, q) = \begin{vmatrix}
p & q & -1 \\
\frac{\partial\Phi_1}{\partial x} & \frac{\partial\Phi_1}{\partial y} & \frac{\partial\Phi_1}{\partial z} \\
\frac{\partial\Phi_2}{\partial x} & \frac{\partial\Phi_2}{\partial y} & \frac{\partial\Phi_2}{\partial z}
\end{vmatrix} = 0,
\end{gathered}
\right. \tag{22$''$}
\end{equation}
welches die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ befriedigt. Dasselbe liefert augenscheinlich zwischen $x, y, z$ allein nur die beiden unabhängigen Relationen: $\Phi_1 = 0,\ \Phi_2 = 0$.

Wenn dagegen $\Delta_1$ und $\Delta_2$ beide vermöge: $\Phi_1 = 0,\ \Phi_2 = 0$ verschwinden, so gilt dasselbe auch von $\frac{\partial\Phi_1}{\partial z}$ und $\frac{\partial\Phi_2}{\partial z}$ und die letzte der Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-22p}{$(22')$} erhält die sinnlose Form: $1 = 0$; in diesem Falle giebt es daher kein Gleichungensystem, welches die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ befriedigt und zwischen $x, y, z$ blos die beiden Relationen: $\Phi_1 = 0,\ \Phi_2 = 0$ liefert.

Aus dem Gesagten ergiebt sich Folgendes: Jedes Gleichungensystem, welches die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ befriedigt und zwischen $x, y, z$ nur zwei unabhängige Relationen liefert, enthält drei unabhängige Relationen von der Form \hyperlink{lie-tg-II-de-Kap-3-Eq-22pp}{$(22'')$}. Darin bezeichnen $\Phi_1$ und $\Phi_2$ ganz beliebige Functionen ihrer Argumente, nur müssen die Gleichungen: $\Phi_1 = 0,\ \Phi_2 = 0$ entweder nach $z$ und $x$ oder nach $z$ und $y$ auflösbar sein. Enthält nun das betreffende Gleichungensystem gerade drei unabhängige Relationen, so lässt es sich auf die Form \hyperlink{lie-tg-II-de-Kap-3-Eq-22pp}{$(22'')$} bringen, enthält es dagegen deren vier --- eine grössere Zahl ist von vornherein ausgeschlossen --- so kann es die Form:
\[
\Phi_1 = 0, \qquad \Phi_2 = 0, \qquad D = 0, \qquad U(x, y, z, p, q) = 0
\]
erhalten, wo die Function $U$ nur der einen Beschränkung unterworfen ist, dass die beiden Gleichungen: $\Delta = 0,\ U = 0$\Sic{2-K014}
nach $p$ und $q$ auflösbar sein müssen.

Das Gleichungensystem: $\Phi_1 = 0,\ \Phi_2 = 0,\ D = 0$ stellt eine Element-$M_2$ dar. Jedes Element $x, y, z, p, q$ derselben hat seinen Punkt $x, y, z$ auf der Curve: $\Phi_1 = 0,\ \Phi_2 = 0$, seine Ebene aber geht durch die zugehörige Tangente dieser Curve; denn die Gleichung $D = 0$ sagt aus, dass die Ebene:
\[
\mathfrak{z} - z = p(\mathfrak{x} - x) + q(\mathfrak{y} - y)
\]
mit der Curve: $\Phi_1 = 0,\ \Phi_2 = 0$ die beiden unendlich benachbarten Punkte: $x, y, z$ und $x + dx,\ y + dy,\ z + dz$ gemein hat. Unsere Element-$M_2$ enthält überdies alle Elemente, welche zu der Curve: $\Phi_1 = 0,\ \Phi_2 = 0$ in der eben geschilderten Beziehung stehen; das
\Folio{59}{Kapitel 3}{lie-II-contents}{\PrintNumber{59}{59}}drücken wir kürzer so aus: \textit{die Element-$M_2$: $\Phi_1 = 0,\ \Phi_2 = 0,\ D = 0$ besteht aus den $\infty^2$ Elementen der Curve: $\Phi_1 = 0,\ \Phi_2 = 0$.}

Das Gleichungensystem: $\Phi_1 = 0,\ \Phi_2 = 0,\ D = 0,\ U = 0$ stellt eine Element-$M_1$ dar, welche von den $\infty^2$ Elementen der Curve blos $\infty^1$ enthält und zwar gehört zu jedem Punkte der Curve eines dieser $\infty^1$ Elemente. Ein derartiges Gebilde nennen wir einen \textit{Elementstreifen}.

Nunmehr können wir den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{6} \textit{Ergeben die Gleichungen einer Elementmannigfaltigkeit des Raumes $x, y, z$ gerade \gesperrt{zwei} unabhängige Relationen: $\Phi_1 = 0,\ \Phi_2 = 0$ zwischen $x, y, z$ allein, so können sie entweder die Form erhalten:}
\hypertarget{lie-tg-II-de-Kap-3-Eq-23}{}
\begin{equation}
\Phi_1(x, y, z) = 0, \qquad \Phi_2(x, y, z) = 0, \qquad D = \begin{vmatrix}
p & q & -1 \\
\frac{\partial\Phi_1}{\partial x} & \frac{\partial\Phi_1}{\partial y} & \frac{\partial\Phi_1}{\partial z} \\
\frac{\partial\Phi_2}{\partial x} & \frac{\partial\Phi_2}{\partial y} & \frac{\partial\Phi_2}{\partial z}
\end{vmatrix} = 0 \tag{23}
\end{equation}
\textit{oder die Form:}
\[
\Phi_1 = 0, \qquad \Phi_2 = 0, \qquad D = 0, \qquad U(x, y, z, p, q) = 0,
\]
\textit{wo $U$ nur der Beschränkung unterworfen ist, dass die beiden Gleichungen: $D = 0,\ U = 0$ nach $p$ und $q$ auflösbar sein müssen. Im ersten Falle hat man es mit einer Element-$M_2$ zu thun, welche von den $\infty^2$ Elementen der Curve: $\Phi_1 = 0,\ \Phi_2 = 0$ gebildet wird, im zweiten Falle mit einer Element-$M_1$ und zwar mit einem sogenannten Elementstreifen. Das zweigliedrige Gleichungensystem $\Phi_1 = 0,\ \Phi_2 = 0$ muss $z$ enthalten, ist aber sonst keiner Beschränkung unterworfen.}

Noch sind alle Elementmannigfaltigkeiten zu bestimmen, aus deren Gleichungen \textit{drei} unabhängige Relationen:
\hypertarget{lie-tg-II-de-Kap-3-Eq-24}{}
\begin{equation}
x = a, \qquad y = b, \qquad z = c \tag{24}
\end{equation}
zwischen $x, y, z$ allein folgen.

Das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-3-Eq-24}{(24)} ergiebt: $dx = dy = dz = 0$, es befriedigt also an und für sich schon die Pfaffsche Gleichung. Dasselbe gilt von dem Gleichungensystem:
\[
x = a, \qquad y = b, \qquad z = c, \qquad V(p, q) = 0,
\]
welche Function von $p$ und $q$ auch das $V$ sein mag. Dieses Ergebniss drücken wir so aus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{7} \textit{Ergeben die Gleichungen einer Elementmannigfaltigkeit des Raumes $x, y, z$ gerade \gesperrt{drei} unabhängige Relationen: $x = a,\ y = b,\ z = c$ zwischen $x, y, z$ allein, so können sie entweder die Form:}
\[
x = a, \qquad y = b, \qquad z = c
\]
\textit{erhalten oder die Form:}
\[
x = a, \qquad y = b, \qquad z = c, \qquad V(p, q) = 0,
\]
\Folio{60}{Kapitel 3}{lie-II-contents}{\PrintNumber{60}{60}}\textit{wo die Function $V$ ganz beliebig ist. Im ersten Falle hat man es mit einer Element-$M_2$ zu thun, welche von den $\infty^2$ Elementen des Punktes: $x = a,\ y = b,\ z = c$ gebildet wird, im zweiten Falle mit einer Element-$M_1$, welche aus $\infty^1$ von den $\infty^2$ Elementen dieses Punktes besteht.}

Uns werden hier meistens nur die Element-$M_2$ des Raumes $x, y, z$ beschäftigen, deshalb stellen wir jetzt noch einmal besonders zusammen, was wir über dieselben gefunden haben:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{7} \gesperrt{\textit{Im gewöhnlichen Raume giebt es drei verschiedene Arten von Element-$M_2$, jede Element-$M_2$ der ersten Art besteht aus allen Elementen einer Fläche, jede von der zweiten aus allen Elementen einer Curve, jede von der dritten aus allen Elementen eines Punktes.}}\EDNote{fn13}{60}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1871 und 1874; Göttinger Nachrichten 1872; Math. Ann. Bd. V und IX.}

Es ist für später von Wichtigkeit zu wissen, ob es ausser: $dz - pdx - qdy = 0$ noch eine andere Pfaffsche Gleichung giebt, welche von allen Element-$M_2$ des Raumes $x, y, z$ befriedigt wird.

Wird die Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-3-Eq-25}{}
\begin{equation}
\mathfrak{a}(x, y, z, p, q)dx + \mathfrak{b}dy + \mathfrak{c}dz + \mathfrak{p}dp + \mathfrak{q}(x, y, z, p, q)dq = 0 \tag{25}
\end{equation}
von allen Element-$M_2$ erfüllt, so genügen ihr insbesondere alle Gleichungensysteme von der Form:
\hypertarget{lie-tg-II-de-Kap-3-Eq-26}{}
\begin{equation}
z - F(x, y) = 0, \qquad p - \frac{\partial F}{\partial x} = 0, \qquad q - \frac{\partial F}{\partial y} = 0, \tag{26}
\end{equation}
welche Function von $x$ und $y$ auch das $F$ sein mag. Hieraus folgt, dass die Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-25}{(25)} bei beliebig gewähltem $F$ vermöge der vereinigten Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-26}{(26)} und
\hypertarget{lie-tg-II-de-Kap-3-Eq-26p}{}
\begin{equation}
\left\{
\begin{gathered}
dz - \frac{\partial F}{\partial x} dx - \frac{\partial F}{\partial y} dy = 0, \qquad dp - \frac{\partial^2 F}{\partial x^2} dx - \frac{\partial^2 F}{\partial x\partial y} dy = 0 \\
dq - \frac{\partial^2 F}{\partial x\partial y} dx - \frac{\partial^2 F}{\partial y^2} dy = 0
\end{gathered}
\right. \tag{26$'$}
\end{equation}
besteht, oder, was auf dasselbe hinauskommt, dass die Gleichung:
\begin{gather*}
\left(\mathfrak{a} + p\mathfrak{c} + \mathfrak{p}\frac{\partial^2 F}{\partial x^2} + \mathfrak{q}\frac{\partial^2 F}{\partial x\partial y}\right) dx + \\
+ \left(\mathfrak{b} + q\mathfrak{c} + \mathfrak{p}\frac{\partial^2 F}{\partial x\partial y} + \mathfrak{q}\frac{\partial^2 F}{\partial y^2}\right) dy = 0
\end{gather*}
für alle Zahlenwerthe der Grössen:
\[
x, y, z, p, q, \quad \frac{\partial^2 F}{\partial x^2}, \quad \frac{\partial^2 F}{\partial x\partial y}, \quad \frac{\partial^2 F}{\partial y^2}, \quad dx, dy
\]
identisch erfüllt ist. Demnach erhalten wir:
\[
\mathfrak{p} \equiv 0, \qquad \mathfrak{q} \equiv 0, \qquad \mathfrak{a} + p\mathfrak{c} \equiv 0, \qquad \mathfrak{b} + q\mathfrak{c} \equiv 0
\]
\Folio{61}{Kapitel 3}{lie-II-contents}{\PrintNumber{61}{61}}und erkennen, dass die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-25}{(25)} mit der Gleichung: $dz - pdx - qdy = 0$ äquivalent ist. In Worten:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{8} \textit{Die Gleichung: $dz - pdx - qdy = 0$ ist die einzige Pfaffsche Gleichung, welche von allen Element-$M_2$ des Raumes $x, y, z$ befriedigt wird, sie ist sogar die einzige Pfaffsche Gleichung, welcher alle Element-$M_2$ von der besonderen Form:}
\[
z - F(x, y) = 0, \qquad p - \frac{\partial F}{\partial x} = 0, \qquad q - \frac{\partial F}{\partial y} = 0
\]
\textit{genügen.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{15}

Führen wir auf eine Element-$M_2$ eine Berührungstransformation aus, so erhalten wir stets wieder eine Element-$M_2$.

In der That, es mögen die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-3-Eq-27}{}
\begin{equation}
\Phi(x, y, z, p, q) = 0, \qquad X = 0, \qquad \Psi = 0 \tag{27}
\end{equation}
eine Element-$M_2$ bestimmen, es befriedige also das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-3-Eq-27}{(27)} die Pfaffsche Gleichung: $dz - pdx - qdy = 0$. Wird auf \hyperlink{lie-tg-II-de-Kap-3-Eq-27}{(27)} eine Berührungstransformation ausgeführt, so ergiebt sich ein neues Gleichungensystem:
\hypertarget{lie-tg-II-de-Kap-3-Eq-27p}{}
\begin{equation}
\Phi_1(x_1, y_1, z_1, p_1, q_1) = 0, \qquad X_1 = 0, \qquad \Psi_1 = 0, \tag{27$'$}
\end{equation}
während die Pfaffsche Gleichung: $dz - pdx - qdy = 0$, wie wir wissen, die Form erhält: $dz_1 - p_1dx_1 - q_1dy_1 = 0$. Nach \mbox{\hyperlink{lie-tg-II-de-S-41}{S.~41}} befriedigt nun \hyperlink{lie-tg-II-de-Kap-3-Eq-27p}{(27')} die transformirte Pfaffsche Gleichung, also stellt \hyperlink{lie-tg-II-de-Kap-3-Eq-27p}{(27')} wiederum eine Element-$M_2$ dar. Das aber war unsere Behauptung.

Wir ersehen hieraus, dass die $\infty^2$ Elemente einer Fläche bei einer Berührungstransformation entweder in die $\infty^2$ Elemente einer Fläche übergehen oder in die Elemente einer Curve oder in die eines Punktes, mit anderen Worten: \textit{bei einer Berührungstransformation verwandelt sich eine Fläche entweder wieder in eine Fläche oder in eine Curve oder in einen Punkt. Dementsprechend wird eine Curve oder ein Punkt bei einer Berührungstransformation entweder zu einer Fläche oder zu einer Curve oder zu einem Punkte.}

Dass auch jede Element-$M_1$ bei Berührungstransformation sich wieder in eine Element-$M_1$ verwandelt, liegt auf der Hand; es genügt daher die Thatsache zu erwähnen.

Es liege jetzt umgekehrt irgend eine Elementtransformation:
\hypertarget{lie-tg-II-de-Kap-3-Eq-28}{}
\begin{equation}
x_1 = \Xi(x, y, z, p, q), \quad y_1 = H, \quad z_1 = Z, \quad p_1 = \Pi, \quad q_1 = K \tag{28}
\end{equation}
des Raumes $x, y, z$ vor, welche jede Element-$M_2$ in eine Element-$M_2$ überführt. Wir werden nachweisen, dass dieselbe eine Berührungstransformation ist.

\Folio{62}{Kapitel 3}{lie-II-contents}{\PrintNumber{62}{62}}
Die Transformation \hyperlink{lie-tg-II-de-Kap-3-Eq-28}{(28)} verwandelt insbesondere jede Element-$M_2$ von der Form:
\begin{equation}
z - F(x, y) = 0, \qquad p - \frac{\partial F}{\partial x} = 0, \qquad q - \frac{\partial F}{\partial y} = 0 \tag{26}
\end{equation}
in eine Element-$M_2$; führen wir daher in \hyperlink{lie-tg-II-de-Kap-3-Eq-26}{(26)} vermöge \hyperlink{lie-tg-II-de-Kap-3-Eq-28}{(28)} die neuen Veränderlichen $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ ein, so erhalten wir ein Gleichungensystem:
\[
U_1(x_1, y_1, z_1, p_1, q_1) = 0, \qquad U_2 = 0, \qquad U_3 = 0,
\]
welches die Pfaffsche Gleichung: $dz_1 - p_1dx_1 - q_1dy_1 = 0$ befriedigt; das gilt ganz unabhängig von der Beschaffenheit der Function $F(x, y)$. Ersetzen wir daher in: $dz_1 - p_1dx_1 - q_1dy_1 = 0$ die neuen Veränderlichen wieder durch die alten, so bekommen wir (vgl. \mbox{\hyperlink{lie-tg-II-de-S-41}{S.~41}}) eine Pfaffsche Gleichung:
\[
dz_1 - p_1dx_1 - q_1dy_1 = \mathfrak{a}(x, y, z, p, q)dx + \mathfrak{b}dy + \mathfrak{c}dz + \mathfrak{p}dp + \mathfrak{q}dq = 0,
\]
welcher \textit{alle} Gleichungensysteme von der Form \hyperlink{lie-tg-II-de-Kap-3-Eq-26}{(26)} genügen. Nun ist nach \mbox{\hyperlink{lie-tg-II-de-Kap-3-Satz-8}{Satz~8}}, \mbox{\hyperlink{lie-tg-II-de-S-61}{S.~61}} die Gleichung $dz - pdx - qdy = 0$ die einzige Pfaffsche Gleichung von dieser Beschaffenheit, also muss vermöge \hyperlink{lie-tg-II-de-Kap-3-Eq-28}{(28)} eine Relation von der Form:
\[
dz_1 - p_1dx_1 - q_1dy_1 = \varrho(x, y, z, p, q) \mathbin{.} (dz - pdx - qdy)
\]
bestehen, das heisst, die Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-28}{(28)} stellen unter der gemachten Voraussetzung wirklich eine Berührungstransformation dar.

Aus alledem geht hervor, dass die Eigenschaft, Element-$M_2$ in Element-$M_2$ zu verwandeln, für die Berührungstransformationen des Raumes $x, y, z$ charakteristisch ist. Also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{8} \gesperrt{\textit{Die Berührungstransformationen des Raumes $x, y, z$ lassen sich auch definiren als diejenigen Elementtransformationen dieses Raumes, welche jede Element-$M_2$ wieder in eine Element-$M_2$ verwandeln.}}\EDNote{fn14}{62}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1873; Math. Ann. Bd. VIII.}

Ergeben die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-3-Eq-29}{}
\begin{equation}
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q \tag{29}
\end{equation}
einer Berührungstransformation blos eine Relation:
\[
\Omega(x, y, z, x_1, y_1, z_1) = 0
\]
zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein, so führt die betreffende Berührungstransformation die $\infty^2$ Flächenelemente des Punktes: $x = a$, $y = b$, $z = c$ in $\infty^2$ Flächenelemente über, deren Punkte $x_1, y_1, z_1$ die Fläche:
\hypertarget{lie-tg-II-de-Kap-3-Eq-30}{}
\begin{equation}
\Omega(a, b, c, x_1, y_1, z_1) = 0 \tag{30}
\end{equation}
\Folio{63}{Kapitel 3}{lie-II-contents}{\PrintNumber{63}{63}}erfüllen; da nun die so erhaltenen Flächenelemente nach \mbox{\hyperlink{lie-tg-II-de-Thm-8}{Theorem~8}} eine Element-$M_2$ bilden, so sind sie (\mbox{\hyperlink{lie-tg-II-de-Kap-3-Satz-5}{Satz~5}}, \mbox{\hyperlink{lie-tg-II-de-S-56}{S.~56}}) die Elemente der eben geschriebenen Fläche; wir sehen also, dass unsre Berührungstransformation den Punkt: $x = a$, $y = b$, $z = c$ in die Fläche \hyperlink{lie-tg-II-de-Kap-3-Eq-30}{(30)} überführt. Dementsprechend gehen die Elemente der Fläche:
\[
\Omega(x, y, z, a_1, b_1, c_1) = 0
\]
in die Elemente des Punktes: $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$ über.

Liefert andererseits die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-3-Eq-29}{(29)} gerade zwei unabhängige Relationen:
\[
\Omega_1(x, y, z, x_1, y_1, z_1) = 0, \qquad \Omega_2(x, y, z, x_1, y_1, z_1) = 0
\]
zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein, so führt sie die $\infty^2$ Elemente des Punktes: $x = a$, $y = b$, $z = c$ in $\infty^2$ Elemente über, deren Punkte die Curve:
\[
\Omega_1(a, b, c, x_1, y_1, z_1) = 0, \qquad \Omega_2(a, b, c, x_1, y_1, z_1) = 0
\]
erfüllen, also, da diese $\infty^2$ Elemente eine Element-$M_2$ bilden, in die $\infty^2$ Elemente der eben geschriebenen Curve. Dementsprechend verwandeln sich bei der betreffenden Berührungstransformation die $\infty^2$ Elemente der Curve:
\[
\Omega_1(x, y, z, a_1, b_1, c_1) = 0, \qquad \Omega_2(x, y, z, a_1, b_1, c_1) = 0
\]
in die $\infty^2$ Elemente des Punktes: $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$.

Erinnern wir uns jetzt, dass im ersten Falle die Gleichung $\Omega = 0$ die betreffende Berührungstransformation vollständig bestimmt und dass im zweiten Falle die beiden Gleichungen: $\Omega_1 = 0$, $\Omega_2 = 0$ dasselbe leisten (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-3-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-51}{S.~51}} und \mbox{\hyperlink{lie-tg-II-de-Kap-3-Satz-3}{Satz~3}}, \mbox{\hyperlink{lie-tg-II-de-S-54}{S.~54}}), so können wir sagen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{9} \textit{Ist eine Berührungstransformation des Raumes $x, y, z$ durch die eine Gleichung:}
\[
\Omega(x, y, z, x_1, y_1, z_1) = 0
\]
\textit{definirt, so führt sie den Punkt: $x = a$, $y = b$, $z = c$ in die Fläche: $\Omega(a,\allowbreak{} b,\allowbreak{} c,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0$ über und die Fläche: $\Omega(x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} a_1,\allowbreak{} b_1,\allowbreak{} c_1) = 0$ in den Punkt: $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$; ist sie dagegen durch die beiden Gleichungen:}
\[
\Omega_1(x, y, z, x_1, y_1, z_1) = 0, \qquad \Omega_2(x, y, z, x_1, y_1, z_1) = 0
\]
\textit{definirt, so verwandelt sie den Punkt: $x = a$, $y = b$, $z = c$ in die Curve:}
\[
\Omega_1(a, b, c, x_1, y_1, z_1) = 0, \qquad \Omega_2(a, b, c, x_1, y_1, z_1) = 0
\]
\textit{und die Curve:}
\[
\Omega_1(x, y, z, a_1, b_1, c_1) = 0, \qquad \Omega_2(x, y, z, a_1, b_1, c_1) = 0
\]
\textit{in den Punkt: $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$.}

\gesperrt{Beispiele}. Die Gleichung:
\[
\Omega = z + z_1 + xx_1 + yy_1 = 0
\]
\Folio{64}{Kapitel 3}{lie-II-contents}{\PrintNumber{64}{64}}definirt, wie wir auf \mbox{\hyperlink{lie-tg-II-de-S-52}{S.~52}} gesehen haben, eine Berührungstransformation. Bei dieser Transformation verwandeln sich die Elemente des Punktes: $x = a$, $y = b$, $z = c$ in die Elemente der Ebene:
\hypertarget{lie-tg-II-de-Kap-3-Eq-31}{}
\begin{equation}
z_1 + c + ax_1 + by_1 = 0 \tag{31}
\end{equation}
oder kürzer, der Punkt: $x = a$, $y = b$, $z = c$ verwandelt sich in diese Ebene. Andererseits geht die Ebene:
\hypertarget{lie-tg-II-de-Kap-3-Eq-32}{}
\begin{equation}
z + c_1 + a_1x + b_1y = 0 \tag{32}
\end{equation}
in den Punkt: $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$ über.

Bedenkt man, dass \hyperlink{lie-tg-II-de-Kap-3-Eq-31}{(31)} die Polarebene des Punktes: $x = a$, $y = b$, $z = c$ in Bezug auf die Fläche zweiten Grades:
\[
2z + x^2 + y^2 = 0
\]
ist und dass die Ebene \hyperlink{lie-tg-II-de-Kap-3-Eq-32}{(32)} in Bezug auf diese Fläche den Punkt: $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$ zum Pole hat, so kann man einfach sagen: \textit{bei der besprochenen Berührungstransformation verwandelt sich jeder Punkt in seine Polarebene und jede Ebene in ihren Pol in Bezug auf die Fläche zweiten Grades: $2z + x^2 + y^2 = 0$.}

Ferner definiren nach \mbox{\hyperlink{lie-tg-II-de-S-53}{S.~53}} auch die beiden Gleichungen:
\[
z + z_1 + xx_1 = 0, \qquad y - y_1 = 0
\]
eine Berührungstransformation. Bei derselben geht der Punkt: $x = a$, $y = b$, $z = c$ in die Gerade:
\[
z_1 + c + ax_1 = 0, \qquad y_1 - b = 0
\]
über. Diese Gerade ist der Schnitt der Ebene, welche durch den Punkt: $x = a$, $y = b$, $z = c$ parallel zur $zx$-Ebene gelegt werden kann, mit der \textit{Polarebene des Punktes in Bezug auf den Cylinder zweiten Grades:}
\[
2z + x^2 = 0.
\]
Andererseits geht die Gerade:
\[
z + c_1 + a_1x = 0, \qquad y - a_1 = 0
\Sic{2-K015}\]
in den Punkt: $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$ über, es verwandelt sich also jede zur $zx$-Ebene parallele Gerade in einen Punkt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{16}

Die Entwickelungen der beiden letzten Paragraphen wollen wir dadurch vervollständigen, dass wir der Pfaffschen Gleichung:
\[
dz - pdx - qdy = 0
\]
eine begriffliche Deutung geben. Damit erhalten wir zugleich eine anschauliche Vorstellung von dem Wesen der Elementmannigfaltigkeiten.

\Folio{65}{Kapitel 3}{lie-II-contents}{\PrintNumber{65}{65}}
Es sei eine Schaar von $\infty^1$ Elementen des Raumes $x, y, z$ vorgelegt, etwa in der Weise, dass $x, y, z, p, q$ als Functionen einer unabhängigen Veränderlichen $t$ dargestellt sind.

Betrachten wir irgend zwei unendlich benachbarte Werthe $t_0$ und $t_0 + \Delta t$ von $t$ und setzen wir nur voraus, dass die fünf Differentialquotienten $\frac{dx}{dt}$, $\frac{dy}{dt}$, $\frac{dz}{dt}$, $\frac{dp}{dt}$, $\frac{dq}{dt}$ für $t = t_0$ nicht sämmtlich verschwinden. Den Werthen $t_0$ und $t_0 + \Delta t$ entsprechen zwei unendlich benachbarte Elemente: $x_0,\allowbreak{} y_0,\allowbreak{} z_0,\allowbreak{} p_0,\allowbreak{} q_0$ und $x_0 + \Delta x,\allowbreak{} \allowbreak{}\cdots q_0 + \Delta q$, unsrer Schaar. Die Punkte dieser beiden Elemente weichen von einander um eine Grösse von der Ordnung des $\Delta t$ ab\Sic{2-K016}. Um eine Grösse von derselben Ordnung weicht im Allgemeinen auch der Punkt $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y,\allowbreak{} z_0 + \Delta z$ von der Ebene:
\[
\mathfrak{z} - z_0 = p_0(\mathfrak{x} - x_0) + q_0(\mathfrak{y} - y_0)
\]
des Elements $x_0,\allowbreak{} y_0,\allowbreak{} z_0,\allowbreak{} p_0,\allowbreak{} q_0$ ab; denn der Ausdruck:
\[
\Delta z - p_0\Delta x - q_0\Delta y,
\]
welcher als Mass dieser Abweichung aufgefasst werden kann, ist im Allgemeinen von erster Ordnung in $\Delta t$. Es kann jedoch vorkommen, dass der Ausdruck: $\Delta z - p_0\Delta x - q_0\Delta y$ von der zweiten Ordnung in $\Delta t$ wird. Dann weicht der Punkt $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y,\allowbreak{} z_0 + \Delta z$ von der Ebene des Elements $x_0,\allowbreak{} y_0,\allowbreak{} z_0,\allowbreak{} p_0,\allowbreak{} q_0$ nur um eine Grösse ab, welche unendlich klein ist im Vergleich zu der Abweichung der beiden Punkte $x_0, y_0, z_0$ und $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y,\allowbreak{} z_0 + \Delta z$ von einander. Wir sagen in diesem Falle, dass \textit{die beiden Elemente $x_0,\allowbreak{} y_0,\allowbreak{} z_0,\allowbreak{} p_0,\allowbreak{} q_0$ und $x_0 + \Delta x,\allowbreak{} \cdots$ unsrer Schaar vereinigt liegen.}

Diese Definition kann die folgende schärfere Fassung erhalten:

\textit{In der Schaar der $\infty^1$ Elemente:}
\[
x = \alpha(t), \quad y = \beta(t), \quad z = \gamma(t), \quad p = \pi(t), \quad q = \varkappa(t)
\]
\textit{liegt das Element $t_0$ mit dem unendlich benachbarten Elemente $t_0 + \Delta t$ der Schaar vereinigt, wenn der Ausdruck:}
\[
\frac{dz}{dt} - p\frac{dx}{dt} - q\frac{dy}{dt}
\]
\textit{für $t = t_0$ verschwindet, ohne dass $\frac{dx}{dt}$, $\frac{dy}{dt}$, $\frac{dz}{dt}$, $\frac{dp}{dt}$, $\frac{dq}{dt}$ alle fünf für $t = t_0$ den Werth Null erhalten.}

Verschwindet der Ausdruck $\frac{dz}{dt} - p\frac{dx}{dt} - q\frac{dy}{dt}$ für alle Werthe von $t$, so bildet die in Rede stehende Schaar von $\infty^1$ Elementen eine Element-$M_1$; demnach liegt in einer Element-$M_1$ jedes Element mit dem unendlich benachbarten vereinigt.

\Folio{66}{Kapitel 3}{lie-II-contents}{\PrintNumber{66}{66}}
Haben wir andrerseits eine Element-$M_2$, so bildet jede in derselben enthaltene Schaar von $\infty^1$ Elementen eine Element-$M_1$ und in dieser liegt jedes Element mit dem unendlich benachbarten vereinigt; wir können uns daher kürzer auch so ausdrücken: in einer Element-$M_2$ liegt jedes Element mit jedem unendlich benachbarten vereinigt.

Dass alle Elemente einer Fläche eine Element-$M_2$ bilden, beruht darauf, dass von der Tangentialebene dieser Fläche im Punkte $x, y, z$ jeder unendlich benachbarter
Punkt\Sic{2-R1.15} $x + dx,\allowbreak{} y + dy,\allowbreak{} z + dz$ der Fläche nur um eine Grösse abweicht, welche unendlich klein ist im Vergleich zu der Abweichung der beiden Punkte $x, y, z$ und $x + dx,\allowbreak{} y + dy,\allowbreak{} z + dz$ von einander. Aehnliches gilt, wenn die Element-$M_2$ aus allen Elementen einer Curve oder eines Punktes besteht.

Mit Benutzung des Begriffs der vereinigten Lage zweier unendlich benachbarter Elemente können wir die \textit{Berührungstransformationen} des Raumes $x, y, z$ geradezu definiren als \textit{diejenigen Elementtransformationen, welche unendlich benachbarte vereinigt liegende Elemente in ebensolche überführen,} ferner \textit{eine Elementmannigfaltigkeit als eine solche Schaar von Elementen, in welcher jedes Element mit jedem unendlich benachbarten Elemente der Schaar vereinigt liegt.}

Der früher abgeleitete Satz, dass eine Berührungstransformation jede Elementmannigfaltigkeit in eine Elementmannigfaltigkeit verwandelt, erscheint als selbstverständlich, wenn die soeben aufgestellten Definitionen zu Grunde gelegt werden.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{17}

Haben zwei Element-$M_2$ ein und nur ein Element gemein, so sind die ihnen entsprechenden Punktgebilde entweder zwei Flächen, die sich in einem Punkte berühren, oder eine Fläche und eine Curve von derselben Beschaffenheit oder eine Fläche und ein Punkt auf ihr oder endlich zwei sich schneidende Curven. Haben dagegen die beiden Element-$M_2$ gerade $\infty^1$ Elemente gemein, so entsprechen ihnen entweder zwei Flächen, welche sich längs einer Curve berühren, oder eine Fläche und eine auf ihr liegende Curve, (oder eine Fläche mit einem ihrer Doppelpunkte) oder zwei Curven, die sich in einem Punkte berühren, oder endlich eine Curve und ein Punkt auf ihr; die gemeinsamen $\infty^1$ Elemente bilden in jedem dieser Fälle eine Element-$M_1$.

Führen wir nun eine Berührungstransformation aus, so gehen zwei Element-$M_2$, welche ein Element oder $\infty^1$ solche gemein haben, in zwei Element-$M_2$ über, die in derselben Beziehung stehen. Folglich verwandelt jede Berührungstransformation zwei Flächen, die sich in \textit{einem} Punkte berühren, entweder in zwei Flächen von derselben
\Folio{67}{Kapitel 3}{lie-II-contents}{\PrintNumber{67}{67}}Beschaffenheit oder in eine Fläche und eine Curve, die sich in einem Punkte berühren, oder in eine Fläche und einen Punkt darauf oder in zwei sich schneidende Curven. Dagegen führt sie zwei Flächen, die sich längs einer Curve berühren, entweder in zwei ebensolche Flächen über oder in eine Fläche mit einer Curve darauf oder u. s. w.

Jetzt können wir uns rein geometrisch klar machen, in welcher Weise eine vorgelegte Berührungstransformation die \textit{Punkt}mannigfaltigkeiten des Raumes transformirt.

Zunächst wollen wir annehmen, dass sich aus den Gleichungen der Berührungstransformation nur eine Relation:
\[
\Omega(x, y, z, x_1, y_1, z_1) = 0
\]
zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein ableiten lässt.

Ertheilen wir $x, y, z$ die festen Werthe: $x^0, y^0, z^0$, betrachten wir also die $\infty^2$ Elemente $x, y, z, p, q$ des Punktes: $x = x^0,\allowbreak{} y = y^0,\allowbreak{} z = z^0$, so erhalten wir als Ort der entsprechenden Elemente: $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ die Fläche:
\[
\Omega(x^0, y^0, z^0, x_1, y_1, z_1) = 0.
\]
\textit{Unsere Berührungstransformation verwandelt demnach den Punkt $x^0, y^0, z^0$ in die Fläche $\Omega(x^0,\allowbreak{} y^0,\allowbreak{} z^0,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0$. Umgekehrt verwandelt sie die Fläche:}
\[
\Omega(x, y, z, x_1^0, y_1^0, z_1^0) = 0
\]
\textit{in den Punkt: $x_1 = x_1^0,\allowbreak{} y_1 = y_1^0,\allowbreak{} z_1 = z_1^0$.}

Das bemerkten wir ja schon in \mbox{\hyperlink{lie-tg-II-de-Kap-3-Satz-9}{Satz~9}}, \mbox{\hyperlink{lie-tg-II-de-S-63}{S.~63}}.

Wollen wir zu einer beliebigen Fläche: $\varphi(x, y, z) = 0$ die Punktmannigfaltigkeit $\varphi_1(x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0,\allowbreak{} \cdots$ finden, in welche sie von unsrer Berührungstransformation übergeführt wird, so können wir in verschiedenen Weisen verfahren.

Ist $x^0, y^0, z^0$ irgend ein Punkt der Fläche $\varphi = 0$, so berührt die Bildfläche: $\Omega(x^0,\allowbreak{} y^0,\allowbreak{} z^0,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0$ desselben die gesuchte Punktmannigfaltigkeit $\varphi_1(x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0,\allowbreak{} \cdots$; \textit{also ist die letztere nichts anderes als die Umhüllungsfigur der $\infty^2$ Flächen:}
\[
\Omega(x^0, y^0, z^0, x_1, y_1, z_1) = 0,
\]
wo die drei Parameter $x^0, y^0, z^0$ an die Bedingung: $\varphi(x^0,\allowbreak{} y^0,\allowbreak{} z^0) = 0$ gebunden sind. Man erhält daher die gesuchte Punktmannigfaltigkeit $\varphi_1 = 0,\allowbreak{} \cdots$, wenn man alle zweireihigen Determinanten der beiden Gleichungen:
\begin{align*}
\frac{\partial \Omega(x^0 \cdots z_1)}{\partial x^0} dx^0 + \frac{\partial \Omega}{\partial y^0} dy^0 + \frac{\partial \Omega}{\partial z^0} dz^0 &= 0 \\
\frac{\partial \varphi(x^0, y^0, z^0)}{\partial x^0} dx^0 + \frac{\partial \varphi}{\partial y^0} dy^0 + \frac{\partial \varphi}{\partial z^0} dz^0 &= 0
\end{align*}
\Folio{68}{Kapitel 3}{lie-II-contents}{\PrintNumber{68}{68}}der Null gleich setzt und aus den so gefundenen Relationen:
\[
\frac{\dfrac{\partial \Omega(x^0 \cdots z_1)}{\partial x^0}}{\dfrac{\partial \varphi(x^0, y^0, z^0)}{\partial x^0}} = \frac{\dfrac{\partial \Omega}{\partial y^0}}{\dfrac{\partial \varphi}{\partial y^0}} = \frac{\dfrac{\partial \Omega}{\partial z^0}}{\dfrac{\partial \varphi}{\partial z^0}}
\]
mit Hülfe von $\varphi(x^0,\allowbreak{} y^0,\allowbreak{} z^0) = 0$ und $\Omega(x^0 \allowbreak{}\cdots z_1) = 0$ die Grössen $x^0, y^0, z^0$ fortschafft.

Ein anderes Verfahren ist das folgende:

Die gegebene Fläche $\varphi(x, y, z) = 0$ wird von gewissen der Flächen
\[
\Omega(x, y, z, x_1^0, y_1^0, z_1^0) = 0
\]
berührt und diese Flächen gehen bei unsrer Berührungstransformation in die Punkte der gesuchten Bildmannigfaltigkeit von $\varphi = 0$ über. Folglich sind die Relationen, welche zwischen $x_1^0, y_1^0, z_1^0$ bestehen müssen, damit die Fläche $\Omega(x \allowbreak{}\cdots z_1^0) = 0$ die Fläche $\varphi = 0$ berührt, eben die Gleichungen der gesuchten Punktmannigfaltigkeit. Man findet diese Relationen, wenn man $x, y, z$ aus den Gleichungen:
\[
\frac{\dfrac{\partial \Omega(x \cdots z_1^0)}{\partial x}}{\dfrac{\partial \varphi(x, y, z)}{\partial x}} = \frac{\dfrac{\partial \Omega}{\partial y}}{\dfrac{\partial \varphi}{\partial y}} = \frac{\dfrac{\partial \Omega}{\partial z}}{\dfrac{\partial \varphi}{\partial z}}
\]
mit Hülfe von $\varphi(x, y, z) = 0$ und $\Omega(x \allowbreak{}\cdots z_1^0) = 0$ eliminirt. Das Ergebniss ist natürlich dasselbe wie vorhin.

Wir können endlich rein analytisch zu Werke gehen.

Unsre Berührungstransformation wird dargestellt durch die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-3-Eq-33}{}
\begin{equation}\tag{33}
\left\{
\begin{gathered}
\Omega(x \cdots z_1) = 0, \quad \frac{\partial \Omega}{\partial x} + p \frac{\partial \Omega}{\partial z} = 0, \quad \frac{\partial \Omega}{\partial y} + q \frac{\partial \Omega}{\partial z} = 0 \\
\frac{\partial \Omega}{\partial x_1} + p_1 \frac{\partial \Omega}{\partial z_1} = 0, \quad \frac{\partial \Omega}{\partial y_1} + q_1 \frac{\partial \Omega}{\partial z_1} = 0.
\end{gathered}
\right.
\end{equation}
Die $\infty^2$ Elemente der Fläche $\varphi = 0$ sind definirt durch:
\hypertarget{lie-tg-II-de-Kap-3-Eq-34}{}
\begin{equation}\tag{34}
\varphi(x, y, z) = 0, \quad \frac{\partial \varphi}{\partial x} + p \frac{\partial \varphi}{\partial z} = 0, \quad \frac{\partial \varphi}{\partial y} + q \frac{\partial \varphi}{\partial z} = 0.
\end{equation}
Eliminirt man nun aus \hyperlink{lie-tg-II-de-Kap-3-Eq-33}{(33)} und \hyperlink{lie-tg-II-de-Kap-3-Eq-34}{(34)} die Grössen $x, y, z, p, q$, so erhält man die Gleichungen der Element-$M_2$, in welche die Element-$M_2$ \hyperlink{lie-tg-II-de-Kap-3-Eq-34}{(34)} übergeht. Eliminirt man endlich noch $p_1$ und $q_1$, so ergeben sich die Gleichungen der Punktmannigfaltigkeit, in welche sich die Fläche $\varphi = 0$ verwandelt. Man sieht sofort, dass diese Methode auf dieselben Rechnungen führt, wie die beiden ersten.

Ist endlich eine Curve vorgelegt, so findet man die Punktmannigfaltigkeit, in welche sie übergeht, folgendermassen:

Die Curve hat mit jedem ihrer $\infty^1$ Punkte gerade $\infty^1$ Elemente
\Folio{69}{Kapitel 3}{lie-II-contents}{\PrintNumber{69}{69}}gemein; ihre $\infty^1$ Punkte verwandeln sich aber in $\infty^1$ Flächen der Schaar: $\Omega(x^0,\allowbreak{} y^0,\allowbreak{} z^0,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0$, also geht die Curve über in die Umhüllungsfigur dieser $\infty^1$ Flächen.

Umgekehrt verwandelt sich die Umhüllungsfigur von irgend $\infty^1$ Flächen der Schaar: $\Omega(x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1^0,\allowbreak{} y_1^0,\allowbreak{} z_1^0) = 0$ stets in eine Curve.

\gesperrt{Beispiele}. Die Berührungstransformation, welche durch die Gleichung:
\[
\Omega = z + z_1 + xx_1 + yy_1 = 0
\]
definirt ist, verwandelt, wie auf \mbox{\hyperlink{lie-tg-II-de-S-64}{S.~64}} gezeigt wurde, jeden Punkt $x, y, z$ in seine Polarebene in Bezug auf die Fläche zweiten Grades:
\[
2z + x^2 + y^2 = 0.
\]
Infolgedessen verwandelt sie überhaupt jede Punktfigur in ihre Polarfigur in Bezug auf diese Fläche. Im Allgemeinen geht eine Fläche wieder in eine Fläche über, nur die abwickelbaren Flächen verwandeln sich in Curven, die Ebenen insbesondere in Punkte. Curven gehen im Allgemeinen in abwickelbare Flächen über, nur die Geraden verwandeln sich in Curven, nämlich wieder in Gerade.

Man sieht, dass die betreffende Berührungstransformation nichts anderes ist, als die \textit{Poncelet}sche Transformation durch reciproke Polaren, welche übrigens schon vor \textit{Poncelet} von \textit{Legendre} benutzt worden ist.

Auch die auf \mbox{\hyperlink{lie-tg-II-de-S-52}{S.~52}} angegebene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-3-Eq-16}{(16)}, welche durch die Gleichung:
\[
(x - x_1)x_1 + (y - y_1)y_1 + (z - z_1)z_1 = 0
\]
definirt war, ist eine sehr bekannte Transformation, sie verwandelt nämlich jede Fläche: $\varphi(x, y, z) = 0$ in ihre \textit{Fusspunktfläche} in Bezug auf den Coordinatenanfang.

Untersuchen wir jetzt eine Berührungstransformation, aus deren Gleichungen sich gerade zwei unabhängige Relationen
\[
\Omega_1(x, y, z, x_1, y_1, z_1) = 0, \qquad \Omega_2(x, y, z, x_1, y_1, z_1) = 0
\]
zwischen $x, y, z$ und $x_1, y_1, z_1$ allein ableiten lassen.

Den Elementen durch den Punkt $x^0, y^0, z^0$ ordnet diese Berührungstransformation nach \mbox{\hyperlink{lie-tg-II-de-Kap-3-Satz-9}{Satz~9}}, \mbox{\hyperlink{lie-tg-II-de-S-63}{S.~63}} die Elemente der Curve:
\[
\Omega_1(x^0, y^0, z^0, x_1, y_1, z_1) = 0, \qquad \Omega_2(x^0 \cdots z_1) = 0
\]
zu, \textit{sie verwandelt also den Punkt $x^0, y^0, z^0$ in die soeben genannte Curve; dementsprechend führt sie die Curve:}
\[
\Omega_1(x, y, z, x_1^0, y_1^0, z_1^0) = 0, \qquad \Omega_2(x \cdots z_1^0) = 0
\]
\textit{in den Punkt mit den Coordinaten $x_1^0, y_1^0, z_1^0$ über.}

\Folio{70}{Kapitel 3}{lie-II-contents}{\PrintNumber{70}{70}}
Die $\infty^2$ Punkte $x^0, y^0, z^0$ einer vorgelegten Fläche $\varphi(x, y, z) = 0$ gehen bei unsrer Berührungstransformation in $\infty^2$ Curven über, deren analytischer Ausdruck die beiden Gleichungen:
\[
\Omega_1(x^0, y^0, z^0, x_1, y_1, z_1) = 0, \qquad \Omega_2(x^0 \cdots z_1) = 0
\]
sind, in welchen zwischen den drei Parametern $x^0, y^0, z^0$ die Relation $\varphi(x^0,\allowbreak{} y^0,\allowbreak{} z^0) = 0$ besteht. Jede dieser $\infty^2$ Curven berührt die Punktmannigfaltigkeit, in welche die Fläche $\varphi = 0$ bei der Berührungstransformation verwandelt wird, folglich \textit{haben unsre $\infty^2$ Curven eine Umhüllungsfigur (Fläche, Curve oder Punkt), eben die Figur, in welche die Fläche $\varphi = 0$ übergeht.}

Man kann aber auch so verfahren: Unter den Curven der Schaar:
\[
\Omega_1(x, y, z, x_1^0, y_1^0, z_1^0) = 0, \qquad \Omega_2(x \cdots z_1^0) = 0
\]
giebt es gewisse, welche die Fläche $\varphi = 0$ berühren; dieselben werden durch Relationen zwischen den Parametern $x_1^0, y_1^0, z_1^0$ definirt; bei der Berührungstransformation verwandeln sich die betreffenden Curven in die Punkte derjenigen Punktmannigfaltigkeit, in welche die Fläche $\varphi = 0$ übergeht, also sind die eben definirten Relationen zwischen $x^0, y^0, z^0$\Sic{2-K017}
die Gleichungen dieser Punktmannigfaltigkeit.

Endlich sei eine Curve gegeben. Dieselbe hat mit jedem ihrer $\infty^1$ Punkte $\infty^1$ Elemente gemein, die Punktmannigfaltigkeit, in welche sie übergeht, ist daher die Umhüllungsfigur derjenigen $\infty^1$ Curven, in welche sich ihre $\infty^1$ Punkte verwandeln. Oder auch so: die vorgelegte Curve wird von gewissen unter den Curven:
\hypertarget{lie-tg-II-de-Kap-3-Eq-A}{}
\begin{equation}\tag{A}
\Omega_1(x, y, z, x_1^0, y_1^0, z_1^0) = 0, \qquad \Omega_2(x \cdots z_1^0) = 0
\end{equation}
geschnitten; diese Curven gehen in die Punkte der Bildmannigfaltigkeit über, man erhält also die Gleichungen dieser Mannigfaltigkeit, wenn man diejenigen Relationen zwischen $x_1^0, y_1^0, z_1^0$ aufstellt, welche bestehen müssen, damit die Curve \hyperlink{lie-tg-II-de-Kap-3-Eq-A}{(A)} die vorgelegte Curve schneidet.

\gesperrt{Beispiel}. Die Berührungstransformation, welche durch die beiden Gleichungen:
\[
z + z_1 + xx_1 = 0, \qquad y - y_1 = 0
\]
definirt wird (vgl. \mbox{\hyperlink{lie-tg-II-de-S-53}{S.~53}} und \mbox{\hyperlink{lie-tg-II-de-S-64}{S.~64}}), führt jeden Punkt in eine Gerade über; eine Curve verwandelt sie im Allgemeinen in eine geradlinige Fläche, welche die unendlich ferne Gerade der $zx$-Ebene enthält; endlich geht eine Fläche in die Brennfigur eines gewissen Strahlensystems über, also im Allgemeinen wieder in eine Fläche; man kann insbesondere diejenigen Flächen, welche in Curven übergehen, sehr leicht angeben.

\Folio{71}{Kapitel 3}{lie-II-contents}{\PrintNumber{71}{71}}
Bemerkenswerth ist die eben besprochene Berührungstransformation u. A. deswegen, weil sie ein-eindeutig ist.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{18}

Zur Vorbereitung auf die Entwickelungen des nächsten Kapitels wollen wir hier einige Bemerkungen anfügen, welche sich auf das Problem der Integration der partiellen Differentialgleichung erster Ordnung:
\hypertarget{lie-tg-II-de-Kap-3-Eq-35}{}
\begin{equation}
\Phi\left(x, y, z, \frac{\partial z}{\partial x}, \frac{\partial z}{\partial y}\right) = 0 \tag{35}
\end{equation}
beziehen.

Setzt man, wie es üblich ist:
\[
\frac{\partial z}{\partial x} = p, \quad \frac{\partial z}{\partial y} = q,
\]
so erhält die partielle Differentialgleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-35}{(35)} die Form
\hypertarget{lie-tg-II-de-Kap-3-Eq-35p}{}
\begin{equation}
\Phi(x, y, z, p, q) = 0, \tag{35$'$}
\end{equation}
und \textit{das Problem ihrer Integration}, wie es gewöhnlich aufgefasst wird, kommt darauf hinaus, alle Gleichungensysteme von der Form:
\hypertarget{lie-tg-II-de-Kap-3-Eq-36}{}
\begin{equation}
z - F(x, y) = 0, \quad p - \frac{\partial F}{\partial x} = 0, \quad q - \frac{\partial F}{\partial y} = 0 \tag{36}
\end{equation}
zu bestimmen, welche die Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-35p}{(35')} umfassen. Ist ein derartiges Gleichungensystem gefunden, so wird die Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-35p}{(35')} bei der Substitution:
\[
z = F(x, y), \quad p = \frac{\partial F}{\partial x}, \quad q = \frac{\partial F}{\partial y}
\]
identisch erfüllt; bei derselben Substitution wird aber auch die \textit{Pfaff}'sche Gleichung $dz - pdx - qdy = 0$ identisch befriedigt.

Das Integrationsproblem einer Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-35}{(35)} kann daher durch das allgemeinere Problem ersetzt werden: \textit{man soll alle dreigliedrigen Gleichungensysteme:}
\[
\Phi_1(x, y, z, p, q) = 0, \quad \Phi_2(x, y, z, p, q) = 0, \quad \Phi_3(x, y, z, p, q) = 0
\]
\textit{finden, welche die Pfaffsche Gleichung: $dz - pdx - qdy = 0$ befriedigen und dabei die Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-35p}{(35')} umfassen;} geometrisch ausgesprochen: \textit{Unter den $\infty^5$ Flächenelementen $x, y, z, p, q$ des Raumes $x, y, z$ ist durch die Gleichung: $\Phi(x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} p,\allowbreak{} q) = 0$ eine Schaar von $\infty^4$ Elementen definirt; man soll alle Element-$M_2$ finden, deren Elemente dieser Schaar von $\infty^4$ Elementen angehören,} kürzer: \textit{man soll alle Element-$M_2$ der Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-35p}{(35')} finden.}

Um den Unterschied zwischen dieser Formulirung des Integrationsproblems und der gewöhnlichen klar zu machen, entwickeln wir zunächst
\Folio{72}{Kapitel 3}{lie-II-contents}{\PrintNumber{72}{72}}die Integrationstheorie einer \textit{linearen} partiellen Differentialgleichung erster Ordnung:
\hypertarget{lie-tg-II-de-Kap-3-Eq-37}{}
\begin{equation}
X(x, y, z) \mathbin{.} p + Y(x, y, z) \mathbin{.} q - Z(x, y, z) = 0 \tag{37}
\end{equation}
in ihren Hauptzügen.

Unter den $\infty^4$ Elementen $x, y, z, p, q$, welche die Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-37}{(37)} definirt, betrachten wir die $\infty^1$, welche einen und denselben Punkt: $x, y, z$ haben. Die $\infty^1$ Ebenen:
\[
p(\mathfrak{x} - x) + q(\mathfrak{y} - y) - (\mathfrak{z} - z) = 0
\]
dieser $\infty^1$ Elemente bilden ein Büschel, dessen Axe die Gerade:
\[
\frac{\mathfrak{x} - x}{X(x, y, z)} = \frac{\mathfrak{y} - y}{Y(x, y, z)} = \frac{\mathfrak{z} - z}{Z(x, y, z)}
\]
ist. Denken wir uns nun jedem Punkte $x, y, z$ des Raumes die Axe des zugehörigen Büschels als Fortschreitungsrichtung zugeordnet, so erhalten wir als analytische Definition der betreffenden Fortschreitungsrichtungen ein simultanes System von gewöhnlichen Differentialgleichungen, nämlich das folgende:
\hypertarget{lie-tg-II-de-Kap-3-Eq-38}{}
\begin{equation}
\frac{dx}{X(x, y, z)} = \frac{dy}{Y(x, y, z)} = \frac{dz}{Z(x, y, z)}. \tag{38}
\end{equation}
Es liegt auf der Hand, dass jedes Flächenelement $x, y, z, p, q$ einer jeden Integralcurve dieses simultanen Systems der Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-37}{(37)} genügt; folglich \textit{sind die $\infty^2$ Integralcurven des Systems \hyperlink{lie-tg-II-de-Kap-3-Eq-38}{(38)}, als Elementmannigfaltigkeiten aufgefasst, Element-$M_2$ der Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-37}{(37)}.}

Greift man unter den $\infty^2$ Integralcurven von \hyperlink{lie-tg-II-de-Kap-3-Eq-38}{(38)} nach irgend einem analytischen Gesetz $\infty^1$ verschiedene heraus, so genügen offenbar auch alle Elemente der von diesen $\infty^1$ Curven gebildeten Fläche wiederum der Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-37}{(37)}; die betreffende Fläche ist daher eine Element-$M_2$ der Gleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-37}{(37)}.

Das stimmt mit dem von \textit{Lagrange} herrührenden Satze, dass jede Fläche, welche von $\infty^1$ Integralcurven des Systems \hyperlink{lie-tg-II-de-Kap-3-Eq-38}{(38)} erzeugt ist, eine Integralfläche der partiellen Differentialgleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-37}{(37)} ist. Es wäre jetzt leicht noch den ebenfalls von \textit{Lagrange} herrührenden Satz zu beweisen, dass man in dieser Weise alle Integralflächen von \hyperlink{lie-tg-II-de-Kap-3-Eq-37}{(37)} findet; doch wollen wir darauf nicht näher eingehen.

Wir haben gesehen, dass es unter den Element-$M_2$ einer linearen partiellen Differentialgleichung erster Ordnung \hyperlink{lie-tg-II-de-Kap-3-Eq-37}{(37)} immer $\infty^2$ solche giebt, die als Punktgebilde betrachtet Curven sind; es sind das ja die $\infty^2$ Integralcurven des simultanen Systems \hyperlink{lie-tg-II-de-Kap-3-Eq-38}{(38)}.\EDNote{fn15}{72}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1871; Göttinger Nachrichten 1872; Math. Ann. Bd. V.}

\Folio{73}{Kapitel 3}{lie-II-contents}{\PrintNumber{73}{73}}
Ist umgekehrt eine partielle Differentialgleichung erster Ordnung so beschaffen, dass es unter ihren Element-$M_2$ $\infty^2$ Curven giebt, welche den ganzen Raum erfüllen, so ist diese Differentialgleichung, wie man sich leicht überzeugt, eine lineare. Das Vorhandensein von $\infty^2$ derartigen Element-$M_2$ ist also für die linearen partiellen Differentialgleichungen erster Ordnung charakteristisch.

Nach \textit{Lagranges} Auffassung gilt eine Gleichung von der Form:
\[
F(x, y, z, p, q) = 0
\]
nur dann als eine Differentialgleichung, wenn sie wenigstens eine der beiden Grössen: $p, q$ enthält.

Von dem Standpunkte aus, den wir hier eingenommen haben, erscheinen die von $p$ und $q$ freien Gleichungen mit den andern, welche wenigstens eine der beiden Grössen $p, q$ enthalten, vollkommen gleichberechtigt. Denn auch jede Gleichung von der Form: $F(x, y, z) = 0$ bestimmt unter den $\infty^5$ Elementen des Raumes eine Schaar von $\infty^4$, nämlich die Schaar aller Elemente, deren Punkte auf der Fläche: $F(x, y, z) = 0$ liegen. Aber allerdings sind die Gleichungen von der Form: $F(x, y, z) = 0$ insofern ausgezeichnet, als man für jede solche Gleichung ohne Weiteres alle ihre Element-$M_2$ angeben kann. Eine Element-$M_2$ der Gleichung $F(x, y, z) = 0$ ist nämlich \textit{erstens} die Fläche: $F(x, y, z) = 0$, \textit{zweitens} jeder Punkt auf dieser Fläche und \textit{drittens} jede Curve dieser Fläche. Es leuchtet ein, dass damit alle Element-$M_2$ der Gleichung $F(x, y, z) = 0$ angegeben sind.

Endlich noch einige Bemerkungen über Systeme von partiellen Differentialgleichungen erster Ordnung im gewöhnlichen Raume.

Ist ein zweigliedriges Gleichungensystem von der Form:
\hypertarget{lie-tg-II-de-Kap-3-Eq-39}{}
\begin{equation}
F_1(x, y, z, p, q) = 0, \quad F_2(x, y, z, p, q) = 0 \tag{39}
\end{equation}
vorgelegt, so sind drei Fälle möglich: entweder ist das Gleichungensystem nach $p$ und $q$ auflösbar oder es ist zwar nicht danach auflösbar, aber es enthält doch wenigstens eine der beiden Grössen $p, q$, oder endlich es ist überhaupt von $p$ und $q$ frei.

Betrachten wir zunächst den \textit{ersten} Fall und denken wir uns die Auflösung nach $p$ und $q$ ausgeführt:
\hypertarget{lie-tg-II-de-Kap-3-Eq-40}{}
\begin{equation}
p = \Pi(x, y, z), \quad q = K(x, y, z). \tag{40}
\end{equation}
Diese Gleichungen definiren $\infty^3$ Flächenelemente, unter denen jedem Punkte eines zugeordnet ist. Wenn nun die totale Differentialgleichung:
\hypertarget{lie-tg-II-de-Kap-3-Eq-41}{}
\begin{equation}
dz - \Pi dx - Kdy = 0 \tag{41}
\end{equation}
\Folio{74}{Kapitel 3}{lie-II-contents}{\PrintNumber{74}{74}}unbeschränkt integrabel ist, so besteht eine Identität von der Form:
\[
dz - \Pi dx - Kdy \equiv \varrho(x, y, z) \mathbin{.} d\varphi(x, y, z)
\]
und die Elemente einer jeden der $\infty^1$ Flächen: $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \text{const.}$ erfüllen die beiden Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-40}{(40)}; anders ausgesprochen: die $\infty^3$ Elemente, welche durch das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-3-Eq-40}{(40)} bestimmt sind, ordnen sich zu $\infty^1$ Element-$M_2$ zusammen. Wenn dagegen die totale Differentialgleichung \hyperlink{lie-tg-II-de-Kap-3-Eq-41}{(41)} nicht unbeschränkt integrabel ist, so lassen sich die besprochenen $\infty^3$ Elemente nicht zu $\infty^1$ Element-$M_2$ zusammenordnen.

Wir kommen jetzt zum \textit{zweiten} Fall, in welchem das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-3-Eq-39}{(39)} sich auf die Form:
\hypertarget{lie-tg-II-de-Kap-3-Eq-42}{}
\begin{equation}
\Phi(x, y, z) = 0, \quad \Omega(x, y, z, p, q) = 0 \tag{42}
\end{equation}
bringen lässt, wo das $\Omega$ jedenfalls eine der beiden Grössen $p, q$ enthält. Die Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-42}{(42)} definiren $\infty^3$ Elemente, deren Punkte die Fläche: $\Phi = 0$ erfüllen und zwar gehen durch jeden Punkt der Fläche $\infty^1$ derartige Elemente. Bilden nun die Ebenen dieser $\infty^1$ Elemente jedesmal ein Büschel, dessen Axe die Fläche: $\Phi = 0$ berührt, so giebt es auf der Fläche: $\Phi = 0$ $\infty^1$ Curven, welche in jedem ihrer Punkte die Axe des zu dem Punkte gehörigen Büschels von Elementen zur Tangente haben. Die so definirten $\infty^1$ Curven sind dann $\infty^1$ Element-$M_2$, deren Elemente die beiden Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-42}{(42)} erfüllen; zugleich ist offenbar die Fläche: $\Phi = 0$ selbst eine Element-$M_2$ von dieser Beschaffenheit. Umgekehrt: wenn die $\infty^3$ durch \hyperlink{lie-tg-II-de-Kap-3-Eq-42}{(42)} definirten Elemente sich zu $\infty^1$ Element-$M_2$ zusammenordnen, so sind diese Element-$M_2$ nothwendig Curven, welche auf der Fläche $\Phi = 0$ liegen, und es ordnen sich in Folge dessen die $\infty^3$ besprochenen Elemente in $\infty^2$ Büschel, deren Axen die Fläche: $\Phi = 0$ berühren.

Uebrig bleibt der \textit{dritte} Fall, in welchem das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-3-Eq-39}{(39)} $p$ und $q$ gar nicht enthält und daher die Form besitzt:
\hypertarget{lie-tg-II-de-Kap-3-Eq-43}{}
\begin{equation}
F_1(x, y, z) = 0, \quad F_2(x, y, z) = 0. \tag{43}
\end{equation}
Die $\infty^3$ Elemente, welche durch diese Gleichungen bestimmt sind, lassen sich auch definiren als diejenigen $\infty^3$ Elemente, deren Punkte auf der Curve: $F_1 = 0, F_2 = 0$ liegen. Sie ordnen sich immer in $\infty^1$ Element-$M_2$ zusammen, nämlich die $\infty^1$ Punkte dieser Curve sind sämmtlich Element-$M_2$, welche den Gleichungen \hyperlink{lie-tg-II-de-Kap-3-Eq-43}{(43)} genügen; eine solche Element-$M_2$ ist übrigens auch die Curve: $F_1 = 0, F_2 = 0$ selbst.

Endlich bestimmt ein dreigliedriges Gleichungensystem von der Form:
\[
F_1(x, y, z, p, q) = 0, \quad F_2(x, y, z, p, q) = 0, \quad F_3(x, y, z, p, q) = 0
\]
gerade $\infty^2$ Elemente, welche natürlich nur bei besonderer \Folio{75}{Kapitel 3}{lie-II-contents}{\PrintNumber{75}{75}}Beschaffenheit der Functionen $F_1, F_2, F_3$ eine Element-$M_2$ bilden. Diese Element-$M_2$ ist dann entweder eine Fläche, oder eine Curve oder ein Punkt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{19}

Die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-3-Eq-44}{}
\begin{equation}
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q \tag{44}
\end{equation}
mögen eine Berührungstransformation darstellen.

Verstehen wir unter $a, b, c$ irgend welche Constanten, so bestimmen die Gleichungen:
\[
X(x, y, z, p, q) = a, \quad Y = b, \quad Z = c,
\]
diejenigen $\infty^2$ Flächenelemente, welche bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-3-Eq-44}{(44)} in die $\infty^2$ Elemente des Punktes: $x_1 = a,\allowbreak{} y_1 = b,\allowbreak{} z_1 = c$ übergehen (vgl. \mbox{\hyperlink{lie-tg-II-de-S-62}{S.~62}} f.), sie bestimmen also die $\infty^2$ Elemente einer Element-$M_2$. Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{10} \textit{Ist:}
\[
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q
\]
\textit{eine Berührungstransformation des Raumes $x, y, z$, so stellt das Gleichungensystem:}
\[
X(x, y, z, p, q) = a, \quad Y = b, \quad Z = c
\]
\textit{stets eine Element-$M_2$ dieses Raumes dar, welche festen Werthe man auch den $a, b, c$ ertheilen mag. Diese Element-$M_2$ wird von der Berührungstransformation in den Punkt: $x_1 = a,\allowbreak{} y_1 = b,\allowbreak{} z_1 = c$ übergeführt.}

Hiermit haben wir eine bemerkenswerthe analytische Darstellung für die $\infty^3$ Element-$M_2$, welche von der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-3-Eq-44}{(44)} in die $\infty^3$ Punkte $x_1, y_1, z_1$ des Raumes übergeführt werden. Die betreffenden $\infty^3$ Element-$M_2$ sind als Punktgebilde entweder Flächen oder Curven oder Punkte, je nach der Zahl der unabhängigen Relationen zwischen $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ allein, welche aus den Gleichungen: $x_1 = X,\allowbreak{} y_1 = Y,\allowbreak{} z_1 = Z$ durch Elimination von $p$ und $q$ folgen.

Wir zeigen später, dass man stets eine Berührungstransformation erhält, wenn man $\infty^3$ Element-$M_2$ des Raumes $x, y, z$ nimmt, deren Elemente $x, y, z, p, q$ keine Relation von der Form: $F(x, y, z, p, q) = 0$ befriedigen, und wenn man diesen $\infty^3$ Element-$M_2$ die $\infty^3$ Punkte $x_1, y_1, z_1$ des Raumes nach irgend einem analytischen Gesetze derart zuordnet, dass jeder Element-$M_2$ ein Punkt und jedem Punkte eine Element-$M_2$ entspricht. Es giebt dann immer eine und nur eine Berührungstransformation, welche jede der gewählten $\infty^3$ Element-$M_2$ in den zugeordneten Punkt überführt.

Den Beweis hierfür werden wir später bringen, ebenso die Ableitung
\Folio{76}{Kapitel 3}{lie-II-contents}{\PrintNumber{76}{76}}gewisser Differentialgleichungen, durch welche die Functionen $X, Y, Z, P, Q$ in einer beliebigen Berührungstransformation \hyperlink{lie-tg-II-de-Kap-3-Eq-44}{(44)} verknüpft sind.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{20}

\begin{kleindruck}
Hier mögen noch einige interessante specielle Theorien angedeutet werden.\EDNote{fn16}{76}{*)}{Vgl. \gesperrt{Lie}, Over en Classe geometriske Transformationer, Verhandlungen der Ges. d. W. zu Christiania 1871 und Ueber Complexe insbesondere Linien- und Kugel-Complexe, Math. Ann. Bd. V. Diese Abhandlungen enthalten eine eingehende wenn auch kurzgefasste \textit{geometrische} Theorie der Berührungstransformationen des Raumes; unter Anderem entwickeln sie die Haupteigenschaften einer merkwürdigen Berührungstransformation, welche gerade Linien in Kugeln verwandelt. Diese Transformation und die \textit{Poncelet}sche Transformation durch reciproke Polaren sind die wichtigsten Berührungstransformationen des Raumes.} Dieselben werden aber in den folgenden Kapiteln \textit{nicht benutzt}.

Geht bei einer Berührungstransformation eine bestimmte Fläche $F$ wieder in eine Fläche $F_1$ über, so entspricht jedem Punkte von $F$ ein bestimmter Punkt von $F_1$, jeder Curve auf $F$ entspricht also eine Curve auf $F_1$. Man kann daher zum Beispiel nach allen Berührungstransformationen fragen, bei welchen den Haupttangentencurven einer Fläche stets die Haupttangentencurven der transformirten Fläche entsprechen.

Bei einer Berührungstransformation von der verlangten Beschaffenheit geht jede Gerade $g$, welche auf einer Fläche $F$ liegt, in eine gewisse Element-$M_2$ $g_1$ über, welche die transformirte Fläche $F_1$ längs einer Haupttangentencurve berührt. Hieraus lässt sich schliessen: wenn $g_1$ eine ganz beliebige Fläche $\Phi_1$ längs irgend einer Curve berührt, so ist diese Curve eine Haupttangentencurve der Fläche $\Phi_1$. Folglich sind die $g_1$ als Punktmannigfaltigkeiten entweder Ebenen oder gerade Linien; da aber den $\infty^4$ Geraden $g$ $\infty^4$ verschiedene $g_1$ entsprechen müssen, können es nur gerade Linien sein.

Die gesuchten Berührungstransformationen führen also Gerade in Gerade über, und zwar Gerade, die sich schneiden, das heisst, die ein Element gemein haben, in ebensolche. Nun hat jede Ebene mit $\infty^2$ verschiedenen Geraden je $\infty^1$ Elemente gemein, ebenso jeder Punkt; ausser den Ebenen und den Punkten aber giebt es keine Element-$M_2$ von dieser Beschaffenheit. Folglich verwandeln die gesuchten Berührungstransformationen entweder die Punkte in Punkte und die Ebenen in Ebenen oder die Punkte in Ebenen und die Ebenen in die Punkte, kurz wir erhalten blos die projectiven und die dualistischen Transformationen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{3}{11} \textit{Ordnet eine Berührungstransformation des Raumes $x, y, z$ den Haupttangentencurven einer jeden Fläche, welche sie wieder in eine Fläche verwandelt, stets die Haupttangentencurven der transformirten Fläche zu, so ist sie entweder eine projective oder eine dualistische Transformation dieses Raumes.}\EDNote{fn17}{76}{**)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1871, S.~107.}

Man kann weiter nach allen Berührungstransformationen fragen, bei welchen Krümmungslinien in Krümmungslinien übergehen.
\end{kleindruck}

\Folio{77}{Kapitel 4}{lie-II-contents}{\PrintNumber{77}{77}}
\begin{kleindruck}
Zur Beantwortung dieser Frage beachte man, dass auf den Kugeln jede Curve Krümmungslinie ist, und dass die Kugeln abgesehen von den Integralflächen der Differentialgleichung:
\[
1 + \left(\frac{\partial z}{\partial x}\right)^2 + \left(\frac{\partial z}{\partial y}\right)^2 = 0
\]
die einzigen Flächen sind, welche diese Eigenschaft besitzen. Da es nun keine Curve giebt, welche auf allen durch sie gehenden Flächen Krümmungslinie ist, und da andererseits die $\infty^4$ Kugeln des Raumes keine partielle Differentialgleichung erster Ordnung befriedigen, so kann man schliessen, dass die gesuchten Berührungstransformationen jede Kugel in eine Kugel überführen.

Wählt man die Mittelpunktscoordinaten $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ und den Halbmesser $r$ als Bestimmungsstücke einer Kugel und sind $\alpha_1,\allowbreak{} \beta_1,\allowbreak{} \gamma_1,\allowbreak{} r_1$ die Bestimmungsstücke derjenigen Kugel, in welche die Kugel $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} r$ bei einer der gesuchten Berührungstransformationen übergeht, so bestehen Gleichungen von der Form:
\begin{align*}
\alpha_1 &= A(\alpha, \beta, \gamma, r), \\
\beta_1 &= B(\alpha, \beta, \gamma, r), \\
\gamma_1 &= \Gamma(\alpha, \beta, \gamma, r), \\
r_1 &= R(\alpha, \beta, \gamma, r).
\end{align*}
Da ausserdem beliebige also auch unendlich benachbarte Kugeln, welche sich berühren, in Kugeln von derselben Beschaffenheit übergehen sollen, so muss eine Bedingungsgleichung von der Form:
\[
d\alpha_1^2 + d\beta_1^2 + d\gamma_1^2 - dr^2 = \varrho(\alpha, \beta, \gamma, r) \mathbin{.} (d\alpha^2 + d\beta^2 + d\gamma^2 - dr^2)
\Sic{2-R1.17}\]
erfüllt sein.

Hieraus kann man die gesuchten Berührungstransformationen ohne Schwierigkeit bestimmen, doch unterlassen wir die weitere Ausführung.

Endlich kann man alle Berührungstransformationen suchen, welche Haupttangentencurven in Krümmungslinien verwandeln.

Ueber diese Transformationen möge hier nur bemerkt werden, dass sie die geraden Linien des Raumes in die Kugeln überführen. Man erkennt das sehr leicht.
\end{kleindruck}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{4}{Verallgemeinerung des Problems der Integration einer partiellen Differentialgleichung erster Ordnung.}{Kapitel 4. Verallgemeinerung des Problems der Integration einer partiellen Differentialgleichung erster Ordnung.}

Als wir von der Ebene $x, y$ zum Raume $x, y, z$ übergingen, erhielten wir an Stelle der Pfaffschen Gleichung: $dy - y'dx = 0$ die allgemeinere: $dz - pdx - qdy = 0$. Wir gehen jetzt noch weiter und betrachten bei beliebigem $n$ die Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-4-Eq-1}{}
\begin{equation}
dz - p_1 dx_1 - \cdots - p_n dx_n = 0. \tag{1}
\end{equation}

\par\Needspace{5\baselineskip}
\Folio{78}{Kapitel 4}{lie-II-contents}{\PrintNumber{78}{78}}
\LiePar{lie-tg-II-de}{21}

Die erste Aufgabe, welche wir uns stellen, ist die, in den $2n + 1$ Veränderlichen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ alle Gleichungensysteme zu bestimmen, welche die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-4-Eq-1}{(1)} erfüllen.

Wird die Pfaffsche Gleichung $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ von dem Gleichungensysteme:
\hypertarget{lie-tg-II-de-Kap-4-Eq-A}{}
\begin{equation}
W_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0, \quad W_2 = 0, \cdots \tag{A}
\end{equation}
erfüllt, so besteht sie vermöge der vereinigten Gleichungen:
\hypertarget{lie-tg-II-de-Kap-4-Eq-B}{}
\begin{equation}
W_1 = 0, \; W_2 = 0, \cdots, \; dW_1 = 0, \; dW_2 = 0, \cdots. \tag{B}
\end{equation}
Möglich ist das nur, wenn aus \hyperlink{lie-tg-II-de-Kap-4-Eq-A}{(A)} mindestens eine Relation zwischen $z, x_1 \cdots x_n$ allein folgt, denn die Coefficienten der Pfaffschen Gleichung \hyperlink{lie-tg-II-de-Kap-4-Eq-1}{(1)} können ja nicht sämmtlich vermöge \hyperlink{lie-tg-II-de-Kap-4-Eq-A}{(A)} verschwinden (vgl. \mbox{\hyperlink{lie-tg-II-de-S-42}{S.~42}} f.). Nehmen wir daher an, dass aus \hyperlink{lie-tg-II-de-Kap-4-Eq-A}{(A)} gerade $q + 1$ unabhängige Relationen:
\hypertarget{lie-tg-II-de-Kap-4-Eq-2}{}
\begin{equation}
\Omega_1(z, x_1 \cdots x_n) = 0, \quad \cdots \quad \Omega_{q+1}(z, x_1 \cdots x_n) = 0 \tag{2}
\end{equation}
zwischen $z, x_1 \cdots x_n$ allein folgen.

Unter diesen Voraussetzungen umfasst \hyperlink{lie-tg-II-de-Kap-4-Eq-A}{(A)} nach \mbox{\hyperlink{lie-tg-II-de-S-42}{S.~42}} ausser den Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} jedenfalls noch alle die, welche aus:
\hypertarget{lie-tg-II-de-Kap-4-Eq-3}{}
\begin{equation}
\left\{
\begin{aligned}
\lambda_1 \frac{\partial \Omega_1}{\partial z} + \cdots + \lambda_{q+1} \frac{\partial \Omega_{q+1}}{\partial z} &= 1 \\
\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_{q+1} \frac{\partial \Omega_{q+1}}{\partial x_i} &= - p_i
\end{aligned}
\right.
\range{i = 1 \cdots n}
\tag{3}
\end{equation}
durch Fortschaffung von $\lambda_1 \allowbreak{}\cdots \lambda_{q+1}$ entstehen. Ferner ist das Gleichungensystem: $\Omega_1(z,\allowbreak{} x) = 0,\allowbreak{} \allowbreak{}\cdots \Omega_{q+1}(z,\allowbreak{} x) = 0$ nothwendig nach $z$ und $q$ von den $x$ auflösbar. Enthielte es nämlich $z$ gar nicht oder nur formell, wäre es also mit einem von $z$ freien Systeme:
\[
O_1(x_1 \cdots x_n) = 0, \quad \cdots \quad O_{q+1}(x_1 \cdots x_n) = 0
\]
äquivalent, so würden die Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-B}{(B)} zwischen den Grössen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ und den Differentialen: $dz, dx_1 \cdots dx_n$ keine weiteren Relationen liefern als die Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-A}{(A)} und die Differentialgleichungen: $dO_1 = 0 \allowbreak{}\cdots dO_{q+1} = 0$. Diese Relationen aber sind von $dz$ frei und werden durch die Substitution $W_i = 0,\allowbreak{} dx_\varkappa = 0$ bei beliebigem $dz$ erfüllt, was mit der Pfaffschen Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ nicht der Fall ist.

Es sei nun andrerseits:
\hypertarget{lie-tg-II-de-Kap-4-Eq-2p}{}
\begin{equation}
\overline{\Omega}_1(z, x_1 \cdots x_n) = 0, \quad \cdots \quad \overline{\Omega}_{q+1}(z, x_1 \cdots x_n) = 0 \tag{2$'$}
\end{equation}
\Folio{79}{Kapitel 4}{lie-II-contents}{\PrintNumber{79}{79}}ein beliebiges $(q + 1)$-gliedriges Gleichungensystem, welches nach $z$ und $q$ von den $x$, also etwa nach: $z, x_1 \cdots x_q$ auflösbar ist, so dass die Determinante:
\[
\sum \pm \frac{\partial \overline{\Omega}_1}{\partial z} \frac{\partial \overline{\Omega}_2}{\partial x_1} \cdots \frac{\partial \overline{\Omega}_{q+1}}{\partial x_q}
\]
nicht vermöge \hyperlink{lie-tg-II-de-Kap-4-Eq-2p}{$(2')$} verschwindet. Wir denken uns \hyperlink{lie-tg-II-de-Kap-4-Eq-2p}{$(2')$} wirklich nach $z, x_1 \cdots x_q$ aufgelöst und tragen die gefundenen Werthe in die $n + 1$ Gleichungen:
\hypertarget{lie-tg-II-de-Kap-4-Eq-3p}{}
\begin{equation}
\left\{
\begin{aligned}
\lambda_1 \frac{\partial \overline{\Omega}_1}{\partial z} + \cdots + \lambda_{q+1} \frac{\partial \Omega_{q+1}}{\partial z} &= 1 \\
\lambda_1 \frac{\partial \overline{\Omega}_1}{\partial x_i} + \cdots + \lambda_{q+1} \frac{\partial \overline{\Omega}_{q+1}}{\partial x_i} &= - p_i
\end{aligned}
\right.
\range{i = 1 \cdots n}
\tag{3$'$}
\Sic{2-K018}\end{equation}
ein; dann werden die $q + 1$ ersten der so erhaltenen Gleichungen nach $\lambda_1 \allowbreak{}\cdots \lambda_{q+1}$ auflösbar sein, und zwar werden sie $\lambda_1 \allowbreak{}\cdots \lambda_{q+1}$ als Functionen von: $x_{q+1} \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_q$ bestimmen. Endlich setzen wir die gefundenen Werthe von $\lambda_1 \allowbreak{}\cdots \lambda_{q+1}$ in die $n - q$ letzten der Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-3p}{$(3')$} ein und bekommen auf diese Weise auch noch Ausdrücke für $p_{q+1} \cdots p_n$, so dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-2p}{$(2')$} \hyperlink{lie-tg-II-de-Kap-4-Eq-3p}{$(3')$} nach $z,\allowbreak{} x_1 \allowbreak{}\cdots x_q,\allowbreak{} \lambda_1 \allowbreak{}\cdots \lambda_{q+1},\allowbreak{} p_{q+1} \allowbreak{}\cdots p_n$ aufgelöst erscheinen. Hieraus folgt, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-2p}{$(2')$} \hyperlink{lie-tg-II-de-Kap-4-Eq-3p}{$(3')$} mit einander verträglich sind; sie liefern also (vgl. \mbox{\hyperlink{lie-tg-II-de-S-43}{S.~43}}) bei Fortschaffung der $\lambda$ ein Gleichungensystem, welches die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt; zugleich ist klar, dass dieses durch Fortschaffung der $\lambda$ entstehende Gleichungensystem gerade $(n + 1)$-gliedrig sein muss, es ist ja nach $z,\allowbreak{} x_1 \allowbreak{}\cdots x_q,\allowbreak{} p_{q+1} \allowbreak{}\cdots p_n$ auflösbar.

Nach diesen Vorbereitungen können wir ohne Weiteres alle Gleichungensysteme angeben, welche die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
erfüllen.

Soll ein Gleichungensystem unsre Pfaffsche Gleichung erfüllen, so muss es jedenfalls eine gewisse Anzahl, etwa gerade $q + 1$ unabhängige Relationen:
\begin{equation}
\Omega_1(z, x_1 \cdots x_n) = 0, \quad \cdots \quad \Omega_{q+1}(z, x_1 \cdots x_n) = 0 \tag{2}
\end{equation}
zwischen $z, x_1 \cdots x_n$ allein liefern. Dabei kann die Zahl $q$ einen jeden der $n + 1$ Werthe: $0, 1, 2 \cdots n$ haben und die Functionen $\Omega_1 \allowbreak{}\cdots \Omega_{q+1}$ sind keiner anderen Beschränkung unterworfen, als dass \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} nach $z$ und nach $q$ von den $x$ auflösbar sein muss. Ausser den Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)}
\Folio{80}{Kapitel 4}{lie-II-contents}{\PrintNumber{80}{80}}umfasst das betreffende Gleichungensystem jedenfalls noch die $n - q$ unabhängigen Gleichungen:
\hypertarget{lie-tg-II-de-Kap-4-Eq-4}{}
\begin{equation}
U_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0, \quad \cdots \quad U_{n-q}(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0, \tag{4}
\end{equation}
welche aus \hyperlink{lie-tg-II-de-Kap-4-Eq-3}{(3)} durch Fortschaffung von $\lambda_1 \allowbreak{}\cdots \lambda_{q+1}$ entstehen.

Durch Zusammenfassung von \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} und \hyperlink{lie-tg-II-de-Kap-4-Eq-4}{(4)} erhält man ein $(n + 1)$-gliedriges Gleichungensystem, welches die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
befriedigt und zwar offenbar das einzige $(n + 1)$-gliedrige Gleichungensystem dieser Art, welches zwischen $z, x_1 \cdots x_n$ allein blos die Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} liefert.

Es ist ferner klar, dass jedes Gleichungensystem, welches \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} und \hyperlink{lie-tg-II-de-Kap-4-Eq-4}{(4)} umfasst, unsre Pfaffsche Gleichung ebenfalls befriedigt. Da andrerseits alle Gleichungensysteme, welche diese letztere Eigenschaft besitzen und welche zwischen $z, x_1 \cdots x_n$ allein nur die Relationen \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} liefern, nothwendig \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} und \hyperlink{lie-tg-II-de-Kap-4-Eq-4}{(4)} umfassen müssen, so sehen wir, dass wir alle derartigen Gleichungensysteme erhalten, wenn wir zu \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} und \hyperlink{lie-tg-II-de-Kap-4-Eq-4}{(4)} entweder $0$ oder $1$, oder $2, \cdots$ oder $n - 1$ Relationen zwischen,
$z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ hinzufügen. Diese Relationen sind ganz beliebig, nur müssen sie unter einander und mit \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} und \hyperlink{lie-tg-II-de-Kap-4-Eq-4}{(4)} verträglich sein und dürfen mit \hyperlink{lie-tg-II-de-Kap-4-Eq-4}{(4)} zusammengenommen keine von \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} unabhängige Relation zwischen $z, x_1 \cdots x_n$ allein ergeben.

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{1} \textit{Will man in den $2n + 1$ Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ alle Gleichungensysteme bestimmen, welche die Pfaffsche Gleichung:}
\begin{equation}
dz - p_1 dx_1 - \cdots - p_n dx_n = 0 \tag{1}
\end{equation}
\textit{befriedigen, so hat man folgendermassen zu verfahren: Unter $q$ verstehe man eine beliebige der Zahlen $0, 1 \cdots n$ und unter $\Omega_1 \allowbreak{}\cdots \Omega_{q+1}$ irgend $q + 1$ solche Functionen von $z, x_1 \cdots x_n$ allein, dass die Gleichungen:}
\begin{equation}
\Omega_1(z, x_1 \cdots x_n) = 0, \quad \cdots \quad \Omega_{q+1}(z, x_1 \cdots x_n) = 0 \tag{2}
\end{equation}
\textit{nach $z$ und nach $q$ von den $x$ auflösbar sind. Dann findet man zunächst das allgemeinste $(n + 1)$-gliedrige Gleichungensystem von der verlangten Beschaffenheit, indem man zu} \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} \textit{diejenigen Gleichungen hinzufügt, welche aus:}
\begin{equation}
\left\{
\begin{aligned}
\lambda_1 \frac{\partial \Omega_1}{\partial z} + \cdots + \lambda_{q+1} \frac{\partial \Omega_{q+1}}{\partial z} - 1 &= 0 \\
\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_{q+1} \frac{\partial \Omega_{q+1}}{\partial x_i} + p_i &= 0
\end{aligned}
\right.
\range{i = 1 \cdots n}
\tag{3}
\end{equation}
\textit{durch Fortschaffung von $\lambda_1 \allowbreak{}\cdots \lambda_{q+1}$ entstehen. Alle übrigen gesuchten Gleichungensysteme ergeben sich, wenn man zu dem gefundenen $(n + 1)$-\Folio{81}{Kapitel 4}{lie-II-contents}{\PrintNumber{81}{81}}gliedrigen Gleichungensysteme in allgemeinster Weise solche Relationen zwischen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ hinzufügt, welche sowohl unter einander als mit dem $(n + 1)$-gliedrigen Systeme verträglich sind und welche mit diesem letzteren zusammen keine von \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} unabhängige Relation zwischen $z, x_1 \cdots x_n$ allein liefern.}

Zu einer expliciteren Form der besprochenen Gleichungensysteme gelangen wir, wenn wir die Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)} in aufgelöster Form zu Grunde legen.

Da $\Omega_1 \allowbreak{}\cdots \Omega_{q+1}$ nicht sämmtlich von $z$ frei sind, so lässt sich das Gleichungensystem: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_{q+1} = 0$ immer auf die Form bringen:
\hypertarget{lie-tg-II-de-Kap-4-Eq-2pp}{}
\begin{equation}
\left\{
\begin{gathered}
z - f(x_{\alpha_{q+1}} \cdots x_{\alpha_n}) = 0, \quad x_{\alpha_1} - f_1(x_{\alpha_{q+1}} \cdots x_{\alpha_n}) = 0, \\
\cdots x_{\alpha_q} - f_q(x_{\alpha_{q+1}} \cdots x_{\alpha_n}) = 0
\end{gathered}
\right.
\tag{2$''$}
\end{equation}
wo $\alpha_1 \allowbreak{}\cdots \alpha_n$ eine gewisse Reihenfolge der Zahlen $1 \cdots n$ bezeichnet. Bei Benutzung von \hyperlink{lie-tg-II-de-Kap-4-Eq-2pp}{(2'')} erscheinen die Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-2}{(2)}, \hyperlink{lie-tg-II-de-Kap-4-Eq-4}{(4)} in der Gestalt:
\hypertarget{lie-tg-II-de-Kap-4-Eq-4p}{}
\begin{equation}
\left\{
\begin{gathered}
z - f = 0, \quad x_{\alpha_1} - f_1 = 0, \cdots x_{\alpha_q} - f_q = 0 \\
p_i - \frac{\partial f}{\partial x_i} + p_{\alpha_1} \frac{\partial f_1}{\partial x_i} + \cdots + p_{\alpha_q} \frac{\partial f_q}{\partial x_i} = 0
\end{gathered}
\right.
\range{i = \alpha_{q+1} \cdots \alpha_n}.
\tag{4$'$}
\end{equation}

Demnach können wir den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{2} \textit{Erfüllt ein Gleichungensystem in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die Pfaffsche Gleichung:}
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0,
\]
\textit{so liefert es mindestens eine Relation zwischen $z, x_1 \cdots x_n$ allein. Liefert es gerade $q + 1$ unabhängige Relationen dieser Art, so kann man dieselben stets nach $z$ und $q$ von den $x$ auflösen:}
\begin{equation}
z - f(x_{\alpha_{q+1}} \cdots x_{\alpha_n}) = 0, \quad x_{\alpha_i} - f_i(x_{\alpha_{q+1}} \cdots x_{\alpha_n}) = 0 \range{i = 1 \cdots q}. \tag{2$''$}
\end{equation}
\textit{Das Gleichungensystem lässt sich dann entweder auf die Form:}
\begin{equation}
\left\{
\begin{gathered}
z - f = 0, \quad x_{\alpha_1} - f_1 = 0, \cdots x_{\alpha_q} - f_q = 0 \\
p_i - \frac{\partial f}{\partial x_i} + p_{\alpha_1} \frac{\partial f_1}{\partial x_i} + \cdots + p_{\alpha_q} \frac{\partial f_q}{\partial x_i} = 0
\end{gathered}
\right.
\range{i = \alpha_{q+1} \cdots \alpha_n}.
\tag{4$'$}
\end{equation}
\textit{bringen, wo $f, f_1 \cdots f_q$ beliebige Functionen ihrer Argumente bezeichnen, oder es enthält ausser den Relationen \hyperlink{lie-tg-II-de-Kap-4-Eq-4p}{(4')} noch gewisse weitere Relationen zwischen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche vollkommen beliebig sind, nur dass sie mit einander und mit \hyperlink{lie-tg-II-de-Kap-4-Eq-4p}{(4')} verträglich sein müssen und dass sie zusammen mit \hyperlink{lie-tg-II-de-Kap-4-Eq-4p}{(4')} keine von \hyperlink{lie-tg-II-de-Kap-4-Eq-2pp}{(2'')} unabhängigen Relationen zwischen $z, x_1 \cdots x_n$ allein ergeben dürfen.}

\Folio{82}{Kapitel 4}{lie-II-contents}{\PrintNumber{82}{82}}
Die Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-4p}{(4')} lassen sich in einer eleganten Form schreiben. Beachtet man nämlich, dass aus \hyperlink{lie-tg-II-de-Kap-4-Eq-4p}{(4')} die Gleichung folgt:
\[
z - x_{\alpha_1} p_{\alpha_1} - x_{\alpha_2} p_{\alpha_2} - \cdots - x_{\alpha_q} p_{\alpha_q} = f - p_{\alpha_1} f_1 - \cdots - p_{\alpha_q} f_q
\]
und bezeichnet man die rechte Seite dieser Gleichung kurz mit: $W(x_{\alpha_{q+1}} \allowbreak{}\cdots x_{\alpha_n},\allowbreak{} p_{\alpha_1} \allowbreak{}\cdots p_{\alpha_q})$, so erhält \hyperlink{lie-tg-II-de-Kap-4-Eq-4p}{(4')} die Gestalt:
\hypertarget{lie-tg-II-de-Kap-4-Eq-5}{}
\begin{equation}
\left\{
\begin{gathered}
z - x_{\alpha_1} p_{\alpha_1} - \cdots - x_{\alpha_q} p_{\alpha_q} = W(x_{\alpha_{q+1}} \cdots x_{\alpha_n}, p_{\alpha_1} \cdots p_{\alpha_q}) \\
x_{\alpha_1} = - \frac{\partial W}{\partial p_{\alpha_1}}, \cdots x_{\alpha_q} = - \frac{\partial W}{\partial p_{\alpha_q}} \\
p_{\alpha_{q+1}} = \frac{\partial W}{\partial x_{\alpha_{q+1}}}, \cdots p_{\alpha_n} = \frac{\partial W}{\partial x_{\alpha_n}}
\end{gathered}
\right.
\tag{5}
\end{equation}

Das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-4-Eq-5}{(5)} befriedigt demnach die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-4-Eq-1}{(1)}, wenn $W$ eine solche Function von $x_{\alpha_{q+1}} \allowbreak{}\cdots x_{\alpha_n},\allowbreak{} p_{\alpha_1} \allowbreak{}\cdots p_{\alpha_q}$ ist, in welcher $p_{\alpha_1} \allowbreak{}\cdots p_{\alpha_q}$ nur linear vorkommen. Bemerkenswerth ist nun, dass diese Eigenschaft des Gleichungensystems \hyperlink{lie-tg-II-de-Kap-4-Eq-5}{(5)} auch dann noch erhalten bleibt, wenn $W$ eine ganz beliebige Function seiner Argumente bezeichnet. In der That, wir erhalten aus \hyperlink{lie-tg-II-de-Kap-4-Eq-5}{(5)} durch Differentiation:
\begin{align*}
dz - p_{\alpha_1} dx_{\alpha_1} - \cdots - p_{\alpha_q} dx_{\alpha_q} &= dW + x_{\alpha_1} dp_{\alpha_1} + \cdots + x_{\alpha_q} dp_{\alpha_q} \\
&= dW - \frac{\partial W}{\partial p_{\alpha_1}} dp_{\alpha_1} - \cdots - \frac{\partial W}{\partial p_{\alpha_q}} dp_{\alpha_q}.
\end{align*}
Andererseits aber wird:
\[
p_{\alpha_{q+1}} dx_{\alpha_{q+1}} + \cdots + p_{\alpha_n} dx_{\alpha_n} = \frac{\partial W}{\partial x_{\alpha_{q+1}}} dx_{\alpha_{q+1}} + \cdots + \frac{\partial W}{\partial x_{\alpha_n}} dx_{\alpha_n},
\]
also, wenn wir diese Gleichung von der vorhergehenden abziehen:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = dW - dW = 0,
\]
womit unsere Behauptung bewiesen ist.

Demnach können wir den \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-81}{S.~81}} folgendermassen erweitern:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{9} \gesperrt{\textit{Versteht man in den Gleichungen:}}
\begin{equation}
\left\{
\begin{gathered}
z - x_{\alpha_1} p_{\alpha_1} - \cdots - x_{\alpha_q} p_{\alpha_q} = W(x_{\alpha_{q+1}} \cdots x_{\alpha_n}, p_{\alpha_1} \cdots p_{\alpha_q}) \\
x_{\alpha_1} = - \frac{\partial W}{\partial p_{\alpha_1}}, \cdots x_{\alpha_q} = - \frac{\partial W}{\partial p_{\alpha_q}} \\
p_{\alpha_{q+1}} = \frac{\partial W}{\partial x_{\alpha_{q+1}}}, \cdots p_{\alpha_n} = \frac{\partial W}{\partial x_{\alpha_n}}
\end{gathered}
\right.
\tag{5}
\end{equation}
\gesperrt{\textit{unter $q$ irgend eine der Zahlen $0, 1, 2 \cdots n$, unter $\alpha_1,\allowbreak{} \alpha_2 \allowbreak{}\cdots \alpha_n$ irgend eine Reihenfolge der $n$ Zahlen $1, 2 \cdots n$, endlich unter $W$ eine beliebige Function seiner Argumente, so befriedigt das $(n + 1)$-gliedrige Gleichungensystem \hyperlink{lie-tg-II-de-Kap-4-Eq-5}{(5)} in den Veränderlichen:}}
\Folio{83}{Kapitel 4}{lie-II-contents}{\PrintNumber{83}{83}}\gesperrt{\textit{$z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ stets die Pfaffsche Gleichung:}}
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0.
\]

\gesperrt{\textit{Auf die Form \hyperlink{lie-tg-II-de-Kap-4-Eq-5}{(5)} lässt sich jedes $(n + 1)$-gliedrige Gleichungensystem bringen, welches diese Pfaffsche Gleichung erfüllt und zwar kann man insbesondere erreichen, dass $W$ eine lineare Function der darin vorkommenden $p$ wird.}}

\gesperrt{\textit{Das allgemeinste Gleichungensystem, welches überhaupt die Pfaffsche Gleichung befriedigt, erhält man, wenn man zu \hyperlink{lie-tg-II-de-Kap-4-Eq-5}{(5)} noch $0$, oder $1$, oder $2, \cdots$ oder $n - 1$ beliebige unabhängige Relationen zwischen $x_{\alpha_{q+1}} \allowbreak{}\cdots x_{\alpha_n},\allowbreak{} p_{\alpha_1} \allowbreak{}\cdots p_{\alpha_n}$ allein\Sic{2-R2.2} hinzufügt.}}\EDNote{fn18}{83}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania, 1874, S.~201 und 207; vgl. auch Math. Ann. Bd. IX.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{22}

Unter den Gleichungensystemen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ erfüllen, giebt es insbesondere solche, welche die Gleichung $z = 0$ umfassen. Ist:
\[
z = 0, \quad U_1 = 0, \quad U_2 = 0, \cdots
\]
ein System dieser Art und sind die Functionen $U_1, U_2 \cdots$ sämmtlich von $z$ frei, was sich ja immer erreichen lässt, so befriedigt das Gleichungensystem: $U_1 = 0,\allowbreak{} U_2 = 0,\allowbreak{} \cdots$ augenscheinlich die Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-4-Eq-6}{}
\begin{equation}
p_1 dx_1 + \cdots + p_n dx_n = 0. \tag{6}
\end{equation}
Erfüllt umgekehrt ein von $z$ freies Gleichungensystem:
\[
V_1(x_1 \cdots x_n, p_1 \cdots p_n) = 0, \quad V_2 = 0, \cdots
\]
die Pfaffsche Gleichung: $p_1 dx_1 + \cdots + p_n dx_n = 0$, so genügt das System:
\[
z = 0, \quad V_1 = 0, \quad V_2 = 0, \cdots
\]
der Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$.

Auf Grund dieser Bemerkungen ist es leicht, alle Gleichungensysteme in $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ anzugeben, welche die Pfaffsche Gleichung: $p_1 dx_1 + \cdots + p_n dx_n = 0$ befriedigen.

Liefert ein Gleichungensystem dieser Art keine Relation zwischen den $x$ allein, so umfasst es die $n$ Gleichungen:
\[
p_1 = 0, \cdots p_n = 0
\]
und enthält auch keine weiteren. \textit{Liefert es andererseits zwischen $x_1 \cdots x_n$ allein gerade $q$ unabhängige Relationen:}
\hypertarget{lie-tg-II-de-Kap-4-Eq-7}{}
\begin{equation}
\Omega_1(x_1 \cdots x_n) = 0, \cdots \Omega_q(x_1 \cdots x_n) = 0, \tag{7}
\end{equation}
\Folio{84}{Kapitel 4}{lie-II-contents}{\PrintNumber{84}{84}}\textit{so umfasst es ausser \hyperlink{lie-tg-II-de-Kap-4-Eq-7}{(7)} zugleich noch die $n - q$ unabhängigen Gleichungen, welche aus:}
\hypertarget{lie-tg-II-de-Kap-4-Eq-8}{}
\begin{equation}
\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i} = p_i \range{i = 1 \cdots n} \tag{8}
\end{equation}
\textit{durch Fortschaffung der $\lambda$ entstehen. Weitere Gleichungen braucht es nicht zu enthalten, doch kann es welche enthalten; die sind dann vollkommen willkürlich, nur müssen sie unter einander und mit den bisher gefundenen Gleichungen verträglich sein und dürfen mit diesen zusammen keine von: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ unabhängigen Relationen zwischen $x_1 \cdots x_n$ allein ergeben. Es liegt endlich auf der Hand, dass die Form des $q$-gliedrigen Gleichungensystems: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ gar keiner Beschränkung unterworfen ist.}

Bequem ist es die Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-7}{(7)} in aufgelöster Form zu Grunde zu legen. Die Darstellung, welche sich auf diese Weise für die in Rede stehenden Gleichungensysteme ergiebt, wollen wir in einem Satze mittheilen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{3} \textit{Befriedigt ein Gleichungensystem in den $2n$ Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die Pfaffsche Gleichung: $p_1 dx_1 + \cdots + p_n dx_n = 0$ und liefert es zwischen den $x$ allein gerade $q$ unabhängige Relationen:}
\[
x_{\alpha_1} - \varphi_1(x_{\alpha_{q+1}} \cdots x_{\alpha_n}) = 0, \cdots x_{\alpha_q} - \varphi_q(x_{\alpha_{q+1}} \cdots x_{\alpha_n}) = 0,
\]
\textit{so kann es entweder die Form erhalten:}
\hypertarget{lie-tg-II-de-Kap-4-Eq-9}{}
\begin{equation}
\left\{
\begin{gathered}
x_{\alpha_1} - \varphi_1 = 0, \cdots x_{\alpha_q} - \varphi_q = 0, \\
p_{\alpha_\nu} + p_{\alpha_1} \frac{\partial \varphi_1}{\partial x_{\alpha_\nu}} + \cdots + p_{\alpha_q} \frac{\partial \varphi_q}{\partial x_{\alpha_\nu}} = 0,
\end{gathered}
\right.
\range{\nu = q + 1 \cdots n}
\tag{9}
\end{equation}
\textit{wo $\varphi_1 \allowbreak{}\cdots \varphi_q$ beliebige Functionen ihrer Argumente bezeichnen, oder es umfasst ausser den Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-9}{(9)} noch gewisse weitere Relationen zwischen $p_\alpha \allowbreak{}\cdots p_{\alpha_q},\allowbreak{} x_{\alpha_{q+1}} \allowbreak{}\cdots x_{\alpha_n}$\Sic{2-K019} allein; diese Relationen sind ganz beliebig, nur dürfen sie keine Gleichung zwischen $x_{\alpha_{q+1}} \allowbreak{}\cdots x_{\alpha_n}$ allein ergeben.}\EDNote{fn19}{84}{*)}{Handelte es sich nur darum den \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-3}{Satz~3}} des Textes zu beweisen, so wäre es einfacher, denselben unabhängig von den vorangehenden Sätzen dieses Kapitels abzuleiten. Vgl. die auf \mbox{\hyperlink{lie-tg-II-de-S-83}{S.~83}} citirten Abhandlungen.}

Beschränkt man sich daher unter den Gleichungensystemen, welche die Pfaffsche Gleichung: $p_1 dx_1 + \cdots + p_n dx_n = 0$ befriedigen, auf die $n$-gliedrigen, so erhält man abgesehen von dem System: $p_1 = 0,\allowbreak{} \allowbreak{}\cdots p_n = 0$ nur solche Gleichungensysteme, welche blos die Verhältnisse der Veränderlichen $p_1 \cdots p_n$ enthalten.

\Folio{85}{Kapitel 4}{lie-II-contents}{\PrintNumber{85}{85}}
Wir sind im Vorstehenden von den $(n + 1)$-gliedrigen Gleichungensystemen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ ausgegangen, welche die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigen und haben daraus die $n$-gliedrigen Gleichungensysteme in $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ hergeleitet, welche die Pfaffsche Gleichung: $p_1 dx_1 + \cdots + p_n dx_n = 0$ erfüllen.

\textit{Umgekehrt lassen sich nun aus den $(n + 1)$-gliedrigen Gleichungensystemen in $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$, welche die Pfaffsche Gleichung: $q_1 dy_1 + \cdots + q_{n+1} dy_{n+1} = 0$ befriedigen, die $(n + 1)$-gliedrigen Gleichungensysteme in: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ herstellen, welche die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ erfüllen.}

In der That, wenn wir setzen:
\begin{gather*}
y_1 = x_1, \cdots y_n = x_n, \quad y_{n+1} = z \\
\frac{q_1}{q_{n+1}} = - p_1, \cdots \frac{q_n}{q_{n+1}} = - p_n,
\end{gather*}
so verwandelt sich die Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-4-Eq-6p}{}
\begin{equation}
q_1 dy_1 + \cdots + q_{n+1} dy_{n+1} = 0 \tag{6$'$}
\end{equation}
in:
\begin{equation}
dz - p_1 dx_1 - \cdots - p_n dx_n = 0. \tag{1}
\end{equation}
Zugleich erhält man aus jedem $(n + 1)$-gliedrigen Gleichungensysteme in $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$, welches \hyperlink{lie-tg-II-de-Kap-4-Eq-6p}{(6')} befriedigt und welches die Gleichung: $q_{n+1} = 0$ nicht umfasst, ein $(n + 1)$-gliedriges Gleichungensystem in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welches \hyperlink{lie-tg-II-de-Kap-4-Eq-1}{(1)} befriedigt; es leuchtet überdies, sogar ohne Rechnung ein, dass man auf diese Weise \textit{jedes} $(n + 1)$-gliedrige Gleichungensystem erhält, welches \hyperlink{lie-tg-II-de-Kap-4-Eq-1}{(1)} erfüllt; um dies analytisch zu bestätigen, braucht man nur die Formeln \hyperlink{lie-tg-II-de-Kap-4-Eq-7}{(7)} und \hyperlink{lie-tg-II-de-Kap-4-Eq-8}{(8)} der Seiten 83 und 84 auf die Pfaffsche Gleichung:
\[
q_1 dy_1 + \cdots + q_{n+1} dy_{n+1} = 0
\]
anzuwenden, in den erhaltenen Formeln die $q, y$ durch $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ zu ersetzen und das Ergebniss mit den Formeln des \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-1}{Satzes~1}}, \mbox{\hyperlink{lie-tg-II-de-S-80}{S.~80}} zu vergleichen.

Es erscheint wünschenswerth die eben durchgeführten \textit{analytischen Entwickelungen durch begriffliche Betrachtungen in eine anschaulichere Form zu kleiden}; dabei beschränken wir uns hier der Einfachheit wegen auf den Fall $n = 2$; auf den Fall eines beliebigen $n$ kommen wir später zurück.

Deuten wir in Uebereinstimmung mit dem \mbox{\hyperlink{lie-tg-II-de-Kap-3}{Kapitel~3}} die Grössen $z, x_1, x_2$ als rechtwinklige Punktcoordinaten im gewöhnlichen Raume, so erscheinen $z,\allowbreak{} x_1,\allowbreak{} x_2,\allowbreak{} p_1,\allowbreak{} p_2$ als Coordinaten eines Flächenelements
\Folio{86}{Kapitel 4}{lie-II-contents}{\PrintNumber{86}{86}}(früher hiessen diese Coordinaten $z, x, y, p, q$). Die dreigliedrigen Gleichungensysteme in $z,\allowbreak{} x_1,\allowbreak{} x_2,\allowbreak{} p_1,\allowbreak{} p_2$, welche die Pfaffsche Gleichung: $dz - p_1 dx_1 - p_2 dx_2 = 0$ befriedigen, stellen dann die Element-$M_2$ des Raumes: $z, x_1, x_2$ dar.

Beschränken wir uns insbesondere unter den eben besprochenen dreigliedrigen Gleichungensystemen auf diejenigen, welche die Gleichung: $z = 0$ umfassen, so heisst das: wir betrachten blos solche Element-$M_2$ des Raumes, deren Flächenelemente die Gleichung: $z = 0$ erfüllen. Jede derartige Element-$M_2$\Sic{2-K020} besteht entweder aus allen Elementen einer in der Ebene $z = 0$ gelegenen Curve:
\[
z = 0, \quad \varphi(x_1, x_2) = 0
\]
oder aus allen Elementen eines Punktes:
\[
z = 0, \quad x_1 = a_1, \quad x_2 = a_2
\]
dieser Ebene. In beiden Fällen ordnen sich die $\infty^2$ Flächenelemente der betreffenden Element-$M_2$ in $\infty^1$ Schaaren von je $\infty^1$; denn \textit{die Curve: $z = 0$, $\varphi(x_1,\allowbreak{} x_2) = 0$ besitzt $\infty^1$ Linienelemente und durch jedes dieser $\infty^1$ Linienelemente gehen $\infty^1$ Flächenelemente des Raumes $z, x_1, x_2$; für einen Punkt: $z = 0$, $x_1 = a_1$, $x_2 = a_2$ gilt Entsprechendes.}

Wir können alles das so ausdrücken: Jede Curve: $z = 0$, $\varphi(x_1,\allowbreak{} x_2) = 0$ und jeder Punkt: $z = 0$, $x_1 = a_1$, $x_2 = a_2$ lässt sich entweder als eine Element-$M_2$ des Raumes $z, x_1, x_2$ oder als eine Element-$M_1$ der Ebene: $z = 0$ auffassen. Im ersten Falle sind $z,\allowbreak{} x_1,\allowbreak{} x_2,\allowbreak{} p_1,\allowbreak{} p_2$ gewöhnliche Flächenelementcoordinaten des Raumes $z, x_1, x_2$; im zweiten Falle sind $x_1,\allowbreak{} x_2,\allowbreak{} \frac{p_1}{p_2}$ Coordinaten der Linienelemente der Ebene: $z = 0$.

\textit{Jedenfalls übersieht man, dass man durch Bestimmung aller derjenigen Element-$M_2$ des Raumes $z, x_1, x_2$, welche die Gleichung: $z = 0$ befriedigen, zugleich alle Element-$M_1$ der Ebene $z = 0$ erhält.}

Besonders wichtig ist es, dass man in dieser Weise für die Element-$M_1$ der Ebene $z = 0$ eine analytische Darstellung bekommt, bei welcher \textit{keine im Endlichen gelegene Element-$M_1$ dieser Ebene ausgeschlossen bleibt}; bei der in \mbox{\hyperlink{lie-tg-II-de-Kap-1}{Kap.~1}} entwickelten Darstellung für die Element-$M_1$ der Ebene $x, y$ blieben ja alle zur $y$-Axe parallelen Geraden ausgeschlossen, obwohl dieselben ebensogut wie jede andere Curve der Ebene als Element-$M_1$ zu betrachten sind.

Die entsprechenden Entwickelungen für beliebiges $n$ siehe \mbox{\hyperlink{lie-tg-II-de-S-108}{S.~108}} f.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{23}

Die Aufgabe, eine partielle Differentialgleichung erster Ordnung:
\hypertarget{lie-tg-II-de-Kap-4-Eq-10}{}
\begin{equation}\tag{10}
\Phi\left(z, x_1 \cdots x_n, \frac{\partial z}{\partial x_1} \cdots \frac{\partial z}{\partial x_n}\right) = 0
\end{equation}
\Folio{87}{Kapitel 4}{lie-II-contents}{\PrintNumber{87}{87}}zu integriren, spricht man gewöhnlich nach \textit{Lagrange} so aus: es sollen alle Functionen $F(x_1 \cdots x_n)$ bestimmt werden, welche so beschaffen sind, dass \hyperlink{lie-tg-II-de-Kap-4-Eq-10}{(10)} bei der Substitution $z = F(x_1 \allowbreak{}\cdots x_n)$ identisch befriedigt wird.

Setzen wir, wie es gebräuchlich ist:
\[
\frac{\partial z}{\partial x_i} = p_i \range{i = 1 \cdots n},
\]
so erhält \hyperlink{lie-tg-II-de-Kap-4-Eq-10}{(10)} die Form:
\hypertarget{lie-tg-II-de-Kap-4-Eq-10p}{}
\begin{equation}\tag{10$'$}
\Phi(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0
\end{equation}
und das Problem der Integration von \hyperlink{lie-tg-II-de-Kap-4-Eq-10}{(10)} kommt darauf hinaus, in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ alle Gleichungensysteme von der Form:
\hypertarget{lie-tg-II-de-Kap-4-Eq-11}{}
\begin{equation}\tag{11}
z - F(x_1 \cdots x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \cdots p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
zu bestimmen, welche die Gleichung \hyperlink{lie-tg-II-de-Kap-4-Eq-10p}{(10$'$)} umfassen.

Diese Formulirung des Integrationsproblems ist blos eine Umschreibung der gewöhnlichen; sie ist aber insofern von Nutzen, als sie naturgemäss dazu führt, das Problem der Integration einer partiellen Differentialgleichung erster Ordnung nur als besonderen Fall eines allgemeineren Problems zu betrachten.

Die Gleichungensysteme von der Form \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} befriedigen nämlich die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$; sie bilden aber nach \mbox{\hyperlink{lie-tg-II-de-Par-21}{§~21}} unter allen Gleichungensystemen, welche diese letztere Eigenschaft besitzen, nur eine besondere Klasse. Es liegt daher nahe, das Problem der Integration von \hyperlink{lie-tg-II-de-Kap-4-Eq-10}{(10)} durch das folgende allgemeinere zu ersetzen:

\textit{Es sollen überhaupt alle $(n + 1)$-gliedrigen Gleichungensysteme:}
\[
\Phi_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0, \cdots \Phi_{n+1}(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0
\]
\textit{bestimmt werden, welche die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ erfüllen und welche dabei die Gleichung:}
\begin{equation}\tag{10$'$}
\Phi(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0
\end{equation}
\textit{umfassen.}\EDNote{fn20}{87}{*)}{\gesperrt{Lie}, Göttinger Nachrichten, October 1872; vgl. auch die Verhandlungen der Ges. d. W. zu Christiania für 1874, sowie Math. Ann. Bd. IX.}

Ist dieses Problem gelöst, so hat man unter den gefundenen Gleichungensystemen nur noch alle die auszuwählen, welche nur \textit{eine} Relation zwischen $z, x_1 \cdots x_n$ allein liefern und demnach die Form \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} erhalten können. Alsdann ist die Integration der Differentialgleichung \hyperlink{lie-tg-II-de-Kap-4-Eq-10}{(10)} auch im Sinne \textit{Lagranges} geleistet.

\Folio{88}{Kapitel 4}{lie-II-contents}{\PrintNumber{88}{88}}
Wenn wir auch in dem gegenwärtigen Kapitel das soeben aufgestellte allgemeine Problem noch nicht erledigen, so bereiten wir doch seine Erledigung dadurch vor, dass wir eine Reihe von wichtigen charakteristischen Eigenschaften derjenigen $(n + 1)$-gliedrigen Gleichungensysteme entwickeln, welche die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
befriedigen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{24}

Wir gehen zunächst noch von Gleichungensystemen aus, welche die Form:
\begin{equation}\tag{11}
z - F(x_1 \cdots x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \cdots p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
erhalten können.

Umfasst das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} die Gleichung:
\[
V(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0,
\]
so ist identisch:
\[
V\left(F, x_1 \cdots x_n, \frac{\partial F}{\partial x_1} \cdots \frac{\partial F}{\partial x_n}\right) \equiv 0.
\]
Differentiirt man diese Identität nach $x_1 \cdots x_n$, so erhält man natürlich wieder Identitäten; also sieht man, dass das System \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} ausser der Gleichung: $V = 0$ auch noch die $n$ Gleichungen:
\[
\frac{\partial V}{\partial x_i} + \frac{\partial V}{\partial z} \frac{\partial F}{\partial x_i} + \sum_{1}^{n}{}^{\nu} \frac{\partial V}{\partial p_\nu} \frac{\partial^2 F}{\partial x_\nu \partial x_i} = 0 \range{i = 1 \cdots n}
\]
umfasst.

Wir wollen nun, wie es seit \textit{Poisson} gebräuchlich ist, den Ausdruck:
\[
\sum_{1}^{n}{}^{\nu} \left\{ \frac{\partial \varphi}{\partial p_\nu} \left( \frac{\partial \psi}{\partial x_\nu} + p_\nu \frac{\partial \psi}{\partial z} \right) - \frac{\partial \psi}{\partial p_\nu} \left( \frac{\partial \varphi}{\partial x_\nu} + p_\nu \frac{\partial \varphi}{\partial z} \right) \right\}
\]
mit dem Symbole $[\varphi\psi]$ bezeichnen; dann erhalten die linken Seiten der letzten Gleichungen die Form:
\[
\left[ p_i - \frac{\partial F}{\partial x_i}, V \right] \range{i = 1 \cdots n};
\]
unter den gemachten Voraussetzungen bestehen daher die $n$ Gleichungen:
\[
\left[ p_1 - \frac{\partial F}{\partial x_1}, V \right] = 0, \cdots \left[ p_n - \frac{\partial F}{\partial x_n}, V \right] = 0
\]
vermöge \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)}.

Andererseits wird:
\[
[z - F, V] = - \sum_{1}^{n}{}^{\nu} \frac{\partial V}{\partial p_\nu} \left( p_\nu - \frac{\partial F}{\partial x_\nu} \right),
\]
was ebenfalls vermöge \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} verschwindet; folglich erhalten wir den

\par\Needspace{4\baselineskip}
\Folio{89}{Kapitel 4}{lie-II-contents}{\PrintNumber{89}{89}}
\LieSatz{lie-tg-II-de}{4}{4} \textit{Umfasst}\EDNote{fn21}{89}{*)}{Der wichtige \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-4}{Satz~4}} rührt, wenn auch in anderer Form, von \textit{Cauchy} her. Es ist aber zu beachten, dass \textit{Pfaff}, der zuerst die partiellen Differentialgleichungen erster Ordnung in beliebig vielen Veränderlichen integrirte, schon früher einen analogen, wenn auch specielleren Satz aufgestellt hatte.} \textit{ein Gleichungensystem von der Form:}
\begin{equation}\tag{11}
z - F(x_1 \cdots x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \cdots p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
\textit{die Gleichung: $V(z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n) = 0$, so umfasst es auch jede der nachstehenden $n + 1$ Gleichungen:}
\[
[z - F, V] = 0, \quad \left[ p_1 - \frac{\partial F}{\partial x_1}, V \right] = 0, \cdots \left[ p_n - \frac{\partial F}{\partial x_n}, V \right] = 0.
\]

Es ist zweckmässig, dieses Ergebniss in einer anderen Form auszusprechen.

Der Klammerausdruck $[Vf]$ stellt eine infinitesimale Transformation\EDNote{fn22}{89}{**)}{Die wichtige Auffassung des \textit{Poisson}schen Klammerausdrucks als des Symboles einer infinitesimalen Transformation wurde entwickelt und verwerthet in der Abhandlung: Theorie der Transformationsgruppen II, von \textit{Sophus Lie}; Archiv for Mathematik, Christiania 1876; vgl. auch Math. Ann. Bd. VIII, S. 239 und S.~303.} dar, diejenige nämlich, welche den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die unendlich kleinen Incremente:
\[
\delta z = \sum_{1}^{n}{}^{\nu} p_\nu \frac{\partial V}{\partial p_\nu} \delta t, \quad \delta x_i = \frac{\partial V}{\partial p_i} \delta t, \quad \delta p_i = - \left( \frac{\partial V}{\partial x_i} + p_i \frac{\partial V}{\partial z} \right) \delta t \range{i = 1 \cdots n}
\]
ertheilt. Dass die Ausdrücke:
\[
[z - F, V], \quad \left[ p_1 - \frac{\partial F}{\partial x_1}, V \right] \cdots \left[ p_n - \frac{\partial F}{\partial x_n}, V \right]
\]
oder was auf dasselbe hinauskommt, die Ausdrücke:
\[
[V, z - F], \quad \left[ V, p_1 - \frac{\partial F}{\partial x_1} \right] \cdots \left[ V, p_n - \frac{\partial F}{\partial x_n} \right]
\]
sämmtlich vermöge \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} verschwinden, kommt daher nach \mbox{\hyperlink{lie-tg-II-de-S-37}{S.~37}} f. darauf hinaus, dass das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} die infinitesimale Transformation $[V, f]$ gestattet. Folglich kann \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-4}{Satz~4}} auch so ausgedrückt werden:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{5} \textit{Umfasst das Gleichungensystem:}
\begin{equation}\tag{11}
z - F(x_1 \cdots x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \cdots p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
\textit{die Gleichung: $V(z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n) = 0$, so gestattet es die infinitesimale Transformation $[V, f]$.}

Hieraus ergiebt sich insbesondere, dass \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} die $n + 1$ infinitesimalen Transformationen:
\Folio{90}{Kapitel 4}{lie-II-contents}{\PrintNumber{90}{90}}\[
[z - F, f], \quad \left[ p_1 - \frac{\partial F}{\partial x_1}, f \right], \cdots \left[ p_n - \frac{\partial F}{\partial x_n}, f \right]
\]
gestattet. Wirklich verschwinden die Ausdrücke:
\begin{gather*}
\left[ z - F, p_i - \frac{\partial F}{\partial x_i} \right] = - \left( p_i - \frac{\partial F}{\partial x_i} \right) \\
\left[ p_i - \frac{\partial F}{\partial x_i}, p_\varkappa - \frac{\partial F}{\partial x_\varkappa} \right] = - \frac{\partial^2 F}{\partial x_\varkappa \partial x_i} + \frac{\partial^2 F}{\partial x_i \partial x_\varkappa} \equiv 0
\end{gather*}
sämmtlich vermöge \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)}.

Bemerkenswerth ist die folgende Form:
\hypertarget{lie-tg-II-de-Kap-4-Eq-11p}{}
\begin{equation}\tag{11$'$}
\left\{
\begin{gathered}
z - p_1 x_1 - \cdots - p_n x_n - \left( F - x_1 \frac{\partial F}{\partial x_1} - \cdots - x_n \frac{\partial F}{\partial x_n} \right) = 0 \\
p_1 - \frac{\partial F}{\partial x_1} = 0, \cdots p_n - \frac{\partial F}{\partial x_n} = 0,
\end{gathered}
\right.
\end{equation}
welche das System \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} erhalten kann. Bildet man nämlich aus den linken Seiten von irgend zweien der Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-11p}{(11$'$)} den Klammerausdruck $[\;]$, so erhält man stets identisch Null.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{25}

Es sei:
\[
V_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0, \cdots V_{n+1}(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0
\]
ein $(n + 1)$-gliedriges Gleichungensystem, welches die Form:
\begin{equation}\tag{11}
z - F(x_1 \cdots x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \cdots p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
erhalten kann. Nach \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-5}{Satz~5}} gestattet dann das System \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} jede der $n + 1$ infinitesimalen Transformationen:
\[
[V_1 f] \cdots [V_{n+1} f]
\]
hieraus aber folgt (vgl. \mbox{\hyperlink{lie-tg-II-de-S-38}{S.~38}}), dass auch das System: $V_1 = 0,\allowbreak{} \allowbreak{}\cdots V_{n+1} = 0$ selbst alle diese infinitesimalen Transformationen zulässt, anders ausgesprochen, dass \textit{alle Ausdrücke: $[V_i V_\nu]$ vermöge: $V_1 = 0,\allowbreak{} \allowbreak{}\cdots V_{n+1} = 0$ den Werth Null annehmen.}

Diese Bemerkung führt uns dazu, überhaupt ein beliebiges Gleichungensystem:
\hypertarget{lie-tg-II-de-Kap-4-Eq-12}{}
\begin{equation}\tag{12}
\Phi_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0, \cdots \Phi_m(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0
\end{equation}
zu betrachten, welches so beschaffen ist, dass alle $[\Phi_i \Phi_\varkappa]$ vermöge $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ verschwinden.

Das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-4-Eq-12}{(12)} gestattet nach unsrer Voraussetzung die $m$ infinitesimalen Transformationen:
\[
[\Phi_1 f] \cdots [\Phi_m f];
\]
\Folio{91}{Kapitel 4}{lie-II-contents}{\PrintNumber{91}{91}}ist daher: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_m = 0$ irgend ein mit \hyperlink{lie-tg-II-de-Kap-4-Eq-12}{(12)} äquivalentes Gleichungensystem, so gestattet auch dieses die eben geschriebenen infinitesimalen Transformationen; es verschwinden demnach die Ausdrücke $[\Phi_i \Psi_\varkappa]$ sämmtlich vermöge: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_m = 0$ und in Folge dessen auch vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$. Nun aber ist $[\Psi_\varkappa \Phi_i] = - [\Phi_i \Psi_\varkappa]$, es verschwinden also auch alle $[\Psi_\varkappa \Phi_i]$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ oder, was auf dasselbe hinauskommt: das Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ gestattet die $m$ infinitesimalen Transformationen:
\[
[\Psi_1 f] \cdots [\Psi_m f];
\]
von dem äquivalenten Gleichungensysteme: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_m = 0$ gilt daher dasselbe; kurz es verschwinden alle: $[\Psi_i \Psi_\varkappa]$ vermöge: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_m = 0$.

Damit haben wir das äusserst wichtige

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{10} \gesperrt{\textit{Ist ein $m$-gliedriges Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ so beschaffen, dass alle Ausdrücke: $[\Phi_i \Phi_\varkappa]$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ verschwinden, so besitzt auch jede andere Form: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_m = 0$ dieses Gleichungensystems die Eigenschaft, dass alle Ausdrücke: $[\Psi_i \Psi_\varkappa]$ vermöge: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_m = 0$ verschwinden.}}\EDNote{fn23}{91}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1874; Math. Ann. Bd. IX; Abhandlungen der kgl. Sächs. Ges. d. W., Bd. XIV.}

Man darf hierbei nicht vergessen, dass die Gleichungensysteme: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ und: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_m = 0$ beide den Anforderungen genügen müssen, welche wir nach \mbox{\hyperlink{lie-tg-II-de-Kap-2}{Kap.~2}}, \mbox{\hyperlink{lie-tg-II-de-S-35}{S.~35}} an jedes Gleichungensystem stellen, das wir untersuchen.

\begin{kleindruck}
Die Entwickelungen, welche uns zu dem \mbox{\hyperlink{lie-tg-II-de-Thm-10}{Theoreme~10}} geführt haben, liefern insbesondere auch noch den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{6} \textit{Gestattet ein $m$-gliedriges Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ in den Veränderlichen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die $m$ infinitesimalen Transformationen: $[\Phi_1 f] \cdots [\Phi_m f]$, so gestattet es auch jede infinitesimale Transformation: $[\Psi f]$, in welcher die Function $\Psi$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ verschwindet.}
\end{kleindruck}

Aus dem \mbox{\hyperlink{lie-tg-II-de-Thm-10}{Theoreme~10}} lassen sich viele wichtige Schlüsse ziehen. Wir beginnen mit einigen besonders einfachen.

Soll ein $(n + 1)$-gliedriges Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ auf die Form:
\begin{equation}
z - F(x_1 \cdots x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \cdots p_n - \frac{\partial F}{\partial x_n} = 0 \tag{11}
\end{equation}
gebracht werden können, so müssen nach einer früheren Bemerkung
\Folio{92}{Kapitel 4}{lie-II-contents}{\PrintNumber{92}{92}}(\mbox{\hyperlink{lie-tg-II-de-S-90}{S.~90}}) alle $[\Phi_i \Phi_\varkappa]$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ verschwinden, und ausserdem muss es möglich sein, die Gleichungen: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ nach $z, p_1 \cdots p_n$ aufzulösen. Ist die erste dieser beiden Bedingungen erfüllt, so braucht es die zweite noch nicht zu sein, das zeigt schon das specielle Gleichungensystem: $z = 0,\allowbreak{} x_1 = 0,\allowbreak{} \allowbreak{}\cdots x_n = 0$; ist aber nicht blos die erste Bedingung erfüllt sondern auch die zweite, so kann: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ die Form erhalten:
\hypertarget{lie-tg-II-de-Kap-4-Eq-13}{}
\begin{equation}
z - F(x_1 \cdots x_n) = 0, \quad p_1 - F_1(x_1 \cdots x_n) = 0, \cdots p_n - F_n(x_1 \cdots x_n) = 0 \tag{13}
\end{equation}
und da nach \mbox{\hyperlink{lie-tg-II-de-Thm-10}{Theorem~10}} jeder Ausdruck
\[
[p_i - F_i,\; z - F] = p_i - \frac{\partial F}{\partial x_i}
\]
vermöge \hyperlink{lie-tg-II-de-Kap-4-Eq-13}{(13)} verschwindet, so ergiebt sich: $F_i = \frac{\partial F}{\partial x_i}$. Berücksichtigen wir jetzt noch, dass \hyperlink{lie-tg-II-de-Kap-4-Eq-11}{(11)} das allgemeinste nach $z, p_1 \cdots p_n$ auflösbare $(n + 1)$-gliedrige Gleichungensystem ist, welches die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ erfüllt, so erhalten wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{7} \textit{Ein nach $z, p_1 \cdots p_n$ auflösbares Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ erfüllt dann und nur dann die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, wenn alle Ausdrücke: $[\Phi_i,\allowbreak{} \Phi_\varkappa]$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ verschwinden.}

Zu gleicher Zeit ergeben sich die beiden folgenden Sätze:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{8} \textit{Ein nach $z, p_1 \cdots p_n$ auflösbares Gleichungensystem:}
\[
\Phi_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = a_1, \cdots \Phi_{n+1}(z, x_1 \cdots x_n, p_1 \cdots p_n) = a_{n+1}
\]
\textit{erfüllt dann und nur dann für alle Werthe der Parameter $a_1 \cdots a_{n+1}$ die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, wenn alle $[\Phi_i \Phi_\varkappa]$ identisch verschwinden.}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{9} \textit{Ist es möglich zu $m < n + 1$ gegebenen Gleichungen: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ weitere $n + 1 - m$ Gleichungen: $\Psi_{m+1} = a_{m+1},\allowbreak{} \allowbreak{}\cdots \Psi_{n+1} = a_{n+1}$ hinzuzufügen, so dass ein $(n + 1)$-gliedriges Gleichungensystem entsteht, welches nach $z, p_1 \cdots p_n$ auflösbar ist und die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ für alle Werthe der Parameter $a_{m+1} \allowbreak{}\cdots a_{n+1}$ befriedigt, so verschwinden alle Ausdrücke: $[\Phi_i,\allowbreak{} \Phi_\varkappa],\allowbreak{} [\Phi_i,\allowbreak{} \Psi_\varkappa],\allowbreak{} [\Psi_i,\allowbreak{} \Psi_\varkappa]$ vermöge der $m$ gegebenen Gleichungen.}\EDNote{fn24}{92}{*)}{In seinen Untersuchungen über partielle Differentialgleichungen erster Ordnung beschränkt sich \textit{Jacobi} fast immer auf den Fall, dass die unbekannte Function $z$ nicht explicite vorkommt. In Folge dessen sind die wichtigen \hyperlink{lie-tg-II-de-Kap-4-Satz-7}{Sätze 7}, \hyperlink{lie-tg-II-de-Kap-4-Satz-8}{8} und \hyperlink{lie-tg-II-de-Kap-4-Satz-9}{9} des Textes nicht von ihm aufgestellt worden, während sie allerdings zu seinen Theoremen in naher Beziehung stehen.}

\par\Needspace{5\baselineskip}
\Folio{93}{Kapitel 4}{lie-II-contents}{\PrintNumber{93}{93}}
\LiePar{lie-tg-II-de}{26}

Nunmehr wenden wir uns zur Ableitung allgemeinerer Sätze.

Nach \mbox{\hyperlink{lie-tg-II-de-Thm-9}{Theorem~9}}, \mbox{\hyperlink{lie-tg-II-de-S-82}{S.~82}} befriedigt ein $(n + 1)$-gliedriges Gleichungensystem dann und nur dann die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, wenn es die Form:
\hypertarget{lie-tg-II-de-Kap-4-Eq-14}{}
\begin{equation}
\left\{
\begin{gathered}
z - p_{\alpha_1} x_{\alpha_1} - \cdots - p_{\alpha_q} x_{\alpha_q} - W(p_{\alpha_1} \cdots p_{\alpha_q}, x_{\alpha_{q+1}} \cdots x_{\alpha_n}) = 0 \\
x_{\alpha_1} + \frac{\partial W}{\partial p_{\alpha_1}} = 0, \cdots x_{\alpha_q} + \frac{\partial W}{\partial p_{\alpha_q}} = 0 \\
p_{\alpha_{q+1}} - \frac{\partial W}{\partial x_{\alpha_{q+1}}} = 0, \cdots p_{\alpha_n} - \frac{\partial W}{\partial x_{\alpha_n}} = 0.
\end{gathered}
\right. \tag{14}
\end{equation}
erhalten kann.

Ist nun die Functionaldeterminante:
\hypertarget{lie-tg-II-de-Kap-4-Eq-15}{}
\begin{equation}
\sum \pm \frac{\partial}{\partial p_{\alpha_1}} \frac{\partial W}{\partial p_{\alpha_1}} \cdots \frac{\partial}{\partial p_{\alpha_q}} \frac{\partial W}{\partial p_{\alpha_q}} \tag{15}
\end{equation}
nicht identisch null, so lassen sich die Gleichungen:
\[
x_{\alpha_1} + \frac{\partial W}{\partial p_{\alpha_1}} = 0, \cdots x_{\alpha_q} + \frac{\partial W}{\partial p_{\alpha_q}} = 0
\]
nach $p_{\alpha_1} \allowbreak{}\cdots p_{\alpha_q}$ auflösen und unser System \hyperlink{lie-tg-II-de-Kap-4-Eq-14}{(14)} lässt sich demzufolge auch in der Form:
\[
z - F(x_1 \cdots x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \cdots p_n - \frac{\partial F}{\partial x_n} = 0
\]
darstellen. Bilden wir daher aus den linken Seiten von irgend zweien der Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-14}{(14)} den Klammerausdruck $[\;]$, so erhalten wir nach \mbox{\hyperlink{lie-tg-II-de-Thm-10}{Theorem~10}} stets eine Function von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche vermöge \hyperlink{lie-tg-II-de-Kap-4-Eq-14}{(14)} verschwindet.

Damit haben wir eine Eigenschaft gefunden, welche dem Gleichungensysteme \hyperlink{lie-tg-II-de-Kap-4-Eq-14}{(14)} zukommt, sobald die Determinante \hyperlink{lie-tg-II-de-Kap-4-Eq-15}{(15)} nicht identisch verschwindet. Es ist aber klar, dass diese Eigenschaft auch bei identischem Verschwinden von \hyperlink{lie-tg-II-de-Kap-4-Eq-15}{(15)} nicht verloren gehen kann; denn dass die besprochenen Klammerausdrücke vermöge \hyperlink{lie-tg-II-de-Kap-4-Eq-14}{(14)} null werden, das kann doch unmöglich eine Folge des Nichtverschwindens der Determinante \hyperlink{lie-tg-II-de-Kap-4-Eq-15}{(15)} sein. Wirklich ergiebt sich durch Ausrechnung:
\begin{gather*}
\left[z - p_{\alpha_1} x_{\alpha_1} - \cdots - p_{\alpha_q} x_{\alpha_q} - W,\; x_{\alpha_i} + \frac{\partial W}{\partial p_{\alpha_i}}\right] = - \left(x_{\alpha_i} + \frac{\partial W}{\partial p_{\alpha_i}}\right) \\
\left[z - p_{\alpha_1} x_{\alpha_1} - \cdots - p_{\alpha_q} x_{\alpha_q} - W,\; p_{\alpha_\varkappa} - \frac{\partial W}{\partial x_{\alpha_\varkappa}}\right] = - \left(p_{\alpha_\varkappa} - \frac{\partial W}{\partial x_{\alpha_\varkappa}}\right) \\
\left[x_{\alpha_i} + \frac{\partial W}{\partial p_{\alpha_i}},\; x_{\alpha_{\mathfrak{i}}} + \frac{\partial W}{\partial p_{\alpha_{\mathfrak{i}}}}\right] \equiv 0 \qquad \left[p_{\alpha_\varkappa} - \frac{\partial W}{\partial p_{\alpha_\varkappa}},\; p_{\alpha_{\mathfrak{k}}} - \frac{\partial W}{\partial p_{\alpha_{\mathfrak{k}}}}\right] \equiv 0 \\
\left[x_{\alpha_i} + \frac{\partial W}{\partial p_{\alpha_i}},\; p_{\alpha_\varkappa} - \frac{\partial W}{\partial x_{\alpha_\varkappa}}\right] \equiv 0,
\Sic{2-K021}\end{gather*}
\Folio{94}{Kapitel 4}{lie-II-contents}{\PrintNumber{94}{94}}wo $i$ und $\mathfrak{i}$ irgend welche der Zahlen $1, 2 \cdots q$ bedeuten und $\varkappa,\allowbreak{} \mathfrak{k}$ irgend welche der Zahlen $q + 1, \cdots n$.

Demnach erkennen wir bei Berücksichtigung des \mbox{\hyperlink{lie-tg-II-de-Thm-10}{Theorems~10}}, dass der Satz besteht:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{10} \textit{Erfüllt ein $(n + 1)$-gliedriges Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, so verschwinden alle $[\Phi_i \Phi_\varkappa]$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$.}

\begin{kleindruck}
Dieser Satz kann auch folgendermassen ausgedrückt werden:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{11} \textit{Wenn ein $(n + 1)$-gliedriges Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ erfüllt, so gestattet es jede der $n + 1$ infinitesimalen Transformationen: $[\Phi_1 f],\allowbreak{} \cdots [\Phi_{n+1} f]$.}
\end{kleindruck}

Man kann zeigen, dass der \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-10}{Satz~10}} sich umkehren lässt. Um das ausführen zu können, schicken wir zunächst einen Hülfssatz voraus, der auch an und für sich bemerkenswerth ist.

Es liege in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ ein $(n + 1)$-gliedriges Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ vor, welches so beschaffen ist, dass alle $[\Phi_i \Phi_\varkappa]$ vermöge desselben verschwinden.

Wären alle $n + 1$ Functionen $\Phi$ von $z$ frei, so ergäbe das Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ eine gewisse Anzahl, sagen wir $l > 0$ unabhängige Relationen:
\[
W_1(x_1 \cdots x_n) = 0, \cdots W_l(x_1 \cdots x_n) = 0
\]
zwischen $x_1 \cdots x_n$ allein und es liesse sich andrerseits nach gerade $n - l + 1$ von den $p$ etwa nach: $p_l,\allowbreak{} p_{l+1} \allowbreak{}\cdots p_n$ auflösen:
\[
p_l - \varphi_l(p_1 \cdots p_{l-1}, x_1 \cdots x_n) = 0, \cdots p_n - \varphi_n(p_1 \cdots p_{l-1}, x_1 \cdots x_n) = 0.
\]
Aus den $l$ Gleichungen: $W_1 = 0,\allowbreak{} \allowbreak{}\cdots W_l = 0$ könnten wir nun die $l - 1$ Veränderlichen: $x_1 \cdots x_{l-1}$ fortschaffen und wir bekämen so mindestens eine Relation zwischen $x_l \cdots x_n$ allein. Enthielte aber diese Relation zum Beispiel $x_l$, so liesse sie sich auf die Form:
\[
x_l - \psi(x_{l+1} \cdots x_n) = 0
\]
bringen und es müsste nach \mbox{\hyperlink{lie-tg-II-de-Thm-10}{Theorem~10}} der Ausdruck:
\[
[p_l - \varphi_l,\; x_l - \psi] = 1
\]
vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ verschwinden. Das ist widersinnig, wir sehen also: der Fall, dass $\Phi_1 \allowbreak{}\cdots \Phi_{n+1}$ sämmtlich von $z$ frei sind, kann nicht eintreten. Damit haben wir den versprochenen Hülfssatz gewonnen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{12} \textit{Sind $n + 1$ unabhängige Gleichungen: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ in den Veränderlichen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ so beschaffen,}
\Folio{95}{Kapitel 4}{lie-II-contents}{\PrintNumber{95}{95}}\textit{dass alle $[\Phi_i \Phi_\varkappa]$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ verschwinden, so sind die $n + 1$ Functionen: $\Phi_1 \allowbreak{}\cdots \Phi_{n+1}$ nicht sämmtlich von $z$ frei.}

Wir schaffen nunmehr $z$ aus dem $(n + 1)$-gliedrigen Gleichungensysteme: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ fort, dann erhalten wir in $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ allein ein $n$-gliedriges Gleichungensystem:
\[
\Psi_1(x_1 \cdots x_n, p_1 \cdots p_n) = 0, \cdots \Psi_n(x_1 \cdots x_n, p_1 \cdots p_n) = 0,
\]
welches so beschaffen ist, dass jedes $[\Psi_i \Psi_\varkappa]$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ ja sogar schon vermöge: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_n = 0$ verschwindet.

Liefert das Gleichungensystem: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_n = 0$ gerade $l \geqq 0$ unabhängige Relationen:
\[
\Omega_1(x_1 \cdots x_n) = 0, \cdots \Omega_l(x_1 \cdots x_n) = 0
\]
zwischen $x_1 \cdots x_n$ allein, so lässt es sich nach $n - l$ von den $p$ etwa nach $p_{l+1} \cdots p_n$ auflösen:
\[
p_{l+1} - \varphi_{l+1}(p_1 \cdots p_l, x_1 \cdots x_n) = 0, \cdots p_n - \varphi_n(p_1 \cdots p_l, x_1 \cdots x_n) = 0.
\]
Daraus erkennen wir ähnlich wie oben, dass sich aus den Gleichungen: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_l = 0$ keine Relation zwischen $x_{l+1} \cdots x_n$ allein ergiebt, dass also diese Gleichungen nach $x_1 \cdots x_l$ auflösbar sind:
\[
x_1 - \varphi_1(x_{l+1} \cdots x_n) = 0, \cdots x_l - \varphi_l(x_{l+1} \cdots x_n) = 0.
\]
Das System der $n$ Gleichungen:
\[
x_1 - \varphi_1 = 0, \cdots x_l - \varphi_l = 0, \quad p_{l+1} - \varphi_{l+1} = 0, \cdots p_n - \varphi_n = 0
\]
ist dann offenbar mit dem Gleichungensysteme: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_n = 0$ äquivalent.

Durch die vorstehenden Ueberlegungen ist bewiesen, dass das Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ sich nach $z,\allowbreak{} x_1 \allowbreak{}\cdots x_l,\allowbreak{} p_{l+1} \allowbreak{}\cdots p_n$ auflösen lässt, und dass es somit auch die Form:
\hypertarget{lie-tg-II-de-Kap-4-Eq-16}{}
\begin{equation}
\left\{
\begin{gathered}
z - x_1 p_1 - \cdots - x_l p_l - W(p_1 \cdots p_l, x_{l+1} \cdots x_n) = 0 \\
x_1 + W_1 = 0, \cdots x_l + W_l = 0, \quad p_{l+1} - W_{l+1} = 0, \cdots p_n - W_n = 0
\end{gathered}
\right. \tag{16}
\end{equation}
erhalten kann, wo $W_1 \cdots W_n$ ebenso wie $W$ nur von $p_1 \allowbreak{}\cdots p_l,\allowbreak{} x_{l+1} \allowbreak{}\cdots x_n$ abhängen. Bilden wir aber die Klammerausdrücke:
\begin{gather*}
\left[z - x_1 p_1 - \cdots - x_l p_l - W,\; x_i + W_i\right] = - \left(x_i + \frac{\partial W}{\partial p_i}\right) \\
\left[z - x_1 p_1 - \cdots - x_l p_l - W,\; p_\varkappa - W_\varkappa\right] = - \left(p_\varkappa - \frac{\partial W}{\partial x_\varkappa}\right), \\
\range{i = 1 \cdots l;\; \varkappa = l + 1 \cdots n},
\end{gather*}
welche sämmtlich vermöge \hyperlink{lie-tg-II-de-Kap-4-Eq-16}{(16)} verschwinden müssen, so sehen wir, dass $W_1 \cdots W_n$ die Werthe haben:
\[
W_1 = \frac{\partial W}{\partial p_1}, \cdots W_l = \frac{\partial W}{\partial p_l}, \quad W_{l+1} = \frac{\partial W}{\partial x_{l+1}}, \cdots W_n = \frac{\partial W}{\partial x_n}
\]
\Folio{96}{Kapitel 4}{lie-II-contents}{\PrintNumber{96}{96}}und dass \hyperlink{lie-tg-II-de-Kap-4-Eq-16}{(16)}, also auch das äquivalente System: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ die Pfaffsche Gleichung: $dz - p_1dx_1 - \cdots - p_ndx_n = 0$ befriedigt.

Dadurch ist die Umkehrbarkeit des \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-10}{Satzes~10}} bewiesen und wir bekommen das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{11} \gesperrt{\textit{Ein System von $n + 1$ unabhängigen Gleichungen: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ befriedigt die Pfaffsche Gleichung: $dz - p_1dx_n - \cdots - p_ndx_n = 0$\Sic{2-K022}
dann und nur dann, wenn alle $[\Phi_i \Phi_\varkappa]$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ verschwinden.}}\EDNote{fn25}{96}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1874; Math. Ann. Bd. IX; Abhandlungen der Kgl. Sächsischen Ges. d. W. Bd. XII.}

Zu erwähnen ist noch, dass man jedes $(n + 1)$-gliedrige Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$, vermöge dessen alle $[\Phi_i \Phi_\varkappa]$ verschwinden, auf eine solche Form: $X_1 = 0,\allowbreak{} \allowbreak{}\cdots X_{n+1} = 0$ bringen kann, dass alle $[X_i X_\varkappa]$ identisch null sind. Zunächst kann man nämlich, wie wir eben gesehen haben, das System: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1}$\Sic{2-K023}
in der Form darstellen:
\hypertarget{lie-tg-II-de-Kap-4-Eq-17}{}
\begin{equation}
\tag{17}
\left\{
\begin{gathered}
z - x_{\alpha_1} p_{\alpha_1} - \cdots - x_{\alpha_q} p_{\alpha_q} - W(p_{\alpha_1} \cdots p_{\alpha_q}, x_{\alpha_{q+1}} \cdots x_{\alpha_n}) = 0 \\
x_{\alpha_1} + \frac{\partial W}{\partial p_{\alpha_1}} = 0, \cdots x_{\alpha_q} + \frac{\partial W}{\partial p_{\alpha_q}} = 0 \\
p_{\alpha_{q+1}} - \frac{\partial W}{\partial x_{\alpha_{q+1}}} = 0, \cdots p_{\alpha_n} - \frac{\partial W}{\partial x_{\alpha_n}} = 0.
\end{gathered}
\right.
\end{equation}

Das System \hyperlink{lie-tg-II-de-Kap-4-Eq-17}{(17)} aber ist äquivalent mit dem folgenden:
\hypertarget{lie-tg-II-de-Kap-4-Eq-18}{}
\begin{equation}
\tag{18}
\left\{
\begin{gathered}
z - x_{\alpha_{q+1}} p_{\alpha_{q+1}} - \cdots - x_{\alpha_n} p_{\alpha_n} - W + p_{\alpha_1} \frac{\partial W}{\partial p_{\alpha_1}} + \cdots + x_{\alpha_n} \frac{\partial W}{\partial x_{\alpha_n}} \\
x_{\alpha_1} + \frac{\partial W}{\partial p_{\alpha_1}} = 0, \cdots x_{\alpha_q} + \frac{\partial W}{\partial p_{\alpha_q}} = 0 \\
p_{\alpha_{q+1}} - \frac{\partial W}{\partial x_{\alpha_{q+1}}} = 0, \cdots p_{\alpha_n} - \frac{\partial W}{\partial x_{\alpha_n}} = 0
\end{gathered}
\right.
\Sic{2-K024}\end{equation}
und bildet man hier aus den linken Seiten zweier Gleichungen den Klammerausdruck $[\ ]$, so erhält man stets identisch Null.

Aus dem \mbox{\hyperlink{lie-tg-II-de-Thm-11}{Theoreme~11}} folgt sofort der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{13} \textit{Ein System von $n + 1$ unabhängigen Gleichungen:}
\[
\Phi_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = a_1, \cdots \Phi_{n+1}(z, x_1 \cdots x_n, p_1 \cdots p_n) = a_{n+1}
\]
\textit{erfüllt die Pfaffsche Gleichung: $dz - p_1dx_1 - \cdots - p_ndx_n = 0$ dann und nur dann für alle Werthe der Parameter $a_1 \cdots a_{n+1}$, wenn sämmtliche Ausdrücke: $[\Phi_i \Phi_\varkappa]$ identisch verschwinden.}

Sind zwei Functionen $\Phi$ und $\Psi$ der Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ so beschaffen, dass der Ausdruck $[\Phi \Psi]$ identisch verschwindet,
\Folio{97}{Kapitel 4}{lie-II-contents}{\PrintNumber{97}{97}}so sagt man von ihnen, dass sie in \textit{Involution} liegen. Ein System von $l$ solchen unabhängigen Functionen: $\Psi_1(z,\allowbreak{} x,\allowbreak{} p) \allowbreak{}\cdots \Psi_l(z,\allowbreak{} x,\allowbreak{} p)$, welche paarweise in Involution liegen, heisst ein \textit{$l$-gliedriges Involutionssystem.}\EDNote{fn26}{97}{*)}{Der \textit{allgemeine} Begriff, sowie die Bezeichnung \textit{Involutionssystem} wurden eingeführt in der Abhandlung: „Kurzes Resumé mehrerer neuen Theorien“ von \textit{Sophus Lie}, Gesell. d. W. zu Christiania Mai 1872; vgl. auch dieselben Verhandlungen für 1873, S. 19. In \textit{Jacobi's} Untersuchungen kommen nur \textit{specielle} Involutionssysteme vor, die \textit{lästigen Beschränkungen} unterworfen sind; \textit{Jacobi} setzt nämlich voraus, dass \textit{die betreffenden Functionen} von $z$ frei und \textit{in Bezug auf $p_1 \cdots p_n$ unabhängig sind.}}

Da ein $(n + 1)$-gliedriges Gleichungensystem $\Phi_1 = a_1 \allowbreak{}\cdots \Phi_{n+1} = a_{n+1}$, welches die Pfaffsche Gleichung $dz - p_1dx_1 - \cdots - p_ndx_n = 0$ erfüllt, nicht von $z$ frei sein kann, folgt

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{14} \textit{Bilden $\Phi_1 \allowbreak{}\cdots \Phi_{n+1}$ ein $(n + 1)$-gliedriges Involutionssystem, so muss mindestens eine unter den Functionen $\Phi$ die Grösse $z$ enthalten.}

Eine einfachere Ableitung dieses Satzes wird später gegeben.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{27}

Erfüllt ein $m$-gliedriges Gleichungensystem:
\[
\Phi_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = a_1, \cdots \Phi_m(z, x_1 \cdots x_n, p_1 \cdots p_m) = a_m
\Sic{2-K025}\]
für alle Werthe der Parameter $a_1 \cdots a_m$ die Pfaffsche Gleichung: $dz - p_1dx_1 - \cdots - p_ndx_n = 0$, so verschwindet der Ausdruck: $dz - p_1dx_1 - \cdots - p_ndx_n$ bei beliebig gewählten $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ für jedes Werthsystem: $dz,\allowbreak{} dx_1 \allowbreak{}\cdots dx_n,\allowbreak{} dp_1 \allowbreak{}\cdots dp_n$, welches die $m$ Gleichungen:
\[
d\Phi_i = \frac{\partial \Phi_i}{\partial z} dz + \sum_1^n{}^\nu \frac{\partial \Phi_i}{\partial x_\nu} dx_\nu + \sum_1^n{}^\nu \frac{\partial \Phi_i}{\partial p_\nu} dp_\nu = 0
\range{i = 1, 2 \cdots m}
\]
befriedigt. Es ist daher möglich $m$ solche Functionen $\lambda_1 \allowbreak{}\cdots \lambda_m$ von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ anzugeben, dass die Identität:
\hypertarget{lie-tg-II-de-Kap-4-Eq-19}{}
\begin{equation}
\tag{19}
dz - p_1dx_1 - \cdots - p_ndx_n \equiv \lambda_1 d\Phi_1 + \cdots + \lambda_m d\Phi_m
\end{equation}
besteht. Man findet diese Functionen $\lambda_1 \allowbreak{}\cdots \lambda_m$ durch Auflösung der Gleichungen:
\hypertarget{lie-tg-II-de-Kap-4-Eq-20}{}
\begin{equation}
\tag{20}
\left\{
\begin{aligned}
\lambda_1 \frac{\partial \Phi_1}{\partial z} + \cdots + \lambda_m \frac{\partial \Phi_m}{\partial z} &= 1 \\
\lambda_1 \frac{\partial \Phi_1}{\partial x_i} + \cdots + \lambda_m \frac{\partial \Phi_m}{\partial x_i} &= - p_i \\
\lambda_1 \frac{\partial \Phi_1}{\partial p_i} + \cdots + \lambda_m \frac{\partial \Phi_m}{\partial p_i} &= 0
\end{aligned}
\right.
\range{i = 1 \cdots n},
\end{equation}
\Folio{98}{Kapitel 4}{lie-II-contents}{\PrintNumber{98}{98}}welche unter den gemachten Voraussetzungen sicher mit einander verträglich sind und wegen der Unabhängigkeit von $\Phi_1 \cdots \Phi_m$ die Unbekannten $\lambda_1 \allowbreak{}\cdots \lambda_m$ eindeutig bestimmen.

Denken wir uns jetzt umgekehrt $2m$ Functionen $\Phi_1 \cdots \Phi_m$, $\lambda_1 \allowbreak{}\cdots \lambda_m$ vorgelegt, welche \hyperlink{lie-tg-II-de-Kap-4-Eq-19}{(19)} identisch erfüllen. Sind die Functionen $\Phi_1 \cdots \Phi_m$ nicht von einander unabhängig, so können wir \hyperlink{lie-tg-II-de-Kap-4-Eq-19}{(19)} durch eine Identität von derselben Gestalt ersetzen, in welcher die Zahl $m$ einen kleineren Werth besitzt; denn sind zum Beispiel $\Phi_1 \cdots \Phi_l$ von einander unabhängig, während $\Phi_{l+1} \allowbreak{}\cdots \Phi_m$ sich durch $\Phi_1 \cdots \Phi_l$ allein ausdrücken lassen, so lässt sich \hyperlink{lie-tg-II-de-Kap-4-Eq-19}{(19)} offenbar auf die Form bringen:
\[
dz - p_1dx_1 - \cdots - p_ndx_n \equiv \lambda_1' d\Phi_1 + \cdots + \lambda_l' d\Phi_l.
\]
Wir können demnach voraussetzen, dass $\Phi_1 \cdots \Phi_m$ von einander unabhängig sind. Dann aber folgt aus dem Bestehen der Identität \hyperlink{lie-tg-II-de-Kap-4-Eq-19}{(19)}, dass das Gleichungensystem:
\[
\Phi_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = a_1, \cdots \Phi_m(z, x_1 \cdots x_n, p_1 \cdots p_n) = a_m
\]
für alle Werthe der Parameter $a_1 \cdots a_m$ die Pfaffsche Gleichung: $dz - p_1dx_1 - \cdots - p_ndx_n = 0$ befriedigt; das aber ist nach \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-II-de-S-80}{S.~80}} nur möglich, wenn $m \geqq n + 1$
ist, also erhalten wir zunächst den folgenden, aus der Theorie des \textit{Pfaff}schen Problems bekannten

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{15} \textit{Befriedigen $2m$ Functionen: $\lambda_1 \allowbreak{}\cdots \lambda_m$, $\Phi_1 \cdots \Phi_m$ der Veränderlichen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die Gleichung:}
\[
dz - p_1dx_1 - \cdots - p_ndx_n = \lambda_1 d\Phi_1 + \cdots + \lambda_m d\Phi_m
\]
\textit{identisch, so giebt es unter den $m$ Functionen $\Phi_1 \cdots \Phi_m$ mindestens $n + 1$, welche von einander unabhängig sind.}

Ueberdies erhalten wir (\mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-13}{Satz~13}}, \mbox{\hyperlink{lie-tg-II-de-S-96}{S.~96}}) den wichtigen

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{16} \textit{Zum identischen Bestehen einer Gleichung von der Gestalt:}
\hypertarget{lie-tg-II-de-Kap-4-Eq-A-2}{}
\begin{equation}
\tag{A}
dz - p_1dx_1 - \cdots - p_ndx_n = \lambda_1 d\Phi_1 + \cdots + \lambda_{n+1} d\Phi_{n+1}
\end{equation}
\textit{ist nothwendig und hinreichend, dass $\Phi_1 \allowbreak{}\cdots \Phi_{n+1}$ solche von einander unabhängige Functionen der Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ sind, welche paarweise in der Involutionsbeziehung: $[\Phi_i \Phi_\varkappa] \equiv 0$ stehen. Sind $n + 1$ Functionen $\Phi_1 \allowbreak{}\cdots \Phi_{n+1}$ von dieser Beschaffenheit gegeben, so sind $\lambda_1 \allowbreak{}\cdots \lambda_{n+1}$ eindeutig bestimmt und können durch Auflösung von $n + 1$ linearen Gleichungen gefunden werden.}\EDNote{fn27}{98}{*)}{Der wichtige \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-16}{Satz~16}} des Textes wurde zum ersten Male aufgestellt und bewiesen in den Abhandlungen: „Kurzes Resumé mehrerer neuen Theorien“ und „Zur analytischen Theorie der Berührungstransformationen“ von \gesperrt{Sophus Lie}, Verhandlungen der Ges. d. W. zu Christiania, Mai 1872 und Juni 1873. Die daselbst gegebene Begründung des Satzes stützt sich auf \textit{Clebsch's} Theorie des \textit{Pfaff}'schen Problems und setzt, wie Herr \textit{Mayer} in der Note: „Ueber die \textit{Lie}schen Berührungstransformationen\Sic{2-K026} (Göttinger Nachrichten Juni 1874) hervorhebt,
implicite voraus, dass die Grösse $\Phi_{n+1}$ nicht von $z$ frei ist. Hierzu ist indess zu bemerken, dass die $\Phi_1 \allowbreak{}\cdots \Phi_{n+1}$ gleichberechtigt sind, und dass es von vornherein klar ist, dass sie nicht alle von $z$ frei sein können, wenn sie eine Identität \hyperlink{lie-tg-II-de-Kap-4-Eq-A-2}{(A)} erfüllen, und auch nicht, wenn sie ein $(n + 1)$-gliedriges Involutionssystem bilden (vgl. Verh. d. Ges. d. W. zu Christiania für März 1873, S.~38). Es war übrigens grade durch die im Texte dargestellten Entwickelungen, dass der \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-16}{Satz~16}} zuerst gefunden wurde.}

\par\Needspace{5\baselineskip}
\Folio{99}{Kapitel 4}{lie-II-contents}{\PrintNumber{99}{99}}
\LiePar{lie-tg-II-de}{28}

Mit Hülfe des \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-16}{Satzes~16}} können wir leicht ein anderes bemerkenswerthes Resultat ableiten.

Sind $X_1 \cdots X_m$, $P_1 \cdots P_m$ solche Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche die Gleichung:
\[
p_1dx_1 + \cdots + p_ndx_n = P_1dX_1 + \cdots + P_mdX_m
\]
identisch befriedigen, so besteht auch die Gleichung:
\[
dz - p_1dx_1 - \cdots - p_ndx_n = dz - P_1dX_1 - \cdots - P_mdX_m
\]
identisch. Hieraus folgt, dass die Zahl $m \geqq n$
ist.

Beschränken wir uns auf den Fall $m = n$.

Zum Bestehen einer Relation von der Form:
\hypertarget{lie-tg-II-de-Kap-4-Eq-21}{}
\begin{equation}
\tag{21}
dz - p_1dx_1 - \cdots - p_ndx_n = dz - P_1dX_1 - \cdots - P_ndX_n
\end{equation}
ist nach dem \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-16}{Satze~16}} jedenfalls nothwendig, dass die Functionen $X_1(x,\allowbreak{} p) \allowbreak{}\cdots X_n(x,\allowbreak{} p)$ von einander unabhängig sind und dass sie die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-4-Eq-22}{}
\begin{equation}
\tag{22}
[X_i X_\varkappa] = 0, [z, X_i] = \sum_1^n{}^\nu p_\nu \frac{\partial X_i}{\partial p_\nu} = 0
\range{i = 1 \cdots n}
\Sic{2-K027}\end{equation}
identisch befriedigen, mit andern Worten: die von einander unabhängigen Functionen: $X_1 \cdots X_n$ müssen paarweise in Involution liegen und ausserdem in den $p$ homogen von nullter Ordnung sein. Diese nothwendigen Bedingungen sind nun zugleich hinreichend. Sind sie nämlich erfüllt, so besteht nach dem angeführten Satze eine Identität von der Gestalt:
\[
dz - p_1dx_1 - \cdots - p_ndx_n = \lambda dz - \lambda_1 dX_1 - \cdots - \lambda_n dX_n;
\]
aus dieser aber ergiebt sich sofort: $\lambda = 1$ und:
\Folio{100}{Kapitel 4}{lie-II-contents}{\PrintNumber{100}{100}}
\hypertarget{lie-tg-II-de-Kap-4-Eq-23}{}
\begin{equation}
\tag{23}
\sum_1^n{}^\nu \lambda_\nu \frac{\partial X_\nu}{\partial x_i} = p_i, \qquad \sum_1^n{}^\nu \lambda_\nu \frac{\partial X_\nu}{\partial p_i} = 0
\range{i = 1 \cdots n},
\end{equation}
also werden $\lambda_1 \allowbreak{}\cdots \lambda_n$, welche ja durch diese Gleichungen eindeutig bestimmt sind, Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ allein. Wenn daher die vorhin angegebenen Bedingungen erfüllt sind, so besteht sicher eine Identität von der Form \hyperlink{lie-tg-II-de-Kap-4-Eq-21}{(21)}; die Functionen $P_1 \cdots P_n$, welche in derselben auftreten, sind identisch mit den durch die Gleichungen \hyperlink{lie-tg-II-de-Kap-4-Eq-23}{(23)} definirten $\lambda_1 \allowbreak{}\cdots \lambda_n$; bedenkt man noch, dass die $X$ in den $p$ homogen von nullter Ordnung sind, so erkennt man sofort, dass die $P$ homogene Functionen erster Ordnung von $p_1 \cdots p_n$ werden.

Aus dem identischen Bestehen von \hyperlink{lie-tg-II-de-Kap-4-Eq-21}{(21)} folgt endlich, dass auch die Gleichung:
\hypertarget{lie-tg-II-de-Kap-4-Eq-24}{}
\begin{equation}
\tag{24}
p_1dx_1 + \cdots + p_ndx_n = P_1dX_1 + \cdots + P_ndX_n
\end{equation}
identisch erfüllt ist, und da umgekehrt \hyperlink{lie-tg-II-de-Kap-4-Eq-21}{(21)} aus \hyperlink{lie-tg-II-de-Kap-4-Eq-24}{(24)} folgt, so haben wir im Vorstehenden die nothwendigen und hinreichenden Bedingungen für das Bestehen einer Identität von der Form \hyperlink{lie-tg-II-de-Kap-4-Eq-24}{(24)}.

Bevor wir das gewonnene Ergebniss als Satz aussprechen, wollen wir noch Folgendes bemerken.

Da $X_1 \cdots X_n$ von $z$ frei sind, so erhält der Ausdruck $[X_i X_\varkappa]$ die Gestalt:
\[
[X_i X_\varkappa] = \sum_1^n{}^\nu \left( \frac{\partial X_i}{\partial p_\nu} \frac{\partial X_\varkappa}{\partial x_\nu} - \frac{\partial X_i}{\partial x_\nu} \frac{\partial X_\varkappa}{\partial p_\nu} \right).
\]

Nun ist es üblich, für den Ausdruck:
\[
\sum_1^n{}^\nu \left( \frac{\partial \varphi}{\partial p_\nu} \frac{\partial \psi}{\partial x_\nu} - \frac{\partial \varphi}{\partial x_\nu} \frac{\partial \psi}{\partial p_\nu} \right),
\]
in welchem $\varphi$ und $\psi$ zwei beliebige Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bezeichnen, das Symbol: $(\varphi\psi)$ anzuwenden; wir können daher in unserem Falle an Stelle von $[X_i X_\varkappa]$ auch schreiben: $(X_i X_\varkappa)$.

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{17} \textit{Eine Identität von der Form:}
\[
p_1dx_1 + \cdots + p_ndx_n = P_1dX_1 + \cdots + P_mdX_m,
\]
\textit{in welcher die $X$ und $P$ Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ sind, kann nur dann bestehen, wenn $m \geqq n$
ist. Insbesondere ist zum Bestehen einer Identität von der Form:}
\begin{equation}
\tag{24}
p_1dx_1 + \cdots + p_ndx_n = P_1dX_1 + \cdots + P_ndX_n
\end{equation}
\textit{nothwendig und hinreichend, dass die Functionen $X_1 \cdots X_n$ von einander unabhängig sind, dass sie paarweise in der Beziehung: $(X_i X_\varkappa) \equiv 0$}
\Folio{101}{Kapitel 4}{lie-II-contents}{\PrintNumber{101}{101}}\textit{stehen und dass sie in den $p$ homogen von nullter Ordnung sind. Kennt man $n$ Functionen $X_1 \cdots X_n$ von dieser Beschaffenheit, so findet man $P_1 \cdots P_n$ durch Auflösung linearer Gleichungen; $P_1 \cdots P_n$ sind durch dieselben eindeutig bestimmt und werden homogene Functionen erster Ordnung von $p_1 \cdots p_n$.}

Soll ein Gleichungensystem von der Form:
\[
U_1(x_1 \cdots x_n, p_1 \cdots p_n) = a_1,\ \cdots\ U_n(x_1 \cdots x_n, p_1 \cdots p_n) = a_n
\]
die Pfaffsche Gleichung: $p_1 dx_1 + \cdots + p_n dx_n = 0$ für alle Werthe der Parameter $a_1 \cdots a_n$ erfüllen, so ist nothwendig und hinreichend, dass die Gleichung: $p_1 dx_1 + \cdots + p_n dx_n = 0$ für alle Werthsysteme $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n,\allowbreak{} dx_1 \allowbreak{}\cdots dx_n,\allowbreak{} dp_1 \allowbreak{}\cdots dp_n$ besteht, welche die $n$ Gleichungen:
\[
dU_1 = 0,\ \cdots\ dU_n = 0
\]
befriedigen. Das aber tritt dann und nur dann ein, wenn identisch ist:
\[
p_1 dx_1 + \cdots + p_n dx_n = \lambda_1 dU_1 + \cdots + \lambda_n dU_n,
\]
wo $\lambda_1 \allowbreak{}\cdots \lambda_n$ gewisse Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bezeichnen. Auf Grund des letzten Satzes können wir daher den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{18} \textit{Ein Gleichungensystem von der Form:}
\[
U_1(x_1 \cdots x_n, p_1 \cdots p_n) = a_1,\ \cdots\ U_n(x_1 \cdots x_n, p_1 \cdots p_n) = a_n
\]
\textit{befriedigt die Pfaffsche Gleichung: $p_1 dx_1 + \cdots + p_n dx_n = 0$ dann und nur dann für alle Werthe der Parameter $a_1 \cdots a_n$, wenn $U_1 \cdots U_n$ solche von einander unabhängige Functionen sind, welche paarweise in der Beziehung: $(U_i U_\varkappa) \equiv 0$ stehen und in den $p$ homogen von nullter Ordnung sind.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{29}

Wenn ein $(n + 1)$-gliedriges Gleichungensystem von der Form:
\hypertarget{lie-tg-II-de-Kap-4-Eq-25}{}
\begin{equation}
\Omega_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0,\ \cdots\ \Omega_{n+1}(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0
\tag{25}
\end{equation}
eine vorgelegte Gleichung: $\Omega(z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n) = 0$ umfasst und wenn es dabei die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt, so sagen wir, dass \textit{es eine Lösung der Gleichung: $\Omega = 0$ darstellt.}

Enthält ein Gleichungensystem von der Form \hyperlink{lie-tg-II-de-Kap-4-Eq-25}{(25)}, welches eine Lösung von $\Omega = 0$ darstellt, $n$ willkürliche Constanten $a_1 \cdots a_n$, so bezeichnen wir die betreffende Lösung als eine \textit{vollständige}, sobald sich aus \hyperlink{lie-tg-II-de-Kap-4-Eq-25}{(25)} durch Fortschaffung von $a_1 \cdots a_n$ nur die eine Gleichung: $\Omega = 0$ zwischen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ allein ergiebt, oder was auf
\Folio{102}{Kapitel 4}{lie-II-contents}{\PrintNumber{102}{102}}dasselbe hinauskommt, sobald das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-4-Eq-25}{(25)} die Form:
\[
\Omega(z, x, p) = 0,\ \Phi_1(z, x, p) = a_1,\ \cdots\ \Phi_n(z, x, p) = a_n
\]
erhalten kann.

Dieser Begriff\EDNote{fn28}{102}{*)}{Die im Texte gegebene Verallgemeinerung des \textit{Lagrange}schen Begriffs „vollständige Lösung“ wurde zum ersten Male auseinandergesetzt in der Note: „Zur Theorie partieller Differentialgleichungen erster Ordnung, insbesondere über eine Classification derselben“ von \gesperrt{Sophus Lie}, Göttinger Nachrichten, Oct. 1872.} der vollständigen Lösung ist allgemeiner als der \textit{Lagrange}sche. \textit{Lagrange} beschränkt sich nämlich auf den Fall, dass das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-4-Eq-25}{(25)} nur \textit{eine} Relation zwischen $z, x_1 \cdots x_n$ und den Parametern $a_1 \cdots a_n$ liefert.

Später werden wir zeigen, dass die Integration von $\Omega = 0$ sich auf die Bestimmung einer vollständigen Lösung von $\Omega = 0$ zurückführen lässt; es ist dabei gleichgültig, ob sich aus den Gleichungen dieser vollständigen Lösung nur eine oder mehrere Relationen zwischen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} a_1 \allowbreak{}\cdots a_n$ ableiten lassen.

Enthält die zu integrirende Gleichung bereits eine willkürliche Constante, lässt sie sich also schreiben: $U(z, x, p) = a$, so hat man, um eine vollständige Lösung von ihr zu finden, nur $n$ Functionen $U_1 \cdots U_n$ von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ zu bestimmen, welche eine Gleichung von der Form:
\[
\lambda dU + \lambda_1 dU_1 + \cdots + \lambda_n dU_n = dz - p_1 dx_1 - \cdots - p_n dx_n
\]
identisch erfüllen. Ist \textit{eine} vollständige Lösung $U = a,\allowbreak{} U_1 = a_1,\allowbreak{} \allowbreak{}\cdots U_n = a_n$ der Gleichung $U = a$ gefunden, so erhält man die allgemeinste vollständige Lösung derselben, indem man die Gleichung:
\[
\lambda dU + \lambda_1 dU_1 + \cdots + \lambda_n dU_n = \mu dU + \mu_1 dV_1 + \cdots + \mu_n dV_n
\]
oder was auf dasselbe hinauskommt, die Gleichung:
\[
dU + \frac{\lambda_1}{\lambda} dU_1 + \cdots + \frac{\lambda_n}{\lambda} dU_n = \frac{\mu}{\lambda} \left( dU + \frac{\mu_1}{\mu} dV_1 + \cdots + \frac{\mu_n}{\mu} dV_n \right)
\]
in allgemeinster Weise befriedigt (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-6}{Kap.~6}}).

Legt man die alte \textit{Lagrange}sche Definition einer vollständigen Lösung zu Grunde, so ist der Uebergang von einer vorgelegten vollständigen Lösung zu anderen vollständigen Lösungen verwickelter.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{30}

In der Theorie der partiellen Differentialgleichungen erster Ordnung ist es oft vortheilhaft die Begriffsbildungen und Ausdrucksweisen der Mannigfaltigkeitslehre zu benutzen. Die ganze Theorie gewinnt
\Folio{103}{Kapitel 4}{lie-II-contents}{\PrintNumber{103}{103}}dadurch wesentlich an Durchsichtigkeit; viele ihrer Ergebnisse erscheinen sogar geradezu selbstverständlich.

Das Werthsystem $z, x_1 \cdots x_n$ deuten wir als einen \textit{Punkt} eines $(n + 1)$-fach ausgedehnten Raumes, die Grössen $z, x_1 \cdots x_n$ betrachten wir als Coordinaten des betreffenden Punktes.

Für diese Auffassung scheidet eine Gleichung von der Form:
\[
\Phi(z, x_1 \cdots x_n) = 0
\]
unter den $\infty^{n+1}$ Punkten des Raumes $z, x_1 \cdots x_n$ gerade $\infty^n$ verschiedene aus, deren Inbegriff eine $n$-fach ausgedehnte Punktmannigfaltigkeit bildet; die Gleichung $\Phi = 0$ ist demnach nur die analytische Darstellung der betreffenden Punktmannigfaltigkeit. Insbesondere definirt jede Gleichung ersten Grades:
\[
Az + B_1 x_1 + \cdots + B_n x_n + C = 0
\]
eine \textit{ebene} $n$-fach ausgedehnte Mannigfaltigkeit oder kurz: eine $n$-fach ausgedehnte Ebene.

Ein $q$-gliedriges Gleichungensystem:
\[
\Phi_1(z, x_1 \cdots x_n) = 0,\ \cdots\ \Phi_q(z, x_1 \cdots x_n) = 0
\]
bestimmt eine $(n + 1 - q)$-fach ausgedehnte Punktmannigfaltigkeit des Raumes $z, x_1 \cdots x_n$.

Den Punkten des Raumes $z, x_1 \cdots x_n$ stellen wir die Elemente dieses Raumes gegenüber. \textit{Jedes Werthsystem $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bezeichnen wir als ein Element\EDNote{fn29}{103}{*)}{Der wichtige Begriff \textit{Element} des Raumes $z, x_1 \cdots x_n$ wurde ausdrücklich eingeführt in der Note: „Neue Integrationsmethode partieller Gleichungen erster Ordnung zwischen $n$ Veränderlichen“ von \gesperrt{Sophus Lie}, Verhandlungen der Ges. d. W. zu Christiania Mai 1872; daselbst findet sich zugleich eine Reihe wichtiger Anwendungen dieses Begriffs. Vgl. auch Göttinger Nachrichten Mai 1871 und October 1872.} des Raumes $z, x_1 \cdots x_n$, die Grössen $z, x, p$ betrachten wir als die Coordinaten dieses Elements.} Demnach müssen wir sagen, dass der $(n + 1)$-fach ausgedehnte Raum einerseits $\infty^{n+1}$ Punkte und andrerseits $\infty^{2n+1}$ Elemente enthält.

In der Ebene und im gewöhnlichen Raume konnten wir mit dem Begriffe Element eine anschauliche Vorstellung verbinden: in der Ebene war jedes Element der Inbegriff eines Punktes und einer hindurchgehenden Geraden, im gewöhnlichen Raume der Inbegriff eines Punktes und einer hindurchgehenden Ebene. Geradeso können wir auch dem Begriffe „Element eines $(n + 1)$-fach ausgedehnten Raumes“ eine reale Bedeutung geben.

\Folio{104}{Kapitel 4}{lie-II-contents}{\PrintNumber{104}{104}}
Die Gleichung:
\hypertarget{lie-tg-II-de-Kap-4-Eq-26}{}
\begin{equation}
\mathfrak{z} - z - p_1(\mathfrak{x}_1 - x_1) - \cdots - p_n(\mathfrak{x}_n - x_n) = 0
\tag{26}
\end{equation}
stellt eine durch den Punkt: $z, x_1 \cdots x_n$ hindurchgehende $n$-fach ausgedehnte Ebene unsres $(n + 1)$-fach ausgedehnten Raumes dar. Der Inbegriff des Punktes $z, x_1 \cdots x_n$ und der hindurchgehenden Ebene \hyperlink{lie-tg-II-de-Kap-4-Eq-26}{(26)}, das ist nun die Figur, welche wir als Bild des Werthsystems $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ betrachten. Wir bezeichnen dementsprechend den \textit{Inbegriff des Punktes $z, x_1 \cdots x_n$ und der hindurchgehenden Ebene}
\[
\mathfrak{z} - z - p_1(\mathfrak{x}_1 - x_1) - \cdots - p_n(\mathfrak{x}_n - x_n) = 0
\]
\textit{als ein Element des Raumes $z, x_1 \cdots x_n$ und betrachten dabei $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ als Coordinaten dieses Elementes.}

Diese Deutung des Begriffs Element zeigt einen Mangel, welcher den Elementcoordinaten $z, x, p$ anhaftet. Es ist nämlich von vornherein klar, dass folgerichtig überhaupt jede Figur, welche aus einem Punkte und einer hindurchgehenden $n$-fach ausgedehnten Ebene des Raumes $z, x_1 \cdots x_n$ besteht, als ein Element des Raumes $z, x_1 \cdots x_n$ bezeichnet werden muss; aber die Elementcoordinaten $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ stellen nicht die Gesammtheit aller so definirten Elemente des Raumes dar; sie werden ja für alle diejenigen Elemente unbrauchbar, deren $n$-fach ausgedehnte Ebene die besondere Form:
\[
q_1(\mathfrak{x}_1 - x_1) + \cdots + q_n(\mathfrak{x}_n - x_n) = 0
\]
hat.

Etwas später werden wir \textit{homogene} Elementcoordinaten kennen lernen, welchen ein solcher Mangel nicht anhaftet.

Von unsrer Versinnlichung des Elementbegriffs werden wir jetzt einige Anwendungen geben.

Eine $n$-fach ausgedehnte Punktmannigfaltigkeit:
\[
z - F(x_1 \cdots x_n) = 0
\]
besitzt in jedem ihrer Punkte $z, x_1 \cdots x_n$ eine $n$-fach ausgedehnte Tangentialebene, deren Gleichung folgendermassen lautet:
\[
\mathfrak{z} - z - \frac{\partial F}{\partial x_1}(\mathfrak{x}_1 - x_1) - \cdots - \frac{\partial F}{\partial x_n}(\mathfrak{x}_n - x_n) = 0.
\]

Wir wollen nun jedes Element: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, dessen Punkt $z, x_1 \cdots x_n$ auf der Mannigfaltigkeit: $z - F(x) = 0$ liegt und dessen Ebene:
\[
\mathfrak{z} - z - p_1(\mathfrak{x}_1 - x_1) - \cdots - p_n(\mathfrak{x}_n - x_n) = 0
\]
die zugehörige Tangentialebene dieser Mannigfaltigkeit ist, kurzweg als ein \textit{Element der Mannigfaltigkeit: $z - F = 0$} bezeichnen. Dann können wir sagen: zu jeder $n$-fach ausgedehnten Mannigfaltigkeit: $z - F(x_1 \allowbreak{}\cdots x_n) = 0$ des Raumes $z, x_1 \cdots x_n$ gehören $\infty^n$ verschiedene Elemente $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, deren Inbegriff durch das Gleichungensystem:
\hypertarget{lie-tg-II-de-Kap-4-Eq-27}{}
\begin{equation}
z - F(x_1 \cdots x_n) = 0,\ p_1 - \frac{\partial F}{\partial x_1} = 0,\ \cdots\ p_n - \frac{\partial F}{\partial x_n} = 0
\tag{27}
\end{equation}
dargestellt wird.

\Folio{105}{Kapitel 4}{lie-II-contents}{\PrintNumber{105}{105}}
Gleichungensysteme von der Form \hyperlink{lie-tg-II-de-Kap-4-Eq-27}{(27)} sind uns nichts neues; wir haben ja früher gesehen, dass sie die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
erfüllen und dass sie unter allen $(n + 1)$-gliedrigen Gleichungensystemen von dieser Beschaffenheit die einzigen sind, welche zwischen $z, x_1 \cdots x_n$ allein blos eine Relation liefern. Demnach lässt sich das vorhin gefundene Ergebniss so aussprechen:

\textit{Die Schaar der $\infty^n$ Elemente $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche zu einer $n$-fach ausgedehnten Punktmannigfaltigkeit: $z - F(x_1 \allowbreak{}\cdots x_n) = 0$ des Raumes $z, x_1 \cdots x_n$ gehören, genügt der Pfaffschen Gleichung:}
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0.
\]

Es bleiben hier alle $n$-fach ausgedehnten Punktmannigfaltigkeiten ausgeschlossen, welche durch eine Gleichung von der Form: $\Omega(x_1 \allowbreak{}\cdots x_n) = 0$ dargestellt werden.

Betrachten wir andrerseits eine Punktmannigfaltigkeit, welche durch $q + 1$ unabhängige Gleichungen:
\[
\Omega_1(z, x_1 \cdots x_n) = 0,\ \cdots\ \Omega_{q+1}(z, x_1 \cdots x_n) = 0
\]
dargestellt wird. Dieselbe besitzt in jedem ihrer Punkte $\infty^q$ $n$-fach ausgedehnte Tangentialebenen, welche durch die Gleichung:
\hypertarget{lie-tg-II-de-Kap-4-Eq-28}{}
\begin{equation}
\begin{split}
\left(\sum_{1}^{q+1}{}^{\varkappa} \lambda_{\varkappa} \frac{\partial \Omega_{\varkappa}}{\partial z}\right) (\mathfrak{z} - z)
&+ \left(\sum_{1}^{q+1}{}^{\varkappa} \lambda_{\varkappa} \frac{\partial \Omega_{\varkappa}}{\partial x_1}\right) (\mathfrak{x}_1 - x_1) + \cdots \\
&+ \left(\sum_{1}^{q+1}{}^{\varkappa} \lambda_{\varkappa} \frac{\partial \Omega_{\varkappa}}{\partial x_n}\right) (\mathfrak{x}_n - x_n) = 0
\end{split}
\tag{28}
\end{equation}
definirt werden, unter $\lambda_1 \allowbreak{}\cdots \lambda_{q+1}$ willkürliche Parameter verstanden. Wir wollen nun entsprechend der vorhin eingeführten Ausdrucksweise ein Element $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ stets dann als ein Element der Mannigfaltigkeit: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_{q+1} = 0$ bezeichnen, wenn sein Punkt $z, x_1 \cdots x_n$ auf dieser Mannigfaltigkeit liegt, und wenn seine Ebene:
\[
\mathfrak{z} - z - p_1(\mathfrak{x}_1 - x_1) - \cdots - p_n(\mathfrak{x}_n - x_n) = 0
\]
eine der $\infty^q$ $n$-fach ausgedehnten Tangentialebenen \hyperlink{lie-tg-II-de-Kap-4-Eq-28}{(28)} ist, welche die Mannigfaltigkeit: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_{q+1} = 0$ im Punkte: $z, x_1 \cdots x_n$ besitzt.

Die Mannigfaltigkeit: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_{q+1} = 0$ ist $(n - q)$-fach ausgedehnt, sie enthält also $\infty^{n-q}$ verschiedene Punkte, zu jedem dieser $\infty^{n-q}$ Punkte gehören nach dem eben Gesagten $\infty^q$ verschiedene Elemente, folglich gehören zu unsrer Mannigfaltigkeit im Ganzen $\infty^n$ Elemente, welche durch die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-4-Eq-29}{}
\begin{gather}
\left\{
\begin{aligned}
&\Omega_1(z, x_1 \cdots x_n) = 0,\ \cdots\ \Omega_{q+1}(z, x_1 \cdots x_n) = 0 \\
&\sum_{1}^{q+1}{}^{\varkappa} \lambda_{\varkappa} \frac{\partial \Omega_{\varkappa}}{\partial z} = 1, \qquad \sum_{1}^{q+1}{}^{\varkappa} \lambda_{\varkappa} \frac{\partial \Omega_{\varkappa}}{\partial x_i} = - p_i
\end{aligned}
\right. \tag{29} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\Folio{106}{Kapitel 4}{lie-II-contents}{\PrintNumber{106}{106}}definirt werden, vorausgesetzt, dass man sich aus denselben die $\lambda$ fortgeschafft denkt. Durch Elimination von $\lambda_1 \allowbreak{}\cdots \lambda_{q+1}$ aus \hyperlink{lie-tg-II-de-Kap-4-Eq-29}{(29)} erhält man aber ein $(n + 1)$-gliedriges Gleichungensystem in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, das die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt. Also:

\textit{Die Schaar der $\infty^n$ Elemente $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche zu einer $(n - q)$-fach ausgedehnten Punktmannigfaltigkeit des Raumes $z, x_1 \cdots x_n$ gehören, genügt der Pfaffschen Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$; hierbei kann $q$ eine jede der Zahlen $0, 1, 2 \cdots n$ sein.}

Wegen der besonderen Beschaffenheit der Elementcoordinaten $z, x, p$ bleiben hier alle $(n - q)$-fach ausgedehnten Punktmannigfaltigkeiten ausgeschlossen, deren Gleichungen von $z$ frei sind.

Besonders erwähnt sei noch der Fall $q = n$, in welchem die $(n - q)$-fach ausgedehnte Punktmannigfaltigkeit blos aus einem Punkte:
\hypertarget{lie-tg-II-de-Kap-4-Eq-30}{}
\begin{equation}
\tag{30}
z = a, \quad x_1 = a_1, \cdots x_n = a_n
\end{equation}
besteht. Die $\infty^n$ Elemente, welche zu der betreffenden Punktmannigfaltigkeit gehören, sind da eben diejenigen, welche den Punkt \hyperlink{lie-tg-II-de-Kap-4-Eq-30}{(30)} zum Punkte haben.

Erinnern wir uns der in \mbox{\hyperlink{lie-tg-II-de-Par-21}{§~21}}, \mbox{\hyperlink{lie-tg-II-de-S-78}{S.~78}} ff. durchgeführten Bestimmung aller $(n + 1)$-gliedrigen Gleichungensysteme, welche die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigen, so ergiebt sich noch:

\textit{Jedes $(n + 1)$-gliedrige Gleichungensystem in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welches die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt, stellt die $\infty^n$ Elemente dar, welche einer Punktmannigfaltigkeit des $n$-fach ausgedehnten Raumes $z, x_1 \cdots x_n$\Sic{2-K028} angehören; die Dimensionenzahl dieser Punktmannigfaltigkeit ist eine der Zahlen $0, 1, 2 \cdots n$.}

Ist ein Gleichungensystem in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ so beschaffen, dass es die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt, so heisst die Schaar von Elementen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche es darstellt, eine \textit{Elementmannigfaltigkeit des Raumes} $z, x_1 \cdots x_n$. Eine Elementmannigfaltigkeit, welche durch ein System von $n - l + 1$ unabhängigen Gleichungen\Sic{2-K029} in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ dargestellt wird, so dass sie aus gerade $\infty^l$ verschiedenen Elementen besteht, nennen wir kurz eine \textit{Element}-$M_l$.\EDNote{fn30}{106}{*)}{Der \textit{Begriff} Element-Mannigfaltigkeit wurde eingeführt in der Note: Zur Theorie partieller Differentialgleichungen erster Ordnung $\cdots$ von \gesperrt{Sophus Lie}, Göttinger Nachrichten, October 1872; dagegen wurde die \textit{Bezeichnung} „Element-Mannigfaltigkeit“ bez. „Element-$M_q$“ zuerst angewandt in den Verhandlungen der Ges. d. W. zu Christiania für 1874. Neuerdings hat Herr \textit{Engel} die vielleicht ausdrucksvollere Bezeichnung „Element-Verein“ oder „Verein“ in Vorschlag gebracht. Im Texte ist aus verschiedenen Gründen die zuerst eingeführte Bezeichnung behalten.}

Da ein Gleichungensystem, welches die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
befriedigt, aus mindestens $n + 1$ unabhängigen Gleichungen besteht, so
\Folio{107}{Kapitel 4}{lie-II-contents}{\PrintNumber{107}{107}}giebt es überhaupt keine Elementmannigfaltigkeit, welche mehr als $\infty^n$ Elemente enthielte. Eine Elementmannigfaltigkeit, welche gerade $\infty^n$ Elemente enthält, also eine Element-$M_n$ besteht nach den eben durchgeführten Entwickelungen stets aus den $\infty^n$ Elementen einer Punktmannigfaltigkeit des Raumes $z, x_1 \cdots x_n$.

Mit Benutzung des Begriffs der Element-$M_n$ können wir den \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-13}{Satz~13}}, \mbox{\hyperlink{lie-tg-II-de-S-96}{S.~96}} aussprechen wie folgt:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{4}{19} \textit{Ein System von $n + 1$ unabhängigen Gleichungen:}
\[
F_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = a_1, \cdots F_{n+1}(z, x_1 \cdots x_n, p_1 \cdots p_n) = a_{n+1}
\]
\textit{stellt dann und nur dann für alle Werthe der Parameter $a_1 \cdots a_{n+1}$ eine Element-$M_n$ dar, wenn $F_1 \cdots F_{n+1}$ eine Identität von der Form:}
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = \lambda_1 dF_1 + \cdots + \lambda_{n+1} dF_{n+1}
\]
\textit{befriedigen, oder, was auf dasselbe hinauskommt, wenn alle Ausdrücke $[F_i F_\varkappa]$ identisch verschwinden.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{31}

Um den Begriff der Elementmannigfaltigkeit möglichst zugänglich zu machen, wollen wir zeigen, dass auch die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ einer begrifflichen Deutung fähig ist.

Wir betrachten irgend eine Schaar von $\infty^1$ Elementen, also nicht gerade eine Element-$M_1$ und denken uns diese Schaar in der Weise analytisch dargestellt, dass $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ als Functionen eines Parameters $t$ gegeben sind:
\hypertarget{lie-tg-II-de-Kap-4-Eq-31}{}
\begin{gather}
\tag{31}
z = \gamma(t), \quad x_i = \alpha_i(t), \quad p_i = \beta_i(t) \\
\range{i = 1 \cdots n}. \notag
\end{gather}

Unter den $\infty^1$ Elementen dieser Schaar greifen wir irgend eines heraus, etwa das zum Parameter: $t = t^0$ gehörige Element: $z^0,\allowbreak{} x_1{}^0 \allowbreak{}\cdots x_n{}^0,\allowbreak{} p_1{}^0 \allowbreak{}\cdots p_n{}^0$ und setzen dabei nur voraus, dass für $t = t_0$\Sic{2-K030} die $2n + 1$ Differentialquotienten:
\[
\frac{d\gamma}{dt}, \quad \frac{d\alpha_i}{dt}, \quad \frac{d\beta_i}{dt} \range{i = 1 \cdots n}
\]
nicht sämmtlich verschwinden. Dem unendlich benachbarten Werthe: $t^0 + \Delta t$ des Parameters $t$ entspricht dann ein gewisses unendlich benachbartes Element: $z^0 + \Delta z,\allowbreak{} x_1{}^0 + \Delta x_1,\allowbreak{} \allowbreak{}\cdots p_n{}^0 + \Delta p_n$ unsrer Schaar.

Im Allgemeinen weicht nun der Punkt: $z^0 + \Delta z,\allowbreak{} x_1{}^0 + \Delta x_1,\allowbreak{} \allowbreak{}\cdots x_n{}^0 + \Delta x_n$ des Elementes mit dem Parameter $t_0 + \Delta t$ von der $n$-fach ausgedehnten Ebene:
\[
\mathfrak{z} - z^0 - p_1{}^0(\mathfrak{x}_1 - x_1{}^0) - \cdots - p_n{}^0(\mathfrak{x}_n - x_n{}^0) = 0
\]
des Elementes: $z^0,\allowbreak{} x_1{}^0 \allowbreak{}\cdots p_n{}^0$ um eine Grösse ab, welche von derselben Ordnung ist wie $\Delta t$, denn der Ausdruck:
\hypertarget{lie-tg-II-de-Kap-4-Eq-32}{}
\begin{equation}
\tag{32}
\Delta z - p_1{}^0 \Delta x_1 - \cdots - p_n{}^0 \Delta x_n,
\end{equation}
\Folio{108}{Kapitel 4}{lie-II-contents}{\PrintNumber{108}{108}}welcher als Mass dieser Abweichung gelten kann, hat im Allgemeinen dieselbe Ordnung wie $\Delta t$. Es kann aber für einzelne Werthe von $t^0$ auch vorkommen, dass der Ausdruck \hyperlink{lie-tg-II-de-Kap-4-Eq-32}{(32)} eine unendlich kleine Grösse von höherer Ordnung wird, als $\Delta t$. In diesem Falle sagen wir, dass das Element $z^0 + \Delta z,\allowbreak{} x_1{}^0 + \Delta x_1,\allowbreak{} \allowbreak{}\cdots p_n{}^0 + \Delta p_n$ mit dem Elemente $z^0,\allowbreak{} x_1{}^0 \allowbreak{}\cdots p_n{}^0$ \textit{vereinigt liegt}.

Diese Definition kann die folgende schärfere Fassung erhalten:

\textit{In einer Schaar von $\infty^1$ Elementen:}
\begin{gather}
\tag{31}
z = \gamma(t), \quad x_i = \alpha_i(t), \quad p_i = \beta_i(t) \\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{liegt das Element $t_0$ mit dem unendlich benachbarten Elemente $t_0 + \Delta t$ vereinigt, wenn der Ausdruck:}
\[
\frac{dz}{dt} - p_1 \frac{dx_1}{dt} - \cdots - p_n \frac{dx_n}{dt}
\]
\textit{für $t = t^0$ verschwindet, ohne dass die $2n + 1$ Differentialquotienten:}
\[
\frac{dz}{dt}, \quad \frac{dx_1}{dt} \cdots \frac{dx_n}{dt}, \quad \frac{dp_1}{dt} \cdots \frac{dp_n}{dt}
\]
\textit{für $t = t^0$ sämmtlich den Werth Null annehmen.}\EDNote{fn31}{108}{*)}{\gesperrt{Lie}, Göttinger Nachrichten, October 1872; Verhandlungen der Ges. d. W. zu Christiania 1874; Math. Ann. Bd. IX.}

Soll die Schaar der $\infty^1$ Elemente \hyperlink{lie-tg-II-de-Kap-4-Eq-31}{(31)} eine Element-$M_1$ bilden, so ist nothwendig und hinreichend, dass der Ausdruck:
\[
\frac{dz}{dt} - p_1 \frac{dx_1}{dt} - \cdots - p_n \frac{dx_n}{dt}
\]
für jeden Werth von $t$ verschwindet. Demnach können wir eine \textit{Element}-$M_1$ auch als \textit{eine solche Schaar von $\infty^1$ Elementen} definiren, \textit{in welcher jedes Element mit dem unendlich benachbarten vereinigt liegt.}

Haben wir endlich eine beliebige Element-$M_l$ und wählen wir in derselben nach irgend einem Gesetze eine Schaar von $\infty^1$ Elementen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ aus, so liegen in dieser Schaar zwei Elemente, welche unendlich benachbart sind, jederzeit vereinigt und offenbar ist die Elementmannigfaltigkeit eben durch diese Eigenschaft als solche charakterisirt. In Folge dessen können wir jetzt die nachstehende Definition aufstellen:

\textit{Eine Elementmannigfaltigkeit des Raumes $z, x_1 \cdots x_n$ ist eine solche Schaar von Elementen dieses Raumes, in welcher jedes Element mit jedem unendlich benachbarten vereinigt liegt.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{32}

Wir definirten das Element $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ als den Inbegriff des Punktes $z, x_1 \cdots x_n$ und der hindurchgehenden $n$-fach ausgedehnten Ebene:
\Folio{109}{Kapitel 4}{lie-II-contents}{\PrintNumber{109}{109}}\[
\mathfrak{z} - z - p_1(\mathfrak{x}_1 - x_1) - \cdots - p_n(\mathfrak{x}_n - x_n) = 0;
\]
wir bemerkten jedoch schon, dass die Elementcoordinaten: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ gewisse Nachtheile haben; von Rechts wegen wird man jede Figur, welche aus einem Punkte und einer hindurchgehenden $n$-fach ausgedehnten Ebene besteht, als ein Element bezeichnen müssen; unsere Elementcoordinaten stellen aber keineswegs alle derartigen Elemente dar, sondern sie versagen für alle Elemente, deren $n$-fach ausgedehnte Ebene die Form:
\[
\bar{p}_1(\mathfrak{x}_1 - x_1) + \cdots + \bar{p}_n(\mathfrak{x}_n - x_n) = 0
\]
besitzt.

Diesem Uebelstande ist leicht abzuhelfen. Die Grössen $p_1 \cdots p_n$ sind ja weiter nichts als Ebenencoordinaten in dem Bündel der $\infty^{n-1}$\Sic{2-K031} $n$-fach ausgedehnten Ebenen, welche durch einen beliebig gewählten Punkt: $z, x_1 \cdots x_n$ gehen und diese Ebenencoordinaten sind so beschaffen, dass sie nicht alle durch den Punkt $z, x_1 \cdots x_n$ gehenden $n$-fach ausgedehnten Ebenen darstellen. Um diese Ebenen alle zu erhalten, brauchen wir blos an Stelle von $p_1 \cdots p_n$ ein System von $n + 1$ homogenen Ebenencoordinaten $q_1 \cdots q_{n+1}$ durch die Substitution:
\[
p_1 = - \frac{q_1}{q_{n+1}}, \cdots p_n = - \frac{q_n}{q_{n+1}}
\]
einzuführen. Die $n$-fach ausgedehnte Ebene eines beliebigen Elementes mit dem Punkte $z, x_1 \cdots x_n$ hat dann die Gleichung:
\[
q_{n+1}(\mathfrak{z} - z) + q_1(\mathfrak{x}_1 - x_1) + \cdots + q_n(\mathfrak{x}_n - x_n) = 0.
\]
Nunmehr sind die $n + 1$ Punktcoordinaten $z, x_1 \cdots x_n$ vollständig gleichberechtigt unter einander; es ist daher kein Grund mehr vorhanden, die eine unter diesen Punktcoordinaten, nämlich $z$ in der Bezeichnung vor den übrigen hervorzuheben; in Folge dessen setzen wir noch:
\[
x_1 = y_1, \cdots x_n = y_n, \, z = y_{n+1}
\]
und können uns jetzt folgendermassen ausdrücken:

\textit{Ein Element des $(n + 1)$-fach ausgedehnten Raumes: $y_1 \cdots y_{n+1}$ heisst jede Figur, welche aus dem Inbegriffe eines Punktes $y_1 \cdots y_{n+1}$ und einer hindurchgehenden $n$-fach ausgedehnten Ebene:}
\[
q_1(\mathfrak{y}_1 - y_1) + \cdots + q_{n+1}(\mathfrak{y}_{n+1} - y_{n+1}) = 0
\]
\textit{besteht.}

Die Grössen $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ bezeichnen wir als \textit{homogene Elementcoordinaten}, im Gegensatze zu den nichthomogenen Elementcoordinaten: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$.

Zu diesen homogenen Elementcoordinaten kann man übrigens, wie schon früher (\mbox{\hyperlink{lie-tg-II-de-S-85}{S.~85}} f.) angedeutet, auch auf einem anderen Wege kommen.

Unter den $\infty^{2n+1}$ Elementen des Raumes $z, x_1 \cdots x_n$ fassen wir blos die $\infty^{2n}$ ins Auge, welche der Gleichung: $z = 0$ genügen.

Ist $z = 0,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ irgend eines dieser $\infty^{2n}$ Elemente und verstehen wir unter $\lambda$ einen willkürlichen Parameter, so stellt die Gleichung:
\[
\mathfrak{z} - \lambda p_1(\mathfrak{x}_1 - x_1) - \cdots - \lambda p_n(\mathfrak{x}_n - x_n) = 0
\]
\Folio{110}{Kapitel 4}{lie-II-contents}{\PrintNumber{110}{110}}die $\infty^1$ $n$-fach ausgedehnten Ebenen der $\infty^1$ Elemente: $z = 0,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} \lambda p_1,\allowbreak{} \cdots,\allowbreak{} \lambda p_n$ dar. Diese $\infty^1$ Ebenen gehen alle durch die $(n - 1)$-fach ausgedehnte Ebene:
\[
\mathfrak{z} = 0, \quad p_1(\mathfrak{x}_1 - x_1) + \cdots + p_n(\mathfrak{x}_n - x_n) = 0
\]
des $n$-fach ausgedehnten Raumes $z = 0$.

Demnach sehen wir, dass \textit{die $\infty^{2n}$ Elemente $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche der Gleichung $z = 0$ genügen, sich in $\infty^{2n-1}$ Büschel von je $\infty^1$ anordnen und zwar derart, dass die $\infty^1$ Elemente jedes Büschels durch ein ganz bestimmtes der $\infty^{2n-1}$ Elemente des $n$-fach ausgedehnten Raumes $z = 0$ hindurchgehen.}

Betrachten wir nun irgend eine Element-$M_n$ des Raumes $z, x_1 \cdots x_n$, welche der Gleichung $z = 0$ genügt. Nach den Entwickelungen des \mbox{\hyperlink{lie-tg-II-de-Par-22}{§~22}}, \mbox{\hyperlink{lie-tg-II-de-S-83}{S.~83}} f. wird dieselbe durch $n + 1$ Gleichungen von der Form:
\[
z = 0, \quad F_i\!\left(x_1 \cdots x_n, \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}\right) = 0 \range{i = 1 \cdots n}
\]
dargestellt. Ihre $\infty^n$ Elemente $z, x, p$ ordnen sich in Folge dessen ebenfalls in Schaaren von je $\infty^1$ solchen, welche durch ein Element des $n$-fach ausgedehnten Raumes $z = 0$ hindurchgehen. Die $\infty^{n-1}$ Elemente des Raumes $z = 0$, welche auf diese Weise durch die Element-$M_n$: $z = 0,\allowbreak{} F_1 = 0,\allowbreak{} \allowbreak{}\cdots F_n = 0$ des Raumes $z, x_1 \cdots x_n$ definirt sind, bilden ihrerseits eine Element-$M_{n-1}$ des $n$-fach ausgedehnten Raumes.

Hierin liegt, dass wir die Grössen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ als Coordinaten der Elemente des $n$-fach ausgedehnten Raumes: $x_1 \cdots x_n$ auffassen können. Die so definirten Elementcoordinaten sind augenscheinlich nichts anderes als die oben besprochenen \textit{homogenen} Elementcoordinaten.

Wir wollen endlich noch den früheren \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-19}{Satz~19}}, \mbox{\hyperlink{lie-tg-II-de-S-107}{S.~107}} so aussprechen, wie er sich bei Benutzung homogener Elementcoordinaten gestaltet:

\textit{Sind $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ homogene Elementcoordinaten des $n$-fach ausgedehnten Raumes: $x_1 \cdots x_n$, so stellt ein Gleichungensystem von der Form:}
\[
X_1(x_1 \cdots x_n, p_1 \cdots p_n) = a_1, \cdots X_n(x_1 \cdots x_n, p_1 \cdots p_n) = a_n
\]
\textit{dann und nur dann für alle Werthe der Parameter $a_1 \cdots a_n$ eine Element-$M_{n-1}$ dieses Raumes dar, wenn alle $(X_i X_\varkappa)$ identisch verschwinden und wenn $X_1 \cdots X_n$ unabhängige Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ darstellen, welche in den $p$ homogen von nullter Ordnung sind.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{33}

Eine partielle Differentialgleichung erster Ordnung:
\[
F(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0
\]
des Raumes $z, x_1 \cdots x_n$ scheidet unter den $\infty^{2n+1}$ Elementen dieses Raumes eine Schaar von $\infty^{2n}$ aus. Die Aufgabe diese Gleichung zu integriren, können wir daher jetzt so aussprechen:

\textit{Es sollen alle Element-$M_n$ gefunden werden, deren Elemente die Gleichung: $F = 0$ erfüllen oder kürzer, es sollen alle Element-$M_n$ der Gleichung: $F = 0$ gefunden werden.}

\Folio{111}{Kapitel 4}{lie-II-contents}{\PrintNumber{111}{111}}
\textit{Eine vollständige Lösung der Gleichung $F = 0$ zu finden, heisst nichts anderes, als die $\infty^{2n}$ Elemente der Gleichung auf irgend eine solche Weise in eine Schaar von $\infty^n$ Element-$M_n$ anordnen, dass der Inbegriff aller Elemente dieser $\infty^n$ Element-$M_n$ mit dem Inbegriff der $\infty^{2n}$ Elemente von $F = 0$ zusammenfällt.}\EDNote{fn32}{111}{*)}{Lie, Göttinger Nachrichten, October 1872; vgl. auch die Verhandlungen der Ges. d. W. zu Christiania 1871.}

Alle Element-$M_n$ einer Gleichung: $F = 0$ zu finden, ist im Allgemeinen blos durch Integration möglich; dagegen kann man die Element-$M_{n-1}$ einer jeden Gleichung: $F = 0$ ohne Integration angeben. Man nehme nur irgend eine Element-$M_n$, welche der betreffenden Gleichung $F = 0$ nicht genügt und suche alle in ihr enthaltenen Elemente, welche $F = 0$ erfüllen; die so definirten Elemente bilden immer eine Element-$M_{n-1}$ von $F = 0$. Wählt man jene Element-$M_n$ auf alle möglichen Weisen, so erhält man \textit{alle} Element-$M_{n-1}$ von $F = 0$:

Sind mehrere Gleichungen:
\[
F_1(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0, \cdots F_q(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0
\]
zwischen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ vorgelegt, so kann man sich die Aufgabe stellen, in allgemeinster Weise $n + 1 - q$ solche Gleichungen: $\Phi_{q+1}(z,\allowbreak{} x,\allowbreak{} p) = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1}(z,\allowbreak{} x,\allowbreak{} p) = 0$ hinzuzufügen, dass das entstehende Gleichungensystem:
\[
F_1 = 0, \cdots F_q = 0, \qquad \Phi_{q+1} = 0, \cdots \Phi_{n+1} = 0
\]
die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ erfüllt.

Besonders wichtig ist der Fall, dass blos \textit{zwei} Gleichungen vorgelegt sind und dass die eine derselben lautet: $z = 0$. Da wir nun.
wissen\Sic{2-K034}, dass jedes $(n + 1)$-gliedrige Gleichungensystem, welches die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt und welches die Gleichung: $z = 0$ umfasst, auf die Form:
\[
z = 0, \quad F_i\!\left(x_1 \cdots x_n, \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}\right) = 0 \range{i = 1 \cdots n}
\]
gebracht werden kann, so werden wir naturgemäss dazu geführt, die folgende Aufgabe zu stellen:

\textit{Es sind zwei Gleichungen von der Form:}
\[
z = 0, \quad F\!\left(x_1 \cdots x_n, \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}\right) = 0
\]
\textit{vorgelegt, man soll in allgemeinster Weise $n - 1$ solche Gleichungen:}
\[
\Phi_1\!\left(x_1 \cdots x_n, \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}\right) = 0, \cdots \Phi_{n-1}\!\left(x_1 \cdots x_n, \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}\right) = 0
\]
\textit{hinzufügen, dass:}
\Folio{112}{Kapitel 4}{lie-II-contents}{\PrintNumber{112}{112}}\[
z = 0, \quad F = 0, \quad \Phi_1 = 0, \cdots \Phi_{n-1} = 0
\]
\textit{ein $(n + 1)$-gliedriges Gleichungensystem wird, welches die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ erfüllt.}

Diese Aufgabe kann offenbar die nachstehende einfachere Fassung erhalten:

\textit{Vorgelegt ist \gesperrt{eine} Gleichung von der Form:}
\hypertarget{lie-tg-II-de-Kap-4-Eq-32-2}{}
\begin{equation}\tag{32}
F\!\left(y_1 \cdots y_n, \frac{q_1}{q_n} \cdots \frac{q_{n-1}}{q_n}\right) = 0
\end{equation}
\textit{in den $2n$ Veränderlichen $y_1 \allowbreak{}\cdots y_n,\allowbreak{} q_1 \allowbreak{}\cdots q_n$, man soll in allgemeinster Weise $n - 1$ solche Gleichungen:}
\[
\Phi_1\!\left(y_1 \cdots y_n, \frac{q_1}{q_n} \cdots \frac{q_{n-1}}{q_n}\right) = 0, \cdots \Phi_{n-1}\!\left(y_1 \cdots y_n, \frac{q_1}{q_n} \cdots \frac{q_{n-1}}{q_n}\right) = 0
\]
\textit{hinzufügen, dass ein $n$-gliedriges Gleichungensystem entsteht, welches die Pfaffsche Gleichung: $q_1 dy_1 + \cdots + q_n dy_n = 0$ befriedigt.}

Von der grössten Wichtigkeit ist es, dass diese letzte Aufgabe im Wesentlichen nur eine andere Formulirung der Aufgabe ist, eine gewisse partielle Differentialgleichung erster Ordnung in $n$ Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_{n-1}$ zu integriren.

In der That, es sei:
\hypertarget{lie-tg-II-de-Kap-4-Eq-33}{}
\begin{gather}
F\!\left(y_1 \cdots y_n, \frac{q_1}{q_n} \cdots \frac{q_{n-1}}{q_n}\right) = 0, \quad \Phi_i\!\left(y_1 \cdots y_n, \frac{q_1}{q_n} \cdots \frac{q_{n-1}}{q_n}\right) = 0 \tag{33} \\
\range{i = 1 \cdots n - 1} \notag
\end{gather}
ein $n$-gliedriges Gleichungensystem, welches die Pfaffsche Gleichung: $q_1 dy_1 + \cdots + q_n dy_n = 0$ befriedigt oder wie wir uns nach Analogie mit der auf \mbox{\hyperlink{lie-tg-II-de-S-101}{S.~101}} eingeführten Redeweise ausdrücken können: es sei \hyperlink{lie-tg-II-de-Kap-4-Eq-33}{(33)} eine \textit{Lösung} der Gleichung \hyperlink{lie-tg-II-de-Kap-4-Eq-32-2}{(32)}.

Setzt man nun:
\[
y_n = z, \quad y_1 = x_1, \cdots y_{n-1} = x_{n-1}, \quad \frac{q_1}{q_n} = - p_1, \cdots \frac{q_{n-1}}{q_n} = - p_{n-1},
\]
so erhält man aus \hyperlink{lie-tg-II-de-Kap-4-Eq-32-2}{(32)} die Gleichung:
\hypertarget{lie-tg-II-de-Kap-4-Eq-32p}{}
\begin{equation}\tag{$32'$}
F(x_1 \cdots x_{n-1}, z, - p_1, \cdots - p_{n-1}) = 0
\end{equation}
und aus \hyperlink{lie-tg-II-de-Kap-4-Eq-33}{(33)} das Gleichungensystem:
\hypertarget{lie-tg-II-de-Kap-4-Eq-33p}{}
\begin{equation}\tag{$33'$}
\left\{\begin{gathered}
F(x_1 \cdots x_{n-1}, z, - p_1, \cdots - p_{n-1}) = 0, \\
\Phi_i(x_1 \cdots x_{n-1}, z, - p_1, \cdots - p_{n-1}) = 0, \\
\range{i = 1 \cdots n - 1}.
\end{gathered}\right.
\end{equation}
Dieses letztere befriedigt die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_{n-1} dx_{n-1} = 0
\]
und umfasst die Gleichung \hyperlink{lie-tg-II-de-Kap-4-Eq-32p}{$(32')$}, es stellt also nach \mbox{\hyperlink{lie-tg-II-de-S-101}{S.~101}} eine Lösung von \hyperlink{lie-tg-II-de-Kap-4-Eq-32p}{$(32')$} dar.

\Folio{113}{Kapitel 4}{lie-II-contents}{\PrintNumber{113}{113}}
Macht man andrerseits in einem $n$-gliedrigen Gleichungensystem, welches eine Lösung von \hyperlink{lie-tg-II-de-Kap-4-Eq-32p}{$(32')$} darstellt, die Substitution:
\[
z = y_n, \quad x_1 = y_1, \cdots x_{n-1} = y_{n-1}, \quad p_1 = - \frac{q_1}{q_n}, \cdots p_{n-1} = - \frac{q_{n-1}}{q_n},
\]
so erhält man offenbar ein Gleichungensystem, welches eine Lösung von \hyperlink{lie-tg-II-de-Kap-4-Eq-32-2}{(32)} darstellt.

\begin{kleindruck}
Dies alles ist auch begrifflich klar.\EDNote{fn33}{113}{*)}{Die Entwickelungen des Textes erklären und vervollständigen eine von \textit{Jacobi} herrührende Umformung des Integrationsproblems der allgemeinen Gleichung:
\[
F(x_1 \cdots x_n, z, p_1 \cdots p_n) = 0.
\]
Vgl. die Verhandlungen der Ges. d. W. zu Christiania 1873 und 1874.}

Die Gleichung:
\[
F\!\left(y_1 \cdots y_n, \frac{q_1}{q_n} \cdots \frac{q_{n-1}}{q_n}\right) = 0
\]
bestimmt eine Schaar von $\infty^{2n-2}$ Elementen des $n$-fach ausgedehnten Raumes. Es handelt sich nun darum, alle Element-$M_{n-1}$ zu finden, welche in dieser Schaar von $\infty^{2n-2}$ Elementen enthalten sind. Das ist eine Aufgabe, welche man entweder unter Benutzung der homogenen Elementcoordinaten: $y_1 \allowbreak{}\cdots y_n,\allowbreak{} q_1 \allowbreak{}\cdots q_n$ analytisch formuliren kann oder unter Benutzung der nicht homogenen Elementcoordinaten: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_{n-1},\allowbreak{} p_1 \allowbreak{}\cdots p_{n-1}$. Selbstverständlich sind diese beiden analytischen Formulirungen im Wesentlichen mit einander äquivalent, nur ein kleiner Unterschied findet statt, der in dem Unterschiede zwischen homogenen und nicht homogenen Elementcoordinaten seinen Grund hat: Löst man das Problem für homogene Elementcoordinaten, so kann man sehr gut auch solche Element-$M_{n-1}$ finden, welche die Gleichung: $q_n = 0$ befriedigen, löst man dagegen das Problem in nicht homogenen Elementcoordinaten, so gehen alle derartigen Element-$M_{n-1}$ verloren, weil für sie die nicht homogenen Elementcoordinaten unbrauchbar sind.
\end{kleindruck}

Wir wollen die vorstehenden Betrachtungen noch durch ein Beispiel erläutern.

Eine Gleichung von der Form:
\[
F\!\left(x, y, \frac{p}{q}\right) = 0
\]
bestimmt eine Schaar von $\infty^4$ Elementen des Raumes $z, x, y$. Unter diesen $\infty^4$ Elementen giebt es $\infty^3$, welche die Gleichung: $z = 0$ befriedigen. Man sieht sofort, dass die so definirten $\infty^3$ Elemente des Raumes $z, x, y$ sich in $\infty^2$ Schaaren von je $\infty^1$ anordnen und zwar so, dass alle $\infty^1$ Elemente einer derartigen Schaar durch ein Linienelement der Ebene $z = 0$ hindurchgehen. Demnach sind durch die Gleichung:
\[
F\!\left(x, y, \frac{p}{q}\right) = 0
\]
\Folio{114}{Kapitel 5}{lie-II-contents}{\PrintNumber{114}{114}}$\infty^2$ Linienelemente der Ebene $z = 0$ ausgezeichnet. In den nicht homogenen Linienelementcoordinaten $x, y, y'$ werden diese $\infty^2$ Linienelemente durch die Gleichung:
\hypertarget{lie-tg-II-de-Kap-4-Eq-34}{}
\begin{equation}\tag{34}
F(x, y, - y') = 0
\end{equation}
dargestellt, welche als eine gewöhnliche Differentialgleichung erster Ordnung der Ebene $x, y$ aufgefasst werden kann.

Die Aufgabe, alle Element-$M_1$ der Gleichung \hyperlink{lie-tg-II-de-Kap-4-Eq-34}{(34)} zu finden, ist offenbar äquivalent mit der Aufgabe, alle Element-$M_2$ des Raumes $z, x, y$ zu finden, welche den beiden Gleichungen:
\[
z = 0, \quad F\!\left(x, y, \frac{p}{q}\right) = 0
\]
genügen.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{5}{Die Berührungstransformationen in beliebig vielen Veränderlichen.}{Kapitel 5. Die Berührungstransformationen in beliebig vielen Veränderlichen.}

Ist eine Transformation:
\hypertarget{lie-tg-II-de-Kap-5-Eq-1}{}
\begin{equation}\tag{1}
\left\{\begin{gathered}
z' = Z(z, x_1 \cdots x_n, p_1 \cdots p_n), \quad x_i' = X_i(z, x_1 \cdots x_n, p_1 \cdots p_n) \\
p_i' = P_i(z, x_1 \cdots x_n, p_1 \cdots p_n) \\
\range{i = 1 \cdots n}
\end{gathered}\right.
\end{equation}
in den $2n + 1$ Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ so beschaffen, dass sie die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
invariant lässt, so heisst sie eine \textit{Berührungstransformation des $(n + 1)$-fach ausgedehnten Raumes: $z, x_1 \cdots x_n$.}\EDNote{fn34}{114}{*)}{Die im Texte gegebene Definition des Begriffes \textit{Berührungstransformation} wurde aufgestellt in der Abhandlung: „Zur analytischen Theorie der Berührungstransformationen“ von \gesperrt{Sophus Lie}, Verhandlungen der Ges. d. W. zu Christiania, Juni 1873; vgl. dieselben Verhandlungen für 1871 und 1872, sowie Göttinger Nachrichten, October 1872. Die in dem vorliegenden Kapitel entwickelten Sätze über Berührungstransformationen finden sich ebenfalls in der zuerst genannten Arbeit. Freilich waren derartige Transformationen, wie im Texte erwähnt wird, schon früher von mehreren Mathematikern, besonders von \textit{Euler}, \textit{Ampère} und \textit{Jacobi} benutzt worden; \textit{keiner unter ihnen gab aber eine wirkliche Definition, geschweige denn eine systematische Theorie der Berührungstransformationen.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{34}

Die Transformation \hyperlink{lie-tg-II-de-Kap-5-Eq-1}{(1)} ist dann und nur dann eine Berührungstransformation, wenn die $2n + 1$ Functionen $Z,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ eine Relation von der Form:
\hypertarget{lie-tg-II-de-Kap-5-Eq-2}{}
\begin{equation}\tag{2}
dZ - P_1 dX_1 - \cdots - P_n dX_n = \varrho (dz - p_1 dx_1 - \cdots - p_n dx_n)
\end{equation}
\Folio{115}{Kapitel 5}{lie-II-contents}{\PrintNumber{115}{115}}identisch befriedigen, unter $\varrho$ eine gewisse Function von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ verstanden.

Man sieht leicht, dass hier die Function $\varrho$ niemals identisch verschwindet. Wäre nämlich $\varrho \equiv 0$, so zerfiele die Identität \hyperlink{lie-tg-II-de-Kap-5-Eq-2}{(2)} in die folgenden $2n + 1$:
\hypertarget{lie-tg-II-de-Kap-5-Eq-2p}{}
\begin{gather}
\left\{\begin{aligned}
\frac{\partial Z}{\partial z} - P_1 \frac{\partial X_1}{\partial z} - \cdots - P_n \frac{\partial X_n}{\partial z} &= 0 \\
\frac{\partial Z}{\partial x_i} - P_1 \frac{\partial X_1}{\partial x_i} - \cdots - P_n \frac{\partial X_n}{\partial x_i} &= 0 \\
\frac{\partial Z}{\partial p_i} - P_1 \frac{\partial X_1}{\partial p_i} - \cdots - P_n \frac{\partial X_n}{\partial p_i} &= 0
\end{aligned}\right. \tag{$2'$} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
so dass alle $(n + 1)$-reihigen Determinanten der Matrix:
\[
\begin{vmatrix}
\frac{\partial Z}{\partial z} & \frac{\partial Z}{\partial x_1} & \cdot & \cdot & \frac{\partial Z}{\partial x_n} & \frac{\partial Z}{\partial p_1} & \cdot & \cdot & \frac{\partial Z}{\partial p_n} \\[6pt]
\frac{\partial X_1}{\partial z} & \frac{\partial X_1}{\partial x_1} & \cdot & \cdot & \frac{\partial X_1}{\partial x_n} & \frac{\partial X_1}{\partial p_1} & \cdot & \cdot & \frac{\partial X_1}{\partial p_n} \\[4pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\frac{\partial X_n}{\partial z} & \frac{\partial X_n}{\partial x_1} & \cdot & \cdot & \frac{\partial X_n}{\partial x_n} & \frac{\partial X_n}{\partial p_1} & \cdot & \cdot & \frac{\partial X_n}{\partial p_n}
\end{vmatrix}
\]
identisch verschwänden und also die Functionen $Z, X_1 \cdots X_n$ gar nicht von einander unabhängig wären; das aber ist ausgeschlossen, da ja \hyperlink{lie-tg-II-de-Kap-5-Eq-1}{(1)} eine Transformation sein soll.

Eine sehr einfache und besonders wichtige Berührungstransformation ist die nachstehende:
\hypertarget{lie-tg-II-de-Kap-5-Eq-3}{}
\begin{equation}\tag{3}
\left\{\begin{gathered}
z' = z - x_1 p_1 - \cdots - x_q p_q \\
x_1' = p_1, \cdots x_q' = p_q, \quad x_{q+1}' = x_{q+1}, \cdots x_n' = x_n \\
p_1' = - x_1, \cdots p_q' = - x_q, \quad p_{q+1}' = p_{q+1}, \cdots p_n' = p_n,
\end{gathered}\right.
\end{equation}
in welcher $q$ eine beliebige der Zahlen $1, 2 \cdots n$ bedeutet. Indem man sich überzeugt, dass diese Transformation die allgemeine Definitionsgleichung \hyperlink{lie-tg-II-de-Kap-5-Eq-2}{(2)} einer Berührungstransformation erfüllt, erkennt man gleichzeitig, dass die Grösse $\varrho$ den Werth $1$ besitzt. Transformationen von dieser Gestalt kommen für den Fall $q = 1$ bereits bei \textit{Euler} vor; der Fall $n = 3$, $q = 2$\Sic{2-R2.12} ist unter dem Namen „\textit{Legendresche} Transformation“ bekannt; der Fall $n = 3$, $q = 1$ findet sich bei \textit{Ampère}.

Verstehen wir unter $\alpha_1 \allowbreak{}\cdots \alpha_n$ irgend eine Reihenfolge der Zahlen $1, 2 \cdots n$, so stellen offenbar auch die Gleichungen:
\Folio{116}{Kapitel 5}{lie-II-contents}{\PrintNumber{116}{116}}
\hypertarget{lie-tg-II-de-Kap-5-Eq-3p}{}
\begin{equation}
\tag{3$'$}
\left\{\begin{gathered}
z' = z - x_{\alpha_1} p_{\alpha_1} - \cdots - x_{\alpha_q} p_{\alpha_q} \\
x'_{\alpha_1} = p_{\alpha_1}, \cdots x'_{\alpha_q} = p_{\alpha_q},\ x'_{\alpha_{q+1}} = x_{\alpha_{q+1}}, \cdots x'_{\alpha_n} = x_{\alpha_n} \\
p'_{\alpha_1} = - x_{\alpha_1}, \cdots p'_{\alpha_q} = - x_{\alpha_q},\ p'_{\alpha_{q+1}} = p_{\alpha_{q+1}}, \cdots p'_{\alpha_n} = p_{\alpha_n}
\end{gathered}\right.
\end{equation}
stets eine Berührungstransformation dar. Von dieser Berührungstransformation, welche zwar in ihrer Form etwas allgemeiner ist als \hyperlink{lie-tg-II-de-Kap-5-Eq-3}{(3)}, nicht aber in ihrem Wesen, wollen wir hier eine bemerkenswerthe Anwendung machen.

Nach \mbox{\hyperlink{lie-tg-II-de-Thm-9}{Theorem~9}}, \mbox{\hyperlink{lie-tg-II-de-S-82}{S.~82}} kann jedes $(n + 1)$-gliedrige Gleichungensystem, welches die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt, durch Auflösung auf die Form:
\hypertarget{lie-tg-II-de-Kap-5-Eq-4}{}
\begin{equation}
\tag{4}
\left\{\begin{gathered}
z - x_{\alpha_1} p_{\alpha_1} - \cdots - x_{\alpha_q} p_{\alpha_q} = W(p_{\alpha_1} \cdots p_{\alpha_q},\ x_{\alpha_{q+1}} \cdots x_{\alpha_n}) \\
x_{\alpha_1} = - \frac{\partial W}{\partial p_{\alpha_1}}, \cdots x_{\alpha_q} = - \frac{\partial W}{\partial p_{\alpha_q}} \\
p_{\alpha_{q+1}} = \frac{\partial W}{\partial x_{\alpha_{q+1}}}, \cdots p_{\alpha_n} = \frac{\partial W}{\partial x_{\alpha_n}}
\end{gathered}\right.
\end{equation}
gebracht werden. Führen wir nun auf \hyperlink{lie-tg-II-de-Kap-5-Eq-4}{(4)} die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-5-Eq-3p}{(3$'$)} aus, so erhalten wir in den $z'$, $x'$, $p'$ das Gleichungensystem:
\[
z' = W(x'_{\alpha_1} \cdots x'_{\alpha_n}), \quad p'_1 = \frac{\partial W}{\partial x'_1}, \cdots p'_n = \frac{\partial W}{\partial x'_n},
\]
welches seinerseits die Pfaffsche Gleichung: $dz' - p'_1 dx'_1 - \cdots - p'_n dx'_n = 0$ erfüllt. Damit ist bewiesen, dass man jedes $(n + 1)$-gliedrige Gleichungensystem, welches die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt, durch eine geeignete Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-5-Eq-3p}{(3$'$)} in ein Gleichungensystem überführen kann, welches in aufgelöster Form so lautet:
\[
z' - F(x'_1 \cdots x'_n) = 0, \quad p'_1 - \frac{\partial F}{\partial x'_1} = 0, \cdots p'_n - \frac{\partial F}{\partial x'_n} = 0.\text{\EDMark{fn35}{*)}}
\]\PrintNote{fn35}{116\,*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, November 1874.}

Man überzeugt sich ferner durch eine leichte Rechnung, dass jeder Klammerausdruck: $[F\Phi]_{zxp}$ bei Ausführung der Transformation \hyperlink{lie-tg-II-de-Kap-5-Eq-3p}{(3$'$)} die Form:
\[
[F\Phi]_{zxp} = [F\Phi]_{z'x'p'}
\]
erhält. Mit Benutzung dieser Bemerkung liessen sich die Entwickelungen der §\mbox{\hyperlink{lie-tg-II-de-Par-25}{§~25}} und 26 des vorigen Kapitels abkürzen.

Als zweites Beispiel einer Berührungstransformation führen wir noch an:
\hypertarget{lie-tg-II-de-Kap-5-Eq-5}{}
\begin{equation}
\tag{5}
\begin{gathered}
\left\{\begin{gathered}
z' = z - \frac{a}{\sqrt{1 + p_1^2 + \cdots + p_n^2}} \\
x'_i = x_i + \frac{a p_i}{\sqrt{1 + p_1^2 + \cdots + p_n^2}}, \quad p'_i = p_i
\end{gathered}\right. \\
\range{i = 1 \cdots n};
\end{gathered}
\end{equation}
für dieselbe hat $\varrho$ ebenfalls den Werth 1.

\Folio{117}{Kapitel 5}{lie-II-contents}{\PrintNumber{117}{117}}
Ist:
\begin{equation}
\tag{1}
\begin{gathered}
z' = Z(z,\, x,\, p), \quad x'_i = X_i(z,\, x,\, p), \quad p'_i = P_i(z,\, x,\, p) \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
irgend eine Berührungstransformation, so besteht, wie wir wissen, vermöge \hyperlink{lie-tg-II-de-Kap-5-Eq-1}{(1)} eine Relation von der Form:
\hypertarget{lie-tg-II-de-Kap-5-Eq-6}{}
\begin{equation}
\tag{6}
dz' - p'_1 dx'_1 - \cdots - p'_n dx'_n = \varrho(z,\, x,\, p) \cdot (dz - p_1 dx_1 - \cdots - p_n dx_n),
\end{equation}
wo die Function $\varrho$ nicht identisch verschwindet. Hieraus ergiebt sich sofort, dass die zu \hyperlink{lie-tg-II-de-Kap-5-Eq-1}{(1)} gehörige inverse Transformation:
\[
\begin{gathered}
z = \overline{Z}(z',\, x',\, p'), \quad x_i = \overline{X}_i(z',\, x',\, p'), \quad p_i = \overline{P}_i(z',\, x',\, p') \\
\range{i = 1 \cdots n},
\end{gathered}
\]
welche durch Auflösung von \hyperlink{lie-tg-II-de-Kap-5-Eq-1}{(1)} nach den $z$, $x$, $p$ erhalten wird, ebenfalls eine Berührungstransformation ist.

Führen wir andrerseits zuerst die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-5-Eq-1}{(1)} aus und sodann irgend eine zweite Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-5-Eq-1p}{}
\begin{equation}
\tag{1$'$}
\begin{gathered}
z'' = \mathsf{Z}(z',\, x',\, p'), \quad x''_i = \Xi_i(z',\, x',\, p'), \quad p''_i = \Pi_i(z',\, x',\, p') \\
\range{i = 1 \cdots n},
\end{gathered}
\end{equation}
so ist die auf diese Weise erhaltene Transformation:
\hypertarget{lie-tg-II-de-Kap-5-Eq-1pp}{}
\begin{equation}
\tag{1$''$}
\begin{gathered}
z'' = \mathsf{Z}(Z,\, X,\, P), \quad x''_i = \Xi_i(Z,\, X,\, P), \quad p''_i = \Pi_i(Z,\, X,\, P) \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
stets wieder eine Berührungstransformation.

In der That, vermöge \hyperlink{lie-tg-II-de-Kap-5-Eq-1}{(1)} besteht eine Relation von der Form \hyperlink{lie-tg-II-de-Kap-5-Eq-6}{(6)} und vermöge \hyperlink{lie-tg-II-de-Kap-5-Eq-1p}{(1$'$)} eine von der ähnlichen Form:
\hypertarget{lie-tg-II-de-Kap-5-Eq-6p}{}
\begin{equation}
\tag{6$'$}
\left\{\begin{gathered}
dz'' - p''_1 dx''_1 - \cdots - p''_n dx''_n = \\
= \sigma(z',\, x',\, p') \cdot (dz' - p'_1 dx'_1 - \cdots - p'_n dx'_n).
\end{gathered}\right.
\end{equation}
Vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-1pp}{(1$''$)}, welche sich aus \hyperlink{lie-tg-II-de-Kap-5-Eq-1}{(1)} und \hyperlink{lie-tg-II-de-Kap-5-Eq-1p}{(1$'$)} durch Fortschaffung der $z'$, $x'$, $p'$ ergeben, besteht daher eine Relation von der Form:
\[
\left\{\begin{gathered}
dz'' - p''_1 dx''_1 - \cdots - p''_n dx''_n = \\
= \varrho(z,\, x,\, p) \cdot \sigma(Z,\, X,\, P)\,(dz - p_1 dx_1 - \cdots - p_n dx_n),
\end{gathered}\right.
\]
also ist \hyperlink{lie-tg-II-de-Kap-5-Eq-1pp}{(1$''$)} wirklich eine Berührungstransformation.

Wir haben somit den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{1} \textit{Die Berührungstransformationen des $(n + 1)$-fach ausgedehnten Raumes $z,\, x_1 \cdots x_n$ ordnen sich paarweise als inverse zusammen; führt man andrerseits zwei beliebige Berührungstransformationen dieses Raumes nach einander aus, so erhält man stets wieder eine Berührungstransformation.}

Setzen wir den in der Einleitung des ersten Abschnitts eingeführten Begriff „unendliche continuirliche Gruppe“ als bekannt voraus, so können wir
\Folio{118}{Kapitel 5}{lie-II-contents}{\PrintNumber{118}{118}}sagen, dass \textit{alle Berührungstransformationen in den Veränderlichen $z,\, x_1 \cdots x_n$, $p_1 \cdots p_n$ eine unendliche continuirliche Transformationsgruppe bilden.}

Bestimmen die Gleichungen:
\[
z' = Z(z,\, x,\, p), \quad x'_{\varkappa} = X_{\varkappa}(z,\, x,\, p), \quad p'_{\varkappa} = P_{\varkappa}(z,\, x,\, p)
\]
eine Berührungstransformation und die Gleichungen:
\[
z' = A(\mathfrak{z},\, \mathfrak{x},\, \mathfrak{p}), \quad x'_{\varkappa} = B_{\varkappa}(\mathfrak{z},\, \mathfrak{x},\, \mathfrak{p}), \quad p'_{\varkappa} = C_{\varkappa}(\mathfrak{z},\, \mathfrak{x},\, \mathfrak{p})
\]
eine zweite, so bestimmen die Gleichungen:
\[
Z(z,\, x,\, p) = A(\mathfrak{z},\, \mathfrak{x},\, \mathfrak{p}), \quad X_{\varkappa} = B_{\varkappa}, \quad P_{\varkappa} = C_{\varkappa}
\]
eine Berührungstransformation zwischen den Veränderlichen $z$, $x$, $p$ und $\mathfrak{z}$, $\mathfrak{x}$, $\mathfrak{p}$; es bestehen ja nach unsern Voraussetzungen Identitäten von der Form:
\begin{align*}
dz' - p'_1 dx'_1 - \cdots - p'_n dx'_n &= \varrho (dz - p_1 dx_1 - \cdots - p_n dx_n) \\
dz' - p'_1 dx'_1 - \cdots - p'_n dx'_n &= \sigma (d\mathfrak{z} - \mathfrak{p}_1 d\mathfrak{x}_1 - \cdots - \mathfrak{p}_n d\mathfrak{x}_n),
\end{align*}
also auch eine von der Form:
\[
d\mathfrak{z} - \mathfrak{p}_1 d\mathfrak{x}_1 - \cdots - \mathfrak{p}_n d\mathfrak{x}_n = w(z,\, x,\, p) \cdot (dz - p_1 dx_1 - \cdots - p_n dx_n).
\]

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{35}

Es seien jetzt irgend welche Functionen $Z,\,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ vorgelegt, welche eine Identität von der Form:
\begin{equation}
\tag{2}
dZ - P_1 dX_1 - \cdots - P_n dX_n = \varrho (dz - p_1 dx_1 - \cdots - p_n dx_n)
\end{equation}
mit nicht verschwindendem $\varrho$ befriedigen. Wir werden gewisse Differentialrelationen ableiten, welche für alle solchen Functionensysteme $Z,\, X_i,\, P_i$ charakteristisch sind.

Die Identität \hyperlink{lie-tg-II-de-Kap-5-Eq-2}{(2)} lässt sich auch schreiben:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = \frac{1}{\varrho}\, dZ - \frac{P_1}{\varrho}\, dX_1 - \cdots - \frac{P_n}{\varrho}\, dX_n,
\]
also müssen nach \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-16}{Satz~16}}, \mbox{\hyperlink{lie-tg-II-de-S-98}{S.~98}} die $n + 1$ Functionen: $Z,\, X_1 \cdots X_n$ paarweise in Involution liegen, es muss sein:
\hypertarget{lie-tg-II-de-Kap-5-Eq-7}{}
\begin{equation}
\tag{7}
[ZX_i] \equiv 0, \quad [X_i X_{\varkappa}] \equiv 0 \qquad \range{i,\, \varkappa = 1 \cdots n}.
\end{equation}

Andrerseits ist identisch:
\begin{gather*}
dZ - P_1 dX_1 - \cdots - P_n dX_n = d(Z - X_{\alpha_1} P_{\alpha_1} - \cdots - X_{\alpha_q} P_{\alpha_q}) + \\
+ X_{\alpha_1} dP_{\alpha_1} + \cdots + X_{\alpha_q} dP_{\alpha_q} - P_{\alpha_{q+1}} dX_{\alpha_{q+1}} - \cdots - P_{\alpha_n} dX_{\alpha_n},
\end{gather*}
wo $\alpha_1 \allowbreak{}\cdots \alpha_n$ wie schon öfter eine beliebige Reihenfolge der Zahlen $1,\, 2 \cdots n$ bezeichnet und $q$ irgend eine dieser Zahlen ist. Wird dieser Werth von $dZ - P_1 dX_1 - \cdots - P_n dX_n$ in die Identität \hyperlink{lie-tg-II-de-Kap-5-Eq-2}{(2)} eingesetzt
\Folio{119}{Kapitel 5}{lie-II-contents}{\PrintNumber{119}{119}}und nochmals jener \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-16}{Satz~16}} benutzt, so ergiebt sich, dass die $n + 1$ Functionen:
\[
Z - X_{\alpha_1} P_{\alpha_1} - \cdots - X_{\alpha_q} P_{\alpha_q}, \quad X_{\alpha_1} \cdots X_{\alpha_q}, \quad P_{\alpha_{q+1}} \cdots P_{\alpha_n}
\Sic{2-K037}\]
paarweise in Involution liegen. Folglich haben wir:
\hypertarget{lie-tg-II-de-Kap-5-Eq-7p}{}
\begin{equation}
\tag{7$'$}
\begin{gathered}
\left\{\begin{gathered}
\relax [P_i,\, P_{\varkappa}] \equiv 0, \quad [P_i,\, X_{\varkappa}] \equiv 0 \quad \range{i \neq \varkappa} \\
[P_i,\, Z] \equiv P_i [P_i,\, X_i]
\end{gathered}\right. \\
\range{i,\, \varkappa = 1 \cdots n}.
\end{gathered}
\end{equation}

Ferner liefert die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-5-Eq-5}{(5)} die Identität:
\[
d\left(Z - \frac{a}{\sqrt{S}}\right) - \sum_{1}^{n}{}^{i}\, P_i \cdot d\left(X_i + \frac{a P_i}{\sqrt{S}}\right) = dZ - \sum_{1}^{n}{}^{i}\, P_i dX_i,
\]
wo $S$ zur Abkürzung für $1 + P_1^2 + \cdots + P_n^2$ geschrieben ist, es müssen also die Functionen:
\[
Z - \frac{a}{\sqrt{S}}, \quad X_1 + \frac{a P_1}{\sqrt{S}}, \cdots X_n + \frac{a P_n}{\sqrt{S}}
\]
paarweise in Involution liegen. In Folge dessen ist:
\[
\left[X_i + \frac{a P_i}{\sqrt{S}},\ X_{\varkappa} + \frac{a P_{\varkappa}}{\sqrt{S}}\right] \equiv 0,
\]
woraus sich ergiebt:
\[
[P_1,\, X_1] \equiv [P_2,\, X_2] \equiv \cdots \equiv [P_n,\, X_n].
\]

Um endlich den Werth des Ausdrucks $[P_i,\, X_i]$ zu finden, benutzen wir den Umstand, dass die $2n + 3$ Functionen:
\begin{gather*}
z' = Z, \quad x'_1 = X_1, \cdots x'_n = X_n, \quad x'_{n+1} = x_{n+1} \\
p'_1 = P_1, \cdots p'_n = P_n, \quad p'_{n+1} = \varrho p_{n+1}
\end{gather*}
der $2n + 3$ Veränderlichen $z,\,\allowbreak{} x_1 \allowbreak{}\cdots x_{n+1},\,\allowbreak{} p_1 \allowbreak{}\cdots p_{n+1}$ die Gleichung:
\[
dz' - \sum_{1}^{n+1}{}^{\nu}\, p'_{\nu} dx'_{\nu} = \varrho \left(dz - \sum_{1}^{n+1}{}^{\nu}\, p_{\nu} dx_{\nu}\right)
\]
identisch befriedigen. Wir setzen für den Augenblick:
\[
\sum_{1}^{n+1}{}^{\nu} \left\{\frac{\partial \Phi}{\partial p_{\nu}}\left(\frac{\partial \Psi}{\partial x_{\nu}} + p_{\nu}\frac{\partial \Psi}{\partial z}\right) - \frac{\partial \Psi}{\partial p_{\nu}}\left(\frac{\partial \Phi}{\partial x_{\nu}} + p_{\nu}\frac{\partial \Phi}{\partial z}\right)\right\} = [\Phi,\, \Psi]_{n+1};
\]
dann muss nach dem Vorangehenden sein:
\[
[P_1,\, X_1]_{n+1} \equiv \cdots \equiv [P_n,\, X_n]_{n+1} \equiv [\varrho p_{n+1},\, x_{n+1}]_{n+1};
\]
hier hat der Ausdruck am weitesten rechts einfach den Werth $\varrho$, während $[P_i,\, X_i]_{n+1}$ gleich $[P_i,\, X_i]$ ist. Also kommt:
\hypertarget{lie-tg-II-de-Kap-5-Eq-7pp}{}
\begin{equation}
\tag{7$''$}
[P_1,\, X_1] \equiv \cdots \equiv [P_n,\, X_n] \equiv \varrho.
\end{equation}

\Folio{120}{Kapitel 5}{lie-II-contents}{\PrintNumber{120}{120}}
Damit ist der folgende Satz bewiesen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{2} \textit{Sind $Z,\,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ solche Functionen der Veränderlichen: $z,\,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche eine Identität von der Form:}
\begin{equation}
\tag{2}
dZ - P_1 dX_1 - \cdots - P_n dX_n \equiv \varrho (dz - p_1 dx_1 - \cdots - p_n dx_n)
\end{equation}
\textit{befriedigen, wo $\varrho$ eine nicht identisch verschwindende Function von $z,\,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bezeichnet, so bestehen auch die Differentialrelationen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-8}{}
\begin{equation}
\tag{8}
\begin{gathered}
\left\{\begin{gathered}
\relax [Z,\, X_i] = [X_i,\, X_{\varkappa}] = [P_i,\, X_{\varkappa}] = 0 \qquad \range{i \neq \varkappa} \\
[P_i,\, X_i] = \varrho, \quad [P_i,\, Z] = \varrho P_i
\end{gathered}\right. \\
\range{i,\, \varkappa = 1 \cdots n}
\end{gathered}
\Sic{2-R2.21}\end{equation}
\textit{sämmtlich identisch.}

Dieser Satz lässt sich leicht vervollständigen.

Aus dem Bestehen einer Identität von der Form \hyperlink{lie-tg-II-de-Kap-5-Eq-2}{(2)} mit nicht verschwindendem $\varrho$ folgt nach \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-15}{Satz~15}}, \mbox{\hyperlink{lie-tg-II-de-S-98}{S.~98}}, dass die Functionen $Z,\, X_1 \cdots X_n$ von einander unabhängig sind. Wären nun die Functionen $P_1 \cdots P_n$ nicht von einander und von $Z,\, X_1 \cdots X_n$ unabhängig, so liesse sich jedenfalls eine unter ihnen, etwa $P_q$ durch die übrigen und durch $Z,\, X_1 \cdots X_n$ ausdrücken:
\[
P_q \equiv \mathsf{X}(P_1 \cdots P_{q-1},\, P_{q+1} \cdots P_n,\, Z,\, X_1 \cdots X_n),
\]
es müsste also sein:
\[
[P_q X_q] \equiv [\mathsf{X} X_q] \equiv 0,
\]
was nicht der Fall ist. Folglich sind die $2n + 1$ Functionen: $Z,\,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ von einander unabhängig.

Damit haben wir die angekündigte Vervollständigung des \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-2}{Satzes~2}}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{3} \textit{Befriedigen die $2n + 1$ Functionen $Z,\,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ der Veränderlichen $z,\,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ eine Identität von der Form:}
\begin{equation}
\tag{2}
dZ - P_1 dX_1 - \cdots - P_n dX_n = \varrho (dz - p_1 dx_1 - \cdots - p_n dx_n)
\end{equation}
\textit{in welcher $\varrho$ nicht verschwindet, so sind sie von einander unabhängig}\EDNote{fn36}{120}{*)}{Dass $2n + 1$ Grössen $Z,\,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\,\allowbreak{} P_1 \allowbreak{}\cdots P_n$, welche die Identität \hyperlink{lie-tg-II-de-Kap-5-Eq-2}{(2)} des Textes erfüllen, von einander unabhängig sind, ist aus der Theorie des \textit{Pfaff}schen Problems längst bekannt.} \textit{und es stellen daher die Gleichungen:}
\[
z' = Z, \quad x'_i = X_i, \quad p'_i = P_i \qquad \range{i = 1 \cdots n}
\]
\textit{eine Berührungstransformation dar.}

Aber der \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-2}{Satz~2}} lässt sich auch umkehren.

In der That, es seien $2n + 1$ Functionen $Z,\,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ vorgelegt, welche die Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-8}{(8)} identisch befriedigen, ohne dass
\Folio{121}{Kapitel 5}{lie-II-contents}{\PrintNumber{121}{121}}$\varrho$ verschwindet. Wir werden zeigen, dass unter diesen Voraussetzungen die Identität \hyperlink{lie-tg-II-de-Kap-5-Eq-2}{(2)} besteht.

Zunächst erkennen wir auf dieselbe Weise wie vorhin, dass die Functionen $P_1 \cdots P_n$ von einander und von $Z, X_1 \cdots X_n$ unabhängig sind. Wären andrerseits $Z, X_1 \cdots X_n$ nicht von einander unabhängig, so müsste sich entweder $Z$ durch $X_1 \cdots X_n$ allein ausdrücken lassen:
\[
Z \equiv U(X_1 \cdots X_n)
\]
oder eines der $X$ etwa $X_q$ durch die übrigen allein:
\[
X_q \equiv V(X_1 \cdots X_{q-1},\, X_{q+1} \cdots X_n).
\]
Im ersten Falle ergäbe sich aus der Gleichung:
\[
[P_i Z] \equiv [P_i U]
\]
eine Identität von der Form:
\[
P_i \equiv \frac{\partial U(X_1 \cdots X_n)}{\partial X_i},
\]
die nach der vorhin gemachten Bemerkung über $P_1 \cdots P_n$ unmöglich bestehen kann; im zweiten Falle führte die Identität:
\[
[P_q,\, X_q] \equiv [P_q,\, V] \equiv 0
\]
auf einen Widerspruch. Also erkennen wir, dass unter den gemachten Voraussetzungen die Functionen $Z,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ von einander unabhängig sind.

Da die von einander unabhängigen Functionen $Z, X_1 \cdots X_n$ paarweise in Involution liegen, so giebt es nach \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-16}{Satz~16}}, \mbox{\hyperlink{lie-tg-II-de-S-98}{S.~98}} sicher $n + 1$ Functionen $\sigma,\allowbreak{} \Pi_1 \allowbreak{}\cdots \Pi_n$, welche die Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = \frac{1}{\sigma}(dZ - \Pi_1 dX_1 - \cdots - \Pi_n dX_n)
\]
identisch erfüllen. Hier haben wir wegen \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-2}{Satz~2}}:
\[
[X_\varkappa,\, \Pi_i] \equiv 0 \range{i, \varkappa = 1 \cdots n;\; i \neq \varkappa},
\]
also ist zum Beispiel $\Pi_i$ eine gemeinsame Lösung der $n - 1$ linearen partiellen Differentialgleichungen:
\[
[X_1,\, f] = 0,\; \cdots \; [X_{i-1},\, f] = 0,\; [X_{i+1},\, f] = 0,\; \cdots \; [X_n,\, f] = 0.
\]
Diese Gleichungen haben $n + 2$ unabhängige Lösungen gemein, nämlich: $Z,\allowbreak{} X_1,\allowbreak{} X_2 \allowbreak{}\cdots X_n,\allowbreak{} P_i$, sie sind andererseits von einander unabhängig, wie man sich sofort überzeugt, wenn man in ihnen für $f$ der Reihe nach die Functionen $P_1 \allowbreak{}\cdots P_{i-1},\allowbreak{} P_{i+1} \allowbreak{}\cdots P_n$ einsetzt und \hyperlink{lie-tg-II-de-Kap-5-Eq-8}{(8)} berücksichtigt; folglich haben sie sicher nicht mehr als $n + 2$ unabhängige Lösungen gemein, und jede solche gemeinsame Lösung, also auch $\Pi_i$ ist eine Function von $Z,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_i$ allein:
\[
\Pi_i = U(Z,\, X_1 \cdots X_n,\, P_i).
\]
\Folio{122}{Kapitel 5}{lie-II-contents}{\PrintNumber{122}{122}}Tragen wir nun diesen Werth von $\Pi_i$ in die Gleichung:
\[
[Z,\, \Pi_i] - \Pi_i [X_i,\, \Pi_i] = 0
\]
ein, welche nach \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-120}{S.~120}} ebenfalls identisch erfüllt sein muss, so kommt:
\[
\frac{\partial U}{\partial P_i} \bigl\{[Z,\, P_i] - U[X_i P_i]\bigr\} \equiv 0,
\]
oder da $U$ wegen $[\Pi_i,\,\allowbreak{} X_i] = \sigma$ nicht von $P_i$ frei sein kann:
\[
[Z,\, P_i] - U[X_i,\, P_i] \equiv 0.
\]
Andererseits aber ist:
\[
[Z,\, P_i] - P_i[X_i,\, P_i] \equiv 0;
\]
also folgt: $P_i \equiv U_i \equiv \Pi_i$ und ausserdem $\sigma \equiv \varrho$.

Damit ist die Umkehrbarkeit des \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-2}{Satzes~2}} bewiesen. Wenn wir daher alles zusammenfassen, können wir sagen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{4} \textit{Sollen $2n + 1$ Functionen $Z,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ der Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ eine Identität von der Form:}
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = \varrho(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
\textit{mit nicht verschwindendem $\varrho$ befriedigen, so ist nothwendig und hinreichend, dass sie die Relationen:}
\begin{equation}
\tag{8}
\left\{
\begin{gathered}
\relax [Z,\, X_i] = [X_i,\, X_\varkappa] = [P_i,\, X_\varkappa] = 0 \range{i \neq \varkappa} \\
[P_i,\, X_i] = \varrho,\quad [P_i,\, Z) = \varrho P_i \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\Sic{2-K038}\end{equation}
\textit{identisch erfüllen. Ist diesen Bedingungen Genüge geleistet, so sind $Z,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ unabhängige Functionen ihrer Argumente und die Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-9}{}
\begin{equation}
\tag{9}
z' = Z,\; x'_i = X_i,\; p'_i = P_i \range{i = 1 \cdots n}
\end{equation}
\textit{bestimmen daher eine Berührungstransformation. Ist $Z,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ das allgemeinste Functionensystem von der definirten Beschaffenheit, so ist} \hyperlink{lie-tg-II-de-Kap-5-Eq-9}{(9)} \textit{die allgemeinste Berührungstransformation.}\EDNote{fn37}{122}{*)}{Lie, Zur analytischen Theorie der Berührungstransformationen, Verhandlungen der Ges. d. W. zu Christiania, Juni 1873; \textit{A. Mayer}, Ueber die Lieschen Berührungstransformationen, Göttinger Nachrichten, 1874.}

Die Relationen \hyperlink{lie-tg-II-de-Kap-5-Eq-8}{(8)}, durch deren Bestehen eine Transformation \hyperlink{lie-tg-II-de-Kap-5-Eq-9}{(9)}
als Berührungstransformation charakterisirt ist, ergeben eine wichtige Eigenschaft des Klammersymbols.

Es seien $\Phi$ und $\Psi$ irgend zwei Functionen von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$. Bilden wir den Klammerausdruck $[\Phi,\, \Psi]$, indem wir berücksichtigen, dass sich $\Phi$ und $\Psi$ auch als Functionen von $Z,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ darstellen lassen, so kommt:
\Folio{123}{Kapitel 5}{lie-II-contents}{\PrintNumber{123}{123}}
\begin{align*}
[\Phi,\, \Psi] &\equiv \sum_{i\varkappa}^{1 \cdots n} \left\{ \frac{\partial \Phi}{\partial X_i} \frac{\partial \Psi}{\partial X_\varkappa} [X_i X_\varkappa] + \frac{\partial \Phi}{\partial P_i} \frac{\partial \Psi}{\partial P_\varkappa} [P_i P_\varkappa] \right\} + \\
&\quad + \sum_{i\varkappa}^{1 \cdots n} \left\{ \frac{\partial \Phi}{\partial X_i} \frac{\partial \Psi}{\partial P_\varkappa} [X_i P_\varkappa] + \frac{\partial \Phi}{\partial P_i} \frac{\partial \Psi}{\partial X_\varkappa} [P_i X_\varkappa] \right\} + \\
&\quad + \sum_{1}^{n}{}^{i} \left\{ \frac{\partial \Phi}{\partial Z} \frac{\partial \Psi}{\partial X_i} [Z X_i] + \frac{\partial \Phi}{\partial X_i} \frac{\partial \Psi}{\partial Z} [X_i Z] + \frac{\partial \Phi}{\partial Z} \frac{\partial \Psi}{\partial P_i} [Z P_i] + \frac{\partial \Phi}{\partial P_i} \frac{\partial \Psi}{\partial Z} [P_i Z] \right\}
\end{align*}
also wegen \hyperlink{lie-tg-II-de-Kap-5-Eq-8}{(8)}:
\[
[\Phi,\, \Psi] \equiv \varrho \sum_{1}^{n}{}^{i} \left\{ \frac{\partial \Phi}{\partial P_i} \left( \frac{\partial \Psi}{\partial X_i} + P_i \frac{\partial \Psi}{\partial Z} \right) - \frac{\partial \Psi}{\partial P_i} \left( \frac{\partial \Phi}{\partial X_i} + P_i \frac{\partial \Phi}{\partial Z} \right) \right\},
\]
was wir mit Benutzung einer leicht verständlichen Bezeichnungsweise kurz so schreiben können:
\hypertarget{lie-tg-II-de-Kap-5-Eq-10}{}
\begin{equation}
\tag{10}
[\Phi,\, \Psi]_{z,\, x,\, p} \equiv \varrho [\Phi,\, \Psi]_{Z,\, X,\, P}.
\end{equation}
Diese Identität sagt aus, wie sich der Klammerausdruck $[\Phi,\,\allowbreak{} \Psi]_{z,\,\allowbreak{} x,\,\allowbreak{} p}$ gegenüber der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-5-Eq-9}{(9)} verhält. Es gilt offenbar der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{5} \textit{Führt man an Stelle von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ vermittelst einer Berührungstransformation:}
\begin{gather*}
z' = Z(z,\, x,\, p),\quad x'_i = X_i(z,\, x,\, p),\quad p'_i = P_i(z,\, x,\, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{die neuen Veränderlichen $z',\allowbreak{} x'_1 \allowbreak{}\cdots x'_n; p'_1 \allowbreak{}\cdots p'_n$ ein, so erhält der Ausdruck: $[\Phi,\,\allowbreak{} \Psi]_{z,\,\allowbreak{} x,\,\allowbreak{} p}$, in welchem $\Phi$ und $\Psi$ beliebige Functionen von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bezeichnen, die Gestalt:}
\begin{equation}
\tag{10}
[\Phi,\, \Psi]_{z,\, x,\, p} = \varrho [\Phi,\, \Psi]_{z',\, x',\, p'}.
\end{equation}
\textit{Hier bedeutet $\varrho$ eine Function, deren Werth aus der Identität:}
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = \varrho(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
\textit{zu entnehmen ist.}

Kennt man $n + 1$ unabhängige Functionen $Z, X_1 \cdots X_n$, welche paarweise in Involution liegen, so giebt es nach \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-16}{Satz~16}}, \mbox{\hyperlink{lie-tg-II-de-S-98}{S.~98}} $n + 1$ eindeutig bestimmte Functionen: $\Pi_0,\allowbreak{} \Pi_1 \allowbreak{}\cdots \Pi_n$, welche die Identität:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n \equiv \Pi_0 dZ + \Pi_1 dX_1 + \cdots + \Pi_n dX_n
\]
befriedigen. Keine von diesen Functionen ist identisch null, man kann daher setzen:
\[
P_1 = - \frac{\Pi_1}{\Pi_0},\; \cdots \; P_n = - \frac{\Pi_n}{\Pi_0},\; \varrho = \frac{1}{\Pi_0}
\]
und sieht sofort (\mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-3}{Satz~3}}, \mbox{\hyperlink{lie-tg-II-de-S-120}{S.~120}}), dass die Gleichungen:
\Folio{124}{Kapitel 5}{lie-II-contents}{\PrintNumber{124}{124}}\[
z' = Z,\; x'_i = X_i,\; p'_i = P_i \range{i = 1 \cdots n}
\]
eine Berührungstransformation darstellen. Dies giebt uns das wichtige

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{12} \gesperrt{\textit{Sind $Z, X_1 \cdots X_n$ solche unabhängige Functionen von $z,\allowbreak{} x_1 \cdot\cdot x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche paarweise in Involution liegen, so giebt es \gesperrt{eine und nur eine} Berührungstransformation von der Form:}}
\[
z' = Z,\; x'_i = X_i,\; p'_i = P_i \range{i = 1 \cdots n},
\]
\gesperrt{\textit{die betreffenden Functionen $P_1 \cdots P_n$ findet man aus den Gleichungen:}}
\hypertarget{lie-tg-II-de-Kap-5-Eq-11}{}
\begin{equation}
\tag{11}
\left\{
\begin{gathered}
\begin{aligned}
\frac{\partial Z}{\partial z} - P_1 \frac{\partial X_1}{\partial z} - \cdots - P_n \frac{\partial X_n}{\partial z} &= \varrho \\
\frac{\partial Z}{\partial x_i} - P_1 \frac{\partial X_1}{\partial x_i} - \cdots - P_n \frac{\partial X_n}{\partial x_i} &= -\varrho p_i \\
\frac{\partial Z}{\partial p_i} - P_1 \frac{\partial X_1}{\partial p_i} - \cdots - P_n \frac{\partial X_n}{\partial p_i} &= 0
\end{aligned}
\\
\range{i = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
\gesperrt{\textit{welche unter den gemachten Voraussetzungen mit einander verträglich sind und die Functionen $\varrho,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ eindeutig bestimmen.}}\EDNote{fn38}{124}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1872 und 1873. Es ist zu bemerken, dass bei dem im Texte gegebenen Beweise des \mbox{\hyperlink{lie-tg-II-de-Thm-12}{Theorems~12}} der vorangehende \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-4}{Satz~4}} nicht benützt wird.}

Endlich beweisen wir einen einfachen Satz, den wir später benützen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{6} \textit{Stellen die Gleichungen:}
\[
z' = Z(z,\, x_1 \cdots x_n,\, p_1 \cdots p_n),\; x'_i = X_i,\; p'_i = P_i \range{i = 1 \cdots n}
\]
\textit{eine Berührungstransformation dar, so bilden die Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-12}{}
\begin{equation}
\tag{12}
[X_1,\, f] = 0,\; \cdots \; [X_q,\, f] = 0
\end{equation}
\textit{ein $q$-gliedriges vollständiges System, dessen Lösungen sich sämmtlich als Functionen der $2n + 1 - q$ unabhängigen Lösungen:}
\[
X_1 \cdots X_n,\; Z,\; P_{q+1} \cdots P_n
\]
\textit{darstellen lassen.}

Zum Beweise desselben bemerken wir: Die Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-12}{(12)} sind von einander unabhängig, um sich davon zu überzeugen, braucht man blos in ihnen für $f$ der Reihe nach die Functionen $P_1, P_2 \cdots P_q$ einzusetzen; andererseits haben sie offenbar die $2n + 1 - q$ unabhängigen Lösungen: $X_1 \allowbreak{}\cdots X_n,\allowbreak{} Z,\allowbreak{} P_{q+1} \allowbreak{}\cdots P_n$ gemein, sie bilden daher nach der Theorie der linearen partiellen Differentialgleichungen wirklich ein $q$-gliedriges vollständiges System.

\par\Needspace{5\baselineskip}
\Folio{125}{Kapitel 5}{lie-II-contents}{\PrintNumber{125}{125}}
\LiePar{lie-tg-II-de}{36}

Unter den Berührungstransformationen:
\hypertarget{lie-tg-II-de-Kap-5-Eq-13}{}
\begin{equation}
\tag{13}
\begin{gathered}
z' = Z(z,\, x_1 \cdots x_n,\, p_1 \cdots p_n),\; x'_i = X_i,\; p'_i = P_i \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
giebt es insbesondere solche, bei welchen \textit{die $2n$ Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ für sich allein transformirt werden}, bei denen also die Functionen $X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ von $z$ frei sind und nur von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ abhängen. Wir bezeichnen derartige Transformationen kurz als \textit{Berührungstransformationen in den $x, p$}. Beispiele von solchen sind die im Eingang des Kapitels angeführten speciellen Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-5-Eq-3}{(3)}, \hyperlink{lie-tg-II-de-Kap-5-Eq-3p}{(3$'$)} und \hyperlink{lie-tg-II-de-Kap-5-Eq-5}{(5)}.

Ist \hyperlink{lie-tg-II-de-Kap-5-Eq-13}{(13)} eine Berührungstransformation in den $x$ und $p$, so folgt aus der Identität:
\begin{equation}
\tag{2}
dZ - P_1 dX_1 - \cdots - P_n dX_n \equiv \varrho(dz - p_1 dx_1 - \cdots - p_n dx_n)
\end{equation}
augenscheinlich:
\begin{align*}
\frac{\partial Z}{\partial z} - P_1 \frac{\partial X_1}{\partial z} - \cdots - P_n \frac{\partial X_n}{\partial z} &\equiv \varrho \equiv \frac{\partial Z}{\partial z} \\
\frac{\partial Z}{\partial x_i} - P_1 \frac{\partial X_1}{\partial x_i} - \cdots - P_n \frac{\partial X_n}{\partial x_i} &\equiv -\varrho p_i \\
\frac{\partial Z}{\partial p_i} - P_1 \frac{\partial X_1}{\partial p_i} - \cdots - P_n \frac{\partial X_n}{\partial p_i} &\equiv 0.
\end{align*}
Eliminiren wir $Z$ mit Hilfe der ersten dieser Gleichungen zuerst aus der dritten und dann aus der zweiten, so finden wir:
\[
\frac{\partial \varrho}{\partial p_i} \equiv 0,\quad \frac{\partial \varrho}{\partial x_i} + p_i \frac{\partial \varrho}{\partial z} \equiv 0.
\]
Hieraus erhellt zunächst, dass $\varrho$ von den $p$ frei ist; in Folge dessen müssen $\frac{\partial \varrho}{\partial x_i}$ und $\frac{\partial \varrho}{\partial z}$ identisch verschwinden, es ist also $\varrho$ eine, natürlich von Null verschiedene Constante: $\varrho = A$. Zugleich ergiebt sich, dass $Z$ die Form hat:
\[
Z = Az + \Omega(x_1 \cdots x_n,\, p_1 \cdots p_n).
\]

Ausserdem müssen die Functionen $Z, X_i, P_i$ noch die Relationen \hyperlink{lie-tg-II-de-Kap-5-Eq-8}{(8)} identisch befriedigen; wir können aber in denselben fast überall das Symbol $[\,]$ durch $(\,)$ ersetzen, da wir es meistens mit Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ allein zu thun haben. Demnach gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{7} \textit{Werden bei einer Berührungstransformation in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ für sich transformirt, so hat dieselbe die Form:}
\Folio{126}{Kapitel 5}{lie-II-contents}{\PrintNumber{126}{126}}
\hypertarget{lie-tg-II-de-Kap-5-Eq-14}{}
\begin{gather}
z' = Az + \Omega(x_1 \cdots x_n, p_1 \cdots p_n),\; x'_i = X_i(x, p),\; p'_i = P_i(x, p), \tag{14} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
\textit{wo $A$ eine von Null verschiedene Constante bezeichnet und wo die auftretenden Functionen den charakteristischen Relationen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-15}{}
\begin{gather}
\left\{
\begin{gathered}
\relax [Az + \Omega, X_i] = 0, \quad [P_i, Az + \Omega] = AP_i \\
(X_i X_\varkappa) = (P_i P_\varkappa) = (P_i X_\varkappa) = 0 \quad \range{i \neq \varkappa} \quad (P_i X_i) = A
\end{gathered}
\right. \tag{15} \\
\range{i, \varkappa = 1 \cdots n} \notag
\end{gather}
\textit{identisch genügen.}

Entsprechend dem \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-5}{Satze~5}}, \mbox{\hyperlink{lie-tg-II-de-S-123}{S.~123}} erhalten wir jetzt den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{8} \textit{Führt man an Stelle von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ vermittelst einer Berührungstransformation von der Form:}
\begin{gather*}
z' = Z(z, x, p),\; x'_i = X_i(x, p),\; p'_i = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{die neuen Veränderlichen $z',\allowbreak{} x'_1 \allowbreak{}\cdots x'_n,\allowbreak{} p'_1 \allowbreak{}\cdots p'_n$ ein, so erhält der Ausdruck $(u, v)_{x, p}$, in welchem $u$ und $v$ beliebige Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bezeichnen, die Gestalt:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-16}{}
\begin{equation}
(u, v)_{x, p} = A \cdot (u, v)_{x', p'}. \tag{16}
\end{equation}
\textit{Hier bedeutet $A$ eine von Null verschiedene Constante, deren Werth aus der Identität:}
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = A(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
\textit{zu entnehmen ist.}

Wir werden zeigen, dass die Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-5-Eq-14}{(14)} im Wesentlichen schon durch diejenigen unter den Relationen \hyperlink{lie-tg-II-de-Kap-5-Eq-15}{(15)} charakterisirt sind, in welchen blos $X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ vorkommen.

Es gilt zunächst der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{9} \textit{Erfüllen $2n$ Functionen $X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die Relationen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-17}{}
\begin{gather}
(X_i X_\varkappa) = (P_i X_\varkappa) = (P_i P_\varkappa) = 0 \quad \range{i \neq \varkappa}, \quad (P_i X_i) = A \tag{17} \\
\range{i, \varkappa = 1 \cdots n}, \notag
\end{gather}
\textit{wo die Constante $A$ nicht verschwindet, so sind sie von einander unabhängig.}

In der That, liesse sich etwa $P_q$ durch die übrigen $P$ und durch $X_1 \cdots X_n$ ausdrücken:
\[
P_q \equiv \mathsf{X}(P_1 \cdots P_{q-1}, P_{q+1} \cdots P_n, X_1 \cdots X_n),
\]
so würde sich ergeben:
\[
(P_q X_q) \equiv (\mathsf{X} X_q) \equiv 0,
\]
was unmöglich ist. Geradeso sieht man ein, dass keine von den Functionen $X_1 \cdots X_n$ sich durch die übrigen ausdrücken lässt.

\Folio{127}{Kapitel 5}{lie-II-contents}{\PrintNumber{127}{127}}
Hat die Constante $A$ in den Relationen \hyperlink{lie-tg-II-de-Kap-5-Eq-17}{(17)} den Werth $1$, so bezeichnen wir diese Relationen als \textit{kanonische} und sagen, dass die Functionen $X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ \textit{in kanonischen Beziehungen stehen.}

Sind $X_1 \cdots X_n$ solche unabhängige Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche paarweise in Involution liegen, so ist es nach den auf \mbox{\hyperlink{lie-tg-II-de-S-95}{S.~95}}\,f. angestellten Betrachtungen möglich, das Gleichungensystem:
\hypertarget{lie-tg-II-de-Kap-5-Eq-18}{}
\begin{equation}
X_1(x_1 \cdots x_n, p_1 \cdots p_n) = a_1,\; \cdots\; X_n(x_1 \cdots x_n, p_1 \cdots p_n) = a_n \tag{18}
\end{equation}
nach $x_{\alpha_1} \allowbreak{}\cdots x_{\alpha_q},\allowbreak{} p_{\alpha_{q+1}} \allowbreak{}\cdots p_{\alpha_n}$ aufzulösen:
\hypertarget{lie-tg-II-de-Kap-5-Eq-18p}{}
\begin{gather}
\left\{
\begin{aligned}
&x_{\alpha_\varkappa} - W_{\alpha_\varkappa}(p_{\alpha_1} \cdots p_{\alpha_q}, x_{\alpha_{q+1}} \cdots x_{\alpha_n}, a_1 \cdots a_n) = 0 \\
&p_{\alpha_{q+j}} - W_{\alpha_{q+j}}(p_{\alpha_1} \cdots p_{\alpha_q}, x_{\alpha_{q+1}} \cdots x_{\alpha_n}, a_1 \cdots a_n) = 0
\end{aligned}
\right. \tag{18$'$} \\
\range{\varkappa = 1 \cdots q;\; j = 1 \cdots n - q}, \notag
\end{gather}
wo $\alpha_1 \allowbreak{}\cdots \alpha_n$ eine gewisse Reihenfolge der Zahlen $1 \cdots n$ bezeichnet.

Da nach Voraussetzung alle $(X_i X_\varkappa)$ identisch verschwinden, so muss dem \mbox{\hyperlink{lie-tg-II-de-Thm-10}{Theorem~10}}, \mbox{\hyperlink{lie-tg-II-de-S-91}{S.~92}\Sic{2-R2.14}} zufolge das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-5-Eq-18p}{(18$'$)} so beschaffen sein, dass jeder Klammerausdruck, welcher aus den linken Seiten zweier seiner Gleichungen gebildet ist, vermöge \hyperlink{lie-tg-II-de-Kap-5-Eq-18p}{(18$'$)} verschwindet, das heisst es müssen die Ausdrücke:
\begin{gather*}
\begin{aligned}
(x_{\alpha_\varkappa} - W_{\alpha_\varkappa}, x_{\alpha_{\mathfrak{k}}} - W_{\alpha_{\mathfrak{k}}}) &= \frac{\partial W_{\alpha_{\mathfrak{k}}}}{\partial p_{\alpha_\varkappa}} - \frac{\partial W_{\alpha_\varkappa}}{\partial p_{\alpha_{\mathfrak{k}}}} \\
(x_{\alpha_\varkappa} - W_{\alpha_\varkappa}, p_{\alpha_{q+j}} - W_{\alpha_{q+j}}) &= \frac{\partial W_{\alpha_{q+j}}}{\partial p_{\alpha_\varkappa}} + \frac{\partial W_{\alpha_\varkappa}}{\partial x_{\alpha_{q+j}}} \\
(p_{\alpha_{q+j}} - W_{\alpha_{q+j}}, p_{\alpha_{q+\mathfrak{j}}} - W_{\alpha_{q+\mathfrak{j}}}) &= \frac{\partial W_{\alpha_{q+j}}}{\partial x_{\alpha_{q+\mathfrak{j}}}} - \frac{\partial W_{\alpha_{q+\mathfrak{j}}}}{\partial x_{\alpha_{q+j}}}
\end{aligned} \\
\range{\varkappa, \mathfrak{k} = 1 \cdots q;\; j, \mathfrak{j} = 1 \cdots n - q}
\end{gather*}
sämmtlich vermöge \hyperlink{lie-tg-II-de-Kap-5-Eq-18p}{(18$'$)} verschwinden. Aber diese Ausdrücke sind alle von $x_{\alpha_1} \allowbreak{}\cdots x_{\alpha_q},\allowbreak{} p_{\alpha_{q+1}} \allowbreak{}\cdots p_{\alpha_n}$ frei, sie sind also an und für sich identisch null. Wir schliessen hieraus, dass $W_{\alpha_1} \allowbreak{}\cdots W_{\alpha_n}$ sich durch die partiellen Differentialquotienten einer gewissen Function $W$ von $p_{\alpha_1} \allowbreak{}\cdots p_{\alpha_q},\allowbreak{} x_{\alpha_{q+1}} \allowbreak{}\cdots x_{\alpha_n},\allowbreak{} a_1 \allowbreak{}\cdots a_n$ folgendermassen ausdrücken lassen:
\begin{gather*}
W_{\alpha_\varkappa} = - \frac{\partial W}{\partial p_{\alpha_\varkappa}}, \qquad W_{\alpha_{q+j}} = \frac{\partial W}{\partial x_{\alpha_{q+j}}} \\
\range{\varkappa = 1 \cdots q;\; j = 1 \cdots n - q}
\end{gather*}
und dass sich daher das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-5-Eq-18p}{(18$'$)} so schreiben lässt:
\begin{gather*}
x_{\alpha_\varkappa} = - \frac{\partial W}{\partial p_{\alpha_\varkappa}}, \qquad p_{\alpha_{q+j}} = \frac{\partial W}{\partial x_{\alpha_{q+j}}} \\
\range{\varkappa = 1 \cdots q;\; j = 1 \cdots n - q}.
\end{gather*}
\Folio{128}{Kapitel 5}{lie-II-contents}{\PrintNumber{128}{128}}Die betreffende Function $W$ wird durch eine Quadratur gefunden; die dabei auftretende Integrationsconstante ist als eine willkürliche Function von $a_1 \cdots a_n$ aufzufassen.

Setzen wir nun:
\[
W(p_{\alpha_1} \cdots p_{\alpha_q}, x_{\alpha_{q+1}} \cdots x_{\alpha_n}, X_1 \cdots X_n) = \mathfrak{W}(x_1 \cdots x_n, p_1 \cdots p_n),
\]
so ist offenbar:
\begin{gather*}
\begin{aligned}
x_{\alpha_\varkappa} &\equiv - \frac{\partial \mathfrak{W}}{\partial p_{\alpha_\varkappa}} + \sum_1^n {}^i \left[\frac{\partial W}{\partial a_i}\right]_{a=X} \cdot \frac{\partial X_i}{\partial p_{\alpha_\varkappa}} \\
p_{\alpha_{q+j}} &\equiv \hphantom{-}\frac{\partial \mathfrak{W}}{\partial x_{\alpha_{q+j}}} - \sum_1^n {}^i \left[\frac{\partial W}{\partial a_i}\right]_{a=X} \cdot \frac{\partial X_i}{\partial x_{\alpha_{q+j}}}
\end{aligned} \\
\range{\varkappa = 1 \cdots q;\; j = 1 \cdots n - q},
\end{gather*}
also lässt sich die Identität:
\begin{align*}
p_1 dx_1 + \cdots + p_n dx_n ={} &d \sum_1^q {}^\varkappa x_{\alpha_\varkappa} p_{\alpha_\varkappa} - \sum_1^q {}^\varkappa x_{\alpha_\varkappa} dp_{\alpha_\varkappa} +{} \\
&+ \sum_1^{n-q} {}^j p_{\alpha_{q+j}} dx_{\alpha_{q+j}}
\end{align*}
schreiben wie folgt:
\begin{align*}
p_1 dx_1 + \cdots + p_n dx_n &\equiv d(\mathfrak{W} + x_{\alpha_1} p_{\alpha_1} + \cdots + x_{\alpha_q} p_{\alpha_q}) -{} \\
&{}- \left[\frac{\partial W}{\partial a_1}\right]_{a=X} \cdot dX_1 - \cdots - \left[\frac{\partial W}{\partial a_n}\right]_{a=X} \cdot dX_n.
\end{align*}

Dieses Ergebniss können wir folgendermassen aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{10} \textit{Hat man $n$ unabhängige Functionen $X_1 \cdots X_n$ von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, für welche alle $(X_i X_\varkappa)$ identisch verschwinden, so kann man immer $n + 1$ solche Functionen $\Omega,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ finden, dass identisch wird:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-19}{}
\begin{equation}
p_1 dx_1 + \cdots + p_n dx_n \equiv d\Omega + P_1 dX_1 + \cdots + P_n dX_n. \tag{19}
\end{equation}

Die Functionen $\Omega,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ sind, wie man sieht, durch $X_1 \cdots X_n$ keineswegs vollständig bestimmt; dagegen sind $P_1 \cdots P_n$ eindeutig bestimmt, wenn man über $\Omega$ verfügt hat.

Die Identität \hyperlink{lie-tg-II-de-Kap-5-Eq-19}{(19)}, die wir unter den gemachten Voraussetzungen stets befriedigen können, lässt sich auch schreiben:
\[
d(z - \Omega) - P_1 dX_1 - \cdots - P_n dX_n = dz - p_1 dx_1 - \cdots - p_n dx_n,
\]
woraus hervorgeht, dass die Gleichungen:
\[
z' = z - \Omega(x, p),\; x'_i = X_i(x, p),\; p'_i = P_i(x, p)
\]
eine Berührungstransformation darstellen und dass die Function $\Omega$ den $n$ Gleichungen:
\Folio{129}{Kapitel 5}{lie-II-contents}{\PrintNumber{129}{129}}\[
[z - \Omega, X_i] = 0 \qquad \range{i = 1 \cdots n}
\]
identisch genügt. Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{11} \textit{Stehen die $n$ von einander unabhängigen Functionen $X_1 \cdots X_n$ der Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ paarweise in den Beziehungen: $(X_i,\allowbreak{} X_\varkappa) \equiv 0$, so kann man stets durch Quadratur eine Function $\Omega$ von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ finden, welche die $n$ Gleichungen:}
\[
[z - \Omega, X_1] = 0,\; \cdots\; [z - \Omega, X_n] = 0
\]
\textit{identisch befriedigt. Kennt man eine solche Function $\Omega$, so sind durch dieselbe eindeutig $n$ solche Functionen $P_1 \cdots P_n$ von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bestimmt, dass man hat:}
\[
d(z - \Omega) - P_1 dX_1 - \cdots - P_n dX_n = dz - p_1 dx_1 - \cdots - p_n dx_n.
\]
\textit{Die Functionen $X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ stehen dabei in den kanonischen Beziehungen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-20}{}
\begin{gather}
(X_i X_\varkappa) = (P_i X_\varkappa) = (P_i P_\varkappa) = 0 \quad \range{i \neq \varkappa}, \quad (P_i X_i) = 1 \tag{20} \\
\range{i, \varkappa = 1 \cdots n} \notag
\end{gather}
\textit{und die Gleichungen:}
\begin{gather*}
z' = z - \Omega(x, p), \quad x'_i = X_i(x, p), \quad p'_i = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{stellen eine Berührungstransformation dar.}

Jetzt seien $2n$ Functionen $X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ vorgelegt, welche in den Beziehungen:
\begin{gather*}
(X_i X_\varkappa) = (P_i X_\varkappa) = (P_i P_\varkappa) = 0 \quad \range{i \neq \varkappa}, \quad (P_i X_i) = A \quad \range{A \neq 0} \\
\range{i, \varkappa = 1 \cdots n}
\end{gather*}
stehen.\EDNote{fn39}{129}{*)}{In der Störungstheorie betrachtet man seit \textit{Poisson} und \textit{Lagrange}, \textit{Jacobi} und \textit{Bour} fortwährend Systeme von $2n$ Functionen $X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ der $2n$ unabhängigen Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche die Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-20}{(20)} des Textes erfüllen. Die in diesem Paragraphen entwickelten Theorien sind aber, wie schon früher angedeutet, zuerst in der Abhandlung: „Zur analytischen Theorie der Berührungstransformationen“ von \gesperrt{Sophus Lie}, Juni 1873 begründet worden.} Dann giebt es nach dem eben bewiesenen Satze $n$ Functionen $\Pi_1 \cdots \Pi_n$ von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche zu $X_1 \cdots X_n$ in den kanonischen Beziehungen:
\begin{gather*}
(X_i X_\varkappa) = (\Pi_i X_\varkappa) = (\Pi_i \Pi_\varkappa) = 0 \quad \range{i \neq \varkappa}, \quad (\Pi_i X_i) = 1 \\
\range{i, \varkappa = 1 \cdots n}
\end{gather*}
stehen und welche eine Identität von der Form:
\[
\sum_1^n {}^i p_i dx_i \equiv \sum_1^n {}^i \Pi_i dX_i + d\Phi
\]
befriedigen. Hieraus folgt:
\Folio{130}{Kapitel 5}{lie-II-contents}{\PrintNumber{130}{130}}\[
(X_i, P_\varkappa - A\Pi_\varkappa) \equiv 0 \qquad \range{i, \varkappa = 1 \cdots n},
\]
also ist $P_\varkappa - A\Pi_\varkappa$ eine gemeinsame Lösung der $n$ linearen partiellen Differentialgleichungen:
\[
(X_1 f) = 0,\; \cdots\; (X_n f) = 0.
\]
Diese Gleichungen sind von einander unabhängig, wie man erkennt, wenn man in ihnen an Stelle von $f$ der Reihe nach die Functionen $P_1 \cdots P_n$ einsetzt, sie haben daher höchstens $n$ unabhängige Lösungen gemein. Nun sind $X_1 \cdots X_n$ derartige Lösungen, also ergiebt sich:
\[
P_\varkappa = A\Pi_\varkappa + W_\varkappa(X_1 \cdots X_n) \qquad \range{\varkappa = 1 \cdots n}.
\]
Hier müssen noch die Ausdrücke:
\[
(P_i, P_\varkappa) = (A\Pi_i + W_i,\; A\Pi_\varkappa + W_\varkappa) = A\left(\frac{\partial W_\varkappa}{\partial X_i} - \frac{\partial W_i}{\partial X_\varkappa}\right)
\]
identisch verschwinden, folglich sind $W_1 \cdots W_n$ die partiellen Differentialquotienten einer Function $W(X_1 \cdots X_n)$ nach $X_1 \cdots X_n$.

Nunmehr haben wir:
\[
P_\varkappa = A\Pi_\varkappa + \frac{\partial W(X_1 \cdots X_n)}{\partial X_\varkappa}, \qquad \range{\varkappa = 1 \cdots n}
\]
mithin:
\begin{align*}
\sum_1^n {}^i P_i dX_i &\equiv A \sum_1^n {}^i \Pi_i dX_i + dW \\
&\equiv A \sum_1^n {}^i p_i dx_i + d(W - A\Phi).
\end{align*}
Also ist der Ausdruck:
\[
\sum_1^n {}^i P_i dX_i - A \sum_1^n {}^i p_i dx_i
\]
ein vollständiges Differential, durch dessen Integration man die Function $W - A\Phi$ findet: sie ist bis auf eine additive willkürliche Constante bestimmt.

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{13} \gesperrt{\textit{Die Gleichungen:}}
\begin{gather*}
z' = Z(z, x, p), \quad x'_i = X_i(x, p), \quad p'_i = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\gesperrt{\textit{stellen dann und nur dann eine Berührungstransformation dar, wenn $Z$ die Form $Z = Az + \Omega(x,\allowbreak{} p)$ besitzt, wo $A$ eine von Null verschiedene Constante bezeichnet, und wenn überdies die Gleichungen:}}
\begin{gather*}
[Az + \Omega, X_i] = 0, \quad [P_i, Az + \Omega] = AP_i \\
(X_i X_\varkappa) = (P_i X_\varkappa) = (P_i P_\varkappa) = 0 \quad \range{i \neq \varkappa}, \quad (P_i X_i) = A \\
\range{i, \varkappa = 1 \cdots n}
\end{gather*}
\Folio{131}{Kapitel 5}{lie-II-contents}{\PrintNumber{131}{131}}\gesperrt{\textit{identisch erfüllt sind. Sind andrerseits $X_1 \cdots X_n$, $P_1 \cdots P_n$ solche Functionen, welche die Gleichungen:}}
\[
(X_i X_\varkappa) = (P_i X_\varkappa) = (P_i P_\varkappa) = 0 \; {\scriptstyle (i \neq \varkappa)}, \quad (P_i X_i) = A \range{i, \varkappa = 1 \cdots n}
\]
\gesperrt{\textit{befriedigen, so ist der Ausdruck:}}
\[
\sum_1^n{}^i P_i dX_i - A \sum_1^n{}^i p_i dx_i
\]
\gesperrt{\textit{ein vollständiges Differential; es giebt also eine Function $\Omega(x, p)$, welche die Gleichung:}}
\[
\sum_1^n{}^i P_i dX_i - d\Omega = A \sum_1^n{}^i p_i dx_i
\]
\gesperrt{\textit{identisch befriedigt und zwar ist dieselbe bis auf eine additive Constante bestimmt. Zugleich stellen die Gleichungen:}}
\begin{equation}
\tag{14}
z' = Az + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
\gesperrt{\textit{eine Berührungstransformation in den $x, p$ dar.}}\EDNote{fn40}{131}{*)}{Das \mbox{\hyperlink{lie-tg-II-de-Thm-13}{Theorem~13}} des Textes ist ungleich wichtiger als der anscheinend allgemeinere \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-4}{Satz~4}}, \mbox{\hyperlink{lie-tg-II-de-S-122}{S.~122}}, der im Folgenden keine wichtige Anwendung findet.}

Unter den Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-5-Eq-14}{(14)} sind diejenigen besonders beachtenswerth, bei welchen die Constante $A$ den Werth $1$ hat.

Es ist nach \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-8}{Satz~8}}, \mbox{\hyperlink{lie-tg-II-de-S-126}{S.~126}} klar, dass der Klammerausdruck $(u, v)_{x, p}$ sich bei jeder derartigen Berührungstransformation invariant verhält, dass also $(u,\allowbreak{} v)_{x,\allowbreak{} p} = (u,\allowbreak{} v)_{x',\allowbreak{} p'}$ ist.

Lässt umgekehrt eine Transformation:
\hypertarget{lie-tg-II-de-Kap-5-Eq-21}{}
\begin{equation}
\tag{21}
x_i' = \Xi_i(x_1 \cdots x_n, p_1 \cdots p_n), \quad p_i' = \Pi_i(x_1 \cdots x_n, p_1 \cdots p_n) \range{i = 1 \cdots n},
\end{equation}
den Klammerausdruck $(u, v)_{x, p}$ invariant, welche Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$ auch $u$ und $v$ sein mögen, so stehen die Functionen $\Xi, \Pi$ in den kanonischen Beziehungen:
\[
(\Xi_i \Xi_\varkappa) = (\Pi_i \Xi_\varkappa) = (\Pi_i \Pi_\varkappa) = 0 \; {\scriptstyle (i \neq \varkappa)}, \quad (\Pi_i \Xi_i) = 1 \range{i, \varkappa = 1 \cdots n},
\]
denn es muss ja sein:
\[
(\Xi_i \Xi_\varkappa)_{x, p} = (\Xi_i \Xi_\varkappa)_{x', p'} = (x_i' x_\varkappa')_{x', p'} = 0
\]
und so weiter. Es ist also nach dem letzten Theorem stets möglich
\Folio{132}{Kapitel 5}{lie-II-contents}{\PrintNumber{132}{132}}eine solche Function $\Omega(x, p)$ zu bestimmen, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-21}{(21)} zusammen mit:
\[
z' = z + \Omega(x, p)
\]
eine Berührungstransformation in den $x, p$ darstellen.

Führen wir zuerst eine Berührungstransformation von der Form:
\[
z' = Az + \Omega(x, p), \quad x_\varkappa' = X_\varkappa(x, p), \quad p_\varkappa' = P_\varkappa(x, p)
\]
aus und sodann irgend eine andere Berührungstransformation von der entsprechenden Form:
\[
z'' = A_1 z' + \Omega_1(x', p'), \quad x_\varkappa'' = X_\varkappa'(x', p'), \quad p_\varkappa'' = P_\varkappa'(x', p'),
\]
so transformirt die auf diese Weise entstehende Berührungstransformation offenbar ebenfalls die Veränderlichen $x, p$ unter sich.

Es bilden daher, können wir sagen, alle Berührungstransformationen in den $x, p$ eine unendliche Gruppe. Augenscheinlich ist, dass die Transformationen dieser unendlichen Gruppe sich paarweise als inverse zusammenordnen lassen. Es ist andrerseits klar, dass alle Berührungstransformationen von der besonderen Form:
\[
z' = z + \Omega(x, p), \quad x_\varkappa' = X_\varkappa(x, p), \quad p_i' = P_i(x, p)
\]
ihrerseits eine unendliche Gruppe mit paarweise inversen Transformationen bilden.

Sind auf der anderen Seite zwei Berührungstransformationen von der Form:
\[
z' = Az + \Omega(x, p), \quad x_\varkappa' = X_\varkappa(x, p), \quad p_i' = P_i(x, p)
\]
und
\[
z' = A_1 \mathfrak{z} + \Omega_1(\mathfrak{x}, \mathfrak{p}), \quad x_\varkappa' = Y_\varkappa(\mathfrak{x}, \mathfrak{p}), \quad p_i' = Q_i(\mathfrak{x}, \mathfrak{p})
\]
vorgelegt, so ist die durch Elimination der $z', x', p'$ entstehende Transformation offenbar wieder eine Berührungstransformation in den $x, p$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{37}

Unter den Berührungstransformationen von der Form:
\begin{equation}
\tag{14}
z' = Az + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
wollen wir jetzt diejenigen besonders betrachten, bei welchen die Function $\Omega$ blos eine Constante ist. Die so definirte Kategorie von Berührungstransformationen ist von hervorragender Wichtigkeit.

Ist $\Omega$ eine Constante, so lassen sich die beiden Gleichungen:
\[
[Az + \Omega, \, X_i] = 0, \quad [P_i, \, Az + \Omega] = AP_i
\]
bezüglich schreiben:
\Folio{133}{Kapitel 5}{lie-II-contents}{\PrintNumber{133}{133}}\[
\sum_1^n{}^\nu p_\nu \frac{\partial X_i}{\partial p_\nu} = 0, \quad \sum_1^n{}^\nu p_\nu \frac{\partial P_i}{\partial p_\nu} = P_i; \range{i = 1 \cdots n}
\]
wir sehen also, \textit{dass die $X$ in den Veränderlichen $p_1 \cdots p_n$ homogen von der nullten Ordnung sind, die $P$ aber in $p_1 \cdots p_n$ homogen von der ersten Ordnung.}

Es ist klar, dass alle Transformationen \hyperlink{lie-tg-II-de-Kap-5-Eq-14}{(14)}, bei denen die Functionen $X$ und $P$ diese Homogeneitätseigenschaften besitzen, jede in den $p$ homogene Function von $x_1 \cdots x_n$, $p_1 \cdots p_n$ in eine Function von $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ überführen, welche in den $p'$ homogen ist.

Besitzt umgekehrt eine Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-5-Eq-14}{(14)} die Eigenschaft, jede in den $p$ homogene Function der $x, p$ in eine in den $p'$ homogene Function der $x', p'$ zu verwandeln, so sind bei ihr $X_1 \cdots X_n$ in den $p$ homogen von nullter Ordnung, $P_1 \cdots P_n$ homogen von erster und die Function $\Omega$ ist eine Constante.

In der That, unter der gemachten Voraussetzung sind die $X$ und die $P$ sicher homogen in den $p$. Ferner ist $x_i' + x_i^{\prime 2}$ homogen von nullter Ordnung in den $p'$; also ist $X_i + X_i^2$ homogen in den $p$; folglich sind die $X$ in den $p$ homogen von \textit{nullter} Ordnung. Ist nun $P_i$ homogen von $s$-ter Ordnung, so ist $(P_i X_i)$ homogen von $(s - 1)$-ter Ordnung und hier hat $s - 1$ wegen $(P_i X_i) = A$ den Werth Null; mithin sind die $P$ homogen von erster Ordnung in den $p$. Nun aber haben wir:
\begin{gather*}
[X_i, \, Az + \Omega] = A \sum_1^n{}^\nu p_\nu \frac{\partial X_i}{\partial p_\nu} + (X_i \Omega) = 0 \\
[P_i, \, Az + \Omega] - AP_i = A \left( \sum_1^n{}^\nu p_\nu \frac{\partial P_i}{\partial p_\nu} - P_i \right) + (P_i \Omega) = 0
\end{gather*}
also wegen der Homogeneität der $X$ und der $P$:
\hypertarget{lie-tg-II-de-Kap-5-Eq-22}{}
\begin{equation}
\tag{22}
(X_i \Omega) = 0, \quad (P_i \Omega) = 0 \range{i = 1 \cdots n}.
\end{equation}
Demnach ist $\Omega$ eine gemeinsame Lösung der $2n$ linearen partiellen Differentialgleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-22}{(22)} in den $2n$ Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$. Da aber $X_1 \cdots X_n$, $P_1 \cdots P_n$ in den bekannten Beziehungen stehen, so ergiebt sich, indem man für $\Omega$ der Reihe nach $P_1 \cdots P_n$, $X_1 \cdots X_n$ einsetzt, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-22}{(22)} von einander unabhängig sind und dass sie somit keine andere Lösung gemein haben als: $\Omega = \mathrm{const.}$

Es gilt also der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{12} \textit{Eine Berührungstransformation von der Form:}
\Folio{134}{Kapitel 5}{lie-II-contents}{\PrintNumber{134}{134}}\[
z' = Az + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{verwandelt dann und nur dann jede in den $p$ homogene Function von $x_1 \cdots x_n$, $p_1 \cdots p_n$ in eine Function von $x_1' \cdots x_n'$, $p_1' \cdots p_n'$, welche in den $p'$ homogen ist, wenn die Function $\Omega(x, p)$ sich auf eine blose Constante reducirt; die $X$ sind in diesem Falle homogene Functionen nullter Ordnung der $p$ und die $P$ homogene Functionen erster Ordnung.}

Eine Berührungstransformation von der Form:
\hypertarget{lie-tg-II-de-Kap-5-Eq-23}{}
\begin{equation}
\tag{23}
z' = Az + B, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n},
\end{equation}
in welcher $A$ und $B$ Constanten bezeichnen, transformirt die Grössen:
\[
x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}
\]
für sich, wie man sofort aus den Homogeneitätseigenschaften ersieht, welche die $X$ und die $P$ nach dem soeben aufgestellten \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-12}{Satze~12}} besitzen. Nun aber ist zugleich mit \hyperlink{lie-tg-II-de-Kap-5-Eq-23}{(23)} offenbar auch:
\hypertarget{lie-tg-II-de-Kap-5-Eq-23p}{}
\begin{equation}
\tag{23$'$}
z' = z, \quad x_i' = X_i(x, p), \quad p_i' = \frac{1}{A} P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
eine Berührungstransformation und es ist klar, \textit{dass die Berührungstransformationen} \hyperlink{lie-tg-II-de-Kap-5-Eq-23}{(23)} \textit{und} \hyperlink{lie-tg-II-de-Kap-5-Eq-23p}{(23$'$)} \textit{die Grössen:}
\[
x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}
\]
\textit{beide in ein und derselben Weise transformiren.}

Wir können uns aus diesem Grunde auf Berührungstransformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-5-Eq-24}{}
\begin{equation}
\tag{24}
z' = z, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
beschränken und die Berührungstransformationen von der allgemeineren Form \hyperlink{lie-tg-II-de-Kap-5-Eq-23}{(23)} ganz bei Seite lassen. Das soll denn auch im Folgenden geschehen.

Für jede Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-5-Eq-24}{(24)} besteht die Identität:
\[
dz - P_1 dX_1 - \cdots - P_n dX_n \equiv dz - p_1 dx_1 - \cdots - p_n dx_n
\]
oder, was auf dasselbe hinauskommt, die Identität:
\hypertarget{lie-tg-II-de-Kap-5-Eq-25}{}
\begin{equation}
\tag{25}
P_1 dX_1 + \cdots + P_n dX_n \equiv p_1 dx_1 + \cdots + p_n dx_n.
\end{equation}

Lassen wir aus den Gleichungen der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-5-Eq-24}{(24)}
\Folio{135}{Kapitel 5}{lie-II-contents}{\PrintNumber{135}{135}}die Gleichung: $z' = z$ fort, so erhalten wir offenbar in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ allein eine Transformation:
\hypertarget{lie-tg-II-de-Kap-5-Eq-26}{}
\begin{equation}
\tag{26}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n},
\end{equation}
für welche ebenfalls die Identität \hyperlink{lie-tg-II-de-Kap-5-Eq-25}{(25)} besteht.

Die Transformationen von der Form \hyperlink{lie-tg-II-de-Kap-5-Eq-26}{(26)}, für welche die Identität \hyperlink{lie-tg-II-de-Kap-5-Eq-25}{(25)} erfüllt ist, besitzen hervorragende Wichtigkeit; wir nennen sie \textit{homogene Berührungstransformationen.}\EDNote{fn41}{135}{*)}{Partielle Differentialgleichungen erster Ordnung, in denen die unbekannte Function explicite vorkommt, von Sophus Lie, Verhandl. d. Ges. d. W. zu Christiania, März 1873; vgl. auch Math. Ann. Bd. VIII.} Also:

\textit{Eine Transformation:}
\begin{equation}
\tag{26}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
\textit{in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ heisst eine homogene Berührungstransformation, wenn die Identität:}
\begin{equation}
\tag{25}
P_1 dX_1 + \cdots + P_n dX_n \equiv p_1 dx_1 + \cdots + p_n dx_n
\end{equation}
\textit{besteht.}

Diese Definition lässt sich ein wenig anders fassen.

Sind $X_1 \cdots X_n$, $P_1 \cdots P_n$ solche Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche die Identität:
\begin{equation}
\tag{25}
P_1 dX_1 + \cdots + P_n dX_n \equiv p_1 dx_1 + \cdots + p_n dx_n
\end{equation}
erfüllen, so ist auch identisch:
\[
dz - P_1 dX_1 - \cdots - P_n dX_n \equiv dz - p_1 dx_1 - \cdots - p_n dx_n,
\]
also sind (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-3}{Satz~3}}, \mbox{\hyperlink{lie-tg-II-de-S-120}{S.~120}}) $z$, $X_1 \cdots X_n$, $P_1 \cdots P_n$ unabhängige Functionen von $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ und in Folge dessen die $X, P$ ihrerseits unabhängige Functionen der $x, p$. Damit haben wir zunächst den aus der Theorie des Pfaffschen Problems bekannten

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{13} \textit{Sind die Functionen $X_1 \cdots X_n$, $P_1 \cdots P_n$ der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ so beschaffen, dass die Gleichung:}
\[
P_1 dX_1 + \cdots + P_n dX_n = p_1 dx_1 + \cdots + p_n dx_n
\]
\textit{identisch erfüllt ist, so sind sie von einander unabhängig.}

Die obige Definition der homogenen Berührungstransformationen kann nunmehr durch die folgende ersetzt werden:

\textit{Die Gleichungen:}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{stellen dann und nur dann eine homogene Berührungstransformation dar, wenn die $2n$ Functionen $X, P$ der Identität:}
\[
P_1 dX_1 + \cdots + P_n dX_n \equiv p_1 dx_1 + \cdots + p_n dx_n
\]
\textit{genügen.}

\Folio{136}{Kapitel 5}{lie-II-contents}{\PrintNumber{136}{136}}
Ist die Transformation:
\begin{equation}\tag{26}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
eine homogene Berührungstransformation, so ist identisch:
\[
dz - P_1 dX_1 - \cdots - P_n dX_n \equiv dz - p_1 dx_1 - \cdots - p_n dx_n
\]
es stellen also die Gleichungen:
\begin{gather*}
z' = z, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
eine Berührungstransformation in den $x, p$ dar. Hieraus ergiebt sich zunächst, dass die $X$ und $P$ in den kanonischen Beziehungen:
\begin{gather*}
(X_i X_\varkappa) = (P_i X_\varkappa) = (P_i P_\varkappa) = 0 \,{\scriptstyle(i \neq \varkappa)}, \quad (P_i X_i) = 1 \\
\range{i, \varkappa = 1 \cdots n}
\end{gather*}
stehen, ausserdem sind aber (vgl. \mbox{\hyperlink{lie-tg-II-de-S-132}{S.~132}} f.) die Functionen $X$ in den $p$ homogen von nullter Ordnung und die $P$ homogen von erster Ordnung.

Sind umgekehrt $2n$ Functionen $X_1 \cdots X_n$, $P_1 \cdots P_n$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$ vorgelegt, welche in den kanonischen Beziehungen stehen und von denen die $X$ homogene Functionen nullter Ordnung der $p$ sind, die $P$ homogene Functionen erster Ordnung, so stellen die Gleichungen:
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
immer eine homogene Berührungstransformation dar.

In der That, unter den gemachten Voraussetzungen sind auch die Gleichungen:
\[
[z, X_i] = 0, \quad [P_i, z] = P_i \range{i = 1 \cdots n}
\]
identisch erfüllt, die Gleichungen:
\begin{gather*}
z' = z, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
stellen daher nach \mbox{\hyperlink{lie-tg-II-de-Thm-13}{Theorem~13}}, \mbox{\hyperlink{lie-tg-II-de-S-130}{S.~130}} eine Berührungstransformation in den $x, p$ dar, für welche $A$ den Werth $1$ hat und $\Omega = 0$ ist. Hieraus folgt zunächst das Bestehen der Identität:
\[
dz - P_1 dX_1 - \cdots - P_n dX_n \equiv dz - p_1 dx_1 - \cdots - p_n dx_n
\]
und damit das Bestehen der charakteristischen Identität \hyperlink{lie-tg-II-de-Kap-5-Eq-25}{(25)}.

Aus dem Gesagten geht hervor, dass der Satz gilt:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{14} \textit{Bezeichnen $X_1 \cdots X_n$, $P_1 \cdots P_n$ Functionen der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$, so ist zum Bestehen einer Identität von der Form:}
\[
P_1 dX_1 + \cdots + P_n dX_n \equiv p_1 dx_1 + \cdots + p_n dx_n
\]
\textit{nothwendig und hinreichend, dass die Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-27}{}
\begin{gather}
\left\{
\begin{gathered}
(X_i X_\varkappa) = (P_i X_\varkappa) = (P_i P_\varkappa) = 0 \,{\scriptstyle(i \neq \varkappa)}, \quad (P_i X_i) = 1 \\
p_1 \frac{\partial X_i}{\partial p_1} + \cdots + p_n \frac{\partial X_i}{\partial p_n} = 0, \quad p_1 \frac{\partial P_i}{\partial p_1} + \cdots + p_n \frac{\partial P_i}{\partial p_n} = P_i
\end{gathered}
\right. \tag{27} \\
\range{i, \varkappa = 1 \cdots n} \notag
\end{gather}
\textit{identisch erfüllt sind.}

\Folio{137}{Kapitel 5}{lie-II-contents}{\PrintNumber{137}{137}}
Erinnern wir uns jetzt noch der auf \mbox{\hyperlink{lie-tg-II-de-S-135}{S.~135}} angegebenen Definition der homogenen Berührungstransformationen, so erhalten wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{14} \gesperrt{\textit{Die $2n$ Gleichungen:}}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\gesperrt{\textit{stellen dann und nur dann eine homogene Berührungstransformation dar, wenn die $X$ und $P$ in den kanonischen Beziehungen:}}
\begin{gather*}
(X_i X_\varkappa) = (P_i X_\varkappa) = (P_i P_\varkappa) \equiv 0 \,{\scriptstyle(i \neq \varkappa)}, \quad (P_i X_i) \equiv 1 \\
\range{i, \varkappa = 1 \cdots n}
\end{gather*}
\gesperrt{\textit{stehen und wenn ausserdem die $X$ homogene Functionen nullter Ordnung, die $P$ homogene Functionen erster Ordnung von $p_1 \cdots p_n$ sind.}}\EDNote{fn42}{137}{*)}{Verhandlungen der Ges. d. W. zu Christiania, März und Juni 1873.}

Verbinden wir die gewonnenen Ergebnisse mit dem \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-11}{Satze~11}}, \mbox{\hyperlink{lie-tg-II-de-S-129}{S.~129}}, so bekommen wir (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-17}{Satz~17}}, \mbox{\hyperlink{lie-tg-II-de-S-100}{S.~100}}) den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{15} \textit{Sind $X_1 \cdots X_n$ solche unabhängige Functionen von: $x_1 \cdots x_n$, $\frac{p_1}{p_n} \allowbreak{}\cdots \frac{p_{n-1}}{p_n}$, welche paarweise in der Beziehung: $(X_i X_\varkappa) \equiv 0$ stehen, so giebt es $n$ eindeutig bestimmte Functionen $P_1 \cdots P_n$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche die Relationen:}
\begin{gather*}
(X_i X_\varkappa) = (P_i X_\varkappa) = (P_i P_\varkappa) = 0 \range{i \neq \varkappa} \\
(P_i X_i) = 1, \quad p_1 \frac{\partial P_i}{\partial p_1} + \cdots + p_n \frac{\partial P_i}{\partial p_n} = P_i \\
\range{i, \varkappa = 1 \cdots n}
\end{gather*}
\textit{identisch erfüllen. Die Gleichungen:}
\begin{gather*}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{stellen alsdann eine homogene Berührungstransformation dar.}

Es sei in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-5-Eq-26}{(26)} vorgelegt. Ist nun vermöge dieser Transformation:
\[
U(x_1 \cdots x_n, \, p_1 \cdots p_n) = \mathfrak{U}(x_1' \cdots x_n', \, p_1' \cdots p_n'),
\]
so wird:
\begin{align*}
\sum_1^n{}^i p_i \frac{\partial U}{\partial p_i} &= \sum_1^n{}^\nu \frac{\partial \mathfrak{U}}{\partial x_\nu'} \sum_1^n{}^i p_i \frac{\partial x_\nu'}{\partial p_i} + \sum_1^n{}^\nu \frac{\partial \mathfrak{U}}{\partial p_\nu'} \sum_1^n{}^i p_i \frac{\partial p_\nu'}{\partial p_i} \\
&= \sum_1^n{}^\nu p_\nu' \frac{\partial \mathfrak{U}}{\partial p_\nu'} \,.
\end{align*}
\Folio{138}{Kapitel 5}{lie-II-contents}{\PrintNumber{138}{138}}Also:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{16} \textit{Führt die homogene Berührungstransformation:}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{die Function $U(x_1 \allowbreak{}\cdots x_n,\allowbreak{} \,\allowbreak{} p_1 \allowbreak{}\cdots p_n)$ über in: $\mathfrak{U}(x_1' \allowbreak{}\cdots x_n',\allowbreak{} \,\allowbreak{} p_1' \allowbreak{}\cdots p_n')$, so führt sie zu gleicher Zeit:}
\[
p_1 \frac{\partial U}{\partial p_1} + \cdots + p_n \frac{\partial U}{\partial p_n}
\]
\textit{über in:}
\[
p_1' \frac{\partial \mathfrak{U}}{\partial p_1'} + \cdots + p_n' \frac{\partial \mathfrak{U}}{\partial p_n'} \,.
\]

Erfüllen $2n - 1$ Functionen $P_2 \cdots P_n$, $X_1 \cdots X_n$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$ die Bedingungsgleichung:
\[
p_1 dX_1 + P_2 dX_2 + \cdots + P_n dX_n = p_1 dx_1 + \cdots + p_n dx_n,
\]
so zeigen die Relationen:
\[
(p_1 P_\varkappa) = 0, \quad (p_1 X_1) = 1, \quad (p_1 X_\varkappa) = 0, \range{\varkappa = 2 \cdots n}
\]
dass $P_2 \cdots P_n$, $X_2 \cdots X_n$ von $x_1$ frei sind, während $X_1$ die Form:
\[
X_1 = x_1 + W\!\left(x_2 \cdots x_n, \, \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}\right)
\]
besitzt. Auf diese Bemerkung kommen wir später zurück.

Löst man eine homogene Berührungstransformation:
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
nach $x_1 \cdots x_n$, $p_1 \cdots p_n$ auf, so stellen die hervorgehenden Gleichungen:
\[
x_i = \overline{X}_i(x', p'), \quad p_i = \overline{P}_i(x', p') \range{i = 1 \cdots n}
\]
offenbar ebenfalls eine homogene Berührungstransformation dar.

Führt man zuerst die homogene Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-5-Eq-28}{}
\begin{equation}\tag{28}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
aus und sodann irgend eine andere homogene Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-5-Eq-28p}{}
\begin{equation}\tag{28$'$}
x_i'' = \Xi_i(x', p'), \quad p_i'' = \Pi_i(x', p') \range{i = 1 \cdots n}
\end{equation}
so erhält man --- durch Fortschaffung der $x', p'$ --- die neue Transformation:
\hypertarget{lie-tg-II-de-Kap-5-Eq-28pp}{}
\begin{equation}\tag{28$''$}
x_i'' = \Xi_i(X, P), \quad p_i'' = \Pi_i(X, P) \range{i = 1 \cdots n}.
\end{equation}
\textit{Dieselbe ist wieder eine homogene Berührungstransformation.}

In der That, unter den gemachten Voraussetzungen ist:
\begin{gather*}
\sum_1{}^i P_i(x, p) \mathbin{.} dX_i(x, p) \equiv \sum_1^n{}^i p_i dx_i \\
\sum_1^n{}^i \Pi_i(x', p') \mathbin{.} d\Xi_i(x', p') \equiv \sum_1^n{}^i p_i' dx_i' \,.
\Sic{2-K039}\end{gather*}
\Folio{139}{Kapitel 5}{lie-II-contents}{\PrintNumber{139}{139}}Macht man in der zweiten dieser beiden Identitäten die Substitution: $x_i' = X_i$, $p_i' = P_i$, so kommt mit Berücksichtigung der ersten:
\[
\sum_1^n{}^i \Pi_i(X, P) \mathbin{.} d\Xi_i(X, P) \equiv \sum_1^n{}^i p_i dx_i,
\]
also bestimmen die Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-28pp}{(28$''$)} wirklich eine homogene Berührungstransformation.

Aus dem Gesagten erhellt, \textit{dass der Inbegriff aller homogenen Berührungstransformationen in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine unendliche Gruppe bildet und zwar eine Gruppe mit paarweise inversen Transformationen.}

Endlich wollen wir noch den Satz hinzufügen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{17} \textit{Bestimmen die Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-29}{}
\begin{equation}\tag{29}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
\textit{eine homogene Berührungstransformation und die Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-29p}{}
\begin{equation}\tag{29$'$}
x_i' = Y_i(y, q), \quad p_i' = Q_i(y, q) \range{i = 1 \cdots n}
\end{equation}
\textit{eine zweite, so erhält man aus den Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-29pp}{}
\begin{gather}
X_i(x, p) = Y_i(y, q), \quad P_i(x, p) = Q_i(y, q) \tag{29$''$} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{stets eine homogene Berührungstransformation, man mag dieselben nun nach den $y, q$ oder nach den $x, p$ auflösen.}

Der Beweis liegt in den obigen Entwickelungen, kann aber auch leicht direkt geführt werden. Man hat nämlich:
\[
\sum_1^n{}^i P_i dX_i \equiv \sum_1^n{}^i p_i dx_i, \qquad \sum_1^n{}^i Q_i dY_i \equiv \sum_1^n{}^i q_i dy_i,
\]
also wird die Gleichung:
\[
\sum_1^n{}^i q_i dy_i = \sum_1^n{}^i p_i dx_i
\]
vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-29pp}{(29$''$)} zur Identität.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{38}

Von den allgemeinen Berührungstransformationen in $2n + 1$ Veränderlichen: $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ aus sind wir durch zwei auf einander folgende Specialisirungen zu den homogenen Berührungstransformationen in $2n$ Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ gelangt.

Leicht vorauszusehen, aber doch von grosser Wichtigkeit ist es, dass man auch den umgekehrten Weg gehen kann. Wir werden nämlich zeigen, dass es möglich ist, aus den homogenen Berührungstrans-
\Folio{140}{Kapitel 5}{lie-II-contents}{\PrintNumber{140}{140}}formationen in $2n + 2$ Veränderlichen: $y_1 \cdots y_{n+1}$, $q_1 \cdots q_{n+1}$ die allgemeinen Berührungstransformationen in $2n + 1$ Veränderlichen: $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ abzuleiten. Daran knüpfen wir dann noch verschiedene beachtenswerthe Entwickelungen.

Es sei in $y_1 \cdots y_{n+1}$, $q_1 \cdots q_{n+1}$ irgend eine homogene Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-5-Eq-30}{}
\begin{equation}\tag{30}
\left\{
\begin{gathered}
\begin{aligned}
y_\varkappa' &= Y_\varkappa(y_1 \cdots y_{n+1}, \, q_1 \cdots q_{n+1}) \\
q_\varkappa' &= Q_\varkappa(y_1 \cdots y_{n+1}, \, q_1 \cdots q_{n+1})
\end{aligned} \\
\range{\varkappa = 1 \cdots n + 1}
\end{gathered}
\right.
\end{equation}
vorgelegt. Dann besteht, wie wir wissen, die Gleichung:
\hypertarget{lie-tg-II-de-Kap-5-Eq-31}{}
\begin{equation}\tag{31}
q_1' dy_1' + \cdots + q_{n+1}' dy_{n+1}' = q_1 dy_1 + \cdots + q_{n+1} dy_{n+1}
\end{equation}
vermöge \hyperlink{lie-tg-II-de-Kap-5-Eq-30}{(30)} identisch. Ferner sind die $Y$ homogene Functionen nullter Ordnung der $q$ und die $Q$ homogene Functionen erster Ordnung, so dass die $Y$ und die Verhältnisse der $Q$ nur von den Verhältnissen der $q$ abhängen.

Wir setzen nun:
\hypertarget{lie-tg-II-de-Kap-5-Eq-32}{}
\begin{equation}\tag{32}
\left\{
\begin{aligned}
&y_{n+1} = z, \quad y_1 = x_1, \ \cdots \ y_n = x_n \\
&\frac{q_1}{q_{n+1}} = -p_1, \ \cdots \ \frac{q_n}{q_{n+1}} = -p_n
\end{aligned}
\right.
\end{equation}
und dementsprechend:
\hypertarget{lie-tg-II-de-Kap-5-Eq-32p}{}
\begin{equation}\tag{32$'$}
\left\{
\begin{aligned}
&y_{n+1}' = z', \quad y_1' = x_1', \ \cdots \ y_n' = x_n' \\
&\frac{q_1'}{q_{n+1}'} = -p_1', \ \cdots \ \frac{q_n'}{q_{n+1}'} = -p_n',
\end{aligned}
\right.
\end{equation}
ausserdem führen wir noch die Bezeichnungen ein:
\begin{gather*}
Y_{n+1}(y_1 \cdots y_{n+1}, \, q_1 \cdots q_{n+1}) = Z\!\left(y_{n+1}, \, y_1 \cdots y_n, \, \frac{-q_1}{q_{n+1}}, \ \cdots \ \frac{-q_n}{q_{n+1}}\right) \\
Y_i(y_1 \cdots y_{n+1}, \, q_1 \cdots q_{n+1}) = X_i\!\left(y_{n+1}, \, y_1 \cdots y_n, \, \frac{-q_1}{q_{n+1}}, \ \cdots \ \frac{-q_n}{q_{n+1}}\right) \\
\frac{Q_i(y_1 \cdots y_{n+1}, \, q_1 \cdots q_{n+1})}{Q_{n+1}(y_1 \cdots y_{n+1}, \, q_1 \cdots q_{n+1})} = -P_i\!\left(y_{n+1}, \, y_1 \cdots y_n, \, \frac{-q_1}{q_{n+1}}, \ \cdots \ \frac{-q_n}{q_{n+1}}\right) \\
\range{i = 1 \cdots n}.
\end{gather*}
Nach diesen Vorbereitungen erhalten wir $z'$, $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-30}{(30)} folgendermassen als Functionen von $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ ausgedrückt:
\hypertarget{lie-tg-II-de-Kap-5-Eq-33}{}
\begin{equation}\tag{33}
\left\{
\begin{gathered}
\begin{aligned}
z' &= Z(z, \, x_1 \cdots x_n, \, p_1 \cdots p_n) \\
x_i' &= X_i(z, \, x_1 \cdots x_n, \, p_1 \cdots p_n) \\
p_i' &= P_i(z, \, x_1 \cdots x_n, \, p_1 \cdots p_n)
\end{aligned} \\
\range{i = 1 \cdots n}
\end{gathered}
\right.
\end{equation}

\Folio{141}{Kapitel 5}{lie-II-contents}{\PrintNumber{141}{141}}
Es ist von vornherein klar, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-33}{(33)} eine Transformation in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ darstellen, es lässt sich aber auch leicht nachweisen, dass sie eine Berührungstransformation darstellen. Dividiren wir nämlich die Bedingungsgleichung \hyperlink{lie-tg-II-de-Kap-5-Eq-31}{(31)} durch $q'_{n+1}$ oder was dasselbe ist, durch $Q_{n+1}$, so erhält sie mit Benutzung der Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-32}{(32)}, \hyperlink{lie-tg-II-de-Kap-5-Eq-32p}{(32$'$)} die Form:
\[
dz' - p_1' dx_1' - \cdots - p_n' dx_n' = \frac{q_{n+1}}{Q_{n+1}} (dz - p_1 dx_1 - \cdots - p_n dx_n).
\]
Hier hängt der Faktor von: $dz - p_1 dx_1 - \cdots - p_n dx_n$ nur von den Verhältnissen der $q$ ab und ist daher eine Function $\varrho$ von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$. Wir bekommen demnach zwischen den $z', x', p', z, x, p$ die Bedingungsgleichung:
\hypertarget{lie-tg-II-de-Kap-5-Eq-34}{}
\begin{equation}
dz' - p_1' dx_1' - \cdots - p_n' dx_n' = \varrho(z, x, p) \mathbin{.} (dz - p_1 dx_1 - \cdots - p_n dx_n), \tag{34}
\end{equation}
welche natürlich vermöge der Transformationsgleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-33}{(33)} besteht, ebenso wie die Bedingungsgleichung \hyperlink{lie-tg-II-de-Kap-5-Eq-31}{(31)} vermöge der Transformationsgleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-30}{(30)}. Damit ist bewiesen, dass \hyperlink{lie-tg-II-de-Kap-5-Eq-33}{(33)} wirklich eine Berührungstransformation in den $z, x, p$ ist.

Jetzt sei umgekehrt in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ irgend eine Berührungstransformation vorgelegt, also eine Transformation:
\hypertarget{lie-tg-II-de-Kap-5-Eq-35}{}
\begin{gather}
z' = \mathsf{Z}(z, x, p), \quad x_i' = \Xi_i(z, x, p), \quad p_i' = \Pi_i(z, x, p) \tag{35} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
vermöge deren die Gleichung:
\hypertarget{lie-tg-II-de-Kap-5-Eq-36}{}
\begin{equation}
dz' - p_1' dx_1' - \cdots - p_n' dx_n' = \sigma(z, x, p) \mathbin{.} (dz - p_1 dx_1 - \cdots - p_n dx_n) \tag{36}
\end{equation}
besteht. Setzen wir hier:
\hypertarget{lie-tg-II-de-Kap-5-Eq-37}{}
\begin{equation}
\left\{
\begin{gathered}
z = y_{n+1}, \; z' = y'_{n+1}, \; x_i = y_i, \; x'_i = y'_i \\
p_i = \frac{-q_i}{q_{n+1}}, \; p'_i = \frac{-q'_i}{q'_{n+1}}, \; \varrho = \frac{q_{n+1}}{q'_{n+1}}
\end{gathered}
\right. \tag{37}
\Sic{2-K040}\end{equation}
so erhält die Bedingungsgleichung \hyperlink{lie-tg-II-de-Kap-5-Eq-36}{(36)} die Form:
\[
q'_1 dy'_1 + \cdots + q'_{n+1} dy'_{n+1} = q_1 dy_1 + \cdots + q_{n+1} dy_{n+1}
\]
und diese Bedingungsgleichung wird offenbar von dem Gleichungensysteme:
\hypertarget{lie-tg-II-de-Kap-5-Eq-38}{}
\begin{equation}
\left\{
\begin{alignedat}{2}
&y'_{n+1} &&= \mathsf{Z}\left(y_{n+1}, \, y_1 \cdots y_n, \, \frac{-q_1}{q_{n+1}}, \, \cdots \frac{-q_n}{q_{n+1}}\right) \\
&y'_i &&= \Xi_i\left(y_{n+1}, \, y_1 \cdots y_n, \, \frac{-q_1}{q_{n+1}}, \, \cdots \frac{-q_n}{q_{n+1}}\right) \\
&q'_{n+1} &&= \frac{q_{n+1}}{\varrho\left(y_{n+1}, \, y_1 \cdots y_n, \, \frac{-q_1}{q_{n+1}}, \, \cdots \frac{-q_n}{q_{n+1}}\right)} \\
&q'_i &&= \frac{q_{n+1}}{\varrho} \cdot \Pi_i\left(y_{n+1}, \, y_1 \cdots y_n, \, \frac{-q_1}{q_{n+1}}, \, \cdots \frac{-q_n}{q_{n+1}}\right)
\end{alignedat}
\right. \tag{38}
\Sic{2-K041}\end{equation}
\Folio{142}{Kapitel 5}{lie-II-contents}{\PrintNumber{142}{142}}erfüllt, welches somit eine homogene Berührungstransformation darstellt. Dabei ist noch Folgendes klar: Fällt die Transformation \hyperlink{lie-tg-II-de-Kap-5-Eq-35}{(35)} mit \hyperlink{lie-tg-II-de-Kap-5-Eq-33}{(33)} zusammen, ist also identisch:
\[
\mathsf{Z} = Z, \quad \Xi_i = X_i, \quad \Pi_i = P_i, \quad \sigma = \varrho,
\]
so fällt die Transformation \hyperlink{lie-tg-II-de-Kap-5-Eq-38}{(38)} mit der Transformation \hyperlink{lie-tg-II-de-Kap-5-Eq-30}{(30)} zusammen:

Durch die vorstehenden Entwickelungen ist gezeigt, dass man aus jeder homogenen Berührungstransformation in $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ eine ganz bestimmte Berührungstransformation in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ finden kann und umgekehrt. Hieraus geht zunächst hervor, dass sich alle Berührungstransformationen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ sofort angeben lassen, wenn man alle homogenen Berührungstransformationen in $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ kennt und dass das umgekehrte auch gilt. \textit{Zugleich aber ist zwischen diesen beiden Arten von Berührungstransformationen ein eindeutig umkehrbares Entsprechen hergestellt: Jeder Transformation der ersten Art entspricht eine ganz bestimmte Transformation der zweiten Art und umgekehrt}; sucht man zu einer Transformation einer von beiden Arten die entsprechende Transformation der andern Art und zu dieser wieder die entsprechende Transformation der ersten Art, so erhält man stets die ursprüngliche Transformation wieder.

Der eben geschilderte Zusammenhang zwischen den beiden Arten von Berührungstransformationen wird begrifflich klar, wenn man bemerkt, dass nach Belieben entweder $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ oder $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ als Elementcoordinaten im $(n + 1)$-fach ausgedehnten Punktraume aufgefasst werden können und dass jede Berührungstransformation dieses Raumes eine Transformation seiner Elemente ist. Daraus geht nämlich hervor, dass man jede Berührungstransformation des $(n + 1)$-fach ausgedehnten Raumes sowohl in den Veränderlichen $z, x, p$ als auch in den Veränderlichen $y, q$ schreiben kann; thut man aber das, so erhält man genau das oben beschriebene Entsprechen zwischen den Berührungstransformationen in den $z, x, p$ und den homogenen Berührungstransformationen in den $y, q$.

Der Inbegriff aller Berührungstransformationen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bildet nach \mbox{\hyperlink{lie-tg-II-de-S-118}{S.~118}} eine unendliche Gruppe, sind daher $S$ und $T$ zwei beliebige Berührungstransformationen in den $z, x, p$ und führt man zuerst $S$ und nachher $T$ aus, so ist die entstehende Transformation $ST$ eine von derselben Beschaffenheit. Es seien nun $\mathfrak{S}$ und $\mathfrak{T}$ die beiden homogenen Berührungstransformationen in $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$, welche $S$ und $T$ bezüglich entsprechen, dann ist nach \mbox{\hyperlink{lie-tg-II-de-S-138}{S.~138}} f. auch $\mathfrak{ST}$ eine homogene Berührungstransformation und zwar ist $\mathfrak{ST}$ augenscheinlich diejenige, welche der Transformation $ST$ entspricht. \textit{Die unendliche Gruppe aller Berührungstransformationen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ und die unendliche Gruppe aller homogenen Berührungstransformationen in $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ sind demnach durch das oben beschriebene eindeutig umkehrbare Entsprechen ihrer Transformationen \gesperrt{holoedrisch isomorph} auf einander bezogen.}

\Folio{143}{Kapitel 5}{lie-II-contents}{\PrintNumber{143}{143}}
Der hier entwickelte Zusammenhang zwischen den beiden mehrfachgenannten Arten von Berührungstransformationen setzt uns in den Stand, jeden Satz über Berührungstransformationen der einen Art in einen Satz über Berührungstransformationen der andern Art zu verwandeln. Dieses \textit{allgemeine Princip}\EDNote{fn43}{143}{*)}{Das im Texte formulirte allgemeine Princip wurde aufgestellt und verwerthet in den Verhandlungen der Ges. d. W. zu Christiania, März 1873.} wenden wir zunächst auf den folgenden Satz an (s. \mbox{\hyperlink{lie-tg-II-de-S-136}{S.~136}}, \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-14}{Satz~14}}):

Sollen die Functionen: $Y_1 \allowbreak{}\cdots Y_{n+1},\allowbreak{} Q_1 \allowbreak{}\cdots Q_{n+1}$ der Veränderlichen: $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ die Gleichung:
\[
Q_1 dY_1 + \cdots + Q_{n+1} dY_{n+1} = q_1 dy_1 + \cdots + q_{n+1} dy_{n+1}
\]
identisch erfüllen, so ist nothwendig und hinreichend, dass die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-5-Eq-39}{}
\begin{equation}
\left\{
\begin{gathered}
(Q_i Q_\varkappa) = (Q_i Y_\varkappa) = (Y_i Y_\varkappa) = 0 \; {\scriptstyle (i \neq \varkappa)}, \quad (Q_i Y_i) = 1 \\
\sum_1^{n+1}\!{}^\nu q_\nu \frac{\partial Y_i}{\partial q_\nu} = 0, \quad \sum_1^{n+1}\!{}^\nu q_\nu \frac{\partial Q_i}{\partial q_\nu} = Q_i \\
\range{i, \varkappa = 1 \cdots n + 1}
\end{gathered}
\right. \tag{39}
\end{equation}
identisch erfüllt sind.

Um diesen Satz in einen über Berührungstransformationen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ umzusetzen, müssen wir nach dem Früheren an Stelle der $y, q$ die Grössen:
\begin{gather*}
z = y_{n+1}, \quad x_1 = y_1, \cdots x_n = y_n \\
p_1 = -\frac{q_1}{q_{n+1}}, \cdots p_n = -\frac{q_n}{q_{n+1}}
\end{gather*}
als Veränderliche betrachten, müssen die Functionen:
\hypertarget{lie-tg-II-de-Kap-5-Eq-40}{}
\begin{equation}
\left\{
\begin{gathered}
Y_{n+1}(y, q) = Z(z, x, p), \quad Y_i(y, q) = X_i(z, x, p) \\
\frac{-Q_i(y, q)}{Q_{n+1}(y, q)} = P_i(z, x, p), \quad \frac{q_{n+1}}{Q_{n+1}(y, q)} = \varrho(z, x, p)
\end{gathered}
\right. \tag{40}
\end{equation}
bilden und müssen nunmehr aus jeder einzelnen der Relationen \hyperlink{lie-tg-II-de-Kap-5-Eq-39}{(39)} die äquivalente Relation ableiten, welche sie zwischen den Functionen: $Z,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n,\allowbreak{} \varrho$ liefert.

Ehe wir die angedeutete Rechnung durchführen, schicken wir eine Formel voraus, welche uns dabei und auch später noch von Nutzen sein wird:

\textit{Sind $F$ und $\Phi$ Functionen der Grössen:}
\[
y_1 \cdots y_{n+1}, \quad \frac{q_1}{q_{n+1}} \cdots \frac{q_n}{q_{n+1}}
\]
\textit{und setzt man:}
\Folio{144}{Kapitel 5}{lie-II-contents}{\PrintNumber{144}{144}}
\begin{gather*}
y_{n+1} = z, \quad y_1 = x_1, \cdots y_n = x_n \\
\frac{q_1}{q_{n+1}} = -p_1, \cdots \frac{q_n}{q_{n+1}} = -p_n,
\end{gather*}
\textit{so gilt die Formel:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-41}{}
\begin{equation}
(F\Phi)_{yq} = -\frac{1}{q_{n+1}} [F\Phi]_{zxp}. \tag{41}
\end{equation}

Der Beweis ist sehr einfach. Man hat ja:
\begin{gather*}
\frac{\partial F}{\partial y_{n+1}} = \frac{\partial F}{\partial z}, \quad \frac{\partial F}{\partial y_i} = \frac{\partial F}{\partial x_i}, \quad \frac{\partial F}{\partial q_i} = -\frac{1}{q_{n+1}} \frac{\partial F}{\partial p_i} \\
\frac{\partial F}{\partial q_{n+1}} = \sum_1^n\!{}^\nu \frac{q_\nu}{q_{n+1}^2} \frac{\partial F}{\partial p_\nu} = -\frac{1}{q_{n+1}} \sum_1^n\!{}^\nu p_\nu \frac{\partial F}{\partial p_\nu} \\
\range{i = 1 \cdots n}
\end{gather*}
und entsprechendes gilt für $\Phi$. Daraus erhellt das Bestehen der Gleichung \hyperlink{lie-tg-II-de-Kap-5-Eq-41}{(41)} unmittelbar.

Nunmehr gehen wir dazu über, die Relationen abzuleiten, welche sich zwischen $Z,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n,\allowbreak{} \varrho$ aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-39}{(39)} ergeben.

Die Gleichungen:
\[
(Y_i Y_\varkappa)_{yq} = 0 \range{i, \varkappa = 1 \cdots n + 1}
\]
erhalten auf Grund von \hyperlink{lie-tg-II-de-Kap-5-Eq-41}{(41)} die Gestalt:
\hypertarget{lie-tg-II-de-Kap-5-Eq-A}{}
\begin{equation}
[X_i X_\varkappa] = 0, \quad [X_i Z] = 0 \range{i, \varkappa = 1 \cdots n}. \tag{A}
\end{equation}
Ferner ist:
\[
(q_{n+1} F)_{yq} = \frac{\partial F}{\partial y_{n+1}} = \frac{\partial F}{\partial z},
\]
also wird:
\begin{align*}
(Q_{n+1} Y_{n+1})_{yq} &= \left(\frac{q_{n+1}}{\varrho}, \, Z\right)_{yq} \\
&= \frac{1}{\varrho} \frac{\partial Z}{\partial z} + \frac{1}{\varrho^2} [\varrho Z]_{zxp},
\end{align*}
das heisst, die Gleichung: $(Q_{n+1} Y_{n+1}) = 1$ ist äquivalent mit der nachstehenden:
\hypertarget{lie-tg-II-de-Kap-5-Eq-B}{}
\begin{equation}
[\varrho Z] + \varrho \frac{\partial Z}{\partial z} - \varrho^2 = 0. \tag{B}
\end{equation}
Eine ganz ähnliche Rechnung zeigt, dass sich aus den Gleichungen:
\[
(Q_{n+1} Y_i) = 0, \quad (Q_{n+1} Q_i) = 0 \range{i = 1 \cdots n}
\]
die folgenden ergeben:
\hypertarget{lie-tg-II-de-Kap-5-Eq-C}{}
\begin{gather}
[\varrho X_i] + \varrho \frac{\partial X_i}{\partial z} = 0, \quad [\varrho P_i] + \varrho \frac{\partial P_i}{\partial z} = 0.\text{\EDMark{fn44}{*)}} \tag{C} \\
\range{i = 1 \cdots n}. \notag
\end{gather}\PrintNote{fn44}{144\,*)}{Die Formeln \hyperlink{lie-tg-II-de-Kap-5-Eq-B}{(B)} und \hyperlink{lie-tg-II-de-Kap-5-Eq-C}{(C)} des Textes wurden zuerst aufgestellt von Herrn \textit{Darboux}, Bulletin des sciences mathématiques 1882.}
\Folio{145}{Kapitel 5}{lie-II-contents}{\PrintNumber{145}{145}}Weiter haben wir für $i = 1 \cdots n$:
\begin{align*}
(Q_i Y_i) &= -(Q_{n+1} P_i, \, Y_i) = -P_i (Q_{n+1} Y_i) - Q_{n+1} (P_i Y_i) \\
&= \frac{Q_{n+1}}{q_{n+1}} [P_i X_i] = \frac{1}{\varrho} [P_i X_i]
\end{align*}
also, da $(Q_i Y_i)$ den Werth $1$ hat:
\hypertarget{lie-tg-II-de-Kap-5-Eq-D}{}
\begin{equation}
[P_i X_i] = \varrho \range{i = 1 \cdots n}; \tag{D}
\end{equation}
in derselben Weise bekommen wir aus:
\begin{gather*}
(Q_i Y_\varkappa) = 0, \quad (Q_i Y_{n+1}) = 0 \\
\range{i, \varkappa = 1 \cdots n; \; i \neq \varkappa}
\end{gather*}
die Relationen:
\hypertarget{lie-tg-II-de-Kap-5-Eq-E}{}
\begin{gather}
[P_i X_\varkappa] = 0, \quad [P_i Z] = \varrho P_i \tag{E} \\
\range{i, \varkappa = 1 \cdots n; \; i \neq \varkappa} \notag
\end{gather}
und aus:
\[
(Q_i Q_\varkappa) = 0 \range{i, \varkappa = 1 \cdots n}
\]
die Relationen:
\hypertarget{lie-tg-II-de-Kap-5-Eq-F}{}
\begin{equation}
[P_i P_\varkappa] = 0 \range{i, \varkappa = 1 \cdots n}. \tag{F}
\end{equation}
Uebrig bleiben noch die Homogeneitätsbedingungen:
\begin{gather*}
\sum_1^{n+1}\!{}^\nu q_\nu \frac{\partial Y_i}{\partial q_\nu} = 0, \quad \sum_1^{n+1}\!{}^\nu q_\nu \frac{\partial Q_i}{\partial q_\nu} = Q_i \\
\range{i = 1 \cdots n + 1},
\end{gather*}
die aber liefern keine Relationen zwischen den Functionen $Z, X, P, \varrho$.

Aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-39}{(39)} ergeben sich somit zwischen den $Z, X, P, \varrho$ die Relationen \hyperlink{lie-tg-II-de-Kap-5-Eq-A}{(A)} $\cdots$ \hyperlink{lie-tg-II-de-Kap-5-Eq-F}{(F)}, wir können daher den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{18} \textit{Sollen $2n + 2$ Functionen: $Z,\allowbreak{} X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n,\allowbreak{} \varrho$ der $2n + 1$ Veränderlichen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die Gleichung:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-42}{}
\begin{equation}
dZ - P_1 dX_1 - \cdots - P_n dX_n = \varrho (dz - p_1 dx_1 - \cdots - p_n dx_n) \tag{42}
\end{equation}
\textit{identisch befriedigen, so ist nothwendig und hinreichend, dass die Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-5-Eq-43}{}
\begin{equation}
\left\{
\begin{array}{l@{\;\;}c}
\text{(43\,a)} & \displaystyle [P_i P_\varkappa] = [P_i X_\varkappa] = [X_i X_\varkappa] = 0 \; {\scriptstyle (i \neq \varkappa)}, \; [P_i X_i] = \varrho, \\[6pt]
\text{(43\,b)} & \displaystyle [X_i Z] = 0, \; [P_i Z] = \varrho P_i, \; \varrho \neq 0 \\[6pt]
\text{(43\,c)} & \displaystyle [\varrho X_i] + \varrho \frac{\partial X_i}{\partial z} = [\varrho P_i] + \varrho \frac{\partial P_i}{\partial z} = [\varrho Z] + \varrho \frac{\partial Z}{\partial z} - \varrho^2 = 0 \\[8pt]
& \range{i, \varkappa = 1 \cdots n}
\end{array}
\right. \tag{43}
\end{equation}
\textit{identisch erfüllt sind.}

Dieser Satz ist im Grunde blos eine andere Form des auf \mbox{\hyperlink{lie-tg-II-de-S-137}{S.~137}} aufgestellten allgemeinen \mbox{\hyperlink{lie-tg-II-de-Thm-14}{Theorems~14}} über homogene Berührungstransformationen. Von dem früher bewiesenen \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-4}{Satze~4}}, \mbox{\hyperlink{lie-tg-II-de-S-122}{S.~122}} unterscheidet er sich nur dadurch, dass zu den damaligen Gleichungen \hyperlink{lie-tg-II-de-Kap-5-Eq-8}{(8)} die Gleichungen (43\,c) hinzugekommen sind. Der \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-18}{Satz~18}} des Textes sagt
\Folio{146}{Kapitel 6}{lie-II-contents}{\PrintNumber{146}{146}}in gewisser Beziehung etwas mehr aus als der citirte \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-4}{Satz~4}}; er zeigt nämlich, dass auch die Gleichungen (43\,c) eine Folge des Bestehens der Gleichung \hyperlink{lie-tg-II-de-Kap-5-Eq-42}{(42)} sind. Andrerseits sagt der alte \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-4}{Satz~4}} insofern mehr aus, als er zeigt, dass schon die Gleichungen (43\,a) und (43\,b) allein zum Bestehen von \hyperlink{lie-tg-II-de-Kap-5-Eq-42}{(42)} nothwendig und hinreichend sind. Durch Verbindung beider Sätze ergiebt sich, dass die Gleichungen (43\,c) eine Folge der vereinigten Gleichungen (43\,a) und (43\,b) sind.

Setzen wir in den Formeln (43\,c) für $\varrho$ den Werth $\varrho = 1$ ein, so finden wir die Gleichungen:
\[
\frac{\partial X_i}{\partial z} = 0, \quad \frac{\partial P_i}{\partial z} = 0, \quad \frac{\partial Z}{\partial z} = 1,
\]
die uns den folgenden aus der Theorie des \textit{Pfaffschen} Problems bekannten Satz liefern:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{5}{19} \textit{Erfüllen $2n + 1$ Grössen $Z$, $X_1 \cdots X_n$, $P_1 \cdots P_n$ die Identität:}
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = dz - p_1 dx_1 - \cdots - p_n dx_n,
\]
\textit{so besitzen sie die Form:}
\[
Z = z + \Omega(x, p), \quad X_\varkappa = A_\varkappa(x, p), \quad P_\varkappa = B_\varkappa(x, p).
\]

Diesen Satz erhalten wir übrigens auch dadurch, dass wir das allgemeine Princip der Seite 142 f. auf die Note im Text der Seite 138 anwenden.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{6}{Bestimmung aller Berührungstransformationen ohne Integration. Charakteristische Eigenschaften derselben.}{Kapitel 6. Bestimmung aller Berührungstransformationen ohne Integration. Charakteristische Eigenschaften derselben.}

Im Vorangehenden wurden drei verschiedene Arten von Berührungstransformationen betrachtet und bei jeder dieser Arten die auftretenden Functionen durch gewisse Differentialrelationen vollständig charakterisirt, so dass die Bestimmung aller Berührungstransformationen jeder einzelnen von diesen drei Kategorien auf die Integration gewisser Differentialgleichungen zurückgeführt ist. Damit wissen wir aber noch nichts über den Umfang dieser drei Kategorien und über die Allgemeinheit der in ihnen enthaltenen Berührungstransformationen, nur an Beispielen haben wir uns überzeugt, dass jede der drei Kategorien wirklich durch Berührungstransformationen vertreten ist.

Später entwickeln wir allgemeine Methoden, welche zur Integration der erwähnten Differentialgleichungen führen, und gewinnen so eine vollständige Einsicht in die Beschaffenheit der willkürlichen Elemente,
\Folio{147}{Kapitel 6}{lie-II-contents}{\PrintNumber{147}{147}}von denen eine Berührungstransformation abhängt. Vorläufig werden wir zur Bestimmung aller Berührungstransformationen einen andern Weg einschlagen, einen Weg, auf welchem keine Integrationen sondern nur Differentiationen und Eliminationen erforderlich sind. Schon so werden wir einen Ueberblick über den Umfang der drei Kategorien erhalten.

In dem zweiten Theile des Kapitels entwickeln wir eine Reihe von charakteristischen Eigenschaften der Berührungstransformationen eines $(n+1)$-fach ausgedehnten Raumes; insbesondere untersuchen wir, in welcher Weise die Punktmannigfaltigkeiten des betreffenden Raumes von einer Berührungstransformation transformirt werden.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{39}

Zunächst suchen wir alle \textit{homogenen} Berührungstransformationen, also alle Transformationen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-1}{}
\begin{gather}
x_i' = X_i(x_1 \cdots x_n, p_1 \cdots p_n), \quad p_i' = P_i(x_1 \cdots x_n, p_1 \cdots p_n) \tag{1} \\
\range{i = 1 \cdots n} \notag
\end{gather}
vermöge deren die Gleichung:
\hypertarget{lie-tg-II-de-Kap-6-Eq-2}{}
\begin{equation}
p_1 dx_1 + \cdots + p_n dx_n - p_1' dx_1' - \cdots - p_n' dx_n' = 0 \tag{2}
\end{equation}
zur Identität wird.

\textit{Die Gleichung} \hyperlink{lie-tg-II-de-Kap-6-Eq-2}{(2)} \textit{lässt sich auffassen als eine Pfaffsche Gleichung in den $4n$ Veränderlichen $x_i, p_i, x_i', p_i'$.} Legt man diese Auffassung zu Grunde, so kann man sagen: eine Transformation von der Gestalt \hyperlink{lie-tg-II-de-Kap-6-Eq-1}{(1)} ist dann und nur dann eine homogene Berührungstransformation, wenn das $2n$-gliedrige Gleichungensystem \hyperlink{lie-tg-II-de-Kap-6-Eq-1}{(1)} in den $4n$ Veränderlichen $x_i, p_i, x_i', p_i'$ die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-6-Eq-2}{(2)} befriedigt. Demnach findet man alle homogenen Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-6-Eq-1}{(1)}, wenn man in den $4n$ Veränderlichen $x_i, p_i, x_i', p_i'$ alle $2n$-gliedrigen Gleichungensysteme bestimmt, welche die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-6-Eq-2}{(2)} befriedigen und welche sowohl nach $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ als nach $x_1 \cdots x_n$, $p_1 \cdots p_n$ auflösbar sind.

Wir können sehr leicht alle $2n$-gliedrigen Gleichungensysteme hinschreiben, welche die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-6-Eq-2}{(2)} erfüllen; wir sind ja nach \mbox{\hyperlink{lie-tg-II-de-S-83}{S.~83}} f. im Stande, alle $m$-gliedrigen Gleichungensysteme in $x_1 \cdots x_m$, $p_1 \cdots p_m$ anzugeben, welche die Pfaffsche Gleichung:
\[
p_1 dx_1 + \cdots + p_m dx_m = 0
\]
befriedigen; in den betreffenden Formeln haben wir nur $m = 2n$ zu wählen und sodann $x_{n+1} \allowbreak{}\cdots x_{2n}$, $p_{n+1} \allowbreak{}\cdots p_{2n}$ durch bezüglich: $x_1' \cdots x_n'$, $-p_1', \cdots, -p_n'$ zu ersetzen. Auf diese Weise finden wir folgendes:

Wird von dem Gleichungensystem: $p_i = 0,\allowbreak{} \,\allowbreak{} p_i' = 0 \range{i = 1 \allowbreak{}\cdots n}$ \Folio{148}{Kapitel 6}{lie-II-contents}{\PrintNumber{148}{148}}abgesehen, welches im gegenwärtigen Falle überhaupt nicht in Betracht kommt, so ergiebt sich das allgemeinste $2n$-gliedrige Gleichungensystem, welches die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-6-Eq-2}{(2)} erfüllt, dadurch, dass man die $q$ Grössen $\lambda_1 \allowbreak{}\cdots \lambda_q$ aus den $2n + q$ Gleichungen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-3}{}
\begin{equation}
\left\{
\begin{array}{@{}l@{\quad}c@{}}
\text{(3\,a)} & \Omega_1(x_1 \cdots x_n, x_1' \cdots x_n') = 0, \cdots \Omega_q(x_1 \cdots x_n, x_1' \cdots x_n') = 0 \\[6pt]
\text{(3\,b)} & \displaystyle - p_i + \lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i} = 0 \qquad \range{i = 1 \cdots n} \\[10pt]
\text{(3\,c)} & \displaystyle \phantom{-} p_i' + \lambda_1 \frac{\partial \Omega_1}{\partial x_i'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i'} = 0 \qquad \range{i = 1 \cdots n}
\end{array}
\right. \tag{3}
\end{equation}
fortschafft (vgl. \mbox{\hyperlink{lie-tg-II-de-S-83}{S.~83}} f.).

Hier kann $q$ eine jede der Zahlen $1, 2 \cdots n$\Sic{2-K043} sein und $\Omega_1 \allowbreak{}\cdots \Omega_q$ bedeuten beliebige Functionen ihrer Argumente, nur dürfen (vgl. \mbox{\hyperlink{lie-tg-II-de-S-35}{S.~35}}) nicht alle $q$-reihigen Determinanten der Matrix:
\hypertarget{lie-tg-II-de-Kap-6-Eq-M}{}
\begin{equation}
\begin{vmatrix}
\dfrac{\partial \Omega_1}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n} & \dfrac{\partial \Omega_1}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n'} \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial \Omega_n}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_n}{\partial x_n} & \dfrac{\partial \Omega_n}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_n}{\partial x_n'}
\end{vmatrix} \tag{M}
\Sic{2-K044}\end{equation}
vermöge: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ verschwinden. Alsdann ist offenbar das $(2n + q)$-gliedrige Gleichungensystem \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$, $x_1' \cdots x_n'$, $p_1' \cdots p_n'$, $\lambda_1 \allowbreak{}\cdots \lambda_q$ so beschaffen, dass nicht alle $(2n + q)$-reihigen Determinanten der zugehörigen Matrix vermöge \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} verschwinden. Andererseits ist sicher, dass man aus \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} durch Fortschaffung von $\lambda_1 \allowbreak{}\cdots \lambda_q$ wirklich ein $2n$-gliedriges Gleichungensystem erhält.

Unter den $2n$-gliedrigen Gleichungensystemen, welche aus den Gleichungensystemen von der Form \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} durch Wegschaffung der $\lambda$ entstehen, haben wir jetzt noch diejenigen auszuwählen\EDNote{fn45}{148}{*)}{\textit{Pfaff}, \textit{Jacobi} und \textit{Clebsch} haben längst nachgewiesen, dass \textit{Transformationen} zwischen den $x', p'$ und den $x, p$, welche durch Elimination von $\lambda_1 \allowbreak{}\cdots \lambda_q$ zwischen $2n + q$ Gleichungen von der Form \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} hervorgehen, den allgemeinsten Uebergang von einer $2n$-gliedrigen kanonischen Form eines Pfaffschen Ausdrucks zu einer anderen kanonischen Form desselben liefern. Der Zusammenhang dieses Transformationsproblems eines Pfaffschen Ausdrucks mit dem allgemeinen Problem: alle analytischen Transformationen zu finden, ist aber in diesen älteren Arbeiten nicht erörtert. Auf der anderen Seite war die Frage unerledigt geblieben, wann $2n + q$ Gleichungen von der Form \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} nach Elimination der Parameter $\lambda$ eine \textit{Transformation} zwischen den $x', p'$ und den $x, p$ liefern.}, welche
\Folio{149}{Kapitel 6}{lie-II-contents}{\PrintNumber{149}{149}}sowohl nach den $x', p'$ als nach den $x, p$ auflösbar sind. Der Inbegriff aller homogenen Berührungstransformationen in den $x, p$ besteht ja eben aus dem Inbegriff aller Gleichungensysteme von dieser besonderen Beschaffenheit.

Sollen $2n + q$ Gleichungen von der Form \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} nach Fortschaffung der $\lambda$ ein $2n$-gliedriges Gleichungensystem ergeben, welches nach $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ auflösbar ist, so ist nothwendig und hinreichend, dass sie selbst nach $x_1' \cdots x_n'$, $\lambda_1 \allowbreak{}\cdots \lambda_q$, $p_1' \cdots p_n'$ auflösbar sind. Um diese Bedingung bequem ausdrücken zu können, setzen wir:
\[
\lambda_1 \Omega_1 + \cdots + \lambda_q \Omega_q = W,
\]
so dass die Gleichungen (3\,b) und (3\,c) in der Gestalt:
\hypertarget{lie-tg-II-de-Kap-6-Eq-3bp}{}
\begin{align}
- p_i + \frac{\partial W}{\partial x_i} &= 0 \qquad \range{i = 1 \cdots n} \tag{3\,b$'$} \\
  p_i' + \frac{\partial W}{\partial x_i'} &= 0 \qquad \range{i = 1 \cdots n} \tag{3\,c$'$}
\end{align}
erscheinen. Dann kommt die Auflösbarkeit von \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} nach den $x', \lambda, p'$ darauf hinaus, dass die Functionaldeterminante von:
\[
\Omega_1 \cdots \Omega_q, \quad - p_1 + \frac{\partial W}{\partial x_1}, \cdots - p_n + \frac{\partial W}{\partial x_n}, \quad p_1' + \frac{\partial W}{\partial x_1'}, \cdots p_n' + \frac{\partial W}{\partial x_n'}
\]
genommen nach $x_1' \cdots x_n'$, $\lambda_1 \allowbreak{}\cdots \lambda_q$, $p_1' \cdots p_n'$ nicht vermöge \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} verschwindet. Aber diese $(2n + q)$-reihige Functionaldeterminante reducirt sich ohne Weiteres auf die $(n + q)$-reihige Functionaldeterminante von:
\[
\Omega_1 \cdots \Omega_q, \quad - p_1 + \frac{\partial W}{\partial x_1}, \cdots, - p_n + \frac{\partial W}{\partial x_n}
\]
genommen nach $x_1' \cdots x_n'$, $\lambda_1 \allowbreak{}\cdots \lambda_q$; sie hat daher die Form:
\hypertarget{lie-tg-II-de-Kap-6-Eq-4}{}
\begin{equation}
\Delta = \begin{vmatrix}
\dfrac{\partial \Omega_1}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n'} & 0 & \cdot & \cdot & \cdot & 0 \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial \Omega_q}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n'} & 0 & \cdot & \cdot & \cdot & 0 \\[8pt]
\dfrac{\partial^2 W}{\partial x_1 \partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial^2 W}{\partial x_1 \partial x_n'} & \dfrac{\partial \Omega_1}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_1} \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial^2 W}{\partial x_n \partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial^2 W}{\partial x_n \partial x_n'} & \dfrac{\partial \Omega_1}{\partial x_n} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n}
\end{vmatrix} \tag{4}
\end{equation}
Die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} sind also dann und nur dann nach den $x', \lambda, p'$ auflösbar, wenn $\Delta$ nicht vermöge \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} verschwindet. Nun aber ist $\Delta$ von $p_1 \cdots p_n$, $p_1' \cdots p_n'$ frei; es kann mithin vermöge \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} nur dann
\Folio{150}{Kapitel 6}{lie-II-contents}{\PrintNumber{150}{150}}verschwinden, wenn es schon vermöge (3\,a) für alle Werthsysteme $\lambda_1 \allowbreak{}\cdots \lambda_q$ verschwindet. Folglich ergiebt sich:

Gleichungen von der Form \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} liefern bei Fortschaffung der $\lambda$ dann und nur dann ein $2n$-gliedriges nach $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ auflösbares Gleichungensystem, wenn $\Delta$ nicht vermöge: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ verschwindet.

Die Determinante $\Delta$ ändert sich nicht, wenn man $x_1 \cdots x_n$, $p_1 \cdots p_n$ mit bezüglich: $x_1' \cdots x_n'$, $- p_1',\allowbreak{} \cdots - p_n'$ vertauscht; also sieht man unmittelbar, dass das aus \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} durch Fortschaffung der $\lambda$ entstehende Gleichungensystem ebenfalls dann und nur dann nach $x_1 \cdots x_n$, $p_1 \cdots p_n$ auflösbar ist, wenn $\Delta$ nicht vermöge \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} verschwindet.

Wenn alle $q$-reihigen Determinanten der Matrix \hyperlink{lie-tg-II-de-Kap-6-Eq-M}{(M)} vermöge: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ verschwänden, so würde $\Delta$ offenbar dasselbe thun. Man sieht sogar, dass $\Delta$ vermöge: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ verschwinden würde, wenn alle $q$-reihigen Determinanten einer der beiden Matricen:
\[
\begin{vmatrix}
\dfrac{\partial \Omega_1}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n'} \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial \Omega_q}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n'}
\end{vmatrix}
\quad
\begin{vmatrix}
\dfrac{\partial \Omega_1}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n} \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial \Omega_q}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n}
\end{vmatrix}
\Sic{2-K045}\]
vermöge (3\,a) gleich Null würden. Die Forderung, dass $\Delta$ nicht vermöge (3\,a) verschwinden soll, hat demnach nicht blos zur Folge, dass die $q$-reihigen Determinanten von \hyperlink{lie-tg-II-de-Kap-6-Eq-M}{(M)} nicht sämmtlich vermöge (3\,a) verschwinden dürfen; sie verlangt sogar, \textit{dass die Gleichungen: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ sowohl nach $q$ von den $x'$ als nach $q$ von den $x$ auflösbar sind.}

Nunmehr können wir das Theorem aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{15} \gesperrt{\textit{Sind die Functionen: $\Omega_1 \allowbreak{}\cdots \Omega_q$ der Veränderlichen $x_1 \cdots x_n$, $x_1' \cdots x_n'$ so beschaffen, dass die Determinante:}}
\begin{equation}
\Delta = \begin{vmatrix}
\dfrac{\partial \Omega_1}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n'} & 0 & \cdot & \cdot & \cdot & 0 \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial \Omega_q}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n'} & 0 & \cdot & \cdot & \cdot & 0 \\[8pt]
\dfrac{\partial^2 W}{\partial x_1 \partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial^2 W}{\partial x_1 \partial x_n'} & \dfrac{\partial \Omega_1}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_1} \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial^2 W}{\partial x_n \partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial^2 W}{\partial x_n \partial x_n'} & \dfrac{\partial \Omega_1}{\partial x_n} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n}
\end{vmatrix} \tag{4}
\end{equation}
\Folio{151}{Kapitel 6}{lie-II-contents}{\PrintNumber{151}{151}}\gesperrt{\textit{in welcher $W = \lambda_1 \Omega_1 + \cdots + \lambda_q \Omega_q$ ist, nicht vermöge: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ für alle Werthe der $\lambda$ verschwindet, so ergeben die Gleichungen:}}
\hypertarget{lie-tg-II-de-Kap-6-Eq-3p}{}
\begin{equation}\tag{$3'$}
\left\{\begin{gathered}
\Omega_1(x_1 \cdots x_n,\; x_1' \cdots x_n') = 0,\; \cdots\; \Omega_q(x_1 \cdots x_n,\; x_1' \cdots x_n') = 0 \\
- p_i + \frac{\partial W}{\partial x_i} = 0,\; p_i' + \frac{\partial W}{\partial x_i'} = 0
\end{gathered}\right.
\range{i = 1 \cdots n}
\end{equation}
\gesperrt{\textit{bei Fortschaffung der $\lambda$ ein $2n$-gliedriges Gleichungensystem, welches sowohl nach $x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n'$ als nach $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ auflösbar ist und welches eine homogene Berührungstransformation bestimmt. Wählt man $\Omega_1 \allowbreak{}\cdots \Omega_q$ in allgemeinster Weise so, dass $\Delta$ nicht vermöge: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ verschwindet, und ertheilt man der ganzen Zahl $q$ der Reihe nach die Werthe $1, 2 \cdots n$, so erhält man alle homogenen Berührungstransformationen in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$. Dabei ist das Gleichungensystem: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ immer sowohl nach $q$ von den $x'$ als nach $q$ von den $x$ auflösbar.}}\EDNote{fn46}{151}{*)}{Lie, Math. Ann. Bd. V, VIII und XI, S. 547; Archiv for Math., Bd. I, Christiania 1876.}

Erwähnen wollen wir noch, dass $\Delta$ eine ganze homogene Function $(n - q)$-ten Grades von $\lambda_1 \allowbreak{}\cdots \lambda_q$ wird und dass man die Forderung: $\Delta$ soll nicht vermöge: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ für alle Werthe der $\lambda$ verschwinden, auch so ausdrücken kann: es sollen nicht alle Coefficienten dieser ganzen homogenen Function der $\lambda$ vermöge: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ verschwinden.

Denkt man sich die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} nach $x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n',\allowbreak{} \lambda_1 \allowbreak{}\cdots \lambda_q$ aufgelöst, so werden die $x'$ homogene Functionen nullter Ordnung von den $p$ und die $p'$ homogene Functionen erster Ordnung, wie es bei einer homogenen Berührungstransformation sein muss.

Will man nämlich $x_1' \cdots x_n'$ durch die $x, p$ ausdrücken, so wird man zunächst die $\lambda$ aus den Gleichungen (3\,b) fortschaffen, was man in der Weise ausführen kann, dass man die $n - 1$ Gleichungen:
\[
\frac{p_\varkappa}{p_n} = \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_\varkappa} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_\varkappa}}{\lambda_1 \frac{\partial \Omega_1}{\partial x_n} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_n}}
\range{\varkappa = 1 \cdots n - 1}
\]
bildet und dann aus diesen die Verhältnisse der $\lambda$ wegschafft. Man erhält auf diese Weise $n - q$ Gleichungen zwischen $x_1' \allowbreak{}\cdots x_n',\allowbreak{} x_1 \allowbreak{}\cdots x_n$,
\Folio{152}{Kapitel 6}{lie-II-contents}{\PrintNumber{152}{152}}$p_1 \cdots p_n$, in denen nur die Verhältnisse der $p$ auftreten; nimmt man daher noch die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3a)} hinzu, so bekommt man $x_1' \cdots x_n'$ dargestellt als Functionen von:
\[
x_1 \cdots x_n,\; \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}.
\]
Setzt man die gefundenen Werthe von $x_1' \cdots x_n'$ in \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3b)} ein und löst die entstehenden Gleichungen nach $\lambda_1 \allowbreak{}\cdots \lambda_q$ auf, so werden $\lambda_1 \allowbreak{}\cdots \lambda_q$ solche Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche in den $p$ homogen von erster Ordnung sind. Die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3c)} endlich zeigen, dass die $p'$ ebensolche Functionen der $x$ und $p$ werden wie die $\lambda$.

Ist das Gleichungensystem: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ so beschaffen, dass die Determinante $\Delta$ vermöge desselben verschwindet, so ist das Gleichungensystem, welches aus \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} durch Elimination der $\lambda$ entsteht, weder nach den $x', p'$, noch nach den $x, p$ auflösbar, es werden sich daher aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} gewisse Relationen zwischen den $x, p$ allein ableiten lassen und ebenso gewisse Relationen zwischen den $x', p'$ allein.

Sollen sich aus \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)} oder, was auf dasselbe hinauskommt, aus (3\,a) (3\,b) gerade $m$ unabhängige Relationen zwischen den $x, p$ allein herleiten lassen, so ist nothwendig und hinreichend, dass mit der Determinante $\Delta$ zugleich alle ihre Unterdeterminanten $(n + q - 1)$-ten, $\cdots (n + q - m + 1)$-ten Grades vermöge $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ verschwinden, ohne dass auch alle Unterdeterminanten $(n + q - m)$-ten Grades dies thun. Ist aber diese Bedingung erfüllt, so lassen sich offenbar aus den Gleichungen (3\,a) (3\,c) ebenfalls gerade $m$ unabhängige Relationen zwischen den $x', p'$ allein ableiten und genau ebenso viele Relationen dieser Art folgen aus dem ganzen Gleichungensystem \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3)}.

Man beachte überdies, dass alle etwa auftretenden Relationen zwischen den $x, p$ allein in den $p$ homogen sind und dass von den etwaigen Relationen zwischen den $x', p'$ allein dasselbe in Bezug auf die $p'$ gilt.

In der That, um eine Relation zwischen den $x, p$ allein zu finden, muss man jedenfalls aus \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3a)} \hyperlink{lie-tg-II-de-Kap-6-Eq-3}{(3b)} die $\lambda$ eliminiren und das kann man wie vorhin in der Weise ausführen, dass man zuerst die Gleichungen:
\[
\frac{p_i}{p_n} = \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i}}{\lambda_1 \frac{\partial \Omega_1}{\partial x_n} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_n}}
\range{i = 1, 2 \cdots n - 1}
\]
\Folio{153}{Kapitel 6}{lie-II-contents}{\PrintNumber{153}{153}}bildet und dann aus diesen die Quotienten der $\lambda$ fortschafft. Alle Relationen, die man auf diese Weise erhält, sind homogen in den $p$.

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{6}{1} \textit{Ergeben die $2n + q$ unabhängigen Gleichungen:}
\begin{equation}\tag{3}
\left\{\begin{aligned}
&\Omega_1(x_1 \cdots x_n,\; x_1' \cdots x_n') = 0,\; \cdots\; \Omega_q = 0 \\
&- p_i + \lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i} = 0 \\
&\phantom{-{}} p_i' + \lambda_1 \frac{\partial \Omega_1}{\partial x_i'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i'} = 0
\end{aligned}\right.
\range{i = 1 \cdots n}
\end{equation}
\textit{gerade $m \geqq 0$ unabhängige von $\lambda_1 \allowbreak{}\cdots \lambda_q$ freie Relationen zwischen den $x, p$ allein, so ergeben sie auch gerade $m$ unabhängige von den $\lambda$ freie Relationen zwischen den $x', p'$ allein. Alle derartigen Relationen zwischen den $x, p$ sind in den $p$, diejenigen zwischen den $x', p'$ sind in den $p'$ homogen.}\EDNote{fn47}{153}{*)}{Archiv for Math. Bd. I, Christiania 1876; Math. Ann. Bd. XI. An der letzten Stelle finden sich weitergehende Untersuchungen über die im Texte betrachteten \textit{unvollständigen} Berührungstransformationen.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{40}

Wir wenden uns zur Bestimmung der allgemeinen Berührungstransformationen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, also derjenigen Transformationen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-5}{}
\begin{equation}\tag{5}
z' = Z(z, x, p),\; x_i' = X_i(z, x, p),\; p_i' = P_i(z, x, p)
\range{i = 1 \cdots n},
\end{equation}
welche eine Gleichung von der Form:
\[
dz' - p_1' dx_1' - \cdots - p_n' dx_n' = \varrho(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
identisch befriedigen.

Um diese Aufgabe zu lösen, setzen wir wie in \mbox{\hyperlink{lie-tg-II-de-Kap-5}{Kap.~5}}:
\hypertarget{lie-tg-II-de-Kap-6-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{aligned}
&z = y_{n+1},\; z' = y_{n+1}',\; x_i = y_i,\; x_i' = y_i' \\
&\varrho = \frac{q_{n+1}}{q_{n+1}'},\; p_i = \frac{- q_i}{q_{n+1}},\; p_i' = \frac{- q_i'}{q_{n+1}'}
\end{aligned}\right.
\range{i = 1 \cdots n},
\end{equation}
so dass Gleichung \hyperlink{lie-tg-II-de-Kap-6-Eq-5}{(5)}\Sic{2-K046} die Form:
\[
q_1' dy_1' + \cdots + q_{n+1}' dy_{n+1}' = q_1 dy_1 + \cdots + q_{n+1} dy_{n+1}
\]
erhält. Dann stellen, wie wir wissen, die Gleichungen:
\Folio{154}{Kapitel 6}{lie-II-contents}{\PrintNumber{154}{154}}
\hypertarget{lie-tg-II-de-Kap-6-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{aligned}
y_{n+1}' &= Z\left(y_{n+1},\; y_1 \cdots y_n,\; \frac{- q_1}{q_{n+1}},\; \cdots \frac{- q_n}{q_{n+1}}\right) \\
y_i' &= X_i\left(y_{n+1},\; y_1 \cdots y_n,\; \frac{- q_1}{q_{n+1}},\; \cdots \frac{- q_n}{q_{n+1}}\right) \\
q_{n+1}' &= q_{n+1} \cdot \varrho\left(y_{n+1},\; y_1 \cdots y_n,\; \frac{- q_1}{q_{n+1}},\; \cdots \frac{- q_n}{q_{n+1}}\right) \\
q_i' &= - q_{n+1} \cdot \varrho\left(y_{n+1} \cdots \frac{- q_n}{q_{n+1}}\right) P_i\left(y_{n+1} \cdots \frac{- q_n}{q_{n+1}}\right)
\end{aligned}\right.
\range{i = 1 \cdots n}
\Sic{2-K047}\end{equation}
eine homogene Berührungstransformation in den Veränderlichen $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ dar. Dagegen liefert auf der andern Seite jede homogene Berührungstransformation in den $y, q$ eine Berührungstransformation in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, sobald man aus ihren Gleichungen die Veränderlichen $y', q', y, q$ mit Hülfe von \hyperlink{lie-tg-II-de-Kap-6-Eq-6}{(6)} wegschafft und sodann die erhaltenen Gleichungen nach $z',\allowbreak{} x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n'$ auflöst.

Die allgemeinste homogene Berührungstransformation in $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ wird nach \mbox{\hyperlink{lie-tg-II-de-Thm-15}{Theorem~15}} (\mbox{\hyperlink{lie-tg-II-de-S-150}{S.~150}}) aus den Gleichungen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-8}{}
\begin{equation}\tag{8}
\left\{\begin{gathered}
\Omega_1(y_{n+1},\; y_1 \cdots y_n,\; y_{n+1}',\; y_1' \cdots y_n') = 0,\; \cdots\; \Omega_q = 0 \\
\begin{aligned}
q_i &= \lambda_1 \frac{\partial \Omega_1}{\partial y_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial y_i} \\
- q_i' &= \lambda_1 \frac{\partial \Omega_1}{\partial y_i'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial y_i'}
\end{aligned}
\end{gathered}\right.
\range{i = 1 \cdots n + 1}
\end{equation}
erhalten, wenn man die $\lambda$ eliminirt. Dabei kann $q$ eine jede der Zahlen $1, 2 \cdots n + 1$ sein und die Functionen $\Omega_1 \allowbreak{}\cdots \Omega_q$ sind in allgemeinster Weise so zu wählen, dass die durch Elimination der $\lambda$ erhaltenen Gleichungen nach $y_1' \allowbreak{}\cdots y_{n+1}',\allowbreak{} q_1' \allowbreak{}\cdots q_{n+1}'$ auflösbar sind, die Auflösbarkeit nach den $y, q$ ist dann von selbst vorhanden. Wollen wir daher die allgemeinste Berührungstransformation in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ finden, so haben wir nur mit Hülfe von \hyperlink{lie-tg-II-de-Kap-6-Eq-6}{(6)} die Grössen $y, q, y', q'$ aus \hyperlink{lie-tg-II-de-Kap-6-Eq-8}{(8)} fortzuschaffen, was giebt:
\hypertarget{lie-tg-II-de-Kap-6-Eq-9}{}
\begin{equation}\tag{9}
\left\{\begin{gathered}
\Omega_1(z,\; x_1 \cdots x_n,\; z',\; x_1' \cdots x_n') = 0,\; \cdots\; \Omega_q = 0 \\
\begin{aligned}
p_i &= - \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i}}{\lambda_1 \frac{\partial \Omega_1}{\partial z} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial z}} \\
p_i' &= - \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_i'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i'}}{\lambda_1 \frac{\partial \Omega_1}{\partial z'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial z'}}
\end{aligned}
\end{gathered}\right.
\range{i = 1 \cdots n}
\end{equation}
\Folio{155}{Kapitel 6}{lie-II-contents}{\PrintNumber{155}{155}}und müssen nun das Gleichungensystem: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ in allgemeinster Weise so wählen, dass die aus \hyperlink{lie-tg-II-de-Kap-6-Eq-9}{(9)} durch Elimination der $\lambda$ entstehenden Gleichungen nach $z',\allowbreak{} x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n'$ auflösbar sind; dieselben sind dann von selbst auch nach den $z, x, p$ auflösbar.

Somit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{6}{2} \textit{Die allgemeinste Berührungstransformation in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ wird erhalten, wenn man $\lambda_1 \allowbreak{}\cdots \lambda_q$ aus den Gleichungen:}
\begin{equation}\tag{9}
\left\{\begin{gathered}
\Omega_1(z,\; x_1 \cdots x_n,\; z',\; x_1' \cdots x_n') = 0,\; \cdots\; \Omega_q = 0 \\
\begin{aligned}
p_i &= - \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i}}{\lambda_1 \frac{\partial \Omega_1}{\partial z} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial z}} \\
p_i' &= - \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_i'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i'}}{\lambda_1 \frac{\partial \Omega_1}{\partial z'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial z'}}
\end{aligned}
\end{gathered}\right.
\range{i = 1 \cdots n}
\end{equation}
\textit{eliminirt. Hier kann $q$ eine jede der Zahlen $1, 2 \cdots n + 1$ sein; das $q$-gliedrige Gleichungensystem: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ ist nur der Beschränkung unterworfen, dass die aus} \hyperlink{lie-tg-II-de-Kap-6-Eq-9}{(9)} \textit{durch Elimination der $\lambda$ entstehenden Gleichungen nach $z',\allowbreak{} x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n'$ auflösbar sind; die Auflösbarkeit nach $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ ist dann von selbst vorhanden.}

Ausserdem erhalten wir noch aus dem \mbox{\hyperlink{lie-tg-II-de-Kap-6-Satz-1}{Satze~1}} \mbox{\hyperlink{lie-tg-II-de-S-153}{S.~153}} den folgenden

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{6}{3} \textit{Liefern die Gleichungen} \hyperlink{lie-tg-II-de-Kap-6-Eq-9}{(9)} \textit{gerade $m \geqq 0$ unabhängige von den $\lambda$ freie Relationen zwischen $z',\allowbreak{} x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n'$ allein, so liefern sie auch gerade $m$ unabhängige Relationen zwischen den $z, x, p$ allein.}

Durch Specialisirung des \mbox{\hyperlink{lie-tg-II-de-Kap-6-Satz-2}{Satzes~2}} finden wir endlich alle Berührungstransformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-6-Eq-10}{}
\begin{equation}\tag{10}
z' = Az + \Omega(x, p),\; x_i' = X_i(x, p),\; p_i' = P_i(x, p)
\range{i = 1 \cdots n}.
\end{equation}
Denken wir uns nämlich die aus \hyperlink{lie-tg-II-de-Kap-6-Eq-10}{(10)} folgenden Relationen zwischen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} z',\allowbreak{} x_1' \allowbreak{}\cdots x_n'$ aufgestellt, was durch Elimination von $p_1 \cdots p_n$ aus den $n + 1$ ersten Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-10}{(10)} geschehen würde, so erkennen wir sofort, dass diese Relationen $z$ und $z'$ nur in der Verbindung $z' - Az$ enthalten, dass sie also auf die Form gebracht werden können:
\hypertarget{lie-tg-II-de-Kap-6-Eq-11}{}
\begin{equation}\tag{11}
\left\{\begin{aligned}
&z' - Az - V(x_1 \cdots x_n,\; x_1' \cdots x_n') = 0, \\
&U_1(x, x') = 0,\; \cdots\; U_{q-1}(x, x') = 0.
\end{aligned}\right.
\end{equation}

\Folio{156}{Kapitel 6}{lie-II-contents}{\PrintNumber{156}{156}}
Soll daher das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-6-Eq-9}{(9)} eine Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-6-Eq-10}{(10)} liefern, so müssen die Gleichungen $\Omega_1 = 0$, $\Omega_q = 0$\Sic{2-K048}
die Form \hyperlink{lie-tg-II-de-Kap-6-Eq-11}{(11)} erhalten können. Ersetzt man umgekehrt in \hyperlink{lie-tg-II-de-Kap-6-Eq-9}{(9)} die Gleichungen $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ durch \hyperlink{lie-tg-II-de-Kap-6-Eq-11}{(11)}, so erhält man offenbar eine Berührungstransformation von der Gestalt \hyperlink{lie-tg-II-de-Kap-6-Eq-10}{(10)}. Also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{16} \gesperrt{\textit{Die allgemeinste Berührungstransformation in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, bei welcher die Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ unter einander transformirt werden, entsteht, wenn man $\lambda,\allowbreak{} \lambda_1 \allowbreak{}\cdots \lambda_q$ aus den $2n + q + 1$ unabhängigen Gleichungen:}}
\hypertarget{lie-tg-II-de-Kap-6-Eq-12}{}
\begin{gather}
\tag{12}
\left\{
\begin{gathered}
z' - Az - W(x_1 \cdots x_n, x_1' \cdots x_n') = 0,\ \Omega_1(x, x') = 0, \cdots \Omega_q(x, x') = 0 \\
\begin{aligned}
p_i &= \frac{-\lambda \frac{\partial W}{\partial x_i} + \lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i}}{\lambda A} \\
p_i' &= \frac{\lambda \frac{\partial W}{\partial x_i'} - \lambda_1 \frac{\partial \Omega_1}{\partial x_i'} - \cdots - \lambda_q \frac{\partial \Omega_q}{\partial x_i'}}{\lambda}
\end{aligned}
\end{gathered}
\right. \\
\notag
\range{i = 1 \cdots n}
\end{gather}
\gesperrt{\textit{wegschafft. Hier bedeutet $A$ eine beliebige von Null verschiedene Constante, $q$ kann eine jede der Zahlen $0, 1, 2 \cdots n$ sein, endlich sind $W,\allowbreak{} \Omega_1 \allowbreak{}\cdots \Omega_q$ beliebige Functionen ihrer Argumente und nur der einen Beschränkung unterworfen, dass die Gleichungen, welche aus}} \hyperlink{lie-tg-II-de-Kap-6-Eq-12}{(12)} \textit{durch Elimination der $\lambda$ entstehen, nach den $z', x', p'$ auflösbar sein müssen, die Auflösbarkeit nach den $z, x, p$ folgt daraus von selbst.}\EDNote{fn48}{156}{*)}{Lie, Zur analytischen Theorie der Berührungstransformationen, Verhandlungen der Ges. d. W. zu Christiania, Juni 1873; Math. Ann., Bd. VIII.}

Setzt man in den Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-12}{(12)} die Constante $A = 1$ und die Function $W = 0$ und lässt man sodann die Gleichung: $z' - z = 0$ weg, so kommt man, wie es auch sein muss, wieder auf die Formeln des \mbox{\hyperlink{lie-tg-II-de-Thm-15}{Theorems~15}} \mbox{\hyperlink{lie-tg-II-de-S-150}{S.~150}} für die allgemeinste homogene Berührungstransformation in $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{41}

Es sei in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ irgend ein Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ vorgelegt, welches die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt. Führen wir nun auf dieses Gleichungensystem irgend eine Berührungstransformation:
\begin{gather*}
z' = Z(z, x_1 \cdots x_n, p_1 \cdots p_n),\ x_i' = X_i,\ p_i' = P_i \\
\range{i = 1 \cdots n}
\end{gather*}
\Folio{157}{Kapitel 6}{lie-II-contents}{\PrintNumber{157}{157}}aus, so erhalten wir in $z',\allowbreak{} x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n'$ ein neues Gleichungensystem: $\Phi_1' = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m' = 0$, welches nach \mbox{\hyperlink{lie-tg-II-de-S-41}{S.~41}} diejenige Pfaffsche Gleichung befriedigt, in welche $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ bei der Transformation übergeht; nun verwandelt sich aber unter der gemachten Voraussetzung die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
in: $dz' - p_1 dx_1' - \cdots - p_n' dx_n' = 0$\Sic{2-K049};
also sehen wir:

\textit{Bei einer Berührungstransformation in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ geht jedes Gleichungensystem, welches die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt, in ein Gleichungensystem von derselben Beschaffenheit über.}

Um nachweisen zu können, dass auch das Umgekehrte gilt, schicken wir zunächst einen Hilfssatz voraus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{6}{4} \textit{Die Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ ist die einzige Pfaffsche Gleichung, welche von allen Gleichungensystemen von der Form:}
\hypertarget{lie-tg-II-de-Kap-6-Eq-13}{}
\begin{equation}
\tag{13}
z - F(x_1 \cdots x_n) = 0,\ p_1 - \frac{\partial F}{\partial x_1} = 0,\ \cdots p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
\textit{befriedigt wird.}

Der Beweis dieses Satzes ist sehr einfach. Es sei:
\hypertarget{lie-tg-II-de-Kap-6-Eq-14}{}
\begin{equation}
\tag{14}
A(z, x, p)dz + \sum_1^n{}^i B_i(z, x, p)dx_i + \sum_1^n{}^i C_i(z, x, p)dp_i = 0
\end{equation}
irgend eine Pfaffsche Gleichung, welche von allen Gleichungensystemen von der Form \hyperlink{lie-tg-II-de-Kap-6-Eq-13}{(13)} erfüllt wird. Dann muss die Gleichung:
\[
\sum_1^n{}^i \left( A \frac{\partial F}{\partial x_i} + B_i + \sum_1^n{}^\nu C_\nu \frac{\partial^2 F}{\partial x_\nu \partial x_i} \right) dx_i = 0
\]
bei der Substitution:
\[
z = F,\ p_1 = \frac{\partial F}{\partial x_1},\ \cdots p_n = \frac{\partial F}{\partial x_n}
\]
zu einer Identität werden, welche Function von $x_1 \cdots x_n$ auch $F$ sein mag. Folglich müssen die $n$ Gleichungen:
\[
Ap_i + B_i + \sum_1^n{}^\nu C_\nu \frac{\partial^2 F}{\partial x_\nu \partial x_i} = 0 \range{i = 1 \cdots n}
\]
für alle Zahlenwerthe der Grössen:
\[
z,\ x_1 \cdots x_n,\ p_1 \cdots p_n,\ \frac{\partial^2 F}{\partial x_\nu \partial x_i} \range{\nu, i = 1 \cdots n}
\]
identisch erfüllt sein, das aber tritt nur ein, wenn
\[
C_i \equiv 0,\ B_i \equiv - Ap_i \range{i = 1 \cdots n}
\]
\Folio{158}{Kapitel 6}{lie-II-contents}{\PrintNumber{158}{158}}ist, das heisst, wenn die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-6-Eq-14}{(14)} die Form:
\[
A(dz - p_1 dx_1 - \cdots - p_n dx_n) = 0
\]
besitzt. Damit ist der Satz bewiesen.

Nunmehr denken wir uns irgend eine Transformation:
\hypertarget{lie-tg-II-de-Kap-6-Eq-15}{}
\begin{gather}
\tag{15}
z' = Z(z, x, p),\ x_i' = \Xi_i(z, x, p),\ p_i' = \Pi_i(z, x, p) \\
\notag
\range{i = 1 \cdots n}
\end{gather}
vorgelegt, welche jedes Gleichungensystem, das die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt, in ein ebensolches überführt. Wir werden zeigen, dass diese Transformation eine Berührungstransformation ist.

Wir führen die Transformation \hyperlink{lie-tg-II-de-Kap-6-Eq-15}{(15)} auf ein beliebiges Gleichungensystem von der Form:
\begin{equation}
\tag{13}
z - F(x_1 \cdots x_n) = 0,\ p_1 - \frac{\partial F}{\partial x_1} = 0,\ \cdots p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
aus. Da \hyperlink{lie-tg-II-de-Kap-6-Eq-13}{(13)} die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt, müssen wir auf diese Weise stets ein Gleichungensystem: $\Psi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Psi_{n+1} = 0$ in den $z', x', p'$ erhalten, welches die Pfaffsche Gleichung: $dz' - p_1' dx_1' - \cdots - p_n' dx_n' = 0$ befriedigt. Führen wir daher in: $dz' - p_1' dx_1' - \cdots - p_n' dx_n' = 0$ vermöge \hyperlink{lie-tg-II-de-Kap-6-Eq-15}{(15)} die ursprünglichen Veränderlichen $z, x, p$ wieder ein, so muss sich eine Pfaffsche Gleichung:
\begin{align*}
& dz' - p_1' dx_1' - \cdots - p_n' dx_n' = \\
={} & A(z, x, p)\,dz + \sum_1^n{}^i B_i(z, x, p)dx_i + \sum_1^n{}^i C_i(z, x, p)dp_i = 0
\end{align*}
ergeben, die von \textit{allen} Gleichungensystemen von der Form \hyperlink{lie-tg-II-de-Kap-6-Eq-13}{(13)} erfüllt wird. Das ist nach dem Obigen nur der Fall, wenn $C_i \equiv 0$ und $B_i \equiv - Ap_i$ ist, folglich besteht vermöge der Transformationsgleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-15}{(15)} eine Relation von der Form:
\[
dz' - p_1' dx_1' - \cdots - p_n' dx_n' = A(z, x, p)(dz - p_1 dx_1 - \cdots - p_n dx_n),
\]
das heisst \hyperlink{lie-tg-II-de-Kap-6-Eq-15}{(15)} ist wirklich eine Berührungstransformation.

Verbinden wir dieses Ergebniss mit dem oben abgeleiteten, so können wir sagen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{17} \gesperrt{\textit{Die Berührungstransformationen in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ lassen sich auch definiren als diejenigen Transformationen in den $z, x, p$, welche jedes $(n + 1)$-gliedrige Gleichungensystem, das die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt, in ein Gleichungensystem von derselben Beschaffenheit überführen.}}\EDNote{fn49}{158}{*)}{Vgl. Lie, Math. Ann. Bd. V und VIII.}

\par\Needspace{5\baselineskip}
\Folio{159}{Kapitel 6}{lie-II-contents}{\PrintNumber{159}{159}}
\LiePar{lie-tg-II-de}{42}

In \mbox{\hyperlink{lie-tg-II-de-Kap-4}{Kapitel~4}} haben wir gesehen, dass die $(n + 1)$-gliedrigen Gleichungensysteme in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigen, in eine endliche Zahl, nämlich in $n + 1$ verschiedene Klassen zerfallen. Die eine dieser $n + 1$ Klassen besteht aus allen Gleichungensystemen von der Form:
\begin{equation}
\tag{13}
z - F(x_1 \cdots x_n) = 0,\ p_1 - \frac{\partial F}{\partial x_1} = 0,\ \cdots p_n - \frac{\partial F}{\partial x_n} = 0,
\end{equation}
der Inbegriff aller ihr angehörigen Gleichungensysteme hängt demnach von \textit{einer willkürlichen Function mit $n$ Argumenten ab}. Dagegen hängt der Inbegriff aller übrigen Gleichungensysteme, welche die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ erfüllen, allerdings von mehreren willkürlichen Functionen ab, diese Functionen jedoch enthalten nicht $n$, sondern nur eine \textit{geringere Zahl von Argumenten.}

Bei Ausführung einer Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-6-Eq-16}{}
\begin{gather}
\tag{16}
z' = Z(z, x, p),\ x_i' = X_i(z, x, p),\ p_i' = P_i(z, x, p) \\
\notag
\range{i = 1 \cdots n}
\end{gather}
verwandelt sich jedes $(n + 1)$-gliedrige Gleichungensystem, welches die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ befriedigt, in ein Gleichungensystem von derselben Beschaffenheit. Nach dem vorhin Gesagten lässt sich erwarten, dass die Gleichungensysteme von der besonderen Form \hyperlink{lie-tg-II-de-Kap-6-Eq-13}{(13)} bei Ausführung der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-6-Eq-16}{(16)} im Allgemeinen in Gleichungensysteme von der analogen Form:
\hypertarget{lie-tg-II-de-Kap-6-Eq-13p}{}
\begin{equation}
\tag{13$'$}
z' - \Phi(x_1' \cdots x_n') = 0,\ p_1' - \frac{\partial \Phi}{\partial x_1'} = 0,\ \cdots p_n' - \frac{\partial \Phi}{\partial x_n'} = 0
\end{equation}
übergehen. Wir werden jetzt zeigen, dass dies wirklich so ist, und dass ein Gleichungensystem von der Form \hyperlink{lie-tg-II-de-Kap-6-Eq-13}{(13)} bei der Berührungstransformation dann und nur dann nicht in ein Gleichungensystem von der analogen Form \hyperlink{lie-tg-II-de-Kap-6-Eq-13p}{(13$'$)} übergeht, wenn $F(x_1 \cdots x_n)$ einer gewissen partiellen Differentialgleichung genügt, welche wir aufstellen werden.

Wünschen wir das Gleichungensystem zu finden, in welches \hyperlink{lie-tg-II-de-Kap-6-Eq-13}{(13)} bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-6-Eq-16}{(16)} übergeht, so haben wir nur in \hyperlink{lie-tg-II-de-Kap-6-Eq-16}{(16)} die Substitution:
\[
z = F(x_1 \cdots x_n),\ p_i = \frac{\partial F}{\partial x_i} \range{i = 1 \cdots n}
\]
zu machen und aus den so entstehenden Gleichungen:
\Folio{160}{Kapitel 6}{lie-II-contents}{\PrintNumber{160}{160}}
\hypertarget{lie-tg-II-de-Kap-6-Eq-17}{}
\begin{gather}
\tag{17}
\left\{
\begin{aligned}
z' &= Z\left(F,\ x_1 \cdots x_n,\ \frac{\partial F}{\partial x_1} \cdots \frac{\partial F}{\partial x_n}\right) \\
x_i' &= X_i\left(F,\ x_1 \cdots x_n,\ \frac{\partial F}{\partial x_1} \cdots \frac{\partial F}{\partial x_n}\right) \\
p_i' &= P_i\left(F,\ x_1 \cdots x_n,\ \frac{\partial F}{\partial x_1} \cdots \frac{\partial F}{\partial x_n}\right)
\end{aligned}
\right. \\
\notag
\range{i = 1 \cdots n}
\end{gather}
die Veränderlichen $x_1 \cdots x_n$ fortzuschaffen.

Das transformirte Gleichungensystem kann nun offenbar dann und nur dann nicht auf die Form \hyperlink{lie-tg-II-de-Kap-6-Eq-13p}{(13$'$)} gebracht werden, wenn sich aus \hyperlink{lie-tg-II-de-Kap-6-Eq-17}{(17)} wenigstens eine Relation zwischen $x_1' \cdots x_n'$ allein ergiebt. Das tritt ein, wenn die Functionaldeterminante der $n$ Functionen:
\[
X_i\left(F,\ x_1 \cdots x_n,\ \frac{\partial F}{\partial x_1} \cdots \frac{\partial F}{\partial x_n}\right) \range{i = 1 \cdots n}
\]
genommen nach $x_1 \cdots x_n$ identisch verschwindet, mit andern Worten, wenn $z = F(x_1 \allowbreak{}\cdots x_n)$ eine gewisse partielle Differentialgleichung identisch befriedigt, die wir mit Anwendung der Abkürzungen:
\begin{gather*}
\frac{dU(z, x_1 \cdots x_n, p_1 \cdots p_n)}{dx_i} = \frac{\partial U}{\partial x_i} + p_i \frac{\partial U}{\partial z} + \sum_1^n{}^\nu p_{\nu i} \frac{\partial U}{\partial p_\nu} \\
p_i = \frac{\partial z}{\partial x_i},\ p_{\nu i} = \frac{\partial^2 z}{\partial x_\nu \partial x_i}
\end{gather*}
folgendermassen schreiben können:
\hypertarget{lie-tg-II-de-Kap-6-Eq-18}{}
\begin{equation}
\tag{18}
D = \sum \pm \frac{dX_1}{dx_1} \cdots \frac{dX_n}{dx_n} = 0.
\end{equation}

Die Determinante $D$ kann nicht identisch verschwinden, denn thäte sie es, so müsste sie jedenfalls dann identisch null werden, wenn man in ihr alle $p_{i\varkappa}\,(i \neq \varkappa)$ gleich Null setzte. Nun nimmt $D$ bei dieser Substitution die Form an:
\[
D^0 = \begin{vmatrix}
\frac{\partial X_1}{\partial x_1} + p_1 \frac{\partial X_1}{\partial z} + p_{11} \frac{\partial X_1}{\partial p_1} & \cdot & \frac{\partial X_1}{\partial x_n} + p_n \frac{\partial X_1}{\partial z} + p_{nn} \frac{\partial X_1}{\partial p_n} \\
\cdot & \cdot & \cdot \\
\frac{\partial X_n}{\partial x_1} + p_1 \frac{\partial X_n}{\partial z} + p_{11} \frac{\partial X_n}{\partial p_1} & \cdot & \frac{\partial X_n}{\partial x_n} + p_n \frac{\partial X_n}{\partial z} + p_{nn} \frac{\partial X_n}{\partial p_n}
\end{vmatrix}
\]
und $D^0$ kann offenbar nur dann für alle Werthe von $p_{11} \cdots p_{nn}$ identisch verschwinden, wenn alle $n$-reihigen Determinanten der Matrix\Sic{2-K050}:
\[
\begin{vmatrix}
\frac{\partial X_1}{\partial x_1} + p_1 \frac{\partial X_1}{\partial z} & \cdot & \frac{\partial X_1}{\partial x_n} + p_n \frac{\partial X_1}{\partial z} & \frac{\partial X_1}{\partial p_1} & \cdot & \frac{\partial X_1}{\partial p_n} \\
\cdot & \cdot & \cdot & & \cdot & \\
\frac{\partial X_n}{\partial x_1} + p_1 \frac{\partial X_n}{\partial z} & \cdot & \frac{\partial X_n}{\partial x_n} + p_n \frac{\partial X_n}{\partial z} & \frac{\partial X_n}{\partial p_1} & \cdot & \frac{\partial X_n}{\partial p_n}
\end{vmatrix}
\]
\Folio{161}{Kapitel 6}{lie-II-contents}{\PrintNumber{161}{161}}identisch null sind. Das ist aber unmöglich, denn dann verschwänden
auch alle $n$-reihigen Determinanten der erweiterten Matrix:
\[
\begin{vmatrix}
\dfrac{\partial X_1}{\partial x_1} + p_1 \dfrac{\partial X_1}{\partial z} & \cdots & \dfrac{\partial X_1}{\partial p_n} & \sum\limits_1^n{}^{i} p_i \dfrac{\partial X_1}{\partial p_i} \\[1.2ex]
\cdot & \cdots & \cdot & \cdot \\[0.8ex]
\dfrac{\partial X_n}{\partial x_1} + p_1 \dfrac{\partial X_n}{\partial z} & \cdots & \dfrac{\partial X_n}{\partial p_n} & \sum\limits_1^n{}^{i} p_i \dfrac{\partial X_n}{\partial p_i}
\end{vmatrix}
\]
identisch und es wären demzufolge die $n$ Gleichungen:
\[
[X_1 f] = 0,\; \cdots [X_n f] = 0
\]
nicht von einander unabhängig, während sie doch (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-6}{Satz~6}}, \mbox{\hyperlink{lie-tg-II-de-S-124}{S.~124}})
sicher von einander unabhängig sind.

Damit haben wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{18} \gesperrt{\textit{Bei einer Berührungstransformation:}}
\begin{equation}
z' = Z(z, x, p),\quad x_i' = X_i(z, x, p),\quad p_i' = P_i(z, x, p)
\range{i = 1 \cdots n}
\tag{16}
\end{equation}
\gesperrt{\textit{verwandelt sich ein Gleichungensystem von der besonderen Form:}}
\begin{equation}
z - F(x_1 \cdots x_n) = 0,\quad p_1 - \frac{\partial F}{\partial x_1} = 0,\; \cdots p_n - \frac{\partial F}{\partial x_n} = 0
\tag{13}
\end{equation}
\gesperrt{\textit{im Allgemeinen in ein Gleichungensystem von der analogen Form:}}
\begin{equation}
z' - \Phi(x_1' \cdots x_n') = 0,\quad p_1' - \frac{\partial \Phi}{\partial x_1'} = 0,\; \cdots p_n' - \frac{\partial \Phi}{\partial x_n'} = 0;
\tag{13$'$}
\end{equation}
\gesperrt{\textit{ausgenommen ist nur der Fall, dass die Function $F(x_1 \cdots x_n)$
eine gewisse partielle Differentialgleichung}} \hyperlink{lie-tg-II-de-Kap-6-Eq-18}{(18)} \textit{befriedigt,
dann nämlich liefert das aus} \hyperlink{lie-tg-II-de-Kap-6-Eq-13}{(13)} \textit{entstehende transformirte
Gleichungensystem mindestens eine Relation zwischen $x_1' \cdots x_n'$
allein.}\EDNote{fn50}{161}{*)}{Lie, Zur Theorie der Berührungstransformationen, Abhandlungen der
Kgl. Sächsischen Ges. d. W., Bd. XIV, Nr. XII; vgl. auch die Verhandlungen der
Ges. d. Wissenschaften zu Christiania 1872 und 1873, sowie Archiv for Math.,
Bd. 2, Christiania 1877.}

Wir wollen die vorstehenden Entwickelungen noch etwas vervollständigen und zunächst annehmen, dass die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-6-Eq-16}{(16)} aus einer \textit{Punkttransformation des Raumes $z, x_1 \cdots x_n$ durch Erweiterung entstanden} ist, dass sie also die Form besitzt:
\hypertarget{lie-tg-II-de-Kap-6-Eq-19}{}
\begin{equation}
z' = Z(z, x),\quad x_i' = X_i(z, x),\quad p_i' = P_i(z, x, p)
\range{i = 1 \cdots n}.
\tag{19}
\end{equation}
Hier sind $Z, X_1 \cdots X_n$ beliebige unabhängige Functionen von $z, x_1 \cdots x_n$;
\Folio{162}{Kapitel 6}{lie-II-contents}{\PrintNumber{162}{162}}alsdann giebt es ja immer $n$ eindeutig bestimmte Functionen $P_1 \cdots P_n$
von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche eine Gleichung von der Form:
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = \varrho(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
identisch erfüllen (vgl. \mbox{\hyperlink{lie-tg-II-de-Thm-12}{Theorem~12}}, \mbox{\hyperlink{lie-tg-II-de-S-124}{S.~124}}).

Die Punkttransformation, aus welcher \hyperlink{lie-tg-II-de-Kap-6-Eq-19}{(19)} durch Erweiterung
entstanden ist, lautet:
\hypertarget{lie-tg-II-de-Kap-6-Eq-20}{}
\begin{equation}
z' = Z(z, x),\quad x_1' = X_1(z, x),\; \cdots x_n' = X_n(z, x).
\tag{20}
\end{equation}
Bei Ausführung dieser Punkttransformation geht die Gleichung:
$z - F(x_1 \allowbreak{}\cdots x_n) = 0$ in eine Gleichung: $\Psi(z',\allowbreak{} x_1' \allowbreak{}\cdots x_n') = 0$ über,
welche offenbar nur dann von $z'$ frei ist, wenn die Gleichung:
$z - F = 0$ die Form: $\Omega(X_1 \allowbreak{}\cdots X_n) = 0$ erhalten kann. Wir sehen
daraus, dass eine Berührungstransformation von der besonderen Form
\hyperlink{lie-tg-II-de-Kap-6-Eq-19}{(19)} das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-6-Eq-13}{(13)} dann und nur dann nicht auf die
analoge Form \hyperlink{lie-tg-II-de-Kap-6-Eq-13p}{(13')} bringt, wenn die Gleichung: $z - F = 0$ sich in
der Form: $\Omega(X_1 \allowbreak{}\cdots X_n) = 0$ darstellen lässt; dieser Fall kann natürlich
nur dann eintreten, wenn $X_1 \cdots X_n$ nicht alle von $z$ frei sind.

Das gewonnene Ergebniss könnte man auch durch Betrachtung der
Gleichung: $D = 0$ herleiten. Sind nämlich in der Berührungstransformation
\hyperlink{lie-tg-II-de-Kap-6-Eq-19}{(19)} die Functionen $X_1 \cdots X_n$ der $z, x_1 \cdots x_n$ nicht sämmtlich von $z$
frei, so wird $D = 0$ eine lineare partielle Differentialgleichung \textit{erster}
Ordnung für $z$, deren allgemeinste Lösung durch eine beliebige Relation:
$\Omega(X_1 \allowbreak{}\cdots X_n) = 0$ zwischen $X_1 \cdots X_n$ dargestellt wird. Sind dagegen
$X_1 \cdots X_n$ sämmtlich von $z$ frei, so ist $D$ eine nicht identisch verschwindende
Function von $x_1 \cdots x_n$ allein und es ist daher nicht möglich $F(x_1 \cdots x_n)$
so zu bestimmen, dass $D$ bei der Substitution: $z = F$ identisch verschwindet.

Betrachten wir jetzt eine \textit{eigentliche} Berührungstransformation:
\begin{equation}
z' = Z(z, x, p),\quad x_i' = X_i(z, x, p),\quad p_i' = P_i(z, x, p)
\range{i = 1 \cdots n},
\tag{16}
\end{equation}
also eine, die nicht durch Erweiterung einer Punkttransformation entstanden
ist, in welcher also $X_1 \cdots X_n, Z$ nicht sämmtlich von $p_1 \cdots p_n$
frei sind.

Es lässt sich leicht zeigen, dass in diesem Falle schon $X_1 \cdots X_n$
allein nicht sämmtlich von $p_1 \cdots p_n$ frei sind. In der That, sind
$X_1 \cdots X_n$ von $p_1 \cdots p_n$ frei, so gilt:
\hypertarget{lie-tg-II-de-Kap-6-Eq-21}{}
\begin{equation}
[Z X_i] \equiv 0 = \frac{\partial Z}{\partial p_1}\left(\frac{\partial X_i}{\partial x_1} + p_1 \frac{\partial X_i}{\partial z}\right) + \cdots + \frac{\partial Z}{\partial p_n}\left(\frac{\partial X_i}{\partial x_n} + p_n \frac{\partial X_i}{\partial z}\right)
\range{i = 1 \cdots n}.
\tag{21}
\end{equation}
Verschwände nun die Determinante:
\hypertarget{lie-tg-II-de-Kap-6-Eq-22}{}
\begin{equation}
\sum \pm \left(\frac{\partial X_1}{\partial x_1} + p_1 \frac{\partial X_1}{\partial z}\right) \cdots \left(\frac{\partial X_n}{\partial x_n} + p_n \frac{\partial X_n}{\partial z}\right)
\tag{22}
\end{equation}
\Folio{163}{Kapitel 6}{lie-II-contents}{\PrintNumber{163}{163}}identisch, so wären wegen der Beschaffenheit der $X$ zugleich alle
$n$-reihigen Determinanten der Matrix:
\[
\begin{vmatrix}
\dfrac{\partial X_1}{\partial x_1} & \cdot & \dfrac{\partial X_1}{\partial x_n} & \dfrac{\partial X_1}{\partial z} \\[1.2ex]
\cdot & \cdot & \cdot & \cdot \\[0.8ex]
\dfrac{\partial X_n}{\partial x_1} & \cdot & \dfrac{\partial X_n}{\partial x_n} & \dfrac{\partial X_n}{\partial z}
\end{vmatrix}
\]
identisch null und $X_1 \cdots X_n$ wären nicht von einander unabhängig.
Also ist die Determinante \hyperlink{lie-tg-II-de-Kap-6-Eq-22}{(22)} von Null verschieden und es ergiebt
sich aus \hyperlink{lie-tg-II-de-Kap-6-Eq-21}{(21)}, dass $\frac{\partial Z}{\partial p_1} \allowbreak{}\cdots \frac{\partial Z}{\partial p_n}$ identisch verschwinden: sobald $X_1
\cdots X_n$ von den $p$ frei sind,\allowbreak{} gilt dasselbe auch von $Z$. Also:

\textit{In einer eigentlichen Berührungstransformation} \hyperlink{lie-tg-II-de-Kap-6-Eq-16}{(16)}\textit{, das heisst in
einer solchen, welche nicht durch Erweiterung einer Punkttransformation
des Raumes $z, x_1 \cdots x_n$ entstanden ist, sind die Functionen: $X_1 \cdots X_n$
niemals sämmtlich von $p_1 \cdots p_n$ frei.}

Da die Grössen $Z, X_1 \cdots X_n$ als gleichberechtigt aufgefasst werden
können, folgt ohne weiteres, dass \textit{bei einer eigentlichen Berührungstransformation höchstens $n - 1$ unter den Grössen $Z, X_1 \cdots X_n$ von $p_1 \cdots p_n$
frei sein können.}

Führen wir eine solche eigentliche Berührungstransformation \hyperlink{lie-tg-II-de-Kap-6-Eq-16}{(16)}
auf das Gleichungensystem:
\begin{equation}
z - F(x_1 \cdots x_n),\quad p_1 - \frac{\partial F}{\partial x_1} = 0,\; \cdots p_n - \frac{\partial F}{\partial x_n} = 0
\tag{13}
\Sic{2-K051}\end{equation}
aus, so erhalten wir nach dem Früheren dann und nur dann kein
Gleichungensystem von der analogen Form:
\begin{equation}
z' - \Phi(x_1' \cdots x_n') = 0,\quad p_1' - \frac{\partial F}{\partial x_1'} = 0,\; \cdots p_n' - \frac{\partial F}{\partial x_n'} = 0,
\tag{13$'$}
\Sic{2-K052}\end{equation}
wenn $z = F(x_1 \allowbreak{}\cdots x_n)$ die partielle Differentialgleichung:
\begin{equation}
D = \sum \pm \frac{dX_1}{dx_1} \cdots \frac{dX_n}{dx_n} = 0
\tag{18}
\end{equation}
befriedigt.

Wir werden zeigen, dass die Gleichung $D = 0$ jetzt eine Differentialgleichung \textit{zweiter} Ordnung ist.

Zu diesem Behufe betrachten wir die linearen partiellen Differentialgleichungen: $[X_1 f] = 0,\; \cdots [X_n f] = 0$ oder ausführlich geschrieben:
\[
\sum_1^n{}^{i} \frac{\partial X_\varkappa}{\partial p_i} \frac{\partial f}{\partial x_i}
+ \left( \sum_1^n{}^{i} p_i \frac{\partial X_\varkappa}{\partial p_i} \right) \frac{\partial f}{\partial z}
- \sum_1^n{}^{i} \left( \frac{\partial X_\varkappa}{\partial x_i} + p_i \frac{\partial X_\varkappa}{\partial z} \right) \frac{\partial f}{\partial p_i} = 0
\range{\varkappa = 1, 2 \cdots n},
\]
\Folio{164}{Kapitel 6}{lie-II-contents}{\PrintNumber{164}{164}}welche (\mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-6}{Satz~6}}, \mbox{\hyperlink{lie-tg-II-de-S-124}{S.~124}}) ein $n$-gliedriges vollständiges System mit $n + 1$
unabhängigen Lösungen $Z, X_1 \cdots X_n$ bilden. Werden diese Lösungen
gleich beliebigen Constanten $a, a_1 \cdots a_n$ gesetzt, so erfüllt das hervorgehende Gleichungensystem:
\[
Z = a,\quad X_1 = a_1,\; \cdots X_n = a_n
\]
immer die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$. Es
ist daher möglich (\mbox{\hyperlink{lie-tg-II-de-S-94}{S.~94}} f.) eine solche Reihenfolge $\alpha_1 \allowbreak{}\cdots \alpha_n$ der Zahlen
$1 \cdots n$ zu wählen, dass die Gleichungen: $Z = a,\; X_1 = a_1,\; \allowbreak{}\cdots X_n = a_n$
sich nach:
\[
z,\; p_{\alpha_1} \cdots p_{\alpha_q},\quad x_{\alpha_{q+1}} \cdots x_{\alpha_n}
\]
auflösen lassen; und da die Grössen $Z, X_1 \cdots X_n$ nicht von den $p$
frei sind, so kann (\mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-81}{S.~81}}) die Zahl $q$ immer grösser als Null
gemacht werden. Wir können dabei ohne Beschränkung annehmen,
dass unsere Gleichungen sich nach:
\[
z,\; p_1 \cdots p_q,\quad x_{q+1} \cdots x_n
\range{q > 0}
\]
auflösen lassen, so dass die $2n + 1$ Grössen:
\[
Z,\quad X_1 \cdots X_n,\quad p_{q+1} \cdots p_n,\quad x_1 \cdots x_q
\]
von einander unabhängig sind. Alsdann sind die linearen partiellen
Differentialgleichungen: $[X_1 f] = 0,\; \cdots [X_n f] = 0$ nach den Differentialquotienten:
\[
\frac{\partial f}{\partial x_1} \cdots \frac{\partial f}{\partial x_q},\quad \frac{\partial f}{\partial p_{q+1}} \cdots \frac{\partial f}{\partial p_n}
\]
auflösbar und dementsprechend die Determinante:
\[
E_{1 \cdots q} = \sum \pm \frac{\partial X_1}{\partial p_1} \cdots \frac{\partial X_q}{\partial p_q} \frac{\partial X_{q+1}}{\partial x_{q+1}} + p_{q+1} \frac{\partial X_{q+1}}{\partial z} \cdots \frac{\partial X_n}{\partial x_n} + p_n \frac{\partial X_n}{\partial z}
\Sic{2-K053}\]
von Null verschieden.

Also enthält die partielle Differentialgleichung $D = 0$, geordnet
nach den Potenzen der Differentialquotienten zweiter Ordnung $p_{i\varkappa}$ jedenfalls ein Glied zweiter Ordnung, nämlich:
\[
E_{1 \cdots q} p_{11} \cdots p_{qq},
\]
welches nicht identisch verschwindet.

\textit{Hiermit ist bewiesen, dass die partielle Differentialgleichung $D = 0$,
welche zu einer eigentlichen Berührungstransformation gehört, immer
von der zweiten Ordnung ist.}

Es sei nunmehr: $z = \overline{F}(x_1 \allowbreak{}\cdots x_n)$ irgend eine Lösung der partiellen
Differentialgleichung zweiter Ordnung: $D = 0$.

Da \hyperlink{lie-tg-II-de-Kap-6-Eq-16}{(16)} eine Berührungstransformation ist, so haben wir identisch:
\Folio{165}{Kapitel 6}{lie-II-contents}{\PrintNumber{165}{165}}\[
\begin{aligned}
\frac{\partial Z}{\partial z} - P_1 \frac{\partial X_1}{\partial z} - \cdots - P_n \frac{\partial X_n}{\partial z} &= \varrho \\
\frac{\partial Z}{\partial x_i} - P_1 \frac{\partial X_1}{\partial x_i} - \cdots - P_n \frac{\partial X_n}{\partial x_i} &= -\varrho p_i \\
\frac{\partial Z}{\partial p_i} - P_1 \frac{\partial X_1}{\partial p_i} - \cdots - P_n \frac{\partial X_n}{\partial p_i} &= 0
\end{aligned}
\range{i = 1 \cdots n},
\]
und wir erhalten somit zur Bestimmung von $P_1 \cdots P_n$ die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-23}{}
\begin{equation}
\left\{
\begin{gathered}
\frac{\partial Z}{\partial x_i} + p_i \frac{\partial Z}{\partial z} = P_1\left(\frac{\partial X_1}{\partial x_i} + p_i \frac{\partial X_1}{\partial z}\right) + \cdots + P_n\left(\frac{\partial X_n}{\partial x_i} + p_i \frac{\partial X_n}{\partial z}\right) \\
\frac{\partial Z}{\partial p_i} = P_1 \frac{\partial X_1}{\partial p_i} + \cdots + P_n \frac{\partial X_n}{\partial p_i}
\end{gathered}
\right.
\range{i = 1 \cdots n}.
\tag{23}
\end{equation}
Diese Gleichungen sind, wie wir wissen, mit einander verträglich und
nach $P_1 \cdots P_n$ auflösbar; das bleiben sie im Allgemeinen auch dann,
wenn man in ihnen die Substitution:
\hypertarget{lie-tg-II-de-Kap-6-Eq-24}{}
\begin{equation}
z = \overline{F}(x_1 \cdots x_n),\quad p_1 = \frac{\partial \overline{F}}{\partial x_1},\; \cdots p_n = \frac{\partial \overline{F}}{\partial x_n}
\tag{24}
\end{equation}
macht, denn: $z = \overline{F}$ ist eine beliebige Lösung der partiellen Differentialgleichung \textit{zweiter} Ordnung: $D = 0$; es ist daher im Allgemeinen keine
Lösung derjenigen partiellen Differentialgleichungen erster Ordnung,
welche ausdrücken, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-23}{(23)} nicht nach $P_1 \cdots P_n$
auflösbar sind. Hiermit ist bewiesen, dass $P_1 \cdots P_n$ im Allgemeinen
bei der Substitution \hyperlink{lie-tg-II-de-Kap-6-Eq-24}{(24)} weder unbestimmt noch unendlich werden.

Aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-23}{(23)} leiten wir nun die folgenden ab:
\[
\frac{\partial Z}{\partial x_i} + p_i \frac{\partial Z}{\partial z} + \sum_1^n{}^{\nu} p_{\nu i} \frac{\partial Z}{\partial p_\nu} = \frac{dZ}{dx_i} = P_1 \frac{dX_1}{dx_i} + \cdots + P_n \frac{dX_n}{dx_i}
\range{i = 1 \cdots n}.
\]
Diese Gleichungen zeigen, dass $z = \overline{F}(x_1 \allowbreak{}\cdots x_n)$ ausser der Gleichung:
$D = 0$ auch noch alle andern partiellen Differentialgleichungen befriedigt,
welche durch Nullsetzen der $n$-reihigen Determinanten der Matrix:
\[
\begin{vmatrix}
\dfrac{dZ}{dx_1} & \dfrac{dX_1}{dx_1} & \cdot & \dfrac{dX_n}{dx_1} \\[1.2ex]
\cdot & \cdot & \cdot & \cdot \\[0.8ex]
\dfrac{dZ}{dx_n} & \dfrac{dX_1}{dx_n} & \cdot & \dfrac{dX_n}{dx_n}
\end{vmatrix}
\]
\Folio{166}{Kapitel 6}{lie-II-contents}{\PrintNumber{166}{166}}erhalten werden. Hierin liegt, dass sich $x_1 \cdots x_n$ aus je $n$ von den $n + 1$ Gleichungen:
\begin{gather*}
z' = Z\!\left(\overline{F},\, x_1 \cdots x_n,\, \frac{\partial \overline{F}}{\partial x_1} \cdots \frac{\partial \overline{F}}{\partial x_n}\right) \\
x_i' = X_i\!\left(\overline{F},\, x_1 \cdots x_n,\, \frac{\partial \overline{F}}{\partial x_1} \cdots \frac{\partial \overline{F}}{\partial x_n}\right) \\
\range{i = 1 \cdots n}
\end{gather*}
eliminiren lassen. Wir können daher sagen:

\textit{Ist die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-6-Eq-16}{(16)} nicht durch Erweiterung einer Punkttransformation entstanden und ist: $z = \overline{F}(x_1 \allowbreak{}\cdots x_n)$ eine Lösung der partiellen Differentialgleichung zweiter Ordnung: $D = 0$, so geht das Gleichungensystem:}
\[
z - \overline{F}(x_1 \cdots x_n) = 0, \quad p_1 - \frac{\partial \overline{F}}{\partial x_1} = 0,\; \cdots \; p_n - \frac{\partial \overline{F}}{\partial x_n} = 0
\]
\textit{bei Ausführung der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-6-Eq-16}{(16)} im Allgemeinen in ein Gleichungensystem über, welches eine Relation von der Form: $z' - \Phi(x_1' \allowbreak{}\cdots x_n') = 0$ und ausserdem noch mindestens eine Relation zwischen $x_1' \cdots x_n'$ allein liefert.}

Man kann sich nun die Frage vorlegen: Wie muss das Gleichungensystem:
\begin{equation}\tag{13}
z - F(x_1 \cdots x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0,\; \cdots \; p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
beschaffen sein, damit es bei einer vorgelegten Berührungstransformation \hyperlink{lie-tg-II-de-Kap-6-Eq-16}{(16)} in ein Gleichungensystem übergeht, das gerade $m > 0$ unabhängige Relationen zwischen $x_1' \cdots x_n'$ allein liefert?

Die Antwort auf diese Frage ist leicht zu geben. Es müssen nämlich für: $z = F(x_1 \allowbreak{}\cdots x_n)$ mit der Determinante $D$ zugleich alle ihre Unterdeterminanten: $(n - 1)$-ten, $\cdots$ $(n - m + 1)$-ten Grades identisch verschwinden, ohne dass alle Unterdeterminanten $(n - m)$-ten Grades identisch null werden. Demnach sind alle Gleichungensysteme \hyperlink{lie-tg-II-de-Kap-6-Eq-13}{(13)} von der verlangten Beschaffenheit dadurch definirt, dass $F$ gemeinsame Lösung einer Reihe von partiellen Differentialgleichungen sein muss; diese Differentialgleichungen erhält man durch Nullsetzen aller $(n - m + 1)$-reihigen Unterdeterminanten von $D$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{43}

Wir wissen, dass die $q$ Gleichungen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-25}{}
\begin{equation}\tag{25}
\Omega_1(z,\, x_1 \cdots x_n,\, z',\, x_1' \cdots x_n') = 0,\; \cdots \; \Omega_q(z,\, x_1 \cdots x_n,\, z',\, x_1' \cdots x_n') = 0
\end{equation}
dann und nur dann eine Berührungstransformation bestimmen, wenn sie
\Folio{167}{Kapitel 6}{lie-II-contents}{\PrintNumber{167}{167}}eine gewisse auf \mbox{\hyperlink{lie-tg-II-de-S-155}{S.~155}} in \mbox{\hyperlink{lie-tg-II-de-Kap-6-Satz-2}{Satz~2}} angegebene Bedingung erfüllen. Jetzt wollen wir zeigen, dass dieser Bedingung ein sehr einfacher begrifflicher Sinn zu Grunde liegt.

Die bewusste Bedingung kommt darauf hinaus, dass die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
\Omega_1(z,\, x,\, z',\, x') = 0,\; \cdots \; \Omega_q(z,\, x,\, z',\, x') = 0 \\[4pt]
p_{\varkappa} = - \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_{\varkappa}} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_{\varkappa}}}{\lambda_1 \frac{\partial \Omega_1}{\partial z} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial z}} \\
\range{\varkappa = 1 \cdots q}
\end{gathered}\right.
\Sic{2-K054}\end{equation}
keine von $z', x_1' \cdots x_n'$ und $\lambda_1 \allowbreak{}\cdots \lambda_q$ freie Relation zwischen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ allein liefern dürfen. Ertheilt man nun aber in \hyperlink{lie-tg-II-de-Kap-6-Eq-26}{(26)} den $z', x_1' \cdots x_n'$ beliebige feste Werthe $c, a_1 \cdots a_n$ und denkt man sich $\lambda_1 \allowbreak{}\cdots \lambda_q$ aus \hyperlink{lie-tg-II-de-Kap-6-Eq-26}{(26)} eliminirt, so stellen die erhaltenen Gleichungen eine Element-$M_n$ des Raumes $z, x_1 \cdots x_n$ dar, nämlich diejenige Element-$M_n$, welche aus allen $\infty^n$ Elementen der $(n - q)$-fach ausgedehnten\Sic{2-K055} Punktmannigfaltigkeit:
\hypertarget{lie-tg-II-de-Kap-6-Eq-25p}{}
\begin{equation}\tag{25$'$}
\Omega_1(z,\, x_1 \cdots x_n,\, c,\, a_1 \cdots a_n) = 0,\; \cdots \; \Omega_q(z,\, x_1 \cdots x_n,\, c,\, a_1 \cdots a_n) = 0
\end{equation}
besteht. Sollen daher die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-26}{(26)} keine von den $z', x', p'$ und den $\lambda$ freie Relation zwischen den $z, x, p$ allein liefern, so ist nothwendig und hinreichend, dass der Inbegriff aller Elemente $z, x, p$ derjenigen Mannigfaltigkeiten, welche durch die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-25p}{(25$'$)} mit den Parametern $c, a_1 \cdots a_n$ dargestellt werden, keine Relation von der Form:
\[
\Phi(z,\, x_1 \cdots x_n,\, p_1 \cdots p_n) = 0
\]
befriedigt. Da es im Raume $z, x_1 \cdots x_n$ $\infty^{2n+1}$ verschiedene Elemente giebt und da jede Mannigfaltigkeit der Schaar \hyperlink{lie-tg-II-de-Kap-6-Eq-25p}{(25$'$)} gerade $\infty^n$ Elemente enthält, so ergiebt sich insbesondere, dass die Schaar \hyperlink{lie-tg-II-de-Kap-6-Eq-25p}{(25$'$)} aus gerade $\infty^{n+1}$ verschiedenen Mannigfaltigkeiten bestehen muss.

Wir haben daher den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{6}{5} \textit{Die $q$ Gleichungen:}
\begin{equation}\tag{25}
\Omega_1(z,\, x_1 \cdots x_n,\, z',\, x_1' \cdots x_n') = 0,\; \cdots \; \Omega_q(z,\, x_1 \cdots x_n,\, z',\, x_1' \cdots x_n') = 0
\end{equation}
\textit{bestimmen dann und nur dann eine Berührungstransformation, wenn sie, sobald man $z', x_1' \cdots x_n'$ als willkürliche Parameter deutet, $\infty^{n+1}$ verschiedene Mannigfaltigkeiten des Raumes $z, x_1 \cdots x_n$ darstellen, deren Elemente $z, x, p$ keine Gleichung von der Form: $\Phi(z,\,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\,\allowbreak{} p_1 \allowbreak{}\cdots p_n) = 0$ befriedigen.}

Bestimmen die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-25}{(25)} eine Berührungstransformation und deutet man in ihnen $z, x_1 \cdots x_n$ als Parameter, so stellen sie natürlich $\infty^{n+1}$ Mannigfaltigkeiten des Raumes $z', x_1' \cdots x_n'$ dar, deren Elemente $z', x', p'$ keine Relation von der Form: $\Psi(z',\, x',\, p')$\Sic{2-K056} erfüllen. Also können wir den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{6}{6} \textit{Stellen die $q$ Gleichungen:}
\[
\Omega_1(z,\, x_1 \cdots x_n,\, c',\, a_1' \cdots a_n') = 0,\; \cdots \; \Omega_q(z,\, x_1 \cdots x_n,\, c',\, a_1' \cdots a_n') = 0
\]
\textit{mit den Parametern $c', a_1' \cdots a_n'$ $\infty^{n+1}$ verschiedene Mannigfaltigkeiten des}
\Folio{168}{Kapitel 6}{lie-II-contents}{\PrintNumber{168}{168}}\textit{Raumes $z, x_1 \cdots x_n$ dar, deren Elemente $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ keine Relation von der Form: $\Phi(z,\,\allowbreak{} x,\,\allowbreak{} p) = 0$ befriedigen, so stellen die $q$ Gleichungen:}
\[
\Omega_1(c,\, a_1 \cdots a_n,\, z',\, x_1' \cdots x_n') = 0,\; \cdots \; \Omega_q(c,\, a_1 \cdots a_n,\, z',\, x_1' \cdots x_n') = 0
\]
\textit{ihrerseits $\infty^{n+1}$ Mannigfaltigkeiten des Raumes $z', x_1' \cdots x_n'$ dar, deren Elemente $z',\allowbreak{} x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n'$ keine Relation von der Form: $\Psi(z',\,\allowbreak{} x',\,\allowbreak{} p') = 0$ befriedigen.}

Betrachten wir nun die Berührungstransformation, welche durch $q$ vorgelegte Gleichungen:
\begin{equation}\tag{25}
\Omega_1(z,\, x_1 \cdots x_n,\, z',\, x_1' \cdots x_n') = 0,\; \cdots \; \Omega_q(z,\, x_1 \cdots x_n,\, z',\, x_1' \cdots x_n') = 0
\end{equation}
bestimmt ist, etwas näher.

Bei unsrer Berührungstransformation geht jede Element-$M_n$ in eine Element-$M_n$ über, insbesondere also auch die Element-$M_n$, welche aus den $\infty^n$ Elementen des Punktes:
\[
z = c, \quad x_1 = a_1,\; \cdots \; x_n = a_n
\]
besteht. Denken wir uns unsre Berührungstransformation auf diese $\infty^n$ Elemente ausgeführt, so erhalten wir $\infty^n$ Elemente $z',\allowbreak{} x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n'$, welche die $q$ Gleichungen:
\[
\Omega_{\varkappa}(c,\, a_1 \cdots a_n,\, z',\, x_1' \cdots x_n') = 0 \range{\varkappa = 1 \cdots q}
\]
aber sonst keine von $p_1' \cdots p_n'$ freie Gleichung erfüllen. Die eben geschriebenen Gleichungen bestimmen daher die Punktmannigfaltigkeit, deren Elemente die $\infty^n$ transformirten Elemente $z', x', p'$ sind.

Eine ganz ähnliche Ueberlegung zeigt, dass die Element-$M_n$, welche aus den Elementen der Punktmannigfaltigkeit:
\[
\Omega_{\varkappa}(z,\, x_1 \cdots x_n,\, c',\, a_1' \cdots a_n') = 0 \range{\varkappa = 1 \cdots q}
\]
besteht, bei unsrer Berührungstransformation in die Element-$M_n$ übergeht, welche von allen Elementen des Punktes:
\[
z' = c', \quad x_1' = a_1',\; \cdots \; x_n' = a_n'
\]
gebildet wird.

Diese Ergebnisse können wir kurz folgendermassen aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{6}{7} \textit{Ist eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ durch die $q$ unabhängigen Gleichungen:}
\[
\Omega_{\varkappa}(z,\, x_1 \cdots x_n,\, z',\, x_1' \cdots x_n') = 0 \range{\varkappa = 1 \cdots q}
\]
\textit{definirt, so führt sie den Punkt: $z = c$, $x_1 = a_1$, $\cdots$ $x_n = a_n$ in die $(n - q)$-fach ausgedehnte\Sic{2-K057} Punktmannigfaltigkeit:}
\[
\Omega_{\varkappa}(c,\, a_1 \cdots a_n,\, z',\, x_1' \cdots x_n') = 0 \range{\varkappa = 1 \cdots q}
\]
\textit{über und die $(n - q)$-fach ausgedehnte Punktmannigfaltigkeit:}
\[
\Omega_{\varkappa}(z,\, x_1 \cdots x_n,\, c',\, a_1' \cdots a_n') = 0 \range{\varkappa = 1 \cdots q}
\]
\textit{in den Punkt: $z' = c'$, $x_1' = a_1'$, $\cdots$ $x_n' = a_n'$.}

Im Raume $z, x_1 \cdots x_n$ seien $\infty^{n+1}$ Element-$M_n$ gegeben, deren \Folio{169}{Kapitel 6}{lie-II-contents}{\PrintNumber{169}{169}}Elemente keine Relation von der Form: $\Phi(z,\,\allowbreak{} x,\,\allowbreak{} p) = 0$ erfüllen; die entsprechenden $\infty^{n+1}$ Punktmannigfaltigkeiten mögen durch die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-27}{}
\begin{equation}\tag{27}
W_1(z,\, x_1 \cdots x_n,\, c',\, a_1' \cdots a_n') = 0,\; \cdots \; W_q(z,\, x_1 \cdots x_n,\, c',\, a_1' \cdots a_n') = 0
\end{equation}
dargestellt werden.

Wir wollen nun auf irgend eine Weise jeder dieser $\infty^{n+1}$ Mannigfaltigkeiten einen Punkt $z', x_1' \cdots x_n'$ derart zuordnen, dass zwei verschiedenen unsrer $\infty^{n+1}$ Mannigfaltigkeiten stets auch zwei verschiedene Punkte entsprechen, das heisst, wir setzen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-28}{}
\begin{gather}
z' = \gamma(c',\, a_1' \cdots a_n'), \quad x_i' = \alpha_i(c',\, a_1' \cdots a_n') \tag{28}\\
\range{i = 1 \cdots n},\notag
\end{gather}
wo die Functionen $\gamma,\allowbreak{} \alpha_1 \allowbreak{}\cdots \alpha_n$ ganz beliebig und nur der Beschränkung unterworfen sind, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-28}{(28)} nach $c', a_1' \cdots a_n'$ auflösbar sein müssen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-29}{}
\begin{gather}
c' = C(z',\, x_1' \cdots x_n'), \quad a_i' = A_i(z',\, x_1' \cdots x_n') \tag{29}\\
\range{i = 1 \cdots n}.\notag
\end{gather}
Unter diesen Voraussetzungen sei:
\[
W_{\varkappa}(z,\, x_1 \cdots x_n,\, C,\, A_1 \cdots A_n) \equiv \Omega_{\varkappa}(z,\, x_1 \cdots x_n,\, z',\, x_1' \cdots x_n') \range{\varkappa = 1 \cdots q},
\]
dann stellen die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-6-Eq-30}{}
\begin{equation}\tag{30}
\Omega_{\varkappa}(z,\, x_1 \cdots x_n,\, z',\, x_1' \cdots x_n') = 0 \range{\varkappa = 1 \cdots q},
\end{equation}
wenn man in ihnen $z', x_1' \cdots x_n'$ als Parameter deutet, genau dieselbe Schaar von Mannigfaltigkeiten des Raumes $z, x_1 \cdots x_n$ dar, wie die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-27}{(27)}, also ebenfalls $\infty^{n+1}$ Mannigfaltigkeiten, deren Elemente keine Relation von der Form: $\Phi(z,\,\allowbreak{} x,\,\allowbreak{} p) = 0$ befriedigen. Infolgedessen definiren die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-30}{(30)} nach \mbox{\hyperlink{lie-tg-II-de-Kap-6-Satz-5}{Satz~5}}, \mbox{\hyperlink{lie-tg-II-de-S-167}{S.~167}} eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ und diese Berührungstransformation führt nach \mbox{\hyperlink{lie-tg-II-de-Kap-6-Satz-7}{Satz~7}}, \mbox{\hyperlink{lie-tg-II-de-S-168}{S.~168}} die Mannigfaltigkeit:
\[
\Omega_{\varkappa}(z,\, x_1 \cdots x_n,\, \gamma,\, \alpha_1 \cdots \alpha_n) = 0 \range{\varkappa = 1 \cdots q}
\]
in den Punkt: $z' = \gamma$, $x_1' = \alpha_1$, $\cdots$ $x_n' = \alpha_n$ über oder, was auf dasselbe hinauskommt, sie verwandelt jede Mannigfaltigkeit:
\begin{equation}\tag{27}
W_{\varkappa}(z,\, x_1 \cdots x_n,\, c',\, a_1' \cdots a_n') = 0 \range{\varkappa = 1 \cdots q}
\end{equation}
in den ihr zugeordneten Punkt:
\begin{gather}
z' = \gamma(c',\, a_1' \cdots a_n'), \quad x_i' = \alpha_i(c',\, a_1' \cdots a_n') \tag{28}\\
\range{i = 1 \cdots n}.\notag
\end{gather}

Es lässt sich zeigen, dass die eben gefundene Berührungstransformation die einzige ist, welche jede Mannigfaltigkeit \hyperlink{lie-tg-II-de-Kap-6-Eq-27}{(27)} in den ihr zugeordneten Punkt \hyperlink{lie-tg-II-de-Kap-6-Eq-28}{(28)} überführt. In der That, jede Berührungstransformation, welche diese Ueberführung leistet, führt zugleich die Mannigfaltigkeit:
\[
\Omega_{\varkappa}(z,\, x_1 \cdots x_n,\, \gamma,\, \alpha_1 \cdots \alpha_n) = 0 \range{\varkappa = 1 \cdots q}
\]
in den Punkt: $z' = \gamma$, $x_1' = \alpha_1$, $\cdots$ $x_n' = \alpha_n$ über. Hieraus geht hervor,
\Folio{170}{Kapitel 6}{lie-II-contents}{\PrintNumber{170}{170}}dass die Gleichungen der betreffenden Berührungstransformation zwischen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} z',\allowbreak{} x_1' \allowbreak{}\cdots x_n'$ allein nur die Relationen:
\begin{equation}\tag{30}
\Omega_{\varkappa}(z,\, x_1 \cdots x_n,\, z',\, x_1' \cdots x_n') = 0 \range{\varkappa = 1 \cdots q}
\end{equation}
und sonst keine Relationen weiter liefern. Wir wissen aber, dass es nur \textit{eine} Berührungstransformation giebt, bei welcher $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} z',\allowbreak{} x_1' \allowbreak{}\cdots x_n'$ blos durch die Relationen \hyperlink{lie-tg-II-de-Kap-6-Eq-30}{(30)} verknüpft sind, eben die Berührungstransformation, welche durch die Gleichungen \hyperlink{lie-tg-II-de-Kap-6-Eq-30}{(30)} definirt ist.

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{6}{8} \textit{Wählt man irgend $\infty^{n+1}$ Punktmannigfaltigkeiten des Raumes $z, x_1 \cdots x_n$ aus, deren Elemente $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ keine Relation von der Form: $\Phi(z,\,\allowbreak{} x,\,\allowbreak{} p) = 0$ befriedigen, und ordnet man diesen $\infty^{n+1}$ Mannigfaltigkeiten nach irgend einem Gesetze die $\infty^{n+1}$ Punkte des Raumes $z, x_1 \cdots x_n$ derart zu, dass jeder Mannigfaltigkeit \gesperrt{ein} Punkt entspricht und zwei verschiedenen Mannigfaltigkeiten auch zwei verschiedene Punkte entsprechen, so giebt es immer \gesperrt{eine} aber auch nur \gesperrt{eine} Berührungstransformation, welche jene $\infty^{n+1}$ Mannigfaltigkeiten derart in die Punkte des Raumes überführt, dass jede Mannigfaltigkeit in den ihr zugeordneten Punkt übergeht.}

Führt man auf zwei Element-$M_n$ des Raumes $z, x_1 \cdots x_n$, welche etwa $\infty^m$ Elemente gemein haben, eine Berührungstransformation dieses Raumes aus, so erhält man stets wieder zwei Element-$M_n$, welche $\infty^m$ Elemente gemein haben. Von dieser Bemerkung werden wir eine einfache, aber wichtige Anwendung machen.

Wir betrachten irgend eine $(n - m)$-fach ausgedehnte Punktmannigfaltigkeit $\mathsf{M}_{n-m}$ und einen auf ihr gelegenen Punkt $P$. Als Element-$M_n$ aufgefasst, haben die $\mathsf{M}_{n-m}$ und der Punkt $P$, wie man sich leicht überzeugt, gerade $\infty^m$ verschiedene Elemente gemein. Führen wir daher auf die $\mathsf{M}_{n-m}$ und auf den Punkt $P$ eine Berührungstransformation aus, so erhalten wir zwei Element-$M_n$, welche ebenfalls $\infty^m$ Elemente gemein haben. Das gilt für jeden Punkt der $\mathsf{M}_{n-m}$. Also:

\textit{Führt man auf die $\infty^{n-m}$ Punkte einer $(n - m)$-fach ausgedehnten Punktmannigfaltigkeit $\mathsf{M}_{n-m}$ des Raumes $z, x_1 \cdots x_n$ eine Berührungstransformation dieses Raumes aus, so erhält man $\infty^{n-m}$ Element-$M_n$, welche diejenige Element-$M_n$ umhüllen, in welche die $\mathsf{M}_{n-m}$ übergeht.}

Wir können umgekehrt alle Element-$M_n$ finden, welche bei einer vorgelegten Berührungstransformation in Element-$M_n$ übergehen, die als Punktgebilde gerade $(n - m)$-fach ausgedehnt sind. Bei der betreffenden Berührungstransformation gehen ja, wie wir wissen, $\infty^{n+1}$ verschiedene Element-$M_n$ in die Punkte des Raumes über. Wählen wir nun unter diesen $\infty^{n+1}$ Element-$M_n$ nach irgend einem Gesetze $\infty^{n-m}$ verschiedene aus, so müssen dieselben eine Element-$M_n$ umhüllen, die bei der Berührungstransformation in eine Element-$M_n$ übergeht, welche als Punktgebilde $(n - m)$-fach ausgedehnt ist. In dieser Weise findet man alle derartigen Element-$M_n$.

Die vorstehenden Betrachtungen entsprechen genau den analytischen Entwickelungen des \mbox{\hyperlink{lie-tg-II-de-Par-42}{§~42}}; sie zeigen überdies, dass man alle Lösungen der damals auftretenden partiellen Differentialgleichungen ohne Integration finden kann. Denn ist irgend eine Berührungstransformation:
\Folio{171}{Kapitel 7}{lie-II-contents}{\PrintNumber{171}{171}}
\hypertarget{lie-tg-II-de-Kap-6-Eq-31}{}
\begin{equation}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \range{i = 1 \cdots n} \tag{31}
\end{equation}
vorgelegt, so kann man aus ihr stets durch blose Eliminationen die Gleichungen:
\[
\Omega_{\varkappa}(z, x_1 \cdots x_n, z', x_1' \cdots x_n') = 0 \range{\varkappa = 1 \cdots q}
\]
finden, welche sie zwischen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} z',\allowbreak{} x_1' \allowbreak{}\cdots x_n'$ allein liefert. Hat man die Gleichungen: $\Omega_1 = 0,\allowbreak{} \allowbreak{}\cdots \Omega_q = 0$ gefunden, so kann man nach \mbox{\hyperlink{lie-tg-II-de-Kap-6-Satz-7}{Satz~7}}, \mbox{\hyperlink{lie-tg-II-de-S-168}{S.~168}} sofort diejenigen Mannigfaltigkeiten angeben, welche bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-6-Eq-31}{(31)} in die Punkte des Raumes übergehen. Wie wir eben gesehen haben, braucht man aber nur diese Mannigfaltigkeiten zu kennen, um im Stande zu sein, alle Mannigfaltigkeiten anzugeben, welche bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-6-Eq-31}{(31)} in Punktmannigfaltigkeiten von gegebener Dimensionenzahl übergehen.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{7}{Das Poissonsche Theorem, die Jacobische Identität und die Jacobische Integrationsmethode.}{Kapitel 7. Das Poissonsche Theorem, die Jacobische Identität und die Jacobische Integrationsmethode.}

Wir stellen in diesem Kapitel einige wichtige von \textit{Poisson} und \textit{Jacobi} herrührende Theorien zusammen, welche im Folgenden häufig Anwendung finden.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{44}

Von dem Klammersymbole:
\[
(\varphi, \psi) = \sum_{1}^{n}{}^{\nu}\left(\frac{\partial \varphi}{\partial p_{\nu}} \frac{\partial \psi}{\partial x_{\nu}} - \frac{\partial \varphi}{\partial x_{\nu}} \frac{\partial \psi}{\partial p_{\nu}}\right)
\]
gilt der wichtige

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{7}{1} \textit{Sind $u, v, w$ drei ganz beliebige Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$, so besteht die Identität:}
\hypertarget{lie-tg-II-de-Kap-7-Eq-1}{}
\begin{equation}
\bigl((u, v)\,w\bigr) + \bigl((v, w)\,u\bigr) + \bigl((w, u)\,v\bigr) \equiv 0. \tag{1}
\end{equation}

Wir beweisen die Gültigkeit dieser Identität zunächst für den besonderen Fall, dass die Function $w$ sich auf eine der Grössen $x_i$ oder $p_i$ reducirt.

Aus
\[
(u, v) \equiv \sum_{1}^{n}{}^{\nu}\left(\frac{\partial u}{\partial p_{\nu}} \frac{\partial v}{\partial x_{\nu}} - \frac{\partial u}{\partial x_{\nu}} \frac{\partial v}{\partial p_{\nu}}\right)
\]
ergiebt sich:
\begin{align*}
\bigl((u, v)\,x_i\bigr) \equiv \frac{\partial(u, v)}{\partial p_i} \equiv{} & \sum_{1}^{n}{}^{\nu}\left(\frac{\partial^2 u}{\partial p_{\nu}\,\partial p_i} \frac{\partial v}{\partial x_{\nu}} - \frac{\partial^2 u}{\partial x_{\nu}\,\partial p_i} \frac{\partial v}{\partial p_{\nu}}\right) + \\
{}+{} & \sum_{1}^{n}{}^{\nu}\left(\frac{\partial u}{\partial p_{\nu}} \frac{\partial^2 v}{\partial x_{\nu}\,\partial p_i} - \frac{\partial u}{\partial x_{\nu}} \frac{\partial^2 v}{\partial p_{\nu}\,\partial p_i}\right),
\end{align*}
\Folio{172}{Kapitel 7}{lie-II-contents}{\PrintNumber{172}{172}}also bekommen wir:
\begin{align*}
\bigl((u, v)\,x_i\bigr) &\equiv \left(\frac{\partial u}{\partial p_i}, v\right) + \left(u, \frac{\partial v}{\partial p_i}\right) \\
&\equiv \bigl((u, x_i)\,v\bigr) + \bigl(u\,(v, x_i)\bigr),
\end{align*}
das aber ist eben die Identität \hyperlink{lie-tg-II-de-Kap-7-Eq-1}{(1)} für den besonderen Fall: $w = x_i$.

Genau in derselben Weise sieht man ein, dass die Identität \hyperlink{lie-tg-II-de-Kap-7-Eq-1}{(1)} auch für $w = p_i$ richtig ist.

Um nun die Allgemeingültigkeit von \hyperlink{lie-tg-II-de-Kap-7-Eq-1}{(1)} zu beweisen, verfahren wir so:

Ist:
\begin{align*}
A(f) &= \sum_{1}^{m}{}^{\mu} \eta_{\mu}(y_1 \cdots y_m)\frac{\partial f}{\partial y_{\mu}} \\
B(f) &= \sum_{1}^{m}{}^{\mu} \xi_{\mu}(y_1 \cdots y_m)\frac{\partial f}{\partial y_{\mu}},
\end{align*}
so gilt die bekannte Gleichung:
\[
A\bigl(B(f)\bigr) - B\bigl(A(f)\bigr) = \sum_{1}^{m}{}^{\mu} \bigl(A(\xi_{\mu}) - B(\eta_{\mu})\bigr)\frac{\partial f}{\partial y_{\mu}}
\]
Setzen wir daher:
\begin{align*}
(u, w) &= \sum_{1}^{n}{}^{\nu}\left(\frac{\partial u}{\partial p_{\nu}} \frac{\partial w}{\partial x_{\nu}} - \frac{\partial u}{\partial x_{\nu}} \frac{\partial w}{\partial p_{\nu}}\right) = A(w) \\
(v, w) &= \sum_{1}^{n}{}^{\nu}\left(\frac{\partial v}{\partial p_{\nu}} \frac{\partial w}{\partial x_{\nu}} - \frac{\partial v}{\partial x_{\nu}} \frac{\partial w}{\partial p_{\nu}}\right) = B(w),
\end{align*}
so kommt:
\begin{align*}
\bigl(u(v, w)\bigr) - \bigl(v(u, w)\bigr) &= A\bigl(B(w)\bigr) - B\bigl(A(w)\bigr) \\
&\equiv \sum_{1}^{n}{}^{\nu}\left\{\left(u, \frac{\partial v}{\partial p_{\nu}}\right) - \left(v, \frac{\partial u}{\partial p_{\nu}}\right)\right\}\frac{\partial w}{\partial x_{\nu}} - \\
&- \sum_{1}^{n}{}^{\nu}\left\{\left(u, \frac{\partial v}{\partial x_{\nu}}\right) - \left(v, \frac{\partial u}{\partial x_{\nu}}\right)\right\}\frac{\partial w}{\partial p_{\nu}}.
\end{align*}
Nun aber ist, wie wir oben gesehen haben:
\[
\left(u, \frac{\partial v}{\partial p_{\nu}}\right) - \left(v, \frac{\partial u}{\partial p_{\nu}}\right) \equiv \frac{\partial(u, v)}{\partial p_{\nu}}
\]
und natürlich auch:
\[
\left(u, \frac{\partial v}{\partial x_{\nu}}\right) - \left(v, \frac{\partial u}{\partial x_{\nu}}\right) \equiv \frac{\partial(u, v)}{\partial x_{\nu}},
\]
also ergiebt sich:
\[
\bigl(u(v, w)\bigr) - \bigl(v(u, w)\bigr) \equiv \sum_{1}^{n}{}^{\nu}\left\{\frac{\partial(u, v)}{\partial p_{\nu}} \frac{\partial w}{\partial x_{\nu}} - \frac{\partial(u, v)}{\partial x_{\nu}} \frac{\partial w}{\partial p_{\nu}}\right\}
\]
\Folio{173}{Kapitel 7}{lie-II-contents}{\PrintNumber{173}{173}}oder:
\hypertarget{lie-tg-II-de-Kap-7-Eq-1p}{}
\begin{equation}
\bigl(u(v, w)\bigr) - \bigl(v(u, w)\bigr) \equiv \bigl((u, v)\,w\bigr), \tag{1$'$}
\end{equation}
wovon die Identität:
\begin{equation}
\bigl((u, v)\,w\bigr) + \bigl((v, w)\,u\bigr) + \bigl((w, u)\,v\bigr) \equiv 0 \tag{1}
\end{equation}
nur eine andere Schreibart ist.

Die wichtige Identität \hyperlink{lie-tg-II-de-Kap-7-Eq-1}{(1)} ist zuerst von \textit{Jacobi} bewiesen worden und zwar in der soeben entwickelten Weise. Wir nennen sie daher kurz die \textit{Jacobische Identität}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{45}

Aus der Jacobischen Identität folgt unmittelbar das berühmte Theorem, welches nach seinem Entdecker \textit{Poisson} benannt ist und welches folgendermassen lautet:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{7}{2} \textit{Sind $v$ und $w$ zwei beliebige Lösungen der linearen partiellen Differentialgleichung:}
\[
(u, f) = \sum_{1}^{n}{}^{\nu}\left(\frac{\partial u}{\partial p_{\nu}} \frac{\partial f}{\partial x_{\nu}} - \frac{\partial u}{\partial x_{\nu}} \frac{\partial f}{\partial p_{\nu}}\right) = 0,
\]
\textit{so ist stets auch $(v, w)$ eine Lösung dieser Differentialgleichung.}

In der That, unter den Voraussetzungen des Satzes ist:
\[
(u, v) \equiv 0, \quad (u, w) \equiv 0,
\]
folglich ergiebt sich aus der Identität \hyperlink{lie-tg-II-de-Kap-7-Eq-1}{(1)}, dass der Ausdruck $\bigl((v,\allowbreak{} w)\,u\bigr) \equiv -\bigl(u(v,\allowbreak{} w)\bigr)$ identisch verschwindet, womit der Satz bewiesen ist.

\textit{Poisson} hat sein Theorem bereits im Anfange dieses Jahrhunderts veröffentlicht; es ist demnach älter als die Jacobische Identität, die erst aus \textit{Jacobi}'s Nachlasse veröffentlicht worden ist.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{46}

Es seien $u_1 \cdots u_r$ irgend $r$ solche unabhängige Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche paarweise in der Beziehung $(u_i,\allowbreak{} u_{\varkappa}) \equiv 0$ stehen.

Betrachten wir nun die $r$ linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-II-de-Kap-7-Eq-2}{}
\begin{equation}
A_1(f) = (u_1, f) = 0, \cdots A_r(f) = (u_r, f) = 0, \tag{2}
\end{equation}
so erkennen wir zunächst, dass dieselben von einander unabhängig sind, denn aus der Unabhängigkeit der Functionen $u_1 \cdots u_r$ von einander folgt augenscheinlich, dass nicht alle $r$-reihigen Determinanten der Matrix:
\Folio{174}{Kapitel 7}{lie-II-contents}{\PrintNumber{174}{174}}\[
\left|\begin{array}{cccccccccc}
\dfrac{\partial u_1}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial u_1}{\partial x_n} & \dfrac{\partial u_1}{\partial p_1} & \cdot & \cdot & \cdot & \dfrac{\partial u_1}{\partial p_n} \\[10pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[6pt]
\dfrac{\partial u_r}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial u_r}{\partial x_n} & \dfrac{\partial u_r}{\partial p_1} & \cdot & \cdot & \cdot & \dfrac{\partial u_r}{\partial p_n}
\end{array}\right|
\]
identisch verschwinden und darin liegt eben die Unabhängigkeit der Gleichungen \hyperlink{lie-tg-II-de-Kap-7-Eq-2}{(2)}.

Weiter ergiebt sich:
\[
A_{\varkappa}\bigl(A_j(f)\bigr) - A_j\bigl(A_{\varkappa}(f)\bigr) \equiv \bigl(u_{\varkappa}(u_j, f)\bigr) - \bigl(u_j(u_{\varkappa}, f)\bigr),
\]
hier aber erhält die rechte Seite wegen der Identität \hyperlink{lie-tg-II-de-Kap-7-Eq-1}{(1)} oder \hyperlink{lie-tg-II-de-Kap-7-Eq-1p}{(1$'$)} die Form: $\bigl((u_{\varkappa},\allowbreak{} u_j)\,f\bigr)$, sie verschwindet also identisch und wir bekommen:
\[
A_{\varkappa}\bigl(A_j(f)\bigr) - A_j\bigl(A_{\varkappa}(f)\bigr) \equiv 0 \range{\varkappa, j = 1 \cdots r}.
\]
Es bilden daher die Gleichungen \hyperlink{lie-tg-II-de-Kap-7-Eq-2}{(2)} ein $r$-gliedriges vollständiges System. Somit gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{7}{3} \textit{Stehen die $r$ unabhängigen Functionen $u_1 \cdots u_r$ der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ paarweise in den Beziehungen: $(u_i,\allowbreak{} u_{\varkappa}) \equiv 0$, so bilden die $r$ linearen partiellen Differentialgleichungen:}
\begin{equation}
(u_1, f) = 0, \cdots (u_r, f) = 0 \tag{2}
\end{equation}
\textit{ein $r$-gliedriges vollständiges System.}

Das vollständige System \hyperlink{lie-tg-II-de-Kap-7-Eq-2}{(2)} besitzt nach der Theorie der linearen partiellen Differentialgleichungen gerade $2n - r$ unabhängige Lösungen; $r$ unabhängige Lösungen sind insbesondere $u_1 \cdots u_r$ selbst.

Ist nun $u_{r+1}$ irgend eine von $u_1 \cdots u_r$ unabhängige Lösung des Systems \hyperlink{lie-tg-II-de-Kap-7-Eq-2}{(2)}, so bilden nach dem eben bewiesenen Satze die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-7-Eq-3}{}
\begin{equation}
(u_1, f) = 0, \cdots (u_r, f) = 0, \quad (u_{r+1}, f) = 0 \tag{3}
\end{equation}
ein $(r + 1)$-gliedriges vollständiges System mit $2n - r - 1$ unabhängigen Lösungen, von denen $r + 1$ unabhängige bekannt sind, nämlich $u_1 \cdots u_{r+1}$. Ist $u_{r+2}$ eine von $u_1 \cdots u_{r+1}$ unabhängige Lösung des Systems \hyperlink{lie-tg-II-de-Kap-7-Eq-3}{(3)}, so bilden wiederum die Gleichungen:
\[
(u_1, f) = 0, \cdots (u_{r+2}, f) = 0
\]
ein $(r + 2)$-gliedriges vollständiges System und so weiter.

Demnach kann man durch Bestimmung je einer Lösung eines $r$-gliedrigen, eines $(r + 1)$-gliedrigen, $\cdots$ eines $(n - 1)$-gliedrigen vollständigen Systems $n - r$ Functionen $u_{r+1} \cdots u_n$ finden, welche unter einander und von $u_1 \cdots u_r$ unabhängig und so beschaffen sind, dass alle Ausdrücke $(u_i,\allowbreak{} u_{\varkappa})\ {\scriptstyle(i,\allowbreak{} \varkappa = 1 \allowbreak{}\cdots n)}$ identisch verschwinden. Die $n$ Gleichungen:
\Folio{175}{Kapitel 7}{lie-II-contents}{\PrintNumber{175}{175}}\[
(u_1, f) = 0, \cdots (u_n, f) = 0
\]
bilden dann natürlich ein $n$-gliedriges vollständiges System mit $n$ unabhängigen Lösungen, eben $u_1 \cdots u_n$.

Sind $u_{r+1} \cdots u_n$ gefunden, so kann man nach \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-11}{Satz~11}}, \mbox{\hyperlink{lie-tg-II-de-S-129}{S.~129}} durch eine Quadratur eine Function $\Omega(x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n)$ bestimmen, welche die $n$ Gleichungen:
\[
[z + \Omega(x, p), u_i] = 0 \range{i = 1 \cdots n}
\]
identisch befriedigt und es liefern alsdann, wie in \mbox{\hyperlink{lie-tg-II-de-Kap-4}{Kap.~4}}, \mbox{\hyperlink{lie-tg-II-de-S-101}{S.~101}} f. auseinandergesetzt wurde, die Gleichungen:
\begin{gather*}
u_1(x, p) = a_1, \cdots u_r(x, p) = a_r, \quad u_{r+1}(x, p) = C_1, \cdots u_n(x, p) = C_{n-r} \\
z + \Omega(x, p) = C
\end{gather*}
mit den $n + 1$ willkürlichen Constanten $a_1 \cdots a_r$, $C_1 \cdots C_{n-r}$, $C$ eine vollständige Lösung für eine jede unter den $r$ partiellen Differentialgleichungen:
\[
u_1(x_1 \cdots x_n, p_1 \cdots p_n) = a_1, \cdots u_r(x_1 \cdots x_n, p_1 \cdots p_n) = a_r;
\]
das gilt für alle Werthe der Constanten $a_1 \cdots a_r$.

Wir wollen dieses Ergebniss für den besonders wichtigen Fall $r = 1$ aussprechen, also für den Fall einer einzigen partiellen Differentialgleichung von der Form:
\[
u(x_1 \cdots x_n, p_1 \cdots p_n) = a.
\]

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{7}{4} \textit{Jede partielle Differentialgleichung erster Ordnung von der Form:}
\[
u(x_1 \cdots x_n, p_1 \cdots p_n) = a
\]
\textit{besitzt vollständige Lösungen. Zur Bestimmung einer solchen vollständigen Lösung gelangt man durch Integration mehrerer vollständiger Systeme.}

Die in diesem Paragraphen entwickelte Integrationstheorie ist eine \textit{Verallgemeinerung} von \textit{Jacobi}'s Integrationsmethode der partiellen Differentialgleichungen erster Ordnung. \textit{Jacobi} führt die \textit{unnöthige Beschränkung} ein, dass die $n$ Functionen $u_1 \allowbreak{}\cdots u_r \allowbreak{}\cdots u_n$ in Bezug auf $p_1 \cdots p_n$ unabhängig sein sollen.\EDNote{fn51}{175}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, März 1873.}

Die obenstehenden Entwickelungen geben einen neuen und einfacheren Beweis eines auf Seite 97 aufgestellten Satzes. Sind nämlich $u_1 \cdots u_n$ unabhängige Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche paarweise in der Beziehung: $(u_i,\allowbreak{} u_{\varkappa}) = 0$ stehen, so bilden die Gleichungen:
\[
(u_1, f) = 0, \cdots (u_n, f) = 0
\]
\Folio{176}{Kapitel 7}{lie-II-contents}{\PrintNumber{176}{176}}ein $n$-gliedriges vollständiges System mit gerade $n$ unabhängigen Lösungen, nämlich $u_1 \cdots u_n$. Hiermit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{7}{5} \textit{Stehen $m$ unabhängige Functionen $u_1 \cdots u_m$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$ paarweise in den Beziehungen $(u_i,\allowbreak{} u_\varkappa) = 0$, so ist $m$ nicht grösser als $n$.}

\par\Needspace{14\baselineskip}
\LieAbtheilung{lie-tg-II-de}{II}{Invariantentheorie der Berührungstransformationen.}{Abtheilung II. Invariantentheorie der Berührungstransformationen.}

Führt man auf gegebene Functionen: $F_1 \cdots F_m$ der Veränderlichen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-7-Eq-A}{}
\begin{equation}
\tag{A}
z' = Z(z, x, p),\; x'_i = X_i(z, x, p),\; p'_i = P_i(z, x, p) \range{i = 1 \cdots n}
\end{equation}
in diesen Veränderlichen aus, so erhält man gewisse neue Functionen: $\Phi_1 \cdots \Phi_m$ der neuen Veränderlichen: $z'$, $x'_1 \cdots x'_n$, $p'_1 \cdots p'_n$.

Man kann sich nun die Aufgabe stellen, diejenigen Eigenschaften des gegebenen Functionensystems: $F_1 \cdots F_m$ zu finden, welche gegenüber allen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-7-Eq-A}{(A)} invariant bleiben, oder, was auf dasselbe hinauskommt: Man kann nach den Kriterien fragen, vermöge deren sich entscheiden lässt, ob es eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-7-Eq-A}{(A)} giebt, welche die $m$ vorgelegten Functionen: $F_1 \cdots F_m$ von den $z$, $x$, $p$ bezüglich in $m$ gegebene Functionen: $\Psi_1 \cdots \Psi_m$ von den $z'$, $x'$, $p'$ überführt.

Die Erledigung dieser wichtigen Aufgabe ist eines der Hauptergebnisse der gegenwärtigen Abtheilung. Wir gehen dabei, weil es so am zweckmässigsten ist, folgendermassen zu Werke:

Zunächst beschränken wir uns auf den Fall, dass die $m$ vorgelegten Functionen: $F_1 \cdots F_m$ blos von $x_1 \cdots x_n$, $p_1 \cdots p_n$ abhängen und suchen die invarianten Eigenschaften dieses Functionensystems gegenüber allen Berührungstransformationen von der besonderen Form:
\hypertarget{lie-tg-II-de-Kap-7-Eq-B}{}
\begin{equation}
\tag{B}
z' = z + \Omega(x, p),\; x'_i = X_i(x, p),\; p'_i = P_i(x, p) \range{i = 1 \cdots n},
\end{equation}
das heisst, wir suchen die Kriterien dafür, ob sich $m$ gegebene Functionen $F_1 \cdots F_m$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$ durch eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-7-Eq-B}{(B)} in $m$ gegebene Functionen $\Psi_1 \cdots \Psi_m$ von $x'_1 \cdots x'_n$, $p'_1 \cdots p'_n$ überführen lassen.

Sodann treffen wir eine noch weitergehende Beschränkung, indem wir die entsprechende Untersuchung für solche Functionen von $x_1 \cdots x_n$,
\Folio{177}{Kapitel 7}{lie-II-contents}{\PrintNumber{177}{177}}$p_1 \cdots p_n$, welche in den $p$ \textit{homogen} sind, und für \textit{homogene} Berührungstransformation durchführen\Sic{2-A177}; wir denken uns also $m$ in den $p$ homogene Functionen: $F_1 \cdots F_m$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$ vorgelegt und suchen die Kriterien dafür, ob sich $F_1 \cdots F_m$ durch eine homogene Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-7-Eq-C}{}
\begin{equation}
\tag{C}
x'_i = X_i(x, p),\; p'_i = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
in $m$ gegebene in den $p'$ homogene Functionen: $\Psi_1 \cdots \Psi_m$ von $x'_1 \cdots x_n$\Sic{2-K058}, $p'_1 \cdots p'_n$ überführen lassen.

Durch die Lösung dieser letzten Aufgabe ist dann die zu Anfang gestellte allgemeine Aufgabe von selbst erledigt.

Das eben Gesagte giebt in grossen Zügen den Weg an, welchen wir in der gegenwärtigen Abtheilung verfolgen. Aber die Erledigung der erwähnten allgemeinen Aufgabe ist keineswegs das Einzige, was in dieser Abtheilung geleistet wird. Im Gegentheil, die Hülfstheorien, welche zur Erreichung dieses einen Zieles entwickelt werden, besitzen auch an und für sich schon eine hervorragende Bedeutung. Als besonders wichtig ist zu nennen der Begriff „\textit{Functionengruppe},“ dessen Zusammenhang mit dem allgemeinen Begriffe „\textit{Transformationsgruppe}“ später (in \hyperlink{lie-tg-II-de-Abth-III}{Abtheilung~3}) erörtert wird.\EDNote{fn52}{177}{*)}{Die in dieser Abtheilung dargestellte Invariantentheorie der Berührungstransformationen wurde begründet in den Verhandlungen der Gesellschaft der Wissenschaften zu Christiania 1872 und 1873 durch die Abhandlungen „Zur Invariantentheorie der Berührungstransformationen“, „Ueber partielle Differentialgleichungen erster Ordnung“ und „Partielle Differentialgleichungen erster Ordnung, in denen die unbekannte Function explicite vorkommt“ von \gesperrt{Sophus Lie}. Der Inhalt dieser Arbeiten ist ohne wesentliche Aenderung reproducirt in den Mathematischen Annalen, Bd.~VIII, 1874, in der Abhandlung: „Begründung einer Invariantentheorie der Berührungstransformationen“.}

Erwähnt möge noch werden, dass das allgemeine Problem, welches in dieser Abtheilung für beliebige Functionen von $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ erledigt wird, noch einer Verallgemeinerung fähig ist. Zu dieser Verallgemeinerung gelangt man, wenn man die Grössen $p_1 \cdots p_n$ als die Ableitungen:
\[
p_1 = \frac{\partial z}{\partial x_1},\; \cdots\; p_n = \frac{\partial z}{\partial x_n}
\]
von $z$ nach $x_1 \cdots x_n$ deutet. Es liegt nämlich nahe, sich $m$ Functionen $F_1 \cdots F_m$ von $z$, $x_1 \cdots x_n$ und von den Ableitungen erster, zweiter, $\cdots$ $s$-ter Ordnung des $z$ gegeben zu denken und zu fragen, unter welchen Bedingungen es eine Berührungstransformation in $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ giebt, welche $F_1 \cdots F_m$ in $m$ vorgelegte Functionen $\Psi_1 \cdots \Psi_m$ von $z'$, $x'_1 \cdots x'_n$ und von den Ableitungen des $z'$ nach $x'_1 \cdots x'_n$
\Folio{178}{Kapitel 8}{lie-II-contents}{\PrintNumber{178}{178}}überführt. Man kann sogar noch weiter gehen und statt der beiden \textit{Functionen}systeme: $F_1 \cdots F_m$ und $\Psi_1 \cdots \Psi_m$ sich zwei \textit{Gleichungen}systeme gegeben denken und nun die Frage stellen, ob und wann das eine Gleichungensystem durch eine Berührungstransformation in das andere übergeführt werden kann.\EDNote{fn53}{178}{*)}{Lie, Kurzes Resumé mehrerer neuer Theorien, Verh.~d.~Ges.~d.~W.~zu Christiania, 3.~Mai 1872; vgl.~auch Math.~Ann.~Bd.~VIII, S.~217; Bd.~XVI, S.~526; Bd.~XXIV.}

Derartige allgemeinere Aufgaben zu erledigen, liegt nicht in dem Plane dieses Werkes; dieselben sollen daher hier nicht behandelt werden.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{8}{Functionengruppen und ihre ausgezeichneten Functionen.}{Kapitel 8. Functionengruppen und ihre ausgezeichneten Functionen.}

In Uebereinstimmung mit dem, was wir in der Einleitung der gegenwärtigen Abtheilung gesagt haben, beginnen wir damit, nach allen invarianten Eigenschaften zu fragen, welche ein System von $m$ Functionen $F_1 \cdots F_m$ der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ gegenüber allen Berührungstransformationen von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-8-Eq-1}{}
\begin{equation}
\tag{1}
z' = z + \Omega(x, p),\; x'_i = X_i(x, p),\; p'_i = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
besitzt. Bei der Inangriffnahme dieser Frage werden wir sogleich auf den wichtigen Begriff \textit{Functionengruppe} geführt, dessen Theorie in diesem und im nächsten Kapitel entwickelt werden soll. Auf Grund der gewonnenen Theorie werden wir dann in \mbox{\hyperlink{lie-tg-II-de-Kap-10}{Kapitel~10}} ohne Schwierigkeit die invarianten Eigenschaften eines beliebigen Functionensystems: $F_1(x,\allowbreak{} p) \allowbreak{}\cdots F_m(x,\allowbreak{} p)$ angeben können.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{47}

Es seien $F_1 \cdots F_m$ irgend welche Functionen der Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$. Führen wir auf $F_1 \cdots F_m$ eine Berührungstransformation von der Gestalt \hyperlink{lie-tg-II-de-Kap-8-Eq-1}{(1)} aus, so erhalten wir gewisse neue Functionen: $\Phi_1 \cdots \Phi_m$ der neuen Veränderlichen: $x'_1 \cdots x'_n$, $p'_1 \cdots p'_n$. Wegen der Eigenschaften des Klammersymbols wird zu gleicher Zeit (s.~\mbox{\hyperlink{lie-tg-II-de-S-131}{S.~131}}):
\[
(F_\mu F_\nu)_{xp} = (\Phi_\mu \Phi_\nu)_{x'p'} \range{\mu, \nu = 1 \cdots m}.
\]
Hierin liegt, dass jeder der Ausdrücke $(F_\mu F_\nu)_{xp}$ allen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-8-Eq-1}{(1)} gegenüber eine \textit{Invariante des Functionensystems:} $F_1 \cdots F_m$ ist.

\Folio{179}{Kapitel 8}{lie-II-contents}{\PrintNumber{179}{179}}
Was die Beschaffenheit der Ausdrücke $(F_\mu F_\nu)_{xp}$ anbetrifft, so sind zwei verschiedene Fälle denkbar: Entweder nämlich lassen sich alle $(F_\mu F_\nu)_{xp}$ als Functionen von $F_1 \cdots F_m$ allein darstellen oder eine solche Darstellung ist nicht möglich. Liegt der zweite Fall vor, so denken wir uns die Functionen $(F_\mu F_\nu)_{xp}$ zu den Functionen $F_1 \cdots F_m$ hinzugefügt und erhalten so ein neues Functionensystem: $F_1 \cdots F_m$, $F_{m+1} \cdots F_q$. Lassen sich jetzt immer noch nicht alle $(F_i F_\varkappa)$ {\footnotesize $(i,\allowbreak{} \varkappa = 1 \allowbreak{}\cdots q)$} durch $F_1 \cdots F_q$ allein ausdrücken, so fügen wir alle Functionen $(F_\pi F_\varrho)$ {\footnotesize $(\pi = 1 \allowbreak{}\cdots q;\; \varrho = m + 1 \allowbreak{}\cdots q)$} zu $F_1 \cdots F_q$ hinzu und erhalten abermals ein neues Functionensystem. In dieser Weise fahren wir fort. Weil es nun blos $2n$ von einander unabhängige Functionen der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ giebt, so müssen wir auf dem angegebenen Wege schliesslich nach einer endlichen Anzahl von Operationen auf ein Functionensystem: $F_1 \cdots F_r$ {\footnotesize $(r \geqq m)$} stossen, welches so beschaffen ist, dass alle $(F_i F_\varkappa)$ {\footnotesize $(i,\allowbreak{} \varkappa = 1 \allowbreak{}\cdots r)$} sich als Functionen von $F_1 \cdots F_r$ allein darstellen lassen.

Es liegt daher nahe sich zunächst auf die Betrachtung solcher Functionensysteme: $F_1 \cdots F_r$ zu beschränken, für welche bereits alle $(F_\mu F_\nu)$ {\footnotesize $(\mu,\allowbreak{} \nu = 1 \allowbreak{}\cdots r)$} durch $F_1 \cdots F_r$ allein ausgedrückt werden können. Zweckmässig wird man dabei noch die Voraussetzung einführen, dass $F_1 \cdots F_r$ von einander unabhängig sind; denn wären zum Beispiel blos $F_1 \cdots F_l$ von einander unabhängig und $F_{l+1} \cdots F_r$ Functionen von $F_1 \cdots F_l$ allein, so würden alle $(F_i F_\varkappa)$ {\footnotesize $(i,\allowbreak{} \varkappa = 1 \allowbreak{}\cdots m)$\Sic{2-K059}} sich durch $F_1 \cdots F_l$ allein ausdrücken lassen, so dass man $F_{l+1} \cdots F_r$ jedenfalls zunächst ganz ausser Betracht lassen könnte.

Wir denken uns demzufolge $r$ unabhängige Functionen $F_1 \cdots F_r$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$ vorgelegt, welche so beschaffen sind, dass alle $(F_\mu F_\nu)_{xp}$ sich als Functionen von $F_1 \cdots F_r$ allein darstellen lassen:
\[
(F_\mu F_\nu)_{xp} = w_{\mu\nu}(F_1 \cdots F_r) \range{\mu, \nu = 1 \cdots r}.
\]

Sind $U(F_1 \cdots F_r)$ und $V(F_1 \cdots F_r)$ irgend zwei Functionen von $F_1 \cdots F_r$ allein, so ergiebt sich:
\begin{align*}
(UV)_{xp} &= \sum_{\mu\nu}^{1 \ldots r} \frac{\partial U}{\partial F_\mu} \frac{\partial V}{\partial F_\nu} (F_\mu F_\nu)_{xp} \\
          &= \sum_{\mu\nu}^{1 \ldots r} \frac{\partial U}{\partial F_\mu} \frac{\partial V}{\partial F_\nu} w_{\mu\nu}(F_1 \cdots F_r),
\end{align*}
es wird also $(UV)_{xp}$ stets wieder eine Function von $F_1 \cdots F_r$ allein. Wir sehen hieraus, dass unter den gemachten Voraussetzungen der Inbegriff aller Functionen von $F_1 \cdots F_r$ die folgende charakteristische
\Folio{180}{Kapitel 8}{lie-II-contents}{\PrintNumber{180}{180}}Eigenschaft besitzt: combinirt man irgend zwei Functionen, welche dem Inbegriff angehören, durch Klammeroperation, so erhält man stets wieder eine dem Inbegriff angehörige Function.

Statt nun das Functionensystem $F_1 \cdots F_r$ an und für sich zu untersuchen, werden wir uns zunächst mit dem Inbegriffe aller Functionen von $F_1 \cdots F_r$ beschäftigen. Wir bezeichnen diesen Inbegriff von Functionen als eine \textit{Functionengruppe} und nennen diese Functionengruppe \textit{$r$-gliedrig}, weil sie durch die $r$ von einander unabhängigen Functionen: $F_1 \cdots F_r$ bestimmt ist. Also:

\textit{Sind $r$ unabhängige Functionen $F_1 \cdots F_r$ der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ so beschaffen, dass jedes $(F_\mu F_\nu)_{xp}$ {\footnotesize $(\mu,\allowbreak{} \nu = 1 \allowbreak{}\cdots r)$} sich als Function von $F_1 \cdots F_r$ allein darstellen lässt, so bestimmen sie eine $r$-gliedrige Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$. Diese Functionengruppe selbst besteht aus dem Inbegriff aller Functionen von $F_1 \cdots F_r$.}\EDNote{fn54}{180}{*)}{Lie, Verhandlungen der Ges.~d.~W.~zu Christiania, Decbr.~1872 und März 1873.}

Bestimmen die unabhängigen Functionen: $F_1 \cdots F_r$ eine $r$-gliedrige Functionengruppe, so sagen wir wohl auch kurz: \textit{die Functionengruppe:} $F_1 \cdots F_r$. Andererseits lassen wir zuweilen das Wort „Functionen“ weg und reden einfach von „Gruppen“ statt von „Functionengruppen“, doch thun wir das nur so lange, als nicht von Transformationsgruppen die Rede ist.

Wir stellen zunächst einige naheliegende Bemerkungen über Functionengruppen zusammen.

Bestimmen $F_1 \cdots F_r$ eine $r$-gliedrige Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ und sind $\Phi_1 \cdots \Phi_r$ irgend welche unabhängige Functionen von $F_1 \cdots F_r$, so lassen sich alle $(\Phi_i \Phi_\varkappa)_{xp}$ zunächst durch $F_1 \cdots F_r$ und demnach auch durch $\Phi_1 \cdots \Phi_r$ allein ausdrücken. In Folge dessen bestimmen $\Phi_1 \cdots \Phi_r$ ihrerseits eine $r$-gliedrige Functionengruppe, aber augenscheinlich ebendieselbe Functionengruppe, welche $F_1 \cdots F_r$ bestimmen. Die beiden Functionensysteme: $F_1 \cdots F_r$ und $\Phi_1 \cdots \Phi_r$ müssen daher als zwei verschiedene Darstellungsformen einer und derselben Functionengruppe aufgefasst werden.

Aus diesem Grunde \textit{bezeichnen wir jedes System von $r$ unabhängigen Functionen einer $r$-gliedrigen Functionengruppe als eine Form der betreffenden Gruppe.} Solcher Formen kann die Gruppe natürlich unbegränzt viele erhalten.

Bilden die $r$ unabhängigen Functionen $F_1 \cdots F_r$ ein $r$-gliedriges
\Folio{181}{Kapitel 8}{lie-II-contents}{\PrintNumber{181}{181}}Involutionssystem, so sind alle $(F_i F_\varkappa) \equiv 0$ und $F_1 \cdots F_r$ bestimmen daher eine $r$-gliedrige Functionengruppe. Es ist klar, dass alle Functionen dieser Gruppe paarweise in Involution liegen und dass jede Form der Gruppe ein $r$-gliedriges Involutionssystem ist.

Hat man $s$ Functionen $F_1 \cdots F_s$ der $x, p$, welche so beschaffen sind, dass jedes $(F_i F_\varkappa)$ {\scriptsize$(i,\allowbreak{} \varkappa = 1 \allowbreak{}\cdots s)$} sich durch $F_1 \cdots F_s$ allein ausdrücken lässt, giebt es aber unter diesen $s$ Functionen blos $r$ von einander unabhängige, etwa $F_1 \cdots F_r$, während $F_{r+1} \cdots F_s$ Functionen von $F_1 \cdots F_r$ allein sind, so leuchtet ein, dass $F_1 \cdots F_r$ eine $r$-gliedrige Functionengruppe bestimmen, welcher auch $F_{r+1} \cdots F_s$ angehören.

Bestimmen $F_1 \cdots F_r$ eine $r$-gliedrige Functionengruppe und $l$ unabhängige Functionen der $F$, etwa:
\[
\varphi_1 = \mathfrak{F}_1(F_1 \cdots F_r), \ \cdots \ \varphi_l = \mathfrak{F}_l(F_1 \cdots F_r)
\]
eine $l$-gliedrige, so nennen wir die $l$-gliedrige Functionengruppe eine \textit{Untergruppe} der $r$-gliedrigen.

Liegen zwei Functionengruppen: $F_1 \cdots F_r$ und $\Psi_1 \cdots \Psi_l$ in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ vor, so ist denkbar, dass es Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$ giebt, welche beiden Gruppen gleichzeitig angehören. Wir wollen annehmen, dass es gerade $h$ unabhängige Functionen: $\chi_1 \cdots \chi_h$ von dieser Beschaffenheit giebt, so dass also jede Function, welche sowohl der Gruppe: $F_1 \cdots F_r$, als der Gruppe: $\Psi_1 \cdots \Psi_l$ angehört, sich als Function von $\chi_1 \cdots \chi_h$ allein darstellen lässt. Dann gehört auch jede Function $(\chi_\varkappa \chi_j)$ den vorgelegten Functionengruppen an und lässt sich in Folge dessen durch $\chi_1 \cdots \chi_h$ allein ausdrücken, das heisst: $\chi_1 \cdots \chi_h$ bestimmen ihrerseits eine $h$-gliedrige Functionengruppe. Dieses Ergebniss drücken wir folgendermassen aus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{8}{1} \textit{Die gemeinsamen Functionen zweier Functionengruppen bilden ihrerseits eine Functionengruppe.}

Es seien $F_1 \cdots F_r$ solche unabhängige Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche eine $r$-gliedrige Functionengruppe bestimmen, welche daher in Beziehungen von der Form:
\[
(F_\mu F_\nu)_{xp} = w_{\mu\nu}(F_1 \cdots F_r) \range{\mu, \nu = 1 \cdots r}
\]
stehen. Führt man nun auf $F_1 \cdots F_r$ eine Berührungstransformation von der Form:
\begin{gather}
z' = z + \Omega(x, p),\ x'_i = X_i(x, p),\ p'_i = P_i(x, p) \tag{1}\\
\range{i = 1 \cdots n} \notag
\end{gather}
\Folio{182}{Kapitel 8}{lie-II-contents}{\PrintNumber{182}{182}}aus, so bekommt man $r$ unabhängige Functionen $\Psi_1 \cdots \Psi_r$ der $x', p'$, welche wegen des Verhaltens des Klammersymbols in den Beziehungen:
\begin{gather*}
(F_\mu F_\nu)_{xp} = (\Psi_\mu \Psi_\nu)_{x'p'} = w_{\mu\nu}(\Psi_1 \cdots \Psi_r)\\
\range{\mu, \nu = 1 \cdots r}
\end{gather*}
stehen; zugleich geht jede Function von $F_1 \cdots F_r$ in dieselbe Function von $\Psi_1 \cdots \Psi_r$ über. Hierin liegt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{8}{2} \textit{Jede $r$-gliedrige Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ verwandelt sich bei Ausführung einer Berührungstransformation von der Form:}
\begin{gather}
z' = z + \Omega(x, p),\ x'_i = X_i(x, p),\ p'_i = P_i(x, p) \tag{1}\\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{stets wieder in eine $r$-gliedrige Functionengruppe. Sind $F_1(x,\allowbreak{} p) \allowbreak{}\cdots F_r(x,\allowbreak{} p)$ solche unabhängige Functionen, welche die ursprüngliche Functionengruppe bestimmen, so gehen sie bei Ausführung der Berührungstransformation} \hyperlink{lie-tg-II-de-Kap-8-Eq-1}{(1)} \textit{in $r$ unabhängige Functionen $\Psi_1 \cdots \Psi_r$ von $x'_1 \cdots x'_n$, $p'_1 \cdots p'_n$ über, welche die transformirte Functionengruppe bestimmen; dabei drückt sich jedes $(\Psi_\mu \Psi_\nu)_{x'p'}$ genau so durch $\Psi_1 \cdots \Psi_r$ aus wie das entsprechende $(F_\mu F_\nu)_{xp}$ durch $F_1 \cdots F_r$.}

Bilden die $r$ unabhängigen Functionen $F_1(x,\allowbreak{} p) \allowbreak{}\cdots F_r(x,\allowbreak{} p)$ ein Involutionssystem, ist also jedes $(F_\mu F_\nu)_{xp} \equiv 0$, so bestimmen sie, wie schon oben bemerkt wurde, eine $r$-gliedrige Functionengruppe. Wenden wir auf diese Functionengruppe den eben ausgesprochenen Satz an, so erkennen wir, dass jedes $r$-gliedrige Involutionssystem in den $x, p$ bei jeder Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-8-Eq-1}{(1)} wieder in ein $r$-gliedriges Involutionssystem übergeht.

Da eine $r$-gliedrige Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ durch jede Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-8-Eq-1}{(1)} in eine $r$-gliedrige Functionengruppe in den Veränderlichen $x'_1 \cdots x'_n$, $p'_1 \cdots p'_n$ übergeführt wird, so ist es ganz naturgemäss und dem in der Einleitung Gesagten entsprechend, wenn wir uns die Frage vorlegen: \textit{Welche Eigenschaften einer beliebigen $r$-gliedrigen Functionengruppe bleiben allen Berührungstransformationen von der Form} \hyperlink{lie-tg-II-de-Kap-8-Eq-1}{(1)} \textit{gegenüber invariant?}

Diese Frage kann auch folgendermassen ausgesprochen werden: \textit{Gegeben sind irgend zwei $r$-gliedrige Functionengruppen, die eine durch $r$ unabhängige Functionen $F_1 \cdots F_r$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$, die andere durch $r$ unabhängige Functionen $\Phi_1 \cdots \Phi_r$ von $x'_1 \cdots x'_n$, $p'_1 \cdots p'_n$, gesucht werden die Kriterien dafür, ob die erste Functionengruppe durch eine Berührungstransformation von der Form} \hyperlink{lie-tg-II-de-Kap-8-Eq-1}{(1)} \textit{in die zweite übergeführt werden kann oder nicht.} Dabei ist das „übergeführt werden“
\Folio{183}{Kapitel 8}{lie-II-contents}{\PrintNumber{183}{183}}natürlich so zu verstehen, dass bei der fraglichen Berührungstransformation der Inbegriff aller Functionen von $F_1 \cdots F_r$ in den Inbegriff aller Functionen von $\Phi_1 \cdots \Phi_r$ übergehen soll oder, was auf dasselbe hinauskommt: \textit{es soll durch die betreffende Berührungstransformation jede der $r$ Functionen: $F_1 \cdots F_r$ in eine Function von $\Phi_1 \cdots \Phi_r$ übergeführt werden.}

Das eben aufgestellte Problem ist von ausserordentlicher Wichtigkeit; wir werden in den folgenden Entwickelungen des gegenwärtigen Kapitels seine Erledigung vorbereiten, die Erledigung selbst aber soll erst im nächsten Kapitel gegeben werden. Nachher wenden wir uns wieder zu dem Probleme, von welchem wir ausgegangen sind, zur Untersuchung der invarianten Eigenschaften, welche ein beliebiges Functionensystem: $F_1(x,\allowbreak{} p) \allowbreak{}\cdots F_m(x,\allowbreak{} p)$ gegenüber allen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-8-Eq-1}{(1)} besitzt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{48}

Die Grundlage der Theorie der Functionengruppen bildet das wichtige

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{19} \gesperrt{\textit{Bestimmen $r$ unabhängige Functionen $u_1 \cdots u_r$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige Functionengruppe, so bilden die $r$ linearen partiellen Differentialgleichungen:}}
\[
(u_1 f) = 0, \ \cdots \ (u_r f) = 0
\]
\gesperrt{\textit{in den unabhängigen Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ ein $r$-gliedriges vollständiges System.}}\EDNote{fn55}{183}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, Decbr. 1872 und März 1873.}

Um dasselbe zu beweisen, bemerken wir zunächst, dass die $r$ eben geschriebenen Differentialgleichungen von einander unabhängig sind; wären sie es nämlich nicht, so würden alle Determinanten von der Form:
\[
\sum \pm \frac{\partial u_1}{\partial \pi_1} \cdots \frac{\partial u_r}{\partial \pi_r}
\]
identisch verschwinden, unter $\pi_1 \cdots \pi_r$ irgend $r$ von den $2n$ Veränderlichen $x, p$ verstanden, folglich wären $u_1 \cdots u_r$ entgegen der Voraussetzung des Theorems nicht von einander unabhängig. Ferner setzen wir:
\[
(u_\mu f) = A_\mu(f) \range{\mu = 1 \cdots r},
\]
dann wird:
\Folio{184}{Kapitel 8}{lie-II-contents}{\PrintNumber{184}{184}}\[
A_\mu(A_\nu(f)) - A_\nu(A_\mu(f)) = (u_\mu(u_\nu f)) - (u_\nu(u_\mu f))
\]
oder wegen der Jacobischen Identität:
\[
A_\mu(A_\nu(f)) - A_\nu(A_\mu(f)) = ((u_\mu u_\nu) f).
\]
Nun aber bestehen Gleichungen von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-8-Eq-2}{}
\begin{equation}\tag{2}
(u_\mu u_\nu) = w_{\mu\nu}(u_1 \cdots u_r) \range{\mu, \nu = 1 \cdots r};
\end{equation}
es kommt also:
\begin{align*}
A_\mu(A_\nu(f)) - A_\nu(A_\mu(f)) &= (w_{\mu\nu} f)\\
&= \sum_1^r{}_j \frac{\partial w_{\mu\nu}}{\partial u_j} A_j(f).
\end{align*}
Damit ist das Theorem bewiesen.

Wir denken uns nun in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ irgend $r$ unabhängige Functionen: $u_1 \cdots u_r$ vorgelegt, die eine $r$-gliedrige Functionengruppe bestimmen. Das $r$-gliedrige vollständige System:
\[
(u_1 f) = 0, \ \cdots \ (u_r f) = 0
\]
hat dann $2n - r$ unabhängige Lösungen. Sind $v_1 \cdots v_{2n-r}$ derartige Lösungen, so lässt sich jede beliebige andere Lösung als Function von $v_1 \cdots v_{2n-r}$ allein darstellen. Aus dem Poisson'schen Theoreme (s. \mbox{\hyperlink{lie-tg-II-de-S-173}{S.~173}}) folgt weiter, dass zugleich mit $v_1 \cdots v_{2n-r}$ auch jedes $(v_\varkappa v_j)$ eine Lösung des vollständigen Systems ist. Demnach sind alle $(v_\varkappa v_j)$ Functionen von $v_1 \cdots v_{2n-r}$ allein und $v_1 \cdots v_{2n-r}$ bestimmen ihrerseits eine $(2n - r)$-gliedrige Functionengruppe.

Wenden wir auf die Functionengruppe: $v_1 \cdots v_{2n-r}$ dieselben Betrachtungen an, wie soeben auf die Gruppe: $u_1 \cdots u_r$, so kommen wir auf die Gruppe: $u_1 \cdots u_r$ zurück; denn das $(2n - r)$-gliedrige vollständige System:
\[
(v_1 f) = 0, \ \cdots \ (v_{2n-r} f) = 0
\]
hat $2n - (2n - r) = r$ unabhängige Lösungen und zwar sind augenscheinlich $u_1 \cdots u_r$ solche Lösungen und jede andere Lösung eine Function von $u_1 \cdots u_r$ allein.

Diese Ergebnisse können wir folgendermassen zusammenfassen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{20} \gesperrt{\textit{Zu einer jeden $r$-gliedrigen Functionengruppe: $u_1 \cdots u_r$ in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ gehört eine ganz bestimmte $(2n - r)$-gliedrige Functionengruppe, welche zu der $r$-gliedrigen in einem vollständigen Reciprocitätsverhältnisse steht. Jede dieser beiden Gruppen wird von allen}}
\Folio{185}{Kapitel 8}{lie-II-contents}{\PrintNumber{185}{185}}\textit{Functionen gebildet, welche mit allen Functionen der andern Gruppe in Involution liegen.}\EDNote{fn56}{185}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, 1872 und 1873.}

Wir bezeichnen in der Folge zwei solche Functionengruppen als \textit{reciproke Functionengruppen}, zuweilen nennen wir auch jede von beiden die \textit{Polargruppe} der andern.

Es liegt auf der Hand, dass zwei reciproke Functionengruppen bei jeder Berührungstransformation von der Gestalt:
\begin{gather*}
z' = Az + \Omega(x, p),\ x'_i = X_i(x, p),\ p'_i = P_i(x, p)\\
\range{i = 1 \cdots n}
\end{gather*}
wieder in zwei reciproke Functionengruppen übergehen.

Ist die $r$-gliedrige Functionengruppe: $u_1 \cdots u_r$ insbesondere ein Involutionssystem, verschwinden also alle $(u_i u_\varkappa)$ identisch, so besitzt das $r$-gliedrige vollständige System:
\[
(u_1 f) = 0, \ \cdots \ (u_r f) = 0
\]
mindestens $r$ unabhängige Lösungen, denn $u_1 \cdots u_r$ sind in diesem Falle Lösungen des Systems. Daraus folgt, dass $2n - r \geqq r$ ist, es ergiebt sich also für die Gliederzahl $r$ des Involutionssystems die Bedingung: $r \leqq n$; das heisst, es gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{8}{3} \textit{Ein Involutionssystem in den $2n$ Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ enthält nie mehr als $n$ unabhängige Functionen.}

Diesen Satz haben wir bereits in \mbox{\hyperlink{lie-tg-II-de-Kap-4}{Kapitel~4}}, \mbox{\hyperlink{lie-tg-II-de-S-97}{S.~97}} (vgl. auch \mbox{\hyperlink{lie-tg-II-de-Kap-7}{Kap.~7}}, \mbox{\hyperlink{lie-tg-II-de-S-176}{S.~176}}) gefunden.

Wir wollen noch bemerken, dass das \mbox{\hyperlink{lie-tg-II-de-Thm-19}{Theorem~19}} sich vervollständigen lässt.

Man kann sich nämlich die Frage stellen, unter welchen Bedingungen $r$ Gleichungen von der Form:
\[
B_1(f) = (\varphi_1 f)_{xp} = 0, \ \cdots \ B_r(f) = (\varphi_r f)_{xp} = 0
\]
ein $r$-gliedriges vollständiges System in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ bilden.

Zunächst ist klar, dass die $r$ Functionen $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ von einander unabhängig sein müssen, denn wären sie es nicht, so sähe man wie oben ein, dass auch die Gleichungen: $B_1(f) = 0,\allowbreak{} \allowbreak{}\cdots B_r(f) = 0$ nicht von einander unabhängig wären. Sind nun $\varphi_1 \allowbreak{}\cdots \varphi_r$ unabhängige Functionen, aber keine solchen, welche eine $r$-gliedrige Functionengruppe bestimmen, so giebt es unter den
\Folio{186}{Kapitel 8}{lie-II-contents}{\PrintNumber{186}{186}}Functionen $(\varphi_i \varphi_\varkappa)_{xp}$ mindestens eine von $\varphi_1 \allowbreak{}\cdots \varphi_r$ unabhängige; es giebt somit unter den Gleichungen:
\begin{gather*}
B_i(B_\varkappa(f)) - B_\varkappa(B_i(f)) = ((\varphi_i \varphi_\varkappa) f) = 0 \\
\range{i, \varkappa = 1 \cdots r}
\end{gather*}
mindestens eine, welche von: $B_1 f = 0,\allowbreak{} \allowbreak{}\cdots B_r f = 0$ unabhängig ist; hieraus aber folgt, dass die Gleichungen: $B_1 f = 0,\allowbreak{} \allowbreak{}\cdots B_r f = 0$ unter der gemachten Voraussetzung kein $r$-gliedriges vollständiges System bilden. Demnach erhalten wir unter Berücksichtigung des \mbox{\hyperlink{lie-tg-II-de-Thm-19}{Theorems~19}} den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{8}{4} \textit{Die $r$ Gleichungen:}
\[
(\varphi_1 f)_{xp} = 0, \cdots (\varphi_r f)_{xp} = 0
\]
\textit{bilden nur dann ein $r$-gliedriges vollständiges System, wenn die $r$ Functionen $\varphi_1 \allowbreak{}\cdots \varphi_r$ der Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ von einander unabhängig sind und eine $r$-gliedrige Functionengruppe bestimmen.}

Sind $\varphi_1 \allowbreak{}\cdots \varphi_r$ unabhängige Functionen einer $r$-gliedrigen Functionengruppe, so bilden die linearen partiellen Differentialgleichungen:
\[
(\varphi_1 f) = 0, \cdots (\varphi_r f) = 0
\]
ein vollständiges System, welches die Eigenschaft besitzt, dass gleichzeitig mit $\psi$ und $\chi$ auch $(\psi\chi)$ eine Lösung darstellt.

Man kann sich nun die Aufgabe stellen, in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ \textit{alle} vollständigen Systeme:
\[
A_1 f = 0, \cdots A_r f = 0
\]
zu finden, welche diese Eigenschaft besitzen.

Sind $u_1 \cdots u_{2n-r}$ ein System Lösungen eines solchen vollständigen Systems, so bestehen Relationen von der Form:
\[
(u_i u_\varkappa) = w_{i\varkappa}(u_1 \cdots u_{2n-r});
\]
es bestimmen daher die $u$ eine $(2n - r)$-gliedrige Functionengruppe. Sind $v_1 \cdots v_r$ unabhängige Functionen der zugehörigen Polargruppe, so lassen sich die $u$ nach \mbox{\hyperlink{lie-tg-II-de-S-184}{S.~184}} definiren als die Lösungen des vollständigen Systems:
\[
(v_1 f) = 0, \cdots (v_r f) = 0,
\]
welches in Folge dessen mit dem Systeme: $A_1 f = 0,\allowbreak{} \allowbreak{}\cdots A_r f = 0$ äquivalent ist. Hiermit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{8}{5} \textit{Besitzt ein $r$-gliedriges vollständiges System in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die Eigenschaft, dass der aus zwei Lösungen $\psi$ und $\chi$ des Systems gebildete Klammerausdruck $(\psi\chi)$ stets wieder eine Lösung darstellt, so kann es die Form:}
\Folio{187}{Kapitel 8}{lie-II-contents}{\PrintNumber{187}{187}}\[
(v_1 f) = 0, \cdots (v_r f) = 0
\]
\textit{erhalten}\EDNote{fn57}{187}{*)}{Lie, Archiv for Mathematik og Naturvidenskab, Bd. 9, Christiania 1884. Für den Fall $r = 1$ war der erste Theil des \mbox{\hyperlink{lie-tg-II-de-Kap-8-Satz-5}{Satzes~5}} schon früher von Herrn \textit{Korkine} aufgestellt worden.}\textit{; es bestimmen dabei $v_1 \cdots v_r$ eine $r$-gliedrige Functionengruppe.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{49}

Eine Functionengruppe kann Functionen enthalten, welche auch der reciproken Gruppe angehören und daher beiden Gruppen gemeinsam sind. Solche Functionen nennen wir \textit{ausgezeichnete Functionen}\EDNote{fn58}{187}{**)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, 1872 und 1873. Später wird gezeigt, dass es naturgemäss ist, die ausgezeichneten Functionen einer Functionengruppe als die \textit{invarianten} Functionen derselben zu bezeichnen.} der ersten Gruppe. In dieser Definition liegt, dass die ausgezeichneten Functionen einer Functionengruppe zugleich auch die ausgezeichneten Functionen der reciproken Gruppe sind; zugleich ergiebt sich aus \mbox{\hyperlink{lie-tg-II-de-Kap-8-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-II-de-S-181}{S.~181}}, dass die ausgezeichneten Functionen einer Functionengruppe ihrerseits eine Functionengruppe bilden.

Analytisch gesehen sind die ausgezeichneten Functionen einer $r$-gliedrigen Functionengruppe: $u_1 \cdots u_r$ diejenigen Functionen $U$ von $u_1 \cdots u_r$ allein, welche das $r$-gliedrige vollständige System:
\[
(u_1 U) = 0, \cdots (u_r U) = 0
\]
in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ befriedigen. Wir können daher sagen:

\textit{Die ausgezeichneten Functionen einer Functionengruppe sind diejenigen Functionen der Gruppe, welche mit allen Functionen der Gruppe in Involution liegen.}

Hieraus folgt, dass die ausgezeichneten Functionen einer Functionengruppe paarweise in Involution liegen, dass also $h$ unabhängige ausgezeichnete Functionen stets ein $h$-gliedriges Involutionssystem bilden.

Wird eine Functionengruppe in den Veränderlichen $x, p$ durch eine Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-8-Eq-1}{(1)} in eine Functionengruppe in den $x', p'$ übergeführt, so verwandelt sich offenbar zu gleicher Zeit jede ausgezeichnete Function der ursprünglichen Functionengruppe in eine ausgezeichnete Function der neuen Gruppe. \textit{Demnach ist die Anzahl der von einander unabhängigen ausgezeichneten Functionen einer Functionengruppe in den $x, p$ gegenüber allen Berührungstransformationen von der Gestalt} \hyperlink{lie-tg-II-de-Kap-8-Eq-1}{(1)} \textit{invariant.}

\Folio{188}{Kapitel 8}{lie-II-contents}{\PrintNumber{188}{188}}
Ist $F(x, p)$ eine ausgezeichnete Function der $r$-gliedrigen Functionengruppe: $u_1 \cdots u_r$, so gehört es nicht blos der Gruppe $u_1 \cdots u_r$ an, sondern auch der reciproken Gruppe: $v_1 \cdots v_{2n-r}$, es lässt sich daher sowohl durch $u_1 \cdots u_r$ als durch $v_1 \cdots v_{2n-r}$ ausdrücken:
\hypertarget{lie-tg-II-de-Kap-8-Eq-3}{}
\begin{equation}\tag{3}
F(x, p) = U(u_1 \cdots u_r) = V(v_1 \cdots v_{2n-r}).
\end{equation}
Mit andern Worten: jeder ausgezeichneten Function der Gruppe: $u_1 \cdots u_r$ entspricht eine Relation zwischen den Functionen der beiden reciproken Gruppen: $u_1 \cdots u_r$ und $v_1 \cdots v_{2n-r}$ und zwar eine Relation von der besonderen Form \hyperlink{lie-tg-II-de-Kap-8-Eq-3}{(3)}. Sind $F_1(x,\allowbreak{} p) \allowbreak{}\cdots F_m(x,\allowbreak{} p)$ unabhängige ausgezeichnete Functionen der Gruppe: $u_1 \cdots u_r$, so sind natürlich auch die $m$ ihnen entsprechenden Relationen:
\begin{gather*}
F_\varkappa(x, p) = U_\varkappa(u_1 \cdots u_r) = V_\varkappa(v_1 \cdots v_{2n-r}) \\
\range{\varkappa = 1 \cdots m}
\end{gather*}
von einander unabhängig.

Wir wollen nun umgekehrt annehmen, dass die $r$ unabhängigen Functionen: $u_1 \cdots u_r$ einer $r$-gliedrigen Functionengruppe mit den $2n - r$ unabhängigen Functionen: $v_1 \cdots v_{2n-r}$ der Polargruppe durch gerade $m$ unabhängige Relationen:
\hypertarget{lie-tg-II-de-Kap-8-Eq-4}{}
\begin{equation}\tag{4}
\Psi_\varkappa(u_1 \cdots u_r, v_1 \cdots v_{2n-r}) = 0 \range{\varkappa = 1 \cdots m}
\end{equation}
verknüpft sind. Wir werden zeigen, dass die beiden reciproken Gruppen in diesem Falle gerade $m$ von einander unabhängige Functionen gemein haben, dass also jede von ihnen gerade $m$ unabhängige ausgezeichnete Functionen enthält.

Die $2n$ Functionen $u_1 \allowbreak{}\cdots u_r,\allowbreak{} v_1 \allowbreak{}\cdots v_{2n-r}$, unter denen es nach unsrer Voraussetzung gerade $2n - m$ von einander unabhängige giebt, sind augenscheinlich so beschaffen, dass sich jedes $(u_i, u_\varkappa)$, $(u_i, v_\varkappa)$, $(v_i, v_\varkappa)$ durch sie allein ausdrücken lässt, sie gehören daher zufolge einer auf \mbox{\hyperlink{lie-tg-II-de-S-181}{S.~181}} gemachten Bemerkung sämmtlich einer gewissen $(2n - m)$-gliedrigen Functionengruppe an. Nun müssen sich die $m$ Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-4}{(4)} sowohl nach $m$ von den $u$, als nach $m$ von den $v$ auflösen lassen, sonst wären ja entweder die $v$ oder die $u$ nicht von einander unabhängig; wir können daher annehmen, dass eine Auflösung sowohl nach $u_1 \cdots u_m$ als nach $v_1 \cdots v_m$ möglich ist. Dann wird die $(2n - m)$-gliedrige Functionengruppe, welcher alle $2n$ Functionen $u, v$ angehören, sowohl durch die $2n - m$ unabhängigen Functionen: $u_1 \allowbreak{}\cdots u_r,\allowbreak{} v_{m+1} \allowbreak{}\cdots v_{2n-r}$ als durch die $2n - m$ unabhängigen: $u_{m+1} \allowbreak{}\cdots u_r,\allowbreak{} v_1 \allowbreak{}\cdots v_{2n-r}$ bestimmt sein.

Zu der eben besprochenen $(2n - m)$-gliedrigen Functionengruppe gehört eine $m$-gliedrige Polargruppe. Jede Function dieser Polargruppe befriedigt die Gleichungen:
\Folio{189}{Kapitel 8}{lie-II-contents}{\PrintNumber{189}{189}}\[
(u_1, f) = 0, \cdots (u_r, f) = 0
\]
und gehört daher der Gruppe: $v_1 \cdots v_{2n-r}$ an, zugleich aber befriedigt sie die Gleichungen:
\[
(v_1, f) = 0, \cdots (v_{2n-r}, f) = 0,
\]
gehört demnach auch der Gruppe: $u_1 \cdots u_r$ an. Damit ist bewiesen, dass alle Functionen der in Rede stehenden $m$-gliedrigen Polargruppe den beiden Gruppen: $u_1 \cdots u_r$ und $v_1 \cdots v_{2n-r}$ gemeinsam sind, dass also jede dieser beiden Gruppen unter den gemachten Voraussetzungen $m$ unabhängige ausgezeichnete Functionen enthält. Das aber wollten wir beweisen.

Nunmehr wissen wir Folgendes: Wenn die $r$-gliedrige Functionengruppe: $u_1 \cdots u_r$ gerade $m$ unabhängige ausgezeichnete Functionen enthält, so sind $u_1 \allowbreak{}\cdots u_r,\allowbreak{} v_1 \allowbreak{}\cdots v_{2n-r}$ jedenfalls durch $m$ unabhängige Relationen von der besonderen Form:
\begin{gather*}
U_\varkappa(u_1 \cdots u_r) = V_\varkappa(v_1 \cdots v_{2n-r}) \\
\range{\varkappa = 1 \cdots m}
\end{gather*}
verknüpft. Sind andererseits $u_1 \allowbreak{}\cdots u_r,\allowbreak{} v_1 \allowbreak{}\cdots v_{2n-r}$ durch gerade $m$ unabhängige Relationen verknüpft, so enthält die Gruppe $u_1 \cdots u_r$ jedenfalls $m$ unabhängige ausgezeichnete Functionen. Wir erkennen daher sofort, dass das folgende Theorem besteht:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{21} \gesperrt{\textit{Eine $r$-gliedrige Functionengruppe: $u_1 \cdots u_r$ mit der $(2n - r)$-gliedrigen Polargruppe: $v_1 \cdots v_{2n-r}$ enthält stets genau so viele unabhängige ausgezeichnete Functionen, als es unabhängige Relationen zwischen den $2n$ Functionen: $u_1 \allowbreak{}\cdots u_r,\allowbreak{} v_1 \allowbreak{}\cdots v_{2n-r}$ giebt. Die betreffenden Relationen lassen sich immer auf die Form:}}
\begin{gather*}
U_\varkappa(u_1 \cdots u_r) = V_\varkappa(v_1 \cdots v_{2n-r}) \\
\range{\varkappa = 1, 2 \cdots}
\end{gather*}
\gesperrt{\textit{bringen; sie sagen eben aus, dass die ausgezeichneten Functionen einer Functionengruppe zugleich die ausgezeichneten Functionen der reciproken Gruppe sind.}}\EDNote{fn59}{189}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, März 1873.}

Wieviele unabhängige ausgezeichnete Functionen enthält eine vorgelegte $r$-gliedrige Functionengruppe: $u_1 \cdots u_r$ in den Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$?

Soll $F(x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n)$ eine ausgezeichnete Function der Functionengruppe: $u_1 \cdots u_r$ sein, so ist nothwendig und hinreichend, dass es die $r$ Gleichungen:
\Folio{190}{Kapitel 8}{lie-II-contents}{\PrintNumber{190}{190}}\[
A_1(F) = (u_1, F) = 0, \cdots A_r(F) = (u_r, F) = 0
\]
identisch befriedigt und dass es ausserdem eine Function von $u_1 \cdots u_r$ allein ist. Hieraus ergiebt sich, dass die ausgezeichneten Functionen der Gruppe: $u_1 \cdots u_r$ diejenigen Functionen $U$ von $u_1 \cdots u_r$ sind, welche den $r$ linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-II-de-Kap-8-Eq-5}{}
\begin{gather}
A_\varkappa(U) = \sum_1^r{}^j (u_\varkappa u_j) \frac{\partial U}{\partial u_j} = \sum_1^r{}^j w_{\varkappa j}(u_1 \cdots u_r) \frac{\partial U}{\partial u_j} = 0 \tag{5} \\
\range{\varkappa = 1 \cdots r} \notag
\end{gather}
in den unabhängigen Veränderlichen $u_1 \cdots u_r$ identisch genügen.

Was die Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-5}{(5)} betrifft, so kommt alles auf die Beschaffenheit der Determinante:
\hypertarget{lie-tg-II-de-Kap-8-Eq-6}{}
\begin{equation}\tag{6}
\mathrm{D} = \begin{vmatrix}
(u_1 u_1) & \cdot & \cdot & (u_1 u_r) \\
\cdot & \cdot & \cdot & \cdot \\
\cdot & \cdot & \cdot & \cdot \\
(u_r u_1) & \cdot & \cdot & (u_r u_r)
\end{vmatrix}
\end{equation}
an. Wir wollen voraussetzen, dass diese Determinante nebst allen ihren Unterdeterminanten $(r - 1)$-ten, $\cdots (r - m + 1)$-ten Grades verschwindet, während von den $(r - m)$-reihigen Unterdeterminanten jedenfalls eine, etwa:
\[
\Sigma \pm (u_1 u_1) \cdots (u_{r-m} u_{r-m})
\]
nicht identisch verschwindet.

Unter diesen Voraussetzungen sind die $r - m$ Gleichungen: $A_1(U) = 0,\allowbreak{} \allowbreak{}\cdots A_{r-m}(U) = 0$ von einander unabhängig, während: $A_{r-m+1}(U) \allowbreak{}\cdots A_r(U)$ sich in der Form:
\begin{gather*}
A_{r-m+\mu}(U) \equiv \chi_{\mu 1}(u_1 \cdots u_r) \cdot A_1(U) + \cdots + \chi_{\mu, r-m}(u_1 \cdots u_r) \cdot A_{r-m}(U) \\
\range{\mu = 1 \cdots m}
\end{gather*}
darstellen lassen. Nun aber stehen die linken Seiten der Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-5}{(5)} nach \mbox{\hyperlink{lie-tg-II-de-S-184}{S.~184}} paarweise in den Beziehungen:
\begin{gather*}
A_\mu(A_\nu(U)) - A_\nu(A_\mu(U)) = \sum_1^r{}^j \frac{\partial w_{\mu\nu}(u_1 \cdots u_r)}{\partial u_j} \cdot A_j(U) \\
\range{\mu, \nu = 1 \cdots r};
\end{gather*}
denkt man sich hier auf der rechten Seite überall $A_{r-m+1}(U) \allowbreak{}\cdots A_r(U)$ durch $A_1(U) \allowbreak{}\cdots A_{r-m}(U)$ ausgedrückt, so erkennt man sofort, dass die $r - m$ Gleichungen: $A_1(U) = 0,\allowbreak{} \allowbreak{}\cdots A_{r-m}(U) = 0$ ein $(r - m)$-gliedriges vollständiges System bilden. Dieses vollständige System besitzt gerade $m$ unabhängige Lösungen, es ergiebt sich also, dass unter den gemachten Voraussetzungen die $r$ Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-5}{(5)} gerade $m$ unabhängige Lösungen gemein haben und dass die vorgelegte
\Folio{191}{Kapitel 8}{lie-II-contents}{\PrintNumber{191}{191}}Functionengruppe: $u_{1} \cdots u_{r}$ gerade $m$ unabhängige ausgezeichnete Functionen enthält.

Wir haben somit das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{22} \gesperrt{\textit{Die $r$-gliedrige Functionengruppe $u_{1} \cdots u_{r}$ in den Veränderlichen: $x_{1} \allowbreak{}\cdots x_{n},\allowbreak{} p_{1} \allowbreak{}\cdots p_{n}$ enthält dann und nur dann gerade $m$ und nicht mehr unabhängige ausgezeichnete Functionen, wenn die Determinante: $\Sigma \pm (u_{1} u_{1}) \cdots (u_{r} u_{r})$ und alle ihre Unterdeterminanten $(r - 1)$-ten, $\cdots (r - m + 1)$-ten Grades identisch verschwinden, während die Unterdeterminanten $(r - m)$-ten Grades nicht alle identisch null sind; in diesem Falle reduciren sich die $r$ linearen partiellen Differentialgleichungen:}}
\begin{equation}
\tag{5}
A_{\varkappa}(U) = \sum_{1}^{r}{}^{j} (u_{\varkappa} u_{j}) \frac{\partial U}{\partial u_{j}} = \sum_{1}^{r}{}^{j} w_{\varkappa j}(u_{1} \cdots u_{r}) \frac{\partial U}{\partial u_{j}} = 0
\range{\varkappa = 1 \cdots r}
\end{equation}
\gesperrt{\textit{in den Veränderlichen $u_{1} \cdots u_{r}$ auf ein $(r - m)$-gliedriges vollständiges System, dessen Lösungen die ausgezeichneten Functionen der Gruppe $u_{1} \cdots u_{r}$ sind.}}\EDNote{fn60}{191}{*)}{Lie, Verhandlungen der Ges.\ d.\ W.\ zu Christiania, März 1873.}

Man kann demnach immer durch ausführbare Operationen entscheiden, wieviele unabhängige ausgezeichnete Functionen eine vorgelegte Functionengruppe enthält, dagegen erfordert die Bestimmung dieser ausgezeichneten Functionen selbst im Allgemeinen Integration.

Bemerkenswerth ist, dass eine Functionengruppe mit ungerader Gliederzahl $r$ stets mindestens eine ausgezeichnete Function enthält; die Determinante $D$ ist nämlich schief, ist daher $r$ ungerade, so verschwindet sie stets identisch und die Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-5}{(5)} haben mindestens eine Lösung gemein.

Wir knüpfen hieran noch den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{8}{6} \textit{Enthält eine $r$-gliedrige Functionengruppe in den Veränderlichen $x_{1} \allowbreak{}\cdots x_{n},\allowbreak{} p_{1} \allowbreak{}\cdots p_{n}$ $r - 1$ unabhängige ausgezeichnete Functionen, so liegen alle ihre Functionen paarweise in Involution und die Gruppe enthält nur ausgezeichnete Functionen.}

Der Beweis ist sehr einfach. Sind nämlich $U_{1} \cdots U_{r-1}$ die bewussten ausgezeichneten Functionen und $V$ irgend eine von $U_{1} \cdots U_{r-1}$ unabhängige Function der Gruppe, so ist nach der Voraussetzung des Satzes:
\[
(U_{i} U_{\varkappa}) = 0, \quad (U_{i} V) = 0
\range{i, \varkappa = 1 \cdots r},
\Sic{2-K061}\]
also bilden $U_{1} \allowbreak{}\cdots U_{r-1},\allowbreak{} V$ ein $r$-gliedriges Involutionssystem und es liegen wirklich alle Functionen der Gruppe paarweise in Involution.

\par\Needspace{5\baselineskip}
\Folio{192}{Kapitel 8}{lie-II-contents}{\PrintNumber{192}{192}}
\LiePar{lie-tg-II-de}{50}

Es bezeichne wie bisher $u_{1} \cdots u_{r}$ eine $r$-gliedrige Functionengruppe in den Veränderlichen $x_{1} \allowbreak{}\cdots x_{n},\allowbreak{} p_{1} \allowbreak{}\cdots p_{n}$, jedoch wollen wir nicht wie bisher die Functionen $u_{1} \cdots u_{r}$ selbst als bekannt voraussetzen, sondern uns nur ein $(2n - r)$-gliedriges vollständiges System:
\hypertarget{lie-tg-II-de-Kap-8-Eq-7}{}
\begin{equation}
\tag{7}
A_{\varkappa}(u) = \sum_{1}^{n}{}^{i} \left\{ \alpha_{\varkappa i}(x, p) \frac{\partial u}{\partial x_{i}} + \mathfrak{a}_{\varkappa i}(x, p) \frac{\partial u}{\partial p_{i}} \right\} = 0
\range{\varkappa = 1 \cdots 2n - r}
\end{equation}
gegeben denken, welches $u_{1} \cdots u_{r}$ zu unabhängigen Lösungen hat, so dass die Functionengruppe: $u_{1} \cdots u_{r}$ aus dem Inbegriff aller Lösungen des vollständigen Systems \hyperlink{lie-tg-II-de-Kap-8-Eq-7}{(7)} besteht.

Zu der $r$-gliedrigen Functionengruppe: $u_{1} \cdots u_{r}$ gehört, wie wir wissen, eine ganz bestimmte $(2n - r)$-gliedrige Polargruppe: $v_{1} \allowbreak{}\cdots v_{2n-r}$, welche aus dem Inbegriff aller Lösungen des $r$-gliedrigen vollständigen Systems:
\hypertarget{lie-tg-II-de-Kap-8-Eq-8}{}
\begin{equation}
\tag{8}
(u_{1} v) = 0, \cdots (u_{r} v) = 0
\end{equation}
besteht. Bei den gemachten Voraussetzungen sind nun freilich $u_{1} \cdots u_{r}$ unbekannt; wir werden aber zeigen, dass es nichtsdestoweniger stets möglich ist, ohne Integration ein $r$-gliedriges vollständiges System anzugeben, welches genau dieselben Lösungen besitzt wie das unbekannte System \hyperlink{lie-tg-II-de-Kap-8-Eq-8}{(8)}.

Unter $\pi_{1} \allowbreak{}\cdots \pi_{2n}$ möge eine solche Reihenfolge der Veränderlichen: $x_{1} \allowbreak{}\cdots x_{n},\allowbreak{} p_{1} \allowbreak{}\cdots p_{n}$ verstanden werden, dass die $2n - r$ Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-7}{(7)} nach $\frac{\partial u}{\partial \pi_{r+1}} \allowbreak{}\cdots \frac{\partial u}{\partial \pi_{2n}}$ auflösbar sind. Denken wir uns die betreffende Auflösung ausgeführt und die gefundenen Werthe der genannten Ableitungen von $u$ in $(u v)$ eingesetzt, so erhalten wir einen Ausdruck von der Form:
\hypertarget{lie-tg-II-de-Kap-8-Eq-9}{}
\begin{equation}
\tag{9}
(u v) = B_{1}(v) \cdot \frac{\partial u}{\partial \pi_{1}} + \cdots + B_{r}(v) \cdot \frac{\partial u}{\partial \pi_{r}},
\end{equation}
wo $B_{1}(v) \allowbreak{}\cdots B_{r}(v)$ bekannte lineare homogene Functionen der Ableitungen von $v$ sind.

Die Gleichung \hyperlink{lie-tg-II-de-Kap-8-Eq-9}{(9)} besteht bei beliebigem $v$ vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-7}{(7)}; sie wird also zur Identität, wenn in ihr an Stelle von $u$ eine Lösung des vollständigen Systems \hyperlink{lie-tg-II-de-Kap-8-Eq-7}{(7)} eingesetzt wird. Wir erkennen somit, dass die folgenden $r$ Identitäten bestehen:
\hypertarget{lie-tg-II-de-Kap-8-Eq-10}{}
\begin{equation}
\tag{10}
\left\{
\begin{array}{@{}r@{\;}c@{\;}l@{}}
(u_{1} v) &\equiv& B_{1}(v) \cdot \dfrac{\partial u_{1}}{\partial \pi_{1}} + \cdots + B_{r}(v) \cdot \dfrac{\partial u_{1}}{\partial \pi_{r}} \\[2ex]
\multicolumn{3}{c}{.\qquad .\qquad .\qquad .\qquad .\qquad .\qquad .} \\[1.5ex]
(u_{r} v) &\equiv& B_{1}(v) \cdot \dfrac{\partial u_{r}}{\partial \pi_{1}} + \cdots + B_{r}(v) \cdot \dfrac{\partial u_{r}}{\partial \pi_{r}}.
\end{array}
\right.
\end{equation}

Nun aber waren die Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-7}{(7)} nach $\frac{\partial u}{\partial \pi_{r+1}} \allowbreak{}\cdots \frac{\partial u}{\partial \pi_{2n}}$ auflösbar und es sind daher $u_{1} \cdots u_{r}$ nach Abschn.~I, Theorem 12, S.~91 in Bezug auf die Veränderlichen $\pi_{1} \allowbreak{}\cdots \pi_{r}$ von einander unabhängig, so dass die Determinante:
\Folio{193}{Kapitel 9}{lie-II-contents}{\PrintNumber{193}{193}}\[
\Sigma \pm \frac{\partial u_{1}}{\partial \pi_{1}} \cdots \frac{\partial u_{r}}{\partial \pi_{r}}
\]
nicht identisch verschwindet. Folglich sind die Identitäten \hyperlink{lie-tg-II-de-Kap-8-Eq-10}{(10)} nach: $B_{1}(v) \allowbreak{}\cdots B_{r}(v)$ auflösbar oder, was auf dasselbe hinauskommt: das System der $r$ unbekannten Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-8}{(8)} ist äquivalent mit dem Systeme der $r$ bekannten Gleichungen:
\hypertarget{lie-tg-II-de-Kap-8-Eq-11}{}
\begin{equation}
\tag{11}
B_{1}(v) = 0, \cdots B_{r}(v) = 0.
\end{equation}
Es ist klar, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-11}{(11)} ein $r$-gliedriges vollständiges System von der gewünschten Beschaffenheit bilden, dass also die Polargruppe: $v_{1} \allowbreak{}\cdots v_{2n-r}$ der Functionengruppe: $u_{1} \cdots u_{r}$ von dem Inbegriffe aller Lösungen des vollständigen Systems \hyperlink{lie-tg-II-de-Kap-8-Eq-11}{(11)} gebildet wird.

Man kann die vorstehenden Entwickelungen noch verallgemeinern, indem man auf die Voraussetzung verzichtet, dass $r$ unabhängige Lösungen $u_{1} \cdots u_{r}$ des $(2n - r)$-gliedrigen vollständigen Systems \hyperlink{lie-tg-II-de-Kap-8-Eq-7}{(7)} eine $r$-gliedrige Functionengruppe bestimmen sollen. Man erhält dann genau in der vorhin auseinandergesetzten Weise ein System von $r$ Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-11}{(11)}, welches mit dem Systeme der $r$ unbekannten Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-8}{(8)} äquivalent ist; nur der Unterschied gegen vorhin tritt jetzt ein, dass die $r$ Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-8}{(8)} und ebenso die Gleichungen \hyperlink{lie-tg-II-de-Kap-8-Eq-11}{(11)} im Allgemeinen kein $r$-gliedriges vollständiges System bilden, ja dass sie unter Umständen gar keine Lösungen gemein haben.

Wir können daher den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{8}{7} \textit{Ist in den Veränderlichen $x_{1} \allowbreak{}\cdots x_{n},\allowbreak{} p_{1} \allowbreak{}\cdots p_{n}$ ein $(2n - m)$-gliedriges vollständiges System:}
\[
L_{1}(f) = 0, \cdots L_{2n-m}(f) = 0
\]
\textit{vorgelegt, dessen Lösungen unbekannt sind, und versteht man unter $u_{1} \cdots u_{m}$ irgend $m$ unabhängige Lösungen dieses vollständigen Systems, so kann man stets ohne Integration ein System von linearen partiellen Differentialgleichungen erster Ordnung angeben, welches genau dieselben Lösungen besitzt wie das System der unbekannten Gleichungen:}
\[
(u_{1} f)_{xp} = 0, \cdots (u_{m} f)_{xp} = 0.\text{\EDMark{fn61}{*)}}
\]\PrintNote{fn61}{193\,*)}{Lie, Archiv for Mathematik og Naturvidenskab, Bd.~2, 1877.}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{9}{Die kanonischen Formen und die invarianten Eigenschaften der Functionengruppen.}{Kapitel 9. Die kanonischen Formen und die invarianten Eigenschaften der Functionengruppen.}

Bestimmen die $r$ unabhängigen Functionen: $u_{1} \cdots u_{r}$ der Veränderlichen $x_{1} \allowbreak{}\cdots x_{n},\allowbreak{} p_{1} \allowbreak{}\cdots p_{n}$ eine $r$-gliedrige Functionengruppe, so bestehen Relationen von der Gestalt:
\Folio{194}{Kapitel 9}{lie-II-contents}{\PrintNumber{194}{194}}
\hypertarget{lie-tg-II-de-Kap-9-Eq-1}{}
\begin{equation}
\tag{1}
(u_{i} u_{\varkappa})_{xp} = w_{i\varkappa}(u_{1} \cdots u_{r})
\range{i, \varkappa = 1 \cdots r}.
\end{equation}
Ersetzt man $u_{1} \cdots u_{r}$ durch irgend $r$ unabhängige Functionen: $\mathfrak{u}_{1} \allowbreak{}\cdots \mathfrak{u}_{r}$ von $u_{1} \cdots u_{r}$, bringt man also (vgl.\ \mbox{\hyperlink{lie-tg-II-de-S-180}{S.~180}}) die Functionengruppe: $u_{1} \cdots u_{r}$ auf die neue Form: $\mathfrak{u}_{1} \allowbreak{}\cdots \mathfrak{u}_{r}$, so bekommt man zwischen den $\mathfrak{u}$ ähnliche Relationen:
\hypertarget{lie-tg-II-de-Kap-9-Eq-1p}{}
\begin{equation}
\tag{1$'$}
(\mathfrak{u}_{i} \mathfrak{u}_{\varkappa})_{xp} = \mathfrak{w}_{i\varkappa}(\mathfrak{u}_{1} \cdots \mathfrak{u}_{r})
\range{i, \varkappa = 1 \cdots r},
\end{equation}
wo die Functionen auf der rechten Seite natürlich im Allgemeinen andere sind als in den Relationen \hyperlink{lie-tg-II-de-Kap-9-Eq-1}{(1)}.

Wir werden in dem gegenwärtigen Kapitel zunächst die Relationen \hyperlink{lie-tg-II-de-Kap-9-Eq-1p}{(1$'$)} durch geeignete Wahl der Functionen $\mathfrak{u}_{1} \allowbreak{}\cdots \mathfrak{u}_{r}$ vereinfachen und werden zeigen, dass sich die $r$-gliedrige Functionengruppe: $u_{1} \cdots u_{r}$ auf eine gewisse \textit{kanonische} Form: $\mathfrak{u}_{1} \allowbreak{}\cdots \mathfrak{u}_{r}$ bringen lässt, für welche jede der Functionen $\mathfrak{w}_{i\varkappa}$ in den Gleichungen \hyperlink{lie-tg-II-de-Kap-9-Eq-1p}{(1$'$)} einen der beiden Werthe: $0$ oder $1$\Sic{2-K063} besitzt. Von der kanonischen Form ausgehend, gelangen wir leicht dazu die Bedingungen anzugeben, unter welchen zwei vorgelegte $r$-gliedrige Functionengruppen durch Berührungstransformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-9-Eq-2}{}
\begin{equation}
\tag{2}
z' = z + \Omega(x, p), \quad x'_{i} = X_{i}(x, p), \quad p'_{i} = P_{i}(x, p)
\range{i = 1 \cdots n}
\end{equation}
in einander übergeführt werden können; damit haben wir dann zugleich diejenigen Eigenschaften einer Functionengruppe, welche gegenüber allen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-9-Eq-2}{(2)} invariant bleiben.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{51}

Wir denken uns also in den Veränderlichen $x_{1} \allowbreak{}\cdots x_{n},\allowbreak{} p_{1} \allowbreak{}\cdots p_{n}$ eine $r$-gliedrige Functionengruppe: $u_{1} \cdots u_{r}$ vorgelegt, für welche die Relationen:
\begin{equation}
\tag{1}
(u_{i} u_{\varkappa})_{xp} = w_{i\varkappa}(u_{1} \cdots u_{r})
\range{i, \varkappa = 1 \cdots r}
\end{equation}
bestehen.

Wären alle $w_{i\varkappa}$ identisch null, so wäre es nicht möglich die Relationen \hyperlink{lie-tg-II-de-Kap-9-Eq-1}{(1)} durch Einführung neuer Functionen von $u_{1} \cdots u_{r}$ zu vereinfachen. Wir können uns daher auf den Fall beschränken, dass nicht alle $w_{i\varkappa}$ identisch verschwinden, dass also $u_{1} \cdots u_{r}$ nicht sämmtlich ausgezeichnete Functionen unserer Functionengruppe sind.

Es sei demnach $u_{1}$ keine ausgezeichnete Function der Functionengruppe: $u_{1} \cdots u_{r}$. Dann verschwindet der Ausdruck:
\Folio{195}{Kapitel 9}{lie-II-contents}{\PrintNumber{195}{195}}\[
\sum_{1}^{r}{}^{\varkappa} (u_{1} u_{\varkappa}) \frac{\partial F(u_{1} \cdots u_{r})}{\partial u_{\varkappa}} = \sum_{1}^{r}{}^{\varkappa} w_{1\varkappa}(u_{1} \cdots u_{r}) \frac{\partial F}{\partial u_{\varkappa}}
\]
nicht für jedes $F$ identisch, es stellt somit:
\[
\sum_{1}^{r}{}^{\varkappa} w_{1\varkappa}(u_{1} \cdots u_{r}) \frac{\partial F}{\partial u_{\varkappa}} = 1
\]
in den Veränderlichen $u_{1} \cdots u_{r}$ eine lineare partielle Differentialgleichung dar, für deren Lösungen $F(u_{1} \allowbreak{}\cdots u_{r})$ der Ausdruck: $(u_{1} F)$ identisch den Werth $1$ besitzt. Also haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{9}{1} \textit{Ist $u_{1}$ keine ausgezeichnete Function der $r$-gliedrigen Functionengruppe $u_{1} \cdots u_{r}$ in den Veränderlichen $x_{1} \allowbreak{}\cdots x_{n},\allowbreak{} p_{1} \allowbreak{}\cdots p_{n}$, so giebt es in dieser Gruppe immer Functionen $F(u_{1} \allowbreak{}\cdots u_{r})$, welche die Gleichung: $(u_{1} F) = 1$ identisch befriedigen.}

Irgend eine derartige Function $F$ denken wir uns bestimmt; dieselbe ist offenbar von $u_{1}$ unabhängig und kann daher als $u_{2}$ gewählt werden, so dass wir von jetzt ab das Bestehen der Identität:
\[
(u_{1} u_{2})_{xp} \equiv 1
\]
voraussetzen können.

Nunmehr suchen wir alle Functionen der Gruppe: $u_{1} \cdots u_{r}$, welche sowohl mit $u_{1}$ als mit $u_{2}$ in Involution liegen, das heisst, wir suchen alle Functionen $f(u_{1} \allowbreak{}\cdots u_{r})$, welche den beiden linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-II-de-Kap-9-Eq-3}{}
\begin{equation}
\tag{3}
\left\{
\begin{aligned}
(u_{1} f)_{xp} = \frac{\partial f}{\partial u_{2}} &+ w_{13}(u) \frac{\partial f}{\partial u_{3}} + \cdots + w_{1r}(u) \frac{\partial f}{\partial u_{r}} = A_{1}(f) = 0 \\
(u_{2} f)_{xp} = -\frac{\partial f}{\partial u_{1}} &+ w_{23}(u) \frac{\partial f}{\partial u_{3}} + \cdots + w_{2r}(u) \frac{\partial f}{\partial u_{r}} = A_{2}(f) = 0
\end{aligned}
\right.
\end{equation}
in den Veränderlichen $u_{1} \cdots u_{r}$ identisch genügen.

Die beiden Gleichungen \hyperlink{lie-tg-II-de-Kap-9-Eq-3}{(3)} sind augenscheinlich von einander unabhängig, überdies ergiebt sich mit Benutzung der Jacobischen Identität:
\begin{align*}
A_{1}(A_{2}(f)) - A_{2}(A_{1}(f)) &\equiv (u_{1}(u_{2} f)) - (u_{2}(u_{1} f)) \\
&\equiv ((u_{1} u_{2}) f) \equiv (1, f) \\
&\equiv 0,
\end{align*}
folglich bilden sie ein zweigliedriges vollständiges System in den $r$ Veränderlichen $u_{1} \cdots u_{r}$ und haben gerade $r - 2$ unabhängige Lösungen $u'_{1} \allowbreak{}\cdots u'_{r-2}$ gemein.

Diese $r - 2$ Lösungen $u'_{1} \allowbreak{}\cdots u'_{r-2}$ bestimmen als Functionen von
\Folio{196}{Kapitel 9}{lie-II-contents}{\PrintNumber{196}{196}}$x_1 \cdots x_n$, $p_1 \cdots p_n$ betrachtet eine $(r - 2)$-gliedrige Functionengruppe, welche in der Functionengruppe: $u_1 \cdots u_r$ als Untergruppe enthalten ist. In der That nach dem \textit{Poisson}schen Theoreme (s.\ \mbox{\hyperlink{lie-tg-II-de-S-173}{S.~173}}) ergiebt sich, dass nicht blos $u_1' \cdots u_{r-2}'$ sondern auch alle $(u_i' u_\varkappa')_{xp}$ sowohl mit $u_1$ als mit $u_2$ in Involution liegen; da nun jedes $(u_i' u_\varkappa')_{xp}$ von vornherein nur von $u_1 \cdots u_r$ abhängt, so muss es die beiden Differentialgleichungen \hyperlink{lie-tg-II-de-Kap-9-Eq-3}{(3)} in den Veränderlichen $u_1 \cdots u_r$ befriedigen und daher eine Function von $u_1' \cdots u_{r-2}'$ allein sein.

Endlich ist noch leicht einzusehen, dass die $r$ Functionen: $u_1$, $u_2$, $u_1' \cdots u_{r-2}'$ nicht durch eine Relation verknüpft sein können; wären sie es nämlich, so müsste die betreffende Relation nothwendig $u_1$ oder $u_2$ enthalten, sie liesse sich daher entweder auf die Form:
\[
u_1 - \varphi(u_2, \, u_1' \cdots u_{r-2}') = 0
\]
oder auf die Form:
\[
u_2 - \psi(u_1, \, u_1' \cdots u_{r-2}') = 0
\]
bringen, aber in beiden Fällen kommt man auf einen Widerspruch, denn im ersten würde sich ergeben:
\[
(u_1 u_2)_{xp} = 1 \equiv (\varphi u_2)_{xp} \equiv 0
\]
und im zweiten entsprechend.

Demnach können wir den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{9}{2} \textit{Ist $u_1 \cdots u_r$ eine $r$-gliedrige Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ und besteht die Relation: $(u_1 u_2) = 1$, so bilden die Gleichungen:}
\begin{align*}
(u_1 f) = \frac{\partial f}{\partial u_2} &+ (u_1 u_3) \frac{\partial f}{\partial u_3} + \cdots + (u_1 u_r) \frac{\partial f}{\partial u_r} = 0 \\
(u_2 f) = - \frac{\partial f}{\partial u_1} &+ (u_2 u_3) \frac{\partial f}{\partial u_3} + \cdots + (u_2 u_r) \frac{\partial f}{\partial u_r} = 0
\end{align*}
\textit{in den Veränderlichen $u_1 \cdots u_r$ ein zweigliedriges vollständiges System mit $r - 2$ unabhängigen Lösungen: $u_1' \cdots u_{r-2}'$. Diese Lösungen bestimmen als Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$ betrachtet eine $(r - 2)$-gliedrige Untergruppe der Functionengruppe: $u_1 \cdots u_r$, überdies sind sie von $u_1$, $u_2$ unabhängig, es ist also: $u_1$, $u_2$, $u_1' \cdots u_{r-2}'$ eine Form der $r$-gliedrigen Gruppe: $u_1 \cdots u_r$.}

Zum Beweise dieses Satzes kann man übrigens auch folgendermassen gelangen.

Es sei $u_1 \cdots u_r$ eine $r$-gliedrige Functionengruppe, für welche die Relation $(u_1 u_2) = 1$ besteht, $v_1 \cdots v_{2n-r}$ seien unabhängige Functionen der zugehörigen $(2n - r)$-gliedrigen Polargruppe. Dann sind $u_1$, $u_2$, $v_1 \cdots v_{2n-r}$ nicht durch eine Relation verknüpft; denn bestände eine
\Folio{197}{Kapitel 9}{lie-II-contents}{\PrintNumber{197}{197}}Relation von der Form: $u_1 = \chi(u_2,\allowbreak{} \,\allowbreak{} v_1 \allowbreak{}\cdots v_{2n-r})$, so ergäbe sich die unmögliche Gleichung: $(u_1 u_2) = 1 = (\chi u_2) = 0$. In Folge dessen bestimmen die Functionen: $u_1$, $u_2$, $v_1 \cdots v_{2n-r}$ eine $(2n - r + 2)$-gliedrige Functionengruppe, deren Polargruppe $(r - 2)$-gliedrig und offenbar in der Functionengruppe: $u_1 \cdots u_r$ enthalten ist. Sind $u_1' \cdots u_{r-2}'$ unabhängige Functionen dieser Polargruppe, so sieht man genau wie oben ein, dass $u_1$, $u_2$, $u_1' \cdots u_{r-2}'$ von einander unabhängig sind und also eine Form der $r$-gliedrigen Functionengruppe $u_1 \cdots u_r$ bilden.

Indem wir den \mbox{\hyperlink{lie-tg-II-de-Kap-9-Satz-2}{Satz~2}} eine Reihe von Malen hintereinander anwenden, gelangen wir leicht zu der auf \mbox{\hyperlink{lie-tg-II-de-S-194}{S.~194}} angekündigten kanonischen Form der $r$-gliedrigen Gruppe: $u_1 \cdots u_r$.

Haben $u_1' \cdots u_{r-2}'$ die in dem \mbox{\hyperlink{lie-tg-II-de-Kap-9-Satz-2}{Satze~2}} auseinandergesetzte Bedeutung, so ist:
\[
u_1, \; u_2, \; u_1' \cdots u_{r-2}'
\]
eine neue Form der $r$-gliedrigen Functionengruppe: $u_1 \cdots u_r$ und zwar bestehen die Relationen:
\begin{gather*}
(u_1 u_2) = 1, \quad (u_1 u_\varkappa') = (u_2 u_\varkappa') = 0 \\
\range{\varkappa = 1 \cdots r - 2},
\end{gather*}
während: $u_1' \cdots u_{r-2}'$ ihrerseits eine $(r - 2)$-gliedrige Functionengruppe bestimmen.

Die Functionengruppe $u_1' \cdots u_{r-2}'$ behandeln wir nun genau so wie oben die ursprüngliche Gruppe: $u_1 \cdots u_r$. Also: wenn $u_1' \cdots u_{r-2}'$ kein $(r - 2)$-gliedriges Involutionssystem bilden, so wählen wir irgend eine nicht ausgezeichnete Function der Gruppe: $u_1' \cdots u_{r-2}'$ aus --- sie möge $u_3$ genannt werden ---, wir bestimmen irgend eine Function $u_4$ von $u_1' \cdots u_{r-2}'$, welche zu $u_3$ in der Beziehung: $(u_3 u_4) = 1$ steht, endlich suchen wir $r - 4$ unabhängige Functionen $u_1'' \allowbreak{}\cdots u_{r-4}''$ der $u'$, welche sowohl mit $u_3$ als mit $u_4$ in Involution liegen. Dann bestimmen: $u_1'' \allowbreak{}\cdots u_{r-4}''$ ihrerseits eine $(r - 4)$-gliedrige Functionengruppe, zugleich ist: $u_3$, $u_4$, $u_1'' \allowbreak{}\cdots u_{r-4}''$ eine neue Form der $(r - 2)$-gliedrigen Gruppe: $u_1' \cdots u_{r-2}'$ und endlich ist:
\[
u_1, \; u_2, \; u_3, \; u_4, \; u_1'' \cdots u_{r-4}''
\]
eine neue Form der $r$-gliedrigen Gruppe: $u_1 \cdots u_r$.

Bilden: $u_1'' \allowbreak{}\cdots u_{r-4}''$ kein Involutionssystem, so können wir die von ihnen bestimmte Gruppe wieder so behandeln, wie soeben die Gruppe: $u_1' \cdots u_{r-2}'$ und so weiter. In dieser Weise fahren wir fort und gelangen schliesslich zu einem $(r - 2m)$-gliedrigen Involutionssysteme: $u_1^{(m)} \allowbreak{}\cdots u_{r-2m}^{(m)}$, was übrigens nach \mbox{\hyperlink{lie-tg-II-de-Kap-8-Satz-3}{Satz~3}}, \mbox{\hyperlink{lie-tg-II-de-S-185}{S.~185}} nicht eher eintreten kann, als bis $r - 2m \leqq n$ ist.

\Folio{198}{Kapitel 9}{lie-II-contents}{\PrintNumber{198}{198}}
Diese Ergebnisse sprechen wir folgendermassen aus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{9}{3} \textit{Eine $r$-gliedrige Functionengruppe: $u_1 \cdots u_r$ in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ lässt sich stets auf eine solche Form:}
\begin{gather*}
P_1, \; X_1, \; P_2, \; X_2, \cdots P_m, \; X_m, \; X_{m+1} \cdots X_{m+q} \\
\range{n \geqq q = r - 2m; \; m + q \leqq r; \; m \geqq 0}
\end{gather*}
\textit{bringen, dass jedes $(P_i X_i)$ den Werth $1$ besitzt, während alle übrigen Ausdrücke: $(P_i P_\varkappa)$, $(P_i X_\varkappa)$, $(X_i X_\varkappa)$ identisch verschwinden.}

Die in diesem Satze angegebene Form ist es, welche wir als eine \textit{kanonische Form} der betreffenden Functionengruppe bezeichnen. Gruppen, die in kanonischer Form gegeben sind, nennen wir wohl auch der Kürze halber \textit{kanonische Gruppen}.

Aus den Entwickelungen, welche zu der kanonischen Form geführt haben, geht hervor, dass die einzelnen Functionen $P$ und $X$ in der kanonischen Form einer vorgelegten Functionengruppe keineswegs vollständig bestimmt sind, dass also eine jede Functionengruppe in unendlich vielen Weisen auf eine kanonische Form gebracht werden kann. Es wird sich indess bald zeigen, dass zu allen kanonischen Formen, die eine Functionengruppe erhalten kann, dieselben Werthe der Zahlen $q$ und $m$ gehören.

Liegt eine Functionengruppe in kanonischer Form:
\[
P_1 \cdots P_m, \; X_1 \cdots X_{m+q}
\]
vor, so lassen sich ihre ausgezeichneten Functionen sofort angeben.

Ist nämlich: $\Pi(P_1 \allowbreak{}\cdots P_m,\allowbreak{} \; X_1 \allowbreak{}\cdots X_{m+q})$ irgend eine Function der Gruppe, so bestehen die Relationen:
\begin{gather*}
(P_i \Pi) = \frac{\partial \Pi}{\partial X_i}, \quad (X_i \Pi) = - \frac{\partial \Pi}{\partial P_i} \range{i = 1 \cdots m} \\
(X_{m+1} \Pi) = \cdots = (X_{m+q} \Pi) = 0.
\end{gather*}
Soll daher $\Pi$ eine \textit{ausgezeichnete} Function sein, so darf es $X_1 \cdots X_m$, $P_1 \cdots P_m$ nicht enthalten, sondern darf nur von $X_{m+1} \allowbreak{}\cdots X_{m+q}$ abhängen. Andererseits ist aber jede Function von $X_{m+1} \allowbreak{}\cdots X_{m+q}$ eine ausgezeichnete Function der Gruppe, welche somit \textit{gerade $q$ unabhängige ausgezeichnete Functionen enthält}.

Hieraus folgt nun zunächst, dass zu \textit{allen kanonischen Formen $P_1 \cdots P_m$, $X_1 \allowbreak{}\cdots X_m \allowbreak{}\cdots X_{m+q}$ einer bestimmten Functionengruppe dieselben Werthe der Zahlen $q$ und $m$ gehören}.

Unsre Gruppe ist $(2m + q)$-gliedrig und ausgezeichnete Functionen enthält sie, wie wir eben gesehen, gerade $q$ von einander unabhängige, also können wir schliessen: die Differenz zwischen der Gliederzahl einer
\Folio{199}{Kapitel 9}{lie-II-contents}{\PrintNumber{199}{199}}Functionengruppe und der Anzahl ihrer unabhängigen ausgezeichneten Functionen ist stets eine gerade Zahl.

Eine $(2s + 1)$-gliedrige Functionengruppe enthält daher stets eine ungerade, eine $2s$-gliedrige stets eine gerade Anzahl von unabhängigen ausgezeichneten Functionen.

Ist eine $r$-gliedrige Functionengruppe in der nichtkanonischen Form: $u_1 \cdots u_r$ gegeben, so lässt sich nach \mbox{\hyperlink{lie-tg-II-de-S-191}{S.~191}} die Anzahl $q$ ihrer unabhängigen ausgezeichneten Functionen ohne Integration finden; die Zahl $r - q$ ist dann nach dem Obigen gerade, etwa gleich $2m$, man kann daher von vornherein sagen, dass jede kanonische Form der Gruppe die Gestalt:
\begin{gather*}
P_1, \; X_1, \; P_2, \; X_2, \cdots P_m, \; X_m, \; X_{m+1} \cdots X_{m+q} \\
(P_i P_\varkappa) = (P_i X_\varkappa) = (X_i X_\varkappa) \equiv 0 \range{i \neq \varkappa}, \quad (P_i X_i) \equiv 1
\end{gather*}
besitzen muss. Die wirkliche Aufstellung einer solchen kanonischen Form, also die Bestimmung eines derartigen Functionensystems: $P_1 \cdots P_m$, $X_1 \cdots X_{m+q}$ erfordert aber im Allgemeinen Integration.

Denken wir uns jetzt überhaupt $2m + q$ solche Functionen:
\[
P_1 \cdots P_m, \; X_1 \cdots X_{m+q}
\]
der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ vorgelegt, welche in den kanonischen Beziehungen:
\[
(P_i P_\varkappa) = (P_i X_\varkappa) = (X_i X_\varkappa) = 0 \range{i \neq \varkappa}, \quad (P_i X_i) = 1
\]
stehen.

Wären diese $2m + q$ Functionen durch eine Relation verknüpft, in welcher eine der $2m$ Functionen: $P_1 \cdots P_m$, $X_1 \cdots X_m$ etwa $P_1$ vorkäme, so wäre:
\[
P_1 \equiv \Phi(P_2 \cdots P_m, \; X_1 \cdots X_{m+q})
\]
und es würde folgen:
\[
(P_1 X_1) \equiv 1 \equiv (\Phi X_1) \equiv 0.
\]
Das ist ein Widerspruch, also kann eine Relation zwischen den Functionen $P_1 \cdots X_{m+q}$ höchstens die Functionen $X_{m+1} \allowbreak{}\cdots X_{m+q}$ enthalten. Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{9}{4} \textit{Stehen die $2m + q$ Functionen $P_1 \cdots P_m$, $X_1 \cdots X_{m+q}$ der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ in den kanonischen Beziehungen:}
\[
(P_i P_\varkappa) = (P_i X_\varkappa) = (X_i X_\varkappa) = 0 \range{i \neq \varkappa}, \quad (P_i X_i) = 1,
\]
\textit{so sind sie stets dann, aber auch nur dann von einander unabhängig, wenn die $q$ Functionen $X_{m+1} \allowbreak{}\cdots X_{m+q}$ es sind; ist diese Bedingung erfüllt, so bestimmen $P_1 \cdots P_m$, $X_1 \cdots X_{m+q}$ eine $(2m + q)$-gliedrige Functionengruppe, welche bereits die kanonische Form besitzt.}

\Folio{200}{Kapitel 9}{lie-II-contents}{\PrintNumber{200}{200}}
Die bisherigen Ergebnisse des gegenwärtigen Paragraphen fassen wir jetzt noch einmal kurz zusammen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{23} \gesperrt{\textit{Eine jede Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ kann die kanonische Form:}}
\[
P_1 \cdots P_m, \; X_1 \cdots X_{m+q}
\]
\gesperrt{\textit{erhalten, wo die $P$ und $X$ durch die Relationen:}}
\[
(P_i X_i) = 1, \quad (P_i P_\varkappa) = (P_i X_\varkappa) = (X_i X_\varkappa) = 0
\Sic{2-K064}\]
\gesperrt{\textit{verknüpft sind; hier ist $2m + q$ die Gliederzahl der Functionengruppe und $q$ die Zahl der unabhängigen ausgezeichneten Functionen, die Differenz zwischen diesen beiden Zahlen ist daher immer eine gerade Zahl; endlich sind $X_{m+1} \allowbreak{}\cdots X_{m+q}$ unabhängige ausgezeichnete Functionen der Gruppe und die allgemeinste ausgezeichnete Function ist eine willkürliche Function von $X_{m+1} \allowbreak{}\cdots X_{m+q}$.}}\EDNote{fn62}{200}{*)}{Lie, Verhandlungen der Ges.\ d.\ W.\ zu Christiania, März 1873.}

\begin{kleindruck}
Wir schalten hier noch eine Verallgemeinerung des \mbox{\hyperlink{lie-tg-II-de-Kap-9-Satz-2}{Satzes~2}}, \mbox{\hyperlink{lie-tg-II-de-S-196}{S.~196}} ein.

Es sei:
\[
u_1 \cdots u_m, \; u_{m+1} \cdots u_r
\]
eine $r$-gliedrige Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$, ferner sei $u_1 \cdots u_m$ eine $m$-gliedrige Untergruppe, aber eine solche, welche keine ausgezeichnete Function enthält, so dass die Determinante:
\[
\Delta = \sum \pm (u_1 u_1) \cdots (u_m u_m)
\]
nicht identisch verschwindet. Bildet man nun, indem man unter $U$ eine Function von $u_1 \cdots u_r$ versteht, die $m$ linearen partiellen Differentialgleichungen:
\begin{gather*}
(u_1 U) = (u_1 u_1) \frac{\partial U}{\partial u_1} + \cdots + (u_1 u_r) \frac{\partial U}{\partial u_r} = 0 \\
. \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \\
(u_m U) = (u_m u_1) \frac{\partial U}{\partial u_1} + \cdots + (u_m u_r) \frac{\partial U}{\partial u_r} = 0
\end{gather*}
in den Veränderlichen $u_1 \cdots u_r$, so erkennt man leicht, dass diese Gleichungen von einander unabhängig sind und ein $m$-gliedriges vollständiges System mit gerade $r - m$ unabhängigen Lösungen: $\mathfrak{u}_1 \allowbreak{}\cdots \mathfrak{u}_{r-m}$ bilden. Diese Lösungen: $\mathfrak{u}_1 \allowbreak{}\cdots \mathfrak{u}_{r-m}$ bestimmen offenbar eine $(r - m)$-gliedrige Functionengruppe, welche ebenfalls in der $r$-gliedrigen: $u_1 \cdots u_r$ als Untergruppe enthalten ist; sie sind andererseits von $u_1 \cdots u_m$ unabhängig, denn bestände zwischen $u_1 \cdots u_m$, $\mathfrak{u}_1 \allowbreak{}\cdots \mathfrak{u}_{r-m}$ eine Relation, so müsste dieselbe nach einer der Functionen $u_1 \cdots u_m$, etwa nach $u_1$ auflösbar sein, es wäre also:
\end{kleindruck}
\Folio{201}{Kapitel 9}{lie-II-contents}{\PrintNumber{201}{201}}\[
u_1 - \Psi(u_2 \cdots u_m, \, \mathfrak{u}_1 \cdots \mathfrak{u}_{r-m}) \equiv 0 \,;
\]
hieraus aber ergäben sich $m$ Identitäten von der Form:
\begin{gather*}
(u_1 u_\mu) - \frac{\partial \Psi}{\partial u_2} (u_2 u_\mu) - \cdots - \frac{\partial \Psi}{\partial u_m} (u_m u_\mu) = 0 \\
\range{\mu = 1 \cdots m},
\end{gather*}
welche nicht bestehen können, da die Determinante $\Delta$ von Null verschieden ist.

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{9}{5} \textit{Enthält die $r$-gliedrige Functionengruppe: $u_1 \cdots u_r$ in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $m$-gliedrige Untergruppe: $u_1 \cdots u_m$, welche keine ausgezeichnete Function besitzt, so enthält sie gerade $r - m$ unabhängige Functionen: $\mathfrak{u}_1 \allowbreak{}\cdots \mathfrak{u}_{r-m}$, welche mit allen $m$ Functionen $u_1 \cdots u_m$ in Involution liegen, diese Functionen: $\mathfrak{u}_1 \allowbreak{}\cdots \mathfrak{u}_{r-m}$ bestimmen ihrerseits eine $(r - m)$-gliedrige Untergruppe der $r$-gliedrigen und sind überdies von $u_1 \cdots u_m$ unabhängig, so dass: $u_1 \cdots u_m$, $\mathfrak{u}_1 \allowbreak{}\cdots \mathfrak{u}_{r-m}$ eine Form der Gruppe: $u_1 \cdots u_r$ ist.}

Der \mbox{\hyperlink{lie-tg-II-de-Kap-9-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-196}{S.~196}} ist ein besonderer Fall dieses Satzes, er wird erhalten, wenn man die beiden Voraussetzungen: $m = 2$ und: $(u_1 u_2) = 1$ hinzufügt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{52}

Hat man in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine kanonische Functionengruppe, deren Gliederzahl kleiner ist als $2n$, so kann man immer grössere kanonische Gruppen angeben, welche die betreffende Gruppe umfassen, insbesondere kann man immer eine $2n$-gliedrige Gruppe von dieser Beschaffenheit finden.

Es sei zunächst:
\hypertarget{lie-tg-II-de-Kap-9-Eq-A}{}
\begin{equation}
\tag{A}
P_1 \cdots P_m, \; X_1 \cdots X_{m+q}
\end{equation}
eine $(2m + q)$-gliedrige kanonische Gruppe mit $q > 0$ unabhängigen ausgezeichneten Functionen. Wir lassen eine der $q$ ausgezeichneten Functionen $X_{m+1} \allowbreak{}\cdots X_{m+q}$ weg, etwa $X_{m+1}$ und bekommen so die Gruppe:
\hypertarget{lie-tg-II-de-Kap-9-Eq-B}{}
\begin{equation}
\tag{B}
P_1 \cdots P_m, \; X_1 \cdots X_m, \; X_{m+2} \cdots X_{m+q}.
\end{equation}
Die Polargruppe dieser letzteren enthält $X_{m+1}$ und kann daher auf die Form:
\hypertarget{lie-tg-II-de-Kap-9-Eq-C}{}
\begin{equation}
\tag{C}
X_{m+1}, \; U_1, \; U_2 \cdots
\end{equation}
gebracht werden. Da nun $X_{m+1}$ der Gruppe \hyperlink{lie-tg-II-de-Kap-9-Eq-B}{(B)} nicht angehört, ist es keine ausgezeichnete Function der Gruppe \hyperlink{lie-tg-II-de-Kap-9-Eq-C}{(C)}, es giebt also (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-9-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-II-de-S-195}{S.~195}}) in der Gruppe \hyperlink{lie-tg-II-de-Kap-9-Eq-C}{(C)} sicher eine Function $P_{m+1}$, welche die Gleichung: $(P_{m+1} X_{m+1}) = 1$ erfüllt. Da dieses $P_{m+1}$ mit allen Functionen der Gruppe \hyperlink{lie-tg-II-de-Kap-9-Eq-B}{(B)} in Involution liegt, so befriedigen die $2m + q + 1$ Functionen:
\hypertarget{lie-tg-II-de-Kap-9-Eq-D}{}
\begin{equation}
\tag{D}
P_1 \cdots P_{m+1}, \; X_1 \cdots X_{m+q}
\end{equation}
\Folio{202}{Kapitel 9}{lie-II-contents}{\PrintNumber{202}{202}}die kanonischen Relationen und sind nach \mbox{\hyperlink{lie-tg-II-de-Kap-9-Satz-4}{Satz~4}}, \mbox{\hyperlink{lie-tg-II-de-S-199}{S.~199}} von einander unabhängig, weil $X_{m+2} \allowbreak{}\cdots X_{m+q}$ von einander unabhängig sind. Folglich bestimmen die Functionen \hyperlink{lie-tg-II-de-Kap-9-Eq-D}{(D)} eine $(2m + q + 1)$-gliedrige Gruppe, welche die ursprüngliche Gruppe \hyperlink{lie-tg-II-de-Kap-9-Eq-A}{(A)} umfasst und ebenfalls bereits in kanonischer Form vorliegt.

Durch wiederholte Anwendung der eben gemachten Ueberlegungen erhalten wir zuletzt eine kanonische Gruppe von der Gestalt:
\[
P_1 \cdots P_{m+q}, \; X_1 \cdots X_{m+q},
\]
also eine Gruppe ohne ausgezeichnete Functionen. Ist daher in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine kanonische Gruppe mit ausgezeichneten Functionen vorgelegt, so lässt sich immer eine kanonische Gruppe ohne ausgezeichnete Functionen angeben, in welcher die vorgelegte Gruppe als Untergruppe enthalten ist.

Demnach können wir uns nunmehr auf den Fall beschränken, dass eine kanonische Gruppe ohne ausgezeichnete Functionen, etwa die $2m$-gliedrige:
\hypertarget{lie-tg-II-de-Kap-9-Eq-E}{}
\begin{equation}
\tag{E}
P_1 \cdots P_m, \; X_1 \cdots X_m
\end{equation}
vorgelegt ist, und können grössere kanonische Gruppen suchen, welche diese $2m$-gliedrige umfassen.

Eine $(2m + 1)$-gliedrige Gruppe dieser Art und zwar eine mit \textit{einer} ausgezeichneten Function erhalten wir, wenn wir zu der vorgelegten eine beliebige Function $X_{m+1}$ ihrer Polargruppe hinzufügen. Aus dieser $(2m + 1)$-gliedrigen Gruppe:
\[
P_1 \cdots P_m, \; X_1 \cdots X_{m+1}
\]
können wir in der oben auseinandergesetzten Weise durch Hinzufügung einer Function $P_{m+1}$ eine $(2m + 2)$-gliedrige kanonische Gruppe:
\[
P_1 \cdots P_{m+1}, \; X_1 \cdots X_{m+1}
\]
herstellen, welche keine ausgezeichnete Function enthält. Indem wir dieses Verfahren mehrmals hintereinander anwenden, bekommen wir schliesslich eine $2n$-gliedrige kanonische Gruppe von der gewünschten Beschaffenheit. Zu einer solchen gelangt man übrigens am schnellsten, indem man zu der vorgelegten Gruppe \hyperlink{lie-tg-II-de-Kap-9-Eq-E}{(E)} gleich ihre ganze $2(n - m)$-gliedrige Polargruppe in kanonischer Form:
\[
P_{m+1} \cdots P_n, \; X_{m+1} \cdots X_n
\]
hinzunimmt. Die $2n$-gliedrige kanonische Gruppe lautet dann:
\[
P_1 \cdots P_n, \; X_1 \cdots X_n .
\]

Also haben wir den

\par\Needspace{4\baselineskip}
\Folio{203}{Kapitel 9}{lie-II-contents}{\PrintNumber{203}{203}}
\LieSatz{lie-tg-II-de}{9}{6} \textit{Ist $P_1 \cdots P_m$, $X_1 \cdots X_{m+q}$ eine $(2m + q)$-gliedrige kanonische Functionengruppe in den $2n$ Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$, so giebt es immer solche weitere Functionen: $P_{m+1} \cdots P_n$, $X_{m+q+1} \cdots X_n$, dass:}
\[
P_1 \cdots P_n, \; X_1 \cdots X_n
\]
\textit{eine $2n$-gliedrige kanonische Functionengruppe bestimmen.}

Die in diesem Satze definirten Functionen: $P_1 \cdots P_n$, $X_1 \cdots X_n$ stehen in den kanonischen Beziehungen:
\begin{gather*}
(P_i X_i) = 1, \; (P_i P_\varkappa) = (P_i X_\varkappa) = (X_i X_\varkappa) = 0 \\
\range{i, \varkappa = 1 \cdots n},
\end{gather*}
es giebt daher nach \mbox{\hyperlink{lie-tg-II-de-Thm-13}{Theorem~13}}, \mbox{\hyperlink{lie-tg-II-de-S-130}{S.~130}} eine solche Function $\Omega$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$, dass die Gleichungen:
\begin{gather*}
z' = z + \Omega(x, p), \; x_i' = X_i(x, p), \; p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
eine Berührungstransformation bestimmen.

Aus dieser Bemerkung werden wir sogleich Nutzen ziehen; mit den letzten Sätzen verbunden erledigt sie nämlich das Hauptproblem aus der Theorie der Functionengruppen, sie erlaubt zu entscheiden, unter welchen Bedingungen zwei $r$-gliedrige Functionengruppen durch Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-9-Eq-2}{(2)} in einander übergeführt werden können.

Wir denken uns also zwei $r$-gliedrige Functionengruppen vorgelegt, die eine: $u_1 \cdots u_r$ in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ und die andere: $w_1 \cdots w_r$ in den Veränderlichen: $y_1 \cdots y_n$, $q_1 \cdots q_n$ und wir fragen nach den Kriterien dafür, ob es eine Berührungstransformation von der Form:
\hypertarget{lie-tg-II-de-Kap-9-Eq-4}{}
\begin{gather}
\mathfrak{z} = z + \Phi(x, p), \; y_i = \Upsilon_i(x, p), \; q_i = K_i(x, p) \tag{4} \\
\range{i = 1 \cdots n} \notag
\end{gather}
giebt, welche die Gruppe: $u_1 \cdots u_r$ in die Gruppe: $w_1 \cdots w_r$ überführt, sodass also die $r$ Functionen $u_1 \cdots u_r$ der Veränderlichen $x$, $p$ bei Ausführung der betreffenden Berührungstransformation in solche Functionen der $y$, $q$ übergehen, welche sich durch $w_1 \cdots w_r$ allein ausdrücken lassen.

Soll es eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-9-Eq-4}{(4)} geben, welche die verlangte Ueberführung leistet, so ist nothwendig, dass die beiden Functionengruppen $u_1 \cdots u_r$ und $w_1 \cdots w_r$ gleichviele unabhängige ausgezeichnete Functionen enthalten. Diese nothwendige Bedingung ist aber zugleich hinreichend.

In der That, jede der beiden Gruppen möge gerade $q$ unabhängige ausgezeichnete Functionen enthalten, dann lässt sich die Gruppe $u_1 \cdots u_r$ auf eine kanonische Form:
\Folio{204}{Kapitel 9}{lie-II-contents}{\PrintNumber{204}{204}}\[
P_1 \cdots P_m, \; X_1 \cdots X_{m+q} \range{2m + q = r}
\]
bringen und die Gruppe $w_1 \cdots w_r$ ihrerseits auf eine kanonische Form:
\[
Q_1 \cdots Q_m, \; Y_1 \cdots Y_{m+q} .
\]
Auf Grund des \mbox{\hyperlink{lie-tg-II-de-Kap-9-Satz-6}{Satzes~6}}, \mbox{\hyperlink{lie-tg-II-de-S-203}{S.~203}} lassen sich ferner solche Functionen $P$, $X$ von den $x$, $p$ und $Q$, $Y$ von den $y$, $q$ bestimmen, dass auch:
\[
P_1 \cdots P_n, \; X_1 \cdots X_n \quad \text{und} \quad Q_1 \cdots Q_n, \; Y_1 \cdots Y_n
\]
kanonische Gruppen sind. Endlich kann man eine solche Function $\Omega$ von den $x$, $p$ und eine solche Function $O$ von den $y$, $q$ finden, dass sowohl die Gleichungen:
\begin{gather*}
z' = z + \Omega(x, p), \; x_i' = X_i(x, p), \; p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
als die Gleichungen:
\begin{gather*}
\mathfrak{z}' = \mathfrak{z} + O(y, q), \; y_i' = Y_i(y, q), \; q_i' = Q_i(y, q) \\
\range{i = 1 \cdots n}
\end{gather*}
eine Berührungstransformation darstellen. Dann aber bestimmen nach Seite 132 auch die Gleichungen:
\begin{gather*}
\mathfrak{z} + O(y, q) = z + \Omega(x, p), \; Y_i(y, q) = X_i(x, p), \; Q_i(y, q) = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
eine Berührungstransformation und zwar eine, welche nach den $\mathfrak{z}$, $y$, $q$ aufgelöst die Form \hyperlink{lie-tg-II-de-Kap-9-Eq-4}{(4)} erhält. Diese Berührungstransformation führt $P_1 \cdots P_m$, $X_1 \cdots X_{m+q}$ in bezüglich $Q_1 \cdots Q_m$, $Y_1 \cdots Y_{m+q}$ über und verwandelt demnach die Functionengruppe: $u_1 \cdots u_r$ in die Gruppe: $v_1 \cdots v_r$\Sic{2-K067}. 
Damit ist unsere Behauptung bewiesen und wir haben das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{24} \gesperrt{\textit{Eine $r$-gliedrige Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ lässt sich dann und nur dann durch eine Berührungstransformation von der Form:}}
\begin{gather*}
z' = z + \Omega(x, p), \; x_i' = X_i(x, p), \; p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\gesperrt{\textit{in eine andere $r$-gliedrige Gruppe in den $x$, $p$ überführen, wenn beide Functionengruppen gleichviele unabhängige ausgezeichnete Functionen enthalten.}}\EDNote{fn63}{204}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, Decbr. 1872 und März 1873; Math. Ann. Bd. VIII.}

Hieraus folgt sogleich noch das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{25} \gesperrt{\textit{Eine Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ besitzt nur zwei Eigenschaften\EDMark{fn63}{*)}, welche bei allen Berührungstransformationen von der Gestalt:}}
\Folio{205}{Kapitel 9}{lie-II-contents}{\PrintNumber{205}{205}}
\begin{gather}
z' = z + \Omega(x, p), \; x_i' = X_i(x, p), \; p_i' = P_i(x, p) \tag{2} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\gesperrt{\textit{erhalten bleiben, die erste Eigenschaft ist ihre Gliederzahl, die zweite die Zahl der unabhängigen ausgezeichneten Functionen, welche die Gruppe enthält.}}

Wir wollen zwei $r$-gliedrige Functionengruppen in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ stets dann zu demselben \textit{Typus von Functionengruppen} rechnen, wenn die eine durch eine Berührungstransformation von der Gestalt \hyperlink{lie-tg-II-de-Kap-9-Eq-2}{(2)} in die andere übergeführt werden kann; dagegen rechnen wir sie zu verschiedenen Typen, wenn eine solche Ueberführung nicht möglich ist. Nach dieser Definition erhalten wir den Inbegriff aller $r$-gliedrigen Functionengruppen, welche ein und demselben Typus angehören, wenn wir auf eine Gruppe des betreffenden Typus alle Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-9-Eq-2}{(2)} ausführen.

Es erhebt sich nun die Frage: Wie viele verschiedene Typen von $r$-gliedrigen Functionengruppen giebt es in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$?

Die Antwort auf diese Frage lässt sich auf Grund des \mbox{\hyperlink{lie-tg-II-de-Thm-24}{Theorems~24}} sofort geben. Zwei $r$-gliedrige Functionengruppen gehören nämlich offenbar dann und nur dann zu demselben Typus, wenn sie beide gleichviele, etwa $q$ unabhängige ausgezeichnete Functionen enthalten, es giebt in Folge dessen soviele verschiedene Typen von $r$-gliedrigen Functionengruppen, als die Zahl $q$ verschiedene Werthe haben kann. Dabei ist zu bemerken, dass $q < r$ 
und $\leqq n$\Sic{2-K068} sein muss, und dass $r - q$ stets eine gerade Zahl ist. Man sieht also, dass die Zahl der betreffenden Typen endlich und $\leqq r$ ist. Da die Zahl $r$ selbst nicht grösser als $2n$ sein kann, so erhellt zugleich, dass es überhaupt in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ blos eine endliche Anzahl Typen von Functionengruppen giebt.

Ist: $u_1 \cdots u_r$ eine $r$-gliedrige Functionengruppe mit der kanonischen Form:
\[
P_1 \cdots P_m, \; X_1 \cdots X_{m+q}
\]
und sind $P_{m+1} \cdots P_n$, $X_{m+q+1} \cdots X_n$ solche Functionen, dàss\Sic{2-K069}: 
$P_1 \cdots P_n$, $X_1 \cdots X_n$ eine $2n$-gliedrige kanonische Functionengruppe bestimmen, so ist es oft empfehlenswerth durch eine Berührungstransformation von der Form:
\begin{gather*}
z' = z + \Omega(x, p), \; x_i' = X_i(x, p), \; p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
die $P$, $X$ an Stelle der $p$, $x$ als neue Veränderliche einzuführen. Wir nennen diese neuen Veränderlichen \textit{kanonische Veränderliche}.

\Folio{206}{Kapitel 9}{lie-II-contents}{\PrintNumber{206}{206}}
Wir sahen auf \mbox{\hyperlink{lie-tg-II-de-S-198}{S.~198}}, dass jede $r$-gliedrige Functionengruppe: $u_1 \cdots u_r$ in $x_1 \cdots x_n$, $p_1 \cdots p_n$ in unendlich vielen Weisen auf eine kanonische Form gebracht werden kann.

Es seien:
\[
P_1 \cdots P_m,\ X_1 \cdots X_{m+q} \range{2m + q = r}
\]
und:
\[
\mathfrak{P}_1 \cdots \mathfrak{P}_m,\ \mathfrak{X}_1 \cdots \mathfrak{X}_{m+q} \range{2m + q = r}
\]
zwei verschiedene kanonische Formen derselben $r$-gliedrigen Functionengruppe: $u_1 \cdots u_r$ und zwar sei die erste Form in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ geschrieben, die zweite in $x_1' \cdots x_n'$, $p_1' \cdots p_n'$. Erinnern wir uns nun der Entwickelungen, welche wir beim Beweise des \mbox{\hyperlink{lie-tg-II-de-Thm-24}{Theorems~24}}, \mbox{\hyperlink{lie-tg-II-de-S-204}{S.~204}} benutzt haben, so sehen wir, dass es eine Berührungstransformation von der Form:
\[
z' = z + \Omega(x, p),\ x_i' = Y_i(x, p),\ p_i' = K_i(x, p) \range{i = 1 \cdots n}
\]
giebt, welche jedes $P_i$ in das entsprechende $\mathfrak{P}_i$ und jedes $X_\varkappa$ in das entsprechende $\mathfrak{X}_\varkappa$ überführt; bei dieser Berührungstransformation geht offenbar jede Function von $u_1 \cdots u_r$ wieder in eine Function von $u_1 \cdots u_r$ über, mit andern Worten: die Functionengruppe geht in sich selbst über. Also:

\textit{Sind zwei verschiedene kanonische Formen einer $r$-gliedrigen Functionengruppe: $u_1 \cdots u_r$ in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ vorgelegt, so giebt es immer eine Berührungstransformation von der Gestalt} \hyperlink{lie-tg-II-de-Kap-9-Eq-2}{(2)}, \textit{welche die Gruppe: $u_1 \cdots u_r$ invariant lässt und die eine kanonische Form in die andere überführt.}

Zum Schlusse möge noch der Satz angeführt werden:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{9}{7} \textit{Hat man in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige Functionengruppe und eine Untergruppe derselben, so ist es immer möglich, eine solche kanonische Form\Sic{2-R3.7} der $r$-gliedrigen Gruppe anzugeben, dass auch die Untergruppe in kanonischer Form erscheint.}

Den Beweis, welcher keinerlei Schwierigkeiten darbietet, unterdrücken wir.\EDNote{fn64}{206}{*)}{Lie, Math. Ann. Bd. VIII, S. 262 f.}

\begin{center}\rule{2cm}{0.4pt}\end{center}

\par\Needspace{10\baselineskip}
\Folio{207}{Kapitel 10}{lie-II-contents}{\PrintNumber{207}{207}}
\LieKapitel{lie-tg-II-de}{10}{Erledigung eines allgemeinen Transformationsproblems.}{Kapitel 10. Erledigung eines allgemeinen Transformationsproblems.}

Wir kehren zur Behandlung des allgemeinen Problems zurück, bei dessen Inangriffnahme wir seinerzeit (\mbox{\hyperlink{lie-tg-II-de-Kap-8}{Kap.~8}}, \mbox{\hyperlink{lie-tg-II-de-S-178}{S.~178}} ff.) auf den Begriff „Functionengruppe“ geführt wurden. Jetzt, wo wir die Theorie der Functionengruppen entwickelt haben, wird uns die Erledigung des Problems ohne Schwierigkeit gelingen.

Das Problem, um welches es sich handelt, kann folgendermassen ausgesprochen werden:

In den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ sind $r$ Functionen $U_1 \cdots U_r$ vorgelegt und in den Veränderlichen $y_1 \cdots y_n$, $q_1 \cdots q_n$ $r$ Functionen: $V_1 \cdots V_r$, es soll angegeben werden, unter welchen Bedingungen eine Berührungstransformation von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-10-Eq-1}{}
\begin{equation}\tag{1}
\mathfrak{z} = z + \Omega(x, p),\ y_i = \Pi_i(x, p),\ q_i = K_i(x, p) \range{i = 1 \cdots n}
\end{equation}
existiert, welche $U_1 \cdots U_r$ bezüglich in $V_1 \cdots V_r$ überführt.

Zunächst werden wir dieses Problem für einen besonderen Fall erledigen, sodann aber in voller Allgemeinheit.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{53}

Der besondere Fall, auf dessen Betrachtung wir uns vorerst beschränken, ist der, dass die Functionen $U_1 \cdots U_r$ von einander unabhängig sind und paarweise in Beziehungen von der Form:
\hypertarget{lie-tg-II-de-Kap-10-Eq-2}{}
\begin{equation}\tag{2}
(U_i U_\varkappa) = \Omega_{i\varkappa}(U_1 \cdots U_r) \range{i, \varkappa = 1 \cdots r}
\end{equation}
stehen, mit andern Worten: $U_1 \cdots U_r$ sollen eine $r$-gliedrige Functionengruppe bestimmen.

Soll es nun unter diesen Voraussetzungen eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-10-Eq-1}{(1)} geben, welche $U_1 \cdots U_r$ in bezüglich $V_1 \cdots V_r$ überführt, so müssen $V_1 \cdots V_r$ natürlich vor allen Dingen ebenfalls von einander unabhängig sein. Ferner haben wir früher (\mbox{\hyperlink{lie-tg-II-de-Kap-8}{Kap.~8}}, \mbox{\hyperlink{lie-tg-II-de-S-182}{S.~182}}) gesehen, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-10-Eq-2}{(2)} bei jeder Berührungstransformation \hyperlink{lie-tg-II-de-Kap-10-Eq-1}{(1)}, welche $U_1 \cdots U_r$ in $V_1 \cdots V_r$ überführt, die folgende Gestalt annehmen:
\hypertarget{lie-tg-II-de-Kap-10-Eq-2p}{}
\begin{equation}\tag{2$'$}
(V_i V_\varkappa)_{yq} = \Omega_{i\varkappa}(V_1 \cdots V_r) \range{i, \varkappa = 1 \cdots r}.
\end{equation}
Mithin ergiebt sich, dass die $r$ unabhängigen Functionen $V_1 \cdots V_r$ ihrerseits auch eine $r$-gliedrige Functionengruppe bestimmen müssen,
\Folio{208}{Kapitel 10}{lie-II-contents}{\PrintNumber{208}{208}}und zwar derart, dass jedes $(V_i V_\varkappa)_{yq}$ sich geradeso durch $V_1 \cdots V_r$ ausdrückt wie $(U_i U_\varkappa)_{xp}$ durch $U_1 \cdots U_r$.

Damit sind gewisse Bedingungen gefunden, welche für die Existenz einer Berührungstransformation \hyperlink{lie-tg-II-de-Kap-10-Eq-1}{(1)} von der verlangten Beschaffenheit nothwendig sind; wir werden zeigen, dass diese nothwendigen Bedingungen zugleich hinreichend sind.

Die beiden Functionensysteme: $U_1 \cdots U_r$ und $V_1 \cdots V_r$ mögen die angegebenen Bedingungen erfüllen, das heisst, es mögen sowohl $U_1 \cdots U_r$, als $V_1 \cdots V_r$ von einander unabhängig sein und es mögen mit den Relationen \hyperlink{lie-tg-II-de-Kap-10-Eq-2}{(2)} zugleich die Relationen \hyperlink{lie-tg-II-de-Kap-10-Eq-2p}{$(2')$} bestehen.

Nach den Regeln des vorigen Kapitels können wir die Gruppe: $U_1 \cdots U_r$ auf eine kanonische Form:
\[
P_1 \cdots P_m,\ X_1 \cdots X_{m+q} \range{2m + q = r}
\]
bringen. Diese kanonische Form sei durch die $r$ von einander unabhängigen Relationen:
\[
X_i = \Phi_i(U_1 \cdots U_r),\ P_\varkappa = \Psi_\varkappa(U_1 \cdots U_r) \range{i = 1 \cdots m;\ \varkappa = 1 \cdots m + q}
\Sic{2-K070}\]
bestimmt. Ferner denken wir uns die $r$ Functionen:
\[
Y_i = \Phi_i(V_1 \cdots V_r),\ Q_\varkappa = \Psi_\varkappa(V_1 \cdots V_r) \range{i = 1 \cdots m;\ \varkappa = 1 \cdots m + q}
\Sic{2-K070}\]
berechnet, welche selbstverständlich von einander unabhängig sind. Unter den gemachten Voraussetzungen werden nun die Ausdrücke:
\[
(Q_i Q_\varkappa)_{yq},\ (Q_i Y_\varkappa)_{yq},\ (Y_i Y_\varkappa)_{yq}
\]
genau dieselben Functionen von $V_1 \cdots V_r$, welche die entsprechenden Ausdrücke:
\[
(P_i P_\varkappa)_{xp},\ (P_i X_\varkappa)_{xp},\ (X_i X_\varkappa)_{xp}
\]
von $U_1 \cdots U_r$ sind; berücksichtigen wir daher, dass die $P$ und die $X$ in den kanonischen Beziehungen:
\[
(P_i P_\varkappa)_{xp} = (P_i X_\varkappa)_{xp} = (X_i X_\varkappa)_{xp} \equiv 0 \;\;{\scriptstyle(i \neq \varkappa)},\quad (P_i X_i)_{xp} \equiv 1
\]
stehen, so erkennen wir sofort, dass zwischen den $Q$ und den $Y$ dieselben kanonischen Beziehungen:
\[
(Q_i Q_\varkappa)_{yq} = (Q_i Y_\varkappa)_{yq} = (Y_i Y_\varkappa)_{yq} \equiv 0 \;\;{\scriptstyle(i \neq \varkappa)},\quad (Q_i Y_i)_{yq} \equiv 1
\]
stattfinden. Folglich ist das System der $r$ von einander unabhängigen Functionen: $Q_1 \cdots Q_m$, $Y_1 \cdots Y_{m+q}$ eine kanonische Form der Gruppe: $V_1 \cdots V_r$.

Jetzt erinnern wir uns der Entwickelungen auf \mbox{\hyperlink{lie-tg-II-de-S-203}{S.~203}} f. Aus denen geht hervor, dass es eine Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-10-Eq-1}{(1)}
\Folio{209}{Kapitel 10}{lie-II-contents}{\PrintNumber{209}{209}}giebt, welche die Functionen: $X_1 \cdots X_m$, $P_1 \cdots P_{m+q}$\Sic{2-K071} bezüglich in: $Y_1 \cdots Y_m$, $Q_1 \cdots Q_{m+q}$ überführt. Es liegt auf der Hand, dass diese Berührungstransformation auch $U_1 \cdots U_r$ bezüglich in $V_1 \cdots V_r$ verwandelt, zugleich verwandelt sie natürlich die durch $U_1 \cdots U_r$ bestimmte Functionengruppe in diejenige, welche durch $V_1 \cdots V_r$ bestimmt ist.

Demnach gilt das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{26} \gesperrt{\textit{Bestimmen die $r$ unabhängigen Functionen: $U_1 \cdots U_r$ der Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige Functionengruppe und die $r$ unabhängigen Functionen: $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$ der Veränderlichen: $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ ebenfalls eine $r$-gliedrige Functionengruppe, so giebt es dann und nur dann eine Berührungstransformation:}}
\hypertarget{lie-tg-II-de-Kap-10-Eq-3}{}
\begin{equation}\tag{3}
z' = z + \Omega(x, p),\ x_i' = X_i(x, p),\ p_i' = P_i(x, p) \range{i = 1 \cdots n},
\end{equation}
\gesperrt{\textit{welche $U_1 \cdots U_r$ in bezüglich $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$ überführt, wenn jedes $(\mathfrak{U}_i \mathfrak{U}_\varkappa)_{x'p'}$ sich durch $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$ genau so ausdrückt, wie das entsprechende $(U_i U_\varkappa)_{xp}$ durch $U_1 \cdots U_r$.}}

Bestimmen also die $r$ unabhängigen Functionen: $U_1 \cdots U_r$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige Functionengruppe, so ist das Bestehen der Relationen:
\[
(U_i U_\varkappa)_{xp} = \Omega_{i\varkappa}(U_1 \cdots U_r) \range{i, \varkappa = 1 \cdots r}
\]
die einzige Eigenschaft des Functionensystems: $U_1 \cdots U_r$, welche gegenüber allen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-10-Eq-3}{(3)} invariant bleibt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{54}

Nunmehr wollen wir annehmen, dass die beiden Functionensysteme: $U_1 \cdots U_r$ und $V_1 \cdots V_r$, welche wir uns in der Einleitung des Kapitels gegeben dachten, vollständig beliebig sind, und wollen untersuchen, unter welchen Bedingungen es eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-10-Eq-1}{(1)} giebt, welche $U_1 \ldots U_r$ in bezüglich $V_1 \ldots V_r$ überführt.

Unter den $r$ Functionen: $U_1 \ldots U_r$ gebe es gerade $m$ von einander unabhängige, etwa: $U_1 \ldots U_m$, während $U_{m+1} \ldots U_r$ sich als Functionen von $U_1 \ldots U_m$ allein ausdrücken lassen:
\[
U_{m+\mu} \equiv W_\mu(U_1 \ldots U_m) \range{\mu = 1 \cdots r - m}.
\]
Zur Existenz einer Berührungstransformation von der verlangten Beschaffenheit ist dann offenbar nothwendig, dass auch $V_1 \ldots V_m$ von einander unabhängig sind und dass $V_{m+1} \ldots V_r$ sich durch $V_1 \ldots V_m$
\Folio{210}{Kapitel 10}{lie-II-contents}{\PrintNumber{210}{210}}genau so ausdrücken lassen, wie oben $U_{m+1} \cdots U_r$ durch $U_1 \cdots U_m$, das heisst es muss sein:
\[
V_{m+\mu} \equiv W_\mu(V_1 \cdots V_m) \range{\mu = 1 \cdots r - m}.
\]
Sind diese Bedingungen erfüllt, so braucht man blos noch zu untersuchen, ob es eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-10-Eq-1}{(1)} giebt, welche $U_1 \cdots U_m$ bezüglich in $V_1 \cdots V_m$ überführt, denn bei einer solchen Berührungstransformation verwandeln sich $U_{m+1} \cdots U_r$ augenscheinlich von selbst in $V_{m+1} \cdots V_r$.

Damit ist der Fall, dass $U_1 \cdots U_r$ nicht von einander unabhängig sind, auf den Fall eines Functionensystems zurückgeführt, welches aus von einander unabhängigen Functionen besteht, wir können daher ohne die Allgemeinheit der Untersuchung zu beeinträchtigen, von vornherein die Annahme machen, dass $U_1 \cdots U_r$ von einander unabhängig sind, $V_1 \cdots V_r$ müssen es dann natürlich auch sein.

Von jetzt ab nehmen wir an, dass sowohl $U_1 \cdots U_r$ als auch $V_1 \cdots V_r$ von einander unabhängig sind.

Wir bilden die sämmtlichen Ausdrücke $(U_i U_\varkappa)_{xp}$ und wählen unter ihnen so viele als möglich aus, welche von $U_1 \cdots U_r$ und unter einander unabhängig sind; die so gefundenen Functionen bezeichnen wir mit: $U_{r+1}' \allowbreak{}\cdots U_{r_1}'$. Ferner bilden wir alle Ausdrücke: $(U_i U_\varkappa')_{xp}$, $(U_i' U_\varkappa')_{xp}$ und wählen unter ihnen so viele als möglich aus, welche sowohl von $U_1 \cdots U_r$, $U_{r+1}' \allowbreak{}\cdots U_{r_1}'$ als unter einander unabhängig sind, sie mögen: $U_{r_1+1}'' \allowbreak{}\cdots U_{r_2}''$ heissen. Ebenso wählen wir unter den Ausdrücken: $(U_i U_\varkappa'')$, $(U_i' U_\varkappa'')$, $(U_i'' U_\varkappa'')$ so viele als möglich aus, welche von $U_1 \cdots U_{r_2}''$ und unter einander unabhängig sind, und bezeichnen sie mit: $U_{r_2+1}''' \allowbreak{}\cdots U_{r_3}'''$. In entsprechender Weise gelangen wir zu gewissen Functionen: $U_{r_3+1}^{(4)} \allowbreak{}\cdots U_{r_4}^{(4)}$, welche von $U_1 \allowbreak{}\cdots U_{r_3}'''$ und unter einander unabhängig sind, und so weiter.

Die eben definirten ganzen Zahlen: $r_1$, $r_2 \cdots$ genügen den Bedingungen:
\[
r_1 \geqq r,\ r_2 \geqq r_1,\ \cdots\ r_{h+1} \geqq r_h,\ \cdots,
\]
ist aber einmal ein $r_{h+1} = r_h$, so sind augenscheinlich auch $r_{h+2}$, $r_{h+3} \cdots$ alle gleich $r_h$. Nun sind die Zahlen $r_1$, $r_2 \cdots$ andrerseits alle $\leqq 2n$, denn es giebt ja nicht mehr als $2n$ von einander unabhängige Functionen der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$. In Folge dessen muss es eine endliche ganze Zahl $l \geqq 0$ geben, so beschaffen, dass zwar für $h < l$ jedes $r_{h+1}$ grösser ist als $r_h$, dass aber $r_{l+1}$, $r_{l+2}$, $\cdots$ sämmtlich gleich $r_l$ sind.

\Folio{211}{Kapitel 10}{lie-II-contents}{\PrintNumber{211}{211}}
Diese Zahl $l$ denken wir uns bestimmt und die Functionen: $U'_{r+1} \allowbreak{}\cdots U^{(l)}_{r_l}$ alle gebildet. Dann sind:
\[
U_1 \cdots U_r,\ U'_{r+1} \cdots U'_{r_1},\ \cdots U^{(l)}_{r_{l-1}+1} \cdots U^{(l)}_{r_l}
\]
unabhängige Functionen von solcher Beschaffenheit, dass sich die Ausdrücke:
\hypertarget{lie-tg-II-de-Kap-10-Eq-4}{}
\begin{equation}\tag{4}
\left\{
\begin{array}{lcccc}
(U_i U_\varkappa)_{xp}, & (U_i U'_\varkappa)_{xp} & \cdot & \cdot & (U_i U^{(l)}_\varkappa)_{xp} \\
 & (U'_i U'_\varkappa)_{xp} & \cdot & \cdot & (U'_i U^{(l)}_\varkappa)_{xp} \\
 & & \cdot & \cdot & \cdot \\
 & & & & (U^{(l)}_i U^{(l)}_\varkappa)_{xp}
\end{array}
\right.
\end{equation}
sämmtlich als Functionen von $U_1 \allowbreak{}\cdots U^{(l)}_{r_l}$ allein darstellen lassen. Mit andern Worten: $U_1 \allowbreak{}\cdots U^{(l)}_{r_l}$ bestimmen eine $r_l$-gliedrige Functionengruppe, welcher alle $r$ Functionen $U_1 \cdots U_r$ angehören, und zwar ist das augenscheinlich die \textit{kleinste} Functionengruppe von dieser Beschaffenheit.

Soll nun eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-10-Eq-1}{(1)} die Functionen: $U_1 \cdots U_r$ bezüglich in $V_1 \cdots V_r$ überführen, so muss sie zu gleicher Zeit: $U'_{r+1} \allowbreak{}\cdots U'_{r_1}$, $U''_{r_1+1} \allowbreak{}\cdots U^{(l)}_{r_l}$ in gewisse Functionen: $V'_{r+1} \allowbreak{}\cdots V'_{r_1}$\Sic{2-S2.211}
$V''_{r_1+1} \allowbreak{}\cdots V^{(l)}_{r_l}$ von $y_1 \cdots y_n$, $q_1 \cdots q_n$ verwandeln. Diese Functionen: $V'_{r+1} \cdots$ sind vollkommen bestimmt und leicht angebbar. Es sind ja $U'_{r+1} \allowbreak{}\cdots U'_{r_1}$ gewisse $r_1 - r$ unter den Ausdrücken $(U_i U_\varkappa)_{xp}$; bei der betreffenden Berührungstransformation geht aber jedes $(U_i U_\varkappa)_{xp}$ in das entsprechende: $(V_i V_\varkappa)_{yq}$ über; folglich sind die Functionen: $V'_{r+1} \allowbreak{}\cdots V'_{r_1}$, in welche $U'_{r+1} \allowbreak{}\cdots U'_{r_1}$ übergehen, einfach diejenigen $r_1 - r$ unter den Ausdrücken $(V_i V_\varkappa)_{yq}$, welche jenen $r_1 - r$ von den Ausdrücken $(U_i U_\varkappa)_{xp}$ entsprechen. Ferner sind $U''_{r_1+1} \allowbreak{}\cdots U''_{r_2}$ gewisse $r_2 - r_1$ unter den Ausdrücken: $(U_i U'_\varkappa)_{xp}$, $(U'_i U'_\varkappa)_{xp}$, die Functionen $V''_{r_1+1} \allowbreak{}\cdots V''_{r_2}$ sind natürlich die $r_2 - r_1$ entsprechenden unter den Ausdrücken: $(V_i V'_\varkappa)_{yq}$, $(V'_i V'_\varkappa)_{yq}$. Genau in derselben Weise lassen sich $V''_{r_2+1} \allowbreak{}\cdots V^{(l)}_{r_l}$\Sic{2-K072} finden.

Sind $V'_{r+1} \allowbreak{}\cdots V^{(l)}_{r_l}$ sämmtlich berechnet, so ist offenbar blos noch zu untersuchen, ob es eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-10-Eq-1}{(1)} giebt, welche $U_1 \cdots U_r$, $U'_{r+1} \allowbreak{}\cdots U^{(l)}_{r_l}$ in $V_1 \cdots V_r$, $V'_{r+1} \allowbreak{}\cdots V^{(l)}_{r_l}$ überführt.

Die Durchführung dieser Untersuchung ist sehr leicht. Da näm-\Sic{2-K073} $U_1 \allowbreak{}\cdots U^{(l)}_{r_l}$
von einander unabhängig sind und eine $r_l$-gliedrige \Folio{212}{Kapitel 10}{lie-II-contents}{\PrintNumber{212}{212}}Functionengruppe bestimmen, so kann es eine Berührungstransformation von der verlangten Beschaffenheit nur dann geben, wenn auch $V_1 \allowbreak{}\cdots V^{(l)}_{r_l}$ von einander unabhängig sind und eine $r_l$-gliedrige Functionengruppe bestimmen. Zu diesen Bedingungen tritt endlich nach \mbox{\hyperlink{lie-tg-II-de-Thm-26}{Theorem~26}}, \mbox{\hyperlink{lie-tg-II-de-S-209}{S.~209}} noch die weitere hinzu, dass die Functionen:
\hypertarget{lie-tg-II-de-Kap-10-Eq-5}{}
\begin{equation}\tag{5}
\left\{
\begin{array}{lcccc}
(V_i V_\varkappa)_{yq}, & (V_i V'_\varkappa)_{nq} & \cdot & \cdot & (V_i V^{(l)}_\varkappa)_{yq} \\
 & (V'_i V'_\varkappa)_{yq} & \cdot & \cdot & (V'_i V^{(l)}_\varkappa)_{yq} \\
 & & \cdot & \cdot & \cdot \\
 & & & & (V^{(l)}_i V^{(l)}_\varkappa)_{yq}
\end{array}
\right.
\Sic{2-K074}\end{equation}
sich durch $V_1 \allowbreak{}\cdots V^{(l)}_{r_l}$ genau so ausdrücken müssen, wie die entsprechenden Functionen \hyperlink{lie-tg-II-de-Kap-10-Eq-4}{(4)} durch $U_1 \allowbreak{}\cdots U^{(l)}_{r_l}$. Damit sind die Bedingungen gefunden, welche zur Existenz einer Berührungstransformation von der verlangten Beschaffenheit nothwendig und hinreichend sind.

Aus den Entwickelungen des gegenwärtigen Paragraphen erhalten wir zunächst das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{27} \gesperrt{\textit{Sind in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ irgend $r$ Functionen: $U_1 \cdots U_r$ vorgelegt und in den Veränderlichen: $x'_1 \cdots x'_n$, $p'_1 \cdots p'_n$ irgend $r$ Functionen: $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$, so kann man stets durch Differentiationen und Eliminationen entscheiden, ob es eine Berührungstransformation von der Gestalt:}}
\begin{gather*}
z' = z + \Omega(x, p),\ x'_i = X_i(x, p),\ p'_i = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\gesperrt{\textit{giebt, welche $U_1 \cdots U_r$ bezüglich in $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$ überführt.}}\EDNote{fn65}{212}{*)}{Lie, Math. Ann. Bd. VIII.}

Die obenstehenden Entwickelungen bestimmen überdies alle Eigenschaften eines beliebigen Functionensystems: $U_1(x,\allowbreak{} p) \allowbreak{}\cdots U_r(x,\allowbreak{} p)$, welche gegenüber allen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-10-Eq-3}{(3)} invariant bleiben.

\begin{center}\rule{2cm}{0.4pt}\end{center}

\par\Needspace{10\baselineskip}
\Folio{213}{Kapitel 11}{lie-II-contents}{\PrintNumber{213}{213}}
\LieKapitel{lie-tg-II-de}{11}{Homogene Functionengruppen und ihre ausgezeichneten Functionen.}{Kapitel 11. Homogene Functionengruppen und ihre ausgezeichneten Functionen.}

In diesem und in dem nächsten Kapitel beschränken wir uns auf die Betrachtung solcher Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche in den $p$ homogen sind, oder, wie wir uns kürzer ausdrücken wollen: wir betrachten blos \textit{homogene} Functionen. Dementsprechend bringen wir auch blos homogene Berührungstransformationen in Anwendung, sonst aber sind die Entwickelungen dieses und des nächsten Kapitels denen der drei vorhergehenden vollkommen parallel.

\textit{Sind $H^{(i)}$ und $H^{(\varkappa)}$ homogene Functionen von bezüglich $i$-ter und $\varkappa$-ter Ordnung in den $p$, so werden offenbar alle einzelnen Glieder des Ausdrucks:}
\[
\sum_1^n{}^\nu \left( \frac{\partial H^{(i)}}{\partial p_\nu} \frac{\partial H^{(\varkappa)}}{\partial x_\nu} - \frac{\partial H^{(i)}}{\partial x_\nu} \frac{\partial H^{(\varkappa)}}{\partial p_\nu} \right) = (H^{(i)} H^{(\varkappa)})
\]
\textit{homogene Functionen $(i + \varkappa - 1)$-ter Ordnung und der ganze Ausdruck $(H^{(i)} H^{(\varkappa)})$ in Folge dessen ebenfalls.} Nimmt man daher $m$ homogene Functionen $H_1 \cdots H_m$, so erhält man aus denselben auch bei beliebig oft wiederholten Klammeroperationen $(H_i H_\varkappa)$, $\mathbf{(}(H_i H_\varkappa) H_j\mathbf{)}$ u. s. w. stets nur homogene Functionen. Dieser Umstand bietet die natürliche Veranlassung zur Einführung des Begriffs: \textit{homogene Functionengruppe}.

\textit{Eine $r$-gliedrige Functionengruppe in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ soll homogen heissen, sobald sie $r$ unabhängige Functionen enthält, welche in den $p$ homogen sind.}

Aus dieser Definition erhellt unmittelbar, dass eine homogene Functionengruppe in $x_1 \cdots x_n$, $p_1 \cdots p_n$ bei jeder homogenen Berührungstransformation in diesen Veränderlichen wieder in eine homogene Functionengruppe übergeht.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{55}

Es seien $r$ unabhängige homogene Functionen $H_1 \cdots H_r$ einer $r$-gliedrigen homogenen Functionengruppe vorgelegt und zwar sei jedes $H_\varkappa$ homogen von der Ordnung $s_\varkappa$, so dass also die Gleichungen:
\[
\sum_1^n{}^i p_i \frac{\partial H_\varkappa}{\partial p_i} = s_\varkappa H_\varkappa \range{\varkappa = 1 \cdots r}
\]
bestehen. Bedeutet dann $F$ eine beliebige Function von den $H$, so findet man:
\[
\sum_1^n{}^i p_i \frac{\partial F}{\partial p_i} = \sum_1^r{}^\varkappa \frac{\partial F}{\partial H_\varkappa} \sum_1^n{}^i p_i \frac{\partial H_\varkappa}{\partial p_i} = \sum_1^r{}^\varkappa s_\varkappa H_\varkappa \frac{\partial F}{\partial H_\varkappa},
\]
\Folio{214}{Kapitel 11}{lie-II-contents}{\PrintNumber{214}{214}}wo der Ausdruck rechter Hand nur von $H_1 \cdots H_r$ abhängt. Das heisst, es gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{11}{1} \textit{Enthält eine homogene Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ die Function $F(x, p)$, so enthält sie stets auch die Function:}
\[
p_1 \frac{\partial F}{\partial p_1} + \cdots + p_n \frac{\partial F}{\partial p_n}.
\]

Diese wichtige Eigenschaft ist für die homogenen Gruppen charakteristisch. Ist nämlich eine $r$-gliedrige Functionengruppe $K_1 \cdots K_r$ so beschaffen, dass mit $\Phi(K_1 \cdots K_r)$ stets auch $\sum p_i \frac{\partial \Phi}{\partial p_i}$ der Gruppe angehört, so enthält sie $r$ unabhängige homogene Functionen und ist daher homogen.

Der Beweis hierfür ist sehr einfach. Unter der gemachten Voraussetzung befriedigen die Functionen $K$ Relationen von der Form:
\[
\sum_1^n{}^i p_i \frac{\partial K_j}{\partial p_i} = \Omega_j(K_1 \cdots K_r) \range{j = 1 \cdots r}.
\]
Wären hier alle $\Omega_j$ gleich Null, so wären schon die $K_j$ homogen und zwar alle von der nullten Ordnung. Verschwinden dagegen nicht alle $\Omega_j$, so stellt die Gleichung:
\[
\sum_1^n{}^i p_i \frac{\partial N(K_1 \cdots K_r)}{\partial p_i} = \sum_1^r{}^j \Omega_j(K_1 \cdots K_r) \frac{\partial N}{\partial K_j} = 0
\]
eine lineare partielle Differentialgleichung in den $r$ Veränderlichen $K_1 \cdots K_r$ dar; irgend $r - 1$ unabhängige Lösungen $N_1 \cdots N_{r-1}$ dieser Gleichung sind dann ebensoviele unabhängige homogene Functionen nullter Ordnung der Gruppe. Um endlich eine $r$-te von $N_1 \cdots N_{r-1}$ unabhängige, homogene Function der Gruppe zu finden, braucht man nur irgend eine Lösung der Differentialgleichung:
\[
\sum_1^n{}^i p_i \frac{\partial F(K_1 \cdots K_r)}{\partial p_i} = \sum_1^r{}^j \Omega_j(K_1 \cdots K_r) \frac{\partial F}{\partial K_j} = F
\]
aufzusuchen; jede solche Lösung ist homogen von erster Ordnung in den $p$, sie gehört der Gruppe an und ist ausserdem offenbar von $N_1 \cdots N_{r-1}$ unabhängig. Damit ist die Richtigkeit der oben ausgesprochenen Behauptung erwiesen.

Aus den angestellten Ueberlegungen folgt zugleich, dass eine $r$-gliedrige homogene Functionengruppe stets mindestens $r - 1$ unabhängige homogene Functionen nullter Ordnung enthält.

Enthält die Gruppe $r$ solche Functionen, etwa: $N_1 \cdots N_r$, so sind
\Folio{215}{Kapitel 11}{lie-II-contents}{\PrintNumber{215}{215}}augenscheinlich ihre sämmtlichen Functionen homogen von nullter Ordnung. Nun werden die Ausdrücke $(N_i N_\varkappa)$ homogen von $(-1)$-ter Ordnung, sie sind aber andrerseits Functionen der Gruppe und müssen daher von nullter Ordnung sein. Das ist nur möglich, wenn alle $(N_i N_\varkappa)$ identisch verschwinden, wenn also alle Functionen der Gruppe paarweise in Involution liegen.

Enthält die Gruppe blos $r - 1$ unabhängige homogene Functionen nullter Ordnung, etwa: $N_1 \cdots N_{r-1}$, so kann man nach dem Obigen stets eine von $N_1 \cdots N_{r-1}$ unabhängige Function erster Ordnung $H$ finden, welche der Gruppe angehört. Dann ist: $N_1 \cdots N_{r-1}$, $H$ eine Form der Gruppe. Unter Umständen kann es jedoch bequemer sein, die Gruppe auf die Form:
\[
H_1 = N_1 H,\ \cdots H_{r-1} = N_{r-1} H,\quad H_r = H
\]
zu bringen, wo alle $r$ Functionen homogen von erster Ordnung sind.

Die vorstehenden einzelnen Ergebnisse wollen wir jetzt im Zusammenhange noch einmal aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{28} \gesperrt{\textit{Eine Functionengruppe in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ ist dann und nur dann homogen, wenn immer zugleich mit der Function: $F(x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n)$ auch die Function:}}
\[
p_1 \frac{\partial F}{\partial p_1} + \cdots + p_n \frac{\partial F}{\partial p_n}
\]
\gesperrt{\textit{der Gruppe angehört. Enthält eine $r$-gliedrige homogene Functionengruppe $r$ unabhängige homogene Functionen von nullter Ordnung in den $p$, so sind alle ihre Functionen homogen von nullter Ordnung und liegen ausserdem paarweise in Involution; in jedem andern Falle kann die Gruppe eine Form erhalten, in der ausser einer Function von erster nur solche von nullter Ordnung auftreten.}}\EDNote{fn66}{215}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, 1872, 1873; Math. Ann., Bd. VIII.}

Hierzu fügen wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{11}{2} \textit{Die gemeinsamen Functionen von zwei homogenen Functionengruppen bilden ihrerseits eine homogene Functionengruppe.}

In der That, sind $K_1 \cdots K_r$ und $L_1 \cdots L_m$ zwei homogene Functionengruppen, so bilden die gemeinsamen Functionen beider Gruppen nach \mbox{\hyperlink{lie-tg-II-de-Kap-8}{Kap.~8}}, \mbox{\hyperlink{lie-tg-II-de-Kap-8-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-II-de-S-181}{S.~181}} jedenfalls eine Functionengruppe $g$. Ist nun $\mathfrak{H}$ irgend eine Function von $g$, so gehört die Function:
\[
p_1 \frac{\partial \mathfrak{H}}{\partial p_1} + \cdots + p_n \frac{\partial \mathfrak{H}}{\partial p_n}
\]
stets sowohl der Gruppe: $K_1 \cdots K_r$ als der Gruppe: $L_1 \cdots L_m$ an und
\Folio{216}{Kapitel 11}{lie-II-contents}{\PrintNumber{216}{216}}ist in Folge dessen wieder eine Function von $g$. Demnach ist die Gruppe $g$ wirklich homogen.

Hier mögen einige Bemerkungen über den Begriff \textit{homogene Berührungstransformationen} ihren Platz finden.

Wenn eine Berührungstransformation in den $x, p$:
\hypertarget{lie-tg-II-de-Kap-11-Eq-1}{}
\begin{equation}
z' = z + \Omega(x, p), \quad x'_{\varkappa} = X_{\varkappa}(x, p), \quad p'_{\varkappa} = P_{\varkappa}(x, p) \tag{1}
\end{equation}
alle Functionen von $x_1 \cdots x_n$, $\frac{p_1}{p_n} \allowbreak{}\cdots \frac{p_{n-1}}{p_n}$ in Functionen von $x'_1 \cdots x'_n$, $\frac{p'_1}{p'_n},\allowbreak{} \allowbreak{}\cdots \frac{p'_{n-1}}{p'_n}$ überführt, so müssen alle $X_i$ und auch alle $\frac{P_i}{P_{\varkappa}}$ von nullter Ordnung in den $p$ sein. Folglich (s.\ S.\ 213) sind alle:
\[
\left(\frac{P_i}{P_{\varkappa}} X_i\right) = \frac{1}{P_{\varkappa}}
\]
homogen von $(-1)$-ter Ordnung und alle $P_{\varkappa}$ homogen von erster Ordnung in den $p$. Hieraus folgt nach den Entwickelungen der Seite 133, dass $\Omega$ eine Constante ist, welche ohne Beschränkung gleich Null gesetzt werden kann. Also:

\textit{Die homogenen Berührungstransformationen in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ sind die einzigen Berührungstransformationen von der Form} \hyperlink{lie-tg-II-de-Kap-11-Eq-1}{(1)}\textit{, welche die Grössen:}
\[
x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}
\]
\textit{unter sich transformiren.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{56}

Bei Untersuchung der homogenen Functionengruppen ist der folgende Satz von grossem Nutzen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{11}{3} \textit{Ist $H$ eine in den $p$ homogene Function von $x_1 \cdots x_n$, $p_1 \cdots p_n$ und ist: $f = K$ eine Lösung der linearen partiellen Differentialgleichung: $(Hf) = 0$, so ist stets auch:}
\[
f = p_1 \frac{\partial K}{\partial p_1} + \cdots + p_n \frac{\partial K}{\partial p_n}
\]
\textit{eine Lösung dieser Gleichung.}

Um denselben zu beweisen, setzen wir:
\[
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} = Bf
\]
und:
\[
(Hf) = \sum_1^n{}_i \left(\frac{\partial H}{\partial p_i} \frac{\partial f}{\partial x_i} - \frac{\partial H}{\partial x_i} \frac{\partial f}{\partial p_i}\right) = Af;
\]
dann ergiebt sich:
\[
B(A(f)) - A(B(f)) = \sum_1^n{}_i B \frac{\partial H}{\partial p_i} \frac{\partial f}{\partial x_i} - \sum_1^n{}_i \left\{ B \frac{\partial H}{\partial x_i} + (Hp_i) \right\} \frac{\partial f}{\partial p_i}.
\]
\Folio{217}{Kapitel 11}{lie-II-contents}{\PrintNumber{217}{217}}Ist nun $H$ homogen von der $m$-ten Ordnung, so sind die Differentialquotienten von $H$ nach den $p_i$ und $x_i$ homogen von der $(m - 1)$-ten bez.\ $m$-ten Ordnung, was durch die Gleichungen:
\[
BH = mH, \quad B \frac{\partial H}{\partial p_i} = (m - 1) \frac{\partial H}{\partial p_i}, \quad B \frac{\partial H}{\partial x_i} = m \frac{\partial H}{\partial x_i}
\]
ausgedrückt wird. Also folgt:
\[
BAf - ABf = (m - 1)(Hf)
\]
oder was auf dasselbe hinauskommt:
\hypertarget{lie-tg-II-de-Kap-11-Eq-A}{}
\begin{equation}
\sum_1^n{}_i p_i \frac{\partial (Hf)}{\partial p_i} - \left(H, \sum_1^n{}_i p_i \frac{\partial f}{\partial p_i}\right) = (m - 1)(Hf). \tag{A}
\end{equation}

Ersetzen wir endlich hier $f$ durch irgend eine Lösung $K$ der linearen partiellen Differentialgleichung: $(Hf) = 0$, so verschwinden zwei Glieder identisch und wir bekommen:
\[
\left(H, \sum_1^n{}_i p_i \frac{\partial K}{\partial p_i}\right) \equiv 0,
\]
womit der Satz bewiesen ist.

Es sei nun $H_1 \cdots H_r$ eine $r$-gliedrige homogene Functionengruppe und zwar seien der Einfachheit wegen die $r$ Functionen $H_1 \cdots H_r$ sämmtlich homogen gewählt.

Die $(2n - r)$-gliedrige Polargruppe: $K_1 \cdots K_{2n-r}$ der Gruppe: $H_1 \cdots H_r$ wird von allen Functionen gebildet, welche das $r$-gliedrige vollständige System:
\hypertarget{lie-tg-II-de-Kap-11-Eq-2}{}
\begin{equation}
(H_1 f) = 0, \cdots (H_r f) = 0 \tag{2}
\end{equation}
in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ befriedigen. Nach dem eben bewiesenen Satze ist aber mit $K$ zugleich stets auch $\sum p_i \frac{\partial K}{\partial p_i}$ eine Lösung des vollständigen Systems \hyperlink{lie-tg-II-de-Kap-11-Eq-2}{(2)}, folglich (\mbox{\hyperlink{lie-tg-II-de-Thm-28}{Theorem~28}}, S.\ 215) ist die Gruppe $K_1 \cdots K_{2n-r}$ ihrerseits homogen.

Wir haben somit das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{29} \gesperrt{\textit{Die Polargruppe einer homogenen Functionengruppe ist ebenfalls homogen.}}\EDNote{fn67}{217}{*)}{\gesperrt{Lie}, Verhandlungen der Ges.\ d.\ W.\ zu Christiania 1873; Math.\ Ann.\ Bd.\ VIII.}

Die $r + 1$ Gleichungen:
\hypertarget{lie-tg-II-de-Kap-11-Eq-3}{}
\begin{equation}
(H_1 f) = 0, \cdots (H_r f) = 0, \quad \sum_1^n{}_i p_i \frac{\partial f}{\partial p_i} = 0 \tag{3}
\end{equation}
definiren den Inbegriff aller Functionen von nullter Ordnung, welche
\Folio{218}{Kapitel 11}{lie-II-contents}{\PrintNumber{218}{218}}es in der Gruppe: $K_1 \cdots K_{2n-r}$ giebt. Dabei sind zwei Fälle denkbar. Einmal kann $\sum p_i \frac{\partial f}{\partial p_i} = 0$ eine Folge der übrigen $r$ Gleichungen \hyperlink{lie-tg-II-de-Kap-11-Eq-3}{(3)} sein; das tritt offenbar stets dann und nur dann ein, wenn alle Functionen der Gruppe $K_1 \cdots K_{2n-r}$ homogen von der nullten Ordnung sind. Im zweiten Falle bilden die obigen $r + 1$ Gleichungen ein $(r + 1)$-gliedriges vollständiges System mit $2n - r - 1$ unabhängigen Lösungen, dann enthält die Gruppe: $K_1 \cdots K_{2n-r}$ nur $2n - r - 1$ unabhängige Functionen nullter Ordnung.

Ist $U$ eine ausgezeichnete Function der Gruppe $H_1 \cdots H_r$, so ist auch $\sum p_i \frac{\partial U}{\partial p_i}$ eine ausgezeichnete Function, denn $\sum p_i \frac{\partial U}{\partial p_i}$ gehört ebenso wie $U$ sowohl der Gruppe $H_1 \cdots H_r$ als der Gruppe $K_1 \cdots K_{2n-r}$ an. Wir schliessen daraus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{11}{4} \textit{Die ausgezeichneten Functionen einer homogenen Gruppe bilden ihrerseits eine homogene Gruppe.}

Dieser Satz ist offenbar ein besonderer Fall des \mbox{\hyperlink{lie-tg-II-de-Kap-11-Satz-2}{Satzes~2}}, S.\ 215.

Die ausgezeichneten Functionen einer Functionengruppe liegen, wie wir wissen, paarweise in Involution. Bei den ausgezeichneten Functionen einer homogenen Functionengruppe sind nun zwei Fälle zu unterscheiden, denn diese ausgezeichneten Functionen sind entweder alle oder nicht alle homogen von nullter Ordnung.

Es fragt sich, woran man bei einer vorgelegten homogenen Functionengruppe erkennt, welcher von diesen beiden Fällen eintritt.

Ist eine $r$-gliedrige homogene Functionengruppe vorgelegt, so denken wir uns in derselben $r$ unabhängige Functionen: $H_1 \cdots H_r$ ausgewählt, welche sämmtlich in den $p$ homogen von erster Ordnung sind. Das lässt sich nach S.\ 214 f.\ immer erreichen, ausgenommen wenn alle Functionen der Gruppe von der nullten Ordnung sind; in diesem Falle aber liegen alle Functionen der Gruppe paarweise in Involution, die Gruppe besteht daher aus lauter ausgezeichneten Functionen nullter Ordnung, so dass unsere ganze Frage von vornherein erledigt ist.

Also $H_1 \cdots H_r$ sind sämmtlich homogen von der ersten Ordnung. Die ausgezeichneten Functionen der Gruppe: $H_1 \cdots H_r$ sind nun nach S.\ 191 die gemeinsamen Lösungen der $r$ linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-II-de-Kap-11-Eq-4}{}
\begin{equation}
(H_{\varkappa} H_1) \frac{\partial U}{\partial H_1} + \cdots + (H_{\varkappa} H_r) \frac{\partial U}{\partial H_r} = 0 \range{\varkappa = 1 \cdots r} \tag{4}
\end{equation}
in den $r$ Veränderlichen $H_1 \cdots H_r$. Es giebt ausserdem gerade $m$
\Folio{219}{Kapitel 11}{lie-II-contents}{\PrintNumber{219}{219}}unabhängige ausgezeichnete Functionen, wenn von der Determinante:
\[
\Sigma \pm (H_1 H_1) \cdots (H_r H_r)
\]
alle $(r - m + 1)$-reihigen Unterdeterminanten identisch verschwinden, während nicht alle $(r - m)$-reihigen dies thun. Die ausgezeichneten Functionen nullter Ordnung unsrer Gruppe genügen ausser den obigen Gleichungen auch noch der folgenden:
\[
\sum_1^n{}_i p_i \frac{\partial U}{\partial p_i} = \sum_1^r{}_{\varkappa} H_{\varkappa} \frac{\partial U}{\partial H_{\varkappa}} = 0
\]
und sind dadurch als homogen von nullter Ordnung definirt. Ist diese Gleichung eine Folge von \hyperlink{lie-tg-II-de-Kap-11-Eq-4}{(4)}, so sind alle ausgezeichneten Functionen unsrer Gruppe von der nullten Ordnung; andernfalls enthält die Gruppe blos $m - 1$ unabhängige ausgezeichnete Functionen nullter Ordnung.

Um die gestellte Frage erledigen zu können, braucht man also nur die Matrix:
\[
\begin{vmatrix}
(H_1 H_1) & \cdot & (H_1 H_r) \\
\cdot & \cdot & \cdot \\
(H_r H_1) & \cdot & (H_r H_r) \\
H_1 & \cdot & H_r
\end{vmatrix}
\]
aufzustellen und zu untersuchen, ob alle $(r - m + 1)$-reihigen Determinanten derselben verschwinden oder nicht.

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{11}{5} \textit{Sind $H_1 \cdots H_r$ unabhängige homogene Functionen erster Ordnung einer $r$-gliedrigen homogenen Functionengruppe in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$, so kann man durch Determinantenbildung nicht blos die Zahl der unabhängigen ausgezeichneten Functionen dieser Gruppe finden, sondern auch die Zahl der unabhängigen ausgezeichneten Functionen nullter Ordnung.}

Weiss man von einer vorgelegten $r$-gliedrigen Functionengruppe: $u_1 \cdots u_r$, dass sie homogen ist, kennt man aber noch nicht $r$ unabhängige homogene Functionen erster Ordnung dieser Gruppe, so kann man gleichwohl stets ohne Integration entscheiden, wieviele unabhängige ausgezeichnete Functionen nullter Ordnung diese Gruppe enthält. Man bestimmt nämlich zunächst nach S.\ 191 die Anzahl $m$ aller unabhängigen ausgezeichneten Functionen der Gruppe. Sodann bildet man ein $(2n - r)$-gliedriges vollständiges System:
\[
A_{\varkappa} f = \sum_1^n{}_i \alpha_{\varkappa i}(x, p) \frac{\partial f}{\partial x_i} + \sum_1^n{}_i \beta_{\varkappa i}(x, p) \frac{\partial f}{\partial p_i} = 0 \range{\varkappa = 1 \cdots 2n - r},
\]
welches $u_1 \cdots u_r$ zu unabhängigen Lösungen hat, endlich stellt man das System der linearen partiellen Differentialgleichungen:
\Folio{220}{Kapitel 12}{lie-II-contents}{\PrintNumber{220}{220}}\[
A_1(f) = 0, \cdots A_{2n-r}(f) = 0, \quad (u_1 f) = 0, \cdots (u_r f) = 0
\]
auf und untersucht, ob dasselbe die Gleichung:
\[
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} = 0
\]
nach sich zieht. Ist das der Fall, so sind alle ausgezeichneten Functionen der Gruppe: $u_1 \cdots u_r$ homogen von nullter Ordnung, ist es nicht der Fall, so enthält die Gruppe blos $m - 1$ unabhängige ausgezeichnete Functionen von dieser Beschaffenheit.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{12}{Die kanonischen Formen und die invarianten Eigenschaften der homogenen Functionengruppen. Erledigung eines allgemeinen Transformationsproblems.}{Kapitel 12. Die kanonischen Formen und die invarianten Eigenschaften der homogenen Functionengruppen. Erledigung eines allgemeinen Transformationsproblems.}

Wir erledigen in diesem Kapitel die Frage, was für Eigenschaften einer homogenen Functionengruppe gegenüber allen homogenen Berührungstransformationen invariant bleiben. Zu diesem Behufe entwickeln wir zunächst eine Theorie der kanonischen Formen homogener Functionengruppen.

Schliesslich soll noch gezeigt werden, wie sich das in \mbox{\hyperlink{lie-tg-II-de-Kap-10}{Kapitel~10}} behandelte Transformationsproblem erledigen lässt, wenn man sich auf homogene Berührungstransformationen in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ beschränkt. Dadurch werden wir in den Stand gesetzt, das allgemeine Transformationsproblem zu erledigen, von welchem wir in der Einleitung des gegenwärtigen Abschnitts ausgingen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{57}

In Kap.\ 9 sahen wir, dass jede Functionengruppe, sie mochte nun homogen sein oder nicht, eine kanonische Form: $P_1 \cdots P_m$, $X_1 \cdots X_q$ erhalten kann, für welche die kanonischen Relationen:
\[
(P_i X_i) = 1, \quad (P_i P_{\varkappa}) = (P_i X_{\varkappa}) = (X_i X_{\varkappa}) = 0
\]
identisch bestehen. Eine \textit{homogene} Functionengruppe kann nun auf eine noch speciellere kanonische Form gebracht werden, es ist nämlich, wie wir jetzt zeigen wollen, bei einer solchen Gruppe stets möglich zu erreichen, dass die $P_i$ homogen von erster, die $X_i$ homogen von nullter Ordnung in den $p$ werden.

Wir denken uns in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ irgend $r$ unabhängige Functionen: $u_1 \cdots u_r$ vorgelegt, welche eine $r$-gliedrige homogene Functionengruppe bestimmen.

\Folio{221}{Kapitel 12}{lie-II-contents}{\PrintNumber{221}{221}}
Betrachten wir zunächst den besonderen Fall, dass $u_1 \cdots u_r$ ein $r$-gliedriges Involutionssystem bilden. Sind dann die Functionen: $u_1 \cdots u_r$ alle homogen von nullter Ordnung in den $p$, so setzen wir einfach: $X_1 = u_1,\allowbreak{} \allowbreak{}\cdots X_r = u_r$ und haben damit bereits die Gruppe auf eine kanonische Form gebracht. Sind dagegen $u_1 \cdots u_r$ nicht sämmtlich homogen von nullter Ordnung, so können wir nach \mbox{\hyperlink{lie-tg-II-de-S-215}{S.~215}} $r$ solche unabhängige Functionen: $H_1 \cdots H_r$ von $u_1 \cdots u_r$ finden, welche in $p_1 \cdots p_r$\Sic{2-K077} homogen von erster Ordnung sind; dann ist: $P_1 = H_1,\allowbreak{} \allowbreak{}\cdots P_r = H_r$ eine kanonische Form der Gruppe: $u_1 \cdots u_r$.

Damit ist der Fall erledigt, dass $u_1 \cdots u_r$ ein $r$-gliedriges Involutionssystem bilden, wir können daher von jetzt ab voraussetzen, dass die $r$ Functionen: $u_1 \cdots u_r$ nicht alle paarweise in Involution liegen. Dadurch ist es dem Theorem~28, \mbox{\hyperlink{lie-tg-II-de-S-215}{S.~215}} zufolge ausgeschlossen, dass $u_1 \cdots u_r$ sämmtlich homogen von nullter Ordnung sind, und es muss deshalb nach diesem selben Theoreme möglich sein, die Gruppe: $u_1 \cdots u_r$ auf eine Form: $N_1 \allowbreak{}\cdots N_{r-1},\allowbreak{} H$ zu bringen, in welcher $N_1 \cdots N_{r-1}$ homogen von nullter Ordnung in den $p$ sind, während $H$ homogen von erster Ordnung ist.

Die Form: $N_1 \allowbreak{}\cdots N_{r-1},\allowbreak{} H$ der Gruppe: $u_1 \cdots u_r$ legen wir im Folgenden zu Grunde. Wir bemerken noch, dass die Relationen: $(u_i u_{\varkappa}) = w_{i\varkappa}(u_1 \allowbreak{}\cdots u_r)$ für diese Form: $N_1 \allowbreak{}\cdots N_{r-1},\allowbreak{} H$ der Gruppe folgende Gestalt annehmen:
\hypertarget{lie-tg-II-de-Kap-12-Eq-1}{}
\begin{gather}
\left\{
\begin{aligned}
(N_{\varkappa} H) &= \psi_{\varkappa}(N_1 \cdots N_{r-1}) \\
(N_{\varkappa} N_j) &= \frac{\varphi_{\varkappa j}(N_1 \cdots N_{r-1})}{H}
\end{aligned}
\right. \tag{1} \\
\range{\varkappa, j = 1 \cdots r - 1}. \notag
\end{gather}
Die Ausdrücke: $(N_{\varkappa} H)$ und $H(N_{\varkappa} N_j)$ werden nämlich alle homogen von nullter Ordnung in den $p$, sie müssen sich daher als Functionen von $N_1 \cdots N_{r-1}$ allein darstellen lassen.

Unter den gemachten Voraussetzungen sind jedenfalls $N_1 \cdots N_{r-1}$ nicht sämmtlich ausgezeichnete Functionen unsrer Gruppe. (Vgl. Satz~6, \mbox{\hyperlink{lie-tg-II-de-S-191}{S.~191}}.) Ist demnach etwa $N_1$ keine ausgezeichnete Function, so lässt sich immer eine Function:
\[
F = H . \Omega(N_1 \cdots N_{r-1})
\]
von erster Ordnung angeben, welche zu $N_1$ in der Beziehung: $(FN_1) \equiv 1$ steht. Für $\Omega$ ergiebt sich nämlich die Bedingungsgleichung:
\[
(HN_1)\Omega + \sum_{1}^{r-1}{}_{\varkappa} H(N_{\varkappa} N_1) \frac{\partial \Omega}{\partial N_{\varkappa}} = 1,
\]
welche bei Benutzung der Gleichungen \hyperlink{lie-tg-II-de-Kap-12-Eq-1}{(1)} die Form:
\Folio{222}{Kapitel 12}{lie-II-contents}{\PrintNumber{222}{222}}
\hypertarget{lie-tg-II-de-Kap-12-Eq-2}{}
\begin{equation}
\sum_{1}^{r-1}{}_{\varkappa} \varphi_{\varkappa 1}(N_1 \cdots N_{r-1}) \frac{\partial \Omega}{\partial N_{\varkappa}} = 1 + \psi_1(N_1 \cdots N_{r-1}) . \Omega \tag{2}
\end{equation}
annimmt. Hier verschwinden die Coefficienten: $\varphi_{11} \allowbreak{}\cdots \varphi_{r-1,\allowbreak{} 1},\allowbreak{} \psi_1$ nicht sämmtlich, also stellt \hyperlink{lie-tg-II-de-Kap-12-Eq-2}{(2)} in den Veränderlichen $N_1 \cdots N_{r-1}$ eine lineare partielle Differentialgleichung dar, welche Lösungen besitzt. Jede Lösung dieser Differentialgleichung liefert mit $H$ multiplicirt eine Function $F$ von der verlangten Beschaffenheit.

Auf der andern Seite können wir uns jedoch auch die Function \textit{erster} Ordnung $H$ so gewählt denken, dass sie keine ausgezeichnete Function unsrer Gruppe ist, dann giebt es immer Functionen nullter Ordnung: $\Phi(N_1 \allowbreak{}\cdots N_{r-1})$, welche der Bedingung:
\[
(H\Phi) = \sum_{1}^{r-1}{}_{\varkappa} (HN_{\varkappa}) \frac{\partial \Phi}{\partial N_{\varkappa}} = 1
\]
genügen. Diese Bedingung ist nämlich gleichbedeutend mit der Differentialgleichung:
\[
\sum_{1}^{r-1}{}_{\varkappa} \psi_{\varkappa}(N_1 \cdots N_{r-1}) \frac{\partial \Phi}{\partial N_{\varkappa}} = - 1,
\]
und da unter der gemachten Voraussetzung $\psi_1 \allowbreak{}\cdots \psi_{r-1}$ nicht sämmtlich verschwinden, so besitzt diese Differentialgleichung immer Lösungen.

Somit können wir den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{12}{1} \textit{Liegen die Functionen einer homogenen Functionengruppe in den Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ nicht paarweise in Involution, so lassen sich in der Gruppe stets zwei unabhängige Functionen: $P$ und $X$ finden, welche in der Beziehung: $(PX) \equiv 1$ stehen und von denen die erste homogen von erster Ordnung in den $p$ ist, die zweite dagegen homogen von nullter Ordnung. Dabei kann nach Belieben für $P$ oder für $X$ irgend eine nicht ausgezeichnete Function der Gruppe gewählt werden, vorausgesetzt nur, dass sie homogen von der richtigen Ordnung ist.}

Es seien jetzt $P_1$ und $X_1$ zwei solche Functionen der homogenen Gruppe: $N_1 \allowbreak{}\cdots N_{r-1},\allowbreak{} H$, welche die im vorstehenden Satze angegebenen Eigenschaften besitzen, und es sei: $P_1,\allowbreak{} X_1,\allowbreak{} N'_1 \allowbreak{}\cdots N'_{r-2}$ eine Form unsrer Gruppe. Wegen des Bestehens der Relation: $(P_1 X_1) = 1$ können wir dann den Satz~2 in Kap.~9, \mbox{\hyperlink{lie-tg-II-de-S-196}{S.~196}} anwenden und erkennen so, dass unsre Gruppe $r - 2$ Functionen: $u'_1 \cdots u'_{r-2}$ enthält, welche die folgende Beschaffenheit haben: sie sind von einander und von $P_1$ und $X_1$ unabhängig, sie liegen sowohl mit $P_1$ als mit $X_1$ in Involution, sie bestimmen endlich ihrerseits eine $(r - 2)$-gliedrige Functionengruppe, welche in der $r$-gliedrigen als Untergruppe enthalten ist. Damit haben
\Folio{223}{Kapitel 12}{lie-II-contents}{\PrintNumber{223}{223}}wir zugleich eine neue Form: $P_1,\allowbreak{} X_1,\allowbreak{} u'_1 \allowbreak{}\cdots u'_{r-2}$ unsrer $r$-gliedrigen homogenen Gruppe gefunden.

Es lässt sich nachweisen, dass die $(r - 2)$-gliedrige Functionengruppe: $u'_1 \cdots u'_{r-2}$ wiederum homogen ist. In der That es sei: $v_1 \cdots v_{2n-r}$ die zu unsrer $r$-gliedrigen Gruppe gehörige $(2n - r)$-gliedrige Polargruppe, welche nach Theorem~29, \mbox{\hyperlink{lie-tg-II-de-S-217}{S.~217}} ebenfalls homogen ist. Dann bestimmen: $P_1,\allowbreak{} X_1,\allowbreak{} v_1 \allowbreak{}\cdots v_{2n-r}$ eine $(2n - r + 2)$-gliedrige Functionengruppe (vgl. Kap.~9, \mbox{\hyperlink{lie-tg-II-de-S-196}{S.~196}}\,f.) und zwar offenbar eine homogene Gruppe. Die $(r - 2)$-gliedrige Polargruppe dieser homogenen Gruppe ist wieder homogen, sie ist aber augenscheinlich nichts anderes als eben die Gruppe: $u'_1 \cdots u'_{r-2}$.

Demnach kann jede $r$-gliedrige homogene Functionengruppe, deren Functionen nicht paarweise in Involution liegen, auf die Form:
\begin{gather*}
P_1,\; X_1,\; u'_1 \cdots u'_{r-2} \\
(P_1 X_1) = 1, \quad (P_1 u'_{\varkappa}) = (X_1 u'_{\varkappa}) = 0 \\
\range{\varkappa = 1 \cdots r - 2}
\end{gather*}
gebracht werden, wo $P_1$ homogen von erster, $X_1$ homogen von nullter Ordnung ist und wo $u'_1 \cdots u'_{r-2}$ ihrerseits eine $(r - 2)$-gliedrige homogene Functionengruppe bestimmen.

Bilden $u'_1 \cdots u'_{r-2}$ ein $(r - 2)$-gliedriges Involutionssystem, so kann die von ihnen bestimmte Gruppe nach \mbox{\hyperlink{lie-tg-II-de-S-221}{S.~221}} leicht auf eine kanonische Form gebracht werden. Andernfalls behandeln wir die Gruppe: $u'_1 \cdots u'_{r-2}$ genau so wie vorhin die Gruppe: $N_1 \allowbreak{}\cdots N_{r-1},\allowbreak{} H$, das heisst, wir bringen sie auf die Form:
\begin{gather*}
P_2,\; X_2,\; u''_1 \cdots u''_{r-4} \\
(P_2 X_2) = 1, \quad (P_2 u''_{\varkappa}) = (X_2 u''_{\varkappa}) = 0,
\end{gather*}
wo $P_2$ homogen von erster, $X_2$ homogen von nullter Ordnung ist und wo: $u''_1 \allowbreak{}\cdots u''_{r-4}$ eine $(r - 4)$-gliedrige homogene Gruppe bestimmen. Auf diese Weise fortfahrend, müssen wir schliesslich zu einer $(r - 2m)$-gliedrigen homogenen Gruppe gelangen, deren Functionen paarweise in Involution liegen. Diese Gruppe, welche von den ausgezeichneten Functionen unsrer $r$-gliedrigen Gruppe gebildet wird (vgl. Theorem~23, \mbox{\hyperlink{lie-tg-II-de-S-200}{S.~200}}), bringen wir dann nach Anleitung von \mbox{\hyperlink{lie-tg-II-de-S-221}{S.~221}} auf eine kanonische Form.

Für homogene Functionengruppen erhält daher das Theorem~23, \mbox{\hyperlink{lie-tg-II-de-S-200}{S.~200}} die folgende speciellere Form:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{30} \gesperrt{\textit{Jede $r$-gliedrige homogene Functionengruppe in den Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ lässt sich auf die Form:}}
\[
P_1 \cdots P_m, \quad X_1 \cdots X_m, \quad U_1 \cdots U_q \qquad \range{2m + q = r}
\]
\Folio{224}{Kapitel 12}{lie-II-contents}{\PrintNumber{224}{224}}\gesperrt{\textit{bringen; darin sind die $P_i$ und $X_i$ homogene Functionen von bezüglich erster und nullter Ordnung und stehen in den kanonischen Beziehungen:}}
\begin{gather*}
(P_i P_{\varkappa}) = (P_i X_{\varkappa}) = (X_i X_{\varkappa}) = 0 \;\range{i \neq \varkappa}, \quad (P_i X_i) = 1 \\
\range{i, \varkappa = 1 \cdots m};
\end{gather*}
\gesperrt{\textit{ferner liegen $U_1 \cdots U_q$ unter einander und mit den $2m$ Functionen: $P_1 \allowbreak{}\cdots P_m,\allowbreak{} X_1 \allowbreak{}\cdots X_m$ in Involution und bestimmen eine $q$-gliedrige homogene Functionengruppe, welche aus den ausgezeichneten Functionen der $r$-gliedrigen Gruppe besteht. Jenachdem die ausgezeichneten Functionen: $U_1 \cdots U_q$ sämmtlich homogen von nullter Ordnung sind oder nicht, kann die $r$-gliedrige Gruppe auf die erste oder auf die zweite der beiden kanonischen Formen:}}
\[
P_1 \cdots P_m, \quad X_1 \cdots X_m, \quad X_{m+1} \cdots X_{m+q}
\]
\gesperrt{\textit{und:}}
\[
P_1 \cdots P_m, \quad P_{m+1} \cdots P_{m+q}, \quad X_1 \cdots X_m
\]
\gesperrt{\textit{gebracht werden, wo $X_{m+1} \allowbreak{}\cdots X_{m+q}$ homogen von nullter Ordnung sind und $P_{m+1} \allowbreak{}\cdots P_{m+q}$ homogen von erster.}}\EDNote{fn68}{224}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, März 1873.}

Wenn wir im Folgenden von einer kanonischen Form einer homogenen Functionengruppe sprechen, so meinen wir stets diejenige der beiden eben definirten kanonischen Formen, welche die Gruppe erhalten kann. Eine homogene Gruppe, welche bereits in kanonischer Form vorliegt, nennen wir eine „kanonische homogene Gruppe“ oder auch, wenn kein Missverständniss zu befürchten ist, kurz: eine „kanonische Gruppe“.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{58}

Ist eine homogene Gruppe, welche nur ausgezeichnete Functionen nullter Ordnung enthält, in kanonischer Form: $P_1 \allowbreak{}\cdots P_m,\allowbreak{} X_1 \allowbreak{}\cdots X_{m+q}$ vorgelegt, so kann man immer eine solche Function $P_{m+1}$ von erster Ordnung finden, dass $P_1 \allowbreak{}\cdots P_{m+1},\allowbreak{} X_1 \allowbreak{}\cdots X_{m+q}$ eine kanonische Gruppe ist, welche die ursprüngliche umfasst.

Nämlich die Polargruppe der homogenen Gruppe: $P_1 \allowbreak{}\cdots P_m,\allowbreak{} X_1 \allowbreak{}\cdots X_m,\allowbreak{} X_{m+2} \allowbreak{}\cdots X_{m+q}$ ist homogen und enthält $X_{m+1}$ aber nicht als ausgezeichnete Function. Nach dem Satze~1, \mbox{\hyperlink{lie-tg-II-de-S-222}{S.~222}} des vorigen Paragraphen enthält daher diese Polargruppe sicher eine Function $P_{m+1}$ von erster Ordnung, welche der Bedingung: $(P_{m+1} X_{m+1}) = 1$ genügt; es ist klar, dass dieses $P_{m+1}$ alle gestellten Forderungen erfüllt.

\Folio{225}{Kapitel 12}{lie-II-contents}{\PrintNumber{225}{225}}
Wenden wir dieses Verfahren im Ganzen $q$-mal hinter einander an, so erhalten wir eine kanonische homogene Gruppe: $P_1 \allowbreak{}\cdots P_{m+q},\allowbreak{} X_1 \allowbreak{}\cdots X_{m+q}$ ohne ausgezeichnete Functionen. Zu dieser fügen wir ihre homogene Polargruppe in kanonischer Form: $P_{m+q+1} \allowbreak{}\cdots P_n,\allowbreak{} X_{m+q+1} \allowbreak{}\cdots X_n$ hinzu und bekommen so eine $2n$-gliedrige kanonische homogene Gruppe: $P_1 \allowbreak{}\cdots P_n,\allowbreak{} X_1 \allowbreak{}\cdots X_n$, in welcher die ursprüngliche $r$-gliedrige steckt. Also:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{12}{2} \textit{Jede homogene Functionengruppe in den Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche die kanonische Form:}
\[
P_1 \cdots P_m, \quad X_1 \cdots X_m, \quad X_{m+1} \cdots X_{m+q}
\]
\textit{besitzt, ist in einer $2n$-gliedrigen kanonischen homogenen Functionengruppe: $P_1 \allowbreak{}\cdots P_n,\allowbreak{} X_1 \allowbreak{}\cdots X_n$ enthalten.}

Kennen wir daher zum Beispiel $n$ unabhängige Functionen: $X_1 \cdots X_n$ von nullter Ordnung, welche paarweise in Involution liegen, so lassen sich stets $n$ von einander und von $X_1 \cdots X_n$ unabhängige Functionen erster Ordnung: $P_1 \cdots P_n$ finden, welche zusammen mit den $X$ die kanonischen Relationen befriedigen. Dieses Ergebniss ist uns schon von früher her bekannt (s. \mbox{\hyperlink{lie-tg-II-de-S-137}{S.~137}}), damals fanden wir überdies, dass diese $n$ Functionen: $P_1 \cdots P_n$ eindeutig bestimmt sind und dass die $2n$ Functionen: $X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ die Gleichung:
\[
P_1 dX_1 + \cdots + P_n dX_n = p_1 dx_1 + \cdots + p_n dx_n
\]
identisch befriedigen.

Enthalten zwei homogene Functionengruppen von gleicher Gliederzahl beide nur ausgezeichnete Functionen nullter Ordnung, deren aber gleichviele unabhängige, so können sie bezüglich auf die kanonischen Formen:
\[
P_1 \cdots P_m, \quad X_1 \cdots X_{m+q}
\]
und:
\[
Q_1 \cdots Q_m, \quad Y_1 \cdots Y_{m+q}
\]
gebracht werden, wo die $P_i, X_i$ etwa in $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, die $Q_i, Y_i$ dagegen in $y_1 \allowbreak{}\cdots y_n,\allowbreak{} q_1 \allowbreak{}\cdots q_n$ geschrieben sein mögen. Nach dem vorhin aufgestellten Satze giebt es nun stets solche weitere Functionen: $P_{m+1} \allowbreak{}\cdots P_n,\allowbreak{} X_{m+q+1} \allowbreak{}\cdots X_n$ und $Q_{m+1} \allowbreak{}\cdots Q_n,\allowbreak{} Y_{m+q+1} \allowbreak{}\cdots Y_n$, dass:
\[
P_1 \cdots P_n, \quad X_1 \cdots X_n
\]
und:
\[
Q_1 \cdots Q_n, \quad Y_1 \cdots Y_n
\]
wiederum kanonische homogene Gruppen sind. Ein früherer Satz (\mbox{\hyperlink{lie-tg-II-de-S-139}{S.~139}}) zeigt ausserdem, dass die Gleichungen:
\[
X_i = Y_i, \quad P_i = Q_i \qquad \range{i = 1 \cdots n}
\]
eine homogene Berührungstransformation bestimmen. Es ist klar,
\Folio{226}{Kapitel 12}{lie-II-contents}{\PrintNumber{226}{226}}dass diese Berührungstransformation die homogene Gruppe: $P_1 \cdots P_m$, $X_1 \cdots X_{m+q}$ in die Gruppe: $Q_1 \cdots Q_m$, $Y_1 \cdots Y_{m+q}$ überführt.

Folglich erhalten wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{31} \gesperrt{\textit{Haben zwei homogene Functionengruppen in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ gleiche Gliederzahl und enthalten sie beide nur ausgezeichnete Functionen nullter Ordnung, deren aber gleichviele von einander unabhängige, so giebt es stets homogene Berührungstransformationen, welche die eine Functionengruppe in die andere überführen.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{59}

Bei den homogenen Functionengruppen, deren ausgezeichnete Functionen nicht alle von nullter Ordnung sind, können wir uns jetzt kürzer fassen.

Die kanonische Form einer solchen Gruppe war: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$. Die homogene Polargruppe der homogenen Gruppe: $P_1 \cdots P_m$, $P_{m+2} \allowbreak{}\cdots P_{m+q}$, $X_1 \cdots X_m$ enthält $P_{m+1}$, aber nicht als ausgezeichnete Function, es giebt daher (vgl. Satz~1, \mbox{\hyperlink{lie-tg-II-de-S-222}{S.~222}}) in dieser Polargruppe eine Function nullter Ordnung: $X_{m+1}$, welche die Gleichung: $(P_{m+1} X_{m+1}) = 1$ befriedigt. Damit ist eine kanonische homogene Gruppe: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_{m+1}$ gefunden, in welcher die ursprüngliche Gruppe steckt. Eine $q$-malige Wiederholung dieser Ueberlegungen liefert eine Gruppe: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_{m+q}$ ohne ausgezeichnete Functionen, fügt man wie oben zu dieser ihre homogene Polargruppe in kanonischer Form hinzu, so bekommt man eine $2n$-gliedrige kanonische Gruppe: $P_1 \cdots P_n$, $X_1 \cdots X_n$. Also:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{12}{3} \textit{Jede homogene Functionengruppe in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche die kanonische Form:}
\[
P_1 \cdots P_m, \quad P_{m+1} \cdots P_{m+q}, \quad X_1 \cdots X_m
\]
\textit{besitzt, ist in einer $2n$-gliedrigen kanonischen homogenen Functionengruppe: $P_1 \cdots P_n$, $X_1 \cdots X_n$ enthalten.}

Durch Betrachtungen ganz ähnlich denen, welche uns zu dem obenstehenden \mbox{\hyperlink{lie-tg-II-de-Thm-31}{Theoreme~31}}, führten, erhalten wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{32} \gesperrt{\textit{Haben zwei homogene Functionengruppen in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ gleiche Gliederzahl und enthalten sie beide gleichviele unabhängige ausgezeichnete Functionen und sind endlich diese ausgezeichneten Functionen bei keiner der beiden Gruppen sämmtlich von nullter Ordnung, so giebt es stets homogene Berührungstransformationen, welche die eine Functionengruppe in die andere überführen.}}

\Folio{227}{Kapitel 12}{lie-II-contents}{\PrintNumber{227}{227}}
Aus den beiden \mbox{\hyperlink{lie-tg-II-de-Thm-31}{Theoremen~31}} und 32 folgt sofort das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{33} \gesperrt{\textit{Eine homogene Functionengruppe in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ besitzt nur drei Eigenschaften, welche bei allen homogenen Berührungstransformationen in diesen Veränderlichen erhalten bleiben, nämlich erstens ihre Gliederzahl $r$, zweitens die Zahl $q$ der in ihr enthaltenen unabhängigen ausgezeichneten Functionen und drittens die Zahl $q'$ der unabhängigen ausgezeichneten Functionen nullter Ordnung; diese letzte Zahl $q'$ ist stets entweder gleich $q$ oder gleich $q - 1$.}}\EDNote{fn69}{227}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, März 1873.}

Zwei $r$-gliedrige homogene Gruppen in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ wollen wir zu demselben \textit{Typus homogener Functionengruppen} rechnen, wenn die eine durch eine homogene Berührungstransformation in diesen Veränderlichen in die andere übergeführt werden kann, dagegen rechnen wir sie zu verschiedenen Typen, wenn eine solche Ueberführung nicht möglich ist. Die Zahl der Typen von $r$-gliedrigen homogenen Gruppen ist natürlich endlich, denn sie hängt ab von der Zahl aller möglichen Werthsysteme: $q$, $q'$ und diese Zahl ist endlich, da $q < r$\Sic{2-K078} sein muss und für $q'$ nur die beiden Möglichkeiten: $q' = q$ und $q' = q - 1$ zu berücksichtigen sind. Selbstverständlich giebt es überhaupt in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ blos eine endliche Zahl verschiedener Typen von homogenen Functionengruppen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{60}

Jetzt wollen wir das allgemeine Transformationsproblem, welches in \hyperlink{lie-tg-II-de-Kap-10}{Kapitel~10} behandelt worden ist, unter der besonderen Voraussetzung erledigen, dass nur homogene Berührungstransformationen berücksichtigt werden. Wir denken uns also $r$ Functionen: $U_1 \cdots U_r$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$ gegeben und $r$ Functionen: $V_1 \cdots V_r$ von $y_1 \cdots y_n$, $q_1 \cdots q_n$ und fragen nach den Kriterien für die Existenz einer homogenen Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-12-Eq-3}{}
\begin{gather}
y_i = \Pi_i(x, p), \quad q_i = K_i(x, p) \tag{3} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
welche $U_1 \cdots U_r$ bezüglich in $V_1 \cdots V_r$ überführt.

Zunächst wollen wir den besonderen Fall betrachten, dass $U_1 \cdots U_r$ von einander unabhängig sind und eine $r$-gliedrige homogene Functionengruppe bestimmen, so dass Relationen von der Gestalt:
\Folio{228}{Kapitel 12}{lie-II-contents}{\PrintNumber{228}{228}}
\hypertarget{lie-tg-II-de-Kap-12-Eq-4}{}
\begin{gather}
\left\{\begin{aligned}
(U_i U_\varkappa)_{x p} &= \Omega_{i \varkappa}(U_1 \cdots U_r) \\
\sum_1^n{}^\nu p_\nu \frac{\partial U_i}{\partial p_\nu} &= w_i(U_1 \cdots U_r)
\end{aligned}\right. \tag{4} \\
\range{i, \varkappa = 1 \cdots r}. \notag
\end{gather}
bestehen.

Soll es unter diesen Voraussetzungen eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-12-Eq-3}{(3)} geben, welche $U_1 \cdots U_r$ in $V_1 \cdots V_r$ verwandelt, so müssen vor allen Dingen auch $V_1 \cdots V_r$ von einander unabhängig sein. Denken wir uns ferner die betreffende Berührungstransformation auf die Gleichungen \hyperlink{lie-tg-II-de-Kap-12-Eq-4}{(4)} ausgeführt, so erhalten wir mit Berücksichtigung der Seiten 131 und 138 die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-12-Eq-5}{}
\begin{gather}
\left\{\begin{aligned}
(V_i V_\varkappa)_{y q} &= \Omega_{i \varkappa}(V_1 \cdots V_r) \\
\sum_1^n{}^\nu q_\nu \frac{\partial V_i}{\partial q_\nu} &= w_i(V_1 \cdots V_r)
\end{aligned}\right. \tag{5} \\
\range{i, \varkappa = 1 \cdots r}. \notag
\end{gather}
Soll es daher eine homogene Berührungstransformation von der verlangten Beschaffenheit geben, so müssen $V_1 \cdots V_r$ ihrerseits auch eine $r$-gliedrige homogene Functionengruppe bestimmen und zwar müssen die Relationen \hyperlink{lie-tg-II-de-Kap-12-Eq-5}{(5)} identisch erfüllt sein.

Die nothwendigen Bedingungen, welche sich hiermit ergeben haben, sind auch hinreichend.

Nehmen wir nämlich an, dass die angegebenen Bedingungen erfüllt sind. Wir bringen die $r$-gliedrige homogene Gruppe: $U_1 \cdots U_r$ auf eine kanonische Form: $X_1 \cdots X_m$, $P_1 \cdots P_h$, welche durch die Gleichungen:
\begin{gather*}
X_i = \varphi_i(U_1 \cdots U_r), \quad P_j = \psi_j(U_1 \cdots U_r) \\
\range{i = 1 \cdots m,\ j = 1 \cdots h,\ m + h = r}
\end{gather*}
definirt sein mag. Offenbar sind dann:
\begin{align*}
Y_i &= \varphi_i(V_1 \cdots V_r) \range{i = 1 \cdots m} \\
Q_j &= \psi_j(V_1 \cdots V_r) \range{j = 1 \cdots h}
\end{align*}
unabhängige Functionen der Gruppe: $V_1 \cdots V_r$ und stehen in den kanonischen Beziehungen, zugleich werden die $Y$ homogene Functionen nullter Ordnung von den $q$ und die $Q$ homogene Functionen erster Ordnung, denn es ist:
\[
\sum_1^n{}^\nu p_\nu \frac{\partial X_i}{\partial p_\nu} = 0, \qquad \sum_1^n{}^\nu p_\nu \frac{\partial P_j}{\partial p_\nu} = P_j;
\]
also wird auch:
\[
\sum_1^n{}^\nu q_\nu \frac{\partial Y_i}{\partial q_\nu} = 0, \qquad \sum_1^n{}^\nu q_\nu \frac{\partial Q_j}{\partial q_\nu} = Q_j.
\]
\Folio{229}{Kapitel 12}{lie-II-contents}{\PrintNumber{229}{229}}Hieraus schliessen wir, dass: $Y_1 \cdots Y_m$, $Q_1 \cdots Q_h$ eine kanonische Form der homogenen Functionengruppe: $V_1 \cdots V_r$ ist. Nun lassen sich nach \mbox{\hyperlink{lie-tg-II-de-S-225}{S.~225}} und \hyperlink{lie-tg-II-de-S-226}{226} $2n - r$ solche Functionen $X$, $P$ der $x$, $p$ und $2n - r$ solche Functionen $Y$, $Q$ der $y$, $q$ finden, dass $X_1 \cdots X_n$, $P_1 \cdots P_n$ und $Y_1 \cdots Y_n$, $Q_1 \cdots Q_n$ zwei $2n$-gliedrige kanonische homogene Functionengruppen werden. Folglich bestimmen die $2n$ Gleichungen:
\[
Y_i = X_i, \quad Q_i = P_i \range{i = 1 \cdots n}
\]
eine homogene Berührungstransformation und zwar offenbar eine, welche $U_1 \cdots U_r$ bezüglich in $V_1 \cdots V_r$ überführt. Unsere Behauptung ist somit bewiesen und wir haben das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{34} \gesperrt{\textit{Bestimmen die $r$ unabhängigen Functionen $U_1 \cdots U_r$ der Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige homogene Functionengruppe und die $r$ unabhängigen Functionen: $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$ der Veränderlichen: $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ ebenfalls eine $r$-gliedrige homogene Functionengruppe, so giebt es dann und nur dann eine homogene Berührungstransformation:}}
\[
x_i' = X_i(x, p),\; p_i' = P_i(x, p) \range{i = 1 \cdots n},
\]
\gesperrt{\textit{welche $U_1 \cdots U_r$ in bezüglich $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$ überführt, wenn jeder der Ausdrücke:}}
\[
(\mathfrak{U}_i \mathfrak{U}_\varkappa)_{x' p'}, \quad \sum_1^n{}^\nu p_\nu' \frac{\partial \mathfrak{U}_i}{\partial p_\nu'} \range{i, \varkappa = 1 \cdots r}
\]
\gesperrt{\textit{sich genau so durch $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$ ausdrückt, wie der entsprechende der Ausdrücke:}}
\[
(U_i U_\varkappa)_{x p}, \quad \sum_1^n{}^\nu p_\nu \frac{\partial U_i}{\partial p_\nu} \range{i, \varkappa = 1 \cdots r}
\]
\gesperrt{\textit{durch $U_1 \cdots U_r$.}}\EDNote{fn70}{229}{*)}{Lie, Mathematische Annalen, Bd.~VIII.}

Sind die Functionen $U_1 \cdots U_r$ selbst schon homogen in den $p$, so müssen es $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$ natürlich in den $p'$ sein und zwar muss jedes $\mathfrak{U}_i$ von derselben Ordnung homogen sein wie das entsprechende $U_i$.

Aus dem \mbox{\hyperlink{lie-tg-II-de-Thm-34}{Theorem~34}} ergiebt sich ferner: Bestimmen die $r$ unabhängigen Functionen $U_1 \cdots U_r$ der Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige homogene Functionengruppe, so ist das Bestehen der Relationen \hyperlink{lie-tg-II-de-Kap-12-Eq-4}{(4)} die einzige Eigenschaft des Functionensystems: $U_1 \cdots U_r$, welche bei allen homogenen Berührungstransformationen in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ erhalten bleibt.

Nunmehr soll der allgemeine Fall behandelt werden, dass die \Folio{230}{Kapitel 12}{lie-II-contents}{\PrintNumber{230}{230}}vorgelegten Functionen $U_1 \cdots U_r$ und $V_1 \cdots V_r$ ganz beliebig sind, doch wollen wir wenigstens die Voraussetzung machen, dass $U_1 \cdots U_r$ von einander unabhängig sind, eine Beschränkung der Allgemeinheit ist das nicht (vgl. \mbox{\hyperlink{lie-tg-II-de-S-210}{S.~210}}).

Sollen $U_1 \cdots U_r$ durch eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-12-Eq-3}{(3)} in $V_1 \cdots V_r$ übergehen, so müssen natürlich auch $V_1 \cdots V_r$ von einander unabhängig sein, ausserdem muss sich aber bei der betreffenden Berührungstransformation jedes $(U_i U_\varkappa)_{x p}$ in $(V_i V_\varkappa)_{y q}$ und jedes:
\[
p_1 \frac{\partial U_i}{\partial p_1} + \cdots + p_n \frac{\partial U_i}{\partial p_n}
\]
in:
\[
q_1 \frac{\partial V_i}{\partial q_1} + \cdots + q_n \frac{\partial V_i}{\partial q_n}
\]
verwandeln. Diese Ueberlegung, sowie die Erinnerung an die Entwickelungen der Seiten 210 ff. veranlassen uns folgendermassen zu verfahren. Wir bilden die sämmtlichen Ausdrücke:
\hypertarget{lie-tg-II-de-Kap-12-Eq-6}{}
\begin{equation}
(U_i U_\varkappa)_{x p}, \qquad \sum_1^n{}^\nu p_\nu \frac{\partial U_i}{\partial p_\nu} \tag{6}
\end{equation}
und wählen unter ihnen so viele als möglich aus, welche von $U_1 \cdots U_r$ und unter einander unabhängig sind, die gefundenen Functionen bezeichnen wir mit: $U_{r+1}' \allowbreak{}\cdots U_{r_1}'$. Ferner bilden wir alle Ausdrücke:
\hypertarget{lie-tg-II-de-Kap-12-Eq-7}{}
\begin{equation}
(U_i U_\varkappa')_{x p}, \quad (U_i' U_\varkappa')_{x p}, \quad \sum_1^n{}^\nu p_\nu \frac{\partial U_i'}{\partial p_\nu} \tag{7}
\end{equation}
und wählen unter ihnen so viele als möglich aus, welche sowohl von $U_1 \cdots U_r$, $U_{r+1}' \allowbreak{}\cdots U_{r_1}'$ als unter einander unabhängig sind, sie mögen: $U_{r_1+1}'' \allowbreak{}\cdots U_{r_2}''$ heissen. In entsprechender Weise bekommen wir gewisse Functionen: $U_{r_2+1}'' \allowbreak{}\cdots U_{r_3}'''$\Sic{2-K079} und so weiter. Schliesslich müssen wir zu einem Systeme von $r_l > r$\Sic{2-K080} unabhängigen Functionen:
\begin{gather*}
U_1 \cdots U_r,\ U_{r+1}' \cdots U_{r_1}',\ U_{r_1+1}'' \cdots U_{r_2}'',\ \cdots\ U_{r_{l-1}+1}^{(l)} \cdots U_{r_l}^{(l)} \\
\range{r_1 > r,\ r_2 > r_1,\ \cdots r_l > r_{l-1};\ l \geqq 0}
\end{gather*}
gelangen, welches so beschaffen ist, dass die Ausdrücke:
\hypertarget{lie-tg-II-de-Kap-12-Eq-8}{}
\begin{equation}
\left\{\begin{array}{cccc}
\displaystyle \sum_1^n{}^\nu p_\nu \frac{\partial U_i}{\partial p_\nu}, & \displaystyle \sum_1^n{}^\nu p_\nu \frac{\partial U_i'}{\partial p_\nu}, & \cdot\ \cdot & \displaystyle \sum_1^n{}^\nu p_\nu \frac{\partial U_i^{(l)}}{\partial p_\nu} \\[12pt]
(U_i U_\varkappa)_{x p}, & (U_i U_\varkappa')_{x p}, & \cdot\ \cdot & (U_i U_\varkappa^{(l)})_{x p} \\[6pt]
& (U_i' U_\varkappa')_{x p}, & \cdot\ \cdot & (U_i' U_\varkappa^{(l)})_{x p} \\[6pt]
& & \cdot\ \cdot & \cdot \\[6pt]
& & & (U_i^{(l)} U_\varkappa^{(l)})_{x p}
\end{array}\right. \tag{8}
\end{equation}
\Folio{231}{Kapitel 12}{lie-II-contents}{\PrintNumber{231}{231}}sich sämmtlich als Functionen von: $U_1 \allowbreak{}\cdots U_{r_l}^{(l)}$ allein darstellen lassen, mit andern Worten: wir müssen zu einer $r_l$-gliedrigen homogenen Functionengruppe: $U_1 \allowbreak{}\cdots U_{r_l}^{(l)}$ gelangen, welche die $r$ Functionen: $U_1 \cdots U_r$ umfasst, und zwar gelangen wir augenscheinlich zu der kleinsten homogenen Functionengruppe von dieser Beschaffenheit.

Nunmehr suchen wir unter den Ausdrücken:
\hypertarget{lie-tg-II-de-Kap-12-Eq-6p}{}
\begin{equation}\tag{$6'$}
(V_i V_\varkappa)_{yq},\qquad \sum_1^n{}^\nu q_\nu \frac{\partial V_i}{\partial q_\nu}
\end{equation}
diejenigen auf, welche den mit: $U'_{r+1} \allowbreak{}\cdots U'_{r_1}$ bezeichneten unter den Ausdrücken \hyperlink{lie-tg-II-de-Kap-12-Eq-6}{(6)} entsprechen und nennen sie bezüglich: $V'_{r+1} \allowbreak{}\cdots V'_{r_1}$. Ebenso suchen wir unter den Ausdrücken:
\hypertarget{lie-tg-II-de-Kap-12-Eq-7p}{}
\begin{equation}\tag{$7'$}
(V_i V'_\varkappa)_{yq},\qquad (V'_i V'_\varkappa)_{yq},\qquad \sum_1^n{}^\nu q_\nu \frac{\partial V'_i}{\partial q_\nu}
\end{equation}
diejenigen auf, welche den mit: $U''_{r_1+1} \allowbreak{}\cdots U''_{r_2}$ bezeichneten unter den Ausdrücken \hyperlink{lie-tg-II-de-Kap-12-Eq-7}{(7)} entsprechen, und nennen sie: $V''_{r_1+1} \allowbreak{}\cdots V''_{r_2}$. In ähnlicher Weise bilden wir die Functionen: $V'''_{r_2+1} \allowbreak{}\cdots V_{r_l}^{(l)}$.

Wenn eine homogene Berührungstransformation $U_1 \cdots U_r$ in bezüglich: $V_1 \cdots V_r$ überführt, so verwandelt sie zu gleicher Zeit auch: $U'_{r+1} \allowbreak{}\cdots U_{r_l}^{(l)}$ in bezüglich: $V'_{r+1} \allowbreak{}\cdots V_{r_l}^{(l)}$; es kommt in Folge dessen nur darauf an zu entscheiden, ob es eine homogene Berührungstransformation giebt, welche $U_1 \allowbreak{}\cdots U_{r_l}^{(l)}$ in bezüglich $V_1 \allowbreak{}\cdots V_{r_l}^{(l)}$ überführt. Diese Frage ist aber sehr leicht zu beantworten: Eine homogene Berührungstransformation von der verlangten Beschaffenheit giebt es dann und nur dann, wenn $V_1 \allowbreak{}\cdots V_{r_l}^{(l)}$ von einander unabhängig sind und eine $r_l$-gliedrige homogene Functionengruppe bestimmen und wenn sich ausserdem (s. \mbox{\hyperlink{lie-tg-II-de-Thm-34}{Theorem~34}}, \mbox{\hyperlink{lie-tg-II-de-S-229}{S.~229}}) jede der Functionen:
\hypertarget{lie-tg-II-de-Kap-12-Eq-8p}{}
\begin{equation}\tag{$8'$}
\left\{
\begin{array}{cccc}
\displaystyle\sum_1^n{}^\nu q_\nu \frac{\partial V_i}{\partial q_\nu}, & \displaystyle\sum_1^n{}^\nu q_\nu \frac{\partial V'_i}{\partial q_\nu}, & \cdot\quad\cdot & \displaystyle\sum_1^n{}^\nu q_\nu \frac{\partial V_i^{(l)}}{\partial q_\nu} \\[12pt]
(V_i V_\varkappa)_{yq}, & (V_i V'_\varkappa)_{yq}, & \cdot\quad\cdot & (V_i V_\varkappa^{(l)})_{yq} \\[4pt]
 & (V'_i V'_\varkappa)_{yq}, & \cdot\quad\cdot & (V'_i V_\varkappa^{(l)})_{yq} \\[4pt]
 &  & \cdot\quad\cdot & \cdot \\[4pt]
 &  &  & (V_i^{(l)} V_\varkappa^{(l)})_{yq}
\end{array}
\right.
\end{equation}
genau in derselben Weise durch $V_1 \allowbreak{}\cdots V_{r_l}^{(l)}$ ausdrückt, wie die entsprechende der Functionen \hyperlink{lie-tg-II-de-Kap-12-Eq-8}{(8)} durch: $U_1 \allowbreak{}\cdots U_{r_l}^{(l)}$.

\Folio{232}{Kapitel 12}{lie-II-contents}{\PrintNumber{232}{232}}
Wir können jetzt sagen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{35} \gesperrt{\textit{Sind in den Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ irgend $r$ Functionen: $U_1 \cdots U_r$ vorgelegt und in den Veränderlichen: $x'_1 \allowbreak{}\cdots x'_n,\allowbreak{} p'_1 \allowbreak{}\cdots p'_n$ irgend $r$ Functionen: $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$, so kann man stets durch Differentiationen und Eliminationen entscheiden, ob es eine homogene Berührungstransformation:}}
\[
x'_i = X_i(x, p),\ p'_i = P_i(x, p) \range{i = 1 \cdots n}
\]
\gesperrt{\textit{giebt, welche $U_1 \cdots U_r$ bezüglich in $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_r$ überführt.}}\EDNote{fn71}{232}{*)}{Lie, Math. Ann. Bd. VIII.}

Ueberdies liefern die vorstehenden Entwickelungen alle Eigenschaften eines beliebigen Functionensystems: $U_1(x,\allowbreak{} p) \allowbreak{}\cdots U_r(x,\allowbreak{} p)$, welche gegenüber allen homogenen Berührungstransformationen in den Veränderlichen $x, p$ invariant bleiben; doch wollen wir uns nicht mit Auseinandersetzungen über diesen Punkt aufhalten.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{61}

Jetzt sind wir endlich im Stande das in der Einleitung des gegenwärtigen Abschnitts aufgestellte allgemeine Transformationsproblem zu erledigen.

Wir denken uns $m$ Functionen: $F_1 \cdots F_m$ der Veränderlichen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ vorgelegt und $m$ Functionen: $\mathfrak{F}_1 \allowbreak{}\cdots \mathfrak{F}_m$ der Veränderlichen: $z',\allowbreak{} x'_1 \allowbreak{}\cdots x'_n,\allowbreak{} p'_1 \allowbreak{}\cdots p'_n$; es soll entschieden werden, ob es eine Berührungstransformation von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-12-Eq-9}{}
\begin{gather}
z' = Z(z, x, p),\ x'_i = X_i(z, x, p),\ p'_i = P_i(z, x, p) \tag{9} \\
\range{i = 1 \cdots n} \notag
\end{gather}
giebt, bei welcher $F_1 \cdots F_m$ bezüglich in $\mathfrak{F}_1 \allowbreak{}\cdots \mathfrak{F}_m$ übergehen.

Um die gestellte Frage zu beantworten, führen wir (vgl. \mbox{\hyperlink{lie-tg-II-de-S-139}{S.~139}} ff.) an Stelle der Veränderlichen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die homogenen Veränderlichen: $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ ein, indem wir setzen:
\begin{gather*}
z = y_{n+1},\ x_1 = y_1,\ \cdots x_n = y_n \\
p_1 = \frac{-q_1}{q_{n+1}},\ \cdots p_n = \frac{-q_n}{q_{n+1}}
\end{gather*}
und dementsprechend:
\begin{gather*}
z' = y'_{n+1},\ x'_1 = y'_1,\ \cdots x'_n = y'_n \\
p'_1 = \frac{-q'_1}{q'_{n+1}},\ \cdots p'_n = \frac{-q'_n}{q'_{n+1}}.
\end{gather*}
\Folio{233}{Kapitel 13}{lie-II-contents}{\PrintNumber{233}{233}}Alles kommt dann darauf an, zu entscheiden, ob es eine homogene Berührungstransformation:
\[
y'_\nu = Y_\nu(y, q),\ q'_\nu = Q_\nu(y, q) \range{\nu = 1 \cdots n + 1}
\]
giebt, welche die $m$ Functionen:
\[
F_\mu\!\left(y_{n+1},\ y_1 \cdots y_n,\ \frac{-q_1}{q_{n+1}},\ \cdots \frac{-q_n}{q_{n+1}}\right) \range{\mu = 1 \cdots m}
\]
bezüglich in:
\[
\mathfrak{F}_\mu\!\left(y'_{n+1},\ y'_1 \cdots y'_n,\ \frac{-q'_1}{q'_{n+1}},\ \cdots \frac{-q'_n}{q'_{n+1}}\right) \range{\mu = 1 \cdots m}
\]
überführt. Das aber haben wir vorhin entscheiden gelernt. Also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{36} \gesperrt{\textit{Sind in den Veränderlichen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ irgend $m$ Functionen: $F_1 \cdots F_m$ vorgelegt und in den Veränderlichen: $z',\allowbreak{} x'_1 \allowbreak{}\cdots x'_n,\allowbreak{} p'_1 \allowbreak{}\cdots p'_n$ irgend $m$ Functionen: $\mathfrak{F}_1 \allowbreak{}\cdots \mathfrak{F}_m$, so kann man stets durch Differentiationen und Eliminationen entscheiden, ob es eine Berührungstransformation von der Form:}}
\begin{gather}
z' = Z(z, x, p),\ x'_i = X_i(z, x, p),\ p'_i = P_i(z, x, p) \tag{9} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\gesperrt{\textit{giebt, welche $F_1 \cdots F_m$ bezüglich in $\mathfrak{F}_1 \allowbreak{}\cdots \mathfrak{F}_m$ überführt.}}

Offenbar lassen sich auch alle Eigenschaften eines beliebigen Functionensystems: $F_1(z,\allowbreak{} x,\allowbreak{} p) \allowbreak{}\cdots F_m(z,\allowbreak{} x,\allowbreak{} p)$ angeben, welche gegenüber allen Berührungstransformationen von der Gestalt \hyperlink{lie-tg-II-de-Kap-12-Eq-9}{(9)} invariant bleiben.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{13}{Die Zusammensetzung einer Functionengruppe.}{Kapitel 13. Die Zusammensetzung einer Functionengruppe.}

Durch das gegenwärtige Kapitel wird die Theorie der Functionengruppen nach einer wesentlichen Richtung hin vervollständigt und zwar im ersten Paragraphen des Kapitels die Theorie beliebiger Functionengruppen, im zweiten Paragraphen die Theorie der homogenen Functionengruppen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{62}

Sind $\varphi_1 \allowbreak{}\cdots \varphi_r$ unabhängige Functionen einer $r$-gliedrigen Functionengruppe in den Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, so bestehen, wie wir wissen, Relationen von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-13-Eq-1}{}
\begin{equation}\tag{1}
(\varphi_i \varphi_\varkappa)_{xp} = \Omega_{i\varkappa}(\varphi_1 \cdots \varphi_r) \range{i, \varkappa = 1 \cdots r}.
\end{equation}

\Folio{234}{Kapitel 13}{lie-II-contents}{\PrintNumber{234}{234}}
Es ist nun leicht zu erkennen, dass die hier auftretenden Functionen $\Omega_{i\varkappa}$ der Grössen $\varphi_1 \allowbreak{}\cdots \varphi_r$ gewissen Bedingungen genügen, welche von der speciellen Form der Functionengruppe:
\[
\varphi_1(x, p) \cdots \varphi_r(x, p)
\]
unabhängig sind.

Zunächst ist:
\[
(\varphi_i \varphi_\varkappa)_{xp} + (\varphi_\varkappa \varphi_i)_{xp} \equiv 0 \range{i, \varkappa = 1 \cdots r},
\]
also muss auch der Ausdruck: $\Omega_{i\varkappa} + \Omega_{\varkappa i}$ für alle Werthe von $i$ und $\varkappa$ identisch verschwinden und da $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ unabhängige Functionen ihrer Argumente sind, so ist das nicht anders möglich, als wenn die Functionen $\Omega_{i\varkappa}$ der Veränderlichen $\varphi_1 \allowbreak{}\cdots \varphi_r$ die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-2}{}
\begin{equation}\tag{2}
\Omega_{i\varkappa}(\varphi_1 \cdots \varphi_r) + \Omega_{\varkappa i}(\varphi_1 \cdots \varphi_r) = 0 \range{i, \varkappa = 1 \cdots r}
\end{equation}
identisch befriedigen.

Zweitens besteht zwischen je drei der Functionen:
\[
\varphi_1(x, p) \cdots \varphi_r(x, p)
\]
die Identität:
\begin{gather*}
((\varphi_i \varphi_\varkappa) \varphi_j) + ((\varphi_\varkappa \varphi_j) \varphi_i) + ((\varphi_j \varphi_i) \varphi_\varkappa) \equiv 0; \\
\range{i, \varkappa, j = 1 \cdots r}
\end{gather*}
drücken wir aber hier die linke Seite mit Hülfe von \hyperlink{lie-tg-II-de-Kap-13-Eq-1}{(1)} durch $\varphi_1 \allowbreak{}\cdots \varphi_r$ aus und berücksichtigen wir wiederum, dass $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ unabhängige Functionen ihrer Argumente sind, so erkennen wir, dass die $\Omega_{i\varkappa}$ als Functionen von $\varphi_1 \allowbreak{}\cdots \varphi_r$ auch die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-3}{}
\begin{gather}
\sum_1^r{}^\nu \left( \Omega_{\nu j} \frac{\partial \Omega_{i\varkappa}}{\partial \varphi_\nu} + \Omega_{\nu i} \frac{\partial \Omega_{\varkappa j}}{\partial \varphi_\nu} + \Omega_{\nu\varkappa} \frac{\partial \Omega_{ji}}{\partial \varphi_\nu} \right) = 0 \tag{3} \\
\range{i, \varkappa, j = 1 \cdots r} \notag
\end{gather}
identisch befriedigen.

Es gilt demnach der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{13}{1} \textit{Bestimmen $r$ unabhängige Functionen $\varphi_1 \allowbreak{}\cdots \varphi_r$ der Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ eine $r$-gliedrige Functionengruppe und bestehen in Folge dessen Relationen von der Form:}
\begin{equation}\tag{1}
(\varphi_i \varphi_\varkappa)_{xp} = \Omega_{i\varkappa}(\varphi_1 \cdots \varphi_r) \range{i, \varkappa = 1 \cdots r},
\end{equation}
\textit{so befriedigen die $\Omega_{i\varkappa}$ als Functionen der Grössen $\varphi_1 \allowbreak{}\cdots \varphi_r$ betrachtet die Gleichungen} \hyperlink{lie-tg-II-de-Kap-13-Eq-2}{(2)} \textit{und} \hyperlink{lie-tg-II-de-Kap-13-Eq-3}{(3)} \textit{identisch.}

Man kann sich nun umgekehrt $r^2$ Functionen $w_{i\varkappa}$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$ gegeben denken und kann sich die Frage vorlegen, ob und unter welchen Bedingungen es möglich ist, die Zahl $n$ so zu wählen, dass es in den $2n$ Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ $r$ unabhängige \Folio{235}{Kapitel 13}{lie-II-contents}{\PrintNumber{235}{235}}Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ giebt, welche eine $r$-gliedrige Functionengruppe bestimmen und dabei gerade in den Beziehungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-4}{}
\begin{equation}\tag{4}
(\varphi_i \varphi_\varkappa)_{xp} = w_{i\varkappa}(\varphi_1 \cdots \varphi_r) \range{i, \varkappa = 1 \cdots r}
\end{equation}
stehen.

Diese Frage soll im Folgenden beantwortet werden.

Eine $r$-gliedrige Functionengruppe von der verlangten Beschaffenheit kann es dem obigen \mbox{\hyperlink{lie-tg-II-de-Kap-13-Satz-1}{Satze~1}} zufolge jedenfalls nur dann geben, wenn die Functionen $w_{i\varkappa}$ der Grössen $\varphi_1 \allowbreak{}\cdots \varphi_r$ sowohl den Gleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-5}{}
\begin{equation}\tag{5}
w_{i\varkappa} + w_{\varkappa i} = 0 \range{i, \varkappa = 1 \cdots r}
\end{equation}
als den Gleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-6}{}
\begin{gather}
\sum_1^r{}^\nu \left( w_{\nu j} \frac{\partial w_{i\varkappa}}{\partial \varphi_\nu} + w_{\nu i} \frac{\partial w_{\varkappa j}}{\partial \varphi_\nu} + w_{\nu\varkappa} \frac{\partial w_{ji}}{\partial \varphi_\nu} \right) = 0 \tag{6} \\
\range{i, \varkappa, j = 1 \cdots r} \notag
\end{gather}
identisch genügen. Diese für die Existenz einer solchen Functionengruppe nothwendigen Bedingungen sind nun aber auch hinreichend, das werden wir jetzt beweisen.

Wir setzen voraus, dass die $r^2$ gegebenen Functionen $w_{i\varkappa}$ der Grössen $\varphi_1 \allowbreak{}\cdots \varphi_r$ die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-5}{(5)} und \hyperlink{lie-tg-II-de-Kap-13-Eq-6}{(6)} identisch erfüllen.

Wäre es schon bewiesen, dass in einer geeigneten Anzahl $2n$ von Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ eine $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ existirt, für welche die Relationen \hyperlink{lie-tg-II-de-Kap-13-Eq-4}{(4)} bestehen, so würden wir für zwei beliebige Functionen $F$ und $\Phi$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$ die Gleichung:
\hypertarget{lie-tg-II-de-Kap-13-Eq-7}{}
\begin{equation}\tag{7}
\left\{
\begin{aligned}
(F \Phi)_{xp} &= \sum_{i, \varkappa}^{1....r} \frac{\partial F}{\partial \varphi_i} \frac{\partial \Phi}{\partial \varphi_\varkappa} (\varphi_i \varphi_\varkappa)_{xp} \\
&= \sum_{i, \varkappa}^{1....r} w_{i\varkappa}(\varphi_1 \cdot \cdot \varphi_r) \frac{\partial F}{\partial \varphi_i} \frac{\partial \Phi}{\partial \varphi_\varkappa}
\end{aligned}
\right.
\end{equation}
erhalten. Wissen wir dagegen noch nichts darüber, ob eine solche Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ wirklich vorhanden ist, und in diesem Falle befinden wir uns vorläufig noch, so hat das Symbol:
\[
(F(\varphi_1 \cdots \varphi_r),\quad \Phi(\varphi_1 \cdots \varphi_r))_{xp}
\]
überhaupt gar keinen Sinn. Unter allen Umständen behält nun aber der Ausdruck, welcher in der zweiten Zeile der Formel \hyperlink{lie-tg-II-de-Kap-13-Eq-7}{(7)} geschrieben ist, einen Sinn; wir führen daher für diesen Ausdruck ein neues Symbol ein, indem wir setzen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-8}{}
\begin{equation}\tag{8}
\sum_{i, \varkappa}^{1...r} w_{i\varkappa}(\varphi_1 \cdots \varphi_r) \frac{\partial F}{\partial \varphi_i} \frac{\partial \Phi}{\partial \varphi_\varkappa} = |F \Phi|.
\end{equation}

\Folio{236}{Kapitel 13}{lie-II-contents}{\PrintNumber{236}{236}}
In diesem Symbol: $|\ |$ ist das alte Symbol: $(\ )_{xp}$ als ein besonderer Fall enthalten; wenn man nämlich $r$ gleich $2n$ wählt, für $\varphi_1 \allowbreak{}\cdots \varphi_{2n}$ bezüglich: $p_1 \cdots p_n$, $x_1 \cdots x_n$ schreibt und endlich alle $w_{i\varkappa}$ ausser:
\begin{align*}
&w_{1, n+1} = w_{2, n+2} = \cdots = w_{n, 2n} = 1 \\
&w_{n+1, 1} = w_{n+2, 2} = \cdots = w_{2n, n} = - 1
\end{align*}
gleich Null setzt, so sind die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-5}{(5)} und \hyperlink{lie-tg-II-de-Kap-13-Eq-6}{(6)} identisch erfüllt, und wenn $U$ und $V$ beliebige Functionen von $x_1 \cdots x_n$, $p_1 \cdots p_n$ bezeichnen, so wird:
\[
|U V| = \sum_1^n{}^i \left(\frac{\partial U}{\partial p_i} \frac{\partial V}{\partial x_i} - \frac{\partial U}{\partial x_i} \frac{\partial V}{\partial p_i}\right) = (U V)_{xp}.
\]

Das neue Symbol: $|\ |$ besitzt die charakteristischen Eigenschaften des alten Symbols: $(\ )_{xp}$.

Vor allen Dingen gilt wegen: $w_{i\varkappa} + w_{\varkappa i} \equiv 0$ die Identität:
\hypertarget{lie-tg-II-de-Kap-13-Eq-9}{}
\begin{equation}\tag{9}
|F \Phi| + |\Phi F| \equiv 0,
\end{equation}
welche unter Anderm zeigt, dass der Ausdruck $|F F|$ immer verschwindet. Ferner hat der Ausdruck: $|\varphi_i \varphi_\varkappa|$ offenbar den Werth: $w_{i\varkappa}$ und der Ausdruck:
\[
\sum_1^r{}^\nu w_{\nu j} \frac{\partial w_{i\varkappa}}{\partial \varphi_\nu}
\]
in Folge dessen den Werth: $||\varphi_i \varphi_\varkappa| \varphi_j|$; da aber die Functionen $w_{i\varkappa}(\varphi_1 \allowbreak{}\cdots \varphi_r)$ die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-6}{(6)} identisch erfüllen, so besteht auch noch die Identität:
\hypertarget{lie-tg-II-de-Kap-13-Eq-10}{}
\begin{equation}\tag{10}
||\varphi_i \varphi_\varkappa| \varphi_j| + ||\varphi_\varkappa \varphi_j| \varphi_i| + ||\varphi_j \varphi_i| \varphi_\varkappa| \equiv 0
\end{equation}
für beliebige Zahlen $i$, $\varkappa$, $j$ der Reihe: $1, 2 \cdots r$.

Die Vermuthung liegt sehr nahe, dass eine Identität von dieser Form auch für drei beliebige Functionen: $F$, $\Phi$, $\Psi$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$ besteht. Um die Richtigkeit dieser Vermuthung zu beweisen, verfahren wir folgendermassen.

Aus den beiden Identitäten:
\begin{align*}
|\varphi_i F| &\equiv \sum_1^r{}^\nu |\varphi_i \varphi_\nu| \cdot \frac{\partial F}{\partial \varphi_\nu} \\
|\varphi_\varkappa F| &\equiv \sum_1^r{}^\nu |\varphi_\varkappa \varphi_\nu| \cdot \frac{\partial F}{\partial \varphi_\nu}
\end{align*}
ergiebt sich in bekannter Weise:
\[
|\varphi_i |\varphi_\varkappa F|| - |\varphi_\varkappa |\varphi_i F|| \equiv \sum_1^r{}^\nu \{|\varphi_i |\varphi_\varkappa \varphi_\nu|| - |\varphi_\varkappa |\varphi_i \varphi_\nu||\} \frac{\partial F}{\partial \varphi_\nu}.
\]
\Folio{237}{Kapitel 13}{lie-II-contents}{\PrintNumber{237}{237}}also mit Berücksichtigung von \hyperlink{lie-tg-II-de-Kap-13-Eq-10}{(10)}:
\hypertarget{lie-tg-II-de-Kap-13-Eq-11}{}
\begin{equation}\tag{11}
|\varphi_i |\varphi_\varkappa F|| - |\varphi_\varkappa |\varphi_i F|| \equiv ||\varphi_i \varphi_\varkappa| F|.
\end{equation}

Ebenso erhält man aus den Identitäten:
\begin{align*}
|\varphi_i \Phi| &\equiv \sum_1^r{}^\nu |\varphi_i \varphi_\nu| \frac{\partial \Phi}{\partial \varphi_\nu} \\
|F \Phi| &\equiv \sum_1^r{}^\nu |F \varphi_\nu| \frac{\partial \Phi}{\partial \varphi_\nu}
\end{align*}
die folgende:
\[
|\varphi_i |F \Phi|| - |F |\varphi_i \Phi|| \equiv \sum_1^r{}^\nu \left\{|\varphi_i |F \varphi_\nu|| - |F |\varphi_i \varphi_\nu||\right\} \frac{\partial \Phi}{\partial \varphi_\nu},
\]
deren rechte Seite wegen \hyperlink{lie-tg-II-de-Kap-13-Eq-11}{(11)} die Form:
\[
\sum_1^r{}^\nu ||\varphi_i F| \varphi_\nu| \frac{\partial \Phi}{\partial \varphi_\nu} \equiv ||\varphi_i F| \Phi|
\]
annimmt; es ist mithin:
\hypertarget{lie-tg-II-de-Kap-13-Eq-12}{}
\begin{equation}\tag{12}
|\varphi_i |F \Phi|| - |F |\varphi_i \Phi|| \equiv ||\varphi_i F| \Phi|.
\end{equation}

Endlich bekommen wir aus:
\begin{align*}
|F \Psi| &\equiv \sum_1^r{}^\nu |F \varphi_\nu| \frac{\partial \Psi}{\partial \varphi_\nu} \\
|\Phi \Psi| &\equiv \sum_1^r{}^\nu |\Phi \varphi_\nu| \frac{\partial \Psi}{\partial \varphi_\nu}
\end{align*}
die Identität:
\[
|F |\Phi \Psi|| - |\Phi |F \Psi|| \equiv \sum_1^r{}^\nu \left\{|F |\Phi \varphi_\nu|| - |\Phi |F \varphi_\nu||\right\} \frac{\partial \Psi}{\partial \varphi_\nu}
\]
und wenn wir hier die rechte Seite mit Hülfe von \hyperlink{lie-tg-II-de-Kap-13-Eq-12}{(12)} umformen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-13}{}
\begin{equation}\tag{13}
|F |\Phi \Psi|| - |\Phi |F \Psi|| \equiv ||F \Phi| \Psi|
\end{equation}
oder was dasselbe ist:
\hypertarget{lie-tg-II-de-Kap-13-Eq-14}{}
\begin{equation}\tag{14}
||F \Phi| \Psi| + ||\Phi \Psi| F| + ||\Psi F| \Phi| \equiv 0.
\end{equation}
Damit ist unsere Vermuthung bestätigt und wir haben den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{13}{2} \textit{Sind die $r^2$ Functionen: $w_{i\varkappa}$ der Veränderlichen: $\varphi_1 \allowbreak{}\cdots \varphi_r$ so beschaffen, dass die Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-13-Eq-15}{}
\begin{gather}
\left\{
\begin{gathered}
w_{i\varkappa}(\varphi_1 \cdots \varphi_r) + w_{\varkappa i}(\varphi_1 \cdots \varphi_r) = 0 \\
\sum_1^r{}^\nu \left\{ w_{\nu j} \frac{\partial w_{i\varkappa}}{\partial \varphi_\nu} + w_{\nu i} \frac{\partial w_{\varkappa j}}{\partial \varphi_\nu} + w_{\nu\varkappa} \frac{\partial w_{ji}}{\partial \varphi_\nu} \right\} = 0
\end{gathered}
\right. \tag{15} \\
\range{i, \varkappa, j = 1 \cdots r} \notag
\end{gather}
\textit{identisch erfüllt sind, und setzt man:}
\Folio{238}{Kapitel 13}{lie-II-contents}{\PrintNumber{238}{238}}\[
\sum_{i, \varkappa}^{1 \cdots r} w_{i\varkappa}(\varphi_1 \cdots \varphi_r) \cdot \frac{\partial F}{\partial \varphi_i} \frac{\partial \Phi}{\partial \varphi_\varkappa} = |F \Phi|,
\]
\textit{so erfüllen drei beliebige Functionen: $F$, $\Phi$, $\Psi$ der $\varphi_\varkappa$ stets die Identität:}
\begin{equation}\tag{14}
||F \Phi| \Psi| + ||\Phi \Psi| F| + ||\Psi F| \Phi| \equiv 0.
\end{equation}

Die Identität \hyperlink{lie-tg-II-de-Kap-13-Eq-14}{(14)} ist offenbar eine Verallgemeinerung der Jacobischen Identität.

Nach diesen Vorbereitungen nehmen wir die Beantwortung der auf \mbox{\hyperlink{lie-tg-II-de-S-234}{S.~234}} f. gestellten Frage in Angriff. Wir denken uns also $r^2$ solche Functionen $w_{i\varkappa}$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$ vorgelegt, welche die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-15}{(15)} identisch erfüllen, und fragen, ob es eine $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ giebt, für welche gerade die Relationen:
\begin{equation}\tag{4}
(\varphi_i \varphi_\varkappa)_{xp} = w_{i\varkappa}(\varphi_1 \cdots \varphi_r) \range{i, \varkappa = 1 \cdots r}
\end{equation}
bestehen. Um diese Frage zu beantworten, gehen wir folgendermassen zu Werke: Wir suchen $r = 2m + q$ solche unabhängige Functionen: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$ zu bestimmen, dass Relationen von der Gestalt:
\[
|P_i X_i| = 1, \quad |P_i P_\varkappa| = |P_i X_\varkappa| = |X_i X_\varkappa| = 0
\]
stattfinden; ist uns das gelungen, so werden wir ohne Weiteres eine $r$-gliedrige Functionengruppe von der verlangten Beschaffenheit angeben können; wir werden also finden, dass unsere Frage mit ja zu beantworten ist.

Verschwinden alle Ausdrücke $|\varphi_i \varphi_\varkappa|$ identisch, so können wir sofort $2m + q = r$ unabhängige Functionen: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$ von der gewünschten Beschaffenheit angeben; wir setzen einfach: $\varphi_1 = P_1,\allowbreak{} \allowbreak{}\cdots \varphi_r = P_r$, dann sind die Relationen: $|P_i P_\varkappa| = 0$ von selbst erfüllt; die Zahl $m$ ist in diesem Falle gleich Null und $q = r$.

Von jetzt ab wollen wir voraussetzen, dass nicht alle $|\varphi_i \varphi_\varkappa|$ identisch verschwinden, insbesondere seien nicht alle $|\varphi_1 \varphi_\varkappa|$ identisch null.

Wir setzen zunächst: $P_1 = \varphi_1$ und suchen eine Function $F$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$, welche der Bedingung:
\[
|P_1 F| = \sum_1^r{}^\varkappa w_{1\varkappa}(\varphi_1 \cdots \varphi_r) \frac{\partial F}{\partial \varphi_\varkappa} = 1
\]
genügt. Unter den Lösungen dieser linearen partiellen Differentialgleichung für $F$ wählen wir irgend eine aus und nennen sie $X_1$. Dass dieses $X_1$ von $P_1$ unabhängig ist, folgt aus dem identischen Bestehen der Relation: $|P_1 X_1| = 1$.

Nunmehr bilden wir die beiden linearen partiellen Differentialgleichungen:
\Folio{239}{Kapitel 13}{lie-II-contents}{\PrintNumber{239}{239}}
\hypertarget{lie-tg-II-de-Kap-13-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{aligned}
|P_1 f| &= \sum_1^r{}^\varkappa |P_1 \varphi_\varkappa| \frac{\partial f}{\partial \varphi_\varkappa} = 0 \\
|X_1 f| &= \sum_1^r{}^\varkappa |X_1 \varphi_\varkappa| \frac{\partial f}{\partial \varphi_\varkappa} = 0.
\end{aligned}
\right.
\end{equation}
Dieselben sind von einander unabhängig, denn sie haben nicht alle Lösungen gemein, wie man schon durch Einsetzung von $X_1$ an Stelle von $f$ erkennen kann; sie bilden überdies ein zweigliedriges vollständiges System; mit Benutzung der Identität \hyperlink{lie-tg-II-de-Kap-13-Eq-14}{(14)} bekommen wir nämlich:
\[
|P_1 |X_1 f|| - |X_1 |P_1 f|| \equiv ||P_1 X_1| f| \equiv |1 f| \equiv 0.
\]
Hieraus folgt, dass es gerade $r - 2$ unabhängige Functionen: $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$ giebt, welche die beiden Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-16}{(16)} befriedigen. Diese Functionen $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$ sind von $P_1$ und $X_1$ unabhängig; denn wäre etwa:
\[
P_1 \equiv \Omega(X_1, \varphi_1' \cdots \varphi_{r-2}'),
\]
so ergäbe sich die widersinnige Gleichung: $|P_1 X_1| = 1 = |P_1 \Omega| = 0$\Sic{2-K081}.

Wenn $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$ gefunden sind, so berechnen wir die Ausdrücke: $|\varphi_i' \varphi_\varkappa'|$. Verschwinden dieselben sämmtlich, so setzen wir: $P_2 = \varphi_1',\allowbreak{} \allowbreak{}\cdots P_{r-1} = \varphi_{r-2}'$ und haben damit schon das gewünschte Functionensystem: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$; die Zahl $m$ ist gleich $1$ und $q$ gleich $r - 2$. Verschwinden dagegen nicht alle $|\varphi_i' \varphi_\varkappa'|$, was natürlich nur eintreten kann, wenn $r > 3$ ist, so können wir annehmen, dass zum Beispiel nicht alle: $|\varphi_1' \varphi_\varkappa'|$ gleich Null sind; wir setzen dann: $P_2 = \varphi_1'$ und bilden die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-16p}{}
\begin{equation}\tag{16$'$}
|P_1 f| = 0, \quad |X_1 f| = 0, \quad |P_2 f| = 1.
\end{equation}

Um eine Function $f$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$ zu finden, welche diese Bedingungen erfüllt, suchen wir zuerst eine Function $W$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$ und $f$, welche die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{gathered}
A_1(W) = |P_1 W| = 0, \quad A_2(W) = |X_1 W| = 0, \\
A_3(W) = |P_2 W| + \frac{\partial W}{\partial f} = 0
\end{gathered}
\right.
\end{equation}
befriedigt. Diese drei linearen partiellen Differentialgleichungen, welche augenscheinlich von einander unabhängig sind, bilden ein dreigliedriges vollständiges System in den Veränderlichen: $\varphi_1 \allowbreak{}\cdots \varphi_r,\allowbreak{} f$, denn es ergiebt sich mit Benutzung der Identität \hyperlink{lie-tg-II-de-Kap-13-Eq-14}{(14)}:
\begin{align*}
A_1(A_2(W)) - A_2(A_1(W)) &\equiv ||P_1 X_1|\; W| \equiv |1\; W| \equiv 0 \\
A_1(A_3(W)) - A_3(A_1(W)) &\equiv ||P_1 P_2|\; W| \equiv |0\; W| \equiv 0 \\
A_2(A_3(W)) - A_3(A_2(W)) &\equiv ||X_1 P_2|\; W| \equiv |0\; W| \equiv 0.
\end{align*}
\Folio{240}{Kapitel 13}{lie-II-contents}{\PrintNumber{240}{240}}Wären nun die Lösungen des dreigliedrigen vollständigen Systems \hyperlink{lie-tg-II-de-Kap-13-Eq-17}{(17)} alle frei von $f$, enthielte also das System \hyperlink{lie-tg-II-de-Kap-13-Eq-17}{(17)} die Gleichung: $\frac{\partial W}{\partial f} = 0$, so würden die beiden Gleichungen: $|P_1 W| = 0$ und $|X_1 W| = 0$ die Gleichung: $|P_2 W| = 0$ nach sich ziehen und es würden in Folge dessen die Ausdrücke: $|P_2 \varphi_\varkappa'|$ gegen die Voraussetzung sämmtlich verschwinden. Wir schliessen hieraus, das das vollständige\Sic{2-R3.18} System \hyperlink{lie-tg-II-de-Kap-13-Eq-17}{(17)} jedenfalls eine
Lösung $W(\varphi_1 \allowbreak{}\cdots \varphi_r,\allowbreak{} f)$ besitzt, welche das $f$ wirklich enthält; setzen wir aber diese Lösung gleich einer Constanten:
\[
W(\varphi_1 \cdots \varphi_r, f) = \mathrm{const.}
\]
und denken uns die eben geschriebene Gleichung nach $f$ aufgelöst, so bekommen wir bekanntlich eine Lösung $f$ der Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-16p}{$(16')$}.

Wir denken uns auf dem angegebenen Wege eine Lösung der Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-16p}{$(16')$} bestimmt und nennen dieselbe: $X_2$; dann sind: $P_1$, $X_1$, $P_2$, $X_2$ offenbar von einander unabhängig und stehen in den gewünschten Beziehungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-18}{}
\begin{equation}\tag{18}
\left\{
\begin{gathered}
|P_1 X_1| = |P_2 X_2| = 1, \\
|P_1 P_2| = |P_1 X_2| = |X_1 X_2| = 0.
\end{gathered}
\right.
\Sic{2-R3.19}\end{equation}

Jetzt stellen wir die vier linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-19}{}
\begin{equation}\tag{19}
|P_1 f| = 0, \quad |X_1 f| = 0, \quad |P_2 f| = 0, \quad |X_2 f| = 0
\end{equation}
in den Veränderlichen $\varphi_1 \allowbreak{}\cdots \varphi_r$ auf. Keine dieser Gleichungen ist eine Folge der übrigen, was man sofort erkennt, wenn man in ihnen dem $f$ der Reihe nach die Werthe: $X_1$, $P_1$, $X_2$, $P_2$ ertheilt. Ferner ergiebt sich durch Benutzung der Identität \hyperlink{lie-tg-II-de-Kap-13-Eq-14}{(14)} und der Relationen \hyperlink{lie-tg-II-de-Kap-13-Eq-18}{(18)}, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-19}{(19)} ein viergliedriges vollständiges System bilden. Dieses vollständige System besitzt gerade $r - 4$ unabhängige Lösungen: $\varphi_1'' \allowbreak{}\cdots \varphi_{r-4}''$, welche offenbar auch von $P_1$, $X_1$, $P_2$, $X_2$ unabhängig sind.

Wie man jetzt weiter zu verfahren hat ist klar und braucht nicht erst auseinandergesetzt zu werden. Genug, es gelingt in der That schliesslich $2m + q = r$ solche unabhängige Functionen: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$ zu bestimmen, welche die Relationen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-20}{}
\begin{gather}
|P_i P_\varkappa| = |P_i X_\varkappa| = |X_i X_\varkappa| = 0 \quad \range{i \neq \varkappa}, \quad |P_i X_i| = 1 \tag{20} \\
\range{i, \varkappa = 1 \cdots r} \notag
\Sic{2-K082}\end{gather}
identisch befriedigen.

Sind $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$ als Functionen von $\varphi_1 \allowbreak{}\cdots \varphi_r$ bestimmt, so können wir auch umgekehrt: $\varphi_1 \allowbreak{}\cdots \varphi_r$ als Functionen von: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$ darstellen. Verstehen wir dann unter $F$ und $\Phi$ zwei beliebige Functionen von $\varphi_1 \allowbreak{}\cdots \varphi_r$, so erhalten wir:
\Folio{241}{Kapitel 13}{lie-II-contents}{\PrintNumber{241}{241}}
\begin{align*}
|F \Phi| &= \sum_{i,\,\varkappa}^{1 \cdots m+q} |P_i P_\varkappa| \frac{\partial F}{\partial P_i} \frac{\partial \Phi}{\partial P_\varkappa} + \sum_{i,\,\varkappa}^{1 \cdots m} |X_i X_\varkappa| \frac{\partial F}{\partial X_i} \frac{\partial \Phi}{\partial X_\varkappa} + \\
&\quad + \sum_1^{m+q}{}^i \sum_1^m{}^\varkappa |P_i X_\varkappa| \left\{ \frac{\partial F}{\partial P_i} \frac{\partial \Phi}{\partial X_\varkappa} - \frac{\partial F}{\partial X_\varkappa} \frac{\partial \Phi}{\partial P_i} \right\}
\end{align*}
oder wegen der Relationen \hyperlink{lie-tg-II-de-Kap-13-Eq-20}{(20)}:
\[
|F \Phi| = \sum_1^m{}^\mu \left( \frac{\partial F}{\partial P_\mu} \frac{\partial \Phi}{\partial X_\mu} - \frac{\partial F}{\partial X_\mu} \frac{\partial \Phi}{\partial P_\mu} \right).
\]
Insbesondere wird:
\[
|\varphi_i \varphi_\varkappa| = w_{i\varkappa}(\varphi_1 \cdots \varphi_r) = \sum_1^m{}^\mu \left( \frac{\partial \varphi_i}{\partial P_\mu} \frac{\partial \varphi_\varkappa}{\partial X_\mu} - \frac{\partial \varphi_i}{\partial X_\mu} \frac{\partial \varphi_\varkappa}{\partial P_\mu} \right),
\]
wofür wir auch schreiben können:
\[
\sum_1^n{}^\nu \left( \frac{\partial \varphi_i}{\partial P_\nu} \frac{\partial \varphi_\varkappa}{\partial X_\nu} - \frac{\partial \varphi_i}{\partial X_\nu} \frac{\partial \varphi_\varkappa}{\partial P_\nu} \right) = w_{i\varkappa}(\varphi_1 \cdots \varphi_r),
\]
indem wir neben $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$, noch irgend welche in $\varphi_1 \allowbreak{}\cdots \varphi_r$ nicht vorkommende Grössen: $P_{m+q+1} \cdots P_n$, $X_{m+1} \cdots X_n$ als unabhängige Veränderliche einführen. Bei diesen Festsetzungen bestimmen $\varphi_1(X,\allowbreak{} P) \allowbreak{}\cdots \varphi_r(X,\allowbreak{} P)$ offenbar eine $r$-gliedrige Functionengruppe in den Veränderlichen $X_1 \cdots X_n$, $P_1 \cdots P_n$ und zwar eine Functionengruppe, welche den auf \mbox{\hyperlink{lie-tg-II-de-S-238}{S.~238}} gestellten Anforderungen genügt.

Damit ist nebenbei bemerkt überhaupt jede $r$-gliedrige Functionengruppe in $2n$ Veränderlichen: $X_1 \cdots X_n$, $P_1 \cdots P_n$ gefunden, welche die verlangte Beschaffenheit hat. Sind nämlich: $\psi_1 \cdots \psi_r$ solche unabhängige Functionen von $X_1' \cdots X_n'$, $P_1' \cdots P_n'$, welche die Relationen:
\[
(\psi_i \psi_\varkappa)_{X' P'} = w_{i\varkappa}(\psi_1 \cdots \psi_r) \range{i, \varkappa = 1 \cdots r}
\]
identisch erfüllen, so giebt es nach \mbox{\hyperlink{lie-tg-II-de-Thm-26}{Theorem~26}}, \mbox{\hyperlink{lie-tg-II-de-S-209}{S.~209}} stets eine Berührungstransformation von der Form:
\begin{gather*}
Z' = Z + \Omega(X, P), \quad X_i' = \Xi_i(X, P), \quad P_i' = \Pi_i(X, P) \\
\range{i = 1 \cdots n},
\end{gather*}
welche: $\varphi_1(X,\allowbreak{} P) \allowbreak{}\cdots \varphi_r(X,\allowbreak{} P)$ bezüglich in: $\psi_1(X',\allowbreak{} P') \allowbreak{}\cdots \psi_r(X',\allowbreak{} P')$ verwandelt. Führt man andrerseits auf die Functionengruppe: $\varphi_1(X,\allowbreak{} P) \allowbreak{}\cdots \varphi_r(X,\allowbreak{} P)$ eine beliebige Berührungstransformation von der angegebenen Form aus, so erhält man natürlich stets wieder eine Functionengruppe von derselben Beschaffenheit.

Wir erhalten somit das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{37} \gesperrt{\textit{Soll es wenigstens für gewisse Werthe von $n$ in den $2n$ Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige Functionengruppe geben, die $r$ solche unabhängige Functionen:}}
\Folio{242}{Kapitel 13}{lie-II-contents}{\PrintNumber{242}{242}}\gesperrt{\textit{$\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ enthält, für welche Relationen von der Gestalt:}}
\hypertarget{lie-tg-II-de-Kap-13-Eq-21}{}
\begin{equation}\tag{21}
(\varphi_i \varphi_\varkappa)_{xp} = w_{i\varkappa}(\varphi_1 \cdots \varphi_r) \range{i, \varkappa = 1 \cdots r}
\end{equation}
\gesperrt{\textit{mit vorgeschriebenen Functionen $w_{i\varkappa}$ bestehen, so ist nothwendig und hinreichend, dass die Functionen $w_{i\varkappa}$ der Grössen $\varphi_1 \allowbreak{}\cdots \varphi_r$ die Gleichungen:}}
\hypertarget{lie-tg-II-de-Kap-13-Eq-22}{}
\begin{gather}
\left\{
\begin{gathered}
w_{i\varkappa}(\varphi_1 \cdots \varphi_r) + w_{\varkappa i}(\varphi_1 \cdots \varphi_r) = 0 \\
\sum_1^r{}^\nu \left\{ w_{\nu j} \frac{\partial w_{i\varkappa}}{\partial \varphi_\nu} + w_{\nu i} \frac{\partial w_{\varkappa j}}{\partial \varphi_\nu} + w_{\nu\varkappa} \frac{\partial w_{ji}}{\partial \varphi_\nu} \right\} = 0
\end{gathered}
\right. \tag{22} \\
\range{i, \varkappa, j = 1 \cdots r} \notag
\end{gather}
\gesperrt{\textit{sämmtlich identisch befriedigen. Sind diese Bedingungen erfüllt und hat man in den $2n$ Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$, für welche die Relationen}} \hyperlink{lie-tg-II-de-Kap-13-Eq-21}{(21)} \textit{bestehen, so findet man alle anderen derartigen Functionengruppen in $2n$ Veränderlichen, indem man auf: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ die allgemeinste Berührungstransformation von der Form:}
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = \Xi_i(x, p), \quad p_i' = \Pi_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{ausführt.}\EDNote{fn72}{242}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania 1888.}

Sind $r^2$ Functionen $w_{i\varkappa}(\varphi_1 \allowbreak{}\cdots \varphi_r)$ vorgelegt, welche die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-22}{(21)}\Sic{2-K083} identisch erfüllen, so kann man im Allgemeinen nur durch Integration eine $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ finden, für welche die Relationen \hyperlink{lie-tg-II-de-Kap-13-Eq-21}{(21)} bestehen, und zwar zeigen die obigen Entwickelungen, dass jedenfalls nur die Integration von linearen partiellen Differentialgleichungen erster Ordnung erforderlich ist oder, was auf dasselbe hinauskommt: \textit{die Integration simultaner Systeme von gewöhnlichen Differentialgleichungen}. Dagegen kann man \textit{ohne} Integration die ganzen Zahlen $m$ und $q$ finden, welche in der kanonischen Form: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$ der unbekannten Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ auftreten.

Die Zahl $q$ ist nämlich offenbar die Anzahl der unabhängigen ausgezeichneten Functionen, welche die Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ enthält. Man findet daher nach \mbox{\hyperlink{lie-tg-II-de-S-191}{S.~191}} die Zahl $q$ durch Untersuchung der Determinante: $\Sigma \pm (\varphi_1 \varphi_1) \cdots (\varphi_r \varphi_r)$ oder, was auf dasselbe hinauskommt, durch Untersuchung der Determinante:
\[
\begin{vmatrix}
w_{11}(\varphi) & \cdot & w_{1r}(\varphi) \\
\cdot & \cdot & \cdot \\
w_{r1}(\varphi) & \cdot & w_{rr}(\varphi)
\end{vmatrix}
\]
\Folio{243}{Kapitel 13}{lie-II-contents}{\PrintNumber{243}{243}}Verschwindet diese Determinante nebst allen ihren Unterdeterminanten $(r - 1)$-ten, $\cdots$ $(r - h + 1)$-ten Grades identisch, ohne dass alle Unterdeterminanten $(r - h)$-ten Grades verschwinden, so ist $q$ gleich $h$. Hat man $q$ bestimmt, so findet man $m$ aus der Gleichung: $2m = r - q$.

Noch ist zu bemerken, dass man ohne Integration auch die kleinste Zahl $2n$ von Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ angeben kann, in welchen es eine $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ giebt, für welche die vorgelegten Relationen \hyperlink{lie-tg-II-de-Kap-13-Eq-21}{(21)} bestehen. Es leuchtet ein, dass diese kleinste Zahl $2n$ den Werth $2(m + q)$ besitzt; in $2n = 2(m + q)$ Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ giebt es nämlich offenbar eine $r$-gliedrige Functionengruppe von der betreffenden Beschaffenheit, in $2n < 2(m + q)$ giebt es aber keine solche Functionengruppe, denn eine $(2m + q)$-gliedrige Functionengruppe in $2n < 2(m + q)$ Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ kann (vgl. \mbox{\hyperlink{lie-tg-II-de-S-176}{S.~176}}, Satz 5) niemals eine kanonische Form von der Gestalt:
\[
P_1 \cdots P_{m+q}, \quad X_1 \cdots X_m
\]
besitzen.

\begin{kleindruck}
Die Entwickelungen, welche zu dem \mbox{\hyperlink{lie-tg-II-de-Thm-37}{Theoreme~37}}, \mbox{\hyperlink{lie-tg-II-de-S-241}{S.~241}} geführt haben, lassen sich zum Theil etwas anders gestalten.

Wir versetzen uns wieder auf den Standpunkt zurück, welchen wir auf \mbox{\hyperlink{lie-tg-II-de-S-238}{S.~238}} nach dem \mbox{\hyperlink{lie-tg-II-de-Kap-13-Satz-2}{Satze~2}} einnahmen. Wie damals denken wir uns $r^2$ solche Functionen $w_{i\varkappa}$ von $\varphi_1 \allowbreak{}\cdots \varphi_r$ vorgelegt, welche die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-15}{(15)} identisch befriedigen und suchen nun $r = 2m + q$ solche unabhängige Functionen: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$ zu finden, dass Relationen von der Gestalt:
\[
|P_i X_i| = 1, \quad |P_i P_\varkappa| = |P_i X_\varkappa| = |X_i X_\varkappa| = 0
\]
bestehen.

Zunächst verfahren wir genau so wie früher; wenn nicht alle $|\varphi_i \varphi_\varkappa|$ identisch verschwinden, so bestimmen wir wie auf \mbox{\hyperlink{lie-tg-II-de-S-238}{S.~238}} f. $r$ solche unabhängige Functionen: $P_1$, $X_1$, $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$ von den $\varphi$, dass die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-23}{}
\begin{gather}
|P_1 X_1| = 1, \quad |P_1 \varphi_\varkappa'| = 0, \quad |X_1 \varphi_\varkappa'| = 0 \tag{23} \\
\range{\varkappa = 1 \cdots r - 2} \notag
\end{gather}
identisch erfüllt sind. Nunmehr aber bilden wir die beiden Identitäten (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-13-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-237}{S.~237}}):
\begin{gather*}
||\varphi_i' \varphi_\varkappa'| P_1| + ||\varphi_\varkappa' P_1| \varphi_i'| + ||P_1 \varphi_i'| \varphi_\varkappa'| \equiv 0 \\
||\varphi_i' \varphi_\varkappa'| X_1| + ||\varphi_\varkappa' X_1| \varphi_i'| + ||X_1 \varphi_i'| \varphi_\varkappa'| \equiv 0,
\end{gather*}
welche wegen der Relationen \hyperlink{lie-tg-II-de-Kap-13-Eq-23}{(23)} die Form:
\[
||\varphi_i' \varphi_\varkappa'| P_1| \equiv 0, \quad ||\varphi_i' \varphi_\varkappa'| X_1| \equiv 0
\]
erhalten. Hieraus geht hervor, dass mit $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$ zugleich auch jedes $|\varphi_i' \varphi_\varkappa'|$ eine Lösung des zweigliedrigen vollständigen Systems: $|P_1 f| = 0$, $|X_1 f| = 0$ ist, und da jede Lösung dieses vollständigen Systems sich als
\Folio{244}{Kapitel 13}{lie-II-contents}{\PrintNumber{244}{244}}eine Function von $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$ allein darstellen lässt, so ergiebt sich, dass Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-13-Eq-24}{}
\begin{equation}\tag{24}
|\varphi_i' \varphi_\varkappa'| = \bar{w}_{i\varkappa}(\varphi_1' \cdots \varphi_{r-2}') \range{i, \varkappa = 1 \cdots r - 2}
\end{equation}
bestehen.

Sind nicht alle $\bar{w}_{i\varkappa}$ identisch null, insbesondere etwa nicht alle $\bar{w}_{1\varkappa}$, so setzen wir: $P_2 = \varphi_1'$ und suchen eine Function $F$ von $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$, welche die Bedingung erfüllt:
\[
|P_2 F| = \sum_1^{r-2}{}^\varkappa \bar{w}_{1\varkappa}(\varphi_1' \cdots \varphi_{r-2}') \frac{\partial F}{\partial \varphi_\varkappa'} = 1.
\]
Ist $F(\varphi_1' \allowbreak{}\cdots \varphi_{r-2}')$ eine Lösung dieser linearen partiellen Differentialgleichung in den Veränderlichen $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$, so setzen wir: $X_2 = F(\varphi_1' \allowbreak{}\cdots \varphi_{r-2}')$ und bilden nunmehr die beiden linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-25}{}
\begin{equation}\tag{25}
\left\{
\begin{aligned}
|P_2 f| &= \sum_1^{r-2}{}^\varkappa |P_2 \varphi_\varkappa'| \frac{\partial f}{\partial \varphi_\varkappa'} = 0 \\
|X_2 f| &= \sum_1^{r-2}{}^\varkappa |X_2 \varphi_\varkappa'| \frac{\partial f}{\partial \varphi_\varkappa'} = 0
\end{aligned}
\right.
\end{equation}
in den Veränderlichen $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$. Die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-25}{(25)} sind offenbar von einander unabhängig, ausserdem bilden sie ein zweigliedriges vollständiges System, denn es ergiebt sich:
\[
|P_2 |X_2 f|| - |X_2 |P_2 f|| \equiv ||P_2 X_2| f| \equiv |1 f| \equiv 0,
\]
sie haben demnach gerade $r - 4$ unabhängige Lösungen: $\varphi_1'' \allowbreak{}\cdots \varphi_{r-4}''$ gemein. Man erkennt überdies leicht, dass $P_2$, $X_2$, $\varphi_1'' \allowbreak{}\cdots \varphi_{r-4}''$ unabhängige Functionen von $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$ sind und dass jedes $|\varphi_i'' \varphi_\varkappa''|$ sich als eine Function von $\varphi_1'' \allowbreak{}\cdots \varphi_{r-4}''$ allein darstellen lässt.

Das Functionensystem: $\varphi_1'' \allowbreak{}\cdots \varphi_{r-4}''$ behandeln wir nun genau so, wie vorhin das Functionensystem: $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$ und indem wir so fortfahren, gelangen wir schliesslich zu $r$ solchen unabhängigen Functionen: $P_1 \cdots P_{m+q}$, $X_1 \cdots X_m$ der $\varphi$, welche in den gewünschten Beziehungen:
\[
|P_i X_i| = 1, \quad |P_i P_\varkappa| = |P_i X_\varkappa| = |X_i X_\varkappa| = 0
\]
stehen. Das weitere ist dann wie auf \mbox{\hyperlink{lie-tg-II-de-S-240}{S.~240}} f.
\end{kleindruck}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{63}

Das im vorigen Paragraphen behandelte allgemeine Problem wollen wir jetzt etwas specialisiren. Wir wollen nämlich untersuchen, unter welchen Bedingungen es möglich ist, die Zahl $n$ so zu wählen, dass es in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige \textit{homogene} Functionengruppe giebt, welche die folgenden Eigenschaften besitzt: sie soll $r$ unabhängige Functionen: $h_1 \cdots h_r$ enthalten, welche
\Folio{245}{Kapitel 13}{lie-II-contents}{\PrintNumber{245}{245}}in den $p$ homogen von erster Ordnung sind, und diese $r$ Functionen sollen vorgelegte Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-13-Eq-26}{}
\begin{equation}\tag{26}
(h_i h_\varkappa)_{xp} = w_{i\varkappa}(h_1 \cdots h_r) \range{i, \varkappa = 1 \cdots r}
\end{equation}
erfüllen.

Soll es eine Functionengruppe von der verlangten Beschaffenheit geben, so müssen die Functionen $w_{i\varkappa}$ dem \mbox{\hyperlink{lie-tg-II-de-Kap-13-Satz-1}{Satze~1}}, \mbox{\hyperlink{lie-tg-II-de-S-234}{S.~234}} zufolge die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-27}{}
\begin{gather}
\left\{
\begin{gathered}
w_{i\varkappa}(h_1 \cdots h_r) + w_{\varkappa i}(h_1 \cdots h_r) = 0 \\
\sum_1^r{}^\nu \left\{ w_{j\nu} \frac{\partial w_{i\varkappa}}{\partial h_\nu} + w_{i\nu} \frac{\partial w_{\varkappa j}}{\partial h_\nu} + w_{\varkappa\nu} \frac{\partial w_{ji}}{\partial h_\nu} \right\} = 0
\end{gathered}
\right. \tag{27} \\
\range{i, \varkappa, j = 1 \cdots r} \notag
\end{gather}
identisch befriedigen. Zu diesen Bedingungen tritt jetzt augenscheinlich noch die hinzu, dass die $w_{i\varkappa}$ homogene Functionen erster Ordnung von $h_1 \cdots h_r$ sein müssen.

Sind die angegebenen Bedingungen erfüllt, so können wir uns nach dem \mbox{\hyperlink{lie-tg-II-de-Thm-37}{Theoreme~37}} immer, etwa in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ gegeben denken, für welche die Relationen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-28}{}
\begin{equation}\tag{28}
(\varphi_i \varphi_\varkappa)_{xp} = w_{i\varkappa}(\varphi_1 \cdots \varphi_r) \range{i, \varkappa = 1 \cdots r}
\end{equation}
bestehen. Allerdings brauchen hier $\varphi_1 \allowbreak{}\cdots \varphi_r$ keineswegs homogen von erster Ordnung in den $p$ zu sein, aber es lässt sich nachweisen, dass es stets eine Berührungstransformation von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-13-Eq-29}{}
\begin{gather}
z' = z + \Omega(x, p), \quad x_i' = \Xi_i(x, p), \quad p_i' = \Pi_i(x, p) \tag{29} \\
\range{i = 1 \cdots n} \notag
\end{gather}
giebt, bei deren Ausführung $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ in solche Functionen: $H_1 \cdots H_r$ von $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ übergehen, welche in den $p'$ homogen von erster Ordnung sind. Diese Functionen: $H_1 \cdots H_r$ stehen dann in den Beziehungen:
\[
(H_i H_\varkappa)_{x' p'} = w_{i\varkappa}(H_1 \cdots H_r) \range{i, \varkappa = 1 \cdots r}
\]
und bestimmen daher eine $r$-gliedrige homogene Functionengruppe von der verlangten Beschaffenheit.

Will man das Vorhandensein einer derartigen Berührungstransformation \hyperlink{lie-tg-II-de-Kap-13-Eq-29}{(29)} nachweisen, so genügt es, die Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ auf eine solche kanonische Form: $P_1 \cdots P_m$, $X_1 \cdots X_q$ {\footnotesize $(m + q = r,\, m > 0)$} zu bringen, dass die $P_i$ homogen von erster, die $X_i$ homogen von nullter Ordnung in $\varphi_1 \allowbreak{}\cdots \varphi_r$ werden. Ist nämlich eine derartige kanonische Form gefunden, so lassen sich $\varphi_1 \allowbreak{}\cdots \varphi_r$ als Functionen von: $P_1 \cdots P_m$, $X_1 \cdots X_q$ darstellen und zwar werden sie offenbar homogen von erster Ordnung in $P_1 \cdots P_m$. Fügt man nun
\Folio{246}{Kapitel 13}{lie-II-contents}{\PrintNumber{246}{246}}zu: $P_1 \cdots P_m$, $X_1 \cdots X_q$ solche Functionen: $P_{m+1} \cdots P_n$, $X_{q+1} \cdots X_n$ der $x$, $p$ hinzu, dass $P_1 \cdots P_n$, $X_1 \cdots X_n$ eine $2n$-gliedrige kanonische Gruppe wird, so giebt es nach \mbox{\hyperlink{lie-tg-II-de-Thm-13}{Theorem~13}}, \mbox{\hyperlink{lie-tg-II-de-S-130}{S.~130}} eine Berührungstransformation von der Form:
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
und diese führt augenscheinlich: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ in gewisse Functionen: $H_1 \cdots H_r$ von $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ über, welche in den $p'$ homogen von erster Ordnung sind.

Es bleibt uns also nur noch übrig, eine solche kanonische Form: $P_1 \cdots P_m$, $X_1 \cdots X_q$ {\footnotesize $(m + q = r,\, m > 0)$} der Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ zu bestimmen, dass die $P$ homogene Functionen erster Ordnung von $\varphi_1 \allowbreak{}\cdots \varphi_r$ werden und die $X$ homogene Functionen nullter Ordnung. Das wollen wir jetzt thun.

Verschwänden in den Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-28}{(28)} alle $w_{i\varkappa}(\varphi_1 \allowbreak{}\cdots \varphi_r)$ identisch, so könnten wir setzen: $P_1 = \varphi_1,\allowbreak{} \allowbreak{}\cdots P_r = \varphi_r$ und hätten daher schon eine kanonische Form von der verlangten Beschaffenheit. Wir wollen daher annehmen, dass nicht alle $w_{i\varkappa}$ und dass insbesondere nicht alle $w_{1\varkappa}$ gleich Null sind.

Unter den gemachten Voraussetzungen können wir $\varphi_1$ als die Function $P_1$ wählen und müssen nun zunächst eine Function $f$ von den Grössen:
\[
\frac{\varphi_2}{\varphi_1} = v_1, \cdots \frac{\varphi_r}{\varphi_1} = v_{r-1}
\]
bestimmen, welche zu: $P_1 = \varphi_1$ in der Beziehung: $(\varphi_1 f)_{xp} = 1$ steht. Für $f$ erhalten wir auf diese Weise die Bedingung:
\hypertarget{lie-tg-II-de-Kap-13-Eq-30}{}
\begin{equation}
\sum_{\varkappa=1}^{r-1} (\varphi_1 v_\varkappa)_{xp} \frac{\partial f}{\partial v_\varkappa} = 1,
\tag{30}
\end{equation}
deren Coefficienten $(\varphi_1 v_\varkappa)_{xp}$ offenbar homogen von nullter Ordnung in $\varphi_1 \allowbreak{}\cdots \varphi_r$ und daher Functionen von: $v_1 \cdots v_{r-1}$ allein sind. In Folge dessen ist \hyperlink{lie-tg-II-de-Kap-13-Eq-30}{(30)} eine lineare partielle Differentialgleichung erster Ordnung in den Veränderlichen: $v_1 \cdots v_{r-1}$. Irgend eine Lösung dieser Differentialgleichung wählen wir als $X_1$.

Nunmehr bilden wir in den Veränderlichen: $\varphi_1 \allowbreak{}\cdots \varphi_r$ die beiden linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-II-de-Kap-13-Eq-31}{}
\begin{equation}
\left\{
\begin{aligned}
(P_1 F) &= \sum_{\varkappa=1}^{r} (P_1 \varphi_\varkappa) \frac{\partial F}{\partial \varphi_\varkappa} = 0 \\
(X_1 F) &= \sum_{\varkappa=1}^{r} (X_1 F) \frac{\partial F}{\partial \varphi_\varkappa} = 0,
\end{aligned}
\right.
\tag{31}
\Sic{2-K084}\end{equation}
\Folio{247}{Kapitel 13}{lie-II-contents}{\PrintNumber{247}{247}}welche offenbar von einander unabhängig sind, und zeigen in der bekannten Weise, dass sie ein zweigliedriges vollständiges System bilden, dessen $r - 2$ unabhängige Lösungen von $P_1$ und $X_1$ unabhängig sind und eine $(r - 2)$-gliedrige Functionengruppe in $x_1 \cdots x_n$, $p_1 \cdots p_n$ bestimmen.

Wären alle $r - 2$ unabhängigen Lösungen: $F_1 \cdots F_{r-2}$ dieses vollständigen Systems homogen von nullter Ordnung in den $\varphi$, so würden die $(F_i F_\varkappa)$ homogene Functionen $(- 1)$-ter Ordnung von $\varphi_1 \allowbreak{}\cdots \varphi_r$, sie müssten also, da sie sich durch $F_1 \cdots F_{r-2}$ allein ausdrücken lassen, sämmtlich identisch verschwinden. Wir würden in diesem Falle setzen: $X_2 = F_1,\allowbreak{} \allowbreak{}\cdots X_{r-1} = F_{r-2}$ und es wäre: $P_1,\allowbreak{} X_1,\allowbreak{} X_2 \allowbreak{}\cdots X_{r-1}$ eine solche kanonische Form unsrer $r$-gliedrigen Functionengruppe, wie wir sie suchen.

Sind dagegen nicht alle Lösungen des vollständigen Systems \hyperlink{lie-tg-II-de-Kap-13-Eq-31}{(31)} homogen von nullter Ordnung in den $\varphi$, so bilden die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-31}{(31)} zusammen mit:
\hypertarget{lie-tg-II-de-Kap-13-Eq-32}{}
\begin{equation}
\varphi_1 \frac{\partial F}{\partial \varphi_1} + \cdots + \varphi_r \frac{\partial F}{\partial \varphi_r} = 0
\tag{32}
\end{equation}
ein dreigliedriges vollständiges System, was man sehr leicht daraus erkennt, dass die $(P_1 \varphi_\varkappa)$ homogene Functionen erster, die $(X_1 \varphi_\varkappa)$ solche nullter Ordnung von $\varphi_1 \allowbreak{}\cdots \varphi_r$ sind. Es seien nun: $\psi_2 \allowbreak{}\cdots \psi_{r-2}$ unabhängige Lösungen dieses dreigliedrigen vollständigen Systems, ferner sei $\varphi_1'$ eine Function von $\varphi_1 \allowbreak{}\cdots \varphi_r$, welche die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-31}{(31)} und ausserdem noch die Gleichung:
\hypertarget{lie-tg-II-de-Kap-13-Eq-33}{}
\begin{equation}
\varphi_1 \frac{\partial F}{\partial \varphi_1} + \cdots + \varphi_r \frac{\partial F}{\partial \varphi_r} = F
\tag{33}
\end{equation}
befriedigt --- dass es eine solche Function $\varphi_1'$ giebt, sieht man ebenfalls sehr leicht ein ---, dann ist:
\[
\varphi_1',\; \varphi_2' = \psi_2 \varphi_1', \cdots \varphi_{r-2}' = \psi_{r-2} \varphi_1'
\]
eine Form der besprochenen $(r - 2)$-gliedrigen Functionengruppe. In den Relationen:
\[
(\varphi_i' \varphi_\varkappa')_{xp} = \overline{w}_{i\varkappa}(\varphi_1' \cdots \varphi_{r-2}') \range{i, \varkappa = 1 \cdots r - 2},
\]
welche zu dieser Form der betreffenden Gruppe gehören, sind die $\overline{w}_{i\varkappa}$ homogene Functionen erster Ordnung von $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$, das folgt aus dem Umstande, dass jedes $\varphi_i'$ und ebenso jedes $(\varphi_i' \varphi_\varkappa')$ homogen von erster Ordnung in $\varphi_1 \allowbreak{}\cdots \varphi_r$ ist.

Behandeln wir jetzt die $(r - 2)$-gliedrige Gruppe: $\varphi_1' \allowbreak{}\cdots \varphi_{r-2}'$ ebenso, wie bisher die $r$-gliedrige: $\varphi_1 \allowbreak{}\cdots \varphi_r$ und fahren wir in dieser Weise fort, so erhalten wir schliesslich die gewünschte kanonische
\Folio{248}{Kapitel 13}{lie-II-contents}{\PrintNumber{248}{248}}Form: $P_1 \cdots P_m$, $X_1 \cdots X_q$ unsrer $r$-gliedrigen Gruppe, wo die $P$ homogen von erster Ordnung in den $\varphi$ sind und die $X$ homogen von nullter Ordnung.

Nach \mbox{\hyperlink{lie-tg-II-de-S-245}{S.~245}}\,f. ist nunmehr bewiesen, dass es unter den Voraussetzungen, welche wir über die Functionen $w_{i\varkappa}$ gemacht haben, stets eine $r$-gliedrige homogene Functionengruppe giebt, welche $r$ unabhängige Functionen: $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$ enthält, die in den Beziehungen:
\[
(h_i h_\varkappa)_{xp} = w_{i\varkappa}(h_1 \cdots h_r) \range{i, \varkappa = l \cdots r}
\Sic{2-K085}\]
stehen und in den $p$ homogen von erster Ordnung sind.

Hat man in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige Functionengruppe: $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$ von dieser Beschaffenheit, und führt man auf $h_1 \cdots h_r$ irgend eine homogene Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-13-Eq-34}{}
\begin{equation}
x_i' = \Xi_i(x, p), \quad p_i' = \Pi_i(x, p) \range{i = 1 \cdots n}
\tag{34}
\end{equation}
in diesen Veränderlichen aus, so erhält man natürlich in $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ $r$ unabhängige Functionen $H_1(x',\allowbreak{} p') \allowbreak{}\cdots H_r(x',\allowbreak{} p')$, welche in den $p'$ homogen von erster Ordnung sind und in den Beziehungen:
\[
(H_i H_\varkappa)_{x' p'} = w_{i\varkappa}(H_1 \cdots H_r) \range{i, \varkappa = 1 \cdots r}
\]
stehen. Sind andrerseits $H_1(x',\allowbreak{} p') \allowbreak{}\cdots H_r(x',\allowbreak{} p')$ irgend $r$ unabhängige Functionen von der eben geschilderten Beschaffenheit, so giebt es nach \mbox{\hyperlink{lie-tg-II-de-Thm-34}{Theorem~34}}, \mbox{\hyperlink{lie-tg-II-de-S-229}{S.~229}} immer eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-13-Eq-34}{(34)}, welche $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$ bezüglich in $H_1(x',\allowbreak{} p') \allowbreak{}\cdots H_r(x',\allowbreak{} p')$ überführt.

Es gilt demnach das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{38} \gesperrt{\textit{Soll es wenigstens für gewisse Werthe von $n$ in den $2n$ Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige homogene Functionengruppe geben, die $r$ solche unabhängige Functionen: $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$ enthält, welche in den $p$ homogen von erster Ordnung sind und welche in Beziehungen von der Gestalt:}}
\begin{equation}
(h_i h_\varkappa)_{xp} = w_{i\varkappa}(h_1 \cdots h_r) \range{i, \varkappa = 1 \cdots r}
\tag{26}
\end{equation}
\gesperrt{\textit{stehen, mit vorgeschriebenen Functionen $w_{i\varkappa}$, so ist nothwendig und hinreichend, dass die $w_{i\varkappa}$ homogene Functionen erster Ordnung der $h$ sind und dass sie die Gleichungen:}}
\begin{equation}
\left\{
\begin{gathered}
w_{i\varkappa}(h_1 \cdots h_r) + w_{\varkappa i}(h_1 \cdots h_r) = 0 \\
\sum_{\nu=1}^{r} \left\{ w_{\nu j} \frac{\partial w_{i\varkappa}}{\partial h_\nu} + w_{\nu i} \frac{\partial w_{\varkappa j}}{\partial h_\nu} + w_{\nu \varkappa} \frac{\partial w_{j i}}{\partial h_\nu} \right\} = 0 \\
\range{i, \varkappa, j = 1 \cdots r}
\end{gathered}
\right.
\tag{27}
\end{equation}
\gesperrt{\textit{identisch befriedigen. Sind diese Bedingungen erfüllt und hat man in den $2n$ Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ irgend eine}}
\Folio{249}{Kapitel 13}{lie-II-contents}{\PrintNumber{249}{249}}\gesperrt{\textit{$r$-gliedrige homogene Functionengruppe: $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$ von der betreffenden Beschaffenheit, so findet man alle andern derartigen Functionengruppen in $2n$ Veränderlichen, wenn man auf: $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$ die allgemeinste homogene Berührungstransformation:}}
\[
x_i' = \Xi_i(x, p), \quad p_i' = \Pi_i(x, p) \range{i = 1 \cdots n}
\]
\gesperrt{\textit{in $x_1 \cdots x_n$, $p_1 \cdots p_n$ ausführt.}}\EDNote{fn73}{249}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania 1888.}

Sind $r^2$ Functionen $w_{i\varkappa}(h_1 \allowbreak{}\cdots h_r)$ vorgelegt, welche in den $h$ homogen von erster Ordnung sind und die Gleichungen \hyperlink{lie-tg-II-de-Kap-13-Eq-27}{(27)} identisch befriedigen, so kann man \textit{jedenfalls durch Integration simultaner Systeme von gewöhnlichen Differentialgleichungen} eine $r$-gliedrige homogene Functionengruppe finden, die $r$ unabhängige homogene Functionen erster Ordnung: $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$ enthält, für welche die Relationen \hyperlink{lie-tg-II-de-Kap-13-Eq-26}{(26)} bestehen. Dagegen kann man stets \textit{ohne} Integration die ganzen Zahlen $m$ und $q$ finden, welche in der oben betrachteten kanonischen Form: $P_1 \cdots P_m$, $X_1 \cdots X_q$ der unbekannten homogenen Functionengruppe: $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$ auftreten.

Die Differenz $m - q$ ist nämlich absolut genommen gleich der Anzahl der unabhängigen ausgezeichneten Functionen, welche die unbekannte Functionengruppe: $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$ enthält. Absolut genommen kann daher diese Differenz nach dem auf \mbox{\hyperlink{lie-tg-II-de-S-191}{S.~191}} beschriebenen Verfahren bestimmt werden, indem man die Determinante:
\[
\begin{vmatrix}
w_{11}(h) & \cdot & w_{1r}(h) \\
\cdot & \cdot & \cdot \\
w_{r1}(h) & \cdot & w_{rr}(h)
\end{vmatrix}
\]
und ihre Unterdeterminanten untersucht.

Um nun auch das Vorzeichen von $m - q$ zu finden, beachte man Folgendes: Die ausgezeichneten Functionen der gesuchten Gruppe: $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$ sind alle oder nicht alle von nullter Ordnung, jenachdem entweder $q - m$ oder $m - q$ positiv ist. Welcher von diesen beiden Fällen eintritt, das lässt sich auf Grund von \mbox{\hyperlink{lie-tg-II-de-S-219}{S.~219}} durch Untersuchung der Matrix:
\[
\begin{vmatrix}
w_{11}(h) & \cdot & w_{1r}(h) \\
\cdot & \cdot & \cdot \\
w_{r1}(h) & \cdot & w_{rr}(h) \\
h_1 & \cdot & h_r
\end{vmatrix}
\]
entscheiden.

Ist die Zahl $m - q$ bestimmt, so ergeben sich $m$ und $q$ selbst aus der Bedingung: $m + q = r$.

\par\Needspace{14\baselineskip}
\Folio{250}{Kapitel 14}{lie-II-later}{\PrintNumber{250}{250}}
\LieAbtheilung{lie-tg-II-de}{III}{Infinitesimale Berührungstransformationen.}{Abtheilung III. Infinitesimale Berührungstransformationen.}

Die wichtigsten Ergebnisse des ersten Abschnitts wurden unter fortwährender Benutzung des Begriffs der \textit{infinitesimalen Punkttransformationen} abgeleitet, während Rechnungen mit \textit{endlichen Punkttransformationen} verhältnissmässig selten vorkamen. Ebenso sollen von jetzt ab im Grossen und Ganzen nur \textit{infinitesimale Berührungstransformationen} benutzt werden, während die \textit{endlichen} zurücktreten. Es wird sich zeigen, dass auf diese Weise eine ebenso grosse Vereinfachung erzielt wird, wie im ersten Abschnitt bei den Untersuchungen über Punkttransformationen.

Von jetzt ab werden einige der Ergebnisse des ersten Abschnitts als bekannt vorausgesetzt, allerdings nur die hauptsächlichsten.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{14}{Die Form der infinitesimalen Berührungstransformationen.}{Kapitel 14. Die Form der infinitesimalen Berührungstransformationen.}

In der ersten Abtheilung des vorliegenden Abschnitts haben sich verschiedene Kategorien von \textit{endlichen} Berührungstransformationen ergeben; denen entsprechen nun ebensoviele Kategorien von \textit{infinitesimalen}. Wir wollen diese in dem gegenwärtigen Kapitel der Reihe nach betrachten und ihre allgemeine Form bestimmen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{64}

Eine infinitesimale Transformation:
\[
Xf = \zeta(z, x, p)\frac{\partial f}{\partial z} + \sum_{i=1}^{n} \xi_i(z, x, p)\frac{\partial f}{\partial x_i} + \sum_{\varkappa=1}^{n} \pi_\varkappa(z, x, p)\frac{\partial f}{\partial p_\varkappa}
\]
in den Veränderlichen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ heisst eine \textit{infinitesimale Berührungstransformation}, wenn sie die Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-14-Eq-1}{}
\begin{equation}
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\tag{1}
\end{equation}
invariant lässt.

Da $Xf$ den $z$, $x$, $p$ die unendlich kleinen Zuwachse:
\begin{gather*}
\delta z = \zeta \delta t, \quad \delta x_i = \xi_i \delta t, \quad \delta p_i = \pi_i \delta t \\
\range{i = 1 \cdots n}
\end{gather*}
\Folio{251}{Kapitel 14}{lie-II-later}{\PrintNumber{251}{251}}ertheilt, so lässt es nach Abschnitt I, S. 531 die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-14-Eq-1}{(1)}
dann und nur dann invariant, wenn der Ausdruck:
\[
\frac{\delta}{\delta t}(dz - p_1 dx_1 - \cdots - p_n dx_n) = d\zeta - \sum_1^n{}_i (\pi_i dx_i + p_i d\xi_i)
\]
die Form:
\[
\sigma(z, x, p) \cdot (dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
besitzt, oder wie wir es damals ausdrückten, wenn eine Gleichung
von der Form:
\[
X(dz - p_1 dx_1 - \cdots - p_n dx_n) = \sigma(z, x, p)(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
identisch besteht.

Wünschen wir daher alle infinitesimalen Berührungstransformationen $Xf$ zu finden, so haben wir nur $\zeta,\allowbreak{} \xi_1 \allowbreak{}\cdots \xi_n,\allowbreak{} \pi_1 \allowbreak{}\cdots \pi_n,\allowbreak{} \sigma$ in
allgemeinster Weise so zu bestimmen, dass identisch wird:
\hypertarget{lie-tg-II-de-Kap-14-Eq-2}{}
\begin{equation}
d\zeta - \sum_1^n{}_i (\pi_i dx_i + p_i d\xi_i) = \sigma(dz - p_1 dx_1 - \cdots - p_n dx_n). \tag{2}
\end{equation}

Die Gleichung \hyperlink{lie-tg-II-de-Kap-14-Eq-2}{(2)} ist äquivalent mit dem folgenden Systeme von
$2n + 1$ Gleichungen:
\hypertarget{lie-tg-II-de-Kap-14-Eq-3}{}
\begin{gather}
\left\{
\begin{aligned}
&\frac{\partial \zeta}{\partial z} - p_1 \frac{\partial \xi_1}{\partial z} - \cdots - p_n \frac{\partial \xi_n}{\partial z} = \sigma \\
&\frac{\partial \zeta}{\partial x_i} - p_1 \frac{\partial \xi_1}{\partial x_i} - \cdots - p_n \frac{\partial \xi_n}{\partial x_i} - \pi_i = -\sigma p_i \\
&\frac{\partial \zeta}{\partial p_i} - p_1 \frac{\partial \xi_1}{\partial p_i} - \cdots - p_n \frac{\partial \xi_n}{\partial p_i} = 0
\end{aligned}
\right. \tag{3} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
welches wir offenbar so schreiben können:
\hypertarget{lie-tg-II-de-Kap-14-Eq-4}{}
\begin{gather}
\left\{
\begin{aligned}
&\frac{\partial}{\partial z}(\zeta - p_1 \xi_1 - \cdots - p_n \xi_n) = \sigma \\
&\frac{\partial}{\partial x_i}(\zeta - p_1 \xi_1 - \cdots - p_n \xi_n) + \sigma p_i = \pi_i \\
&\frac{\partial}{\partial p_i}(\zeta - p_1 \xi_1 - \cdots - p_n \xi_n) = -\xi_i
\end{aligned}
\right. \tag{4} \\
\range{i = 1 \cdots n}; \notag
\end{gather}
setzen wir daher:
\[
\zeta - p_1 \xi_1 - \cdots - p_n \xi_n = -W,
\]
so bekommen wir:
\Folio{252}{Kapitel 14}{lie-II-later}{\PrintNumber{252}{252}}
\hypertarget{lie-tg-II-de-Kap-14-Eq-5}{}
\begin{gather}
\left\{
\begin{gathered}
\xi_i = \frac{\partial W}{\partial p_i}, \quad \pi_i = -\frac{\partial W}{\partial x_i} - p_i \frac{\partial W}{\partial z} \\
\zeta = p_1 \frac{\partial W}{\partial p_1} + \cdots + p_n \frac{\partial W}{\partial p_n} - W, \quad \sigma = -\frac{\partial W}{\partial z}
\end{gathered}
\right. \tag{5} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
während die Function $W$ vollkommen willkürlich bleibt.

Dieses Ergebniss wollen wir in einem Satze aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{14}{1} \textit{Die allgemeinste infinitesimale Berührungstransformation in
den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ besitzt die Form:}
\hypertarget{lie-tg-II-de-Kap-14-Eq-6}{}
\begin{gather}
\left\{
\begin{aligned}
&\frac{\delta z}{\delta t} = p_1 \frac{\partial W}{\partial p_1} + \cdots + p_n \frac{\partial W}{\partial p_n} - W \\
&\frac{\delta x_i}{\delta t} = \frac{\partial W}{\partial p_i}, \quad \frac{\delta p_i}{\delta t} = -\frac{\partial W}{\partial x_i} - p_i \frac{\partial W}{\partial z}
\end{aligned}
\right. \tag{6} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
\textit{wo $W$ eine willkürliche Function von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bezeichnet.
Dass} \hyperlink{lie-tg-II-de-Kap-14-Eq-6}{(6)} \textit{eine infinitesimale Berührungstransformation ist und als solche
die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ invariant lässt,
zeigt sich darin, dass vermöge} \hyperlink{lie-tg-II-de-Kap-14-Eq-6}{(6)} \textit{die Identität:}
\hypertarget{lie-tg-II-de-Kap-14-Eq-7}{}
\begin{equation}
\frac{\delta}{\delta t}(dz - p_1 dx_1 - \cdots - p_n dx_n) \equiv -\frac{\partial W}{\partial z}(dz - p_1 dx_1 - \cdots - p_n dx_n). \tag{7}
\end{equation}
\textit{besteht.}

Die Function $W(z, x, p)$, durch welche die infinitesimale Berührungstransformation \hyperlink{lie-tg-II-de-Kap-14-Eq-6}{(6)} bestimmt ist, nennen wir die \textit{charakteristische Function} dieser Transformation.

Ist eine infinitesimale Berührungstransformation vorgelegt, etwa:
\[
\zeta \frac{\partial f}{\partial z} + \sum_1^n{}_i \xi_i \frac{\partial f}{\partial x_i} + \sum_1^n{}_i \pi_i \frac{\partial f}{\partial p_i},
\]
so kann man sofort ihre charakteristische Function $W$ angeben, sie
lautet nämlich:
\[
W = p_1 \xi_1 + \cdots + p_n \xi_n - \zeta.
\]

Ist umgekehrt irgend eine Function $W(z, x, p)$ gegeben, so bestimmen die Gleichungen \hyperlink{lie-tg-II-de-Kap-14-Eq-6}{(6)} die infinitesimale Berührungstransformation, welche $W$ zur charakteristischen Function hat; das Symbol
dieser infinitesimalen Transformation lautet:
\[
\left(\sum_1^n{}_i p_i \frac{\partial W}{\partial p_i} - W\right) \frac{\partial f}{\partial z} + \sum_1^n{}_i \frac{\partial W}{\partial p_i} \frac{\partial f}{\partial x_i} - \sum_1^n{}_i \left(\frac{\partial W}{\partial x_i} + p_i \frac{\partial W}{\partial z}\right) \frac{\partial f}{\partial p_i}
\]
oder bei Anwendung des Zeichens $[\;]$:
\hypertarget{lie-tg-II-de-Kap-14-Eq-6a}{}
\begin{equation}
[Wf] - W \frac{\partial f}{\partial z}. \tag{6a}
\end{equation}

\Folio{253}{Kapitel 14}{lie-II-later}{\PrintNumber{253}{253}}
Es leuchtet hier unmittelbar ein, dass zwei Functionen $W_1$ und $W_2$,
welche sich nur um einen constanten Faktor unterscheiden, zwei infinitesimale Berührungstransformationen liefern, welche äquivalent
sind, denn die Symbole:
\[
[W_1 f] - W_1 \frac{\partial f}{\partial z}, \quad [W_2 f] - W_2 \frac{\partial f}{\partial z}
\]
der letzteren unterscheiden sich nur um einen constanten Faktor.

Aus dem Gesagten geht hervor, dass die charakteristische Function
$W$ schon an und für sich die betreffende infinitesimale Berührungstransformation repräsentirt und in Folge dessen das Symbol \hyperlink{lie-tg-II-de-Kap-14-Eq-6a}{(6a)} vollständig ersetzt. Es ist demnach ganz berechtigt, wenn wir geradezu
von der \textit{infinitesimalen Berührungstransformation} $W(z, x, p)$ reden.

Auf Grund der vorstehenden Betrachtungen können wir dem
\mbox{\hyperlink{lie-tg-II-de-Kap-14-Satz-1}{Satze~1}} folgende Fassung geben:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{39} \gesperrt{\textit{Jede infinitesimale Berührungstransformation:}}
\[
\zeta \frac{\partial f}{\partial z} + \sum_1^n{}_i \left(\xi_i \frac{\partial f}{\partial x_i} + \pi_i \frac{\partial f}{\partial p_i}\right)
\]
\gesperrt{\textit{ist durch die Function:}}
\[
W = p_1 \xi_1 + \cdots + p_n \xi_n - \zeta,
\]
\gesperrt{\textit{ihre sogenannte charakteristische Function vollständig bestimmt. Andrerseits ist jede beliebige Function $W(z, x, p)$ die
charakteristische Function einer ganz bestimmten infinitesimalen Berührungstransformation, welche durch das Symbol:}}
\[
[Wf] - W \frac{\partial f}{\partial z}
\]
\gesperrt{\textit{dargestellt wird.}}\EDNote{fn74}{253}{*)}{Der Begriff \textit{infinitesimale Berührungstransformation} wurde eingeführt in der Abhandlung „Kurzes Resumé mehrerer neuer Theorien“ von \gesperrt{Sophus Lie}; Verhandlungen der Ges. d. W. zu Christiania, 3. Mai 1872; vgl. auch Math. Ann. Bd. VIII, Göttinger Nachrichten Decbr. 1874, Archiv for Mathematik Bd. 1, 1876 und Bd. 6, 1881, Abhandlungen der Kgl. Sächs. Ges. d. W. 1888.}

\gesperrt{Beispiel}. Setzen wir:
\[
W = \sqrt{1 + p_1^2 + p_2^2 + \cdots + p_n^2},
\]
so wird:
\begin{gather*}
\frac{\delta x_i}{\delta t} = \frac{p_i}{\sqrt{1 + p_1^2 + \cdots + p_n^2}}, \qquad \frac{\delta p_i}{\delta t} = 0 \\
\frac{\delta z}{\delta t} = -\frac{1}{\sqrt{1 + p_1^2 + \cdots + p_n^2}} \\
\range{i = 1 \cdots n},
\end{gather*}
\Folio{254}{Kapitel 14}{lie-II-later}{\PrintNumber{254}{254}}hieraus ergiebt sich die Gleichung:
\[
\sqrt{\left(\frac{\delta z}{\delta t}\right)^2 + \left(\frac{\delta x_1}{\delta t}\right)^2 + \cdots + \left(\frac{\delta x_n}{\delta t}\right)^2} = 1,
\]
welche, nebenbei bemerkt, aussagt, dass alle Elemente $z, x, p$ um
gleichlange infinitesimale Strecken $\delta t$ verschoben werden.

Wählen wir insbesondere $n = 2$, so erhalten wir im gewöhnlichen Raume eine infinitesimale Berührungstransformation, welche
jedes Flächenelement senkrecht zu seiner Ebene um die unendlich
kleine Strecke $\delta t$ verschiebt (eine infinitesimale Paralleltransformation).

Das Rechnen mit infinitesimalen Berührungstransformationen gestaltet sich wesentlich einfacher als das Rechnen mit endlichen Berührungstransformationen. Es beruht das in erster Linie darauf, dass
eine infinitesimale Berührungstransformation durch \textit{eine einzige Function}
$W$ der Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ vollständig bestimmt ist,
denn aus diesem Umstande folgt sogleich, dass \textit{jedes Rechnen mit infinitesimalen Berührungstransformationen auf ein Rechnen mit charakteristischen Functionen hinauskommt.}

Aus Abschnitt I wissen wir, dass es bei Untersuchungen über
Transformationsgruppen im Allgemeinen genügt, die infinitesimalen
Transformationen in Betracht zu ziehen. Hieraus ergiebt sich für die
Behandlung der Gruppen von Berührungstransformationen ein gewaltiger Vortheil.

Wir wenden uns jetzt zur näheren Untersuchung der infinitesimalen Berührungstransformationen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$.

Jede infinitesimale Berührungstransformation in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ erzeugt eine eingliedrige Gruppe, deren Transformationen
Berührungstransformationen sind, denn sie lassen nach Abschnitt I,
S.~530 sämmtlich die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
invariant. Lässt umgekehrt eine eingliedrige Gruppe in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
invariant, so besitzt ihre infinitesimale Transformation\EDNote{fn75}{254}{*)}{Im Texte werden überall nur solche eingliedrige Gruppen betrachtet, die von infinitesimalen Transformationen erzeugt sind. Es scheint unnöthig, den Entwickelungen des Textes dieselbe allgemeine Fassung zu geben, wie in Abschnitt I.} dieselbe Eigenschaft. Also:

\par\Needspace{4\baselineskip}
\Folio{255}{Kapitel 14}{lie-II-later}{\PrintNumber{255}{255}}
\LieSatz{lie-tg-II-de}{14}{2} \textit{Eine eingliedrige Gruppe in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ ist dann und nur dann eine Gruppe von Berührungstransformationen, wenn ihre infinitesimale Transformation eine Berührungstransformation ist.}

Ist $W$ die charakteristische Function einer infinitesimalen Berührungstransformation, so bezeichnen wir die von der letzteren erzeugte
eingliedrige Gruppe von Berührungstransformationen auch wohl als
\textit{die eingliedrige Gruppe} $W$.

Eine infinitesimale Berührungstransformation reducirt sich dann
und nur dann auf die identische Transformation, wenn ihr Symbol
identisch verschwindet, wenn also die Zuwachse:
\begin{gather*}
\delta z = \left(\sum_1^n{}_i p_i \frac{\partial W}{\partial p_i} - W\right) \delta t, \quad \delta x_i = \frac{\partial W}{\partial p_i} \delta t, \quad \delta p_i = -\left(\frac{\partial W}{\partial x_i} + p_i \frac{\partial W}{\partial z}\right) \delta t \\
\range{i = 1 \cdots n}
\end{gather*}
sämmtlich identisch null sind; hierfür ist, wie man aus der Gleichung:
\[
W = \sum_1^n{}_i p_i \frac{\delta x_i}{\delta t} - \frac{\delta z}{\delta t}
\]
ersieht, nothwendig und hinreichend, dass $W$ identisch verschwindet.

Sind:
\[
A_1 f = [W_1 f] - W_1 \frac{\partial f}{\partial z}, \quad A_2 f = [W_2 f] - W_2 \frac{\partial f}{\partial z}
\]
die Symbole zweier infinitesimaler Berührungstransformationen und
versteht man unter $c_1, c_2$ zwei beliebige Constanten, so ist auch:
\[
c_1 A_1 f + c_2 A_2 f = [c_1 W_1 + c_2 W_2, f] - (c_1 W_1 + c_2 W_2) \frac{\partial f}{\partial z}
\]
eine infinitesimale Berührungstransformation und zwar eine mit der
charakteristischen Function: $c_1 W_1 + c_2 W_2$.

Nun sind $r$ infinitesimale Transformationen: $A_1 f \cdots A_r f$ dann
und nur dann von einander unabhängig, wenn es unmöglich ist, $r$
solche nicht sämmtlich verschwindende Constanten $c_1 \cdots c_r$ anzugeben,
dass der Ausdruck: $c_1 A_1 f + \cdots + c_r A_r f$ identisch null wird. Folglich
bekommen wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{14}{3} \textit{Die $r$ infinitesimalen Berührungstransformationen:}
\[
W_1(z, x, p) \cdots W_r(z, x, p)
\]
\textit{sind dann und nur dann von einander unabhängig, wenn zwischen $W_1 \cdots W_r$
keine Identität von der Form: $c_1 W_1 + \cdots + c_r W_r \equiv 0$ besteht, in
welcher die Constanten $c_1 \cdots c_r$ nicht sämmtlich verschwinden.}

Soll eine \textit{Function} $\Phi(z, x, p)$ die infinitesimale \Folio{256}{Kapitel 14}{lie-II-later}{\PrintNumber{256}{256}}Berührungstransformation: $[W f] - W \frac{\partial f}{\partial z}$ gestatten, so ist (Abschnitt I, S. 96) nothwendig und hinreichend, dass der Ausdruck:
\[
[W \Phi] - W \frac{\partial \Phi}{\partial z}
\]
identisch verschwindet. Ist diese Bedingung erfüllt, so gestattet $\Phi(z, x, p)$ zugleich alle endlichen Transformationen der eingliedrigen Gruppe: $[W f] - W \frac{\partial f}{\partial z}$.

Soll andrerseits eine \textit{Gleichung}: $F(z, x, p) = 0$ die infinitesimale Berührungstransformation $W(z, x, p)$ und demnach auch alle von derselben erzeugten endlichen Berührungstransformationen gestatten, so ist (Abschnitt I, S. 112) nothwendig und hinreichend, dass der Ausdruck:
\[
[W F] - W \frac{\partial F}{\partial z}
\]
vermöge $F = 0$ verschwindet.

Eine Gleichung, welche die infinitesimale Berührungstransformation $W(z, x, p)$ gestattet, ist die Gleichung $W = 0$ selbst, denn der Ausdruck:
\[
[W W] - W \frac{\partial W}{\partial z}
\]
verschwindet offenbar vermöge $W = 0$. Umgekehrt können wir, wenn irgend eine Gleichung: $\Phi(z, x, p) = 0$ vorliegt, sofort eine infinitesimale Berührungstransformation angeben, bei welcher sie invariant bleibt, eine solche ist nämlich die Transformation: $\Phi(z, x, p)$.

Dass die Gleichung $W = 0$ gegenüber der infinitesimalen Berührungstransformation $W(z, x, p)$ eine gewisse ausgezeichnete Stellung einnimmt, geht noch deutlicher aus der folgenden einfachen Betrachtung hervor.

Die infinitesimale Berührungstransformation $W(z, x, p)$ verwandelt jedes Element $z, x, p$ in ein unendlich benachbartes: $z + \delta z,\allowbreak{} x + \delta x,\allowbreak{} p + \delta p$. Es liegt daher nahe zu fragen, ob oder wann dieses letztere mit dem Elemente $z, x, p$ vereinigt liegt. Die Beantwortung dieser Frage ist sehr leicht. Wir wissen, dass die vereinigte Lage dann und nur dann eintritt, wenn die Gleichung:
\[
\frac{\delta z}{\delta t} - p_1 \frac{\delta x_1}{\delta t} - \cdots - p_n \frac{\delta x_n}{\delta t} \equiv W(z, x, p) = 0
\Sic{2-K086}\]
erfüllt ist. Also sehen wir:

\textit{Die infinitesimale Berührungstransformation $W(z, x, p)$ führt das Element $z, x, p$ dann und nur dann in ein unendlich benachbartes, mit ihm vereinigt liegendes über, wenn es der Gleichung: $W(z, x, p) = 0$ genügt.}

Früher stiessen wir wiederholt auf solche infinitesimale Transformationen in $z, x, p$, welche die Form $[W f]$ besassen. Diese
\Folio{257}{Kapitel 14}{lie-II-later}{\PrintNumber{257}{257}}infinitesimalen Transformationen $[W f]$ sind \textit{keine} Berührungstransformationen, denn der Ausdruck:
\[
p_1 \frac{\delta x_1}{\delta t} + \cdots + p_n \frac{\delta x_n}{\delta t} - \frac{\delta z}{\delta t}
\]
verschwindet für sie identisch, was nur bei solchen infinitesimalen Berührungstransformationen eintritt, die sich auf die identische Transformation reduciren und das thun die $[W f]$ offenbar nicht. Dagegen steht die Transformation $[W f]$ allerdings zu einer gewissen infinitesimalen Berührungstransformation, nämlich zu
\[
[W f] - W \frac{\partial f}{\partial z}
\]
in naher Beziehung, denn sie ertheilt augenscheinlich jedem Werthsystem $z, x, p$, welches der Gleichung $W = 0$ genügt, genau dieselben Zuwachse wie diese. Mit Berücksichtigung von Abschnitt I, Kap. 7 und Kap. 14 können wir daher sagen:

\textit{Die infinitesimale Transformation:}
\[
[W f]
\]
\textit{und die infinitesimale Berührungstransformation:}
\[
[W f] - W \frac{\partial f}{\partial z}
\]
\textit{lassen beide die Gleichung $W = 0$ invariant und transformiren beide die Elemente $z, x, p$, welche dieser Gleichung genügen, in gleicher Weise. Von den beiden zugehörigen eingliedrigen Gruppen gilt dasselbe.}

Erfüllt ein $m$-gliedriges Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die Pfaffsche Gleichung: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, so giebt es (vgl. \mbox{\hyperlink{lie-tg-II-de-S-41}{S.~41}}) $m$ solche Functionen $\lambda_1 \allowbreak{}\cdots \lambda_m$ von den $z, x, p$, dass die Gleichung:
\hypertarget{lie-tg-II-de-Kap-14-Eq-A}{}
\begin{equation}\tag{A}
dz - p_1 dx_1 - \cdots - p_n dx_n = \lambda_1 \mathbin{.} d\Phi_1 + \cdots + \lambda_m \mathbin{.} d\Phi_m
\end{equation}
für jedes Werthsystem $z, x, p$, welches: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ befriedigt, in den Differentialen $dz,\allowbreak{} dx_1 \allowbreak{}\cdots dx_n,\allowbreak{} dp_1 \allowbreak{}\cdots dp_n$ identisch besteht. Machen wir daher in \hyperlink{lie-tg-II-de-Kap-14-Eq-A}{(A)} die Substitution:
\begin{gather*}
dx_i = \frac{\partial W}{\partial p_i} \delta t, \quad dp_i = -\left(\frac{\partial W}{\partial x_i} + p_i \frac{\partial W}{\partial z}\right) \delta t, \\
dz = \left(p_1 \frac{\partial W}{\partial p_1} + \cdots + p_n \frac{\partial W}{\partial p_n} - W\right) \delta t,
\end{gather*}
so erhalten wir eine Gleichung:
\[
- W = \lambda_1 \left([W \Phi_1] - W \frac{\partial \Phi_1}{\partial z}\right) + \cdots + \lambda_m \left([W \Phi_m] - W \frac{\partial \Phi_m}{\partial z}\right),
\]
\Folio{258}{Kapitel 14}{lie-II-later}{\PrintNumber{258}{258}}welche bei beliebiger Wahl der Function $W(z, x, p)$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ besteht. Setzen wir insbesondere voraus, dass das Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ die infinitesimale Berührungstransformation $W$ gestattet, so verschwinden die $m$ Ausdrücke:
\[
[W \Phi_\mu] - W \frac{\partial \Phi_\mu}{\partial z} \range{\mu = 1 \cdots m}
\]
sämmtlich vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ und wir bekommen den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{14}{4} \textit{Gestattet ein $m$-gliedriges Gleichungensystem:}
\[
\Phi_\mu(z, x_1 \cdots x_n, p_1 \cdots p_n) = 0 \range{\mu = 1 \cdots m},
\]
\textit{welches eine Elementmannigfaltigkeit des Raumes $z, x_1 \cdots x_n$ darstellt, die infinitesimale Berührungstransformation: $W(z, x, p)$, so befriedigen alle Elemente dieser Elementmannigfaltigkeit die Gleichung: $W = 0$.}

Andrerseits gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{14}{5} \textit{Ist ein $m$-gliedriges Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ so beschaffen, dass alle $[\Phi_i \Phi_\varkappa]$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ verschwinden, so gestattet dieses Gleichungensystem jede infinitesimale Berührungstransformation, deren charakteristische Function $W$ vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$ verschwindet.}

Unter den Voraussetzungen dieses Satzes verschwinden nämlich (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-4}{Kap.~4}}, \mbox{\hyperlink{lie-tg-II-de-Kap-4-Satz-6}{Satz~6}}, \mbox{\hyperlink{lie-tg-II-de-S-91}{S.~91}}) alle $[W \Phi_\mu]$ und demnach auch alle:
\[
[W \Phi_\mu] - W \frac{\partial \Phi_\mu}{\partial z}
\]
vermöge: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_m = 0$.

In dem \mbox{\hyperlink{lie-tg-II-de-Kap-14-Satz-4}{Satze~4}} ist nach der Natur der Sache $m \geqq n + 1$, in \mbox{\hyperlink{lie-tg-II-de-Kap-14-Satz-5}{Satz~5}} aber ist $m \leqq n + 1$. Beschränken wir uns daher auf den Fall: $m = n + 1$, so erhalten wir durch Verbindung beider Sätze den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{14}{6} \textit{Ein $(n + 1)$-gliedriges Gleichungensystem: $\Phi_1 = 0,\allowbreak{} \allowbreak{}\cdots \Phi_{n+1} = 0$ in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welches eine Element-$M_n$ des Raumes $z, x_1 \cdots x_n$ darstellt, gestattet die infinitesimale Berührungstransformation $W(z, x, p)$ dann und nur dann, wenn alle Elemente der Element-$M_n$ die Gleichung: $W = 0$ erfüllen.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{65}

Unter den infinitesimalen Berührungstransformationen $W(z, x, p)$ sind von besonderer Wichtigkeit diejenigen, welche nicht blos die \textit{Pfaff}sche \gesperrt{\textit{Gleichung}}: $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ invariant lassen, sondern auch den \textit{Pfaff}schen \gesperrt{\textit{Ausdruck}}: $dz - p_1 dx_1 - \cdots - p_n dx_n$ selbst.

\Folio{259}{Kapitel 14}{lie-II-later}{\PrintNumber{259}{259}}
Eine beliebige infinitesimale Berührungstransformation $W(z, x, p)$ befriedigt, wie wir wissen, die Gleichung:
\[
\frac{\delta}{\delta t}(dz - p_1 dx_1 - \cdots - p_n dx_n) = -\frac{\partial W}{\partial z}(dz - p_1 dx_1 - \cdots - p_n dx_n).
\]
Lässt dieselbe insbesondere auch noch den Pfaffschen Ausdruck: $dz - p_1 dx_1 - \cdots - p_n dx_n$ invariant, so genügt sie (vgl. Abschn. I, S. 531) der Bedingung:
\[
\frac{\delta}{\delta t}(dz - p_1 dx_1 - \cdots - p_n dx_n) = 0.
\]
Das aber tritt dann und nur dann ein, wenn $\frac{\partial W}{\partial z}$ identisch verschwindet, wenn also $W$ von $z$ frei ist. Damit haben wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{40} \gesperrt{\textit{Eine infinitesimale Berührungstransformation mit der charakteristischen Function $W(z, x, p)$ lässt den Pfaffschen Ausdruck: $dz - p_1 dx_1 - \cdots - p_n dx_n$ dann und nur dann invariant, wenn $W$ eine Function von den $x, p$ allein ist. Das allgemeine Symbol einer solchen infinitesimalen Berührungstransformation lautet:}}
\hypertarget{lie-tg-II-de-Kap-14-Eq-8}{}
\begin{equation}\tag{8}
(\varphi f) + \left(p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} - \varphi\right) \frac{\partial f}{\partial z},
\end{equation}
\gesperrt{\textit{wo $\varphi$ eine beliebige Function von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bezeichnet.}}

Lässt eine infinitesimale Berührungstransformation in den $z, x, p$ den Pfaffschen Ausdruck: $dz - p_1 dx_1 - \cdots - p_n dx_n$ invariant, so besitzen auch alle Transformationen der von ihr erzeugten eingliedrigen Gruppe diese Eigenschaft; die betreffenden Transformationen haben daher nach \mbox{\hyperlink{lie-tg-II-de-Kap-5}{Kap.~5}}, \mbox{\hyperlink{lie-tg-II-de-S-146}{S.~146}}, \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-19}{Satz~19}} die Gestalt:
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}.
\end{gather*}
Weiss man umgekehrt von einer eingliedrigen Gruppe von Berührungstransformationen, dass alle ihre Transformationen die eben geschriebene Form besitzen, so kann man daraus schliessen, dass dieselbe von einer infinitesimalen \textit{Berührungs}transformation von der Form \hyperlink{lie-tg-II-de-Kap-14-Eq-8}{(8)} erzeugt ist.

Bei einer infinitesimalen Berührungstransformation mit der charakteristischen Function: $\varphi(x, p)$ werden die Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ unter sich transformirt und zwar durch die \textit{verkürzte} infinitesimale Transformation $(\varphi f)$. Sehr oft ist es von Interesse, diese verkürzte Transformation für sich zu betrachten. Natürlich transformirt die von $(\varphi f)$ erzeugte eingliedrige Gruppe die Veränderlichen $x, p$ genau so wie die von:
\[
(\varphi f) + \left(p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} - \varphi\right) \frac{\partial f}{\partial z}
\]
erzeugte eingliedrige Gruppe von Berührungstransformationen.

\Folio{260}{Kapitel 14}{lie-II-later}{\PrintNumber{260}{260}}
Die verkürzte infinitesimale Transformation $(\varphi f)$ reducirt sich dann und auch nur dann auf die identische Transformation, wenn $\varphi$ eine Constante ist, während bei der infinitesimalen Berührungstransformation:
\[
(\varphi f) + \left(p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} - \varphi\right) \frac{\partial f}{\partial z}
\]
das entsprechende nur für $\varphi \equiv 0$ eintritt (vgl. \mbox{\hyperlink{lie-tg-II-de-S-255}{S.~255}}).

Sollen $r$ infinitesimale Berührungstransformationen mit den charakteristischen Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ von einander unabhängig sein, so ist nach \mbox{\hyperlink{lie-tg-II-de-Kap-14-Satz-3}{Satz~3}}, \mbox{\hyperlink{lie-tg-II-de-S-255}{S.~255}} nothwendig und hinreichend, dass zwischen $\varphi_1 \allowbreak{}\cdots \varphi_r$ keine Identität von der Form: $c_1 \varphi_1 + \cdots + c_r \varphi_r \equiv 0$ besteht. Dagegen gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{14}{7} \textit{Die verkürzten infinitesimalen Transformationen:}
\[
(\varphi_1 f) \cdots (\varphi_r f)
\]
\textit{in den Veränderlichen $x, p$ sind dann und nur dann von einander unabhängig, wenn $\varphi_1 \allowbreak{}\cdots \varphi_r$ keine Identität von der Form:}
\[
c_1 \varphi_1 + \cdots + c_r \varphi_r \equiv c = \mathrm{const.}
\]
\textit{befriedigen.}

Eine Function $v$ von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ gestattet die infinitesimale Berührungstransformation $\varphi(x, p)$ dann und nur dann, wenn der Ausdruck $(\varphi v)$ identisch verschwindet.

Diese einfache Bemerkung ist von Wichtigkeit, sie enthält unter Anderm eine begriffliche Deutung der Involutionsbeziehung zwischen zwei Functionen der $x, p$. Zum Beispiel liefert sie sofort für die Polargruppe, welche zu einer vorgelegten $m$-gliedrigen Functionengruppe gehört (vgl. \mbox{\hyperlink{lie-tg-II-de-Thm-20}{Theorem~20}}, \mbox{\hyperlink{lie-tg-II-de-S-184}{S.~184}}), die folgende Definition:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{41} \gesperrt{\textit{Ist: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_m(x,\allowbreak{} p)$ eine $m$-gliedrige Functionengruppe, so besteht die zugehörige Polargruppe aus denjenigen Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche bei allen infinitesimalen Berührungstransformationen invariant bleiben, deren charakteristische Functionen die Form $\psi(u_1 \cdots u_m)$ haben. Die Functionen der Polargruppe verhalten sich jeder eingliedrigen Gruppe $\psi$ gegenüber als Differentialinvarianten.}}\EDNote{fn76}{260}{*)}{Vgl. \gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania, Februar 1875.}

Da die ausgezeichneten Functionen der Functionengruppe: $u_1 \cdots u_m$ dadurch definirt sind, dass sie zugleich der Polargruppe angehören, so ergiebt sich noch:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{14}{8} \textit{Die ausgezeichneten Functionen einer Functionengruppe: $u_1 \cdots u_m$ sind diejenigen Functionen derselben, welche bei allen \Folio{261}{Kapitel 14}{lie-II-later}{\PrintNumber{261}{261}}infinitesimalen Berührungstransformationen invariant bleiben, deren charakteristische Functionen die Form $\psi(u_1 \cdots u_m)$ haben.}

Aus diesem Grunde werden wir die \textit{ausgezeichneten} Functionen einer Functionengruppe auch die \textit{invarianten Functionen} derselben nennen; man wird zugeben, dass die letztere Benennung bezeichnend ist, was von der ersteren nicht behauptet werden kann.

Die infinitesimalen Berührungstransformationen, welche wir in dem gegenwärtigen Paragraphen betrachtet haben, transformiren zwar die Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ unter sich; sie sind aber noch nicht die allgemeinsten infinitesimalen Berührungstransformationen von dieser Beschaffenheit.

Wenn eine infinitesimale Berührungstransformation die $x, p$ unter sich transformirt, so ertheilt sie den $x$ und den $p$ solche Zuwachse, welche nur von den $x$ und $p$ abhängen, das heisst, ihre charakteristische Function $W(z, x, p)$ ist so beschaffen, dass alle $2n$ Ausdrücke:
\[
\frac{\partial W}{\partial p_i}, \quad \frac{\partial W}{\partial x_i} + p_i \frac{\partial W}{\partial z} \range{i = 1 \cdots n}
\]
von $z$ frei sind. Setzen wir daher zur Abkürzung:
\[
\frac{\partial W}{\partial z} = \Omega,
\]
so ist:
\[
\frac{\partial \Omega}{\partial p_i} = 0, \quad \frac{\partial \Omega}{\partial x_i} + p_i \frac{\partial \Omega}{\partial z} = 0
\]
für jedes $i = 1 \cdots n$. Von diesen Gleichungen zeigt die erste, dass $\Omega$ von $p_1 \cdots p_n$ frei ist; die zweite zerlegt sich deswegen in:
\[
\frac{\partial \Omega}{\partial x_i} = 0, \quad \frac{\partial \Omega}{\partial z} = 0,
\]
woraus hervorgeht, dass $\Omega$ eine Constante ist. Aus:
\[
\frac{\partial W}{\partial z} = \Omega = A = \text{const.}
\]
ergiebt sich endlich:
\[
W = Az + w(x, p).
\]

\textit{Es leuchtet ein, dass auch umgekehrt jede infinitesimale Berührungstransformation mit einer charakteristischen Function von der Form: $Az + w(x, p)$ die Veränderlichen $x, p$ unter sich transformirt.}\EDNote{fn77}{261}{*)}{Archiv for Mathematik, Bd. 9, Christiania 1884.}

Die hiermit definirte Kategorie von infinitesimalen Berührungstransformationen ist nicht ohne Interesse, wenn auch hier von derselben wenig Gebrauch gemacht wird. Man beachte übrigens, dass
\Folio{262}{Kapitel 14}{lie-II-later}{\PrintNumber{262}{262}}eine infinitesimale Berührungstransformation mit der charakteristischen Function: $Az + w(x, p)$ sich aus den beiden linear ableiten lässt, welche $z$ und $w(x, p)$ zu charakteristischen Functionen haben. Die infinitesimale Berührungstransformation, deren charakteristische Function $z$ ist, besitzt die Form:
\[
[zf] - z \frac{\partial f}{\partial z} = - p_1 \frac{\partial f}{\partial p_1} - \cdots - p_n \frac{\partial f}{\partial p_n} - z \frac{\partial f}{\partial z}.
\]

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{66}

Es entspricht vollkommen dem Wege, welchen wir in \mbox{\hyperlink{lie-tg-II-de-Kap-5}{Kapitel~5}} eingeschlagen haben, wenn wir nunmehr dazu übergehen, alle \textit{infinitesimalen Transformationen} in $x_1 \cdots x_n$, $p_1 \cdots p_n$ zu bestimmen, \textit{welche den Pfaffschen Ausdruck: $p_1 dx_1 + \cdots + p_n dx_n$ invariant lassen.}

Jede infinitesimale Transformation:
\[
Xf = \sum_{1}^{n}{}_i \xi_i(x, p) \frac{\partial f}{\partial x_i} + \sum_{1}^{n}{}_i \pi_i(x, p) \frac{\partial f}{\partial p_i}
\]
in den Veränderlichen $x, p$ kann auch als eine infinitesimale Transformation in den Veränderlichen $z, x, p$ aufgefasst werden, als solche ertheilt sie eben dem $z$ den Zuwachs: $\delta z = 0$. Lässt nun $Xf$, als Transformation in den $x, p$ aufgefasst, den Pfaffschen Ausdruck: $p_1 dx_1 + \cdots + p_n dx_n$ invariant, so lässt es, als Transformation in den $z, x, p$ angesehen, augenscheinlich den Pfaffschen Ausdruck: $dz - p_1 dx_1 - \cdots - p_n dx_n$ invariant und ist unter allen Transformationen von dieser Beschaffenheit nur dadurch ausgezeichnet, dass der Zuwachs von $z$ verschwindet. Nach \mbox{\hyperlink{lie-tg-II-de-Thm-40}{Theorem~40}}, \mbox{\hyperlink{lie-tg-II-de-S-259}{S.~259}} hat daher $Xf$ die Form:
\[
(\varphi f) + \left(p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} - \varphi\right) \frac{\partial f}{\partial z},
\]
wo die Function $\varphi$ der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ keiner andern Beschränkung unterworfen ist, als dass der Faktor von $\frac{\partial f}{\partial z}$ gleich Null sein muss. Die Differentialgleichung:
\[
p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} = \varphi,
\]
welche sich auf diese Weise für $\varphi$ ergiebt, lässt erkennen, dass $\varphi$ in den $p$ homogen von erster Ordnung sonst aber ganz beliebig ist. Also:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{14}{9} \textit{Die allgemeinste infinitesimale Transformation in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche den Pfaffschen Ausdruck:}
\[
p_1 dx_1 + \cdots + p_n dx_n
\]
\textit{invariant lässt, besitzt die Form: $(hf)$, wo $h$ eine Function der \Folio{263}{Kapitel 14}{lie-II-later}{\PrintNumber{263}{263}}Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ bezeichnet, welche sonst ganz beliebig ist, nur muss sie in den $p$ homogen von erster Ordnung sein.}

Ist $h$ in den $p$ homogen von erster Ordnung, so besteht (vgl. Abschn. I, S. 530) die von $(hf)$ erzeugte eingliedrige Gruppe aus lauter Transformationen, welche den Pfaffschen Ausdruck: $p_1 dx_1 + \cdots + p_n dx_n$ invariant lassen, also aus lauter homogenen Berührungstransformationen in $x_1 \cdots x_n$, $p_1 \cdots p_n$. Umgekehrt ist jede eingliedrige Gruppe von homogenen Berührungstransformationen in den $x, p$ nothwendig von einer infinitesimalen Transformation $(hf)$ erzeugt, wo $h$ in den $p$ homogen von erster Ordnung ist.

Hierin liegt, dass wir nur folgerichtig verfahren, wenn wir jede infinitesimale Transformation $(hf)$, in welcher $h$ die besprochene Homogeneitätsbedingung erfüllt, als eine \textit{infinitesimale} \gesperrt{\textit{homogene}} \textit{Berührungstransformation} bezeichnen. Die Function $h$, durch welche die Transformation $(hf)$ bestimmt ist, nennen wir natürlich ihre \textit{charakteristische Function.}

Demnach können wir den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{42} \gesperrt{\textit{Die allgemeine Form einer infinitesimalen homogenen Berührungstransformation in $x_1 \cdots x_n$, $p_1 \cdots p_n$ ist $(hf)$, wo $h$, die zugehörige charakteristische Function, in den $p$ homogen von erster Ordnung, sonst aber eine ganz beliebige Function von $x_1 \cdots x_n$, $p_1 \cdots p_n$ ist. Jede infinitesimale homogene Berührungstransformation erzeugt eine eingliedrige Gruppe von homogenen Berührungstransformationen, andrerseits ist jede eingliedrige Gruppe von homogenen Berührungstransformationen von einer infinitesimalen homogenen Berührungstransformation erzeugt.}}\EDNote{fn78}{263}{*)}{Lie, Mathematische Annalen Bd. VIII, Göttinger Nachr. December 1874, Archiv for Mathematik Bd. 1, Christiania 1876.}

Ist eine infinitesimale homogene Berührungstransformation vorgelegt, etwa:
\[
\sum_{1}^{n}{}^{i} \xi_i(x, p) \frac{\partial f}{\partial x_i} + \sum_{1}^{n}{}^{i} \pi_i(x, p) \frac{\partial f}{\partial p_i},
\]
so kann man die zugehörige charakteristische Function $h$ sofort angeben. Man hat ja:
\[
h = p_1 \frac{\partial h}{\partial p_1} + \cdots + p_n \frac{\partial h}{\partial p_n},
\]
nun aber ist offenbar:
\[
\xi_i(x, p) = \frac{\partial h}{\partial p_i} \range{i = 1 \cdots n},
\]
also kommt:
\[
h = p_1 \xi_1 + \cdots + p_n \xi_n.
\]

\Folio{264}{Kapitel 14}{lie-II-later}{\PrintNumber{264}{264}}
Eine infinitesimale homogene Berührungstransformation $(hf)$ reducirt sich dann und nur dann auf die identische Transformation, wenn die Zuwachse von $x_1 \cdots x_n$, $p_1 \cdots p_n$ alle verschwinden. In diesem Falle sind sämmtliche Ableitungen von $h$ gleich Null, aus:
\[
h = p_1 \frac{\partial h}{\partial p_1} + \cdots + p_n \frac{\partial h}{\partial p_n}
\]
ergiebt sich daher, dass $h$ selbst verschwindet.

Soll andererseits die infinitesimale homogene Berührungstransformation $(hf)$ alle Elemente:
\[
x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}
\]
in Ruhe lassen, so ist nothwendig und hinreichend, dass die Ausdrücke:
\[
\frac{\delta x_1}{\delta t} \cdots \frac{\delta x_n}{\delta t}, \quad \frac{\delta}{\delta t}\left(\frac{p_1}{p_n}\right) \cdots \frac{\delta}{\delta t}\left(\frac{p_{n-1}}{p_n}\right)
\]
alle verschwinden. Aus $\frac{\delta x_i}{\delta t} = \frac{\partial h}{\partial p_i} = 0$ ergiebt sich aber wie vorhin $h = 0$, also ist unsere Forderung dann und nur dann erfüllt, wenn sich $(hf)$ auf die identische Transformation reducirt.

Man sieht sogar noch mehr: Lässt eine infinitesimale homogene Berührungstransformation von jedem Elemente $x_1 \cdots x_n$, $p_1 \cdots p_n$ den zugehörigen Punkt $x_1 \cdots x_n$ in Ruhe, so reducirt sie sich auf die identische Transformation und $h$ ist gleich Null. Das ist übrigens von vornherein klar, da $(hf)$ unter der gemachten Voraussetzung jeden Punkt $x_1 \cdots x_n$ in seiner Eigenschaft als Elementmannigfaltigkeit stehen lässt (\mbox{\hyperlink{lie-tg-II-de-S-170}{S.~170}}, \mbox{\hyperlink{lie-tg-II-de-Kap-6-Satz-8}{Satz~8}}).

Sind $(h_1 f)$ und $(h_2 f)$ zwei infinitesimale homogene Berührungstransformationen mit den charakteristischen Functionen $h_1$ und $h_2$, so ist auch:
\[
c_1 (h_1 f) + c_2 (h_2 f) = (c_1 h_1 + c_2 h_2, f)
\]
eine infinitesimale homogene Berührungstransformation; die zugehörige charakteristische Function lautet: $c_1 h_1 + c_2 h_2$.

Hieraus folgt mit Berücksichtigung des oben Gesagten der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{14}{10} \textit{Die $r$ infinitesimalen homogenen Berührungstransformationen}
\[
(h_1 f) \cdots (h_r f)
\]
\textit{sind dann und nur dann von einander unabhängig, wenn zwischen ihren charakteristischen Functionen $h_1 \cdots h_r$ keine Identität von der Form:}
\[
c_1 h_1 + \cdots + c_r h_r \equiv 0
\]
\textit{besteht, in welcher die Constanten $c_1 \cdots c_r$ nicht sämmtlich verschwinden.}

Ist $h_1 \cdots h_r$ eine homogene Functionengruppe, so lassen sich \textit{die}
\Folio{265}{Kapitel 15}{lie-II-later}{\PrintNumber{265}{265}}\textit{Functionen nullter Ordnung der zugehörigen Polargruppen\Sic{2-R4.1} offenbar auch definiren als die Functionen von $x_1 \cdots x_n$, $\frac{p_1}{p_n} \allowbreak{}\cdots \frac{p_{n-1}}{p_n}$, welche gegenüber den infinitesimalen Transformationen $(h_1 f) \cdots (h_r f)$ invariant bleiben. Es sind daher die Functionen nullter Ordnung der Polargruppe wirkliche Differentialinvarianten gegenüber allen eingliedrigen Transformationsgruppen $(h_{\varkappa} f)$.}

Unter den infinitesimalen homogenen Berührungstransformationen $(Hf)$ sind diejenigen besonders wichtig, deren charakteristische Function $H$ in den $p$ linear ist und also die Form:
\[
H = \xi_1(x_1 \cdots x_n) \mathbin{.} p_1 + \cdots + \xi_n(x_1 \cdots x_n) \mathbin{.} p_n
\]
besitzt. In diesem Falle hängen die Incremente:
\[
\delta x_{\varkappa} = \frac{\partial H}{\partial p_{\varkappa}} \delta t = \xi_{\varkappa}(x_1 \cdots x_n) \mathbin{.} \delta t
\]
nur von $x_1 \cdots x_n$ ab. Es ist daher die entsprechende infinitesimale Berührungstransformation eine \textit{infinitesimale Punkttransformation}, präciser gesagt: die infinitesimale homogene Berührungstransformation:
\[
\left(\sum{}^{i} \xi_i p_i, f\right) = \sum{}^{i} \xi_i \frac{\partial f}{\partial x_i} - \sum{}^{j} \left(\sum{}^{i} \frac{\partial \xi_i}{\partial x_j} p_i\right) \frac{\partial f}{\partial p_j}
\]
ist durch \textit{Erweiterung} (Abschn. I, S. 550 f.) aus der infinitesimalen Punkttransformation $\sum{}^{i} \xi_i \frac{\partial f}{\partial x_i}$ entstanden.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{15}{Rechnungen mit infinitesimalen Berührungstransformationen.}{Kapitel 15. Rechnungen mit infinitesimalen Berührungstransformationen.}

Im vorigen Kapitel haben wir mehrere Kategorien von infinitesimalen Berührungstransformationen betrachtet und ihre allgemeine Form bestimmt. Allein das genügt noch nicht, um mit infinitesimalen Berührungstransformationen wirklich erfolgreich rechnen zu können. Dazu ist noch zweierlei erforderlich: Erstens muss man wissen, was dabei herauskommt, wenn man zwei infinitesimale Berührungstransformationen durch die Klammeroperation mit einander combinirt und zweitens muss bekannt sein, wie sich eine infinitesimale Berührungstransformation verhält, wenn man in dieselbe vermittelst einer endlichen Berührungstransformation neue Veränderliche einführt.

Diese beiden Punkte sollen in dem gegenwärtigen Kapitel für die drei verschiedenen Kategorien von infinitesimalen \Folio{266}{Kapitel 15}{lie-II-later}{\PrintNumber{266}{266}}Berührungstransformationen erledigt werden. Wir schlagen aber dabei gerade den entgegengesetzten Weg ein wie im vorigen Kapitel; wir beginnen mit den \textit{homogenen} infinitesimalen Berührungstransformationen, weil sie den \textit{einfachsten} analytischen Ausdruck haben und ausserdem für die Anwendungen am wichtigsten sind; die allgemeinen infinitesimalen Berührungstransformationen zwischen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ betrachten wir erst zuletzt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{67}

Sind:
\[
(H_1 f) = A_1 f, \quad (H_2 f) = A_2 f
\]
zwei infinitesimale homogene Berührungstransformationen, so erhält man durch Klammeroperation die infinitesimale Transformation:
\[
A_1 A_2 f - A_2 A_1 f = \bigl(H_1 (H_2 f)\bigr) - \bigl(H_2 (H_1 f)\bigr),
\]
welche sich nach \mbox{\hyperlink{lie-tg-II-de-S-173}{S.~173}} folgendermassen schreiben lässt:
\[
A_1 A_2 f - A_2 A_1 f = \bigl((H_1 H_2) f\bigr).
\]

Hier ist $(H_1 H_2)$ ebenso wie $H_1$ und $H_2$ in den $p$ homogen von der ersten Ordnung, also ist $A_1 A_2 f - A_2 A_1 f$ wieder eine infinitesimale homogene Berührungstransformation. Das war allerdings vorauszusehen, da (vgl. Abschn. I, Theorem 93, S. 531) zwei infinitesimale Transformationen $A_1 f$, $A_2 f$, welche den Pfaffschen Ausdruck:
\[
p_1 dx_1 + \cdots + p_n dx_n
\]
invariant lassen, durch Combination eine infinitesimale Transformation $A_1 A_2 f - A_2 A_1 f$ von derselben Beschaffenheit liefern. Jetzt aber ergiebt sich überdies, dass $(H_1 H_2)$ die charakteristische Function der neuen infinitesimalen homogenen Berührungstransformation ist.

Jedenfalls haben wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{43} \gesperrt{\textit{Zwei infinitesimale homogene Berührungstransformationen: $(H_1 f)$ und $(H_2 f)$, deren charakteristische Functionen bezüglich $H_1$ und $H_2$ sind, ergeben durch Klammeroperation eine infinitesimale homogene Berührungstransformation mit der charakteristischen Function: $(H_1 H_2)$.}}\EDNote{fn79}{266}{*)}{Lie, Göttinger Nachrichten, December 1874; Archiv for Mathematik, Bd. 1, Christiania 1876.}

Sollen die beiden infinitesimalen Berührungstransformationen $A_1 f$ und $A_2 f$ vertauschbar sein, soll also der Ausdruck:
\[
A_1 A_2 f - A_2 A_1 f = \bigl((H_1 H_2) f\bigr)
\]
identisch verschwinden, so ist nach \mbox{\hyperlink{lie-tg-II-de-S-264}{S.~264}} nothwendig und hinreichend, dass $(H_1 H_2) \equiv 0$ ist, also:

\par\Needspace{4\baselineskip}
\Folio{267}{Kapitel 15}{lie-II-later}{\PrintNumber{267}{267}}
\LieSatz{lie-tg-II-de}{15}{1} \textit{Zwei infinitesimale homogene Berührungstransformationen mit den charakteristischen Functionen $H_1$ und $H_2$ sind dann und nur dann vertauschbar, wenn der Ausdruck $(H_1 H_2)$ identisch verschwindet.}

Führt man in die infinitesimale homogene Berührungstransformation $(Hf)_{xp}$ vermittelst einer homogenen Berührungstransformation:
\[
x_i' = X_i(x_1 \cdots x_n, p_1 \cdots p_n), \quad p_i' = P_i(x_1 \cdots x_n, p_1 \cdots p_n) \range{i = 1 \cdots n}
\]
die neuen Veränderlichen $x', p'$ ein, so erhält man nach \mbox{\hyperlink{lie-tg-II-de-S-131}{S.~131}}:
\[
(Hf)_{xp} = (Hf)_{x'p'}
\]
und zwar wird $H$ als Function der $x', p'$ in den $p'$ homogen von der ersten Ordnung. Dieses Ergebniss können wir in Worten so ausdrücken:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{2} \textit{Führt man in eine infinitesimale homogene Berührungstransformation mit der charakteristischen Function $H(x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n)$ vermittelst einer homogenen Berührungstransformation:}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{die neuen Veränderlichen $x', p'$ ein, so erhält man eine infinitesimale homogene Berührungstransformation, deren charakteristische Function aus $H(x, p)$ durch Einführung der $x', p'$ entsteht.}

Sind $m \leqq n$ unabhängige Functionen:
\[
H_1(x_1 \cdots x_n, p_1 \cdots p_n) \cdots H_m(x_1 \cdots x_n, p_1 \cdots p_n),
\]
vorgelegt, welche paarweise in den Beziehungen $(H_i H_{\varkappa}) \equiv 0$ stehen und welche in den $p$ homogen von erster Ordnung sind, so kann man (vgl. \mbox{\hyperlink{lie-tg-II-de-S-225}{S.~225}} f.) durch eine homogene Berührungstransformation solche neue Veränderliche $x', p'$ einführen, dass wird:
\[
H_1(x, p) = p_1', \cdots H_m(x, p) = p_m'.
\]
Die infinitesimalen homogenen Berührungstransformationen:
\[
(H_1 f) \cdots (H_m f),
\]
welche unter den gemachten Voraussetzungen mit einander vertauschbar sind, erhalten dann in den neuen Veränderlichen $x', p'$ die Gestalt:
\[
(H_{\mu} f)_{xp} = (p_{\mu}' f)_{x'p'} = \frac{\partial f}{\partial x_{\mu}'} \range{\mu = 1 \cdots m}.
\]

Demnach gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{3} \textit{Sind die infinitesimalen homogenen Berührungstransformationen:}
\[
(H_1 f) \cdots (H_m f)
\]
\textit{in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ paarweise vertauschbar und}
\Folio{268}{Kapitel 15}{lie-II-later}{\PrintNumber{268}{268}}\textit{sind ihre charakteristischen Functionen $H_1 \cdots H_m$ von einander unabhängig, so kann man stets durch eine homogene Berührungstransformation solche neue Veränderliche $x', p'$ einführen, dass $(H_1 f) \cdots (H_m f)$ in die infinitesimalen Translationen:}
\[
\frac{\partial f}{\partial x_1'}, \cdots \frac{\partial f}{\partial x_m'}
\]
\textit{übergehen; es leuchtet ein, dass $m \leqq n$ sein muss.}\EDNote{fn80}{268}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, 1872.}

Ist insbesondere $m = 2$, so sind die charakteristischen Functionen $H_1, H_2$ immer unabhängig von einander, sobald $(H_1 f)$ und $(H_2 f)$ zwei unabhängige infinitesimale Berührungstransformationen darstellen. Also:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{4} \textit{Sind zwei unabhängige infinitesimale homogene Berührungstransformationen, etwa $(H_1 f)$ und $(H_2 f)$ vertauschbar, so kann man stets durch eine homogene Berührungstransformation solche neue Veränderliche $x', p'$ einführen, dass $(H_1 f)$ und $(H_2 f)$ in die infinitesimalen Translationen: $\frac{\partial f}{\partial x_1'}$ und $\frac{\partial f}{\partial x_2'}$ übergehen.\EDMark{fn80}{*)}}

\gesperrt{Beispiel}. Wendet man auf die Gleichung:
\[
x_1 x_1' + \cdots + x_n x_n' + 1 = 0
\]
die in \mbox{\hyperlink{lie-tg-II-de-Thm-15}{Theorem~15}}, \mbox{\hyperlink{lie-tg-II-de-S-150}{S.~150}} gegebene Methode an, so erhält man die Berührungstransformation:
\begin{align*}
x_i' &= -\frac{p_i}{\sum{}^{\varkappa} x_\varkappa p_\varkappa}, & p_i' &= x_i \sum_{1}^{n}{}^{\varkappa} x_\varkappa p_\varkappa \\
x_i &= -\frac{p_i'}{\sum{}^{\varkappa} x_\varkappa' p_\varkappa'}, & p_i &= x_i' \sum_{1}^{n}{}^{\varkappa} x_\varkappa' p_\varkappa',
\end{align*}
welche für $n = 3$ in die \textit{Poncelet}sche Transformation durch reciproke Polaren übergeht.

Führt man nun vermittelst dieser Berührungstransformation neue Veränderliche $x', p'$ in die infinitesimalen projectiven Transformationen:
\[
p_i, \quad x_i p_\varkappa, \quad x_i \sum x_\varkappa p_\varkappa
\]
ein, so wird:
\begin{align*}
& p_i = x_i' \sum_{1}^{n}{}^{\varkappa} x_\varkappa' p_\varkappa', \\
& x_i p_\varkappa = - x_\varkappa' p_i', \\
& x_i \sum_{1}^{n}{}^{\varkappa} x_\varkappa p_\varkappa = p_i'.
\end{align*}
\Folio{269}{Kapitel 15}{lie-II-later}{\PrintNumber{269}{269}}Unsere Berührungstransformation führt also jede infinitesimale projective Transformation in eine ebensolche über; insbesondere führt sie jede lineare homogene Transformation: $\sum c_{i\varkappa} x_i p_\varkappa$ in eine ebensolche Transformation über.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{68}

Wir denken uns jetzt in den Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ zwei beliebige infinitesimale Berührungstransformationen von der besonderen Form:
\begin{align*}
Af &= (\varphi f) + \left(p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} - \varphi\right) \frac{\partial f}{\partial z} \\
Bf &= (\psi f) + \left(p_1 \frac{\partial \psi}{\partial p_1} + \cdots + p_n \frac{\partial \psi}{\partial p_n} - \psi\right) \frac{\partial f}{\partial z}
\end{align*}
vorgelegt, wo $\varphi$ und $\psi$ Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bezeichnen; wir wollen die Form der infinitesimalen Transformation: $ABf - BAf$ bestimmen.

Da $Af$ und $Bf$ beide den Pfaffschen Ausdruck:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n
\]
invariant lassen, so muss auch $ABf - BAf$ dies thun; es muss also die Form haben:
\hypertarget{lie-tg-II-de-Kap-15-Eq-1}{}
\begin{equation}
ABf - BAf = (wf) + \left(p_1 \frac{\partial w}{\partial p_1} + \cdots + p_n \frac{\partial w}{\partial p_n} - w\right) \frac{\partial f}{\partial z}, \tag{1}
\end{equation}
wo $w$ ebenso wie $\varphi$ und $\psi$ nur von den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ abhängt.

Zur Auffindung von $w$ können wir die Jacobische Identität benutzen. Durch direkte Ausrechnung bekommen wir nämlich:
\begin{gather*}
ABf - BAf = \bigl(\varphi(\psi f)\bigr) - \bigl(\psi(\varphi f)\bigr) + \\
+ \left\{\left(\varphi, \sum_{1}^{n}{}^{i} p_i \frac{\partial \psi}{\partial p_i} - \psi\right) - \left(\psi, \sum_{1}^{n}{}^{i} p_i \frac{\partial \varphi}{\partial p_i} - \varphi\right)\right\} \frac{\partial f}{\partial z}
\end{gather*}
oder, wenn wir die genannte Identität berücksichtigen und im Faktor von $\frac{\partial f}{\partial z}$ die sich weghebenden Glieder fortlassen:
\begin{gather*}
ABf - BAf = \\
\bigl((\varphi\psi) f\bigr) + \left\{\sum_{1}^{n}{}^{i} p_i \left(\varphi \frac{\partial \psi}{\partial p_i}\right) + \sum_{1}^{n}{}^{i} p_i \left(\frac{\partial \varphi}{\partial p_i} \psi\right) - (\varphi\psi)\right\} \frac{\partial f}{\partial z},
\end{gather*}
was sich auch so schreiben lässt:
\[
ABf - BAf = \bigl((\varphi\psi) f\bigr) + \left\{\sum_{1}^{n}{}^{i} p_i \frac{\partial (\varphi\psi)}{\partial p_i} - (\varphi\psi)\right\} \frac{\partial f}{\partial z}.
\]
Demnach ist $w$ einfach gleich $(\varphi\psi)$.

\Folio{270}{Kapitel 15}{lie-II-later}{\PrintNumber{270}{270}}
In Worten:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{5} \textit{Sind $Af$ und $Bf$ zwei infinitesimale Berührungstransformationen von der besonderen Form:}
\begin{align*}
Af &= (\varphi f) + \left(\sum_{1}^{n}{}^{i} p_i \frac{\partial \varphi}{\partial p_i} - \varphi\right) \frac{\partial f}{\partial z} \\
Bf &= (\psi f) + \left(\sum_{1}^{n}{}^{i} p_i \frac{\partial \psi}{\partial p_i} - \psi\right) \frac{\partial f}{\partial z},
\end{align*}
\textit{mit den beiden charakteristischen Functionen $\varphi(x, p)$ und $\psi(x, p)$, so ist: $ABf - BAf$ stets eine infinitesimale Berührungstransformation von derselben Beschaffenheit und zwar hat die zugehörige charakteristische Function die Gestalt: $(\varphi\psi)$.}

\begin{kleindruck}
Die vorstehenden Entwickelungen zeigen, dass der Begriff „infinitesimale Berührungstransformation“ mit Nothwendigkeit auf die Jacobische Identität führt. Die Gleichung \hyperlink{lie-tg-II-de-Kap-15-Eq-1}{(1)} des Textes lässt sich nämlich folgendermassen schreiben:
\begin{gather*}
\bigl(\varphi(\psi f)\bigr) - \bigl(\psi(\varphi f)\bigr) + \tau \frac{\partial f}{\partial z} = \\
(wf) + \left(p_1 \frac{\partial w}{\partial p_1} + \cdots + p_n \frac{\partial w}{\partial p_n} - w\right) \frac{\partial f}{\partial z};
\end{gather*}
betrachtet man hierin $f$ als eine beliebige Function $\chi$ von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ allein, so erkennt man, dass eine Gleichung von der Form:
\[
\bigl(\varphi(\psi\chi)\bigr) - \bigl(\psi(\varphi\chi)\bigr) = (w\chi)
\]
identisch besteht, in welcher $w$ nur von $\varphi$ und $\psi$ abhängt. Beide Seiten dieser Gleichung sind linear und homogen in den Differentialquotienten von $\chi$; setzt man die entsprechenden Coefficienten einander gleich, so bekommt man Ausdrücke für die Differentialquotienten von $w$ und kann sodann $w$ selbst bestimmen. Es ergiebt sich: $w = (\varphi\psi) + \mathrm{const.}$, womit die Identität:
\[
\bigl(\varphi(\psi\chi)\bigr) - \bigl(\psi(\varphi\chi)\bigr) \equiv \bigl((\varphi\psi)\chi\bigr)
\]
wiedergefunden ist.
\end{kleindruck}

Aus \mbox{\hyperlink{lie-tg-II-de-Kap-15-Satz-5}{Satz~5}} ergiebt sich mit Benutzung von \mbox{\hyperlink{lie-tg-II-de-S-255}{S.~255}}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{6} \textit{Zwei infinitesimale Berührungstransformationen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, deren charakteristische Functionen $\varphi$ und $\psi$ blos von den $x, p$ abhängen, sind dann und nur dann vertauschbar, wenn der Ausdruck $(\varphi\psi)$ identisch verschwindet.}

Dagegen gilt für die verkürzten infinitesimalen Transformationen von der Form $(\varphi f)$ der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{7} \textit{Die beiden infinitesimalen Transformationen: $(\varphi f)$ und $(\psi f)$, in welchen $\varphi$ und $\psi$ Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bedeuten, sind dann und nur dann mit einander vertauschbar, wenn der Ausdruck $(\varphi\psi)$ sich auf eine Constante reducirt.}

\Folio{271}{Kapitel 15}{lie-II-later}{\PrintNumber{271}{271}}
In der That, sollen die beiden infinitesimalen Transformationen:
\[
A_1 f = (\varphi_1 f), \quad A_2 f = (\varphi_2 f)
\]
in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ vertauschbar sein, so ist nothwendig und hinreichend, dass der Ausdruck:
\[
A_1 A_2 f - A_2 A_1 f = \bigl((\varphi_1 \varphi_2) f\bigr)
\]
identisch verschwindet, das aber tritt nach \mbox{\hyperlink{lie-tg-II-de-S-260}{S.~260}} dann und nur dann ein, wenn $(\varphi_1 \varphi_2)$ gleich einer Constanten ist.

Führt man in eine infinitesimale Berührungstransformation:
\begin{align*}
Bf &= (\varphi f) + \left(\sum_{1}^{n}{}^{\nu} p_\nu \frac{\partial \varphi}{\partial p_\nu} - \varphi\right) \frac{\partial f}{\partial z} \\
&= [\varphi f]_{zxp} - \varphi \frac{\partial f}{\partial z}
\end{align*}
vermöge einer Berührungstransformation von der besonderen Gestalt:
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
die neuen Veränderlichen $z',\allowbreak{} x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n'$ ein, so bekommt man zunächst (vgl. \mbox{\hyperlink{lie-tg-II-de-S-123}{S.~123}}, \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-5}{Satz~5}}):
\[
[\varphi f]_{zxp} = [\varphi f]_{z'x'p'}, \quad \frac{\partial f}{\partial z} = \frac{\partial f}{\partial z'} \cdot \frac{\partial z'}{\partial z} = \frac{\partial f}{\partial z'},
\]
also wird:
\[
[\varphi f]_{zxp} - \varphi \frac{\partial f}{\partial z} = [\varphi f]_{z'x'p'} - \varphi \frac{\partial f}{\partial z'},
\]
man erhält also in den neuen Veränderlichen eine infinitesimale Berührungstransformation, deren charakteristische Function nur von den $x', p'$ abhängt und aus $\varphi$ dadurch entsteht, dass man an Stelle der $x, p$ die $x', p'$ einführt. Es gilt also der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{8} \textit{Werden in die infinitesimale Berührungstransformation:}
\[
\bigl(\varphi(x, p), f\bigr)_{xp} + \left(\sum_{1}^{n}{}^{\nu} p_\nu \frac{\partial \varphi}{\partial p_\nu} - \varphi\right) \frac{\partial f}{\partial z}
\]
\textit{vermöge einer Berührungstransformation von der Gestalt:}
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{die neuen Veränderlichen $z',\allowbreak{} x_1' \allowbreak{}\cdots x_n',\allowbreak{} p_1' \allowbreak{}\cdots p_n'$ eingeführt, so ergiebt sich eine infinitesimale Berührungstransformation:}
\[
\bigl(\psi(x', p'), f\bigr)_{x'p'} + \left(\sum_{1}^{n}{}^{\nu} p_\nu' \frac{\partial \psi}{\partial p_\nu'} - \psi\right) \frac{\partial f}{\partial z'},
\]
\Folio{272}{Kapitel 15}{lie-II-later}{\PrintNumber{272}{272}}\textit{deren charakteristische Function $\psi(x', p')$ aus $\varphi(x, p)$ durch Einführung der neuen Veränderlichen entsteht.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{69}

Die Theorie der allgemeinsten endlichen Berührungstransformationen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ deckt sich, wie wir wissen, mit der Theorie der endlichen \textit{homogenen} Berührungstransformationen in $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$; denn nach \mbox{\hyperlink{lie-tg-II-de-S-139}{S.~139}} f. erhalten wir aus der allgemeinsten homogenen Berührungstransformation in $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ die allgemeinste Berührungstransformation in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, wenn wir berechnen, in welcher Weise jene allgemeinste homogene Berührungstransformation die Veränderlichen:
\hypertarget{lie-tg-II-de-Kap-15-Eq-2}{}
\begin{equation}
z = y_{n+1}, \quad x_i = y_i, \quad p_i = -\frac{q_i}{q_{n+1}} \range{i = 1 \cdots n} \tag{2}
\end{equation}
unter einander transformirt.

Es lässt sich voraussehen, dass auch die allgemeinste infinitesimale homogene Berührungstransformation in $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$ die Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ in derselben Weise transformirt, wie die allgemeinste infinitesimale Berührungstransformation in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$. Das werden wir zunächst durch Rechnung bestätigen und sodann aus den Sätzen des \mbox{\hyperlink{lie-tg-II-de-Par-67}{§~67}} über infinitesimale homogene Berührungstransformationen die entsprechenden Sätze über die allgemeinen infinitesimalen Berührungstransformationen in $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ ableiten.

Es sei $H$ eine beliebige Function von $y_1 \allowbreak{}\cdots y_{n+1},\allowbreak{} q_1 \allowbreak{}\cdots q_{n+1}$, welche in den $q$ von erster Ordnung ist, so dass also $(Hf)_{yq}$ eine infinitesimale homogene Berührungstransformation in den $y, q$ darstellt. Wollen wir die Zuwachse finden, welche die Veränderlichen:
\begin{equation}
z = y_{n+1}, \quad x_i = y_i, \quad p_i = -\frac{q_i}{q_{n+1}} \range{i = 1 \cdots n} \tag{2}
\end{equation}
bei der infinitesimalen Transformation $(Hf)_{yq}$ erhalten, so brauchen wir nur den Zuwachs zu berechnen, welchen eine ganz beliebige Function $F$ von:
\[
y_{n+1}, \quad y_1 \cdots y_n, \quad \frac{-q_1}{q_{n+1}}, \cdots \frac{-q_n}{q_{n+1}}
\]
bei $(Hf)_{yq}$ erhält; es wird sich ergeben, dass dieser Zuwachs: $(HF)_{yq}$ nur von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ abhängt.

Wir können setzen:
\[
H = - q_{n+1} \mathbin{.} W\left(y_{n+1}, y_1 \cdots y_n, \frac{-q_1}{q_{n+1}}, \cdots \frac{-q_n}{q_{n+1}}\right),
\]
\Folio{273}{Kapitel 15}{lie-II-later}{\PrintNumber{273}{273}}wo $W$ eine beliebige Function seiner Argumente bezeichnet; dann wird:
\[
(HF)_{yq} = - q_{n+1} \mathbin{.} (WF)_{yq} - W \mathbin{.} (q_{n+1} F)_{yq}.
\]
Hier ist in Folge der Relationen \hyperlink{lie-tg-II-de-Kap-15-Eq-2}{(2)} zunächst:
\[
(q_{n+1} F)_{yq} = \frac{\partial F}{\partial z}
\]
und andrerseits (vgl. \mbox{\hyperlink{lie-tg-II-de-S-143}{S.~143}} f.):
\hypertarget{lie-tg-II-de-Kap-15-Eq-3}{}
\begin{equation}
- q_{n+1} (WF)_{yq} = [WF]_{zxp}, \tag{3}
\end{equation}
folglich ergiebt sich die Gleichung:
\hypertarget{lie-tg-II-de-Kap-15-Eq-4}{}
\begin{equation}
(HF)_{yq} = [WF]_{zxp} - W \frac{\partial F}{\partial z}, \tag{4}
\end{equation}
\textit{die identisch besteht, wenn $F$ eine beliebige Function der Grössen \hyperlink{lie-tg-II-de-Kap-15-Eq-2}{(2)} ist.} In \hyperlink{lie-tg-II-de-Kap-15-Eq-4}{(4)} aber stellt der Ausdruck rechter Hand wirklich die allgemeinste infinitesimale Berührungstransformation in den $z, x, p$ dar, denn $W$ ist ja eine beliebige Function der $z, x, p$.

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{9} \textit{Sind $H$ und $F$ beliebige Functionen von $y_1 \cdots y_{n+1}$, $q_1 \cdots q_{n+1}$, nur $H$ homogen von erster Ordnung in den $q$ und $F$ homogen von nullter Ordnung, setzt man ferner:}
\[
H = - q_{n+1} \mathbin{.} W\!\left(y_{n+1}, y_1 \cdots y_n, \frac{-q_1}{q_{n+1}}, \cdots \frac{-q_n}{q_{n+1}}\right)
\]
\textit{und definirt man endlich die Grössen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ durch die Gleichungen:}
\begin{gather*}
z = y_{n+1}, \quad x_1 = y_1, \cdots x_n = y_n \\
p_1 = \frac{-q_1}{q_{n+1}}, \cdots p_n = \frac{-q_n}{q_{n+1}},
\end{gather*}
\textit{so besteht die Relation:}
\[
(HF)_{yq} = [WF]_{zxp} - W \frac{\partial F}{\partial z}
\]
\textit{identisch.}

Dieser Satz lässt sich auch folgendermassen aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{10} \textit{Die allgemeinste infinitesimale homogene Berührungstransformation in den Veränderlichen: $y_1 \cdots y_{n+1}$, $q_1 \cdots q_{n+1}$ transformirt die Veränderlichen:}
\begin{gather*}
z = y_{n+1}, \quad x_i = y_i, \quad p_i = \frac{-q_i}{q_{n+1}} \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{genau so wie die allgemeinste infinitesimale Berührungstransformation in $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ und zwar transformirt die infinitesimale homogene Berührungstransformation $(Hf)_{yq}$ die $z, x, p$ durch die infinitesimale Berührungstransformation:}
\Folio{274}{Kapitel 15}{lie-II-later}{\PrintNumber{274}{274}}\[
[WF]_{zxp} - W \frac{\partial F}{\partial z},
\]
\textit{wo die charakteristische Function $W(z, x, p)$ mit der charakteristischen Function $H(y, q)$ durch die Gleichung:}
\[
W(z, x, p) = \frac{-H(y, q)}{q_{n+1}}
\]
\textit{verknüpft ist.}

Sind:
\[
[W_1 F]_{zxp} - W_1 \frac{\partial F}{\partial z} = B_1 F, \quad [W_2 F]_{zxp} - W_2 \frac{\partial F}{\partial z} = B_2 F
\]
zwei infinitesimale Berührungstransformationen in $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$, so lässt auch: $B_1 B_2 F - B_2 B_1 F$ die Pfaffsche Gleichung:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
invariant und ist daher eine infinitesimale Berührungstransformation, kurz, es besteht eine Gleichung von der Form:
\[
B_1 B_2 F - B_2 B_1 F = [VF]_{zxp} - V \frac{\partial F}{\partial z}.
\]

Wir wollen die charakteristische Function $V$, welche nur von $W_1$ und $W_2$ abhängen kann, wirklich berechnen.

Setzen wir:
\[
- q_{n+1} W_1(z, x, p) = H_1(y, q), \quad - q_{n+1} W_2(z, x, p) = H_2(y, q)
\]
und ferner:
\[
(H_1 f)_{yq} = A_1 f, \quad (H_2 f)_{yq} = A_2 f,
\]
und verstehen wir unter $F$ eine beliebige Function der $z, x, p$, so ist nach \mbox{\hyperlink{lie-tg-II-de-Kap-15-Satz-9}{Satz~9}}, \mbox{\hyperlink{lie-tg-II-de-S-273}{S.~273}} identisch:
\hypertarget{lie-tg-II-de-Kap-15-Eq-5}{}
\begin{equation}
\left\{
\begin{aligned}
A_1 F &= (H_1 F)_{yq} = [W_1 F]_{zxp} - W_1 \frac{\partial F}{\partial z} = B_1 F \\
A_2 F &= (H_2 F)_{yq} = [W_2 F]_{zxp} - W_2 \frac{\partial F}{\partial z} = B_2 F,
\end{aligned}
\right. \tag{5}
\end{equation}
also folgt:
\[
A_1 A_2 F - A_2 A_1 F = B_1 B_2 F - B_2 B_1 F,
\]
oder (vgl. \mbox{\hyperlink{lie-tg-II-de-S-173}{S.~173}}):
\[
((H_1 H_2) F)_{yq} = B_1 B_2 F - B_2 B_1 F.
\]
Nun ist $(H_1 H_2)_{yq}$ homogen von erster Ordnung in den $q$, also können wir setzen:
\[
\frac{(H_1 H_2)_{yq}}{q_{n+1}} = - \mathfrak{W}(z, x_1 \cdots x_n, p_1 \cdots p_n)
\]
und bekommen nach \mbox{\hyperlink{lie-tg-II-de-Kap-15-Satz-9}{Satz~9}}, \mbox{\hyperlink{lie-tg-II-de-S-273}{S.~273}}
\begin{align*}
((H_1 H_2) F)_{yq} &= [\mathfrak{W} F]_{zxp} - \mathfrak{W} \frac{\partial F}{\partial z} \\
&= B_1 B_2 F - B_2 B_1 F,
\end{align*}
\Folio{275}{Kapitel 15}{lie-II-later}{\PrintNumber{275}{275}}das heisst die oben definirte charakteristische Function $V$ ist gleich $\mathfrak{W}$.

Um $\mathfrak{W}$ direkt durch $W_1$ und $W_2$ auszudrücken, beachten wir, dass:
\begin{align*}
(H_1 H_2)_{yq} &= (H_1, - q_{n+1} W_2)_{yq} \\
&= - q_{n+1} (H_1 W_2)_{yq} + \frac{\partial H_1}{\partial y_{n+1}} W_2
\end{align*}
ist. Aus dem \mbox{\hyperlink{lie-tg-II-de-Kap-15-Satz-9}{Satze~9}} ergiebt sich wiederum:
\[
(H_1 W_2)_{yq} = [W_1 W_2]_{zxp} - W_1 \frac{\partial W_2}{\partial z},
\]
folglich wird:
\begin{align*}
\frac{(H_1 H_2)_{yq}}{q_{n+1}} &= - [W_1 W_2]_{zxp} + W_1 \frac{\partial W_2}{\partial z} + \frac{1}{q_{n+1}} \cdot \frac{\partial H_1}{\partial y_{n+1}} \cdot W_2 \\
&= - [W_1 W_2]_{zxp} + W_1 \frac{\partial W_2}{\partial z} - W_2 \frac{\partial W_1}{\partial z}
\end{align*}
und:
\[
\mathfrak{W} = [W_1 W_2]_{zxp} - \left(W_1 \frac{\partial W_2}{\partial z} - W_2 \frac{\partial W_1}{\partial z}\right).
\]

In Worten ausgedrückt lautet dieses Ergebniss:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{44} \gesperrt{\textit{Sind:}}
\[
B_\varkappa F = [W_\varkappa F]_{zxp} - W_\varkappa \frac{\partial F}{\partial z} \range{\varkappa = 1, 2}
\]
\gesperrt{\textit{zwei infinitesimale Berührungstransformationen in den Veränderlichen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$, mit den beiden charakteristischen Functionen: $W_1(z, x, p)$ und $W_2(z, x, p)$, so ist auch: $B_1 B_2 F - B_2 B_1 F$ eine infinitesimale Berührungstransformation und zwar eine mit der charakteristischen Function:}}
\[
\mathfrak{W}(z, x, p) = [W_1 W_2]_{zxp} - \left(W_1 \frac{\partial W_2}{\partial z} - W_2 \frac{\partial W_1}{\partial z}\right),
\]
\gesperrt{\textit{so dass $B_1 B_2 F - B_2 B_1 F$ die Form besitzt:}}
\[
B_1 B_2 F - B_2 B_1 F = [\mathfrak{W} F]_{zxp} - \mathfrak{W} \frac{\partial F}{\partial z}.\text{\EDMark{fn81}{*)}}
\]\PrintNote{fn81}{275\,*)}{Lie, Abhandlungen des\Sic{2-R4.3} Kgl. Sächs. Ges. d. W. Bd. XIV, Nr. 12.}

Untersuchen wir jetzt, wie sich eine infinitesimale Berührungstransformation:
\[
[WF]_{z, x, p} - W \frac{\partial F}{\partial z}
\]
verhält, wenn in ihr an Stelle der $z, x, p$ vermöge einer Berührungstransformation:
\Folio{276}{Kapitel 15}{lie-II-later}{\PrintNumber{276}{276}}
\hypertarget{lie-tg-II-de-Kap-15-Eq-5a}{}
\begin{gather}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \tag{5a} \\
\range{i = 1 \cdots n} \notag
\end{gather}
die neuen Veränderlichen $z'$, $x'$, $p'$ eingeführt werden.

Nach \mbox{\hyperlink{lie-tg-II-de-Kap-5}{Kap.~5}}, \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-5}{Satz~5}}, \mbox{\hyperlink{lie-tg-II-de-S-123}{S.~123}} ist:
\[
[WF]_{z, x, p} = \varrho \cdot [WF]_{z', x', p'},
\]
wo $\varrho$ aus der Identität:
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = \varrho (dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
zu entnehmen ist. Ferner wird:
\[
\frac{\partial F}{\partial z} = \frac{\partial F}{\partial z'} \cdot \frac{\partial z'}{\partial z} + \sum_1^n{}^i \frac{\partial F}{\partial x_i'} \cdot \frac{\partial x_i'}{\partial z} + \sum_1^n{}^i \frac{\partial F}{\partial p_i'} \cdot \frac{\partial p_i'}{\partial z},
\]
es ist aber (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-5}{Kap.~5}}, \mbox{\hyperlink{lie-tg-II-de-Kap-5-Satz-18}{Satz~18}}, \mbox{\hyperlink{lie-tg-II-de-S-145}{S.~145}}):
\hypertarget{lie-tg-II-de-Kap-15-Eq-6}{}
\begin{gather}
\left\{
\begin{aligned}
\frac{\partial z'}{\partial z} &= \varrho - \frac{1}{\varrho} [\varrho Z]_{z, x, p} = \varrho - [\varrho z']_{z', x', p'} \\
\frac{\partial x_i'}{\partial z} &= - \frac{1}{\varrho} [\varrho X_i]_{z, x, p} = - [\varrho x_i']_{z', x', p'} \\
\frac{\partial p_i'}{\partial z} &= - \frac{1}{\varrho} [\varrho P_i]_{z, x, p} = - [\varrho p_i']_{z', x', p'}
\end{aligned}
\right. \tag{6} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
also bekommen wir:
\begin{gather*}
\frac{\partial F}{\partial z} = \frac{\partial F}{\partial z'} \left\{ \varrho - [\varrho z']_{z', x', p'} \right\} - \sum_1^n{}^i \frac{\partial F}{\partial x_i'} [\varrho x_i']_{z', x', p'} - \\
- \sum_1^n{}^i \frac{\partial F}{\partial p_i'} [\varrho p_i']_{z', x', p'}
\end{gather*}
oder:
\[
\frac{\partial F}{\partial z} = \varrho \frac{\partial F}{\partial z'} - [\varrho F]_{z', x', p'}.
\]
Nunmehr ergiebt sich:
\[
[WF]_{z, x, p} - W \frac{\partial F}{\partial z} = \varrho \cdot [WF]_{z', x', p'} + W [\varrho F]_{z', x', p'} - \varrho W \cdot \frac{\partial F}{\partial z'},
\]
was folgendermassen geschrieben werden kann:
\[
[WF]_{z, x, p} - W \frac{\partial F}{\partial z} = [\varrho W, F]_{z', x', p'} - \varrho W \cdot \frac{\partial F}{\partial z'}.
\]
Also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{45} \gesperrt{\textit{Führt man in eine infinitesimale Berührungstransformation:}}
\[
[WF]_{z, x, p} - W \cdot \frac{\partial F}{\partial z}
\]
\gesperrt{\textit{mit der charakteristischen Function $W(z, x, p)$ neue Veränderliche $z$, $x'$, $p'$\Sic{2-K088} ein vermöge einer Berührungstransformation:}}
\Folio{277}{Kapitel 15}{lie-II-later}{\PrintNumber{277}{277}}
\begin{gather}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \tag{5a} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
\gesperrt{\textit{so erhält man in den $z'$, $x'$, $p'$ stets wieder eine infinitesimale Berührungstransformation:}}
\[
[\mathfrak{W} F]_{z', x', p'} - \mathfrak{W} \frac{\partial F}{\partial z'}.
\]
\gesperrt{\textit{Die charakteristische Function: $\mathfrak{W}(z',\allowbreak{} x',\allowbreak{} p')$ dieser letzteren hat die Gestalt:}}
\[
\mathfrak{W}(z', x', p') = \varrho(z, x, p) \mathbin{.} W(z, x, p),
\]
\gesperrt{\textit{wo $\varrho(z, x, p)$ durch die Identität:}}
\[
dZ - \sum_1^n{}^i P_i dX_i \equiv \varrho \left( dz - \sum_1^n{}^i p_i dx_i \right)
\]
\gesperrt{\textit{definirt ist.}}\EDNote{fn82}{277}{*)}{Lie, Abhandlungen der Kgl. Sächsischen Ges. d. W. Bd. XIV, Nr. 12.}

Der eben bewiesene Satz soll jetzt noch auf andere Weise abgeleitet werden.

Es sei:
\[
[WF]_{z, x, p} - W \frac{\partial F}{\partial z}
\]
irgend eine infinitesimale Berührungstransformation in den Veränderlichen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ und:
\hypertarget{lie-tg-II-de-Kap-15-Eq-7}{}
\begin{gather}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \tag{7} \\
\range{i = 1 \cdots n} \notag
\end{gather}
sei irgend eine endliche Berührungstransformation.

Setzen wir:
\hypertarget{lie-tg-II-de-Kap-15-Eq-8}{}
\begin{equation}
z = y_{n+1}, \quad x_i = y_i, \quad p_i = \frac{-q_i}{q_{n+1}} \range{i = 1 \cdots n} \tag{8}
\end{equation}
und ausserdem:
\[
- q_{n+1} \cdot W\!\left(y_{n+1}, y_1 \cdots y_n, \frac{-q_1}{q_{n+1}} \cdots \frac{-q_n}{q_{n+1}}\right) = H(y, q),
\]
so wird nach \mbox{\hyperlink{lie-tg-II-de-Kap-15-Satz-10}{Satz~10}}, \mbox{\hyperlink{lie-tg-II-de-S-273}{S.~273}}:
\hypertarget{lie-tg-II-de-Kap-15-Eq-9}{}
\begin{equation}
[WF]_{z, x, p} - W \frac{\partial F}{\partial z} = (HF)_{yq}, \tag{9}
\end{equation}
wo der Ausdruck rechter Hand die $y, q$ natürlich nur in den Verbindungen \hyperlink{lie-tg-II-de-Kap-15-Eq-8}{(8)} enthält. Nun transformirt die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-15-Eq-7}{(7)} die Grössen \hyperlink{lie-tg-II-de-Kap-15-Eq-8}{(8)} genau so, wie eine gewisse, nach \mbox{\hyperlink{lie-tg-II-de-S-141}{S.~141}} leicht angebbare homogene Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-15-Eq-7p}{}
\begin{equation}
y_\nu' = Y_\nu(y, q), \quad q_\nu' = Q_\nu(y, q) \range{\nu = 1 \cdots n+1} \tag{7$'$}
\end{equation}
in den Veränderlichen $y_1 \cdots y_{n+1}$, $q_1 \cdots q_{n+1}$. Wünschen wir daher zu wissen, wie sich die linke Seite von \hyperlink{lie-tg-II-de-Kap-15-Eq-9}{(9)} bei Ausführung der \Folio{278}{Kapitel 15}{lie-II-later}{\PrintNumber{278}{278}}Berührungstransformation \hyperlink{lie-tg-II-de-Kap-15-Eq-7}{(7)} verhält, so brauchen wir blos in die rechte Seite von \hyperlink{lie-tg-II-de-Kap-15-Eq-9}{(9)} vermöge der homogenen Berührungstransformation \hyperlink{lie-tg-II-de-Kap-15-Eq-7p}{$(7')$} die neuen Veränderlichen $y', q'$ einzuführen und dann zu berücksichtigen, dass die $y', q'$ mit den $z', x', p'$ durch die Relationen:
\hypertarget{lie-tg-II-de-Kap-15-Eq-8p}{}
\begin{equation}
z' = y'_{n+1}, \; x'_i = y'_i, \; p'_i = \frac{- q'_i}{q'_{n+1}} \qquad \range{i = 1 \cdots n} \tag{8$'$}
\end{equation}
verknüpft sind.

Bei Ausführung der homogenen Berührungstransformation \hyperlink{lie-tg-II-de-Kap-15-Eq-7p}{$(7')$} erhält der Ausdruck: $(HF)_{yq}$ nach \mbox{\hyperlink{lie-tg-II-de-S-131}{S.~131}} die Gestalt:
\[
(HF)_{yq} = (HF)_{y'q'}.
\]
Nun wird $H$ als Function der $y', q'$ betrachtet in den $q'$ homogen von erster Ordnung und $F$ homogen von nullter Ordnung, setzen wir daher:
\[
H = - q'_{n+1} \cdot \mathfrak{W}\left(y'_{n+1}, \; y'_1 \cdots y'_n, \; \frac{- q'_1}{q'_{n+1}} \cdots \frac{- q'_n}{q'_{n+1}}\right),
\]
so ergiebt sich mit Benutzung des \mbox{\hyperlink{lie-tg-II-de-Kap-15-Satz-10}{Satzes~10}}, \mbox{\hyperlink{lie-tg-II-de-S-273}{S.~273}}:
\[
(HF)_{y'q'} = [\mathfrak{W} F]_{z', x', p'} - \mathfrak{W} \frac{\partial F}{\partial z'},
\]
also nimmt die linke Seite von \hyperlink{lie-tg-II-de-Kap-15-Eq-9}{(9)} bei Ausführung der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-15-Eq-7}{(7)} die Form:
\[
[W F]_{z, x, p} - W \frac{\partial F}{\partial z} = [\mathfrak{W} F]_{z', x', p'} - \mathfrak{W} \frac{\partial F}{\partial z'}
\]
an. Zwischen $\mathfrak{W}$ und $W$ besteht die Gleichung:
\[
\mathfrak{W}(z', x', p') = \frac{q_{n+1}}{q'_{n+1}} W(z, x, p),
\]
wo der Ausdruck $\frac{q_{n+1}}{q'_{n+1}}$ augenscheinlich eine Function von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ allein ist und zwar ist er nach \mbox{\hyperlink{lie-tg-II-de-S-140}{S.~140}} f. gleich derjenigen Function $\varrho(z, x, p)$, welche durch die Identität:
\[
dZ - \sum_1^n{}^i P_i dX_i \equiv \varrho(z, x, p) \cdot \left(dz - \sum_1^n{}^i p_i dx_i\right)
\]
definirt ist. Folglich haben wir:
\[
\mathfrak{W}(z', x', p') = \varrho(z, x, p) \cdot W(z, x, p),
\]
damit aber ist der versprochene neue Beweis des \mbox{\hyperlink{lie-tg-II-de-Thm-45}{Theorems~45}}, \mbox{\hyperlink{lie-tg-II-de-S-276}{S.~276}} geliefert.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{70}

Die Wichtigkeit der Jacobischen Identität rechtfertigt es, wenn wir hier einer begrifflichen Deutung dieser Identität Platz gewähren. Allerdings finden die Entwickelungen dieses Paragraphen im Folgenden keine Verwerthung.

\Folio{279}{Kapitel 15}{lie-II-later}{\PrintNumber{279}{279}}
Die infinitesimale Transformation $(\varphi f)_{xp}$ in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ erzeugt eine eingliedrige Gruppe, deren endliche Transformationen folgendermassen lauten:
\hypertarget{lie-tg-II-de-Kap-15-Eq-10}{}
\begin{gather}
\left\{
\begin{aligned}
x'_i &= x_i + \frac{\varepsilon}{1} (\varphi x_i)_{xp} + \frac{\varepsilon^2}{1 \mathbin{.} 2} \bigl(\varphi(\varphi x_i)\bigr)_{xp} + \cdots \\
p'_i &= p_i + \frac{\varepsilon}{1} (\varphi p_i)_{xp} + \frac{\varepsilon^2}{1 \mathbin{.} 2} \bigl(\varphi(\varphi p_i)\bigr)_{xp} + \cdots
\end{aligned}
\right. \tag{10} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
wo $\varepsilon$ den Parameter der eingliedrigen Gruppe bezeichnet.

Verstehen wir nun unter $u'$ und $v'$ beliebige Functionen von $x'_1 \allowbreak{}\cdots x'_n,\allowbreak{} p'_1 \allowbreak{}\cdots p'_n$, so besteht nach \mbox{\hyperlink{lie-tg-II-de-S-131}{S.~131}} vermöge der Transformationsgleichungen \hyperlink{lie-tg-II-de-Kap-15-Eq-10}{(10)} die Relation:
\hypertarget{lie-tg-II-de-Kap-15-Eq-11}{}
\begin{equation}
(u'v')_{x'p'} = (u'v')_{xp} \tag{11}
\end{equation}
identisch. Drücken wir daher in der vorstehenden Gleichung auf beiden Seiten die $x', p'$ vermöge \hyperlink{lie-tg-II-de-Kap-15-Eq-10}{(10)} durch die $x, p$ aus, so entsteht eine Identität, welchen Werth der Parameter $\varepsilon$ auch haben mag.

Ist $\Omega$ eine beliebige Function von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ und $\Omega'$ dieselbe Function von $x'_1 \allowbreak{}\cdots x'_n,\allowbreak{} p'_1 \allowbreak{}\cdots p'_n$, so besteht nach Abschn. I, S. 52 vermöge \hyperlink{lie-tg-II-de-Kap-15-Eq-10}{(10)} die Gleichung:
\[
\Omega' = \Omega + \frac{\varepsilon}{1} (\varphi \Omega)_{xp} + \frac{\varepsilon^2}{1 \mathbin{.} 2} \bigl(\varphi(\varphi \Omega)\bigr)_{xp} + \cdots,
\]
oder wie wir unter Anwendung einer leicht verständlichen Abkürzung schreiben können:
\[
\Omega' = \Omega + \frac{\varepsilon}{1} (\varphi \Omega)^1_{xp} + \frac{\varepsilon^2}{1 \mathbin{.} 2} (\varphi \Omega)^2_{xp} + \cdots + \frac{\varepsilon^m}{m!} (\varphi \Omega)^m_{xp} + \cdots
\]

Aus dieser Formel ergiebt sich einerseits:
\[
(u'v')_{x'p'} = (uv)_{xp} + \frac{\varepsilon}{1} \bigl(\varphi(uv)\bigr)^1_{xp} + \cdots + \frac{\varepsilon^m}{m!} \bigl(\varphi(uv)\bigr)^m_{xp} + \cdots
\]
Andererseits aber wird:
\begin{align*}
(u'v')_{xp} &= \left(u + \frac{\varepsilon}{1} (\varphi u)^1_{xp} + \cdots, \; v + \frac{\varepsilon}{1} (\varphi v)^1_{xp} + \cdots\right)_{xp} \\
&= (uv)_{xp} + \frac{\varepsilon}{1} \bigl\{\bigl(u(\varphi v)^1\bigr) + \bigl((\varphi u)^1 v\bigr)\bigr\} + \cdots
\end{align*}
Hier hat der Coefficient von $\frac{\varepsilon^m}{m!}$ die einfache Form:
\begin{gather*}
\bigl((\varphi u)^m v\bigr) + \frac{m}{1} \bigl((\varphi u)^{m-1} (\varphi v)^1\bigr) + \\
+ \frac{m(m - 1)}{1 \mathbin{.} 2} \bigl((\varphi u)^{m-2} (\varphi v)^2\bigr) + \cdots + \bigl(u(\varphi v)^m\bigr),
\end{gather*}
mit den bekannten Binomialcoefficienten; sind nämlich $\varkappa$ und $l$
\Folio{280}{Kapitel 15}{lie-II-later}{\PrintNumber{280}{280}}bestimmte positive ganze Zahlen, so kommt in der Reihenentwickelung von $(u'v')_{xp}$ nur ein einziges Glied von der Form:
\[
\varepsilon^{\varkappa + l} \bigl((\varphi u)^\varkappa (\varphi v)^l\bigr)
\]
vor und dieses Glied ist offenbar mit dem Zahlenfaktor:
\begin{align*}
\frac{1}{\varkappa!} \cdot \frac{1}{l!} &= \frac{1}{(\varkappa + l)!} \cdot \frac{(\varkappa + l)(\varkappa + l - 1) \cdots (\varkappa + l - \varkappa + 1)}{\varkappa!} \\
&= \frac{1}{(\varkappa + l)!} \cdot \frac{(\varkappa + l)(\varkappa + l - 1) \cdots (\varkappa + l - l + 1)}{l!}
\end{align*}
behaftet.

Setzen wir die gefundenen Ausdrücke für $(u'v')_{x'p'}$ und $(u'v')_{xp}$ in die Gleichung \hyperlink{lie-tg-II-de-Kap-15-Eq-11}{(11)} ein, so müssen wir eine Identität erhalten, welchen Werth auch das $\varepsilon$ haben mag, wir erkennen somit, dass zwischen den drei beliebigen Functionen $\varphi, u, v$ der Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die folgenden unendlich vielen Identitäten bestehen:
\begin{gather*}
\bigl(\varphi(uv)\bigr)^m \equiv \bigl((\varphi u)^m v\bigr) + \frac{m}{1} \bigl((\varphi u)^{m-1} (\varphi v)^1\bigr) + \\
+ \frac{m(m - 1)}{1 \mathbin{.} 2} \bigl((\varphi u)^{m-2} (\varphi v)^2\bigr) + \cdots + \bigl(u(\varphi v)^m\bigr) \\
\range{m = 1, 2, 3 \cdots}.
\end{gather*}

Die erste dieser Identitäten ist die uns schon bekannte Jacobische Identität:
\[
\bigl(\varphi(uv)\bigr) \equiv \bigl((\varphi u)v\bigr) + \bigl(u(\varphi v)\bigr),
\]
die übrigen sind, wie man sich leicht überzeugen kann, sämmtlich Folgen der Jacobischen Identität.

Die Jacobische Identität ist demnach eine unmittelbare Consequenz der Thatsache, dass der Klammerausdruck $(uv)_{xp}$ sich gegenüber jeder Transformation:
\[
x'_i = X_i(x, p), \qquad p'_i = P_i(x, p) \qquad \range{i = 1 \cdots n}
\]
invariant verhält, bei welcher die Functionen $X$ und $P$ in kanonischen Beziehungen stehen.

Wählt man die oben vorkommende Grösse $\varepsilon$ unendlich klein, gleich $\delta t$, so dass die Transformation \hyperlink{lie-tg-II-de-Kap-15-Eq-10}{(10)} mit der infinitesimalen Transformation $(\varphi f)_{xp}$ zusammenfällt, und vernachlässigt man in den obigen Rechnungen alle Potenzen zweiter und höherer Ordnung von $\delta t$, so kann man das gefundene Ergebniss auch folgendermassen ausdrücken:

\textit{Die Jacobische Identität, welche zwischen drei beliebigen Functionen $u, v, \varphi$ der Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ besteht, sagt aus, dass der Klammerausdruck $(uv)_{xp}$ sich gegenüber jeder infinitesimalen Transformation von der Form: $(\varphi f)_{xp}$ invariant verhält.}

\Folio{281}{Kapitel 15}{lie-II-later}{\PrintNumber{281}{281}}
Damit ist eine begriffliche Deutung der Jacobischen Identität gewonnen.\EDNote{fn83}{281}{*)}{Vgl. Lie, Theorie der Transformationsgruppen, Math. Ann. Bd. XVI.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{71}

Wir betrachten hier einige Verallgemeinerungen des Poissonschen Satzes (s. \mbox{\hyperlink{lie-tg-II-de-S-173}{S.~173}}). Dieselben finden übrigens in diesem Abschnitte keine Anwendung.

Man kann fragen: Wann gestattet die lineare partielle Differentialgleichung erster Ordnung:
\[
Af = (uf) = 0
\]
in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die infinitesimale Transformation: $(vf) = Bf$?

Die Antwort ist leicht zu geben. Nothwendige und hinreichende Bedingung ist (Abschnitt I, S. 140) das Bestehen einer Relation von der Form:
\[
ABf - BAf = \lambda(x, p) \cdot Af,
\]
es muss also sein:
\[
\bigl(u(vf)\bigr) - \bigl(v(uf)\bigr) \equiv \bigl((uv)f\bigr) = \lambda \cdot (uf).
\]
Diese Bedingungsgleichung zerlegt sich in:
\begin{gather*}
\frac{\partial(uv)}{\partial x_i} = \lambda \frac{\partial u}{\partial x_i}, \qquad \frac{\partial(uv)}{\partial p_i} = \lambda \frac{\partial u}{\partial p_i} \\
\range{i = 1 \cdots n},
\end{gather*}
es muss also $\lambda$ und demzufolge auch $(uv)$ eine Function von $u$ allein sein.

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{11} \textit{Die lineare partielle Differentialgleichung $(uf) = 0$ in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ gestattet die infinitesimale Transformation $(vf)$ dann und nur dann, wenn $(uv)$ eine Function von $u$ allein ist.}

Leicht zu erledigen ist auch die allgemeinere Frage: Wann gestattet eine lineare partielle Differentialgleichung $(P_1, f) = 0$ in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die infinitesimale Transformation:
\[
Bf = \sum{}^\varkappa \xi_\varkappa(x, p) \frac{\partial f}{\partial x_\varkappa} + \sum{}^\varkappa \pi_\varkappa(x, p) \frac{\partial f}{\partial p_\varkappa}\,?
\]

Zur Beantwortung dieser Frage führt man kanonische Veränderliche $X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ ein, in denen $(P_1 f) = 0$ die Form:
\[
(P_1 f) = \frac{\partial f}{\partial X_1} = 0
\]
annimmt. Ist nun:
\[
Bf = \sum{}^\varkappa \alpha_\varkappa(X, P) \frac{\partial f}{\partial X_\varkappa} + \sum{}^\varkappa \beta_\varkappa(X, P) \frac{\partial f}{\partial P_\varkappa},
\]
\Folio{282}{Kapitel 16}{lie-II-later}{\PrintNumber{282}{282}}so ergiebt sich ohne weiteres als nothwendige und hinreichende Bedingung, dass $\alpha_2 \allowbreak{}\cdots \alpha_n,\allowbreak{} \beta_1 \allowbreak{}\cdots \beta_n$ von $X_1$ frei sein müssen.

Ist $w$ eine Lösung der Differentialgleichung $(uf) = 0$ und ist $(vf)$ eine infinitesimale Transformation, welche die Gleichung $(uf) = 0$ invariant lässt, so ist auch $(vw)$ eine Lösung von: $(uf) = 0$ (Abschn. I, S. 130). Verbinden wir das mit dem eben bewiesenen \mbox{\hyperlink{lie-tg-II-de-Kap-15-Satz-11}{Satze~11}}, so erhalten wir eine erste Verallgemeinerung des Poissonschen Theorems:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{12} \textit{Ist $w$ eine Lösung der Differentialgleichung $(uf) = 0$ in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ und ist $v$ irgend eine Function von solcher Beschaffenheit, dass der Ausdruck $(uv)$ eine Function von $u$ allein wird, so ist stets auch $(vw)$ eine Lösung von $(uf) = 0$.}

Dieser Satz, welcher übrigens auch direkt aus der Jacobischen Identität geschlossen werden könnte, lässt sich nach mehreren Richtungen hin verallgemeinern. Beispielsweise gilt der folgende

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{15}{13} \textit{Sind $w_1 \cdots w_m$ solche Lösungen der Gleichung $(uf) = 0$, welche paarweise in den Beziehungen: $(w_i w_\varkappa) \equiv 0$ stehen und ist andererseits die Function $v$ so beschaffen, dass $(uv)$ die Form:}
\[
(uv) = \Omega(u, w_1 \cdots w_m)
\]
\textit{besitzt, so sind $(vw_1) \cdots (vw_m)$ sämmtlich Lösungen von $(uf) = 0$.}

In der That, unter den Voraussetzungen dieses Satzes verschwinden in der Identität:
\[
\bigl((uv)w_\varkappa\bigr) + \bigl((vw_\varkappa)u\bigr) + \bigl((w_\varkappa u)v\bigr) \equiv 0
\]
links das erste und das dritte Glied, es ist also wirklich:
\[
\bigl((vw_\varkappa)u\bigr) \equiv 0 \qquad \range{\varkappa = 1 \cdots m}.
\]

Es giebt noch andere Verallgemeinerungen des Poissonschen Theorems, die nicht direkt aus der Jacobischen Identität hervorgehen.\Sic{2-S2.282} auf dieselben einzugehen ist aber hier nicht der Ort.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{16}{Verallgemeinerung der Theorie der homogenen Functionengruppen. Auffassung der Functionengruppen als unendlicher Transformationsgruppen.}{Kapitel 16. Verallgemeinerung der Theorie der homogenen Functionengruppen. Auffassung der Functionengruppen als unendlicher Transformationsgruppen.}

In dem gegenwärtigen Kapitel beschäftigen wir uns hauptsächlich mit endlichen Berührungstransformationen von der besonderen Form:
\hypertarget{lie-tg-II-de-Kap-16-Eq-1}{}
\begin{gather}
z' = Az + \Omega(x, p), \quad x'_i = X_i(x, p), \quad p'_i = P_i(x, p) \tag{1} \\
\range{i = 1 \cdots n} \notag
\end{gather}
und mit den zugehörigen infinitesimalen Berührungstransformationen,
\Folio{283}{Kapitel 16}{lie-II-later}{\PrintNumber{283}{283}}deren charakteristische Functionen nach \mbox{\hyperlink{lie-tg-II-de-S-261}{S.~261}} die Gestalt haben: $\varepsilon z + w(x,\allowbreak{} p)$, wo $\varepsilon$ eine Constante bezeichnet.

Die Entwickelungen des Kapitels sind übrigens zum Verständniss der folgenden Kapitel nicht erforderlich; wenn sie trotzdem gebracht werden, so beruht das auf der Wichtigkeit, die ihnen an und für sich zukommt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{72}

Zunächst einige einfache Definitionen und Sätze.

Wir sagen (Abschnitt I, S. 95), dass eine Function $U$ von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ bei einer gegebenen Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} invariant bleibt, wenn vermöge \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} eine Relation von der Form:
\[
U(z', x_1' \cdots x_n', p_1' \cdots p_n') = U(z, x_1 \cdots x_n, p_1 \cdots p_n)
\]
besteht. Hieraus ergiebt sich sofort, \textit{dass die homogenen Berührungstransformationen:}
\[
z' = z, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \qquad \range{i = 1 \cdots n}
\]
\textit{in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ auch definirt werden können als diejenigen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)}, welche die Function $z$ invariant lassen.}

Ist: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_r(x,\allowbreak{} p)$ eine $r$-gliedrige Functionengruppe und bestehen vermöge \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-16-Eq-2}{}
\begin{equation}
u_\varkappa(x', p') = F_\varkappa\bigl(u_1(x, p) \cdots u_r(x, p)\bigr) \qquad \range{\varkappa = 1 \cdots r}, \tag{2}
\end{equation}
so sagen wir, dass die Functionengruppe: $u_1 \cdots u_r$ bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} invariant bleibt oder dass sie die Transformation \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} gestattet; unter den gemachten Voraussetzungen und nur unter diesen führt die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} jede Function der Functionengruppe: $u_1 \cdots u_r$ wieder in eine Function der Gruppe über.

Die eben aufgestellte Definition kann etwas anders gefasst werden. Ist nämlich $v_1 \cdots v_{2n-r}$ die Polargruppe der Functionengruppe: $u_1 \cdots u_r$, so besteht die letztere aus allen Lösungen des vollständigen Systems:
\hypertarget{lie-tg-II-de-Kap-16-Eq-3}{}
\begin{equation}
(v_1 f)_{x, p} = 0, \cdots (v_{2n-r} f)_{x, p} = 0. \tag{3}
\end{equation}
Bleibt nun die Functionengruppe: $u_1 \cdots u_r$ bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} invariant, so gilt (Abschnitt I, S. 138) dasselbe auch von dem vollständigen Systeme \hyperlink{lie-tg-II-de-Kap-16-Eq-3}{(3)} und umgekehrt. Also können wir sagen:

\textit{Die $r$-gliedrige Functionengruppe: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_r(x,\allowbreak{} p)$ bleibt bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} dann und nur dann invariant, wenn das zu ihrer Polargruppe: $v_1 \cdots v_{2n-r}$ gehörige vollständige System:}
\begin{equation}
(v_1 f)_{x, p} = 0, \cdots (v_{2n-r} f)_{x, p} = 0 \tag{3}
\end{equation}
\textit{bei \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} invariant bleibt.}

\Folio{284}{Kapitel 16}{lie-II-later}{\PrintNumber{284}{284}}
Zugleich gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{16}{1} \textit{Bleibt die $r$-gliedrige Functionengruppe: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_r(x,\allowbreak{} p)$ bei der Berührungstransformation:}
\begin{gather}
z' = Az + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \tag{1} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{invariant, so gilt dasselbe auch von der zugehörigen Polargruppe: $v_1 \cdots v_{2n-r}$.}

Dieser Satz folgt unmittelbar daraus, dass zwei reciproke Gruppen von jeder Berührungstransformation \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} in zwei reciproke Gruppen übergeführt werden (s. \mbox{\hyperlink{lie-tg-II-de-S-185}{S.~185}}).

Soll die \textit{infinitesimale} Berührungstransformation: $\varepsilon z + w(x,\allowbreak{} p)$, deren Symbol lautet:
\[
[\varepsilon z + w(x, p), f]_{z, x, p} - \bigl(\varepsilon z + w(x, p)\bigr) \frac{\partial f}{\partial z},
\]
die Function $U(z, x, p)$ invariant lassen, so ist (\mbox{\hyperlink{lie-tg-II-de-S-255}{S.~255}} f.) nothwendig und hinreichend, dass der Ausdruck:
\[
[\varepsilon z + w(x, p), U]_{z, x, p} - \bigl(\varepsilon z + w(x, p)\bigr) \frac{\partial U}{\partial z}
\]
identisch verschwindet.

Ist die besprochene infinitesimale Berührungstransformation so beschaffen, dass sie das oben definirte vollständige System \hyperlink{lie-tg-II-de-Kap-16-Eq-3}{(3)} invariant lässt, so sagen wir: \textit{sie lässt die Functionengruppe: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_r(x,\allowbreak{} p)$ invariant.} Auf Grund von Abschnitt I, Kap. 8 können wir uns daher auch so ausdrücken:

\textit{Die $r$-gliedrige Functionengruppe: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_r(x,\allowbreak{} p)$ gestattet die infinitesimale Berührungstransformation: $\varepsilon z + w(x,\allowbreak{} p)$ dann und nur dann, wenn $r$ Relationen von der Form:}
\begin{gather*}
[\varepsilon z + w(x, p), u_\varkappa]_{z, x, p} = \Pi_\varkappa(u_1 \cdots u_r) \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
\textit{bestehen.}

Soll das vollständige System \hyperlink{lie-tg-II-de-Kap-16-Eq-3}{(3)} bei allen \textit{endlichen} Transformationen der eingliedrigen Gruppe:
\[
[\varepsilon z + w(x, p), f]_{z, x, p} - \bigl(\varepsilon z + w(x, p)\bigr) \frac{\partial f}{\partial z}
\]
invariant bleiben, so ist nach Abschnitt I, Kap. 8 nothwendig und hinreichend, dass es bei der \textit{infinitesimalen} Transformation dieser eingliedrigen Gruppe invariant bleibt. Hieraus folgt:

\textit{Die $r$-gliedrige Functionengruppe: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_r(x,\allowbreak{} p)$ gestattet alle endlichen Berührungstransformationen der eingliedrigen Gruppe: $\varepsilon z + w(x,\allowbreak{} p)$ dann und nur dann, wenn sie die infinitesimale Berührungstransformation: $\varepsilon z + w(x,\allowbreak{} p)$ gestaltet\Sic{2-K089}.}

\Folio{285}{Kapitel 16}{lie-II-later}{\PrintNumber{285}{285}}
Wenn die Functionengruppe: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_r(x,\allowbreak{} p)$ alle endlichen Transformationen der eingliedrigen Gruppe: $\varepsilon z + w(x,\allowbreak{} p)$ gestattet, so gilt nach \mbox{\hyperlink{lie-tg-II-de-Kap-16-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-II-de-S-284}{S.~284}} von der zugehörigen Polargruppe: $v_1 \cdots v_{2n-r}$ dasselbe. Verbinden wir hiermit das vorhin Gesagte, so bekommen wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{16}{2} \textit{Gestattet eine $r$-gliedrige Functionengruppe: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_r(x,\allowbreak{} p)$ die infinitesimale Berührungstransformation: $\varepsilon z + w(x,\allowbreak{} p)$, so besitzt die zugehörige Polargruppe: $v_1(x,\allowbreak{} p) \allowbreak{}\cdots v_{2n-r}(x,\allowbreak{} p)$ dieselbe Eigenschaft.}

Dieser Satz kann offenbar auch folgendermassen ausgedrückt werden:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{46} \gesperrt{\textit{Erfüllen $r$ unabhängige Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ einer $r$-gliedrigen Functionengruppe $r$ Relationen von der Form:}}
\begin{gather*}
[\varepsilon z + w(x, p), \varphi_\varkappa]_{z, x, p} = U_\varkappa(\varphi_1 \cdots \varphi_r) \\
\range{\varkappa = 1 \cdots r},
\end{gather*}
\gesperrt{\textit{so erfüllen irgend $2n - r$ unabhängige Functionen: $\psi_1(x,\allowbreak{} p) \allowbreak{}\cdots \psi_{2n-r}(x,\allowbreak{} p)$ der zugehörigen $(2n - r)$-gliedrigen Polargruppe Relationen von der entsprechenden Form:}}
\begin{gather*}
[\varepsilon z + w(x, p), \psi_j]_{z, x, p} = V_j(\psi_1 \cdots \psi_{2n-r}) \\
\range{j = 1 \cdots 2n - r}.
\end{gather*}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{73}

Die Auseinandersetzungen des vorigen Paragraphen geben einen tieferen Einblick in die Theorie der homogenen Functionengruppen und liefern zugleich eine Verallgemeinerung dieser Theorie.

Eine $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ ist nach \mbox{\hyperlink{lie-tg-II-de-Thm-28}{Theorem~28}}, \mbox{\hyperlink{lie-tg-II-de-S-215}{S.~215}} homogen, sobald $r$ Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-16-Eq-4}{}
\begin{equation}
\sum_1^n{}^i p_i \frac{\partial \varphi_\varkappa}{\partial p_i} = U_\varkappa(\varphi_1 \cdots \varphi_r) \qquad \range{\varkappa = 1 \cdots r} \tag{4}
\end{equation}
bestehen. Vergleichen wir hiermit das Symbol der infinitesimalen Berührungstransformation $z$, welches folgendermassen lautet:
\[
[zf]_{z, x, p} - z \frac{\partial f}{\partial z} = - \sum_1^n{}^i p_i \frac{\partial f}{\partial p_i} - z \frac{\partial f}{\partial z},
\]
so erkennen wir, dass die Relationen \hyperlink{lie-tg-II-de-Kap-16-Eq-4}{(4)} sich schreiben lassen:
\[
[z\varphi_\varkappa]_{z, x, p} = - U_\varkappa(\varphi_1 \cdots \varphi_r) \qquad \range{\varkappa = 1 \cdots r}.
\]

Auf Grund des im vorigen Paragraphen Gesagten können wir daher die alte Definition der homogenen Functionengruppen durch die nachstehende\EDNote{fn84}{285}{*)}{Vgl. Lie, Verhandlungen der Ges. d. W. zu Christiania, December 1872.} ersetzen:

\Folio{286}{Kapitel 16}{lie-II-later}{\PrintNumber{286}{286}}
\textit{Eine $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ heisst homogen, wenn sie die infinitesimale Berührungstransformation mit der charakteristischen Function $z$ gestattet.}

Wenn aber die Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ die infinitesimale Berührungstransformation $z$ gestattet, so thut die zugehörige Polargruppe nach \mbox{\hyperlink{lie-tg-II-de-Kap-16-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-285}{S.~285}} dasselbe und ist daher ebenfalls homogen.

Hiermit haben wir einen neuen Beweis und \textit{zugleich eine begriffliche Erklärung des Fundamentaltheorems aus der Theorie der homogenen Functionengruppen}, nach welchem die Polargruppe einer homogenen Functionengruppe ebenfalls homogen ist (s. \mbox{\hyperlink{lie-tg-II-de-Thm-29}{Theorem~29}}, \mbox{\hyperlink{lie-tg-II-de-S-217}{S.~217}}).

Ausserdem leuchtet bei Betrachtung des \mbox{\hyperlink{lie-tg-II-de-Kap-16-Satz-2}{Satzes~2}}, \mbox{\hyperlink{lie-tg-II-de-S-285}{S.~285}} ein, dass der ganze Begriff der homogenen Functionengruppen nur ein besonderer Fall eines allgemeineren Begriffs ist. Man kann nämlich überhaupt alle Functionengruppen betrachten, welche irgend eine \textit{gegebene} infinitesimale Berührungstransformation von der Form: $\varepsilon z + w(x,\allowbreak{} p)$ gestatten. Der Inbegriff aller dieser Functionengruppen ist dann nach \mbox{\hyperlink{lie-tg-II-de-Kap-16-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-285}{S.~285}} so beschaffen, dass die Polargruppe einer darin enthaltenen Functionengruppe stets wieder dem Inbegriff angehört.

Man kann den \mbox{\hyperlink{lie-tg-II-de-Kap-16-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-285}{S.~285}} übrigens auch auf einem anderen Wege ableiten.

Gestattet eine $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$, welche die Gruppe: $\psi_1(x,\allowbreak{} p) \allowbreak{}\cdots \psi_{2n-r}(x,\allowbreak{} p)$ zur Polargruppe hat, die infinitesimale Berührungstransformation: $\varepsilon z + w(x,\allowbreak{} p)$, so bestehen nach \mbox{\hyperlink{lie-tg-II-de-S-284}{S.~284}} Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-16-Eq-5}{}
\begin{equation}
[\varepsilon z + w(x, p), \varphi_\varkappa]_{z, x, p} = \Phi_\varkappa(\varphi_1 \cdots \varphi_r) \qquad \range{\varkappa = 1 \cdots r}. \tag{5}
\end{equation}
Ist nun zunächst $\varepsilon$ gleich Null, so lassen sich diese Gleichungen schreiben:
\[
(w \varphi_\varkappa)_{x, p} = \Phi_\varkappa(\varphi_1 \cdots \varphi_r) \qquad \range{\varkappa = 1 \cdots r}.
\]
Setzen wir aber diese Ausdrücke in die Jacobische Identität:
\[
\bigl((w \varphi_\varkappa) \psi_j\bigr) + \bigl((\varphi_\varkappa \psi_j) w\bigr) + \bigl((\psi_j w) \varphi_\varkappa\bigr) = 0
\]
ein und berücksichtigen wir, dass auf der linken Seite die beiden ersten Glieder verschwinden, so ergiebt sich, dass Relationen von der Form:
\[
(w \psi_j)_{x, p} = \Psi_j(\psi_1 \cdots \psi_{2n-r}) \qquad \range{j = 1 \cdots 2n - r}
\]
bestehen. Ist andrerseits $\varepsilon \neq 0$, so führen wir durch eine Berührungstransformation von der Gestalt:
\begin{gather*}
z' = \varepsilon z + w(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\Folio{287}{Kapitel 16}{lie-II-later}{\PrintNumber{287}{287}}die neuen Veränderlichen $z', x', p'$ ein. Gehen dabei die $\varphi_\varkappa$ und $\psi_j$ bezüglich über in $\bar{\varphi}_\varkappa(x',\allowbreak{} p')$ und $\bar{\psi}_j(x', p')$, so verwandelt sich \hyperlink{lie-tg-II-de-Kap-16-Eq-5}{(5)} in:
\hypertarget{lie-tg-II-de-Kap-16-Eq-5p}{}
\begin{equation}
[z' \bar{\varphi}_\varkappa]_{z', x', p'} = \frac{1}{\varepsilon} \Phi_\varkappa(\bar{\varphi}_1 \cdots \bar{\varphi}_r) \qquad \range{\varkappa = 1 \cdots r}, \tag{5$'$}
\end{equation}
woraus erhellt, dass die Functionengruppe: $\bar{\varphi}_1 \allowbreak{}\cdots \bar{\varphi}_r$ homogen ist. Die zugehörige Polargruppe: $\bar{\psi}_1 \allowbreak{}\cdots \bar{\psi}_{2n-r}$ ist nach \mbox{\hyperlink{lie-tg-II-de-Thm-29}{Theorem~29}}, \mbox{\hyperlink{lie-tg-II-de-S-217}{S.~217}} ebenfalls homogen, es bestehen also Relationen von der Form:
\[
[z' \bar{\psi}_j]_{z', x', p'} = \Psi_j(\bar{\psi}_1 \cdots \bar{\psi}_{2n-r}) \qquad \range{j = 1 \cdots 2n - r}
\]
und die erhalten, wenn wir die alten Veränderlichen $z, x, p$ wieder einführen, die Gestalt:
\begin{gather*}
[\varepsilon z + w(x, p), \psi_j]_{z, x, p} = \varepsilon \Psi_j(\psi_1 \cdots \psi_{2n-r}) \\
\range{j = 1 \cdots 2n - r}.
\end{gather*}
Beide Male findet man also das \mbox{\hyperlink{lie-tg-II-de-Thm-46}{Theorem~46}}, \mbox{\hyperlink{lie-tg-II-de-S-285}{S.~285}} bestätigt.

Durch ganz ähnliche Betrachtungen erhält man aus dem \mbox{\hyperlink{lie-tg-II-de-Thm-30}{Theorem~30}} in \mbox{\hyperlink{lie-tg-II-de-Kap-12}{Kap.~12}}, \mbox{\hyperlink{lie-tg-II-de-S-223}{S.~223}} den folgenden

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{16}{3} \textit{Gestattet die $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ die infinitesimale Berührungstransformation: $z + w(x, p)$, bestehen also $r$ Relationen von der Form:}
\[
[z + w(x, p), \varphi_\varkappa] = \Phi_\varkappa(\varphi_1 \cdots \varphi_r) \qquad \range{\varkappa = 1 \cdots r},
\]
\textit{so ist es stets möglich, diese Gruppe auf eine solche kanonische Form: $X_1 \allowbreak{}\cdots X_m,\allowbreak{} P_1 \allowbreak{}\cdots P_q$ zu bringen, dass die Gleichungen:}
\begin{gather*}
[X_i, z + w(x, p)]_{z, x, p} = 0, \quad [P_j, z + w(x, p)]_{z, x, p} = P_j \\
\range{i = 1 \cdots m;\; j = 1 \cdots q}
\end{gather*}
\textit{identisch erfüllt sind.}

Dieser Satz liefert eine neue Methode zur Beantwortung der Frage, ob es eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-16-Eq-1}{(1)} giebt, welche $s$ vorgelegte Functionen $U_1(x,\allowbreak{} p) \allowbreak{}\cdots U_s(x,\allowbreak{} p)$ in $s$ andere Functionen: $V_1(x',\allowbreak{} p') \allowbreak{}\cdots V_s(x',\allowbreak{} p')$ überführt und ausserdem eine gegebene Function: $z + w(x, p)$ invariant lässt. Es ist jedoch kein Grund vorhanden darauf genauer einzugehen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{74}

Es sei: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_r(x,\allowbreak{} p)$ irgend eine $r$-gliedrige Functionengruppe und $X_1 \allowbreak{}\cdots X_{m+q},\allowbreak{} P_1 \allowbreak{}\cdots P_m$ eine kanonische Form derselben.

Verstehen wir nun unter $U$ eine beliebige Function der Gruppe, so ist:
\hypertarget{lie-tg-II-de-Kap-16-Eq-6}{}
\begin{equation}
(Uf)_{xp} - U \frac{\partial f}{\partial z} \tag{6}
\Sic{2-K090}\end{equation}
eine infinitesimale Berührungstransformation, welche die Functionengruppe: $u_1 \cdots u_r$ invariant lässt. Diese infinitesimale Transformation
\Folio{288}{Kapitel 16}{lie-II-later}{\PrintNumber{288}{288}}lässt zu gleicher Zeit \textit{jede einzelne Function} der zu: $u_1 \cdots u_r$ gehörigen Polargruppe und daher insbesondere eine jede ausgezeichnete Function der Gruppe: $u_1 \cdots u_r$ invariant. Es ist überdies leicht zu sehen, dass sie die allgemeinste \textit{infinitesimale} Berührungstransformation von der Form:
\[
(\varphi(x, p), f)_{xp} - \varphi(x, p)\frac{\partial f}{\partial z}
\Sic{2-K090}\]
ist, welche die angegebenen Eigenschaften besitzt.

Wir wollen andrerseits alle \textit{endlichen} Berührungstransformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-16-Eq-7}{}
\begin{gather}
z' = z + O(x, p), \quad x'_i = \Xi_i(x, p), \quad p'_i = \Pi_i(x, p) \tag{7} \\
\range{i = 1 \cdots n} \notag
\end{gather}
suchen, welche die Functionengruppe: $u_1 \cdots u_r$ und zugleich jede einzelne Function der zugehörigen Polargruppe, also auch jede ausgezeichnete Function der Gruppe: $u_1 \cdots u_r$ invariant lassen.

Sind $X_{m+q+1} \cdots X_n$, $P_{m+1} \cdots P_n$ solche Functionen der $x, p$, dass $X_1 \cdots X_n$, $P_1 \cdots P_n$ eine $2n$-gliedrige kanonische Functionengruppe bestimmen, so ist insbesondere: $X_{m+1} \cdots X_n$, $P_{m+q+1} \cdots P_n$ eine kanonische Form der zu $u_1 \cdots u_r$ gehörigen Polargruppe. Es handelt sich daher nur darum, die allgemeinste Berührungstransformation \hyperlink{lie-tg-II-de-Kap-16-Eq-7}{(7)} zu finden, welche das Functionensystem: $X_1 \cdots X_{m+q}$, $P_1 \cdots P_m$ in eine andere kanonische Form der Gruppe: $u_1 \cdots u_r$ überführt und zugleich die Functionen: $X_{m+1} \cdots X_n$, $P_{m+q+1} \cdots P_n$ sämmtlich invariant lässt.

Um diese Aufgabe zu lösen, bestimmen wir zunächst in allgemeinster Weise eine solche kanonische Form: $\mathfrak{X}_1 \allowbreak{}\cdots \mathfrak{X}_{m+q}$, $\mathfrak{P}_1 \allowbreak{}\cdots \mathfrak{P}_m$ der Functionengruppe: $u_1 \cdots u_r$, dass: $\mathfrak{X}_{m+1} \allowbreak{}\cdots \mathfrak{X}_{m+q}$ bezüglich gleich: $X_{m+1} \allowbreak{}\cdots X_{m+q}$ sind. Sodann fügen wir zu den Functionen: $\mathfrak{X}_1 \allowbreak{}\cdots \mathfrak{X}_m$, $X_{m+1} \cdots X_n$, $\mathfrak{P}_1 \allowbreak{}\cdots \mathfrak{P}_m$, $P_{m+q+1} \cdots P_n$ in allgemeinster Weise solche weitere: $\mathfrak{P}_{m+1} \allowbreak{}\cdots \mathfrak{P}_{m+q}$ hinzu, dass eine $2n$-gliedrige kanonische Gruppe entsteht. Endlich suchen wir nach Anleitung von \mbox{\hyperlink{lie-tg-II-de-Thm-13}{Theorem~13}}, \mbox{\hyperlink{lie-tg-II-de-S-130}{S.~130}} zwei Functionen: $A(x, p)$ und $B(x, p)$ von solcher Beschaffenheit, dass sowohl die Gleichungen:
\begin{gather*}
\bar{z} = z + A(x, p), \quad \bar{x}_i = X_i(x, p), \quad p'_i = P_i(x, p) \\
\range{i = 1 \cdots n}
\Sic{2-K091}\end{gather*}
als die Gleichungen:
\begin{gather*}
\bar{z} = z + B(x, p), \quad \bar{x}_1 = \mathfrak{X}_1(x, p), \cdots \bar{x}_m = \mathfrak{X}_m(x, p) \\
\bar{x}_{m+1} = X_{m+1}(x, p), \cdots \bar{x}_n = X_n(x, p) \\
\bar{p}_1 = \mathfrak{P}_1(x, p), \cdots \bar{p}_{m+q} = \mathfrak{P}_{m+q}(x, p) \\
\bar{p}_{m+q+1} = P_{m+q+1}(x, p), \cdots \bar{p}_n = P_n(x, p)
\end{gather*}
\Folio{289}{Kapitel 16}{lie-II-later}{\PrintNumber{289}{289}}eine Berührungstransformation darstellen. Alsdann ergiebt sich nach \mbox{\hyperlink{lie-tg-II-de-S-132}{S.~132}} aus:
\hypertarget{lie-tg-II-de-Kap-16-Eq-8}{}
\begin{equation}
\left\{
\begin{gathered}
z' + B(x', p') = z + A(x, p) \\
\mathfrak{X}_1(x', p') = X_1(x, p), \cdots \mathfrak{X}_m(x', p') = X_m(x, p) \\
X_{m+1}(x', p') = X_{m+1}(x, p), \cdots X_n(x', p') = X_n(x, p) \\
\mathfrak{P}_1(x', p') = P_1(x, p), \cdots \mathfrak{P}_{m+q}(x', p') = P_{m+q}(x, p) \\
P_{m+q+1}(x', p') = P_{m+q+1}(x, p), \cdots P_n(x', p') = P_n(x, p)
\end{gathered}
\right.
\tag{8}
\end{equation}
durch Auflösung nach den $z', x', p'$ eine Berührungstransformation und zwar ist dies offenbar die allgemeinste von der Form \hyperlink{lie-tg-II-de-Kap-16-Eq-7}{(7)}, welche die Functionengruppe: $u_1 \cdots u_r$ und zugleich alle Functionen der zugehörigen Polargruppe invariant lässt.

Es leuchtet ein, dass der Inbegriff aller Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-16-Eq-8}{(8)} eine unendliche continuirliche Transformationsgruppe mit paarweise inversen Transformationen bildet und dass diese Transformationsgruppe alle infinitesimalen Berührungstransformationen:
\begin{equation}
(Uf)_{xp} - U\frac{\partial f}{\partial z} \tag{6}
\Sic{2-K092}\end{equation}
umfasst, welche Function von $u_1 \cdots u_r$ auch das $U$ sein mag. Andrerseits ist klar, dass für jede \textit{infinitesimale} Berührungstransformation \hyperlink{lie-tg-II-de-Kap-16-Eq-8}{(8)} die zugehörige charakteristische Function nur von $x_1 \cdots x_n$, $p_1 \cdots p_n$ abhängt, denn es ist ja $z' - z$ eine Function der $x, p$ allein. Hieraus folgt, dass in der Form \hyperlink{lie-tg-II-de-Kap-16-Eq-6}{(6)}, in welcher $U$ eine willkürliche Function von $u_1 \cdots u_r$ bedeutet, alle infinitesimalen Transformationen der unendlichen Transformationsgruppe \hyperlink{lie-tg-II-de-Kap-16-Eq-8}{(8)} enthalten sind. Also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{47} \gesperrt{\textit{Ist: $u_1 \cdots u_r$ eine beliebige $r$-gliedrige Functionengruppe in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$, so giebt es eine unendliche continuirliche Gruppe von Berührungstransformationen, deren infinitesimale Transformationen sämmtlich in der Form:}}
\begin{equation}
(Uf)_{xp} - U\frac{\partial f}{\partial z} \tag{6}
\Sic{2-K093}\end{equation}
\gesperrt{\textit{enthalten sind, wo $U$ eine willkürliche Function von $u_1 \cdots u_r$ bezeichnet.}}

Die hierin erwähnte unendliche Transformationsgruppe umfasst offenbar alle eingliedrigen Transformationsgruppen von der Form \hyperlink{lie-tg-II-de-Kap-16-Eq-6}{(6)}; ob dagegen jede ihrer endlichen Transformationen einer solchen eingliedrigen Gruppe angehört, das muss hier unentschieden bleiben.

Lässt man aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-16-Eq-8}{(8)} die oberste Gleichung weg, so erhält man natürlich in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$
\Folio{290}{Kapitel 16}{lie-II-later}{\PrintNumber{290}{290}}allein eine unendliche Gruppe von verkürzten Berührungstransformationen. Die infinitesimalen Transformationen dieser Gruppe sind ebenfalls verkürzte Berührungstransformationen und sämmtlich in der Form:
\[
(U(u_1 \cdots u_r), f)_{x, p}
\]
enthalten, wo $U$ eine willkürliche Function seiner Argumente bezeichnet.

Wir bemerkten schon früher (\mbox{\hyperlink{lie-tg-II-de-S-260}{S.~260}}), dass \textit{die ausgezeichneten Functionen} einer $r$-gliedrigen Functionengruppe und ebenso \textit{die Functionen der zugehörigen Polargruppe} allen eingliedrigen Gruppen von der Form: $(U(u_1 \allowbreak{}\cdots u_r),\allowbreak{} f)$ gegenüber \textit{Differentialinvarianten} sind. Sie sind aber offenbar gleichzeitig auch \textit{Differentialinvarianten gegenüber allen endlichen Transformationen unsrer unendlichen Gruppe} von Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-16-Eq-8}{(8)}.

Hier möge ohne nähere Begründung der folgende Satz angeführt werden:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{16}{4} \textit{Ordnen sich die Transformationen einer unendlichen continuirlichen Transformationsgruppe paarweise als inverse zusammen, so bleibt jede Function, welche alle \gesperrt{infinitesimalen} Transformationen dieser Gruppe gestattet, zugleich auch bei allen ihren \gesperrt{endlichen} Transformationen invariant.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

Hier sollen noch verschiedene Fragestellungen angedeutet werden.\EDNote{fn85}{290}{*)}{Eine Reihe solcher Fragen findet man erledigt in den Verh. d. Ges. d. W. zu Christiania, Februar 1875, in der Abhandlung: „Discussion aller Integrationsmethoden der partiellen Differentialgleichungen erster Ordnung“ von \gesperrt{Sophus Lie}; vgl. auch Math. Ann. Bd. XI.}

Ist eine $r$-gliedrige Functionengruppe: $u_1(x,\allowbreak{} p) \allowbreak{}\cdots u_r(x,\allowbreak{} p)$ vorgelegt, so kann man nach allen endlichen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-16-Eq-7}{(7)} fragen, welche die Functionengruppe invariant lassen. Der Inbegriff aller dieser Transformationen bildet natürlich eine unendliche Transformationsgruppe, deren infinitesimale und endliche Transformationen sich, wie nebenbei bemerkt sein mag, immer ohne Schwierigkeit direkt bestimmen lassen.

Man kann ferner alle endlichen oder infinitesimalen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-16-Eq-7}{(7)} suchen, welche zu gleicher Zeit \textit{mehrere} vorgelegte Functionengruppen oder Functionen invariant lassen; selbstverständlich erhält man auch da im Allgemeinen unendliche Transformationsgruppen.

Man kann andrerseits \textit{alle vollständigen Systeme} in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ suchen, \textit{welche bei einer derartigen unendlichen Gruppe invariant bleiben.}\EDNote{fn86}{290}{**)}{Probleme von dieser Beschaffenheit gehören zu der \textit{allgemeinen Theorie der Differentialinvarianten}, vgl. die eben citirte Abhandlung: Discussion u. s. w.}

\Folio{291}{Kapitel 16}{lie-II-later}{\PrintNumber{291}{291}}
Von selbst versteht sich, dass sich entsprechende Untersuchungen auch durchführen lassen, wenn man sich von vornherein auf homogene Berührungstransformationen in den $x, p$ beschränkt.

Nur ein ausgeführtes Beispiel möge hier seine Stelle finden.

Es sei eine Function $u$ der Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ vorgelegt. Wir fragen zunächst nach allen infinitesimalen Berührungstransformationen $\varphi(x, p)$, welche $u$ invariant lassen.

Soll die infinitesimale Berührungstransformation $\varphi(x, p)$ die Function $u$ invariant lassen, so ist nach \mbox{\hyperlink{lie-tg-II-de-S-255}{S.~255}} f. nothwendig und hinreichend, dass der Ausdruck $(\varphi u)$ identisch verschwindet, also ist $\varphi(x, p)$ eine beliebige Function der zu $u$ gehörigen $(2n - 1)$-gliedrigen Polargruppe. Setzen wir $u = X_1$ und sind $X_1 \cdots X_n$, $P_1 \cdots P_n$ kanonische Veränderliche (vgl. \mbox{\hyperlink{lie-tg-II-de-S-205}{S.~205}}), so hat die besprochene Polargruppe die Form: $X_1 \cdots X_n$, $P_2 \cdots P_n$; die allgemeinste infinitesimale Berührungstransformation von der gesuchten Beschaffenheit lautet also:
\hypertarget{lie-tg-II-de-Kap-16-Eq-9}{}
\begin{equation}
(\Phi(X_1 \cdots X_n, P_2 \cdots P_n), f)_{xp} - \Phi\frac{\partial f}{\partial z}, \tag{9}
\Sic{2-K094}\end{equation}
wo $\Phi$ eine willkürliche Function seiner Argumente bezeichnet.

Nunmehr suchen wir alle vollständigen Systeme in $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche bei allen infinitesimalen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-16-Eq-9}{(9)} invariant bleiben.

Ist $W(x, p)$ eine Lösung eines der gesuchten vollständigen Systeme, so muss stets auch:
\[
(\Phi(X_1 \cdots X_n, P_2 \cdots P_n), W)_{xp}
\]
eine Lösung dieses Systems sein und zwar bei ganz beliebigem $\Phi$.

Wir denken uns nun die allgemeinste Lösung eines der gesuchten vollständigen Systeme als Function von $X_1 \cdots X_n$, $P_1 \cdots P_n$ dargestellt, sie möge in dieser Darstellung die Form:
\[
\Omega(X_1 \cdots X_n, P_1 \cdots P_n)
\]
besitzen.

Es sei $\Omega$ zunächst nicht von allen $2n - 2$ Grössen: $X_2 \cdots X_n$, $P_2 \cdots P_n$ frei, sondern enthalte etwa $X_\varkappa$, wo $\varkappa$ grösser als $2$\Sic{2-K095} ist (enthält es $P_\varkappa$ {\footnotesize $(\varkappa > 2)$}, so kommt man auf genau dasselbe). Wir bilden die beiden Ausdrücke:
\[
(P_\varkappa \Omega) = \frac{\partial \Omega}{\partial X_\varkappa}, \qquad (P_\varkappa^2, \Omega) = 2 P_\varkappa \frac{\partial \Omega}{\partial X_\varkappa},
\]
welche nach dem soeben Gesagten gleichfalls Lösungen des betreffenden vollständigen Systems sind und da $\frac{\partial \Omega}{\partial X_\varkappa}$ nicht identisch verschwindet, so erkennen wir, dass $P_\varkappa$ selbst eine Lösung ist. Nunmehr ergiebt sich, dass auch:
\Folio{292}{Kapitel 16}{lie-II-later}{\PrintNumber{292}{292}}
\begin{gather*}
(P_\varkappa, X_\varkappa^2) = 2 X_\varkappa, \qquad (P_\varkappa, X_\varkappa X_j) = X_j \\
\range{j = 1 \cdots n;\; j \neq \varkappa}
\end{gather*}
Lösungen des vollständigen Systems sind, dass also dieses System die $2n - 1$ unabhängigen Lösungen: $X_1 \cdots X_n$, $P_2 \cdots P_n$ besitzt. Mehr unabhängige Lösungen kann es nicht besitzen, also hat es einfach die Form: $(X_1 f) = 0$ oder, was auf dasselbe hinauskommt: $(uf) = 0$.

Es sei $\Omega$ andrerseits von $X_2 \cdots X_n$, $P_2 \cdots P_n$ frei und also eine Function von $X_1$, $P_1$ allein: $\Omega(X_1, P_1)$. Dann muss $\Omega$ nothwendig auch von $P_1$ frei sein, denn sonst wären die Ausdrücke:
\[
(X_1 \Omega) = -\frac{\partial \Omega}{\partial P_1}, \qquad (X_1 X_2, \Omega) = -X_2 \frac{\partial \Omega}{\partial P_1}
\]
Lösungen des betreffenden vollständigen Systems und also auch $X_2$ eine Lösung, während doch die allgemeinste Lösung nur von $X_1$ und $P_1$ abhängen soll. In diesem Falle ist daher die allgemeinste Lösung eine Function von $X_1$ allein und das betreffende vollständige System lautet:
\begin{gather*}
(X_1 f) = 0, \cdots (X_n f) = 0 \\
(P_2 f) = 0, \cdots (P_n f) = 0.
\end{gather*}

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{16}{5} \textit{Gestattet ein vollständiges System in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ alle infinitesimalen Berührungstransformationen in den $x, p$, welche die Function $u(x, p)$ invariant lassen, so kann es entweder die Form:}
\[
(uf)_{xp} = 0
\]
\textit{erhalten, oder es ist $(2n - 1)$-gliedrig und besitzt nur die eine Lösung $u$.}

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\LieAbtheilung{lie-tg-II-de}{IV}{Allgemeine Theorie der endlichen continuirlichen Gruppen von Berührungstransformationen.}{Abtheilung IV. Allgemeine Theorie der endlichen continuirlichen Gruppen von Berührungstransformationen.}

In dieser Abtheilung entwickeln wir den Begriff der endlichen continuirlichen Gruppen von Berührungstransformationen und leiten die wichtigsten Eigenschaften derartiger Gruppen ab.

Zunächst jedoch füllen wir eine Lücke aus, welche im ersten Abschnitte geblieben war. Daselbst fanden wir nämlich, dass $r$ unabhängige infinitesimale Transformationen:
\[
X_\varkappa(f) = \sum_{1}^{n}{}^{i} \xi_{\varkappa i}(x_1 \cdots x_n)\frac{\partial f}{\partial x_i} \range{\varkappa = 1 \cdots r}
\]
\Folio{293}{Kapitel 16}{lie-II-later}{\PrintNumber{293}{293}}einer $r$-gliedrigen Gruppe Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-16-Eq-A}{}
\begin{equation}\tag{A}
X_i\bigl(X_\varkappa(f)\bigr) - X_\varkappa\bigl(X_i(f)\bigr) = \sum_1^r{}^s c_{i\varkappa s} X_s f \qquad \range{i, \varkappa = 1 \cdots r}
\end{equation}
erfüllen und ausserdem, dass die in diesen Relationen vorkommenden Constanten $c_{i\varkappa s}$ die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-16-Eq-B}{}
\begin{gather}
\left\{
\begin{gathered}
c_{i\varkappa s} + c_{\varkappa i s} = 0 \\
\sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0
\end{gathered}
\right. \tag{B} \\
\range{i, \varkappa, j, s = 1 \cdots r} \notag
\end{gather}
befriedigen. Wir kündigten auch bereits an, \textit{dass umgekehrt jedesmal, wenn $r^3$ Constanten $c_{i\varkappa s}$ vorgelegt sind, welche die Relationen} \hyperlink{lie-tg-II-de-Kap-16-Eq-B}{(B)} \textit{erfüllen, es immer eine $r$-gliedrige Gruppe von Punkttransformationen giebt, welche die Zusammensetzung $c_{i\varkappa s}$ besitzt, eine Gruppe also, welche $r$ unabhängige infinitesimale Transformationen: $X_1 f \cdots X_r f$ enthält, die in den Beziehungen} \hyperlink{lie-tg-II-de-Kap-16-Eq-A}{(A)} \textit{stehen.} Diesen Fundamentalsatz wollen wir jetzt wirklich beweisen und wir werden zu gleicher Zeit finden, dass alle Gruppen von \textit{Punkt}transformationen mit gegebener Zusammensetzung jedenfalls durch Integration gewöhnlicher Differentialgleichungen bestimmt werden können.

In \mbox{\hyperlink{lie-tg-II-de-Kap-18}{Kapitel~18}} entwickeln wir sodann den Begriff der endlichen continuirlichen Gruppen von Berührungstransformationen und übertragen die hauptsächlichsten Theorien des ersten Abschnitts auf die Gruppen dieser Art. Besonders einfach gestaltet sich dabei die Theorie der Aehnlichkeit zweier Gruppen von Berührungstransformationen.

Aus dem übrigen Inhalte der gegenwärtigen Abtheilung möge ferner hervorgehoben werden der Nachweis, dass alle Gruppen von \textit{Berührungs}transformationen mit gegebener Zusammensetzung sich jedenfalls durch Integration gewöhnlicher Differentialgleichungen bestimmen lassen (\mbox{\hyperlink{lie-tg-II-de-Kap-20}{Kapitel~20}}).

In \mbox{\hyperlink{lie-tg-II-de-Kap-21}{Kapitel~21}} führen wir sodann den Begriff der Reducibilität und Irreducibilität der Gruppen von Berührungstransformationen ein; endlich zeigen wir in dem Schlusskapitel (\mbox{\hyperlink{lie-tg-II-de-Kap-22}{Kap.~22}}) der Abtheilung, dass jede endliche continuirliche Gruppe von Berührungstransformationen Differentialinvarianten besitzt, und geben zugleich eine Methode, alle diese Differentialinvarianten durch Integration gewöhnlicher Differentialgleichungen zu bestimmen.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{294}{Kapitel 17}{lie-II-later}{\PrintNumber{294}{294}}
\LieKapitel{lie-tg-II-de}{17}{Beweis der Existenz von Gruppen mit gegebener Zusammensetzung.}{Kapitel 17. Beweis der Existenz von Gruppen mit gegebener Zusammensetzung.}

Wir denken uns eine Zusammensetzung gegeben, also $r^3$ Constanten $c_{i\varkappa s}$, welche die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-17-Eq-1}{}
\begin{gather}
\left\{
\begin{gathered}
c_{i\varkappa s} + c_{\varkappa i s} = 0 \\
\sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0
\end{gathered}
\right. \tag{1} \\
\range{i, \varkappa, j, s = 1 \cdots r} \notag
\end{gather}
erfüllen. Wir behaupten, dass es in einer geeigneten Zahl $m$ von Veränderlichen $y_1 \cdots y_m$ $r$ unabhängige infinitesimale Punkttransformationen:
\[
Y_\varkappa(f) = \sum_1^m{}^\mu \eta_{\varkappa\mu}(y_1 \cdots y_m) \frac{\partial f}{\partial y_\mu} \qquad \range{\varkappa = 1 \cdots r}
\]
giebt, welche in den Beziehungen:
\hypertarget{lie-tg-II-de-Kap-17-Eq-2}{}
\begin{equation}\tag{2}
Y_i\bigl(Y_\varkappa(f)\bigr) - Y_\varkappa\bigl(Y_i(f)\bigr) = \sum_1^r{}^s c_{i\varkappa s} Y_s f \qquad \range{i, \varkappa = 1 \cdots r}
\end{equation}
stehen und somit eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{i\varkappa s}$ erzeugen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{75}

Zunächst werden wir nachweisen, dass es bei geeigneter Wahl von $n$ stets $r$ unabhängige Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ der $2n$ Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ giebt, welche in den Beziehungen:
\hypertarget{lie-tg-II-de-Kap-17-Eq-3}{}
\begin{gather}
(\varphi_i \varphi_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} \varphi_s = w_{i\varkappa}(\varphi_1 \cdots \varphi_r) \tag{3} \\
\range{i, \varkappa = 1 \cdots r} \notag
\end{gather}
stehen.

Nach \mbox{\hyperlink{lie-tg-II-de-Thm-37}{Theorem~37}}, \mbox{\hyperlink{lie-tg-II-de-S-241}{S.~241}} ist zur Existenz von $r$ derartigen Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ nothwendig und hinreichend, dass die $w_{i\varkappa}(\varphi_1 \allowbreak{}\cdots \varphi_r)$ die Relationen:
\hypertarget{lie-tg-II-de-Kap-17-Eq-4}{}
\begin{gather}
\left\{
\begin{gathered}
w_{i\varkappa} + w_{\varkappa i} = 0 \\
\sum_1^r{}^\nu \left\{ w_{\nu j} \frac{\partial w_{i\varkappa}}{\partial \varphi_\nu} + w_{\nu i} \frac{\partial w_{\varkappa j}}{\partial \varphi_\nu} + w_{\nu\varkappa} \frac{\partial w_{ji}}{\partial \varphi_\nu} \right\} = 0
\end{gathered}
\right. \tag{4} \\
\range{i, \varkappa, j = 1 \cdots r} \notag
\end{gather}
identisch erfüllen. Von diesen Relationen sind nun aber die in der ersten Reihe wegen: $c_{i\varkappa s} + c_{\varkappa i s} = 0$ augenscheinlich erfüllt und die in der zweiten Reihe nehmen bei wirklicher Ausrechnung die Form an:
\Folio{295}{Kapitel 17}{lie-II-later}{\PrintNumber{295}{295}}\[
\sum_1^r{}^s \varphi_s \cdot \sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0,
\]
werden also vermöge \hyperlink{lie-tg-II-de-Kap-17-Eq-1}{(1)} ebenfalls zu Identitäten. Folglich giebt es sicher $r$ unabhängige Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ von der angegebenen Beschaffenheit und wir haben den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{17}{1} \textit{Sind $r^3$ Constanten $c_{i\varkappa s}$ vorgelegt, welche die Gleichungen:}
\begin{gather}
\left\{
\begin{gathered}
c_{i\varkappa s} + c_{\varkappa i s} = 0 \\
\sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0
\end{gathered}
\right. \tag{1} \\
\range{i, \varkappa, j, s = 1 \cdots r} \notag
\end{gather}
\textit{erfüllen, so ist es nach geeigneter Wahl von $n$ stets möglich $r$ solche unabhängige Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ der $2n$ Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ zu finden, welche in den Beziehungen:}
\begin{equation}\tag{3}
(\varphi_i \varphi_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} \varphi_s \qquad \range{i, \varkappa = 1 \cdots r}
\end{equation}
\textit{stehen und zwar ist zur Bestimmung von $r$ derartigen Functionen: $\varphi_1 \allowbreak{}\cdots \varphi_r$ höchstens die Integration gewöhnlicher Differentialgleichungen erforderlich.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

Jetzt seien: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ unabhängige Functionen, welche in den Beziehungen \hyperlink{lie-tg-II-de-Kap-17-Eq-3}{(3)} stehen.

Wir betrachten die $r$ infinitesimalen Transformationen:
\[
(\varphi_1 f)_{xp} \cdots (\varphi_r f)_{xp}
\]
in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$. Diese Transformationen sind nach \mbox{\hyperlink{lie-tg-II-de-S-260}{S.~260}}, Satz 7 von einander unabhängig, denn $\varphi_1 \allowbreak{}\cdots \varphi_r$ sind als unabhängige Functionen der $x, p$ durch keine lineare Relation:
\[
c_1 \varphi_1 + \cdots + c_r \varphi_r + c = 0
\]
mit constanten Coefficienten verknüpft.

Setzen wir nun für den Augenblick:
\[
(\varphi_\varkappa f) = A_\varkappa(f) \qquad \range{\varkappa = 1 \cdots r},
\]
so kommt:
\begin{align*}
A_i\bigl(A_\varkappa(f)\bigr) - A_\varkappa\bigl(A_i(f)\bigr) &= \bigl(\varphi_i(\varphi_\varkappa f)\bigr) - \bigl(\varphi_\varkappa(\varphi_i f)\bigr) \\
&= \bigl((\varphi_i \varphi_\varkappa) f\bigr) \\
&= \sum_1^r{}^s c_{i\varkappa s} (\varphi_s f)
\end{align*}
oder:
\Folio{296}{Kapitel 17}{lie-II-later}{\PrintNumber{296}{296}}
\begin{gather*}
A_i\bigl(A_\varkappa(f)\bigr) - A_\varkappa\bigl(A_i(f)\bigr) = \sum_1^r{}^s c_{i\varkappa s} A_s(f) \\
\range{i, \varkappa = 1 \cdots r}.
\end{gather*}
Demnach sind $A_1(f) \cdots A_r(f)$ $r$ unabhängige infinitesimale Transformationen in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, welche eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{i\varkappa s}$ erzeugen.

Damit ist die im Eingang des Kapitels aufgestellte Behauptung bewiesen; denn wählen wir die dort genannte Zahl $m = 2n$ und schreiben wir: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ an Stelle von $y_1 \cdots y_m$, so brauchen wir blos zu setzen: $Y_\varkappa f = A_\varkappa f$.

Die $r$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ besitzt eine $(2n - r)$-gliedrige Polargruppe: $\psi_1(x,\allowbreak{} p) \allowbreak{}\cdots \psi_{2n-r}(x,\allowbreak{} p)$. Wir führen die $2n - r$ unabhängigen Functionen: $\psi_1 \allowbreak{}\cdots \psi_{2n-r}$ dieser Polargruppe nebst $r$ geeigneten Grössen $z_1 \cdots z_r$ als neue unabhängige Veränderliche ein, dann erhalten die $r$ infinitesimalen Transformationen:
\[
A_\varkappa(f) = (\varphi_\varkappa f)_{xp} \qquad \range{\varkappa = 1 \cdots r}
\]
augenscheinlich die Form:
\begin{gather*}
A_\varkappa(f) = \sum_1^r{}^j \zeta_{\varkappa j}(z_1 \cdots z_r, \psi_1 \cdots \psi_{2n-r}) \frac{\partial f}{\partial z_j} \\
\range{\varkappa = 1 \cdots r}.
\end{gather*}
Nun sind die $r$ linearen partiellen Differentialgleichungen:
\[
(\varphi_1 f)_{xp} = 0, \cdots (\varphi_r f)_{xp} = 0
\]
von einander unabhängig, da $\varphi_1 \allowbreak{}\cdots \varphi_r$ unabhängige Functionen der $x, p$ sind, folglich müssen auch die $r$ linearen partiellen Differentialgleichungen:
\[
\sum_1^r{}^j \zeta_{\varkappa j}(z_1 \cdots z_r, \psi_1 \cdots \psi_{2n-r}) \frac{\partial f}{\partial z_j} = 0 \qquad \range{\varkappa = 1 \cdots r}
\]
von einander unabhängig sein und müssen es auch bleiben, wenn man in ihnen die Grössen $\psi_1 \allowbreak{}\cdots \psi_{2n-r}$ nicht mehr als Veränderliche, sondern als willkürliche Constanten ansieht. Hieraus ergiebt sich, dass die $r$ infinitesimalen Transformationen:
\begin{gather*}
\mathfrak{A}_\varkappa(f) = \sum_1^r{}^j \zeta_{\varkappa j}(z_1 \cdots z_r, C_1 \cdots C_{2n-r}) \frac{\partial f}{\partial z_j} \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
in den Veränderlichen $z_1 \cdots z_r$ von einander unabhängig sind, zugleich ist klar, dass diese infinitesimalen Transformationen eine $r$-gliedrige Gruppe in $z_1 \cdots z_r$ erzeugen und zwar nothwendig eine einfach transitive Gruppe. Also:

\par\Needspace{4\baselineskip}
\Folio{297}{Kapitel 17}{lie-II-later}{\PrintNumber{297}{297}}
\LieTheorem{lie-tg-II-de}{48} \gesperrt{\textit{Sind $r^3$ Constanten:}}
\[
c_{i\varkappa s} \qquad \range{i, \varkappa, s = 1 \cdots r}
\]
\gesperrt{\textit{vorgelegt, welche die Relationen:}}
\begin{gather}
\left\{
\begin{gathered}
c_{i\varkappa s} + c_{\varkappa i s} = 0 \\
\sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0
\end{gathered}
\right. \tag{1} \\
\range{i, \varkappa, j, s = 1 \cdots r} \notag
\end{gather}
\gesperrt{\textit{erfüllen, so ist es immer möglich, durch Integration von gewöhnlichen Differentialgleichungen eine $r$-gliedrige einfach transitive Gruppe von Punkttransformationen aufzustellen, welche die Zusammensetzung $c_{i\varkappa s}$ besitzt.}}\EDNote{fn87}{297}{*)}{\gesperrt{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1888; vgl. auch Archiv for Mathematik, Bd. 1, Christiania 1876; Math. Ann., Bd. XVI und Berichte der Kgl. Sächs. Ges. d. W. 1888.}

Ist aber eine einfach transitive Gruppe von Punkttransformationen bestimmt, welche die Zusammensetzung $c_{i\varkappa s}$ hat, so findet man nach Abschn. I, Kap. 22 alle anderen Gruppen von Punkttransformationen mit dieser Zusammensetzung ebenfalls durch Integration gewöhnlicher Differentialgleichungen. Mithin gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{17}{2} \textit{Hat man $r^3$ Constanten:}
\[
c_{i\varkappa s} \qquad \range{i, \varkappa, s = 1 \cdots r},
\]
\textit{welche die Relationen:}
\begin{gather}
\left\{
\begin{gathered}
c_{i\varkappa s} + c_{\varkappa i s} = 0 \\
\sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0
\end{gathered}
\right. \tag{1} \\
\range{i, \varkappa, j, s = 1 \cdots r} \notag
\end{gather}
\textit{erfüllen, so giebt es unbegränzt viele Gruppen von Punkttransformationen, welche die Zusammensetzung $c_{i\varkappa s}$ haben. Alle diese Gruppen können jedenfalls durch Integration gewöhnlicher Differentialgleichungen gefunden werden.}

Da in den Relationen \hyperlink{lie-tg-II-de-Kap-17-Eq-3}{(3)} die $w_{i\varkappa}$ homogene Functionen erster Ordnung von $\varphi_1 \allowbreak{}\cdots \varphi_r$ sind, so giebt es dem \mbox{\hyperlink{lie-tg-II-de-Thm-38}{Theoreme~38}}, \mbox{\hyperlink{lie-tg-II-de-S-248}{S.~248}} zufolge insbesondere auch $r$ unabhängige Functionen: $h_1(x,\allowbreak{} p) \allowbreak{}\cdots h_r(x,\allowbreak{} p)$, welche in den $p$ homogen von erster Ordnung sind und in den Beziehungen:
\[
(h_i h_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} h_s \qquad \range{i, \varkappa = 1 \cdots r}
\]
stehen. Dann sind:
\[
(h_1 f)_{xp} \cdots (h_r f)_{xp}
\]
\Folio{298}{Kapitel 18}{lie-II-later}{\PrintNumber{298}{298}}offenbar infinitesimale \textit{homogene} Berührungstransformationen und erzeugen eine $r$-gliedrige Gruppe mit der Zusammensetzung $c_{i\varkappa s}$. Also:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{17}{3} \textit{Hat man $r^3$ Constanten:}
\[
c_{i\varkappa s} \range{i, \varkappa, s = 1 \cdots r},
\]
\textit{welche die Relationen:}
\begin{equation}\tag{1}
\left\{\begin{gathered}
c_{i\varkappa s} + c_{\varkappa i s} = 0 \\
\sum_1^r {}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu \varkappa s} \} = 0 \\
\range{i, \varkappa, j, s = 1 \cdots r}
\end{gathered}\right.
\end{equation}
\textit{erfüllen, so kann man stets und zwar jedenfalls durch Integration gewöhnlicher Differentialgleichungen $r$ unabhängige infinitesimale homogene Berührungstransformationen:}
\[
B_\varkappa(f) = (h_\varkappa f)_{xp} \range{\varkappa = 1 \cdots r}
\]
\textit{finden, welche in den Beziehungen:}
\begin{gather*}
B_i\bigl(B_\varkappa(f)\bigr) - B_\varkappa\bigl(B_i(f)\bigr) = \sum_1^r {}^s c_{i\varkappa s} B_s(f) \\
\range{i, \varkappa = 1 \cdots r}
\end{gather*}
\textit{stehen und somit eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{i\varkappa s}$ erzeugen; die infinitesimalen Transformationen:}
\[
\sum_1^r {}^\varkappa e_\varkappa (h_\varkappa f) = \left( \sum_1^r {}^\varkappa e_\varkappa h_\varkappa, \, f \right)
\]
\textit{dieser Gruppe sind sämmtlich infinitesimale homogene Berührungstransformationen.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{18}{Allgemeines über endliche continuirliche Gruppen von Berührungstransformationen.}{Kapitel 18. Allgemeines über endliche continuirliche Gruppen von Berührungstransformationen.}

Bei den nachfolgenden Untersuchungen über endliche continuirliche Gruppen von Berührungstransformationen werden wir uns vorzugsweise mit den Gruppen von \textit{homogenen} Berührungstransformationen beschäftigen.

Eine Beschränkung der Allgemeinheit liegt darin nicht. In \mbox{\hyperlink{lie-tg-II-de-Kap-5}{Kap.~5}}, \mbox{\hyperlink{lie-tg-II-de-S-140}{S.~140}} ff. haben wir ja nachgewiesen, dass jeder homogenen Berührungstransformation in den $2n$ Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ eine ganz bestimmte Berührungstransformation in den $2n - 1$ Veränderlichen:
\begin{gather*}
z = x_n, \quad y_\varkappa = x_\varkappa, \quad q_\varkappa = - \frac{p_\varkappa}{p_n} \\
\range{\varkappa = 1 \cdots n - 1}
\end{gather*}
\Folio{299}{Kapitel 18}{lie-II-later}{\PrintNumber{299}{299}}entspricht und dass dadurch eine eindeutig umkehrbare Beziehung zwischen den angegebenen beiden Kategorien von Berührungstransformationen hergestellt ist. Ferner zeigten wir damals: Führt man zwei Berührungstransformationen, welche beide derselben Kategorie angehören, nach einander aus und sucht man zu ihnen und zu der so erhaltenen dritten Transformation der betreffenden Kategorie die entsprechenden Transformationen der andern Kategorie, so erhält man stets drei Transformationen, von denen die dritte durch Ausführung der beiden ersten nach einander entsteht.

Hat man daher $\infty^r$ solche Transformationen der einen Kategorie, welche eine $r$-gliedrige continuirliche Gruppe bilden, so bilden die $\infty^r$ entsprechenden Transformationen der andern Kategorie ebenfalls eine $r$-gliedrige Gruppe, welche augenscheinlich mit der ersten holoedrisch isomorph ist.

Jedenfalls brauchen wir die folgenden Untersuchungen nur für Gruppen von homogenen Berührungstransformationen bis ins Einzelne durchzuführen, die Uebertragung auf die Gruppen von nicht homogenen hat dann nicht die geringste Schwierigkeit.

Ferner ist noch Folgendes klar: Jede Untergruppe einer $r$-gliedrigen Gruppe von Berührungstransformationen besteht wieder aus Berührungstransformationen. Wird diese Bemerkung auf die eingliedrigen Untergruppen der betreffenden Gruppe angewendet, so ergiebt sich (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-14-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-255}{S.~255}}), dass die Gruppe von $r$ unabhängigen infinitesimalen \textit{Berührungs}transformationen erzeugt ist. Umgekehrt leuchtet ein, dass eine $r$-gliedrige Gruppe, welche von $r$ unabhängigen infinitesimalen Berührungstransformationen erzeugt ist, aus lauter Berührungstransformationen besteht.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{76}

Jede $r$-gliedrige Gruppe von homogenen Berührungstransformationen in $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ enthält $r$ unabhängige infinitesimale homogene Berührungstransformationen: $(H_1 f) \cdots (H_r f)$. Die $r$ charakteristischen Functionen: $H_1 \cdots H_r$ dieser infinitesimalen Transformationen sind in den $p$ homogen und sind nach \mbox{\hyperlink{lie-tg-II-de-Kap-14}{Kap.~14}}, \mbox{\hyperlink{lie-tg-II-de-Kap-14-Satz-10}{Satz~10}}, \mbox{\hyperlink{lie-tg-II-de-S-264}{S.~264}} durch keine lineare Relation: $\varepsilon_1 H_1 + \cdots + \varepsilon_r H_r = 0$ mit constanten Coefficienten verknüpft.

Es leuchtet ein, dass die charakteristische Function der allgemeinen infinitesimalen Transformation: $e_1 (H_1 f) + \cdots + e_r (H_r f)$ unsrer Gruppe die Form: $e_1 H_1 + \cdots + e_r H_r$ besitzt. Schreiben wir ferner für einen Augenblick $A_\varkappa f$ an Stelle von $(H_\varkappa f)$, so bestehen nach Abschnitt I, Theorem 22, S. 150 Relationen von der Form:
\Folio{300}{Kapitel 18}{lie-II-later}{\PrintNumber{300}{300}}\[
A_i A_\varkappa f - A_\varkappa A_i f = \sum_1^r {}^s c_{i\varkappa s} A_s f.
\]
Nun ist:
\[
A_i A_\varkappa f - A_\varkappa A_i f = \bigl(H_i (H_\varkappa f)\bigr) - \bigl(H_\varkappa (H_i f)\bigr) = \bigl((H_i H_\varkappa) f\bigr);
\]
also erhalten jene Relationen die Gestalt:
\[
\bigl((H_i H_\varkappa) f\bigr) = \sum_1^r {}^s c_{i\varkappa s} (H_s f),
\]
wofür wir auch schreiben können:
\[
\left( (H_i H_\varkappa) - \sum_1^r {}^s c_{i\varkappa s} H_s, \, f \right) \equiv 0.
\]
Hieraus aber lässt sich schliessen (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-14}{Kap.~14}}, \mbox{\hyperlink{lie-tg-II-de-S-264}{S.~264}}), dass die charakteristischen Functionen: $H_1 \cdots H_r$ in den folgenden Beziehungen stehen:
\hypertarget{lie-tg-II-de-Kap-18-Eq-1}{}
\begin{equation}\tag{1}
\left\{\begin{gathered}
(H_i H_\varkappa) = \sum_1^r {}^s c_{i\varkappa s} H_s \\
\range{i, \varkappa = 1 \cdots r}.
\end{gathered}\right.
\end{equation}

Sind umgekehrt $(H_1 f) \cdots (H_r f)$ solche unabhängige infinitesimale homogene Berührungstransformationen, deren charakteristische Functionen $H_1 \cdots H_r$ in Beziehungen von der Form \hyperlink{lie-tg-II-de-Kap-18-Eq-1}{(1)} stehen, so erzeugen sie augenscheinlich eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen.

Demnach gilt das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{49} \gesperrt{\textit{Sollen $r$ infinitesimale homogene Berührungstransformationen: $(H_1 f) \cdots (H_r f)$ in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen erzeugen, so ist nothwendig und hinreichend, dass die $r$ charakteristischen Functionen $H_1 \cdots H_r$ durch keine lineare Relation: $\varepsilon_1 H_1 + \cdots + \varepsilon_r H_r = 0$ mit constanten Coefficienten verknüpft sind, dass sie dagegen in Beziehungen von der Form:}}
\begin{equation}\tag{1}
\left\{\begin{gathered}
(H_i H_\varkappa) = \sum_1^r {}^s c_{i\varkappa s} H_s \\
\range{i, \varkappa = 1 \cdots r}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{stehen. Jede $r$-gliedrige Gruppe von homogenen Berührungstransformationen ist von $r$ derartigen infinitesimalen homogenen Berührungstransformationen: $(H_1 f) \cdots (H_r f)$ erzeugt; die}}
\Folio{301}{Kapitel 18}{lie-II-later}{\PrintNumber{301}{301}}\gesperrt{\textit{charakteristische Function der allgemeinen infinitesimalen Transformation der betreffenden Gruppe lautet:}}
\[
e_1 H_1 + \cdots + e_r H_r.\text{\EDMark{fn88}{*)}}
\]\PrintNote{fn88}{301\,*)}{\gesperrt{Lie}, Math. Ann. Bd. VIII; Göttinger Nachrichten, December 1874; Archiv for Mathematik Bd. I, Christiania 1876.}

Der Kürze wegen werden wir in Zukunft auch \textit{von der $r$-gliedrigen Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen} reden oder auch, wo kein Missverständniss zu befürchten steht, einfach \textit{von der $r$-gliedrigen Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$.}

Ist: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen, so kann man sich die Aufgabe stellen, die charakteristischen Functionen der infinitesimalen Transformationen aller Untergruppen zu bestimmen, welche in dieser $r$-gliedrigen Gruppe enthalten sind. Zur Erledigung dieser Aufgabe ist nur die Auflösung algebraischer Gleichungen erforderlich; das folgt unmittelbar aus dem Theorem~33, S.~210 des Abschnitts I, denn die betreffende Aufgabe kommt einfach darauf hinaus, alle Untergruppen der $r$-gliedrigen Gruppe: $(H_1 f) \cdots (H_r f)$ zu bestimmen.

Die Constanten $c_{i\varkappa s}$, welche in den Gleichungen \hyperlink{lie-tg-II-de-Kap-18-Eq-1}{(1)} auftreten, sind durch die Relationen:
\hypertarget{lie-tg-II-de-Kap-18-Eq-2}{}
\begin{equation}\tag{2}
\left\{\begin{gathered}
\sum_1^r {}^\nu (c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu \varkappa s}) = 0 \\
\range{i, \varkappa, j, s = 1 \cdots r}
\end{gathered}\right.
\end{equation}
verknüpft. Man kann diese Relationen entweder durch Bildung der bekannten Identität zwischen je drei der infinitesimalen Transformationen: $A_\varkappa f = (H_\varkappa f)$ herleiten oder durch Bildung der Identität zwischen je drei der charakteristischen Functionen: $H_1 \cdots H_r$.

Das System der $c_{i\varkappa s}$ in den Gleichungen \hyperlink{lie-tg-II-de-Kap-18-Eq-1}{(1)} bestimmt gerade so wie bei den Gruppen von Punkttransformationen die \textit{Zusammensetzung} der Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$; setzt man nämlich: $(H_\varkappa f) = A_\varkappa f$, so ziehen die Gleichungen: $(H_i H_\varkappa) = \sum c_{i\varkappa s} H_s$ die Relationen:
\[
A_i A_\varkappa f - A_\varkappa A_i f = \sum_1^r {}^s c_{i\varkappa s} A_s f
\]
nach sich. Hieraus geht hervor, dass die \textit{adjungirte Gruppe} der Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ die gewöhnliche Form:
\[
E_\mu f = \sum_{\varkappa j}^{1 \cdots r} c_{j\mu\varkappa} e_j \frac{\partial f}{\partial e_\varkappa} \range{\mu = 1 \cdots r}
\]
besitzt.

\Folio{302}{Kapitel 18}{lie-II-later}{\PrintNumber{302}{302}}
Ferner sind (vgl. Abschn. I, S. 291) zwei $r$-gliedrige Gruppen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und $K_1(x,\allowbreak{} p) \allowbreak{}\cdots K_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen dann und nur dann \textit{gleichzusammengesetzt} oder \textit{holoedrisch isomorph}, wenn es in der zweiten Gruppe $r$ solche unabhängige infinitesimale Transformationen:
\begin{gather*}
(K'_j f) = g_{j1} (K_1 f) + \cdots + g_{jr} (K_r f) \\
\range{j = 1 \cdots r}
\end{gather*}
giebt, dass mit den Relationen:
\[
\bigl(H_i (H_j f)\bigr) - \bigl(H_j (H_i f)\bigr) = \sum_1^r {}^s c_{ijs} (H_s f)
\]
zugleich die ebenso gestalteten:
\[
\bigl(K'_i (K'_j f)\bigr) - \bigl(K'_j (K'_i f)\bigr) = \sum_1^r {}^s c_{ijs} (K'_s f)
\]
stattfinden. Das aber können wir jetzt folgendermassen ausdrücken:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{18}{1} \textit{Zwei $r$-gliedrige Gruppen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und $K_1(x,\allowbreak{} p) \allowbreak{}\cdots K_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen sind dann und nur dann gleichzusammengesetzt, wenn es möglich ist, $r$ solche durch keine lineare homogene Relation verknüpfte charakteristische Functionen:}
\[
K'_j = \sum_1^r {}^i g_{ji} \mathbin{.} K_i(x, p) \range{j = 1 \cdots r}
\]
\textit{anzugeben, dass zu gleicher Zeit die Relationen:}
\[
(H_i H_j) = \sum_1^r {}^s c_{ijs} H_s \range{i, j = 1 \cdots r}
\]
\textit{und:}
\[
(K_i K_j) = \sum_1^r c_{ijs} K_s \range{i, j = 1 \cdots r}
\Sic{2-K097}\]
\textit{bestehen, beide Male mit denselben Constanten $c_{ijs}$.}

Wählt man die $r^2$ Constanten $g_{ji}$ in allgemeinster Weise so, dass den Bedingungen dieses Satzes genügt wird und ordnet man jeder charakteristischen Function: $e_1 H_1 + \cdots + e_r H_r$ die Function: $e_1 K'_1 + \cdots + e_r K'_r$ zu, so erhält man augenscheinlich die beiden Gruppen: $H_1 \cdots H_r$ und $K_1 \cdots K_r$ in allgemeinster Weise holoedrisch isomorph auf einander bezogen.

Soll die $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen eine invariante Untergruppe der $(r + m)$-gliedrigen Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_{r+m}(x,\allowbreak{} p)$ sein, so ist nach Abschn. I,
\Folio{303}{Kapitel 18}{lie-II-later}{\PrintNumber{303}{303}}Theorem~47, S.~261 nothwendig und hinreichend, dass Relationen von der Form:
\begin{gather*}
\bigl(H_\varkappa(H_{r+\mu} f)\bigr) - \bigl(H_{r+\mu}(H_\varkappa f)\bigr) = \sum_{1}^{r}{}^{s} c_{\varkappa, r+\mu, s} (H_s f) \\
\range{\varkappa = 1 \cdots r, \quad \mu = 1 \cdots m}
\end{gather*}
bestehen. Hieraus ergiebt sich in bekannter Weise der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{18}{2} \textit{Die $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen ist dann und nur dann eine invariante Untergruppe der $(r + m)$-gliedrigen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_{r+m}(x,\allowbreak{} p)$, wenn Relationen von der Form:}
\begin{gather*}
(H_\varkappa H_{r+\mu}) = c_{\varkappa, r+\mu, 1} H_1 + \cdots + c_{\varkappa, r+\mu, r} H_r \\
\range{\varkappa = 1 \cdots r, \quad \mu = 1 \cdots m}
\end{gather*}
\textit{bestehen.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{77}

Ist: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen, so werden unter den $r$ \textit{Functionen}: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ eine gewisse Anzahl, etwa gerade $m$ von einander unabhängige vorhanden sein. Wir wollen annehmen, dass $H_1 \cdots H_m$ von einander unabhängig sind, während $H_{m+1} \cdots H_r$ sich durch $H_1 \cdots H_m$ allein ausdrücken lassen:
\hypertarget{lie-tg-II-de-Kap-18-Eq-3}{}
\begin{equation}
H_{m+\varkappa} \equiv \Omega_{m+\varkappa}(H_1 \cdots H_m) \range{\varkappa = 1 \cdots r - m}. \tag{3}
\end{equation}
Unter diesen Voraussetzungen liefern die Gleichungen \hyperlink{lie-tg-II-de-Kap-18-Eq-1}{(1)} zwischen $H_1 \cdots H_m$ die folgenden Beziehungen:
\hypertarget{lie-tg-II-de-Kap-18-Eq-4}{}
\begin{equation}
\left\{\begin{gathered}
(H_\mu H_\nu) = \sum_{1}^{m}{}^{s} c_{\mu\nu s} H_s + \sum_{1}^{r-m}{}^{\varkappa} c_{\mu\nu, m+\varkappa} \Omega_{m+\varkappa}(H_1 \cdots H_m) \\
\range{\mu, \nu = 1 \cdots m},
\end{gathered}\right. \tag{4}
\end{equation}
mit andern Worten: $H_1 \cdots H_m$ bestimmen eine $m$-gliedrige, natürlich homogene \textit{Functionengruppe}, welcher auch $H_{m+1} \cdots H_r$ angehören. Das giebt den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{18}{3} \textit{Zu jeder $r$-gliedrigen Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen gehört eine ganz bestimmte homogene \gesperrt{Functionengruppe}.}\EDNote{fn89}{303}{*)}{Archiv for Mathematik Bd. 1, Christiania 1876.} \textit{Dieselbe ist durch die Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bestimmt und enthält die charakteristischen Functionen aller infinitesimalen Transformationen der $r$-gliedrigen Gruppe. Ihre Gliederzahl ist gleich der Anzahl der von einander unabhängigen unter den Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$.}

\Folio{304}{Kapitel 18}{lie-II-later}{\PrintNumber{304}{304}}
Zum Unterschied von der Functionengruppe, welche durch die Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bestimmt ist, werden wir im Folgenden die $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen als die \textit{Transformationsgruppe}: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bezeichnen.

Sind die $c_{i\varkappa s}$ gegeben und die Form der Relationen $H_{m+\varkappa} - \Omega_{m+\varkappa} = 0$ bekannt, so kann der \textit{Typus} (vgl. \mbox{\hyperlink{lie-tg-II-de-S-227}{S.~227}}) der betreffenden homogenen Functionengruppe ohne Weiteres angegeben werden.

Die \textit{Invarianten} der Transformationsgruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ sind (Abschnitt I, S. 215) diejenigen Functionen der $x, p$, welche die $r$ infinitesimalen Transformationen: $(H_1 f) \cdots (H_r f)$ gestatten, sie sind also die gemeinsamen Lösungen der $r$ linearen partiellen Differentialgleichungen:
\[
(H_1 f) = 0, \cdots (H_r f) = 0
\]
in den Veränderlichen $x, p$. Sind wie oben $H_1 \cdots H_m$ von einander unabhängig, während $H_{m+1} \cdots H_r$ sich durch $H_1 \cdots H_m$ allein ausdrücken, so reduciren sich diese Gleichungen auf die $m$ von einander unabhängigen:
\[
(H_1 f) = 0, \cdots (H_m f) = 0,
\]
welche nach \mbox{\hyperlink{lie-tg-II-de-Thm-19}{Theorem~19}}, \mbox{\hyperlink{lie-tg-II-de-S-183}{S.~183}} ein $m$-gliedriges vollständiges System bilden. Die Lösungen dieses vollständigen Systems bilden aber nach \mbox{\hyperlink{lie-tg-II-de-Thm-20}{Theorem~20}}, \mbox{\hyperlink{lie-tg-II-de-S-184}{S.~184}} die Polargruppe der $m$-gliedrigen Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$, also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{50} \gesperrt{\textit{Die Invarianten der $r$-gliedrigen Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen sind die Functionen der Polargruppe, welche zu der durch die Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bestimmten Functionengruppe gehört.}}

Insbesondere ergiebt sich:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{18}{4} \textit{Diejenigen Invarianten der $r$-gliedrigen Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen, welche in den $p$ homogen von nullter Ordnung sind, lassen sich auch definiren als die Functionen nullter Ordnung der Polargruppe, welche zu der durch die Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bestimmten Functionengruppe gehört.}

Fragt man nach allen denjenigen Invarianten der Transformationsgruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$, welche der Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ selbst angehören, so wird zu antworten sein: es sind die ausgezeichneten Functionen der Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$. Giebt es unter diesen Invarianten solche von nullter Ordnung in den $p$, so sind das natürlich die ausgezeichneten Functionen nullter Ordnung jener Functionengruppe.

\Folio{305}{Kapitel 18}{lie-II-later}{\PrintNumber{305}{305}}
Will man den Begriff der \textit{Transitivität} auf die Gruppen von homogenen Berührungstransformationen übertragen, so kann man sich auf zwei verschiedene Standpunkte stellen.

\textit{Erstens} kann man die $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen dann als transitiv bezeichnen, wenn sie die Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ transitiv transformirt. In diesem Falle ist zur Transitivität nothwendig und hinreichend, dass die Gruppe keine Invarianten besitzt oder, was auf dasselbe hinauskommt, dass es unter den Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ gerade $2n$ von einander unabhängige giebt.

\textit{Zweitens} kann man die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ dann als transitiv bezeichnen, wenn sie die Veränderlichen:
\[
x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}
\]
transitiv transformirt. Für diese Auffassung ist zur Transitivität nothwendig und hinreichend, dass die Gruppe keine Invarianten nullter Ordnung besitzt, das heisst, die Polargruppe der Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ darf keine Functionen nullter Ordnung enthalten.

Ueberall da, wo man darauf Gewicht legt, dass man es mit einer Gruppe von homogenen \textit{Berührungstransformationen} der Mannigfaltigkeit $x_1 \cdots x_n$ zu thun hat, wird man der zweiten Definition der Transitivität den Vorzug geben. Denn unter diesen Umständen kommt es einem nur darauf an, wie die Elemente:
\[
x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}
\]
des $n$-fach ausgedehnten Punktraumes: $x_1 \cdots x_n$ transformirt werden und man wird naturgemäss eine Gruppe dann transitiv nennen, wenn sie jedes Element von allgemeiner Lage in jedes andere überführt, wenn sie also keine Invariante nullter Ordnung besitzt. Hat sie andrerseits gerade $l$ unabhängige Invarianten nullter Ordnung:
\[
N_1\left(x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}\right) \cdots N_l\left(x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}\right),
\]
so zerlegt sie die Schaar aller $\infty^{2n-1}$ Elemente des Raumes $x_1 \cdots x_n$ in $\infty^{l}$ einzeln invariante Schaaren: $N_1(x,\allowbreak{} p) = a_1,\allowbreak{} \allowbreak{}\cdots N_l(x,\allowbreak{} p) = a_l$ von je $\infty^{2n-l-1}$ Elementen und die Gruppe ist intransitiv.

Etwas anders gestaltet sich die Sache, wenn man die Begriffe der \textit{Primitivität} und der \textit{Imprimitivität} auf die Gruppen von homogenen Berührungstransformationen übertragen will.

Da nämlich (\mbox{\hyperlink{lie-tg-II-de-S-137}{S.~137}}) jede homogene Berührungstransformation in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ die lineare partielle Differentialgleichung:
\hypertarget{lie-tg-II-de-Kap-18-Eq-5}{}
\begin{equation}
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} = 0 \tag{5}
\end{equation}
invariant lässt, so transformirt überhaupt jede $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ die Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ imprimitiv, indem sie schon die Veränderlichen:
\Folio{306}{Kapitel 18}{lie-II-later}{\PrintNumber{306}{306}}\[
x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}
\]
unter einander transformirt. In Folge dessen hat es bei einer Gruppe von homogenen Berührungstransformationen nur dann einen Sinn von „Primitivität“ zu reden, wenn sie die Veränderlichen:
\[
x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}
\]
primitiv transformirt, wenn sie also in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ kein zwei- oder mehrgliedriges vollständiges System invariant lässt, welches die Gleichung \hyperlink{lie-tg-II-de-Kap-18-Eq-5}{(5)} umfasst. Ist eine Gruppe von homogenen Berührungstransformationen nicht in diesem Sinne primitiv, so wird sie als imprimitiv zu bezeichnen sein.

Um Missverständnisse zu vermeiden, empfiehlt es sich, jedesmal ausdrücklich zu sagen, in welchem Sinne man die Begriffe Transitivität und Primitivität auf eine Gruppe von homogenen Berührungstransformationen anwendet.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{78}

Es sei: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen. Führt man in diese Gruppe vermöge einer homogenen Berührungstransformation:
\[
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \range{i = 1 \cdots n}
\]
die neuen Veränderlichen: $y_1 \allowbreak{}\cdots y_n,\allowbreak{} q_1 \allowbreak{}\cdots q_n$ ein, so erhält man eine neue $r$-gliedrige Gruppe von homogenen Berührungstransformationen. Verwandeln sich: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bei Einführung der $y, q$ bezüglich in: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$, so gehen nach \mbox{\hyperlink{lie-tg-II-de-S-267}{S.~267}} die infinitesimalen Transformationen: $(H_1 f)_{xp} \cdots (H_r f)_{xp}$ bezüglich über in: $(K_1 f)_{yq} \cdots (K_r f)_{yq}$ und das sind dann unabhängige infinitesimale Transformationen der neuen Gruppe. Mithin lautet die charakteristische Function der allgemeinen infinitesimalen Transformation unsrer neuen Gruppe: $e_1 K_1(y,\allowbreak{} q) + \cdots + e_r K_r(y,\allowbreak{} q)$ oder, wie wir uns auch ausdrücken können:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{18}{5} \textit{Führt man in eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen vermöge einer homogenen Berührungstransformation:}
\[
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \range{i = 1 \cdots n}
\]
\textit{die neuen Veränderlichen: $y_1 \allowbreak{}\cdots y_n,\allowbreak{} q_1 \allowbreak{}\cdots q_n$ ein, so bekommt man eine neue $r$-gliedrige Gruppe: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ von homogenen Berührungstransformationen; die charakteristischen Functionen: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ dieser neuen Gruppe werden dadurch erhalten, dass man in die charakteristischen Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ der ursprünglichen Gruppe die neuen Veränderlichen $y, q$ einführt.}

\Folio{307}{Kapitel 18}{lie-II-later}{\PrintNumber{307}{307}}
\gesperrt{Beispiel}. Führt man in die allgemeine projective Gruppe:
\[
p_i, \quad x_i p_\varkappa, \quad x_i \sum_{1}^{n}{}^{\varkappa} x_\varkappa p_\varkappa
\]
die neuen Veränderlichen $x', p'$ vermöge der Berührungstransformation:
\[
x'_i = -\frac{p_i}{\sum x_\varkappa p_\varkappa}, \qquad p'_i = x_i \sum_{1}^{n}{}^{\varkappa} x_\varkappa p_\varkappa
\]
ein, so bekommt man (s. \mbox{\hyperlink{lie-tg-II-de-S-268}{S.~268}}) wiederum die allgemeine projective Gruppe. Hierbei geht jede Untergruppe der allgemeinen projectiven Gruppe in eine Untergruppe derselben über. Zwei solche projective Gruppen nennen wir \textit{dualistische} Gruppen. Die zu einer linearen homogenen Gruppe gehörige dualistische Gruppe ist selbst eine lineare homogene Gruppe. So z. B. ist die zu der \textit{adjungirten Gruppe} einer beliebigen Transformationsgruppe gehörige \textit{dualistische} Gruppe ebenfalls eine lineare homogene Gruppe.

Nach \mbox{\hyperlink{lie-tg-II-de-Kap-18-Satz-3}{Satz~3}}, \mbox{\hyperlink{lie-tg-II-de-S-303}{S.~303}} ist der $r$-gliedrigen Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen eine ganz bestimmte homogene Functionengruppe: $H_1 \cdots H_m$ zugeordnet, welcher alle $r$ Functionen: $H_1 \cdots H_r$ angehören. Wir wollen annehmen, dass:
\begin{gather*}
X_1(x, p) \cdots X_\lambda(x, p), \quad P_1(x, p) \cdots P_\mu(x, p) \\
\range{\lambda + \mu \leqq r}
\end{gather*}
eine kanonische Form dieser Functionengruppe ist; ferner mögen:
\[
X_{\lambda+1}(x, p) \cdots X_n(x, p), \quad P_{\mu+1}(x, p) \cdots P_n(x, p)
\]
solche Functionen sein, dass: $X_1 \allowbreak{}\cdots X_n,\allowbreak{} P_1 \allowbreak{}\cdots P_n$ eine $2n$-gliedrige kanonische homogene Functionengruppe wird.

Führen wir unter den gemachten Voraussetzungen vermöge der homogenen Berührungstransformation:
\[
y_i = X_i(x, p), \quad q_i = P_i(x, p) \range{i = 1 \cdots n}
\]
an Stelle der $x, p$ die neuen Veränderlichen $y_1 \allowbreak{}\cdots y_n,\allowbreak{} q_1 \allowbreak{}\cdots q_n$ ein, so werden $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ augenscheinlich Functionen von $y_1 \allowbreak{}\cdots y_\lambda,\allowbreak{} q_1 \allowbreak{}\cdots q_\mu$ allein:
\[
H_\varkappa(x, p) = \Omega_\varkappa(y_1 \cdots y_\lambda, q_1 \cdots q_\mu) \range{\varkappa = 1 \cdots r}
\]
und die infinitesimalen Transformationen: $(H_\varkappa f)_{xp}$ unsrer $r$-gliedrigen Gruppe nehmen daher die folgende Gestalt an:
\begin{gather*}
(H_\varkappa f)_{xp} = (\Omega_\varkappa f)_{yq} = \sum_{1}^{\mu}{}^{j} \frac{\partial \Omega_\varkappa}{\partial q_j} \frac{\partial f}{\partial y_j} - \sum_{1}^{\lambda}{}^{i} \frac{\partial \Omega_\varkappa}{\partial y_i} \frac{\partial f}{\partial q_i} \\
\range{\varkappa = 1 \cdots r}.
\end{gather*}
\Folio{308}{Kapitel 18}{lie-II-later}{\PrintNumber{308}{308}}Hieraus lässt sich erkennen, welche Form die endlichen Gleichungen unsrer Gruppe in den neuen Veränderlichen erhalten. Ist nämlich $\mu \geqq \lambda$, so besitzen diese endlichen Gleichungen die Form:
\hypertarget{lie-tg-II-de-Kap-18-Eq-6}{}
\begin{equation}\tag{6}
\left\{
\begin{aligned}
&y_i' = \Phi_i(y_1 \cdots y_\lambda, q_1 \cdots q_\mu, a_1 \cdots a_r) \\
&q_i' = \Psi_i(y_1 \cdots y_\lambda, q_1 \cdots q_\mu, a_1 \cdots a_r) \\
&\quad \range{i = 1 \cdots \lambda} \\
&y_{\lambda+1}' = y_{\lambda+1} + \Xi_1(y_1 \cdots y_\lambda, q_1 \cdots q_\mu, a_1 \cdot\cdot a_r) \\
&\ \cdot \quad \cdot \quad \cdot \\
&y_\mu' = y_\mu + \Xi_{\mu-\lambda}(y_1 \cdots y_\lambda, q_1 \cdots q_\mu, a_1 \cdots a_r) \\
&q_{\lambda+1}' = q_{\lambda+1}, \cdots q_\mu' = q_\mu \\
&y_{\mu+1}' = y_{\mu+1}, \cdots y_n' = y_n \\
&q_{\mu+1}' = q_{\mu+1}, \cdots q_n' = q_n.
\end{aligned}
\right.
\end{equation}
Im Falle $\lambda > \mu$ ist die Form der endlichen Gleichungen ganz ähnlich und braucht wohl nicht besonders hingeschrieben zu werden.

Wir sahen oben (\mbox{\hyperlink{lie-tg-II-de-S-304}{S.~304}}), dass die Transformationsgruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ alle Functionen der Polargruppe invariant lässt, welche zu der homogenen Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ gehört. In der Form \hyperlink{lie-tg-II-de-Kap-18-Eq-6}{(6)} der Transformationsgruppe ist die Invarianz der Functionen der Polargruppe augenscheinlich, denn ist $\mu \geqq \lambda$, so erhält die Polargruppe der Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ in den Veränderlichen $y, q$ die Gestalt: $q_{\lambda+1} \allowbreak{}\cdots q_\mu,\allowbreak{} q_{\mu+1} \allowbreak{}\cdots q_n,\allowbreak{} y_{\mu+1} \allowbreak{}\cdots y_n$.

Ausserdem mag noch bemerkt werden, dass die Form der Functionen $\Phi, \Psi, \Xi$ in den Gleichungen \hyperlink{lie-tg-II-de-Kap-18-Eq-6}{(6)} durch $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und durch die gewählte kanonische Form: $X_1(x,\allowbreak{} p) \allowbreak{}\cdots X_\lambda(x,\allowbreak{} p),\allowbreak{} P_1(x,\allowbreak{} p) \allowbreak{}\cdots P_\mu(x,\allowbreak{} p)$ der Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ vollständig bestimmt ist.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{79}

Ist: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ und: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ eine ebensolche Gruppe in den Veränderlichen $y_1 \allowbreak{}\cdots y_n,\allowbreak{} q_1 \allowbreak{}\cdots q_n$ und giebt es eine homogene Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-18-Eq-7}{}
\begin{equation}\tag{7}
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \range{i = 1 \cdots n},
\end{equation}
welche die endlichen Transformationen der ersten Gruppe in die der zweiten überführt, so heissen die beiden Gruppen \textit{ähnlich vermöge der homogenen Berührungstransformation} \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)}.

Sollen die beiden Gruppen: $H_1 \cdots H_r$ und $K_1 \cdots K_r$ vermöge der homogenen Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)} ähnlich sein, so ist nach
\Folio{309}{Kapitel 18}{lie-II-later}{\PrintNumber{309}{309}}Abschnitt I, Theorem 61, S. 329 nothwendig und hinreichend, dass die $r$ infinitesimalen Transformationen: $(H_1 f)_{xp} \cdots (H_r f)_{xp}$ der ersten Gruppe bei Ausführung der Transformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)} in $r$ infinitesimale Transformationen der Gruppe: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ übergehen. Nach dem auf \mbox{\hyperlink{lie-tg-II-de-S-267}{S.~267}} Gesagten ergiebt sich daher das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{51} \gesperrt{\textit{Zwei $r$-gliedrige Gruppen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ von homogenen Berührungstransformationen in $2n$ Veränderlichen sind dann und nur dann durch homogene Berührungstransformation mit einander ähnlich, wenn es eine homogene Berührungstransformation:}}
\begin{equation}\tag{7}
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \range{i = 1 \cdots n}
\end{equation}
\gesperrt{\textit{giebt, vermöge deren jedes $H_i(x, p)$ die Form: $g_{i1} K_1(y,\allowbreak{} q) + \cdots + g_{ir} K_r(y,\allowbreak{} q)$ erhält, wo die $g_{ij}$ Constanten bezeichnen.}}\EDNote{fn90}{309}{*)}{Vgl. \gesperrt{Lie}, Math. Ann. Bd. VIII, S. 303; Göttinger Nachrichten, December 1874; Archiv for Mathematik, Bd. 1, S. 185, Christiania 1876.}

Sind die beiden Gruppen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ in dem angegebenen Sinne mit einander ähnlich und setzt man:
\begin{gather*}
g_{i1} K_1(y, q) + \cdots + g_{ir} K_r(y, q) = K_i'(y, q) \\
\range{i = 1 \cdots r},
\end{gather*}
so gehen die Relationen:
\[
(H_i H_j)_{xp} = \sum_1^r{}^s c_{ijs} H_s
\]
wegen des invarianten Charakters des Klammersymbols bei Ausführung der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)} über in:
\[
(K_i' K_j')_{yq} = \sum_1^r{}^s c_{ijs} K_s'.
\]
Das stimmt mit dem Theoreme~62, S.~330 des Abschnitts I, nach welchem nur solche Gruppen mit einander ähnlich sein können, welche gleichzusammengesetzt sind.

Von grosser Wichtigkeit ist es natürlich, entscheiden zu können, ob zwei vorgelegte $r$-gliedrige Gruppen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ von homogenen Berührungstransformationen vermöge einer homogenen Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)} mit einander ähnlich sind. Wir werden jetzt zeigen, wie man das entscheiden kann, setzen aber dabei voraus, dass die beiden Gruppen gleichzusammengesetzt sind, denn wären sie das nicht, so würde die Aehnlichkeit von vornherein ausgeschlossen sein.

\Folio{310}{Kapitel 18}{lie-II-later}{\PrintNumber{310}{310}}
Bestehen die Relationen:
\[
(H_i H_j)_{xp} = \sum_1^r{}^s c_{ijs} H_s,
\]
so wählen wir zunächst in allgemeinster Weise $r^2$ solche Constanten $g_{ij}$ mit nicht verschwindender Determinante, dass die $r$ charakteristischen Functionen:
\begin{gather*}
K_i' = g_{i1} K_1(y, q) + \cdots + g_{ir} K_r(y, q) \\
\range{i = 1 \cdots r}
\end{gather*}
durch die Relationen:
\[
(K_i' K_j')_{yq} = \sum_1^r{}^s c_{ijs} K_s'
\]
mit denselben Constanten $c_{ijs}$ verknüpft sind. Anders ausgedrückt: Wir beziehen die Gruppe: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ in allgemeinster Weise holoedrisch isomorph auf die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$. Nunmehr kommt es blos darauf an, ob es möglich ist, die in den $g_{ij}$ enthaltenen willkürlichen Elemente derart zu specialisiren, dass es eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)} giebt, welche $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bezüglich in $K_1'(y,\allowbreak{} q) \allowbreak{}\cdots K_r'(y,\allowbreak{} q)$ verwandelt. Diese Frage aber lässt sich auf Grund der Entwickelungen des \mbox{\hyperlink{lie-tg-II-de-Par-60}{§~60}}, \mbox{\hyperlink{lie-tg-II-de-S-227}{S.~227}} ff. erledigen.

Sind nämlich etwa $H_1 \cdots H_m$ unabhängige Functionen von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$, während $H_{m+1} \cdots H_r$ sich durch $H_1 \cdots H_m$ allein ausdrücken lassen:
\[
H_{m+j} \equiv \Omega_{m+j}(H_1 \cdots H_m) \range{j = 1 \cdots r - m},
\]
so bestimmen $H_1 \cdots H_m$ eine $m$-gliedrige homogene Functionengruppe, welcher auch $H_{m+1} \cdots H_r$ angehören. Soll es nun eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)} geben, welche $H_1 \cdots H_r$ in $K_1' \cdots K_r'$ überführt, so muss es möglich sein, die in den $g_{ij}$ enthaltenen willkürlichen Elemente so zu specialisiren, dass $K_1' \cdots K_m'$ unabhängige Functionen von $y_1 \allowbreak{}\cdots y_n,\allowbreak{} q_1 \allowbreak{}\cdots q_n$ werden und eine $m$-gliedrige homogene Functionengruppe bestimmen, welcher auch $K_{m+1}' \cdots K_r'$ angehören und zwar müssen sich $K_{m+1}' \cdots K_r'$ genau so durch $K_1' \cdots K_m'$ ausdrücken, wie $H_{m+1} \cdots H_r$ durch $H_1 \cdots H_m$, das heisst, es muss sein:
\[
K_{m+j}' \equiv \Omega_{m+j}(K_1' \cdots K_m') \range{j = 1 \cdots r - m}.
\]

Diese nothwendigen Bedingungen sind aber auch für das Vorhandensein einer Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)} von der verlangten Beschaffenheit hinreichend. Sind sie nämlich erfüllt, so stehen $H_1 \cdots H_m$ in den Beziehungen:
\begin{gather*}
(H_\mu H_\nu)_{xp} = \sum_1^m{}^s c_{\mu\nu s} H_s + \sum_1^{r-m}{}^j c_{\mu\nu, m+j} \Omega_{m+j}(H_1 \cdots H_m) \\
\range{\mu, \nu = 1 \cdots m}
\end{gather*}
\Folio{311}{Kapitel 18}{lie-II-later}{\PrintNumber{311}{311}}und $K_1' \cdots K_m'$ stehen in den Beziehungen:
\begin{gather*}
(K_\mu' K_\nu')_{yq} = \sum_1^m{}^s c_{\mu\nu s} K_s' + \sum_1^{r-m}{}^j c_{\mu\nu, m+j} \Omega_{m+j}(K_1' \cdots K_m') \\
\range{\mu, \nu = 1 \cdots m};
\end{gather*}
da nun $H_1 \cdots H_m$ sämmtlich homogen von erster Ordnung in $p_1 \cdots p_n$ sind und $K_1' \cdots K_m'$ homogen von erster Ordnung in $q_1 \cdots q_n$, so giebt es nach \mbox{\hyperlink{lie-tg-II-de-Thm-34}{Theorem~34}}, \mbox{\hyperlink{lie-tg-II-de-S-229}{S.~229}} sicher eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)}, welche $H_1 \cdots H_m$ bezüglich in $K_1' \cdots K_m'$ verwandelt, diese aber führt zu gleicher Zeit: $H_{m+1} \cdots H_r$ über in $K_{m+1}' \cdots K_r'$, erfüllt also alle gestellten Forderungen. Damit haben wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{52} \gesperrt{\textit{Sollen zwei $r$-gliedrige Gruppen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ von homogenen Berührungstransformationen in $2n$ Veränderlichen durch eine homogene Berührungstransformation:}}
\begin{equation}\tag{7}
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \range{i = 1 \cdots n}
\end{equation}
\gesperrt{\textit{mit einander ähnlich sein, so ist vor allen Dingen nothwendig, dass sie gleichzusammengesetzt sind. Wenn diese Bedingung erfüllt ist, wähle man in allgemeinster Weise $r^2$ solche Constanten $g_{ij}$ mit nicht verschwindender Determinante, dass zwischen $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und zwischen:}}
\[
K_i'(y, q) = g_{i1} K_1(y, q) + \cdots + g_{ir} K_r(y, q) \range{i = 1 \cdots r}
\]
\gesperrt{\textit{Relationen von derselben Form:}}
\[
(H_i H_j)_{xp} = \sum_1^r{}^s c_{ijs} H_s
\]
\gesperrt{\textit{und:}}
\[
(K_i' K_j')_{yq} = \sum_1^r{}^s c_{ijs} K_s'
\]
\gesperrt{\textit{stattfinden. Sind nun etwa $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ von einander unabhängige Functionen, während $H_{m+1} \cdots H_r$ sich durch $H_1 \cdots H_m$ allein ausdrücken lassen:}}
\[
H_{m+\mu} \equiv \Omega_{m+\mu}(H_1 \cdots H_m) \range{\mu = 1 \cdots r - m},
\]
\gesperrt{\textit{so sind die beiden Gruppen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ dann und nur dann in der verlangten Weise mit einander ähnlich, wenn es möglich ist, die in den $g_{ij}$ enthaltenen willkürlichen Elemente derart zu specialisiren, dass $K_1'(y,\allowbreak{} q) \allowbreak{}\cdots K_m'(y,\allowbreak{} q)$ von einander unabhängig werden, während $K_{m+1}' \cdots K_r'$ sich folgendermassen durch $K_1' \cdots K_m'$ allein ausdrücken\EDNote{fn91}{311}{*)}{\gesperrt{Lie}, Archiv for Mathematik, Bd. 1, S. 187, Christiania 1876.}:}}
\[
K_{m+\mu}' \equiv \Omega_{m+\mu}(K_1' \cdots K_m') \range{\mu = 1 \cdots r - m}.
\]

\Folio{312}{Kapitel 18}{lie-II-later}{\PrintNumber{312}{312}}
Aus diesem Theorem ergiebt sich insbesondere, dass die beiden Gruppen: $H_1 \cdots H_r$ und $K_1 \cdots K_r$ jedenfalls nur dann ähnlich sein können, wenn es unter den Functionen: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ genau so viele von einander unabhängige giebt wie unter den Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$. Sind andrerseits die beiden Gruppen wirklich ähnlich, so findet man die allgemeinste homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)}, welche die eine Gruppe in die andere überführt, folgendermassen: Man specialisirt die in den $g_{ij}$ enthaltenen willkürlichen Elemente in allgemeinster Weise derart, dass die Bedingungen des Theorems erfüllt sind und sucht sodann die allgemeinste homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)}, welche $H_1 \cdots H_m$ bezüglich in $K_1' \cdots K_m'$ überführt.

Ein einfaches Beispiel mag zur Erläuterung des eben bewiesenen Theorems dienen. Wir wollen untersuchen, ob die Gruppe:
\[
H_1 = p_1 + p_2, \quad H_2 = x_1 p_1 + x_2 p_2, \quad H_3 = x_1^2 p_1 + x_2^2 p_2
\]
durch eine homogene Berührungstransformation mit der Gruppe:
\[
K_1 = q_1, \quad K_2 = y_1 q_1 + \frac{1}{2} y_2 q_2, \quad K_3 = y_1^2 q_1 + y_1 y_2 q_2
\]
ähnlich ist.

Es bestehen die Relationen:
\[
(H_1 H_2)_{xp} = H_1, \quad (H_1 H_3)_{xp} = 2 H_2, \quad (H_2 H_3)_{xp} = H_3
\]
und ebenso:
\[
(K_1 K_2)_{yq} = K_1, \quad (K_1 K_3)_{yq} = 2 K_2, \quad (K_2 K_3)_{yq} = K_3,
\]
die beiden Gruppen sind also gleichzusammengesetzt. Da überdies $H_1, H_2, H_3$ unabhängige Functionen von $x_1, x_2, p_1, p_2$ sind und $K_1, K_2, K_3$ ebensolche Functionen von $y_1, y_2, q_1, q_2$, so giebt es unsrem Theorem zufolge sicher eine homogene Berührungstransformation, vermöge deren die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-18-Eq-A}{}
\begin{equation}\tag{A}
\left\{
\begin{aligned}
p_1 + p_2 &= q_1 \\
x_1 p_1 + x_2 p_2 &= y_1 q_1 + \frac{1}{2} y_2 q_2 \\
x_1^2 p_1 + x_2^2 p_2 &= y_1^2 q_1 + y_1 y_2 q_2
\end{aligned}
\right.
\end{equation}
identisch bestehen.

Aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-18-Eq-A}{(A)} ergiebt sich durch Auflösung:
\begin{gather*}
y_1 = \frac{x_1\sqrt{p_1} + i x_2\sqrt{p_2}}{\sqrt{p_1} + i\sqrt{p_2}}, \quad q_1 = p_1 + p_2 \\
y_2 q_2 = 2 i (x_1 - x_2)\sqrt{p_1 p_2}.
\end{gather*}
Zur Bestimmung von:
\Folio{313}{Kapitel 18}{lie-II-later}{\PrintNumber{313}{313}}\[
y_2 = \Phi\left(x_1, x_2, \frac{p_1}{p_2}\right)
\]
hat man die Differentialgleichungen:
\[
(q_1, y_2)_{xp} = 0, \quad (y_1 q_1, y_2)_{xp} = 0, \quad (y_2 q_2, y_2)_{xp} = y_2,
\]
durch deren Integration man findet:
\[
y_2 = C \cdot \sqrt{x_1 - x_2} \cdot \frac{\sqrt[4]{p_1 p_2}}{\sqrt{p_1} + i \sqrt{p_2}}.
\]
Endlich wird noch:
\[
q_2 = \frac{2 i}{C} \cdot \sqrt{x_1 - x_2} \cdot \sqrt[4]{p_1 p_2} (\sqrt{p_1} + i \sqrt{p_2})
\]
und damit ist die gesuchte Berührungstransformation vollständig bestimmt.

Bemerkenswerth ist, dass $H_1, H_2, H_3$ auch als eine Gruppe von Punkttransformationen in den Veränderlichen $x_1, x_2$ aufgefasst werden kann und $K_1, K_2, K_3$ als eine ebensolche Gruppe in den Veränderlichen $y_1, y_2$, dass aber diese beiden Gruppen durch keine Punkttransformation:
\[
y_1 = \varphi_1(x_1, x_2), \qquad y_2 = \varphi_2(x_1, x_2)
\]
mit einander ähnlich sind (vgl. Abschn. I, S. 362).

Wir haben bisher den Begriff der Aehnlichkeit nur auf solche Gruppen von homogenen Berührungstransformationen angewendet, welche gleichviele Veränderliche enthalten. Diese Voraussetzung kann fallen gelassen werden. Enthält zum Beispiel die Gruppe: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ nur $2h < 2n$ Veränderliche: $y_1 \allowbreak{}\cdots y_h,\allowbreak{} q_1 \allowbreak{}\cdots q_h$, so kann man $2(n - h)$ Veränderliche $y_{h+1} \allowbreak{}\cdots y_n,\allowbreak{} q_{h+1} \allowbreak{}\cdots q_n$ hinzufügen, welche bei der Gruppe $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ gar nicht, das heisst nur durch die identische Transformation:
\begin{gather*}
y'_{h+1} = y_{h+1}, \cdots y'_n = y_n \\
q'_{h+1} = q_{h+1}, \cdots q'_n = q_n
\end{gather*}
transformirt werden. Ist dann die Gruppe $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ in den $2n$ Veränderlichen: $y_1 \allowbreak{}\cdots y_n,\allowbreak{} q_1 \allowbreak{}\cdots q_n$ mit der Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ durch eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-7}{(7)} ähnlich, so kann man den Begriff der Aehnlichkeit erweitern, indem man auch sagt, dass die Gruppe: $K_1 \cdots K_r$ in den $2h$ Veränderlichen: $y_1 \allowbreak{}\cdots y_h,\allowbreak{} q_1 \allowbreak{}\cdots q_h$ mit der Gruppe: $H_1 \cdots H_r$ in den $2n$ Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ durch eine homogene Berührungstransformation ähnlich ist (vgl. Abschn. I, S. 361 f., wo eine ähnliche Redeweise bei den Gruppen von Punkttransformationen eingeführt ist). Wenn wir übrigens im
\Folio{314}{Kapitel 18}{lie-II-later}{\PrintNumber{314}{314}}Folgenden von Aehnlichkeit zweier Gruppen durch homogene Berührungstransformation sprechen, so meinen wir stets, wenn nicht das Gegentheil ausdrücklich hervorgehoben wird, die Aehnlichkeit in dem ursprünglichen engeren Sinne, wo beide Gruppen gleichviele Veränderliche enthalten.

An die besprochene Erweiterung des Begriffs der Aehnlichkeit zweier Gruppen von homogenen Berührungstransformationen knüpfen wir noch die folgende Bemerkung.

Ist in den $2n$ Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \cdot\cdot p_n$\Sic{2-S2.314} eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ vorgelegt, so kann man sich die Frage vorlegen, wie klein die Zahl $2h$ sein darf, damit es in den $2h$ Veränderlichen $y_1 \allowbreak{}\cdots y_h,\allowbreak{} q_1 \allowbreak{}\cdots q_h$ noch eine $r$-gliedrige Gruppe: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ von homogenen Berührungstransformationen giebt, welche mit der Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ durch homogene Berührungstransformation ähnlich ist, das Wort „ähnlich“ in jenem weiteren Sinne verstanden.

Die Antwort auf diese Frage ist leicht zu geben. Es sei nämlich: $X_1(x,\allowbreak{} p) \allowbreak{}\cdots X_\lambda(x,\allowbreak{} p),\allowbreak{} P_1(x,\allowbreak{} p) \allowbreak{}\cdots P_\mu(x,\allowbreak{} p)$ wie in \mbox{\hyperlink{lie-tg-II-de-Par-78}{§~78}}, \mbox{\hyperlink{lie-tg-II-de-S-307}{S.~307}} eine kanonische Form der homogenen Functionengruppe, welche durch: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bestimmt ist, und es sei etwa $\mu \geqq \lambda$, dann erkennt man aus dem damals Gesagten sofort, dass es in $2h = 2\mu$ Veränderlichen: $y_1 \allowbreak{}\cdots y_\mu,\allowbreak{} q_1 \allowbreak{}\cdots q_\mu$ eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen giebt, welche mit der Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ ähnlich ist; man erhält die betreffende Gruppe, wenn man in der Gruppe \hyperlink{lie-tg-II-de-Kap-18-Eq-6}{(6)} die Veränderlichen $y_{\mu+1} \allowbreak{}\cdots y_n,\allowbreak{} q_{\mu+1} \allowbreak{}\cdots q_n$, welche von derselben gar nicht transformirt werden, weglässt. Zugleich liegt auf der Hand, dass es in $2h < 2\mu$ Veränderlichen: $y_1 \allowbreak{}\cdots y_h,\allowbreak{} q_1 \allowbreak{}\cdots q_h$ keine $r$-gliedrige Gruppe von homogenen Berührungstransformationen giebt, welche mit der Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ ähnlich ist, denn wäre: $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ eine solche Gruppe, so müssten $K_1(y,\allowbreak{} q) \allowbreak{}\cdots K_r(y,\allowbreak{} q)$ eine $(\lambda + \mu)$-gliedrige homogene Functionengruppe bestimmen, welche die kanonische Form: $Y_1(y,\allowbreak{} q) \allowbreak{}\cdots Y_\lambda(y,\allowbreak{} q),\allowbreak{} Q_1(y,\allowbreak{} q) \allowbreak{}\cdots Q_\mu(y,\allowbreak{} q)$ erhalten könnte; eine Functionengruppe mit einer solchen kanonischen Form giebt es aber in den $2h < 2\mu$ Veränderlichen: $y_1 \allowbreak{}\cdots y_h,\allowbreak{} q_1 \allowbreak{}\cdots q_h$ überhaupt nicht.

Sind in $2n$ Veränderlichen zwei $r$-gliedrige Gruppen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und $K_1(x',\allowbreak{} p') \allowbreak{}\cdots K_r(x',\allowbreak{} p')$ von homogenen Berührungstransformationen vorgelegt, so kann man sich auch die allgemeinere Frage stellen, ob es in den $2n$ Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ überhaupt irgend eine Transformation:
\hypertarget{lie-tg-II-de-Kap-18-Eq-8}{}
\begin{equation}
x'_i = F_i(x, p), \quad p'_i = \Phi_i(x, p) \qquad \range{i = 1 \cdots n} \tag{8}
\end{equation}
\Folio{315}{Kapitel 18}{lie-II-later}{\PrintNumber{315}{315}}giebt, welche die eine Transformationsgruppe in die andere überführt, ohne zu verlangen, dass \hyperlink{lie-tg-II-de-Kap-18-Eq-8}{(8)} gerade eine homogene Berührungstransformation sein soll. Die Beantwortung dieser Frage kann nach den Regeln des Kap.~19 in Abschnitt I geleistet werden, denn es handelt sich ja nur darum, ob die beiden $r$-gliedrigen Gruppen von Punkttransformationen: $(H_1 f)_{xp} \cdots (H_r f)_{xp}$ und $(K_1 f)_{x'p'} \cdots (K_r f)_{x'p'}$ durch eine Punkttransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-8}{(8)} mit einander ähnlich sind.

Man kann sich andrerseits die Frage stellen, ob die beiden vorgelegten Gruppen von homogenen Berührungstransformationen durch eine Transformation \hyperlink{lie-tg-II-de-Kap-18-Eq-8}{(8)} ähnlich sind, welche keine homogene Berührungstransformation ist. Die Beantwortung dieser Frage wird durch die folgenden Bemerkungen erleichtert.

Jede homogene Berührungstransformation in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ lässt den Pfaffschen Ausdruck: $p_1 dx_1 + \cdots + p_n dx_n$ invariant, ja sie lässt überhaupt jeden Pfaffschen Ausdruck von der Form: $c(p_1 dx_1 + \cdots + p_n dx_n)$ invariant, welchen Werth auch die Constante $c$ haben mag. Dasselbe gilt natürlich auch von jeder \textit{Gruppe} von homogenen Berührungstransformationen in $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$.

Lässt nun die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ nur die $\infty^1$ Pfaffschen Ausdrücke: $c(p_1 dx_1 + \cdots + p_n dx_n)$ invariant, sonst aber keinen Pfaffschen Ausdruck:
\hypertarget{lie-tg-II-de-Kap-18-Eq-9}{}
\begin{equation}
\sum_1^n{}^i \bigl(\alpha_i(x, p) dx_i + \beta_i(x, p) dp_i\bigr), \tag{9}
\end{equation}
so können die beiden Gruppen: $H_1 \cdots H_r$ und $K_1 \cdots K_r$ jedenfalls nur dann durch eine Transformation \hyperlink{lie-tg-II-de-Kap-18-Eq-8}{(8)} ähnlich sein, wenn auch die Gruppe: $K_1(x',\allowbreak{} p') \allowbreak{}\cdots K_r(x',\allowbreak{} p')$ blos die $\infty^1$ Pfaffschen Ausdrücke: $c(p'_1 dx'_1 + \cdots + p'_n dx'_n)$ invariant lässt. Jede Transformation \hyperlink{lie-tg-II-de-Kap-18-Eq-8}{(8)}, vermöge deren die beiden Gruppen ähnlich sind, muss dann die Schaar der $\infty^1$ Pfaffschen Ausdrücke: $c(p_1 dx_1 + \cdots + p_n dx_n)$ invariant lassen, sie muss also die Form haben:
\hypertarget{lie-tg-II-de-Kap-18-Eq-10}{}
\begin{equation}
x'_i = X_i(x, p), \quad p'_i = \varepsilon \mathbin{.} P_i(x, p) \qquad \range{i = 1 \cdots n}, \tag{10}
\end{equation}
wo $\varepsilon$ eine Constante bezeichnet und wo:
\hypertarget{lie-tg-II-de-Kap-18-Eq-11}{}
\begin{equation}
x'_i = X_i(x, p), \quad p'_i = P_i(x, p) \qquad \range{i = 1 \cdots n} \tag{11}
\end{equation}
eine homogene Berührungstransformation ist. Man sieht sofort, dass in diesem Falle die beiden Gruppen, wenn sie überhaupt durch eine Transformation \hyperlink{lie-tg-II-de-Kap-18-Eq-8}{(8)} ähnlich sind, es auch durch eine homogene Berührungstransformation sind. Ist ferner \hyperlink{lie-tg-II-de-Kap-18-Eq-11}{(11)} die allgemeinste homogene Berührungstransformation, vermöge deren die beiden Gruppen ähnlich sind und versteht man unter $\varepsilon$ eine willkürliche Constante, so ist \hyperlink{lie-tg-II-de-Kap-18-Eq-10}{(10)} die allgemeinste Transformation \hyperlink{lie-tg-II-de-Kap-18-Eq-8}{(8)}, vermöge deren die beiden Gruppen ähnlich sind.

Wenn dagegen die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ ausser den $\infty^1$ Pfaffschen Ausdrücken: $c(p_1 dx_1 + \cdots + p_n dx_n)$ noch andere Pfaffsche Ausdrücke \hyperlink{lie-tg-II-de-Kap-18-Eq-9}{(9)} invariant lässt, und wenn die Gruppe: $K_1(x',\allowbreak{} p') \allowbreak{}\cdots K_r(x',\allowbreak{} p')$ dasselbe thut, so können die beiden Gruppen sehr gut durch eine Transformation \hyperlink{lie-tg-II-de-Kap-18-Eq-8}{(8)} ähnlich sein, welche keine homogene Berührungstransformation
\Folio{316}{Kapitel 18}{lie-II-later}{\PrintNumber{316}{316}}ist, selbst wenn sie durch homogene Berührungstransformation nicht mit einander ähnlich sind.

Sind unter den Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ gerade $m < 2n$ von einander unabhängige vorhanden, so besitzt die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ gerade $2n - m > 0$ unabhängige Invarianten: $J_1(x,\allowbreak{} p) \allowbreak{}\cdots J_{2n-m}(x,\allowbreak{} p)$ und sie lässt ausser den $\infty^1$ Pfaffschen Ausdrücken: $c(p_1 dx_1 + \cdots + p_n dx_n)$ überhaupt jeden Pfaffschen Ausdruck von der Form:
\[
\Omega(J_1 \cdots J_{2n-m}) \sum_1^n{}^i p_i dx_i + \sum_1^{2n-m}{}^\nu \Omega_\nu(J_1 \cdots J_{2n-m}) dJ_\nu
\]
invariant, welche Functionen ihrer Argumente auch die $\Omega$ sein mögen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{80}

Die Entwickelungen dieses Paragraphen sind zwar an und für sich von Wichtigkeit, können aber übergangen werden, ohne dass dadurch das Verständniss des Folgenden beeinträchtigt würde.

Ist in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ vorgelegt, so kann man sich die Aufgabe stellen, alle homogenen Berührungstransformationen:
\hypertarget{lie-tg-II-de-Kap-18-Eq-12}{}
\begin{equation}
x'_i = X_i(x, p), \quad p'_i = P_i(x, p) \qquad \range{i = 1 \cdots n} \tag{12}
\end{equation}
zu bestimmen, welche die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ in sich überführen. Der Inbegriff aller dieser Transformationen bildet natürlich eine Gruppe, nämlich die grösste Gruppe von homogenen Berührungstransformationen, in welcher die Gruppe: $H_1 \cdots H_r$ als invariante Untergruppe enthalten ist. Es leuchtet ein, dass die so definirte Gruppe weder endlich noch continuirlich zu sein braucht.

Soll eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-12}{(12)} die Gruppe: $H_1 \cdots H_r$ in sich überführen, so ist nothwendig und hinreichend, dass sie die $r$ unabhängigen infinitesimalen Transformationen: $(H_1 f) \cdots (H_r f)$ der Gruppe in $r$ ebensolche Transformationen überführt, oder, was auf dasselbe hinauskommt: es ist nothwendig und hinreichend, dass sie die $r$ charakteristischen Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ auf die Form:
\[
H_\varkappa(x, p) = \sum_1^r{}^j g_{\varkappa j} H_j(x', p') \qquad \range{\varkappa = 1 \cdots r}
\]
bringt, wo die $g_{\varkappa j}$ Constanten bezeichnen. Will man daher die allgemeinste homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-12}{(12)} bestimmen, welche die Gruppe: $H_1 \cdots H_r$ in sich überführt, so wird man folgendermassen zu Werke gehen:

Man bezieht zunächst die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ in \Folio{317}{Kapitel 18}{lie-II-later}{\PrintNumber{317}{317}}allgemeinster Weise holoedrisch isomorph auf sich selbst, das heisst, wenn die Beziehungen:
\[
(H_i H_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} H_s \qquad \range{i, \varkappa = 1 \cdots r}
\]
bestehen, so wählt man in allgemeinster Weise $r^2$ solche Constanten $\gamma_{\varkappa j}$ mit nicht verschwindender Determinante, dass auch zwischen den charakteristischen Functionen:
\[
\mathfrak{H}_\varkappa(x, p) = \sum_1^r{}^j \gamma_{\varkappa j} H_j(x, p) \qquad \range{\varkappa = 1 \cdots r}
\]
die Beziehungen:
\[
(\mathfrak{H}_i \mathfrak{H}_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} \mathfrak{H}_s \qquad \range{i, \varkappa = 1 \cdots r}
\]
bestehen. Sodann specialisirt man (vgl. den vorigen Paragraphen) die in den $\gamma_{\varkappa j}$ enthaltenen willkürlichen Elemente soweit nöthig derart, dass es eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-12}{(12)} giebt, welche $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bezüglich in: $\mathfrak{H}_1(x',\allowbreak{} p') \allowbreak{}\cdots \mathfrak{H}_r(x',\allowbreak{} p')$ überführt und endlich bestimmt man die allgemeinste homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-12}{(12)}, welche diese Ueberführung leistet; damit ist die gestellte Aufgabe gelöst.

Von welchen willkürlichen Elementen hängt nun die so definirte Berührungstransformation ab? von willkürlichen Functionen oder nur von willkürlichen Parametern? Die Beantwortung dieser Frage lässt sich auf die Beantwortung einer einfacheren zurückführen.

Es sei irgend ein solches Werthsystem der $\gamma_{\varkappa j}$ vorgelegt, dass es möglich ist: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ durch eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-12}{(12)} in: $\mathfrak{H}_1(x',\allowbreak{} p') \allowbreak{}\cdots \mathfrak{H}_r(x',\allowbreak{} p')$ überzuführen. Ist dann $\mathfrak{T}$ irgend eine Transformation \hyperlink{lie-tg-II-de-Kap-18-Eq-12}{(12)}, welche diese Ueberführung leistet und ist $S$ die allgemeinste homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-12}{(12)}, welche jede einzelne der Functionen: $H_\varkappa(x, p)$ invariant lässt, so ist augenscheinlich: $S\mathfrak{T}$ die allgemeinste Transformation \hyperlink{lie-tg-II-de-Kap-18-Eq-12}{(12)}, welche: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ in: $\mathfrak{H}_1(x',\allowbreak{} p') \allowbreak{}\cdots \mathfrak{H}_r(x',\allowbreak{} p')$ verwandelt. Folglich lässt sich die allgemeinste homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-12}{(12)}, welche die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ in sich überführt, in der Form: $ST$ darstellen, wo die Transformation $T$ nur solche willkürliche Elemente enthält, welche in dem allgemeinsten Werthsysteme der $\gamma_{\varkappa j}$ vorkommen, das heisst nur willkürliche Parameter. Also kommt die Beantwortung der oben gestellten Frage darauf zurück, festzustellen, ob die Transformation $S$ von willkürlichen Functionen abhängt oder nicht; das aber werden wir weiter unten (\mbox{\hyperlink{lie-tg-II-de-S-319}{S.~319}}) wirklich thun. Hier
\Folio{318}{Kapitel 18}{lie-II-later}{\PrintNumber{318}{318}}wollen wir nur noch bemerken, dass auch der Inbegriff aller Transformationen $S$ selbstverständlich eine Gruppe bildet (vgl. \mbox{\hyperlink{lie-tg-II-de-S-288}{S.~288}} f.).

Man kann sich auch die etwas speciellere Aufgabe stellen, alle eingliedrigen Gruppen $K(x, p)$ von homogenen Berührungstransformationen zu bestimmen, welche die $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ invariant lassen.

Setzen wir: $(H_j f)_{xp} = A_j(f)$ und $(K f)_{xp} = B(f)$. Die eingliedrige Gruppe: $Bf$ wird nach Abschnitt I, Theorem 43, S. 252 dann und nur dann die Gruppe: $A_1(f) \cdots A_r(f)$ invariant lassen, wenn $r$ Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-18-Eq-13}{}
\begin{gather}
B\bigl(A_j(f)\bigr) - A_j\bigl(B(f)\bigr) = \sum_1^r{}^s l_{js} A_s(f) \tag{13} \\
\range{j = 1 \cdots r} \notag
\end{gather}
bestehen, in denen die $l_{js}$ Constanten bedeuten. Diese Gleichungen \hyperlink{lie-tg-II-de-Kap-18-Eq-13}{(13)} lassen sich folgendermassen schreiben:
\[
\bigl(K(H_j f)\bigr) - \bigl(H_j(Kf)\bigr) = \sum_1^r{}^s l_{js} (H_s f) = \bigl((K H_j) f\bigr),
\]
woraus sich in der bekannten Weise ergiebt:
\hypertarget{lie-tg-II-de-Kap-18-Eq-14}{}
\begin{equation}
(K H_j) = \sum_1^r{}^s l_{js} H_s \qquad \range{j = 1 \cdots r}. \tag{14}
\end{equation}
Also bekommen wir den folgenden Satz, welcher übrigens von dem auf \mbox{\hyperlink{lie-tg-II-de-S-303}{S.~303}} abgeleiteten \mbox{\hyperlink{lie-tg-II-de-Kap-18-Satz-2}{Satze~2}} nicht wesentlich verschieden ist.

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{18}{6} \textit{Eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen bleibt dann und nur dann bei allen Transformationen einer eingliedrigen Gruppe: $K(x, p)$ derselben Art invariant, wenn $r$ Relationen von der Form:}
\begin{equation}
(K H_j)_{xp} = \sum_1^r{}^s l_{js} H_s \qquad \range{j = 1 \cdots r} \tag{14}
\end{equation}
\textit{mit gewissen Constanten $l_{js}$ bestehen.}

Auf die Bestimmung aller solchen eingliedrigen Gruppen $K(x, p)$ wollen wir nicht weiter eingehen, sondern wollen unter ihnen nur diejenigen betrachten, welche jede einzelne Function: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ invariant lassen.

Soll die eingliedrige Gruppe: $K(x, p)$ von homogenen Berührungstransformationen die $r$ infinitesimalen Transformationen, oder was auf dasselbe hinauskommt, die $r$ Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ invariant
\Folio{319}{Kapitel 18}{lie-II-later}{\PrintNumber{319}{319}}lassen, so ist nothwendig und hinreichend, dass die infinitesimale Transformation: $(K f)_{xp}$ dies thut, also, dass die $r$ Gleichungen:
\[
(K H_1) = 0, \cdots (K H_m) = 0, \cdots (K H_r) = 0
\]
identisch bestehen. Die Function $K(x, p)$ muss mithin in der Polargruppe enthalten sein, welche zu der homogenen Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ gehört, und da sie die charakteristische Function einer infinitesimalen homogenen Berührungstransformation ist, so muss sie in den $p$ homogen von erster Ordnung sein. \textit{Wollen wir daher die allgemeinste eingliedrige Gruppe: $K(x, p)$ von homogenen Berührungstransformationen finden, welche: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ einzeln invariant lässt, so haben wir nur die allgemeinste homogene Function erster Ordnung der zur Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ gehörigen Polargruppe aufzusuchen.}

Enthält die Polargruppe der Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ nur Functionen von nullter Ordnung in den $p$, so giebt es offenbar gar keine eingliedrige Gruppe von homogenen Berührungstransformationen, welche $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ invariant lässt. In allen übrigen Fällen lässt sich die bewusste Polargruppe, weil sie homogen ist, auf die Form:
\[
J(x, p), \quad N_1(x, p) \cdots N_\mu(x, p)
\]
bringen, wo $J$ homogen von erster Ordnung ist und die $N$ von nullter Ordnung (vgl. \mbox{\hyperlink{lie-tg-II-de-S-215}{S.~215}}). Dann hat die allgemeinste eingliedrige Gruppe: $K(x, p)$ von homogenen Berührungstransformationen, welche $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ einzeln invariant lässt, die folgende Gestalt:
\[
J(x, p) \mathbin{.} \Omega(N_1 \cdots N_\mu),
\]
wo die Function $\Omega$ vollkommen willkürlich ist. \textit{Die betreffende allgemeinste eingliedrige Gruppe hängt daher von willkürlichen Functionen ab, wenn die Zahl $\mu$ grösser als Null ist}, wenn aber $\mu = 0$ ist, so giebt es nur eine einzige eingliedrige Gruppe von der besprochenen Beschaffenheit.

Der Inbegriff aller eingliedrigen Gruppen von homogenen Berührungstransformationen, welche: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ invariant lassen, ist offenbar in dem Inbegriff aller homogenen Berührungstransformationen enthalten, welche dasselbe thun. Hängt nun jener erste Inbegriff von willkürlichen Functionen ab, so wird von dem zweiten nothwendig dasselbe gelten und umgekehrt (vgl. \mbox{\hyperlink{lie-tg-II-de-S-287}{S.~287}} f.). \textit{Damit erledigt sich die oben aufgeworfene Frage, ob die allgemeinste homogene Berührungstransformation, welche $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ einzeln invariant lässt, von willkürlichen Functionen abhängt oder nicht.}

\Folio{320}{Kapitel 18}{lie-II-later}{\PrintNumber{320}{320}}
Wünscht man überhaupt alle Transformationen:
\hypertarget{lie-tg-II-de-Kap-18-Eq-15}{}
\begin{equation}
x_i' = \Phi_i(x, p), \quad p_i' = \Psi_i(x, p) \qquad \range{i = 1 \cdots n} \tag{15}
\end{equation}
zu finden, welche die $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ invariant lassen, also auch diejenigen, welche keine homogenen Berührungstransformationen sind, so hat man nach Anleitung von Abschnitt I, S. 360 f. zu verfahren.

Endlich könnte man auch nach allen Transformationen \hyperlink{lie-tg-II-de-Kap-18-Eq-15}{(15)} fragen, welche die $r$ infinitesimalen Transformationen: $(H_1 f) \cdots (H_r f)$ einzeln invariant lassen, die würden nach Abschnitt I, S. 367 ff. zu bestimmen sein.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{81}

Jetzt in aller Kürze einige Bemerkungen über $r$-gliedrige Gruppen von Berührungstransformationen in den Veränderlichen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$.

Die $\infty^r$ Transformationen einer solchen Gruppe ordnen sich in $\infty^{r-1}$ eingliedrige Gruppen an, die von infinitesimalen Berührungstransformationen erzeugt sind (vgl. \mbox{\hyperlink{lie-tg-II-de-S-255}{S.~255}}, \mbox{\hyperlink{lie-tg-II-de-Kap-14-Satz-2}{Satz~2}}). Sind nun:
\[
A_\varkappa(f) = [W_\varkappa f] - W_\varkappa \frac{\partial f}{\partial z} \qquad \range{\varkappa = 1 \cdots r}
\]
die Symbole von $r$ unabhängigen infinitesimalen Transformationen der Gruppe, so bestehen Relationen von der bekannten Form:
\[
A_i\bigl(A_\varkappa(f)\bigr) - A_\varkappa\bigl(A_i(f)\bigr) = \sum_1^r{}^s c_{i\varkappa s} A_s(f);
\]
nach \mbox{\hyperlink{lie-tg-II-de-Kap-15}{Kap.~15}}, \mbox{\hyperlink{lie-tg-II-de-Thm-44}{Theorem~44}}, \mbox{\hyperlink{lie-tg-II-de-S-275}{S.~275}} ist aber:
\[
A_i\bigl(A_\varkappa(f)\bigr) - A_\varkappa\bigl(A_i(f)\bigr) = [\Omega f] - \Omega \frac{\partial f}{\partial z},
\]
wo $\Omega$ die Form besitzt:
\[
\Omega = [W_i W_\varkappa] - W_i \frac{\partial W_\varkappa}{\partial z} + W_\varkappa \frac{\partial W_i}{\partial z}
\]
oder wie wir der Kürze wegen schreiben wollen:
\[
\Omega = \{W_i W_\varkappa\}.
\]

Hieraus ergiebt sich, dass der Ausdruck:
\[
\left[\Omega - \sum_1^r{}^s c_{i\varkappa s} W_s, f\right] - \left(\Omega - \sum_1^r{}^s c_{i\varkappa s} W_s\right) \frac{\partial f}{\partial z}
\]
identisch verschwindet, was nach \mbox{\hyperlink{lie-tg-II-de-S-255}{S.~255}} dann und nur dann eintritt, wenn die charakteristischen Functionen $W_1 \cdots W_r$ durch die folgenden Relationen verknüpft sind:
\begin{gather*}
\{W_i W_\varkappa\} = \sum_1^r{}^s c_{i\varkappa s} W_s \\
\range{i, \varkappa = 1 \cdots r}.
\end{gather*}

\Folio{321}{Kapitel 18}{lie-II-later}{\PrintNumber{321}{321}}
Umgekehrt seien:
\[
[W_\varkappa f] - W_\varkappa \frac{\partial f}{\partial z} \qquad \range{\varkappa = 1 \cdots r}
\]
$r$ infinitesimale Berührungstransformationen, deren charakteristische Functionen $W_1 \cdots W_r$ durch keine lineare Relation:
\[
\varepsilon_1 W_1 + \cdots + \varepsilon_r W_r = 0
\]
verknüpft sind, aber in Beziehungen von der Form:
\[
\{W_i W_\varkappa\} = \sum_1^r{}^s c_{i\varkappa s} W_s \qquad \range{i, \varkappa = 1 \cdots r}
\]
stehen. Dann sind diese infinitesimalen Transformationen von einander unabhängig (vgl. \mbox{\hyperlink{lie-tg-II-de-S-255}{S.~255}}) und erzeugen eine $r$-gliedrige Gruppe, natürlich eine von Berührungstransformationen.

Also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{53} \gesperrt{\textit{Sollen $r$ infinitesimale Berührungstransformationen:}}
\hypertarget{lie-tg-II-de-Kap-18-Eq-16}{}
\begin{equation}
[W_\varkappa f] - W_\varkappa \frac{\partial f}{\partial z} \qquad \range{\varkappa = 1 \cdots r} \tag{16}
\end{equation}
\gesperrt{\textit{in den Veränderlichen: $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige Gruppe von Berührungstransformationen erzeugen, so ist nothwendig und hinreichend, dass ihre $r$ charakteristischen Functionen: $W_1 \cdots W_r$ durch keine lineare Relation:}}
\[
\varepsilon_1 W_1 + \cdots + \varepsilon_r W_r = 0
\]
\gesperrt{\textit{mit constanten Coefficienten verknüpft sind, dass sie aber in Beziehungen von der Form:}}
\hypertarget{lie-tg-II-de-Kap-18-Eq-17}{}
\begin{equation}
\{W_i W_\varkappa\} = \sum_1^r{}^s c_{i\varkappa s} W_s \qquad \range{i, \varkappa = 1 \cdots r} \tag{17}
\end{equation}
\gesperrt{\textit{stehen. Umgekehrt ist jede $r$-gliedrige Gruppe von Berührungstransformationen in den Veränderlichen: $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ von $r$ derartigen infinitesimalen Berührungstransformationen erzeugt.}}\EDNote{fn92}{321}{*)}{Vgl. \gesperrt{Lie}, Göttinger Nachrichten, December 1874; Abhandlungen der Kgl. Sächs. Ges. d. W., Bd. XIV, Nr. 12.}

Erzeugen $r$ infinitesimale Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-18-Eq-16}{(16)} mit den charakteristischen Functionen: $W_1 \cdots W_r$ eine $r$-gliedrige Gruppe von Berührungstransformationen, so nennen wir diese Gruppe auch kurz: die Gruppe $W_1 \cdots W_r$.

Es verdient angemerkt zu werden, dass sehr gut eine der charakteristischen Functionen: $W_1 \cdots W_r$ eine blose Constante sein kann.

\Folio{322}{Kapitel 18}{lie-II-later}{\PrintNumber{322}{322}}
Die Constanten $c_{i\varkappa s}$ in den Gleichungen \hyperlink{lie-tg-II-de-Kap-18-Eq-17}{(17)} bestimmen die Zusammensetzung der betreffenden $r$-gliedrigen Gruppe von Berührungstransformationen. Man übersieht daher ohne Schwierigkeit, wie man die charakteristischen Functionen der infinitesimalen Transformationen aller Untergruppen finden kann, welche in der Gruppe enthalten sind. Hat man ferner zwei $r$-gliedrige Gruppen von Berührungstransformationen, welche durch die charakteristischen Functionen von je $r$ unabhängigen infinitesimalen Transformationen gegeben sind, so kann man aus den zu beiden Gruppen gehörigen Relationen \hyperlink{lie-tg-II-de-Kap-18-Eq-17}{(17)} sofort entscheiden, ob die Gruppen gleichzusammengesetzt sind oder nicht.

Die Begriffe: Transitivität und Intransitivität, Primitivität und Imprimitivität übertragen sich auf die Gruppen von Berührungstransformationen in $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ ohne Weiteres.

Die $r$-gliedrige Gruppe: $W_1(z,\allowbreak{} x,\allowbreak{} p) \allowbreak{}\cdots W_r(z,\allowbreak{} x,\allowbreak{} p)$ von Berührungstransformationen ist dann und nur dann \textit{transitiv}, wenn es unter den $r$ linearen partiellen Differentialgleichungen:
\[
[W_\varkappa f] - W_\varkappa \frac{\partial f}{\partial z} = 0 \qquad \range{\varkappa = 1 \cdots r}
\]
in den Veränderlichen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ gerade $2n + 1$ von einander unabhängige giebt; sie ist dann und nur dann \textit{primitiv}, wenn die $r$ infinitesimalen Transformationen:
\[
[W_\varkappa f] - W_\varkappa \frac{\partial f}{\partial z} \qquad \range{\varkappa = 1 \cdots r}
\]
kein $q$-gliedriges ($0 < q < 2n + 1$) vollständiges System:
\begin{gather*}
C_j f = \sum_1^n{}^i \left(\alpha_{ji}(z, x, p) \frac{\partial f}{\partial x_i} + \beta_{ji}(z, x, p) \frac{\partial f}{\partial p_i}\right) + \gamma_j(z, x, p) \frac{\partial f}{\partial z} = 0 \\
\range{j = 1 \cdots q}
\end{gather*}
in den Veränderlichen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ invariant lassen.

Es sei:
\hypertarget{lie-tg-II-de-Kap-18-Eq-18}{}
\begin{gather}
\bar{z} = Z(z, x, p), \quad \bar{x}_i = X_i(z, x, p), \quad \bar{p}_i = P_i(z, x, p) \tag{18} \\
\range{i = 1 \cdots n} \notag
\end{gather}
eine Berührungstransformation, welche die Gleichung:
\[
d\bar{z} - \bar{p}_1 d\bar{x}_1 - \cdots - \bar{p}_n d\bar{x}_n = \varrho(z, x, p)(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
identisch befriedigt. Führt man dann vermöge dieser Berührungstransformation in die $r$-gliedrige Gruppe: $W_1(z,\allowbreak{} x,\allowbreak{} p) \allowbreak{}\cdots W_r(z,\allowbreak{} x,\allowbreak{} p)$ von Berührungstransformationen die neuen Veränderlichen $\bar{z}$, $\bar{x}$, $\bar{p}$ ein, so bekommt man in den $\bar{z}$, $\bar{x}$, $\bar{p}$ eine neue $r$-gliedrige Gruppe von \Folio{323}{Kapitel 18}{lie-II-later}{\PrintNumber{323}{323}}Berührungstransformationen, welche $r$ unabhängige infinitesimale Berührungstransformationen mit den charakteristischen Functionen:
\[
\mathfrak{W}_\varkappa(\bar{z}, \bar{x}, \bar{p}) = \varrho(z, x, p) \mathbin{.} W_\varkappa(z, x, p) \qquad \range{\varkappa = 1 \cdots r}
\]
enthält.

Sind zwei $r$-gliedrige Gruppen: $W_1(z,\allowbreak{} x,\allowbreak{} p) \allowbreak{}\cdots W_r(z,\allowbreak{} x,\allowbreak{} p)$ und $V_1(\bar{z},\allowbreak{} \bar{x},\allowbreak{} \bar{p}) \allowbreak{}\cdots V_r(\bar{z},\allowbreak{} \bar{x},\allowbreak{} \bar{p})$ von Berührungstransformationen vorgelegt und will man entscheiden, ob dieselben durch eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-18}{(18)} ähnlich sind, so muss man zunächst untersuchen, ob sie gleichzusammengesetzt sind. Ist das der Fall, so kommt alles darauf hinaus, ob es eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-18}{(18)} giebt, welche die $r$ infinitesimalen Transformationen:
\[
[W_\varkappa f]_{zxp} - W_\varkappa \frac{\partial f}{\partial z} \qquad \range{\varkappa = 1 \cdots r}
\]
in $r$ infinitesimale Transformationen von der Form:
\[
\sum_1^r{}^j g_{\varkappa j} \left([V_\varkappa f]_{\bar{z}\bar{x}\bar{p}} - V_\varkappa \frac{\partial f}{\partial \bar{z}}\right) \qquad \range{\varkappa = 1 \cdots r}
\Sic{2-K098}\]
überführt. Diese Aufgabe aber brauchen wir nicht direkt zu erledigen, wir können ja nach Anleitung von \mbox{\hyperlink{lie-tg-II-de-S-273}{S.~273}} die beiden Gruppen und auch die charakteristischen Functionen ihrer infinitesimalen Transformationen in $2n + 2$ homogenen Veränderlichen: $y_1 \cdots y_{n+1}$, $q_1 \cdots q_{n+1}$ und bezüglich: $\bar{y}_1 \allowbreak{}\cdots \bar{y}_{n+1}$, $\bar{q}_1 \allowbreak{}\cdots \bar{q}_{n+1}$ schreiben, auf diese Weise ergeben sich zwei $r$-gliedrige Gruppen: $H_1(y,\allowbreak{} q) \allowbreak{}\cdots H_r(y,\allowbreak{} q)$ und: $K_1(\bar{y},\allowbreak{} \bar{q}) \allowbreak{}\cdots K_r(\bar{y},\allowbreak{} \bar{q})$ von homogenen Berührungstransformationen; sind dieselben durch eine homogene Berührungstransformation:
\[
\bar{y}_i = Y_i(y, q), \quad \bar{q}_i = Q_i(y, q) \qquad \range{i = 1 \cdots n + 1}
\]
mit einander ähnlich, so sind auch die Gruppen: $W_1 \cdots W_r$ und $V_1 \cdots V_r$ durch eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-18-Eq-18}{(18)} mit einander ähnlich, sonst nicht.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{82}

Schliesslich wollen wir noch bei einer besonderen Art von Berührungstransformationen in den Veränderlichen: $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ etwas verweilen, bei denen nämlich, welche die Gestalt:
\hypertarget{lie-tg-II-de-Kap-18-Eq-19}{}
\begin{gather}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \tag{19} \\
\range{i = 1 \cdots n} \notag
\end{gather}
besitzen. Die entsprechenden infinitesimalen Berührungstransformationen haben, wie wir wissen, die Gestalt:
\[
Af = (\varphi f)_{xp} + \left(\sum_1^n{}^\nu p_\nu \frac{\partial \varphi}{\partial p_\nu} - \varphi\right)\frac{\partial f}{\partial z},
\]
wo $\varphi$ eine beliebige Function von $x_1 \cdots x_n$, $p_1 \cdots p_n$ allein bedeutet.

Nach \mbox{\hyperlink{lie-tg-II-de-S-260}{S.~260}} sind $r$ infinitesimale Berührungstransformationen:
\Folio{324}{Kapitel 18}{lie-II-later}{\PrintNumber{324}{324}}$A_1 f \cdots A_r f$ dieser Art von einander unabhängig, wenn zwischen ihren $r$ charakteristischen Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ keine lineare Relation: $\gamma_1 \varphi_1 + \cdots + \gamma_r \varphi_r = 0$ mit constanten Coefficienten besteht. Sind nun: $A_1 f \cdots A_r f$ unabhängige infinitesimale Transformationen und sollen dieselben eine $r$-gliedrige Gruppe erzeugen, so müssen Gleichungen von der Form:
\[
A_i(A_\varkappa(f)) - A_\varkappa(A_i(f)) = \sum_1^r{}^s c_{i\varkappa s} A_s f
\]
stattfinden, oder anders geschrieben (vgl. \mbox{\hyperlink{lie-tg-II-de-S-269}{S.~269}}):
\begin{gather*}
((\varphi_i \varphi_\varkappa) f) + \left(\sum_1^n{}^\nu p_\nu \frac{\partial (\varphi_i \varphi_\varkappa)}{\partial p_\nu} - (\varphi_i \varphi_\varkappa)\right)\frac{\partial f}{\partial z} = \\
= \sum_1^r{}^s c_{i\varkappa s} A_s f,
\end{gather*}
diese aber sind wiederum nach \mbox{\hyperlink{lie-tg-II-de-S-260}{S.~260}} gleichbedeutend mit den folgenden:
\[
(\varphi_i \varphi_\varkappa) = \sum_1^r{}^s c_{i\varkappa s} \varphi_s \qquad \range{i, \varkappa = 1 \cdots r}.
\]

Wir können daher den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{18}{7} \textit{Sollen $r$ infinitesimale Berührungstransformationen von der Form:}
\[
(\varphi_\varkappa f)_{xp} + \left(\sum_1^n{}^\nu p_\nu \frac{\partial \varphi_\varkappa}{\partial p_\nu} - \varphi_\varkappa\right)\frac{\partial f}{\partial z} \qquad \range{\varkappa = 1 \cdots r}
\]
\textit{in den Veränderlichen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ eine $r$-gliedrige Gruppe von Berührungstransformationen erzeugen, so ist nothwendig und hinreichend, dass die $r$ charakteristischen Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ keine lineare Relation von der Form: $\gamma_1 \varphi_1 + \cdots + \gamma_r \varphi_r = 0$ mit constanten Coefficienten befriedigen, dass sie aber in Beziehungen von der Form:}
\hypertarget{lie-tg-II-de-Kap-18-Eq-20}{}
\begin{equation}
(\varphi_i \varphi_\varkappa) = \sum_1^r{}^s c_{i\varkappa s} \varphi_s \qquad \range{i, \varkappa = 1 \cdots r} \tag{20}
\end{equation}
\textit{stehen. Umgekehrt ist jede $r$-gliedrige Gruppe von Berührungstransformationen, deren Transformationen die Form:}
\begin{gather}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \tag{19} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{haben, von $r$ derartigen infinitesimalen Berührungstransformationen erzeugt.}

Man kann die hier besprochenen Gruppen von Berührungstransformationen in zwei Klassen theilen, in die erste Klasse gehören alle
\Folio{325}{Kapitel 18}{lie-II-later}{\PrintNumber{325}{325}}Gruppen, welche die charakteristische Function: $\varphi(x, p) = 1$ und demnach die infinitesimale Berührungstransformation:
\[
\frac{\partial f}{\partial z}
\]
enthalten, in die zweite alle übrigen. Es leuchtet ein, dass jede $r$-gliedrige Gruppe der zweiten Klasse als invariante Untergruppe in einer $(r + 1)$-gliedrigen Gruppe der ersten Klasse enthalten ist.

Die Grössen $c_{i\varkappa s}$ in den Gleichungen \hyperlink{lie-tg-II-de-Kap-18-Eq-20}{(20)} bestimmen die Zusammensetzung der betreffenden Gruppe; man übersieht daher sofort, wie man alle Untergruppen der Gruppe findet und wie man entscheiden kann, ob zwei vorgelegte $r$-gliedrige Gruppen dieser Art gleichzusammengesetzt sind oder nicht.

Endlich bleibt noch zu untersuchen, unter welchen Bedingungen zwei $r$-gliedrige Gruppen von der besprochenen Beschaffenheit durch eine Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-18-Eq-19}{(19)} ähnlich sind. Ueberlegungen, welche sich von den in \mbox{\hyperlink{lie-tg-II-de-Par-79}{§~79}} angestellten wenig unterscheiden, liefern uns das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{54} \gesperrt{\textit{Sollen zwei $r$-gliedrige Gruppen von Berührungstransformationen:}}
\[
(\varphi_\varkappa f)_{xp} + \left(\sum_1^n{}^\nu p_\nu \frac{\partial \varphi_\varkappa}{\partial p_\nu} - \varphi_\varkappa\right)\frac{\partial f}{\partial z} \qquad \range{\varkappa = 1 \cdots r}
\]
\gesperrt{\textit{und:}}
\[
(\psi_\varkappa f)_{xp} + \left(\sum_1^n{}^\nu p_\nu \frac{\partial \psi_\varkappa}{\partial p_\nu} - \psi_\varkappa\right)\frac{\partial f}{\partial z} \qquad \range{\varkappa = 1 \cdots r}
\]
\gesperrt{\textit{durch eine Berührungstransformation von der Gestalt:}}
\begin{equation}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \qquad \range{i = 1 \cdots n} \tag{19}
\end{equation}
\gesperrt{\textit{mit einander ähnlich sein, so ist vor allen Dingen nothwendig, dass sie gleichzusammengesetzt sind. Ist das der Fall, so wähle man in allgemeinster Weise $r^2$ solche Constanten $g_{\varkappa j}$ von nicht verschwindender Determinante, dass zwischen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ und zwischen:}}
\begin{gather*}
\bar{\psi}_\varkappa(x, p) = g_{\varkappa 1} \psi_1(x, p) + \cdots + g_{\varkappa r} \psi_r(x, p) \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
\gesperrt{\textit{Relationen von derselben Form:}}
\[
(\varphi_i \varphi_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} \varphi_s
\]
\gesperrt{\textit{und:}}
\[
(\bar{\psi}_i \bar{\psi}_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} \bar{\psi}_s
\]
\Folio{326}{Kapitel 18}{lie-II-later}{\PrintNumber{326}{326}}\gesperrt{\textit{bestehen. Sind nun etwa $\varphi_1 \allowbreak{}\cdots \varphi_m$ unabhängige Functionen, während $\varphi_{m+1} \allowbreak{}\cdots \varphi_r$ sich durch $\varphi_1 \allowbreak{}\cdots \varphi_m$ allein ausdrücken lassen:}}
\[
\varphi_{m+\mu} \equiv \Omega_{m+\mu}(\varphi_1 \cdots \varphi_m) \qquad \range{\mu = 1 \cdots r - m},
\]
\gesperrt{\textit{so sind die beiden Gruppen dann und nur dann in der verlangten Weise mit einander ähnlich, wenn es möglich ist, die in den $g_{\varkappa j}$ enthaltenen willkürlichen Elemente derart zu specialisiren, dass $\bar{\psi}_1 \allowbreak{}\cdots \bar{\psi}_m$ von einander unabhängig werden, während $\bar{\psi}_{m+1} \allowbreak{}\cdots \bar{\psi}_r$ sich folgendermassen durch $\bar{\psi}_1 \allowbreak{}\cdots \bar{\psi}_m$ allein ausdrücken:}}
\[
\bar{\psi}_{m+\mu} \equiv \Omega_{m+\mu}(\bar{\psi}_1 \cdots \bar{\psi}_m) \qquad \range{\mu = 1 \cdots r - m}.
\]

Ein gewisses Interesse können auch diejenigen Gruppen von Berührungstransformationen in $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ beanspruchen, deren infinitesimale Transformationen charakteristische Functionen von der Form: $\varepsilon z + w(x,\allowbreak{} p)$ haben, wo $\varepsilon$ eine Constante bezeichnet und $w(x, p)$ eine Function von $x_1 \cdots x_n$, $p_1 \cdots p_n$ allein ist. Die infinitesimalen Transformationen dieser Gruppen haben natürlich die Form:
\[
[\varepsilon z + w(x, p), f] - (\varepsilon z + w(x, p))\frac{\partial f}{\partial z}.
\]

Sind:
\[
\varepsilon_\varkappa z + w_\varkappa(x, p) \qquad \range{\varkappa = 1 \cdots r}
\]
die charakteristischen Functionen von $r$ unabhängigen infinitesimalen Transformationen einer $r$-gliedrigen Gruppe dieser Art, und sind nicht alle $\varepsilon_\varkappa$ gleich Null, so enthält die betreffende Gruppe eine $(r - 1)$-gliedrige invariante Untergruppe, deren infinitesimale Transformationen die vorhin betrachtete Form:
\hypertarget{lie-tg-II-de-Kap-18-Eq-21}{}
\begin{equation}
(\varphi_j f)_{xp} + \left(\sum_1^n{}^\nu p_\nu \frac{\partial \varphi_j}{\partial p_\nu} - \varphi_j\right)\frac{\partial f}{\partial z} \qquad \range{j = 1 \cdots r - 1} \tag{21}
\end{equation}
haben.

Es seien nicht alle $\varepsilon_\varkappa$ gleich Null. Der einfachste Fall ist der, dass eine der Functionen $w_\varkappa$ verschwindet; die Gruppe enthält dann eine infinitesimale Transformation, welche die charakteristische Function $z$ besitzt\Sic{2-K099} und demnach lautet:
\[
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} + z \frac{\partial f}{\partial z},
\]
ausserdem enthält sie $r - 1$ unabhängige infinitesimale Transformationen von der Gestalt \hyperlink{lie-tg-II-de-Kap-18-Eq-21}{(21)}. Auf diesen einfachsten Fall kann man den allgemeineren Fall, in welchem eine charakteristische Function $z$ nicht auftritt, zurückführen. Sind nämlich etwa $w_1(x, p)$ und $\varepsilon_1$ beide $\neq 0$, so braucht man blos vermöge einer Berührungstransformation von der Form:
\begin{gather*}
z' = z + \frac{w_1(x, p)}{\varepsilon_1}, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
neue Veränderliche einzuführen und erhält auf diese Weise in den $z'$, $x'$, $p'$
\Folio{327}{Kapitel 19}{lie-II-later}{\PrintNumber{327}{327}}eine $r$-gliedrige Gruppe von Berührungstransformationen, in welcher die charakteristische Function $z'$ vorhanden ist.

Sind: $z$, $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_{r-1}(x,\allowbreak{} p)$ die charakteristischen Functionen von $r$ unabhängigen infinitesimalen Transformationen einer $r$-gliedrigen Gruppe von Berührungstransformationen, so bestehen selbstverständlich Relationen von der Form \hyperlink{lie-tg-II-de-Kap-18-Eq-17}{(17)}, dieselben haben aber in dem vorliegenden Falle die besondere Gestalt:
\begin{gather*}
(\varphi_i \varphi_\varkappa)_{xp} = \sum_1^{r-1}{}^s c_{i\varkappa s} \varphi_s \\
\sum_1^n{}^\nu p_\nu \frac{\partial \varphi_i}{\partial p_\nu} = \sum_1^{r-1}{}^s d_{is} \varphi_s \\
\range{i, \varkappa = 1 \cdots r - 1}.
\end{gather*}

Endlich kann man auch zuweilen in die Lage kommen, solche Gruppen in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ zu betrachten, welche von verkürzten infinitesimalen Transformationen von der Form $(\varphi f)_{xp}$ erzeugt sind. Ueber diese Gruppen erhält man (vgl. \mbox{\hyperlink{lie-tg-II-de-S-260}{S.~260}}) sehr leicht den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{18}{8} \textit{Die $r$ verkürzten infinitesimalen Transformationen:}
\[
(\varphi_1 f)_{xp} \cdots (\varphi_r f)_{xp}
\]
\textit{in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ erzeugen dann und nur dann eine $r$-gliedrige Gruppe, wenn die $r$ Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ durch keine lineare Relation:}
\[
\gamma_1 \mathbin{.} \varphi_1(x, p) + \cdots + \gamma_r \mathbin{.} \varphi_r(x, p) = \gamma_{r+1}
\]
\textit{mit constanten Coefficienten verknüpft sind, während sie dagegen in Beziehungen von der Form:}
\[
(\varphi_i \varphi_\varkappa) = \sum_1^r{}^s c_{i\varkappa s} \varphi_s + d_{i\varkappa} \qquad \range{i, \varkappa = 1 \cdots r}
\]
\textit{stehen, wo sowohl die $c_{i\varkappa s}$ als die $d_{i\varkappa}$ Constanten bezeichnen.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{19}{Die dualistische der adjungirten Gruppe.}{Kapitel 19. Die dualistische der adjungirten Gruppe.}

Von der adjungirten Gruppe einer $r$-gliedrigen Gruppe von Berührungstransformationen haben wir bereits gesprochen (s. \mbox{\hyperlink{lie-tg-II-de-Kap-18}{Kapitel~18}}, \mbox{\hyperlink{lie-tg-II-de-S-301}{S.~301}}). An zwei Stellen (Abschn. I, S. 493 und Abschn. II, S. 307) haben wir auch bereits derjenigen Gruppe Erwähnung gethan, welche zur adjungirten dualistisch ist. Diese dualistische Gruppe wird in dem
\Folio{328}{Kapitel 19}{lie-II-later}{\PrintNumber{328}{328}}nächsten Kapitel bei der Bestimmung aller Gruppen von Berührungstransformationen mit gegebener Zusammensetzung eine grosse Rolle spielen, sie kann daher der adjungirten Gruppe gegenüber ein selbständiges Interesse beanspruchen und es scheint deshalb gerechtfertigt, wenn wir auch ihr ein eigenes, allerdings kurzes Kapitel widmen. In diesem Kapitel setzen wir aus dem ersten Abschnitt im Wesentlichen nur die Theorien bis mit \mbox{\hyperlink{lie-tg-II-de-Kap-15}{Kapitel~15}} als bekannt voraus.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{83}

Es seien:
\[
(H_1 f)_{xp} = A_1(f), \cdots (H_r f)_{xp} = A_r(f)
\]
unabhängige infinitesimale Transformationen einer $r$-gliedrigen Gruppe $G_r$ von homogenen Berührungstransformationen, es mögen also Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-19-Eq-1}{}
\begin{gather}
A_i(A_\varkappa(f)) - A_\varkappa(A_i(f)) = \sum_1^r{}^s c_{i\varkappa s} A_s(f) \tag{1} \\
\range{i, \varkappa = 1 \cdots r} \notag
\end{gather}
bestehen, welche nach \mbox{\hyperlink{lie-tg-II-de-S-300}{S.~300}} auch durch die äquivalenten Relationen:
\hypertarget{lie-tg-II-de-Kap-19-Eq-2}{}
\begin{equation}
(H_i H_\varkappa) = \sum_1^r{}^s c_{i\varkappa s} H_s \range{i, \varkappa = 1 \cdots r} \tag{2}
\end{equation}
ersetzt werden können. Ausserdem seien noch:
\hypertarget{lie-tg-II-de-Kap-19-Eq-3}{}
\begin{gather}
x'_i = F_i(x, p; a_1 \cdots a_r), \quad p'_i = \Phi_i(x, p; a_1 \cdots a_r) \tag{3} \\
\range{i = 1 \cdots n} \notag
\end{gather}
die endlichen Gleichungen der Gruppe $G_r$.

Nach Abschnitt I, S. 80 f. bestehen unter den gemachten Voraussetzungen vermöge \hyperlink{lie-tg-II-de-Kap-19-Eq-3}{(3)} Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-19-Eq-4}{}
\begin{gather}
(H'_\varkappa f)_{x'p'} = \sum_1^r{}^j w_{\varkappa j}(a_1 \cdots a_r) \mathbin{.} (H_j f)_{xp} \tag{4} \\
\range{\varkappa = 1 \cdots r}, \notag
\end{gather}
wo wie gewöhnlich $H'_\varkappa$ kurz für $H_\varkappa(x'_1 \allowbreak{}\cdots x'_n,\allowbreak{} p'_1 \allowbreak{}\cdots p'_n)$ geschrieben ist. Nun aber sind die Transformationen \hyperlink{lie-tg-II-de-Kap-19-Eq-3}{(3)} homogene Berührungstransformationen, also gilt (s. \mbox{\hyperlink{lie-tg-II-de-S-131}{S.~131}}):
\[
(H'_\varkappa f)_{x'p'} = (H'_\varkappa f)_{xp}
\]
und es ergiebt sich aus \hyperlink{lie-tg-II-de-Kap-19-Eq-4}{(4)}:
\[
\left(H'_\varkappa - \sum_1^r{}^j w_{\varkappa j}(a) H_j, f\right)_{xp} = 0 \qquad {\scriptstyle(\varkappa = 1 \cdots r},
\Sic{2-K100}\]
\Folio{329}{Kapitel 19}{lie-II-later}{\PrintNumber{329}{329}}woraus in bekannter Weise folgt:
\hypertarget{lie-tg-II-de-Kap-19-Eq-5}{}
\begin{equation}
H'_\varkappa = \sum_1^r{}^j w_{\varkappa j}(a_1 \cdot\cdot a_r) \mathbin{.} H_j \range{\varkappa = 1 \cdots r}. \tag{5}
\end{equation}

Setzen wir weiter:
\hypertarget{lie-tg-II-de-Kap-19-Eq-3p}{}
\begin{gather}
x''_i = F_i(x', p'; b_1 \cdots b_r), \quad p''_i = \Phi_i(x', p'; b_1 \cdots b_r) \tag{3$'$} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
so ergiebt sich ebenso:
\hypertarget{lie-tg-II-de-Kap-19-Eq-5p}{}
\begin{equation}
H''_\varkappa = \sum_1^r{}^j w_{\varkappa j}(b_1 \cdots b_r) \mathbin{.} H'_j \range{\varkappa = 1 \cdots r}, \tag{5$'$}
\end{equation}
oder mit Benutzung von \hyperlink{lie-tg-II-de-Kap-19-Eq-5}{(5)}:
\hypertarget{lie-tg-II-de-Kap-19-Eq-5pp}{}
\begin{equation}
H''_\varkappa = \sum_{jl}^{1 \cdots r} w_{\varkappa j}(b) \mathbin{.} w_{jl}(a) \mathbin{.} H_l \range{\varkappa = 1 \cdots r}. \tag{5$''$}
\end{equation}
Andrerseits aber folgt aus \hyperlink{lie-tg-II-de-Kap-19-Eq-3}{(3)} und \hyperlink{lie-tg-II-de-Kap-19-Eq-3p}{$(3')$}:
\begin{gather*}
x''_i = F_i(x, p; c_1 \cdots c_r), \quad p''_i = \Phi_i(x, p; c_1 \cdots c_r) \\
\range{i = 1 \cdots n},
\end{gather*}
wo $c_1 \cdots c_r$ durch Gleichungen von der Form:
\hypertarget{lie-tg-II-de-Kap-19-Eq-6}{}
\begin{equation}
c_\varkappa = \varphi_\varkappa(a_1 \cdots a_r; b_1 \cdots b_r) \range{\varkappa = 1 \cdots r} \tag{6}
\end{equation}
definirt sind, denn die Transformationen \hyperlink{lie-tg-II-de-Kap-19-Eq-3}{(3)} bilden ja eine Gruppe. Mithin bekommen wir für die $H''_\varkappa$ auch die folgende Darstellung:
\hypertarget{lie-tg-II-de-Kap-19-Eq-5ppp}{}
\begin{equation}
H''_\varkappa = \sum_1^r{}^j w_{\varkappa j}(c_1 \cdots c_r) \mathbin{.} H_j \range{\varkappa = 1 \cdots r}. \tag{5$'''$}
\end{equation}
Da diese Gleichungen nothwendig vermöge \hyperlink{lie-tg-II-de-Kap-19-Eq-6}{(6)} mit den Gleichungen \hyperlink{lie-tg-II-de-Kap-19-Eq-5pp}{$(5'')$} identisch werden müssen, so erkennen wir, \textit{dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-19-Eq-5}{(5)} eine Gruppe $\Gamma$ darstellen, sobald man in ihnen die Grössen $H_1 \cdots H_r$ als unabhängige Veränderliche auffasst.}

Die Transformationen dieser neuen Gruppe $\Gamma$ sind denen der Gruppe $G_r$:
\begin{gather}
x'_i = F_i(x, p; a), \quad p'_i = \Phi_i(x, p; a) \tag{3} \\
\range{i = 1 \cdots n} \notag
\end{gather}
in einem gewissen Sinne zugeordnet. Sind nämlich $T_{(a)}$ und $T_{(b)}$ zwei Transformationen der $G_r$ und ergeben dieselben nach einander ausgeführt die Transformation: $T_{(a)} T_{(b)} = T_{(c)}$, so stehen die entsprechenden Transformationen der Gruppe $\Gamma$ --- sie mögen bezüglich: $\mathfrak{T}_{(a)}$, $\mathfrak{T}_{(b)}$ und $\mathfrak{T}_{(c)}$ heissen --- ebenfalls in der Beziehung: $\mathfrak{T}_{(a)} \mathfrak{T}_{(b)} = \mathfrak{T}_{(c)}$.

\Folio{330}{Kapitel 19}{lie-II-later}{\PrintNumber{330}{330}}
Wollten wir den Begriff des Isomorphismus als bekannt voraussetzen, so könnten wir einfach sagen: Die Gruppe $\Gamma$ in den Veränderlichen $H_1 \cdots H_r$ ist mit der Gruppe $G_r$ in den Veränderlichen $x, p$ \textit{isomorph}.

Der identischen Transformation von $G_r$ entspricht in $\Gamma$ wieder die identische Transformation. Solchen Transformationen der $G_r$, welche eine Untergruppe bilden, entsprechen Transformationen von $\Gamma$, welche ebenfalls eine Untergruppe bilden, doch kann diese Untergruppe von $\Gamma$ unter Umständen zur identischen Transformation zusammenschrumpfen. Jeder eingliedrigen Untergruppe der $G_r$ entspricht in Folge dessen entweder eine eingliedrige Untergruppe von $\Gamma$ oder die identische Transformation, jeder infinitesimalen Transformation der $G_r$ entspricht entweder eine infinitesimale oder die identische Transformation von $\Gamma$.

Diese Ueberlegungen zeigen, dass die endlichen Transformationen:
\begin{equation}
H'_\varkappa = \sum_1^r{}^j w_{\varkappa j}(a_1 \cdots a_r) \mathbin{.} H_j \range{\varkappa = 1 \cdots r} \tag{5}
\end{equation}
der Gruppe $\Gamma$ sich in eingliedrige Gruppen anordnen, deren jede die identische Transformation enthält und somit von einer infinitesimalen Transformation erzeugt ist.

Es sei:
\hypertarget{lie-tg-II-de-Kap-19-Eq-7}{}
\begin{gather}
\bar{x}_i = \mathfrak{F}_i(x, p; t), \quad \bar{p}_i = \mathfrak{P}_i(x, p; t) \tag{7} \\
\range{i = 1 \cdots n} \notag
\end{gather}
eine solche eingliedrige Untergruppe der $G_r$, welcher in $\Gamma$ die identische Transformation entspricht. Dann ist vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-19-Eq-7}{(7)}:
\[
\overline{H}_\varkappa = H_\varkappa(\bar{x}, \bar{p}) = H_\varkappa(x, p) \range{\varkappa = 1 \cdots r}
\]
und in Folge dessen auch:
\hypertarget{lie-tg-II-de-Kap-19-Eq-8}{}
\begin{equation}
(\overline{H}_\varkappa f)_{\bar{x}\,\bar{p}} = (H_\varkappa f)_{xp} \range{\varkappa = 1 \cdots r}, \tag{8}
\end{equation}
denn die eingliedrige Gruppe \hyperlink{lie-tg-II-de-Kap-19-Eq-7}{(7)} besteht ja aus homogenen Berührungstransformationen. Die Gleichungen \hyperlink{lie-tg-II-de-Kap-19-Eq-8}{(8)} zeigen, dass die eingliedrige Gruppe \hyperlink{lie-tg-II-de-Kap-19-Eq-7}{(7)} jede einzelne der $r$ infinitesimalen Transformationen: $(H_1 f) \cdots (H_r f)$ invariant lässt; dazu ist aber nach Abschnitt I, S. 259 nothwendig und hinreichend, dass die betreffende eingliedrige Untergruppe der $G_r$ von einer mit: $(H_1 f) \cdots (H_r f)$ vertauschbaren infinitesimalen Transformation erzeugt ist.

Enthält demnach die $G_r$ gerade $m$ unabhängige infinitesimale Transformationen, welche mit $(H_1 f) \cdots (H_r f)$ vertauschbar sind, so enthält die Gruppe $\Gamma$ gerade $r - m$ unabhängige infinitesimale Transformationen, denn es giebt unter der gemachten Voraussetzung in der
\Folio{331}{Kapitel 19}{lie-II-later}{\PrintNumber{331}{331}}$G_r$ gerade $r - m$ unabhängige infinitesimale Transformationen, aus denen sich keine mit $(H_1 f) \cdots (H_r f)$ vertauschbare infinitesimale Transformation linear ableiten lässt, und diesen $r - m$ Transformationen entsprechen, wie man leicht einsieht, ebensoviele unabhängige infinitesimale Transformationen von $\Gamma$.

Es hat keine Schwierigkeit die infinitesimalen Transformationen von $\Gamma$ wirklich aufzustellen.

Ist nämlich:
\[
\lambda_1 (H_1 f) + \cdots + \lambda_r (H_r f)
\]
oder kurz:
\[
\lambda_1 H_1 + \cdots + \lambda_r H_r
\]
die allgemeine infinitesimale Transformation der $G_r$, so lassen sich die endlichen Gleichungen dieser Gruppe in bekannter Weise (Erster Abschnitt, S.~74) durch Reihen nach Potenzen von $\lambda_1 \allowbreak{}\cdots \lambda_r$ ausdrücken:
\hypertarget{lie-tg-II-de-Kap-19-Eq-9}{}
\begin{equation}
\tag{9}
\left\{
\begin{gathered}
\begin{aligned}
x'_i &= x_i + \sum_1^r{}^j \lambda_j \frac{\partial H_j}{\partial p_i} + \cdots \\
p'_i &= p_i - \sum_1^r{}^j \lambda_j \frac{\partial H_j}{\partial x_i} + \cdots
\end{aligned}
\\
\range{i = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Diese Werthe der $x', p'$ tragen wir in $H_\varkappa(x',\allowbreak{} p') = H'_\varkappa$ ein und erhalten so $H'_\varkappa$ nach Potenzen von $\lambda_1 \allowbreak{}\cdots \lambda_r$ entwickelt:
\begin{gather*}
H'_\varkappa = H_\varkappa + \sum_1^r{}^j \lambda_j \sum_1^n{}^i \left(\frac{\partial H_j}{\partial p_i} \frac{\partial H_\varkappa}{\partial x_i} - \frac{\partial H_j}{\partial x_i} \frac{\partial H_\varkappa}{\partial p_i}\right) + \cdots \\
\range{\varkappa = 1 \cdots r},
\end{gather*}
wofür auch geschrieben werden kann:
\hypertarget{lie-tg-II-de-Kap-19-Eq-10}{}
\begin{equation}
\tag{10}
\left\{
\begin{gathered}
\begin{aligned}
H'_\varkappa &= H_\varkappa + \sum_1^r{}^j \lambda_j (H_j H_\varkappa) + \cdots \\
&= H_\varkappa + \sum_{js}^{1 \cdots r} \lambda_j c_{j\varkappa s} H_s + \cdots
\end{aligned}
\\
\range{\varkappa = 1 \cdots r}.
\end{gathered}
\right.
\end{equation}
Wählen wir hierin $\lambda_1 \allowbreak{}\cdots \lambda_r$ unendlich klein, so erhalten wir eine infinitesimale Transformation der Gruppe $\Gamma$, nämlich die folgende:
\[
\sum_1^r{}^j \lambda_j \sum_{\varkappa s}^{1 \cdots r} c_{j\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa},
\]
\Folio{332}{Kapitel 19}{lie-II-later}{\PrintNumber{332}{332}}welche aus den $r$ nachstehenden:
\hypertarget{lie-tg-II-de-Kap-19-Eq-11}{}
\begin{equation}
B_j f = \sum_{\varkappa s}^{1 \cdots r} c_{j\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \range{j = 1 \cdots r} \tag{11}
\end{equation}
linear abgeleitet werden kann.

Es fragt sich, ob hiermit alle infinitesimalen Transformationen von $\Gamma$ gefunden sind, denn es wäre ja von vornherein denkbar, dass man in den Reihenentwickelungen \hyperlink{lie-tg-II-de-Kap-19-Eq-10}{(10)} nach Potenzen der $\lambda$ Glieder zweiter oder noch höherer Ordnung mitnehmen müsste, um wirklich alle infinitesimalen Transformationen von $\Gamma$ zu bekommen.

Um uns über diesen Punkt zu vergewissern, müssen wir zunächst feststellen, wieviele von einander unabhängige unter den infinitesimalen Transformationen $B_1 f \cdots B_r f$ vorhanden sind.

Wenn $B_1 f \cdots B_r f$ nicht von einander unabhängig sind, so besteht zwischen ihnen wenigstens eine Relation von der Form:
\[
l_1 \mathbin{.} B_1 f + \cdots + l_r \mathbin{.} B_r f = 0,
\]
in welcher die $l$ Constanten bezeichnen. Hieraus ergiebt sich, dass der Ausdruck:
\[
\sum_1^r{}^j l_j \sum_1^r{}^s c_{j\varkappa s} H_s
\]
oder, was auf dasselbe hinauskommt, der Ausdruck:
\[
\sum_1^r{}^j l_j (H_j H_\varkappa)_{xp} = \left(\sum_1^r{}^j l_j H_j, H_\varkappa\right)_{xp}
\]
identisch verschwindet, mit andern Worten: die infinitesimale Transformation: $l_1 \mathbin{.} H_1(x,\allowbreak{} p) + \cdots + l_r \mathbin{.} H_r(x,\allowbreak{} p)$ ist mit $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ vertauschbar. Enthält nun die $G_r$ gerade $m$ unabhängige infinitesimale Transformationen, welche mit $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ vertauschbar sind, so bestehen zwischen $B_1 f \cdots B_r f$ gerade $m$ und nicht mehr unabhängige Relationen von der Form: $l_1 B_1 f + \cdots + l_r B_r f = 0$, das heisst: unter den infinitesimalen Transformationen: $B_1 f \cdots B_r f$ giebt es gerade $r - m$ von einander unabhängige, genau so viele wie die Gruppe $\Gamma$ unter der gemachten Voraussetzung enthält. Folglich giebt es in $\Gamma$ keine von $B_1 f \cdots B_r f$ unabhängige infinitesimale Transformation.

Durch eine ähnliche Rechnung wie in Abschnitt I, Kapitel 16, S. 274 findet man, dass $B_1 f \cdots B_r f$ in den Beziehungen:
\begin{gather*}
B_i(B_\varkappa(f)) - B_\varkappa(B_i(f)) = \sum_1^r{}^s c_{i\varkappa s} B_s f \\
\range{i, \varkappa = 1 \cdots r}
\end{gather*}
stehen.

\Folio{333}{Kapitel 19}{lie-II-later}{\PrintNumber{333}{333}}
Hierin liegt ein neuer Beweis dafür, dass $B_1 f \cdots B_r f$ eine Gruppe erzeugen und dass diese Gruppe mit der $G_r$ isomorph ist.

Bemerkt sei noch, dass die infinitesimalen Transformationen: $B_1 f \cdots B_r f$ auch mit:
\[
Bf = \sum_1^r{}^\varkappa H_\varkappa \frac{\partial f}{\partial H_\varkappa}
\]
zusammen eine Gruppe erzeugen; die $r$ Ausdrücke: $B\bigl(B_\varkappa(f)\bigr) - B_\varkappa\bigl(B(f)\bigr)$ verschwinden nämlich sämmtlich identisch.

Die Ergebnisse des gegenwärtigen Kapitels fassen wir zusammen wie folgt:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{55} \gesperrt{\textit{Sind:}}
\begin{gather}
x_i' = F_i(x, p;\, a_1 \cdots a_r), \quad p_i' = \Phi_i(x, p;\, a_1 \cdots a_r) \tag{1} \\
\range{i = 1 \cdots n} \notag
\Sic{2-R4.13}\end{gather}
\gesperrt{\textit{die endlichen Gleichungen einer $r$-gliedrigen Gruppe von homogenen Berührungstransformationen, welche von den infinitesimalen homogenen Berührungstransformationen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ erzeugt ist, so bestehen Relationen von der Gestalt:}}
\begin{gather*}
H_\varkappa(x', p') = \sum_1^r{}^j w_{\varkappa j}(a_1 \cdots a_r) \cdot H_j(x, p) \\
\range{\varkappa = 1 \cdots r}.
\end{gather*}
\gesperrt{\textit{Werden nun $H_1 \cdots H_r$ als unabhängige Veränderliche aufgefasst, so stellen die Gleichungen:}}
\[
H_\varkappa' = \sum_1^r{}^j w_{\varkappa j}(a_1 \cdots a_r) H_j \qquad \range{\varkappa = 1 \cdots r}
\]
\gesperrt{\textit{eine lineare homogene Gruppe dar, welche von den infinitesimalen Transformationen:}}
\begin{equation}
\sum_{\varkappa s}^{1 \cdots r} c_{j\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \qquad \range{j = 1 \cdots r} \tag{11}
\end{equation}
\gesperrt{\textit{erzeugt ist. Diese lineare homogene Gruppe enthält gerade $r - m$ unabhängige infinitesimale Transformationen, sobald die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ gerade $m$ unabhängige infinitesimale Transformationen enthält, welche mit $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ vertauschbar sind.}}\EDNote{fn93}{333}{*)}{\gesperrt{Lie}, Archiv for Mathematik Bd. I, Christiania 1876; Math. Ann. Bd. XVI, S. 495.}

\Folio{334}{Kapitel 19}{lie-II-later}{\PrintNumber{334}{334}}
Die besprochene lineare homogene Gruppe nennen wir die \textit{dualistische der adjungirten Gruppe}; sie ist wie diese mit der ursprünglichen Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ isomorph.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{84}

Sind irgend $r^3$ Constanten $c_{i\varkappa s}$ gegeben, welche die bekannten Relationen:
\hypertarget{lie-tg-II-de-Kap-19-Eq-12}{}
\begin{gather}
\left\{
\begin{gathered}
c_{i\varkappa s} + c_{\varkappa i s} = 0 \\
\sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0
\end{gathered}
\right. \tag{12} \\
\range{i, \varkappa, j, s = 1 \cdots r} \notag
\end{gather}
erfüllen, so giebt es nach \mbox{\hyperlink{lie-tg-II-de-Kap-17}{Kapitel~17}} immer solche $r$-gliedrige Gruppen von homogenen Berührungstransformationen, welche $r$ unabhängige infinitesimale Transformationen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ enthalten, die in den Beziehungen:
\[
(H_i H_\varkappa) = \sum_1^r{}^s c_{i\varkappa s} H_s \qquad \range{i, \varkappa = 1 \cdots r}
\]
stehen. Hieraus geht hervor, dass die infinitesimalen Transformationen:
\begin{gather*}
B_j f = \sum_{\varkappa s}^{1 \cdots r} c_{j\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \\
\range{j = 1 \cdots r}
\end{gather*}
eine, natürlich lineare und homogene Gruppe erzeugen. Das folgt übrigens auch schon aus der auf \mbox{\hyperlink{lie-tg-II-de-S-332}{S.~332}} gemachten Bemerkung. Also:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{19}{1} \textit{Erfüllen $r^3$ Constanten:}
\[
c_{i\varkappa s} \qquad \range{i, \varkappa, s = 1 \cdots r}
\]
\textit{die Relationen:}
\begin{gather}
\left\{
\begin{gathered}
c_{i\varkappa s} + c_{\varkappa i s} = 0 \\
\sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0
\end{gathered}
\right. \tag{12} \\
\range{i, \varkappa, j, s = 1 \cdots r}, \notag
\end{gather}
\textit{so erzeugen die linearen homogenen infinitesimalen Transformationen:}
\begin{gather*}
B_j f = \sum_{\varkappa s}^{1 \cdots r} c_{j\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \\
\range{j = 1 \cdots r}
\end{gather*}
\textit{immer eine Gruppe.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\Folio{335}{Kapitel 19}{lie-II-later}{\PrintNumber{335}{335}}
Wir werden jetzt noch eine neue und im Grunde einfachere Begründung einiger Ergebnisse des \mbox{\hyperlink{lie-tg-II-de-Par-83}{§~83}} kurz entwickeln:

Wir betrachten wiederum die Gruppe:
\[
(H_1 f) \cdots (H_r f)
\]
in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$. Sind nun $x_\varkappa' = F_\varkappa$, $p_\varkappa' = \Phi_\varkappa$ die zugehörigen endlichen Gleichungen und ist $\varphi$ eine beliebige Function der $x, p$, so gilt (vgl. Abschnitt I, S. 74) die Formel:
\[
\varphi(x_1' \cdots x_n',\, p_1' \cdots p_n') = \varphi(x, p) + \sum_1^r{}^j \lambda_j (H_j \varphi) + \frac{1}{1 \mathbin{.} 2} \sum_{i, j}^{1 \cdots r} \lambda_i \lambda_j \bigl(H_i(H_j \varphi)\bigr) + \cdots
\]
und insbesondere ist:
\hypertarget{lie-tg-II-de-Kap-19-Eq-13}{}
\begin{gather}
H_\varkappa(x', p') = H_\varkappa(x, p) + \sum_1^r{}^j \lambda_j (H_j H_\varkappa) + \frac{1}{1 \mathbin{.} 2} \sum_{i, j}^{1 \cdots r} \lambda_i \lambda_j \bigl(H_i(H_j H_\varkappa)\bigr) + \cdots \tag{13} \\
\range{\varkappa = 1 \cdots r}. \notag
\end{gather}
Wird hier $H_\varkappa'$ statt $H_\varkappa(x', p')$ geschrieben und werden ausserdem für die Klammerausdrücke $(H_j H_\varkappa)$ ihre Werthe als Functionen der $H$ eingeführt, so ergeben sich die endlichen Gleichungen der früher betrachteten Gruppe $\Gamma$.

Wir betrachten nun andrerseits in den Veränderlichen $H_1 \cdots H_r$ die $r$ infinitesimalen Transformationen:
\[
B_j f = |H_j f| = \sum_1^r{}^\varkappa |H_j H_\varkappa| \frac{\partial f}{\partial H_\varkappa} = \sum_{\varkappa, s}^{1 \cdots r} c_{j\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa}
\]
sowie die allgemeinste aus ihnen abgeleitete infinitesimale Transformation:
\[
\sum_1^r{}^j \lambda_j B_j f = Cf.
\]
Die endlichen Gleichungen der zugehörigen eingliedrigen Gruppe sind gegeben (vgl. Abschnitt I, S. 74) durch die bekannte Formel:
\[
H_\varkappa' = H_\varkappa + C H_\varkappa + \frac{1}{1 \mathbin{.} 2} C C H_\varkappa + \cdots,
\]
die sich auch folgendermassen schreiben lässt:
\[
H_\varkappa' = H_\varkappa + \sum_1^r{}^j \lambda_j |H_j H_\varkappa| + \frac{1}{1 \mathbin{.} 2} \sum_{i, j}^{1 \cdots r} \lambda_i \lambda_j \bigl|H_i |H_j H_\varkappa|\bigr| + \cdots
\]

Vergleichen wir diese letzte Formel mit der Formel \hyperlink{lie-tg-II-de-Kap-19-Eq-13}{(13)}, so erkennen wir unmittelbar, dass die Gruppe $\Gamma$ von den $r$ infinitesimalen Transformationen $B_j f$ erzeugt ist.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{336}{Kapitel 20}{lie-II-later}{\PrintNumber{336}{336}}
\LieKapitel{lie-tg-II-de}{20}{Bestimmung aller Gruppen von Berührungstransformationen, welche eine gegebene Zusammensetzung haben.}{Kapitel 20. Bestimmung aller Gruppen von Berührungstransformationen, welche eine gegebene Zusammensetzung haben.}

Hat man ein System von $r^3$ solchen Constanten $c_{i\varkappa s}$, welche alle Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-20-Eq-1}{}
\begin{gather}
\left\{
\begin{gathered}
\sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0 \\
c_{i\varkappa s} + c_{\varkappa i s} = 0
\end{gathered}
\right. \tag{1} \\
\range{i, \varkappa, j, s = 1 \cdots r} \notag
\end{gather}
erfüllen, so giebt es, wie in dem \mbox{\hyperlink{lie-tg-II-de-Kap-17}{Kapitel~17}} nachgewiesen ist, immer $r$-gliedrige Transformationsgruppen von der Zusammensetzung $c_{i\varkappa s}$.

Wir werden jetzt \textit{alle $r$-gliedrigen Gruppen von homogenen Berührungstransformationen bestimmen, welche die gegebene Zusammensetzung $c_{i\varkappa s}$ haben.}\EDNote{fn94}{336}{*)}{\gesperrt{Lie}, Theorie der Transformationsgruppen II; Archiv for Mathematik Bd. I, Christiania 1876.} Dabei betrachten wir zwei derartige Gruppen als nicht von einander verschieden, wenn sie durch eine homogene Berührungstransformation mit einander ähnlich sind, und zwar fassen wir den Begriff der Aehnlichkeit in dem allgemeinen auf \mbox{\hyperlink{lie-tg-II-de-S-313}{S.~313}} besprochenen Sinne; wir kümmern uns also nicht darum, ob die beiden Gruppen gleichviele unabhängige Veränderliche enthalten oder nicht.

Ist es uns gelungen, alle $r$-gliedrigen Gruppen von homogenen Berührungstransformationen zu bestimmen, welche die gegebene Zusammensetzung $c_{i\varkappa s}$ haben, so können wir sofort auch alle so zusammengesetzten Gruppen von Berührungstransformationen in $z$, $x_1$, $x_2 \cdots$, $p_1$, $p_2 \cdots$ angeben. Das folgt ohne Weiteres daraus, dass sich nach \mbox{\hyperlink{lie-tg-II-de-S-142}{S.~142}} die unendliche Gruppe aller homogenen Berührungstransformationen in $2n + 2$ Veränderlichen: $y_1 \cdots y_{n+1}$, $q_1 \cdots q_{n+1}$ auf die unendliche Gruppe aller Berührungstransformationen in $2n + 1$ Veränderlichen: $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ holoedrisch isomorph beziehen lässt.

Endlich bestimmen wir noch in dem Schlussparagraphen des Kapitels alle $r$-gliedrigen Gruppen von der Zusammensetzung $c_{i\varkappa s}$, welche aus Berührungstransformationen von der besonderen Form:
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1, 2 \cdots}
\end{gather*}
bestehen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{85}

In den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ sei eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen \Folio{337}{Kapitel 20}{lie-II-later}{\PrintNumber{337}{337}}Berührungstransformationen vorgelegt. Die Zusammensetzung dieser Gruppe sei: $c_{i\varkappa s}$; es mögen also Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-20-Eq-2}{}
\begin{gather}
(H_i H_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} H_s(x, p) \tag{2} \\
\range{i, \varkappa = 1 \cdots r} \notag
\end{gather}
bestehen. Ferner seien die Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ von einander unabhängig, während sich $H_{m+1}(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ folgendermassen durch $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ allein ausdrücken lassen mögen:
\hypertarget{lie-tg-II-de-Kap-20-Eq-3}{}
\begin{gather}
H_{m+j}(x, p) \equiv W_{m+j}\bigl(H_1(x, p) \cdots H_m(x, p)\bigr) \tag{3} \\
\range{j = 1 \cdots r - m}. \notag
\end{gather}

Unter den gemachten Voraussetzungen werden die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-20-Eq-4}{}
\begin{equation}
H_{m+j} - W_{m+j}(H_1 \cdots H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{4}
\end{equation}
bei der Substitution:
\hypertarget{lie-tg-II-de-Kap-20-Eq-5}{}
\begin{equation}
H_1 = H_1(x, p), \cdots H_r = H_r(x, p) \tag{5}
\end{equation}
zu Identitäten, und umgekehrt ist jede Relation zwischen $H_1 \cdots H_r$, welche bei der Substitution \hyperlink{lie-tg-II-de-Kap-20-Eq-5}{(5)} zur Identität wird, eine Folge der Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-4}{(4)}. Nun verschwindet der Ausdruck:
\[
\Bigl(\varphi,\, H_{m+j}(x, p) - W_{m+j}\bigl(H_1(x, p) \cdots H_m(x, p)\bigr)\Bigr)_{xp}
\]
augenscheinlich identisch, welche Function der $x, p$ auch $\varphi$ sein mag; mit Berücksichtigung von \hyperlink{lie-tg-II-de-Kap-20-Eq-2}{(2)} ergiebt sich also, wenn für $\varphi$ nach und nach $H_1 \allowbreak{}\cdots H_m \allowbreak{}\cdots H_r$ gesetzt wird, dass die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-20-Eq-6}{}
\begin{gather}
\sum_1^r{}^s c_{i,\, m+j,\, s} H_s - \sum_1^m{}^\mu \frac{\partial W_{m+j}(H_1 \cdots H_m)}{\partial H_\mu} \cdot \sum_1^r{}^s c_{i\mu s} H_s = 0 \tag{6} \\
\range{i = 1 \cdots r;\; j = 1 \cdots r - m} \notag
\end{gather}
bei der Substitution \hyperlink{lie-tg-II-de-Kap-20-Eq-5}{(5)} identisch erfüllt sind. Folglich müssen die Relationen \hyperlink{lie-tg-II-de-Kap-20-Eq-6}{(6)} zwischen den Grössen $H_1 \cdots H_r$ eine Folge der Relationen \hyperlink{lie-tg-II-de-Kap-20-Eq-4}{(4)} sein. Setzen wir aber wie in \mbox{\hyperlink{lie-tg-II-de-Kap-19}{Kapitel~19}}, \mbox{\hyperlink{lie-tg-II-de-S-332}{S.~332}}:
\begin{gather*}
B_i f = \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \\
\range{i = 1 \cdots r},
\end{gather*}
so lassen sich die Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-6}{(6)} auch schreiben:
\hypertarget{lie-tg-II-de-Kap-20-Eq-6p}{}
\begin{gather}
B_i\bigl(H_{m+j} - W_{m+j}(H_1 \cdots H_m)\bigr) = 0 \tag{6$'$} \\
\range{i = 1 \cdots r;\; j = 1 \cdots r - m}; \notag
\end{gather}
mithin kann die Thatsache, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-6}{(6)} eine Folge der Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-4}{(4)} sind, einfach so ausgesprochen werden:

\Folio{338}{Kapitel 20}{lie-II-later}{\PrintNumber{338}{338}}
Das Gleichungensystem:
\begin{equation}
H_{m+j} - W_{m+j}(H_1 \cdots H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{4}
\end{equation}
in den $r$ Veränderlichen $H_1 \cdots H_r$ gestattet die $r$ infinitesimalen Transformationen: $B_1 f \cdots B_r f$ in diesen Veränderlichen.

Erinnern wir uns endlich noch, dass $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ homogene Functionen erster Ordnung von $p_1 \cdots p_n$ sind, so erkennen wir augenblicklich, dass die $W_{m+j}$ homogene Functionen erster Ordnung von $H_1 \cdots H_m$ sind; hieraus aber geht hervor, dass jede der Gleichungen: $H_{m+j} - W_{m+j} = 0$ die infinitesimale Transformation:
\[
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}
\]
in den Veränderlichen $H_1 \cdots H_r$ gestattet. Dasselbe gilt natürlich von dem ganzen Gleichungensysteme \hyperlink{lie-tg-II-de-Kap-20-Eq-4}{(4)}.

Wir haben somit den Satz:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{20}{1} \textit{Ist: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$, ist ferner die Zusammensetzung dieser Gruppe durch die Gleichungen:}
\[
(H_i H_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} H_s \qquad \range{i, \varkappa = 1 \cdots r}
\]
\textit{bestimmt, sind endlich die Functionen $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ durch gerade $r - m$ unabhängige Relationen verknüpft, welche etwa die Form:}
\begin{equation}
H_{m+j} - W_{m+j}(H_1 \cdots H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{4}
\end{equation}
\textit{erhalten können, so definiren die $r - m$ Gleichungen: $H_{m+j} - W_{m+j} = 0$ in den $r$ unabhängigen Veränderlichen: $H_1 \cdots H_r$ ein Gleichungensystem, welches die $r + 1$ infinitesimalen Transformationen:}
\begin{gather*}
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}, \\
B_i f = \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \qquad \range{i = 1 \cdots r}
\end{gather*}
\textit{in diesen Veränderlichen gestattet.}

Nach dem vorigen Kapitel erzeugen $B_1 f \cdots B_r f$ eine Gruppe, welche zur Adjungirten der Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ dualistisch ist. Auch $B_1 f \cdots B_r f$, $Bf$ erzeugen zusammen eine Gruppe.

\par\Needspace{5\baselineskip}
\Folio{339}{Kapitel 20}{lie-II-later}{\PrintNumber{339}{339}}
\LiePar{lie-tg-II-de}{86}

Jetzt sei umgekehrt irgend ein System von $r^3$ Constanten $c_{i\varkappa s}$ vorgelegt, welches die bekannten Bedingungen:
\begin{equation}
\left\{\begin{gathered}
c_{i\varkappa s} + c_{\varkappa i s} = 0 \\
\sum_1^r{}^\nu (c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu \varkappa s}) = 0 \\
\range{i, \varkappa, j, s = 1 \cdots r}
\end{gathered}\right. \tag{1}
\end{equation}
erfüllt.

Wir bilden mit diesen $c_{i\varkappa s}$ in den Veränderlichen $H_1 \cdots H_r$ die $r$ infinitesimalen Transformationen:
\begin{gather*}
B_i f = \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \\
\range{i = 1 \cdots r},
\end{gather*}
welche allerdings nicht unabhängig von einander zu sein brauchen, aber nach \mbox{\hyperlink{lie-tg-II-de-S-334}{S.~334}}, \mbox{\hyperlink{lie-tg-II-de-Kap-19-Satz-1}{Satz~1}} immer eine lineare homogene Gruppe erzeugen. Wir wählen sodann irgend ein Gleichungensystem in den Veränderlichen $H_1 \cdots H_r$, welches sowohl: $B_1 f \cdots B_r f$ als auch die infinitesimale Transformation:
\[
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}
\]
gestattet und welches ausserdem keine lineare homogene Relation:
\[
c_1 H_1 + \cdots + c_r H_r = 0
\]
zwischen $H_1 \cdots H_r$ nach sich zieht. Das betreffende Gleichungensystem denken wir uns der Einfachheit wegen gleich in aufgelöster Form:
\hypertarget{lie-tg-II-de-Kap-20-Eq-7}{}
\begin{equation}
H_{m+j} - w_{m+j}(H_1 \cdots H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{7}
\end{equation}
vorgelegt; dabei ist es übrigens keineswegs ausgeschlossen, dass die ganze Zahl $m$ gerade gleich $r$ ist: dieser Fall wird immer dann eintreten, wenn das gewählte Gleichungensystem blos aus der identischen Gleichung: $0 = 0$ besteht.

Unter den gemachten Voraussetzungen giebt es nun stets eine $r$-gliedrige Gruppe: $H_1(x_1 \cdots,\allowbreak{} p_1 \cdots) \allowbreak{}\cdots H_r(x_1 \cdots,\allowbreak{} p_1 \cdots)$ von homogenen Berührungstransformationen, welche die gegebene Zusammensetzung $c_{i\varkappa s}$ hat und deren charakteristische Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ gerade durch die $r - m$ Relationen:
\begin{equation}
H_{m+j} - w_{m+j}(H_1 \cdots H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{7}
\end{equation}
nicht aber durch eine von diesen unabhängige Relation verknüpft sind.

\Folio{340}{Kapitel 20}{lie-II-later}{\PrintNumber{340}{340}}
Wir werden das im Folgenden ganz allgemein beweisen, indem wir uns auf die Entwickelungen des \mbox{\hyperlink{lie-tg-II-de-Kap-13}{Kapitels~13}} stützen, doch wollen wir nicht unerwähnt lassen, dass der besondere Fall $m = r$ schon in dem \mbox{\hyperlink{lie-tg-II-de-Kap-17}{Kapitel~17}} seine Erledigung gefunden hat.

Unter $\alpha$ und $\beta$ verstehen wir irgend welche der Zahlen: $1, 2 \cdots m$ und setzen:
\[
|H_\alpha H_\beta| = \sum_1^m{}^\mu c_{\alpha\beta\mu} H_\mu + \sum_1^{r-m}{}^j c_{\alpha\beta,\, m+j} w_{m+j}(H_1 \cdots H_m),
\]
wofür wir auch schreiben können:
\begin{gather*}
|H_\alpha H_\beta| = \sum_1^r{}^s c_{\alpha\beta s} H_s \\
\range{\alpha, \beta = 1 \cdots m},
\end{gather*}
vorausgesetzt, dass wir uns $H_{m+1} \cdots H_r$ vermöge der Gleichungen: $H_{m+j} = w_{m+j}(H_1 \allowbreak{}\cdots H_m)$ als Functionen von $H_1 \cdots H_m$ ausgedrückt denken. Sind ferner $F$ und $\Phi$ zwei beliebige Functionen von $H_1 \cdots H_m$, so definiren wir wie früher den Ausdruck $|F\Phi|$ so:
\[
|F\Phi| = \sum_{\alpha\beta}^{1 \cdots m} |H_\alpha H_\beta| \frac{\partial F}{\partial H_\alpha} \frac{\partial \Phi}{\partial H_\beta}.
\]

Weil das Gleichungensystem: $H_{m+j} - w_{m+j} = 0$ die infinitesimalen Transformationen:
\[
B_i f = \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \qquad \range{i = 1 \cdots r}
\]
gestattet, so werden die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-20-Eq-8}{}
\begin{gather}
\sum_1^r{}^s c_{i,\, m+j,\, s} H_s - \sum_1^m{}^\mu \frac{\partial w_{m+j}(H_1 \cdots H_m)}{\partial H_\mu} \sum_1^r{}^s c_{i\mu s} H_s = 0 \tag{8} \\
\range{i = 1 \cdots r;\quad j = 1 \cdots r - m} \notag
\end{gather}
bei der Substitution:
\[
H_{m+1} = w_{m+1}(H_1 \cdots H_m), \cdots H_r = w_r(H_1 \cdots H_m)
\]
zu Identitäten. Hieraus ergiebt sich, dass die Gleichungen:
\begin{align*}
|H_\alpha w_{m+j}| &= \sum_1^m{}^\beta |H_\alpha H_\beta| \frac{\partial w_{m+j}}{\partial H_\beta} \\
&= \sum_1^m{}^\beta \frac{\partial w_{m+j}}{\partial H_\beta} \sum_1^r{}^s c_{\alpha\beta s} H_s
\end{align*}
\Folio{341}{Kapitel 20}{lie-II-later}{\PrintNumber{341}{341}}die folgende Gestalt erhalten können:
\[
|H_\alpha w_{m+j}| = \sum_1^r{}^s c_{\alpha,\, m+j,\, s} H_s.
\]
In derselben Weise finden wir:
\begin{align*}
|w_{m+\varkappa} w_{m+j}| &= \sum_1^m{}^\beta |w_{m+\varkappa} H_\beta| \frac{\partial w_{m+j}}{\partial H_\beta} \\
&= \sum_1^r{}^s c_{m+\varkappa,\, m+j,\, s} H_s;
\end{align*}
es gilt also die Formel:
\[
|H_i H_\varkappa| = \sum_1^r{}^s c_{i\varkappa s} H_s
\]
allgemein für $i,\allowbreak{} \varkappa = 1 \allowbreak{}\cdots r$, wenn man nur überall $H_{m+1} \cdots H_r$ bezüglich durch $w_{m+1} \cdots w_r$ ersetzt. Erinnern wir uns daher, dass die $c_{i\varkappa s}$ den bekannten Relationen \hyperlink{lie-tg-II-de-Kap-20-Eq-1}{(1)} genügen, so sehen wir, dass die Gleichung:
\[
||H_i H_\varkappa| H_j| + ||H_\varkappa H_j| H_i| + ||H_j H_i| H_\varkappa| = 0
\]
identisch besteht, welche unter den Zahlen $1, 2 \cdots r$ auch $i, \varkappa, j$ sein mögen; sie besteht daher insbesondere auch, wenn $i, \varkappa, j$ drei beliebige unter den Zahlen $1, 2 \cdots m$ bezeichnen.

Endlich muss noch betont werden, dass die $m^2$ Ausdrücke: $|H_\alpha H_\beta|$ homogene Functionen erster Ordnung von $H_1 \cdots H_m$ sind; es folgt das unmittelbar daraus, dass das Gleichungensystem: $H_{m+j} - w_{m+j} = 0$ die infinitesimale Transformation:
\[
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}
\]
gestattet.

Dem \mbox{\hyperlink{lie-tg-II-de-Thm-38}{Theoreme~38}} in \mbox{\hyperlink{lie-tg-II-de-Kap-13}{Kap.~13}}, \mbox{\hyperlink{lie-tg-II-de-S-248}{S.~248}} entnehmen wir jetzt, dass es in einer geeigneten Anzahl von Veränderlichen: $x_1 \cdots$, $p_1 \cdots$ eine $m$-gliedrige homogene Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ giebt, deren $m$ unabhängige Functionen $H_\alpha(x, p)$ in den Beziehungen:
\begin{gather*}
(H_\alpha H_\beta)_{xp} = \sum_1^m{}^\mu c_{\alpha\beta\mu} H_\mu(x, p) + \sum_1^{r-m}{}^j c_{\alpha\beta,\, m+j} w_{m+j}(H_1 \cdots H_m) \\
\range{\alpha, \beta = 1 \cdots m}
\end{gather*}
stehen und ausserdem in den $p$ homogen von erster Ordnung sind. Wir denken uns eine solche $m$-gliedrige Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ bestimmt. Setzen wir dann:
\[
w_{m+j}\bigl(H_1(x, p) \cdots H_m(x, p)\bigr) = H_{m+j}(x, p) \qquad \range{j = 1 \cdots r - m},
\]
\Folio{342}{Kapitel 20}{lie-II-later}{\PrintNumber{342}{342}}so werden offenbar auch die $H_{m+j}(x, p)$ homogen von erster Ordnung in den $p$, und es ist überdies klar, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-8}{(8)} bei der Substitution: $H_1 = H_1(x,\allowbreak{} p),\allowbreak{} \allowbreak{}\cdots H_r = H_r(x,\allowbreak{} p)$ identisch erfüllt sind. Für $\alpha,\allowbreak{} \beta = 1 \allowbreak{}\cdots m$, $j,\allowbreak{} \varkappa = 1 \allowbreak{}\cdots r - m$ erhalten wir daher die Relationen:
\begin{align*}
(H_\alpha H_\beta)_{xp} &= \sum_1^r{}^s c_{\alpha\beta s} H_s(x, p) \\
(H_\alpha H_{m+j})_{xp} &= \sum_1^m{}^\beta (H_\alpha H_\beta)_{xp} \frac{\partial w_{m+j}}{\partial H_\beta} = \sum_1^r{}^s c_{\alpha,\, m+j,\, s} H_s(x, p) \\
(H_{m+\varkappa} H_{m+j})_{xp} &= \sum_1^m{}^\beta (H_{m+\varkappa} H_\beta)_{xp} \frac{\partial w_{m+j}}{\partial H_\beta} = \sum_1^r{}^s c_{m+\varkappa,\, m+j,\, s} H_s(x, p).
\end{align*}
Da nun zwischen $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ augenscheinlich keine Relation bestehen kann, welche von den Gleichungen:
\begin{equation}
H_{m+j} - w_{m+j}(H_1 \cdots H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{7}
\end{equation}
unabhängig ist, und da aus diesen letzteren nach unsrer Voraussetzung keine lineare homogene Relation: $c_1 H_1 + \cdots + c_r H_r = 0$ folgt, so ist $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen. Diese Gruppe aber hat wirklich die gegebene Zusammensetzung $c_{i\varkappa s}$ und ihre charakteristischen Functionen sind wirklich gerade durch die $r - m$ unabhängigen von uns gewählten Relationen \hyperlink{lie-tg-II-de-Kap-20-Eq-7}{(7)} verknüpft. Damit ist die auf \mbox{\hyperlink{lie-tg-II-de-S-339}{S.~339}}, aufgestellte Behauptung bewiesen.

Es sei nun: $\mathfrak{H}_1(y_1 \cdots,\allowbreak{} q_1 \cdots) \allowbreak{}\cdots \mathfrak{H}_r(y_1 \cdots,\allowbreak{} q_1 \cdots)$ irgend eine andere $r$-gliedrige Gruppe von homogenen Berührungstransformationen, welche ebenfalls die gegebene Zusammensetzung $c_{i\varkappa s}$ hat, und zwar mögen ihre charakteristischen Functionen: $\mathfrak{H}_1(y,\allowbreak{} q) \allowbreak{}\cdots \mathfrak{H}_r(y,\allowbreak{} q)$ ebenso beschaffen sein wie: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$, es sollen also erstens die Beziehungen:
\[
(\mathfrak{H}_i \mathfrak{H}_\varkappa)_{yq} = \sum_1^r{}^s c_{i\varkappa s} \mathfrak{H}_s(y, q) \qquad \range{i, \varkappa = 1 \cdots r}
\]
bestehen und zweitens sollen sich $\mathfrak{H}_{m+1}(y,\allowbreak{} q) \allowbreak{}\cdots \mathfrak{H}_r(y,\allowbreak{} q)$ durch die von einander unabhängigen Functionen: $\mathfrak{H}_1(y,\allowbreak{} q) \allowbreak{}\cdots \mathfrak{H}_m(y,\allowbreak{} q)$ ebenso ausdrücken wie $H_{m+1}(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ durch $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$:
\begin{gather*}
\mathfrak{H}_{m+j}(y, q) \equiv w_{m+j}\bigl(\mathfrak{H}_1(y, q) \cdots \mathfrak{H}_m(y, q)\bigr) \\
\range{j = 1 \cdots r - m}.
\end{gather*}
Dagegen soll die Zahl der Veränderlichen: $y_1 \cdots$, $q_1 \cdots$ nicht gerade gleich der Zahl der $x_1 \cdots$, $p_1 \cdots$ sein. Unter diesen Voraussetzungen sind nach dem \mbox{\hyperlink{lie-tg-II-de-Thm-52}{Theoreme~52}}, \mbox{\hyperlink{lie-tg-II-de-S-311}{S.~311}} die beiden Gruppen: $H_1 \cdots H_r$ und
\Folio{343}{Kapitel 20}{lie-II-later}{\PrintNumber{343}{343}}$\mathfrak{H}_1 \allowbreak{}\cdots \mathfrak{H}_r$ mit einander durch eine homogene Berührungstransformation ähnlich, das Wort „ähnlich“ in dem auf \mbox{\hyperlink{lie-tg-II-de-S-313}{S.~313}} definirten weiteren Sinne gefasst.

Kennen wir daher auch nur eine einzige $r$-gliedrige Gruppe von homogenen Berührungstransformationen, deren charakteristische Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ in den Beziehungen:
\[
(H_i H_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} H_s \qquad \range{i, \varkappa = 1 \cdots r}
\]
stehen und gerade durch $r - m$ unabhängige Relationen von der Form:
\[
H_{m+j} = w_{m+j}(H_1 \cdots H_m) \qquad \range{j = 1 \cdots r - m}
\]
verknüpft sind, so kennen wir überhaupt alle Gruppen von dieser Beschaffenheit; alle diese Gruppen sind aber von dem Standpunkte aus, welchen wir hier einnehmen (vgl. \mbox{\hyperlink{lie-tg-II-de-S-336}{S.~336}}), nicht für verschieden zu achten.

Wir wollen diese Ergebnisse zunächst in einem besonderen Satze zusammenstellen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{20}{2} \textit{Befriedigen die $r^3$ Constanten $c_{i\varkappa s}$ die Gleichungen:}
\begin{equation}
\left\{
\begin{gathered}
\sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0 \\
c_{i\varkappa s} + c_{\varkappa i s} = 0
\end{gathered}
\right. \tag{1}
\end{equation}
\textit{und ist:}
\begin{equation}
H_{m+j} - w_{m+j}(H_1 \cdots H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{7}
\end{equation}
\textit{irgend ein $(r - m)$-gliedriges Gleichungensystem, welches die $r + 1$ infinitesimalen Transformationen:}
\begin{gather*}
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r} \\
B_i f = \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \qquad \range{i = 1 \cdots r}
\end{gather*}
\textit{in den Veränderlichen $H_1 \cdots H_r$ gestattet, welches aber keine lineare homogene Relation: $c_1 H_1 + \cdots + c_r H_r = 0$ zwischen den $H$ nach sich zieht, so giebt es immer eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen, deren charakteristische Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ in den Beziehungen:}
\[
(H_i H_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} H_s(x, p) \qquad \range{i, \varkappa = 1 \cdots r}
\]
\textit{stehen und gerade durch die Relationen} \hyperlink{lie-tg-II-de-Kap-20-Eq-7}{(7)} \textit{verknüpft sind, während zwischen $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ keine Relation besteht. Man findet eine}
\Folio{344}{Kapitel 20}{lie-II-later}{\PrintNumber{344}{344}}\textit{solche Gruppe, wenn man in hinreichend vielen Veränderlichen: $x_1, x_2 \cdots$, $p_1, p_2 \cdots$ eine $m$-gliedrige homogene Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ bestimmt, deren $m$ Functionen $H_1 \cdots H_m$ in den $p$ homogen von erster Ordnung sind und die Relationen:}
\begin{gather*}
(H_\alpha H_\beta)_{xp} = \sum_1^m{}^\mu c_{\alpha\beta\mu} H_\mu + \sum_1^{r-m}{}^j c_{\alpha\beta,\,m+j} w_{m+j}(H_1 \cdots H_m) \\
\range{\alpha, \beta = 1 \cdots m}
\end{gather*}
\textit{identisch befriedigen; die betreffende Gruppe von homogenen Berührungstransformationen hat alsdann die Form:}
\begin{gather*}
H_1(x, p) \cdots H_m(x, p) \\
H_{m+j}(x, p) \equiv w_{m+j}\bigl(H_1(x, p) \cdots H_m(x, p)\bigr) \\
\range{j = 1 \cdots r - m}.
\end{gather*}
\textit{Jede andere derartige Gruppe von homogenen Berührungstransformationen ist mit der so gefundenen Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ durch eine homogene Berührungstransformation ähnlich.}

Wünscht man zu wissen, welches die geringste Anzahl von Veränderlichen: $x_1 \cdots$, $p_1 \cdots$ ist, in denen es eine $r$-gliedrige Gruppe von der hier betrachteten Beschaffenheit giebt, so hat man nur nach Anleitung von \mbox{\hyperlink{lie-tg-II-de-S-191}{S.~191}} die Anzahl $\pi$ der unabhängigen ausgezeichneten Functionen zu bestimmen, welche die $m$-gliedrige Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ enthält; die kleinste mögliche Zahl von Veränderlichen ist dann: $m + \pi$. Die Zahl $\pi$ kann selbstverständlich gefunden werden, ohne dass man die Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ wirklich bestimmt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{87}

Aus den Entwickelungen der beiden vorhergehenden Paragraphen geht unmittelbar hervor, wie man zu verfahren hat, um \textit{alle} $r$-gliedrigen Gruppen von homogenen Berührungstransformationen zu bestimmen, welche eine gegebene Zusammensetzung $c_{i\varkappa s}$ haben.

In \mbox{\hyperlink{lie-tg-II-de-Par-85}{§~85}} sahen wir, dass zu jeder $r$-gliedrigen Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ ein gewisses Gleichungensystem in den Veränderlichen: $H_1 \cdots H_r$ gehört, welches die $r + 1$ infinitesimalen Transformationen: $Bf$, $B_1 f \cdots B_r f$ gestattet. In \mbox{\hyperlink{lie-tg-II-de-Par-86}{§~86}} ist gezeigt, dass auch umgekehrt zu jedem Gleichungensysteme in $H_1 \cdots H_r$, welches $Bf$, $B_1 f \cdots B_r f$ gestattet und welches keine Relation von der Form:
\[
c_1 H_1 + \cdots + c_r H_r = 0
\]
nach sich zieht, eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen gefunden werden kann und dass alle zu dem betreffenden
\Folio{345}{Kapitel 20}{lie-II-later}{\PrintNumber{345}{345}}Gleichungensysteme gehörigen Gruppen durch homogene Berührungstransformation mit einander ähnlich sind. Mithin bekommen wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{56} \gesperrt{\textit{Alle $r$-gliedrigen Gruppen von homogenen Berührungstransformationen, welche eine gegebene Zusammensetzung $c_{i\varkappa s}$ haben, können folgendermassen gefunden werden: Man bilde zunächst in den Veränderlichen $H_1 \cdots H_r$ die $r + 1$ infinitesimalen Transformationen:}}
\begin{gather*}
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}, \\
B_i f = \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \qquad \range{i = 1 \cdots r},
\end{gather*}
\gesperrt{\textit{welche eine lineare homogene Transformationsgruppe erzeugen. Sodann bestimme man in $H_1 \cdots H_r$ alle Gleichungensysteme, welche $Bf$, $B_1 f \cdots B_r f$ gestatten, schliesse aber dabei alle solchen aus, welche eine lineare homogene Relation: $c_1 H_1 + \cdots + c_r H_r = 0$ zur Folge haben. Ist:}}
\[
H_{m+j} = w_{m+j}(H_1 \cdots H_m) \qquad \range{j = 1 \cdots r - m}
\]
\gesperrt{\textit{eines der gefundenen Gleichungensysteme, so bestimme man nach den Regeln des \mbox{\hyperlink{lie-tg-II-de-Kap-20-Satz-2}{Satzes~2}}, \mbox{\hyperlink{lie-tg-II-de-S-343}{S.~343}} in einer geeigneten Anzahl von Veränderlichen: $x_1 \cdots$, $p_1 \cdots$ eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$, deren charakteristische Functionen: $H_1 \cdots H_r$ in den Beziehungen:}}
\[
(H_i H_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} H_s \qquad \range{i, \varkappa = 1 \cdots r}
\]
\gesperrt{\textit{stehen und durch die $r - m$ Relationen: $H_{m+j} - w_{m+j} = 0$ verknüpft sind, während zwischen $H_1 \cdots H_m$ allein keine Relation besteht. In dieser Weise muss man alle gefundenen Gleichungensysteme behandeln. Jede $r$-gliedrige Gruppe von homogenen Berührungstransformationen, welche die Zusammensetzung $c_{i\varkappa s}$ hat, ist alsdann mit einer der erhaltenen Gruppen durch homogene Berührungstransformation ähnlich.}}\EDNote{fn95}{345}{*)}{\gesperrt{Lie}, Archiv for Math. Bd. I, Christiania 1876; Math. Ann. Bd. XVI; Berichte der Kgl. Sächsischen Ges. d. W., Februar 1888.}

In dem vorstehenden Theoreme liegt, dass \textit{die Bestimmung aller $r$-gliedrigen Gruppen von homogenen Berührungstransformationen, welche eine gegebene Zusammensetzung haben, jedenfalls durch Integration von simultanen Systemen gewöhnlicher Differentialgleichungen geleistet werden kann.}\EDMark{fn95}{*)}

\Folio{346}{Kapitel 20}{lie-II-later}{\PrintNumber{346}{346}}
Zunächst ist nämlich \textit{die Bestimmung aller Gleichungensysteme, welche die infinitesimalen Transformationen $Bf$, $B_1 f \cdots B_r f$ gestatten, eine ausführbare Operation.} Es beruht das darauf, dass die von $Bf$, $B_1 f \cdots B_r f$ erzeugte Gruppe linear und homogen ist, dass also ihre endlichen Transformationen durch Auflösung algebraischer Gleichungen gefunden werden können; aus den endlichen Transformationen dieser Gruppe lassen sich aber die besprochenen invarianten Gleichungensysteme nach Abschn. I, Kap. 14, Theorem 37, S. 226 durch Elimination ermitteln.

Andrerseits handelt es sich nach \mbox{\hyperlink{lie-tg-II-de-Kap-20-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-343}{S.~343}} noch um die Bestimmung einer $m$-gliedrigen Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ von gewisser Beschaffenheit. Wir haben aber in \mbox{\hyperlink{lie-tg-II-de-Kap-13}{Kapitel~13}}, \mbox{\hyperlink{lie-tg-II-de-S-244}{S.~244}} f. gesehen, dass zu dieser Bestimmung nur die Integration simultaner Systeme von gewöhnlichen Differentialgleichungen erforderlich ist.

Sehr nahe liegt die Frage nach der kleinsten Zahl von Veränderlichen: $x_1 \cdots$, $p_1 \cdots$, in denen es eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen giebt, welche die Zusammensetzung $c_{i\varkappa s}$ besitzt. Um sie zu beantworten, bestimme man zu jedem Gleichungensysteme, welches die infinitesimalen Transformationen: $Bf$, $B_1 f \cdots B_r f$ gestattet, die zugehörige auf \mbox{\hyperlink{lie-tg-II-de-S-344}{S.~344}} definirte Zahl $\pi$. Die kleinste unter den sich ergebenden Zahlen $m + \pi$ ist die gesuchte Zahl von Veränderlichen. Dabei ist es augenscheinlich gar nicht nöthig, eine Gruppe von der Zusammensetzung $c_{i\varkappa s}$ zu kennen.

Da wir auf Grund des \mbox{\hyperlink{lie-tg-II-de-Thm-56}{Theorems~56}} alle $r$-gliedrigen Gruppen von homogenen Berührungstransformationen finden können, welche eine gegebene Zusammensetzung $c_{i\varkappa s}$ haben, so sind wir, wie schon im Anfang des Kapitels (auf \mbox{\hyperlink{lie-tg-II-de-S-336}{S.~336}}) hervorgehoben wurde, auch \textit{im Stande, alle $r$-gliedrigen Gruppen von Berührungstransformationen in $z$, $x_1 \cdots$, $p_1 \cdots$ zu bestimmen, deren Zusammensetzung die gegebene ist.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{88}

Das Problem der Bestimmung aller $r$-gliedrigen Gruppen von homogenen Berührungstransformationen mit gegebener Zusammensetzung $c_{i\varkappa s}$ führte uns auf das andere: eine $m$-gliedrige homogene Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ zu bestimmen, deren Functionen $H_1 \cdots H_m$ in den $p$ homogen von erster Ordnung sind und die Relationen:
\begin{gather*}
(H_\alpha H_\beta)_{xp} = \sum_1^m{}^\mu c_{\alpha\beta\mu} H_\mu + \sum_1^{r-m}{}^j c_{\alpha\beta,\,m+j} w_{m+j}(H_1 \cdots H_m) = |H_\alpha H_\beta| \\
\range{\alpha, \beta = 1 \cdots m}
\end{gather*}
\Folio{347}{Kapitel 20}{lie-II-later}{\PrintNumber{347}{347}}identisch erfüllen. Dass es eine solche Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ giebt, folgte aus den Entwickelungen in \mbox{\hyperlink{lie-tg-II-de-Kap-13}{Kapitel~13}}, \mbox{\hyperlink{lie-tg-II-de-Par-63}{§~63}}, welche zeigen, dass immer $m$ unabhängige Functionen: $X_1 \cdots X_\alpha$, $P_1 \cdots P_\beta$ von $H_1 \cdots H_m$ vorhanden sind, welche die bekannten Relationen:
\begin{gather*}
|X_i X_\varkappa| = |X_i P_\varkappa| = |P_i P_\varkappa| = 0, \qquad |P_i X_i| = 1 \\
\sum_1^m{}^\varkappa H_\varkappa \frac{\partial X_i}{\partial H_\varkappa} = 0, \qquad \sum_1^m{}^\varkappa H_\varkappa \frac{\partial P_i}{\partial H_\varkappa} = P_i
\end{gather*}
erfüllen. Das citirte Kapitel enthielt überdies eine Methode zur Auffindung von $m$ solchen Grössen $X$, $P$ und damit eine Methode, eine homogene Functionengruppe von der verlangten Beschaffenheit durch \textit{Integration von gewöhnlichen Differentialgleichungen} zu bestimmen.

Jene Methode ist nun keineswegs diejenige, welche am Einfachsten zum Ziele führt, es erhebt sich daher die Frage, welche Methode die einfachste ist. Diese Frage gehört aber in das Gebiet der Differentialgleichungen und soll deshalb hier nicht ausführlich behandelt werden; nur mit den ausgezeichneten Functionen der gesuchten Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ werden wir uns eingehend beschäftigen; die Bestimmung derselben als Functionen von $H_1 \cdots H_m$ gestaltet sich nämlich besonders einfach und verlangt, wie wir sehen werden, nur ausführbare Operationen.

Es seien: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ irgend $m$ unabhängige Functionen, welche in den $p$ homogen von erster Ordnung sind und welche die Relationen:
\hypertarget{lie-tg-II-de-Kap-20-Eq-9}{}
\begin{gather}
(H_\alpha H_\beta)_{xp} = \sum_1^m{}^\mu c_{\alpha\beta\mu} H_\mu + \sum_1^{r-m}{}^j c_{\alpha\beta,\,m+j} w_{m+j}(H_1 \cdots H_m) \tag{9} \\
\range{\alpha, \beta = 1 \cdots m} \notag
\end{gather}
identisch befriedigen. Wir setzen diese Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ durchaus nicht als gegeben voraus, aber wir wissen ja, dass es $m$ solche Functionen giebt und deshalb können wir von ihnen reden.

Die allgemeinste ausgezeichnete Function: $U(H_1 \cdots H_m)$ der $m$-gliedrigen homogenen Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ ist nach \mbox{\hyperlink{lie-tg-II-de-S-189}{S.~189}} f. die allgemeinste gemeinsame Lösung der $m$ linearen partiellen Differentialgleichungen:
\begin{gather*}
(H_\alpha H_1) \frac{\partial f}{\partial H_1} + \cdots + (H_\alpha H_m) \frac{\partial f}{\partial H_m} = 0 \\
\range{\alpha = 1 \cdots m}
\end{gather*}
in den Veränderlichen $H_1 \cdots H_m$, in unsrem Falle also die allgemeinste gemeinsame Lösung der $m$ Gleichungen:
\Folio{348}{Kapitel 20}{lie-II-later}{\PrintNumber{348}{348}}
\hypertarget{lie-tg-II-de-Kap-20-Eq-10}{}
\begin{gather}
\sum_1^m{}^\beta \left\{\sum_1^m{}^\mu c_{\alpha\beta\mu} H_\mu + \sum_1^{r-m}{}^j c_{\alpha\beta,\, m+j} w_{m+j}(H_1 \cdots H_m)\right\} \frac{\partial U}{\partial H_\beta} = 0 \tag{10} \\
\range{\alpha = 1 \cdots m}. \notag
\end{gather}
Die unabhängigen unter diesen Gleichungen bilden ein vollständiges System, aus dessen Gliederzahl sich sogleich die Anzahl der von einander unabhängigen ausgezeichneten Functionen der Gruppe ergiebt.

Wir werden nachweisen, dass die gemeinsamen Lösungen der Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-10}{(10)} durch ausführbare Operationen gefunden werden können.

Zu dem Zwecke deuten wir $H_1 \cdots H_r$ als die Punktcoordinaten eines $r$-fach ausgedehnten Raumes. Die Punkte dieses Raumes werden bei der Gruppe:
\[
B_i f = \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \qquad \range{i = 1 \cdots r}
\]
transformirt und zwar so, dass die Mannigfaltigkeit, welche durch die Gleichungen:
\[
H_{m+j} - w_{m+j}(H_1 \cdots H_m) = 0 \qquad \range{j = 1 \cdots r - m}
\]
dargestellt wird, invariant bleibt.

Die Punkte der besprochenen Mannigfaltigkeit werden bei der Gruppe: $B_1 f \cdots B_r f$ unter einander vertauscht und zwar nach Abschn. I, S. 233, Theorem~40 ebenfalls durch eine Gruppe. Wenn wir $H_1 \cdots H_m$ als Coordinaten der einzelnen Punkte auf der Mannigfaltigkeit:
\[
H_{m+j} - w_{m+j} = 0
\]
ansehen, erscheinen die infinitesimalen Transformationen dieser neuen Gruppe in der Gestalt:
\hypertarget{lie-tg-II-de-Kap-20-Eq-11}{}
\begin{gather}
W_\varkappa f = \sum_1^m{}^\beta \left\{\sum_1^m{}^\mu c_{\varkappa\beta\mu} H_\mu + \sum_1^{r-m}{}^j c_{\varkappa\beta,\, m+j} w_{m+j}\right\} \frac{\partial f}{\partial H_\beta} \tag{11} \\
\range{\varkappa = 1 \cdots r}. \notag
\end{gather}
Berücksichtigen wir aber, dass das Gleichungensystem:
\[
H_{m+j} - w_{m+j} = 0
\]
die $r$ infinitesimalen Transformationen $B_i f$ gestattet, dass also die Gleichungen:
\begin{gather*}
B_i\bigl(H_{m+j} - w_{m+j}(H_1 \cdots H_m)\bigr) = 0 \\
\range{i = 1 \cdots r;\; j = 1 \cdots r - m}
\end{gather*}
bei der Substitution:
\[
H_{m+1} = w_{m+1}(H_1 \cdots H_m), \cdots H_r = w_r(H_1 \cdots H_m)
\]
zu Identitäten werden, so erkennen wir, dass $W_1 f \cdots W_r f$ durch die identischen Relationen:
\Folio{349}{Kapitel 20}{lie-II-later}{\PrintNumber{349}{349}}
\begin{gather*}
W_{m+j} f \equiv \sum_1^m{}^\beta \frac{\partial w_{m+j}}{\partial H_\beta} \cdot W_\beta f \\
\range{j = 1 \cdots r - m}
\end{gather*}
verknüpft sind. Hieraus folgt, dass das System der Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-10}{(10)} mit dem Systeme der Gleichungen: $W_1 f = 0,\allowbreak{} \allowbreak{}\cdots W_r f = 0$ äquivalent ist, mit andern Worten: \textit{die gemeinsamen Lösungen der Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-10}{(10)} sind nichts anderes als die Invarianten der Gruppe: $W_1 f \cdots W_r f$.}

Diese Invarianten aber lassen sich durch ausführbare Operationen finden. Es ist ja zunächst durch ausführbare Operationen möglich, die endlichen Gleichungen der Gruppe: $B_1 f \cdots B_r f$ aufzustellen. Hat man aber diese gefunden, so kann man nach Abschn. I, S. 233 sofort die endlichen Gleichungen der Gruppe: $W_1 f \cdots W_r f$ hinschreiben, welche die Punkte der invarianten Mannigfaltigkeit: $H_{m+j} - w_{m+j} = 0$ transformirt. Die Invarianten der Gruppe: $W_1 f \cdots W_r f$ findet man dann durch Elimination (Abschn. I, Theorem 35, S. 218).

Damit ist bewiesen, dass man die ausgezeichneten Functionen der $m$-gliedrigen Functionengruppe: $H_1 \cdots H_m$ durch ausführbare Operationen ermitteln kann.

Jede absolute Invariante der Gruppe: $W_1 f \cdots W_r f$ liefert, gleich einer willkürlichen Constanten gesetzt, eine Schaar von $\infty^1$ Theilgebieten der Mannigfaltigkeit: $H_{m+j} - w_{m+j} = 0$. Natürlich bleibt jedes einzelne dieser Theilgebiete bei der Gruppe: $W_1 f \cdots W_r f$ und zugleich bei der Gruppe: $B_1 f \cdots B_r f$ invariant. Ist daher die Mannigfaltigkeit: $H_{m+j} - w_{m+j} = 0$ eine von denen, welche wir in Abschn. I, S. 224 als „die kleinsten bei der Gruppe: $B_1 f \cdots B_r f$ invarianten Mannigfaltigkeiten“ bezeichneten, so enthält die Functionengruppe: $H_1 \cdots H_m$ gar keine ausgezeichneten Functionen; solche Functionen treten vielmehr dann und nur dann auf, wenn die Gruppe: $B_1 f \cdots B_r f$ die Mannigfaltigkeit: $H_{m+j} - w_{m+j} = 0$ in eine continuirliche Schaar einzeln invarianter Theilgebiete zerlegt.

Unter den ausgezeichneten Functionen der $m$-gliedrigen homogenen Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ giebt es insbesondere solche, welche in den $p$ homogen von nullter Ordnung sind. Es ist bemerkenswerth, dass auch diese durch ausführbare Operationen gefunden werden können.

In der That, die ausgezeichneten Functionen nullter Ordnung der Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ sind diejenigen ihrer ausgezeichneten Functionen, welche in $H_1 \cdots H_m$ homogen von nullter
\Folio{350}{Kapitel 20}{lie-II-later}{\PrintNumber{350}{350}}Ordnung sind, oder, was auf dasselbe hinauskommt, diejenigen Functionen von $H_1 \cdots H_m$, welche die infinitesimale Transformation:
\[
Wf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_m \frac{\partial f}{\partial H_m}
\]
gestatten. In Folge dessen lassen sie sich auch definiren als die Invarianten der Transformationsgruppe: $W_1 f \allowbreak{}\cdots W_r f,\allowbreak{} Wf$; dass man aber die Invarianten dieser Gruppe durch ausführbare Operationen finden kann, liegt auf der Hand.

Enthält die homogene Functionengruppe: $H_1(x,\allowbreak{} p) \cdot\cdot H_m(x,\allowbreak{} p)$ gerade $l$ unabhängige ausgezeichnete Functionen, so bildet der Inbegriff aller ihrer ausgezeichneten Functionen nach \mbox{\hyperlink{lie-tg-II-de-S-218}{S.~218}}, \mbox{\hyperlink{lie-tg-II-de-Kap-11-Satz-4}{Satz~4}} eine $l$-gliedrige homogene Functionengruppe, deren Functionen paarweise in Involution liegen. Wir werden jetzt noch zeigen, in welcher Weise man diese $l$-gliedrige Functionengruppe auf eine kanonische Form bringen kann.

Sind alle ausgezeichneten Functionen der Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ von nullter Ordnung in den $p$, so bestimmen wir --- durch ausführbare Operationen --- $l$ unabhängige unter ihnen, etwa:
\[
U_1\left(\frac{H_1}{H_m} \cdots \frac{H_{m-1}}{H_m}\right) \cdots U_l\left(\frac{H_1}{H_m} \cdots \frac{H_{m-1}}{H_m}\right),
\]
dann ist: $U_1 \cdots U_l$ bereits eine kanonische Form unsrer $l$-gliedrigen Functionengruppe. In jedem andern Fall enthält die Functionengruppe: $H_1 \cdots H_m$ blos $l - 1$ unabhängige ausgezeichnete Functionen nullter Ordnung. Wir denken uns daher $l - 1$ solche:
\[
\mathfrak{U}_1\left(\frac{H_1}{H_m} \cdots \frac{H_{m-1}}{H_m}\right) \cdots \mathfrak{U}_{l-1}\left(\frac{H_1}{H_m} \cdots \frac{H_{m-1}}{H_m}\right)
\]
und irgend eine von denselben unabhängige ausgezeichnete Function: $U(H_1 \cdots H_m)$ bestimmt --- alles durch ausführbare Operationen. Um nun die Functionengruppe: $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_{l-1},\allowbreak{} U$ auf eine kanonische Form zu bringen, müssen wir noch eine Function $F(\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_{l-1},\allowbreak{} U)$ aufsuchen, welche in den $p$ oder, was auf dasselbe hinauskommt, in $H_1 \cdots H_m$ homogen von erster Ordnung ist. Für diese Function $F$ erhalten wir die Differentialgleichung:
\[
\sum_1^m{}^\mu H_\mu \frac{\partial F}{\partial H_\mu} = F,
\]
welche augenscheinlich die einfache Form:
\[
\sum_1^m{}^\mu H_\mu \frac{\partial U}{\partial H_\mu} \cdot \frac{\partial F}{\partial U} = F
\]
\Folio{351}{Kapitel 20}{lie-II-later}{\PrintNumber{351}{351}}annimmt. Hier lässt sich der Faktor von $\frac{\partial F}{\partial U}$, welcher sicher nicht verschwindet, als Function von $\mathfrak{U}_1 \allowbreak{}\cdots \mathfrak{U}_{l-1},\allowbreak{} U$ darstellen, also wird $F$ selbst durch eine Quadratur gefunden. Kennt man $F$, so ist: $F\mathfrak{U}_1,\allowbreak{} \allowbreak{}\cdots F\mathfrak{U}_{l-1},\allowbreak{} F$ eine kanonische Form der $l$-gliedrigen Functionengruppe.

Wir sprechen die Ergebnisse dieses Paragraphen folgendermassen aus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{57} \gesperrt{\textit{Befriedigen die $r^3$ Constanten $c_{i\varkappa s}$ die Gleichungen:}}
\begin{equation}
\left\{
\begin{gathered}
\sum_1^r{}^\nu \{c_{i\varkappa\nu} c_{\nu js} + c_{\varkappa j\nu} c_{\nu is} + c_{ji\nu} c_{\nu\varkappa s}\} = 0 \\
c_{i\varkappa s} + c_{\varkappa is} = 0
\end{gathered}
\right. \tag{1}
\end{equation}
\gesperrt{\textit{und gestattet das Gleichungensystem:}}
\begin{equation}
H_{m+j} - w_{m+j}(H_1 \cdots H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{7}
\end{equation}
\gesperrt{\textit{die $r + 1$ infinitesimalen Transformationen:}}
\begin{gather*}
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r} \\
B_i f = \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \qquad \range{i = 1 \cdots r},
\end{gather*}
\gesperrt{\textit{so giebt es in einer geeigneten Anzahl von Veränderlichen: $x_1 \cdots,\allowbreak{} p_1 \cdots$ stets $m$ unabhängige Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$, welche in den $p$ homogen von erster Ordnung sind und welche die Gleichungen:}}
\begin{gather}
(H_\alpha H_\beta)_{xp} = \sum_1^m{}^\mu c_{\alpha\beta\mu} H_\mu + \sum_1^{r-m}{}^j c_{\alpha\beta,\, m+j} w_{m+j}(H_1 \cdots H_m) \tag{9} \\
\range{\alpha, \beta = 1 \cdots m} \notag
\end{gather}
\gesperrt{\textit{identisch befriedigen. Man kann immer, auch wenn man noch nicht $m$ solche Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ kennt, durch ausführbare Operationen alle ausgezeichneten Functionen $U(H_1 \cdots H_m)$ der von $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ bestimmten $m$-gliedrigen homogenen Functionengruppe durch $H_1 \cdots H_m$ ausdrücken und insbesondere auch alle ausgezeichneten Functionen nullter Ordnung dieser Functionengruppe. Will man die homogene Functionengruppe, welche von den ausgezeichneten Functionen der Functionengruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_m(x,\allowbreak{} p)$ gebildet wird, auf eine kanonische Form bringen, so bedarf man dazu, abgesehen von ausführbaren Operationen, höchstens einer Quadratur.}}

\Folio{352}{Kapitel 20}{lie-II-later}{\PrintNumber{352}{352}}
Noch wollen wir den folgenden Satz aufstellen, der in dem eben ausgesprochenen Theoreme enthalten ist.

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{20}{3} \textit{Ist in den $2n$ Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n$ eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen vorgelegt, so kann man stets durch ausführbare Operationen alle ausgezeichneten Functionen und alle ausgezeichneten Functionen nullter Ordnung der homogenen Functionengruppe finden, welche von den unabhängigen unter den Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bestimmt wird. Will man die von allen diesen ausgezeichneten Functionen gebildete homogene Functionengruppe auf eine kanonische Form bringen, so bedarf man dazu, abgesehen von ausführbaren Operationen, höchstens einer Quadratur.}

\begin{kleindruck}
Im Vorangehenden wurden die ausgezeichneten Functionen unsrer unbekannten Functionengruppe $H_1 \cdots H_m$ als Functionen von $H_1 \cdots H_m$ durch eine einzige nicht einmal immer nöthige Quadratur ausgedrückt. Um jetzt $m$ unabhängige Functionen $X_1 \allowbreak{}\cdots X_\alpha,\allowbreak{} P_1 \allowbreak{}\cdots P_\beta$ von $H_1 \cdots H_m$ zu finden, welche die bekannten Relationen:
\hypertarget{lie-tg-II-de-Kap-20-Eq-A}{}
\begin{equation}
\left\{
\begin{gathered}
|P_i X_i| = 1, \quad |X_i X_\varkappa| = |X_i P_\varkappa| = |P_i P_\varkappa| = 0 \qquad \range{i \neq \varkappa} \\
\sum_1^m{}^\varkappa H_\varkappa \frac{\partial X_i}{\partial H_\varkappa} = 0, \quad \sum_1^m{}^\varkappa H_\varkappa \frac{\partial P_i}{\partial H_\varkappa} = P_i
\end{gathered}
\right. \tag{A}
\end{equation}
erfüllen, sind gewisse Integrationen erforderlich. Wir werden, jedoch ohne ausführliche Begründung, angeben, wie diese Bestimmung sich am einfachsten durchführen lässt; dabei beschränken wir uns der Einfachheit wegen auf den Fall, dass alle ausgezeichneten Functionen unsrer Functionengruppe von nullter Ordnung in den $H_\varkappa$ sind.

Es seien:
\[
N_1 = \mathsf{N}_1(H_1 \cdots H_m), \cdots N_\nu = \mathsf{N}_\nu(H_1 \cdots H_m)
\]
die schon gefundenen ausgezeichneten Functionen unsrer Gruppe. Ist nun $m = 2\mu + \nu$ und dementsprechend $X_1 \allowbreak{}\cdots X_\mu \allowbreak{}\cdots X_{\mu+\nu},\allowbreak{} P_1 \allowbreak{}\cdots P_\mu$ die typische Form unsrer homogenen Functionengruppe, so setzen wir:
\[
X_{\mu+1} = N_1, \cdots X_{\mu+\nu} = N_\nu
\]
und wählen eine beliebige von $N_1 \cdots N_\nu$ unabhängige Function nullter Ordnung von $H_1 \cdots H_m$ als $X_1$. Sodann bilden wir die beiden linearen partiellen Differentialgleichungen:
\[
|X_1 f| = 0, \quad \sum_1^m{}^\varkappa H_\varkappa \frac{\partial f}{\partial H_\varkappa} = 0,
\]
welche offenbar gemeinsame Lösungen besitzen und wählen eine von $N_1 \cdots N_\nu$ und $X_1$ unabhängige Lösung als $X_2$. Ferner wählen wir eine von $N_1 \allowbreak{}\cdots N_\nu,\allowbreak{} X_1$ und $X_2$ unabhängige Lösung der Gleichungen:
\[
|X_1 f| = 0, \quad |X_2 f| = 0, \quad \sum_1^m{}^\varkappa H_\varkappa \frac{\partial f}{\partial H_\varkappa} = 0
\]
\end{kleindruck}
\Folio{353}{Kapitel 20}{lie-II-later}{\PrintNumber{353}{353}}als $X_3$, und so weiter. In dieser Weise finden wir nach und nach gerade $\mu$ Functionen nullter Ordnung: $X_1,\allowbreak{} X_2 \allowbreak{}\cdots X_\mu$ von $H_1 \cdots H_m$, welche mit $X_{\mu+1} \allowbreak{}\cdots X_{\mu+\nu}$ zusammen ein $(\mu + \nu)$-gliedriges Involutionssystem bilden.

Sodann suchen wir $\mu$ Functionen: $P_1 \cdots P_\mu$ von $H_1 \cdots H_m$, welche die Gleichungen:
\begin{gather*}
|X_\varkappa P_i| = 0, \quad |P_i X_i| = 1, \quad \sum_1^m{}^s H_s \frac{\partial P_i}{\partial H_s} = P_i \\
\range{\varkappa \neq i, \quad i = 1, 2 \cdots \mu, \quad \varkappa = 1 \cdots \mu + \nu}
\end{gather*}
erfüllen. Es ergiebt sich, dass diese Gleichungen für jedes $i$ eine einzige gemeinsame Lösung $P_i$ besitzen, welche ohne Integration gefunden wird, und ausserdem dass alle $|P_i P_\varkappa|$ identisch verschwinden.

Hiermit sind $2\mu + \nu$ unabhängige Functionen: $X_1 \allowbreak{}\cdots X_{\mu+\nu}$, $P_1 \cdots P_\mu$ von $H_1 \cdots H_m$ gefunden, welche die Relationen \hyperlink{lie-tg-II-de-Kap-20-Eq-A}{(A)} erfüllen; werden sodann die $H_\varkappa$ als Functionen von den $X$ und $P$:
\[
H_\varkappa = V_\varkappa(X_1 \cdots X_{\mu+\nu}, P_1 \cdots P_\mu)
\]
ausgedrückt, so bestimmen die $m$ Functionen:
\[
H_\varkappa = V_\varkappa(x_1 \cdots x_{\mu+\nu}, p_1 \cdots p_\mu)
\]
in den Veränderlichen $x_1 \allowbreak{}\cdots x_{\mu+\nu}$, $p_1 \allowbreak{}\cdots p_{\mu+\nu}$ eine Functionengruppe, welche die verlangte Beschaffenheit besitzt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{89}

Um die bisherigen Entwickelungen durch ein Beispiel zu erläutern, wollen wir alle dreigliedrigen Gruppen: $H_1(x,\allowbreak{} p),\allowbreak{} H_2(x,\allowbreak{} p),\allowbreak{} H_3(x,\allowbreak{} p)$ von homogenen Berührungstransformationen bestimmen, welche mit der allgemeinen projectiven Gruppe:
\[
X_1 f = \frac{df}{dx}, \quad X_2 f = x \frac{df}{dx}, \quad X_3 f = x^2 \frac{df}{dx}
\]
der einfach ausgedehnten Mannigfaltigkeit gleichzusammengesetzt sind.

Es soll werden:
\[
(H_1 H_2)_{xp} = H_1, \quad (H_1 H_3)_{xp} = 2H_2, \quad (H_2 H_3)_{xp} = H_3,
\]
wir erhalten daher:
\begin{align*}
B_1 f &= H_1 \frac{\partial f}{\partial H_2} + 2H_2 \frac{\partial f}{\partial H_3} \\
B_2 f &= -H_1 \frac{\partial f}{\partial H_1} + H_3 \frac{\partial f}{\partial H_3} \\
B_3 f &= -2H_2 \frac{\partial f}{\partial H_1} - H_3 \frac{\partial f}{\partial H_2},
\end{align*}
wozu noch:
\[
Bf = H_1 \frac{\partial f}{\partial H_1} + H_2 \frac{\partial f}{\partial H_2} + H_3 \frac{\partial f}{\partial H_3}
\]
tritt.

\Folio{354}{Kapitel 20}{lie-II-later}{\PrintNumber{354}{354}}
Durch Bildung aller drei- und zweireihigen Determinanten der Matrix:
\[
\begin{vmatrix}
0 & H_1 & 2H_2 \\
-H_1 & 0 & H_3 \\
-2H_2 & -H_3 & 0 \\
H_1 & H_2 & H_3
\end{vmatrix}
\]
überzeugt man sich leicht, dass: $H_1 H_3 - H_2^2 = 0$ das einzige bei der Gruppe: $B_1 f,\allowbreak{} B_2 f,\allowbreak{} B_3 f,\allowbreak{} Bf$ invariante Gleichungensystem ist, welches keine in den $H$ lineare Gleichung enthält. Es müssen daher zwei Fälle unterschieden werden und in jedem dieser beiden Fälle genügt es, \textit{eine} zugehörige Gruppe anzugeben, alle andern sind dann mit dieser einen durch homogene Berührungstransformation ähnlich.

Im ersten Falle sind $H_1, H_2, H_3$ überhaupt nicht durch Relationen verknüpft. Um die ausgezeichneten Functionen der Functionengruppe: $H_1, H_2, H_3$ zu finden, haben wir daher $H_1, H_2, H_3$ als Punktcoordinaten im dreifach ausgedehnten Raume zu deuten und zu untersuchen, ob die Gruppe: $B_1 f, B_2 f, B_3 f$ diesen Raum in eine continuirliche Schaar von einzeln invarianten Mannigfaltigkeiten zerlegt. Wir finden, dass jede der $\infty^1$ Flächen zweiten Grades: $H_1 H_3 - H_2^2 = \mathrm{const.}$ bei der Gruppe: $B_1 f, B_2 f, B_3 f$ invariant bleibt, dass aber diese Flächen nicht in continuirliche Schaaren invarianter Theilgebiete zerfallen. Hieraus folgt, dass die allgemeinste ausgezeichnete Function der Functionengruppe: $H_1, H_2, H_3$ eine willkürliche Function von: $H_1 H_3 - H_2^2$ ist. Eine kanonische Form der von diesen ausgezeichneten Functionen gebildeten homogenen Functionengruppe ist die Function erster Ordnung: $\sqrt{H_1 H_3 - H_2^2}$. Als Repräsentant der hierher gehörigen Gruppen von homogenen Berührungstransformationen kann die folgende dienen:
\[
H_1 = p_1 + p_2, \quad H_2 = x_1 p_1 + x_2 p_2, \quad H_3 = x_1^2 p_1 + x_2^2 p_2;
\]
in weniger als vier Veränderlichen $x_1 \cdots,\allowbreak{} p_1 \cdots$ giebt es offenbar gar keine derartige Gruppe.

Der zweite Fall ist durch die Gleichung: $H_1 H_3 - H_2^2 = 0$ gekennzeichnet, welche einen bei der Gruppe: $B_i f, Bf$ invarianten Kegel zweiten Grades darstellt. Die zugehörige Functionengruppe: $H_1, H_2$ ist zweigliedrig und enthält keine ausgezeichneten Functionen. Das letztere erkennt man entweder aus der Relation: $(H_1 H_2) = H_1$ oder daraus, dass jener Kegel bei der Gruppe: $B_1 f, B_2 f, B_3 f$ nicht in eine continuirliche Schaar von invarianten Theilgebieten zerfällt. Alle hierher
\Folio{355}{Kapitel 20}{lie-II-later}{\PrintNumber{355}{355}}gehörigen Gruppen von homogenen Berührungstransformationen sind mit der Gruppe:
\[
H_1 = p_1, \quad H_2 = x_1 p_1, \quad H_3 = x_1^2 p_1
\]
durch homogene Berührungstransformation ähnlich.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{90}

Die Ergebnisse der §\mbox{\hyperlink{lie-tg-II-de-Par-86}{§~86}}, 87 sind nach einer gewissen Richtung hin unvollständig und bedürfen noch der Ergänzung. Wir haben allerdings gezeigt, wie man alle Gruppen von homogenen Berührungstransformationen finden kann, welche von gegebener Zusammensetzung $c_{i\varkappa s}$ sind. Bisher wissen wir aber nur Folgendes:

\textit{Erstens.} Zu jedem Gleichungensysteme in $H_1 \cdots H_r$, welches bei der Gruppe: $B_1 f \allowbreak{}\cdots B_r f,\allowbreak{} Bf$ invariant bleibt und keine lineare Relation zwischen den $H$ liefert, gehören gewisse $r$-gliedrige Gruppen von homogenen Berührungstransformationen, welche die Zusammensetzung $c_{i\varkappa s}$ haben und welche mit einander durch homogene Berührungstransformation ähnlich sind. \textit{Zweitens.} Hat man zu jedem der besprochenen Gleichungensysteme \textit{eine} zugehörige Gruppe aufgestellt, so ist jede $r$-gliedrige Gruppe von homogenen Berührungstransformationen, welche die Zusammensetzung $c_{i\varkappa s}$ hat, mit einer der gefundenen Gruppen durch homogene Berührungstransformation ähnlich.

Dagegen wissen wir noch nicht, wann zwei verschiedene unter jenen Gleichungensystemen auch zwei Gruppen liefern, welche wir als verschieden betrachten, das heisst zwei Gruppen, welche nicht durch homogene Berührungstransformation mit einander ähnlich sind, das Wort „ähnlich“ in dem weiteren auf \mbox{\hyperlink{lie-tg-II-de-S-313}{S.~313}} definirten Sinne genommen. Wir müssen daher noch die Bedingungen aufstellen, unter denen zwei verschiedene Gleichungensysteme in den $H$ zu zwei mit einander ähnlichen Gruppen führen. Das wollen wir jetzt ausführen, können aber dabei voraussetzen, dass die beiden Gleichungensysteme ein und dieselbe Anzahl unabhängiger Gleichungen enthalten, thäten sie das nämlich nicht, so würden sie sicher zwei Gruppen liefern, die nicht mit einander ähnlich sind.

Es sei wie früher:
\begin{equation}
H_{m+j} - w_{m+j}(H_1 \cdots H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{7}
\end{equation}
ein Gleichungensystem, welches die Gruppe:
\Folio{356}{Kapitel 20}{lie-II-later}{\PrintNumber{356}{356}}
\begin{align*}
Bf &= H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r} \\
B_i f &= \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \qquad \range{i = 1 \cdots r}
\end{align*}
gestattet und keine lineare homogene Relation zwischen den $H$ nach sich zieht. Eine zugehörige $r$-gliedrige Gruppe von homogenen Berührungstransformationen sei:
\[
H_1(x_1 \cdots, p_1 \cdots) \cdots H_r(x_1 \cdots, p_1 \cdots),
\]
wo die Functionen $H_\varkappa(x, p)$ in den Beziehungen:
\hypertarget{lie-tg-II-de-Kap-20-Eq-12}{}
\begin{equation}
(H_i H_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} H_s \qquad \range{i, \varkappa = 1 \cdots r} \tag{12}
\end{equation}
stehen.

Andrerseits sei:
\hypertarget{lie-tg-II-de-Kap-20-Eq-7p}{}
\begin{equation}
\mathfrak{H}_{\alpha_{m+j}} = \mathfrak{w}_{m+j}(\mathfrak{H}_{\alpha_1} \cdots \mathfrak{H}_{\alpha_m}) \qquad \range{j = 1 \cdots r - m} \tag{7$'$}
\end{equation}
ein Gleichungensystem in $\mathfrak{H}_1 \allowbreak{}\cdots \mathfrak{H}_r$, welches die Gruppe:
\begin{align*}
\mathfrak{B}f &= \mathfrak{H}_1 \frac{\partial f}{\partial \mathfrak{H}_1} + \cdots + \mathfrak{H}_r \frac{\partial f}{\partial \mathfrak{H}_r} \\
\mathfrak{B}_i f &= \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} \mathfrak{H}_s \frac{\partial f}{\partial \mathfrak{H}_\varkappa} \qquad \range{i = 1 \cdots r}
\end{align*}
gestattet. Eine zugehörige $r$-gliedrige Gruppe von homogenen Berührungstransformationen sei:
\[
\mathfrak{H}_1(y_1 \cdots, q_1 \cdots) \cdots \mathfrak{H}_r(y_1 \cdots, q_1 \cdots),
\]
wo die $\mathfrak{H}_\varkappa(y,\allowbreak{} q)$ in den Beziehungen:
\hypertarget{lie-tg-II-de-Kap-20-Eq-12p}{}
\begin{equation}
(\mathfrak{H}_i \mathfrak{H}_\varkappa)_{yq} = \sum_1^r{}^s c_{i\varkappa s} \mathfrak{H}_s \qquad \range{i, \varkappa = 1 \cdots r} \tag{12$'$}
\end{equation}
stehen.

Sind zwei solche Berührungstransformationsgruppen $H_1 \cdots H_r$ und $\mathfrak{H}_1 \allowbreak{}\cdots \mathfrak{H}_r$ schon bekannt, so ist es leicht zu entscheiden, ob sie im Sinne von \mbox{\hyperlink{lie-tg-II-de-S-313}{S.~313}} durch eine homogene Berührungstransformation ähnlich sind.

Wir können nämlich ohne Beschränkung der Allgemeinheit voraussetzen, dass die Zahl der $y, q$ und die Zahl der $x, p$ einander gleich sind. Wäre nämlich zum Beispiel die Zahl der $y, q$ kleiner als die der $x, p$, so könnten wir wie auf \mbox{\hyperlink{lie-tg-II-de-S-313}{S.~313}} zu den $y, q$ gewisse neue Veränderliche $y, q$ hinzufügen, welche bei der Gruppe: $\mathfrak{H}_1(y,\allowbreak{} q) \allowbreak{}\cdots \mathfrak{H}_r(y,\allowbreak{} q)$ nicht transformirt werden. Wir wollen daher annehmen, dass sowohl die Zahl der $x, p$ als die Zahl der $y, q$ gleich $2n$ ist.

\Folio{357}{Kapitel 20}{lie-II-later}{\PrintNumber{357}{357}}
Sollen nun die beiden Gruppen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ und: $\mathfrak{H}_1(y,\allowbreak{} q) \allowbreak{}\cdots \mathfrak{H}_r(y,\allowbreak{} q)$ mit einander ähnlich sein, so ist nach \mbox{\hyperlink{lie-tg-II-de-Thm-51}{Theorem~51}}, \mbox{\hyperlink{lie-tg-II-de-S-309}{S.~309}} nothwendig und hinreichend, dass es eine homogene Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-20-Eq-13}{}
\begin{equation}
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \qquad \range{i = 1 \cdots n} \tag{13}
\end{equation}
giebt, vermöge deren jedes $\mathfrak{H}_i(y, q)$ die Form:
\hypertarget{lie-tg-II-de-Kap-20-Eq-14}{}
\begin{equation}
\mathfrak{H}_i(y, q) = \sum_1^r{}^j g_{ij} H_j(x, p) \qquad \range{i = 1 \cdots r} \tag{14}
\end{equation}
annimmt; dabei bezeichnen die $g_{ij}$ Constanten, deren Determinante nicht verschwindet. Existirt eine solche Transformation, so erfüllen die $r$ infinitesimalen Transformationen:
\[
\overline{H}_i(x, p) = \sum_1^r{}^j g_{ij} H_j(x, p) \qquad \range{i = 1 \cdots r}
\]
die Relationen:
\hypertarget{lie-tg-II-de-Kap-20-Eq-A-2}{}
\begin{equation}
(\overline{H}_i \overline{H}_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} \overline{H}_s, \tag{A}
\end{equation}
während das Gleichungensystem:
\[
\overline{H}_{\alpha_{m+j}} = \mathfrak{w}_{m+j}\left(\overline{H}_{\alpha_1} \cdots \overline{H}_{\alpha_m}\right) \qquad \range{j = 1 \cdots r - m}
\]
mit dem Gleichungensysteme $H_{m+j} = w_{m+j}(H_1 \allowbreak{}\cdots H_m)$ äquivalent wird. Ist es andrerseits möglich $r^2$ solche Constanten $g_{ij}$ mit nichtverschwindender Determinante zu finden, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-A-2}{(A)} bestehen, während das Gleichungensystem $\overline{H}_{\alpha_{m+j}} = \mathfrak{w}_{m+j}$ mit dem Gleichungensysteme $H_{m+j} = w_{m+j}$ äquivalent wird, so giebt es (\mbox{\hyperlink{lie-tg-II-de-Thm-52}{Theorem~52}}, \mbox{\hyperlink{lie-tg-II-de-S-311}{S.~311}}) sicher eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-20-Eq-13}{(13)}, welche jedes $\mathfrak{H}_i(y, q)$ auf die Form $\sum{}^j g_{ij} H_j(x,\allowbreak{} p)$ bringt.

Sind daher schon zwei homogene Berührungstransformationsgruppen $H_1 \cdots H_r$ und $\mathfrak{H}_1 \allowbreak{}\cdots \mathfrak{H}_r$ bekannt, welche in der auseinandergesetzten Weise zu den Gleichungensystemen \hyperlink{lie-tg-II-de-Kap-20-Eq-7}{(7)} und \hyperlink{lie-tg-II-de-Kap-20-Eq-7p}{$(7')$} gehören, so lässt sich die Frage, ob diese beiden Gleichungensysteme ähnliche Gruppen liefern, nach den Entwickelungen des vorletzten Kapitels ohne weiteres erledigen.

Wir stellen uns aber hier auf den Standpunkt, dass wir nur die beiden Gleichungensysteme \hyperlink{lie-tg-II-de-Kap-20-Eq-7}{(7)} und \hyperlink{lie-tg-II-de-Kap-20-Eq-7p}{$(7')$} kennen, und wir wünschen zu wissen, ob die zugehörigen noch unbekannten Berührungstransformationsgruppen, welche wir fortwährend mit $H_1 \cdots H_r$ und $\mathfrak{H}_1 \allowbreak{}\cdots \mathfrak{H}_r$ bezeichnen, durch homogene Berührungstransformation ähnlich sind oder nicht.

\Folio{358}{Kapitel 20}{lie-II-later}{\PrintNumber{358}{358}}
Giebt es eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-20-Eq-13}{(13)}, welche jedes $\mathfrak{H}_i(y, q)$ auf die Form $\sum^j g_{ij} H_j(x,\allowbreak{} p)$ bringt, so ist identisch:
\hypertarget{lie-tg-II-de-Kap-20-Eq-15}{}
\begin{equation}
\mathfrak{H}_i(Y, Q) \equiv \sum_1^r{}^j g_{ij} H_j(x, p) \range{i = 1 \cdots r}. \tag{15}
\end{equation}
Setzen wir diese Werthe in die Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-12p}{$(12')$} ein und berücksichtigen wir, dass $(\mathfrak{H}_i \mathfrak{H}_\varkappa)_{xp} = (\mathfrak{H}_i \mathfrak{H}_\varkappa)_{yq}$ ist (vgl. \mbox{\hyperlink{lie-tg-II-de-S-131}{S.~131}}), so ergiebt sich mit Benutzung von \hyperlink{lie-tg-II-de-Kap-20-Eq-12}{(12)}, dass die Gleichungen:
\begin{gather*}
\sum_{j\pi}^{1 \cdots r} g_{ij} g_{\varkappa\pi} \sum_1^r{}^s c_{j\pi s} H_s(x, p) = \sum_1^r{}^\tau c_{i\varkappa\tau} \sum_1^r{}^s g_{\tau s} H_s(x, p) \\
\range{i, \varkappa = 1 \cdots r}
\end{gather*}
identisch erfüllt sind, diese aber zerlegen sich, weil $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ nicht durch eine lineare Relation verknüpft sind, in die folgenden:
\hypertarget{lie-tg-II-de-Kap-20-Eq-16}{}
\begin{gather}
\sum_{j\pi}^{1 \cdots r} g_{ij} g_{\varkappa\pi} c_{j\pi s} = \sum_1^r{}^\tau c_{i\varkappa\tau} g_{\tau s} \tag{16} \\
\range{i, \varkappa, s = 1 \cdots r}. \notag
\end{gather}
Setzen wir andrerseits die Werthe \hyperlink{lie-tg-II-de-Kap-20-Eq-15}{(15)} der $\mathfrak{H}_i(Y, Q)$ in die Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-7p}{$(7')$} ein, welche von den $\mathfrak{H}_i(y, q)$ und also auch von den $\mathfrak{H}_i(Y, Q)$ identisch erfüllt werden, so ergeben sich $r - m$ unabhängige Gleichungen zwischen den $H$, welche von den Functionen $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ identisch erfüllt werden. Das System dieser $r - m$ unabhängigen Gleichungen muss aber augenscheinlich mit dem Systeme:
\begin{equation}
H_{m+j} - w_{m+j}(H_1 \cdots H_m) = 0 \range{j = 1 \cdots r - m} \tag{7}
\end{equation}
äquivalent sein, denn: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ sind durch keine von den Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-7}{(7)} unabhängige Relation verknüpft.

Soll es daher eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-20-Eq-13}{(13)} von der beschriebenen Beschaffenheit geben, so ist jedenfalls Folgendes nothwendig: \textit{Es muss möglich sein $r^2$ Constanten $g_{ij}$ mit nicht verschwindender Determinante zu bestimmen, welche erstens die Gleichungen} \hyperlink{lie-tg-II-de-Kap-20-Eq-16}{(16)} \textit{identisch erfüllen und welche zweitens so beschaffen sind, dass das Gleichungensystem} \hyperlink{lie-tg-II-de-Kap-20-Eq-7p}{$(7')$} \textit{bei der Substitution:}
\[
\mathfrak{H}_i = \sum_1^r{}^j g_{ij} H_j \range{i = 1 \cdots r}
\]
\textit{in ein Gleichungensystem übergeht, welches mit dem Systeme} \hyperlink{lie-tg-II-de-Kap-20-Eq-7}{(7)} \textit{äquivalent ist.}

Die gefundenen nothwendigen Bedingungen sind nun aber zugleich hinreichend. Giebt es nämlich $r^2$ Constanten $g_{ij}$, welche die \Folio{359}{Kapitel 20}{lie-II-later}{\PrintNumber{359}{359}}angegebenen Eigenschaften besitzen, so stehen die $r$ charakteristischen Functionen:
\[
\overline{H}_i(x, p) = \sum_1^r{}^j g_{ij} H_j(x, p) \range{i = 1 \cdots r}
\]
augenscheinlich in den Beziehungen:
\[
(\overline{H}_i \overline{H}_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} \overline{H}_s(x, p) \range{i, \varkappa = 1 \cdots r}
\]
und sind ausserdem gerade durch die $r - m$ unabhängigen Relationen:
\[
\overline{H}_{\alpha_{m+j}} = \mathfrak{w}_{m+j}(\overline{H}_{\alpha_1} \cdots \overline{H}_{\alpha_m}) \range{j = 1 \cdots r - m}
\]
verknüpft, es giebt daher nach \mbox{\hyperlink{lie-tg-II-de-Thm-52}{Theorem~52}}, \mbox{\hyperlink{lie-tg-II-de-S-311}{S.~311}} sicher eine homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-20-Eq-13}{(13)}, welche $\overline{H}_1(x,\allowbreak{} p) \allowbreak{}\cdots \overline{H}_r(x,\allowbreak{} p)$ bezüglich in: $\mathfrak{H}_1(y,\allowbreak{} q) \allowbreak{}\cdots \mathfrak{H}_r(y,\allowbreak{} q)$ überführt, und diese Berührungstransformation erfüllt alle gestellten Forderungen.

Wir wollen die gewonnenen Ergebnisse zunächst noch einmal zusammenfassen; dabei bedienen wir uns zweckmässig der beiden Symbole:
\hypertarget{lie-tg-II-de-Kap-20-Eq-17}{}
\begin{equation}
\left\{
\begin{aligned}
\sum_{i\varkappa}^{1 \cdots r} \frac{\partial \varphi(H_1 \cdots H_r)}{\partial H_i} \cdot \frac{\partial \chi(H_1 \cdots H_r)}{\partial H_\varkappa} \cdot \sum_1^r{}^s c_{i\varkappa s} H_s &= |\varphi\chi|_H \\
\sum_{i\varkappa}^{1 \cdots r} \frac{\partial U(\mathfrak{H}_1 \cdots \mathfrak{H}_r)}{\partial \mathfrak{H}_i} \cdot \frac{\partial V(\mathfrak{H}_1 \cdots \mathfrak{H}_r)}{\partial \mathfrak{H}_\varkappa} \cdot \sum_1^r{}^s c_{i\varkappa s} \mathfrak{H}_s &= |UV|_\mathfrak{H},
\end{aligned}
\right. \tag{17}
\end{equation}
dann können wir sagen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{20}{4} \textit{Hat man in den Veränderlichen $H_1 \cdots H_r$ zwei $(r - m)$-gliedrige Gleichungensysteme:}
\[
H_{m+j} = w_{m+j}(H_1 \cdots H_m) \range{j = 1 \cdots r - m}
\]
\textit{und:}
\[
H_{\alpha_{m+j}} = \mathfrak{w}_{m+j}(H_{\alpha_1} \cdots H_{\alpha_m}) \range{j = 1 \cdots r - m},
\]
\textit{welche beide die Gruppe: $Bf$, $B_1 f \cdots B_r f$ zulassen und beide keine lineare homogene Relation zwischen $H_1 \cdots H_r$ nach sich ziehen, so liefern dieselben dann und nur dann solche $r$-gliedrige Gruppen von homogenen Berührungstransformationen mit der Zusammensetzung $c_{i\varkappa s}$, welche durch homogene Berührungstransformation mit einander ähnlich sind, wenn es möglich ist $r^2$ Constanten $g_{ij}$ mit nicht verschwindender Determinante anzugeben, welche die folgenden Eigenschaften besitzen: Erstens müssen die $r$ Ausdrücke:}
\[
\mathfrak{H}_i = \sum_1^r{}^j g_{ij} H_j \range{i = 1 \cdots r}
\]
\Folio{360}{Kapitel 20}{lie-II-later}{\PrintNumber{360}{360}}\textit{die symbolischen Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-20-Eq-18}{}
\begin{equation}
|\mathfrak{H}_i \mathfrak{H}_\varkappa|_H = |\mathfrak{H}_i \mathfrak{H}_\varkappa|_\mathfrak{H} \range{i, \varkappa = 1 \cdots r} \tag{18}
\end{equation}
\textit{oder ausführlicher geschrieben, die Gleichungen:}
\hypertarget{lie-tg-II-de-Kap-20-Eq-19}{}
\begin{gather}
\sum_{j\pi}^{1 \cdots r} g_{ij} g_{\varkappa\pi} \sum_1^r{}^s c_{j\pi s} H_s = \sum_1^r{}^\tau c_{i\varkappa\tau} \sum_1^r{}^s g_{\tau s} H_s \tag{19} \\
\range{i, \varkappa = 1 \cdots r} \notag
\end{gather}
\textit{für alle Werthe der $H$ identisch erfüllen und zweitens muss das Gleichungensystem:}
\[
\mathfrak{H}_{\alpha_{m+j}} = \mathfrak{w}_{m+j}(\mathfrak{H}_{\alpha_1} \cdots \mathfrak{H}_{\alpha_m}) \range{j = 1 \cdots r - m}
\]
\textit{bei der Substitution:}
\[
\mathfrak{H}_i = \sum_1^r{}^j g_{ij} H_j \range{i = 1 \cdots r}
\]
\textit{mit dem Systeme: $H_{m+j} = w_{m+j}(H_1 \allowbreak{}\cdots H_m)$ äquivalent werden.}

Das in dem vorstehenden Satze ausgesprochene Kriterium wollen wir jetzt noch etwas umgestalten.

Bestehen die symbolischen Gleichungen:
\begin{equation}
|\mathfrak{H}_i \mathfrak{H}_\varkappa|_H = |\mathfrak{H}_i \mathfrak{H}_\varkappa|_\mathfrak{H} \range{i, \varkappa = 1 \cdots r} \tag{18}
\end{equation}
für alle Werthe von $H_1 \cdots H_r$ identisch, so ist zugleich identisch:
\hypertarget{lie-tg-II-de-Kap-20-Eq-20}{}
\begin{equation}
|\varphi f|_H = |\varphi f|_\mathfrak{H}, \tag{20}
\end{equation}
welche Functionen von $H_1 \cdots H_r$ auch $\varphi$ und $f$ sein mögen. Umgekehrt ist klar, dass aus dem Bestehen von \hyperlink{lie-tg-II-de-Kap-20-Eq-20}{(20)} das Bestehen der Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-18}{(18)} folgt, dass die eine Gleichung \hyperlink{lie-tg-II-de-Kap-20-Eq-20}{(20)} mit dem Systeme \hyperlink{lie-tg-II-de-Kap-20-Eq-18}{(18)} äquivalent ist. Insbesondere bestehen nun auch die $r$ symbolischen Gleichungen:
\hypertarget{lie-tg-II-de-Kap-20-Eq-21}{}
\begin{equation}
|\mathfrak{H}_i f|_H = |\mathfrak{H}_i f|_\mathfrak{H} \range{i = 1 \cdots r}, \tag{21}
\end{equation}
deren Inbegriff ebenfalls mit dem Inbegriff aller Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-18}{(18)} äquivalent ist. Die Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-21}{(21)} aber lassen sich mit Benutzung der Symbole:
\begin{align*}
B_i f &= \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_s} = |H_i f|_H \\
\mathfrak{B}_i f &= \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} \mathfrak{H}_s \frac{\partial f}{\partial \mathfrak{H}_s} = |\mathfrak{H}_i f|_\mathfrak{H}
\Sic{2-K102}\end{align*}
folgendermassen schreiben:
\hypertarget{lie-tg-II-de-Kap-20-Eq-22}{}
\begin{equation}
\sum_1^r{}^j g_{ij} B_j f = \mathfrak{B}_i f \range{i = 1 \cdots r}. \tag{22}
\end{equation}

\Folio{361}{Kapitel 20}{lie-II-later}{\PrintNumber{361}{361}}
Also erhalten wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{58} \gesperrt{\textit{Genügen die $r^3$ Constanten $c_{i\varkappa s}$ den Gleichungen:}}
\begin{equation}
\left\{
\begin{gathered}
\sum_1^r{}^\nu \{ c_{i\varkappa\nu} c_{\nu j s} + c_{\varkappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\varkappa s} \} = 0 \\
c_{i\varkappa s} + c_{\varkappa i s} = 0 \\
\range{i, \varkappa, j, s = 1 \cdots r}
\end{gathered}
\right. \tag{1}
\end{equation}
\gesperrt{\textit{und gestatten die beiden Gleichungensysteme:}}
\[
H_{m+j} - w_{m+j}(H_1 \cdots H_m) = 0 \range{j = 1 \cdots r - m}
\]
\gesperrt{\textit{und:}}
\[
H_{\alpha_{m+j}} - \mathfrak{w}_{m+j}(H_{\alpha_1} \cdots H_{\alpha_m}) = 0 \range{j = 1 \cdots r - m},
\]
\gesperrt{\textit{deren keines eine lineare homogene Relation zwischen $H_1 \cdots H_r$ nach sich zieht, die $r + 1$ infinitesimalen Transformationen:}}
\begin{align*}
Bf &= H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}, \\
B_i f &= \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} H_s \frac{\partial f}{\partial H_\varkappa} \range{i = 1 \cdots r},
\end{align*}
\gesperrt{\textit{so entsprechen jedem dieser beiden Gleichungensysteme gewisse $r$-gliedrige Gruppen von homogenen Berührungstransformationen mit der Zusammensetzung $c_{i\varkappa s}$. Es sind nun die Gruppen, welche dem einen Gleichungensysteme entsprechen, mit denen, welche dem andern entsprechen, dann und nur dann durch homogene Berührungstransformation ähnlich}}\EDNote{fn96}{361}{*)}{Vgl. \gesperrt{Lie}, Berichte der Kgl. Sächsischen Ges. d. W., Februar 1888.}\gesperrt{\textit{, wenn es eine lineare homogene Transformation von der Gestalt:}}
\hypertarget{lie-tg-II-de-Kap-20-Eq-23}{}
\begin{equation}
\mathfrak{H}_i = \sum_1^r{}^j g_{ij} H_j \range{i = 1 \cdots r} \tag{23}
\end{equation}
\gesperrt{\textit{giebt, welche das eine Gleichungensystem in das andere überführt und welche überdies ergiebt:}}
\hypertarget{lie-tg-II-de-Kap-20-Eq-22a}{}
\begin{gather}
\sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} \mathfrak{H}_s \frac{\partial f}{\partial \mathfrak{H}_\varkappa} = \mathfrak{B}_i f = \sum_1^r{}^j g_{ij} B_j f \tag{22a} \\
\range{i = 1 \cdots r}. \notag
\end{gather}

Will man daher untersuchen, ob die beiden Gleichungensysteme \hyperlink{lie-tg-II-de-Kap-20-Eq-7}{(7)} und \hyperlink{lie-tg-II-de-Kap-20-Eq-7p}{$(7')$} zu Gruppen führen, welche mit einander ähnlich sind, so hat man zunächst alle Transformationen:
\begin{equation}
\mathfrak{H}_i = \sum_1^r{}^j g_{ij} H_j \range{i = 1 \cdots r} \tag{23}
\end{equation}
\Folio{362}{Kapitel 20}{lie-II-later}{\PrintNumber{362}{362}}zu bestimmen, welche die Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-22a}{(22a)} befriedigen und sodann zu untersuchen, ob es unter den gefundenen Transformationen eine giebt, welche das Gleichungensystem: $H_{m+j} - w_{m+j} = 0$ in das System: $\mathfrak{H}_{\alpha_{m+j}} - \mathfrak{w}_{m+j} = 0$ überführt. Man findet alle Transformationen \hyperlink{lie-tg-II-de-Kap-20-Eq-23}{(23)}, welche die Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-22a}{(22a)} befriedigen, indem man zuerst alle Transformationen \hyperlink{lie-tg-II-de-Kap-20-Eq-23}{(23)} bestimmt, \textit{welche die Gruppe: $B_1 f \cdots B_r f$ invariant lassen} und alsdann unter den gefundenen Transformationen diejenigen aufsucht, welche die Gruppe: $B_1 f \cdots B_r f$ in der Weise invariant lassen, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-22a}{(22a)} erfüllt sind. Diese letzten Transformationen bilden offenbar ihrerseits eine Gruppe.

Den Inbegriff aller $r$-gliedrigen Gruppen von homogenen Berührungstransformationen mit der Zusammensetzung $c_{i\varkappa s}$ theilen wir in eine Reihe von \textit{Typen} ein, indem wir zwei Gruppen, die durch homogene Berührungstransformation ähnlich sind, stets zu demselben Typus rechnen, zwei Gruppen aber, die nicht ähnlich sind, zu verschiedenen Typen.

Durch die Entwickelungen des gegenwärtigen Paragraphen sind wir nun in den Stand gesetzt, festzustellen, wieviele verschiedene Typen von $r$-gliedrigen Gruppen von homogenen Berührungstransformationen mit der Zusammensetzung $c_{i\varkappa s}$ unterschieden werden müssen. Wir bestimmen zunächst alle Gleichungensysteme in $H_1 \cdots H_r$, welche die $r + 1$ infinitesimalen Transformationen: $Bf$, $B_1 f \cdots B_r f$ gestatten und keine lineare Relation zwischen den $H$ nach sich ziehen. Ferner suchen wir die allgemeinste Transformation:
\begin{equation}
\mathfrak{H}_i = \sum_1^r{}^j g_{ij} H_j \range{i = 1 \cdots r}, \tag{23}
\end{equation}
vermöge deren die Gleichungen:
\begin{equation}
\mathfrak{B}_i f = \sum_1^r{}^j g_{ij} B_j f \range{i = 1 \cdots r} \tag{22}
\end{equation}
bestehen. Sodann theilen wir die gefundenen Gleichungensysteme in verschiedene Klassen ein, indem wir zwei Gleichungensysteme stets dann und nur dann in dieselbe Klasse rechnen, wenn das eine durch eine der gefundenen Transformationen \hyperlink{lie-tg-II-de-Kap-20-Eq-23}{(23)} in das andere übergeführt werden kann. Die Zahl der so gefundenen Klassen ist gleich der Zahl der zu unterscheidenden Gruppentypen. Es ist klar, dass die Bestimmung dieser Zahl nur ausführbare Operationen erfordert.

Wünscht man für jeden Gruppentypus eine Gruppe zu haben, welche ihm angehört, so hat man nur aus allen besprochenen Klassen
\Folio{363}{Kapitel 20}{lie-II-later}{\PrintNumber{363}{363}}von Gleichungensystemen je ein Gleichungensystem auszuwählen und nach Anleitung von \mbox{\hyperlink{lie-tg-II-de-Par-87}{§~87}} eine zugehörige Gruppe zu bestimmen.\EDNote{fn97}{363}{*)}{Im nächsten Abschnitte kommen wir auf diese Untersuchungen zurück und leiten einige weitere allgemeine Resultate ab. Vgl. Abschnitt I, Kap. 14, sowie Archiv for Mathematik, Bd. I, Christiania 1876.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{91}

Als einfache Anwendung der Ergebnisse des vorigen Paragraphen wollen wir untersuchen, was für verschiedene Typen solcher Gruppen von homogenen Berührungstransformationen es giebt, welche mit der viergliedrigen Gruppe:
\[
X_1 f = \frac{\partial f}{\partial x}, \quad X_2 f = x \frac{\partial f}{\partial x}, \quad X_3 f = x^2 \frac{\partial f}{\partial x}, \quad X_4 f = \frac{\partial f}{\partial y}
\]
von Punkttransformationen der Ebene $x, y$ gleichzusammengesetzt sind.

Es soll werden:
\begin{gather*}
(H_1 H_2)_{xp} = H_1, \quad (H_1 H_3)_{xp} = 2 H_2, \quad (H_2 H_3)_{xp} = H_3 \\
(H_1 H_4)_{xp} = (H_2 H_4)_{xp} = (H_3 H_4)_{xp} = 0
\end{gather*}
also bekommen wir:
\begin{align*}
B_1 f &= H_1 \frac{\partial f}{\partial H_2} + 2 H_2 \frac{\partial f}{\partial H_3} \\
B_2 f &= - H_1 \frac{\partial f}{\partial H_1} + H_3 \frac{\partial f}{\partial H_3} \\
B_3 f &= - 2 H_2 \frac{\partial f}{\partial H_1} - H_3 \frac{\partial f}{\partial H_2} \\
B_4 f &= 0 \\
B f &= H_1 \frac{\partial f}{\partial H_1} + H_2 \frac{\partial f}{\partial H_2} + H_3 \frac{\partial f}{\partial H_3} + H_4 \frac{\partial f}{\partial H_4}.
\end{align*}
Die Determinante:
\[
\begin{vmatrix}
0 & H_1 & 2 H_2 & 0 \\
- H_1 & 0 & H_3 & 0 \\
- 2 H_2 & - H_3 & 0 & 0 \\
H_1 & H_2 & H_3 & H_4
\end{vmatrix}
\]
verschwindet identisch, also haben die Gleichungen:
\[
B f = 0, \quad B_\varkappa f = 0 \qquad \range{\varkappa = 1 \cdots 4}
\]
eine Lösung gemein, nämlich die folgende: $\frac{H_2^2 - H_1 H_3}{H_4^2}$. Hieraus ergiebt sich, dass die $\infty^1$ Gleichungensysteme:
\Folio{364}{Kapitel 20}{lie-II-later}{\PrintNumber{364}{364}}
\hypertarget{lie-tg-II-de-Kap-20-Eq-24}{}
\begin{equation}
H_2^2 - H_1 H_3 = C \mathbin{.} H_4^2 \tag{24}
\end{equation}
bei der Gruppe: $Bf,\allowbreak{} B_1 f \allowbreak{}\cdots B_4 f$ invariant bleiben. Das sind aber, wie man sich durch Nullsetzen der dreireihigen Unterdeterminanten jener Determinante überzeugen kann, die einzigen invarianten Gleichungensysteme, aus denen keine lineare homogene Relation zwischen $H_1 \cdots H_4$ folgt.

Es ist nun zu untersuchen, wie sich die Gleichungensysteme \hyperlink{lie-tg-II-de-Kap-20-Eq-24}{(24)} verhalten, wenn man Transformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-20-Eq-25}{}
\begin{equation}
\mathfrak{H}_i = \sum_1^4{}^j g_{ij} H_j \qquad \range{i = 1 \cdots 4} \tag{25}
\end{equation}
ausführt, welche die Gleichungen:
\[
\mathfrak{B}_i f = \sum_1^4{}^j g_{ij} B_j f \qquad \range{i = 1 \cdots 4}
\]
befriedigen. Dazu brauchen wir aber nicht die allgemeinste Transformation \hyperlink{lie-tg-II-de-Kap-20-Eq-25}{(25)} von dieser Beschaffenheit aufzustellen, es genügt vielmehr zu bemerken, dass jede Transformation von der Form:
\hypertarget{lie-tg-II-de-Kap-20-Eq-26}{}
\begin{equation}
\mathfrak{H}_1 = H_1, \quad \mathfrak{H}_2 = H_2, \quad \mathfrak{H}_3 = H_3, \quad \mathfrak{H}_4 = c \mathbin{.} H_4 \tag{26}
\end{equation}
die Gleichungen:
\[
\mathfrak{B}_1 f = B_1 f, \quad \mathfrak{B}_2 f = B_2 f, \quad \mathfrak{B}_3 f = B_3 f, \quad \mathfrak{B}_4 f = c \mathbin{.} B_4 f
\]
nach sich zieht und dass man, solange $C \neq 0$ ist, durch eine Transformation von der Form \hyperlink{lie-tg-II-de-Kap-20-Eq-26}{(26)} jedes Gleichungensystem \hyperlink{lie-tg-II-de-Kap-20-Eq-24}{(24)} in jedes andere überführen kann.

Hiernach sind zwei Fälle zu unterscheiden: erstens $C \neq 0$ und zweitens $C = 0$. Im ersten Falle kann man stets erreichen, dass $C = 1$ wird. Den beiden Gleichungensystemen:
\[
H_2^2 - H_1 H_3 = 0
\]
und:
\[
H_2^2 - H_1 H_3 = H_4^2
\]
entsprechen zwei verschiedene Gruppentypen. Als Repräsentanten des einen kann man die Gruppe:
\[
H_1 = p_1, \quad H_2 = x_1 p_1, \quad H_3 = x_1^2 p_1, \quad H_4 = p_2
\]
wählen, als Repräsentanten des andern die Gruppe:
\begin{gather*}
H_1 = x_2 p_1, \quad H_2 = \frac{x_1 p_1 - x_2 p_2}{2}, \quad H_3 = - x_1 p_2 \\
H_4 = \frac{x_1 p_1 + x_2 p_2}{2}.
\end{gather*}

\Folio{365}{Kapitel 20}{lie-II-later}{\PrintNumber{365}{365}}
Hierzu kommen endlich alle Gruppen von der gegebenen Zusammensetzung, deren charakteristische Functionen keine Relationen erfüllen. Als Repräsentanten dieser, unter einander ähnlichen, Gruppen wählen wir die Gruppe: $x_2 p_1,\allowbreak{} \frac{1}{2}(x_1 p_1 - x_2 p_2),\allowbreak{} x_1 p_2,\allowbreak{} x_3 p_3$\Sic{2-K103}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{92}

Mit wenigen Worten wollen wir jetzt noch auf ein Problem eingehen, welches mit dem in \mbox{\hyperlink{lie-tg-II-de-Par-87}{§~87}} erledigten sehr grosse Aehnlichkeit hat, aber doch ein selbständiges Interesse beanspruchen darf.

Wir wollen nämlich jetzt Gruppen von Berührungstransformationen in den Veränderlichen $z,\allowbreak{} x_1 \cdots,\allowbreak{} p_1 \cdots$ betrachten, aber nur solche, deren infinitesimale Transformationen die besondere Gestalt:
\[
(\varphi f)_{xp} + \left(\sum p_\nu \frac{\partial \varphi}{\partial p_\nu} - \varphi\right) \frac{\partial f}{\partial z}
\]
besitzen, wo $\varphi$ eine Function der $x, p$ allein bedeutet. Ist: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ eine $r$-gliedrige Gruppe von dieser Beschaffenheit und: $\psi_1(x',\allowbreak{} p') \allowbreak{}\cdots \psi_r(x',\allowbreak{} p')$ eine andere, so betrachten wir diese beiden Gruppen als nicht von einander verschieden, wenn sie durch eine Berührungstransformation von der Form:
\hypertarget{lie-tg-II-de-Kap-20-Eq-27}{}
\begin{gather}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \tag{27} \\
\range{i = 1, 2 \cdots} \notag
\end{gather}
mit einander ähnlich sind (vgl. \mbox{\hyperlink{lie-tg-II-de-S-325}{S.~325}}). Dabei fassen wir das Wort „ähnlich“ in seinem allgemeineren Sinne, wir verlangen also nicht, dass die beiden Gruppen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ und: $\psi_1(x',\allowbreak{} p') \allowbreak{}\cdots \psi_r(x',\allowbreak{} p')$ gleichviele unabhängige Veränderliche enthalten.

Ist: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ eine $r$-gliedrige Gruppe von Berührungstransformationen, so bestehen nach \mbox{\hyperlink{lie-tg-II-de-S-324}{S.~324}}, Satz 7 Relationen von der Gestalt:
\[
(\varphi_i \varphi_\varkappa)_{xp} = \sum_1^r{}^s c_{i\varkappa s} \varphi_s(x, p) \qquad \range{i, \varkappa = 1 \cdots r}.
\]
Es giebt dann immer eine Functionengruppe mit $m \leqq r$ Gliedern, welcher alle $r$ Functionen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ angehören. Nehmen wir nämlich der Einfachheit wegen an, dass $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_m(x,\allowbreak{} p)$ von einander unabhängig sind, während: $\varphi_{m+1}(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ sich folgendermassen ausdrücken:
\[
\varphi_{m+j}(x, p) \equiv \Omega_{m+j}(\varphi_1(x, p) \cdots \varphi_m(x, p)) \qquad \range{j = 1 \cdots r - m},
\]
so bestimmen $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_m(x,\allowbreak{} p)$ offenbar eine $m$-gliedrige Functionengruppe, der auch $\varphi_{m+1}(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ angehören. Betrachten wir
\Folio{366}{Kapitel 20}{lie-II-later}{\PrintNumber{366}{366}}ferner die Grössen $\varphi_1 \allowbreak{}\cdots \varphi_r$ als Veränderliche, so können wir genau so wie in \mbox{\hyperlink{lie-tg-II-de-Par-85}{§~85}} nachweisen, dass das Gleichungensystem:
\[
\varphi_{m+j} - \Omega_{m+j}(\varphi_1 \cdots \varphi_m) = 0 \qquad \range{j = 1 \cdots r - m}
\]
die lineare homogene Gruppe:
\[
B_i f = \sum_{\varkappa s}^{1 \cdots r} c_{i\varkappa s} \varphi_s \frac{\partial f}{\partial \varphi_\varkappa} \qquad \range{i = 1 \cdots r}
\]
in den Veränderlichen $\varphi_1 \allowbreak{}\cdots \varphi_r$ gestattet.

Diese beiden Bemerkungen bilden hier wie damals den Ausgangspunkt der Untersuchung. Wir können uns daher kurz fassen.

Ist eine Zusammensetzung $c_{i\varkappa s}$ gegeben und werden alle diejenigen $r$-gliedrigen Gruppen: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ von Berührungstransformationen gesucht, welche diese Zusammensetzung haben, so bilde man zunächst in den Veränderlichen $\varphi_1 \allowbreak{}\cdots \varphi_r$ die $r$ linearen homogenen infinitesimalen Transformationen: $B_1 f \cdots B_r f$. Sodann suche man in $\varphi_1 \allowbreak{}\cdots \varphi_r$ alle Gleichungensysteme, welche die Gruppe: $B_1 f \cdots B_r f$ gestatten, schliesse jedoch alle solchen aus, welche eine lineare homogene Gleichung: $c_1 \varphi_1 + \cdots + c_r \varphi_r = 0$ zwischen den $\varphi$ nach sich ziehen\EDNote{fn98}{366}{*)}{Man kann auch ganz von $z$ absehen und alle $r$-gliedrigen Gruppen von der Zusammensetzung $c_{i\varkappa s}$ suchen, welche von $r$ unabhängigen infinitesimalen Transformationen von der Gestalt: $(\varphi_1 f)_{xp} \cdots (\varphi_r f)_{xp}$ erzeugt sind; in diesem Falle muss man auch solche invariante Gleichungensysteme ausschliessen, welche eine Relation von der Form: $c_1 \varphi_1 + \cdots + c_r \varphi_r = \mathrm{const.}$ zur Folge haben.}. Ist:
\[
\varphi_{m+j} = \Omega_{m+j}(\varphi_1 \cdots \varphi_m) \qquad \range{j = 1 \cdots r - m}
\]
eines der gefundenen Gleichungensysteme, so bestimme man nach Anleitung von \mbox{\hyperlink{lie-tg-II-de-Kap-13}{Kapitel~13}} in hinreichend vielen Veränderlichen: $x_1,\allowbreak{} p_1,\allowbreak{} x_2,\allowbreak{} p_2 \cdots$ eine $m$-gliedrige Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_m(x,\allowbreak{} p)$, für welche die Relationen:
\begin{gather*}
(\varphi_\alpha \varphi_\beta)_{xp} = \sum_1^m{}^\mu c_{\alpha\beta\mu} \varphi_\mu + \sum_1^{r-m}{}^j c_{\alpha\beta,\, m+j} \Omega_{m+j}(\varphi_1 \cdots \varphi_m) \\
\range{\alpha, \beta = 1 \cdots m}
\end{gather*}
bestehen. Berechnet man dann noch: $\varphi_{m+1}(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ aus den Relationen: $\varphi_{m+j} = \Omega_{m+j}(\varphi_1 \allowbreak{}\cdots \varphi_m)$, so ist: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ eine $r$-gliedrige Gruppe von Berührungstransformationen, welche die gegebene Zusammensetzung $c_{i\varkappa s}$ besitzt. Ist endlich: $\psi_1(x',\allowbreak{} p') \allowbreak{}\cdots \psi_r(x',\allowbreak{} p')$ irgend eine andere $r$-gliedrige Gruppe von Berührungstransformationen, welche zu dem Gleichungensysteme: $\varphi_{m+j} - \Omega_{m+j} = 0$ gehört, so ist
\Folio{367}{Kapitel 20}{lie-II-later}{\PrintNumber{367}{367}}dieselbe stets durch eine Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-20-Eq-27}{(27)} mit der Gruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_r(x,\allowbreak{} p)$ ähnlich (\mbox{\hyperlink{lie-tg-II-de-S-325}{S.~325}}, Theor. 54).

Solche Betrachtungen, wie wir sie in \mbox{\hyperlink{lie-tg-II-de-Par-88}{§~88}} durchführten, lassen sich natürlich auch hier anstellen, wir wollen jedoch nicht darauf eingehen, sondern nur bemerken, erstens, dass die Bestimmung aller Gleichungensysteme, welche die Gruppe: $B_1 f \cdots B_r f$ gestattet, eine ausführbare Operation ist und zweitens, dass die Entwickelungen des \mbox{\hyperlink{lie-tg-II-de-Par-88}{§~88}} unmittelbar die ausgezeichneten Functionen der Functionengruppe: $\varphi_1(x,\allowbreak{} p) \allowbreak{}\cdots \varphi_m(x,\allowbreak{} p)$ liefern, selbstverständlich durch ausführbare Operationen.

Endlich bleiben die Entwickelungen des \mbox{\hyperlink{lie-tg-II-de-Par-90}{§~90}} fast Wort für Wort auch in dem gegenwärtigen Falle gültig.

Das in \mbox{\hyperlink{lie-tg-II-de-Par-89}{§~89}} behandelte Beispiel wollen wir unter den jetzigen etwas andern Voraussetzungen wieder aufnehmen; wir wollen also alle dreigliedrigen Gruppen: $\varphi_1(x, p)$, $\varphi_2(x, p)$, $\varphi_3(x, p)$ von Berührungstransformationen bestimmen, welche die Zusammensetzung:
\[
(\varphi_1 \varphi_2)_{xp} = \varphi_1, \quad (\varphi_1 \varphi_3)_{xp} = 2 \varphi_2, \quad (\varphi_2 \varphi_3)_{xp} = \varphi_3
\]
haben.

Die infinitesimalen Transformationen $B_i f$ lauten:
\begin{align*}
B_1 f &= \varphi_1 \frac{\partial f}{\partial \varphi_2} + 2 \varphi_2 \frac{\partial f}{\partial \varphi_3} \\
B_2 f &= - \varphi_1 \frac{\partial f}{\partial \varphi_1} + \varphi_3 \frac{\partial f}{\partial \varphi_3} \\
B_3 f &= - 2 \varphi_2 \frac{\partial f}{\partial \varphi_1} - \varphi_3 \frac{\partial f}{\partial \varphi_2}.
\end{align*}
Das einzige Gleichungensystem, welches bei ihnen invariant bleibt und keine lineare homogene Relation zwischen den $\varphi$ nach sich zieht, hat die Gestalt:
\hypertarget{lie-tg-II-de-Kap-20-Eq-28}{}
\begin{equation}
\varphi_2^2 - \varphi_1 \varphi_3 = \mathrm{const.} = a^2. \tag{28}
\end{equation}

Der hier auftretende Parameter $a$ kann nicht fortgeschafft werden, denn jede Substitution:
\[
\varphi_i' = \sum_1^3{}^j g_{ij} \varphi_j \qquad \range{i = 1 \cdots 3},
\]
welche zur Folge hat:
\[
B_i' f = \sum_1^3{}^j g_{ij} B_j f \qquad \range{i = 1 \cdots 3},
\]
ergiebt gleichzeitig:
\[
\varphi_2'^2 - \varphi_1' \varphi_3' = \varphi_2^2 - \varphi_1 \varphi_3.
\]
\Folio{368}{Kapitel 20}{lie-II-later}{\PrintNumber{368}{368}}Das folgt ohne Weiteres daraus, dass die grösste lineare homogene Gruppe, in welcher die Gruppe $B_i f$ invariant ist, die Form:
\[
B_1 f, \; B_2 f, \; B_3 f, \qquad Bf = \varphi_1 \frac{\partial f}{\partial \varphi_1} + \varphi_2 \frac{\partial f}{\partial \varphi_2} + \varphi_3 \frac{\partial f}{\partial \varphi_3}
\]
besitzt.

Wir haben nun zwei Fälle zu unterscheiden.

In dem ersten sind die Functionen: $\varphi_1$, $\varphi_2$, $\varphi_3$ durch keine Relation verknüpft. Alle hierher gehörigen Gruppen sind mit der Gruppe:
\[
\varphi_1 = p_1 + p_2, \qquad \varphi_2 = x_1 p_1 + x_2 p_2, \qquad \varphi_3 = x_1^2 p_1 + x_2^2 p_2
\]
durch eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-20-Eq-27}{(27)} ähnlich.

Im zweiten Falle besteht zwischen $\varphi_1$, $\varphi_2$, $\varphi_3$ die Relation \hyperlink{lie-tg-II-de-Kap-20-Eq-28}{(28)}, es muss daher werden:
\[
(\varphi_1 \varphi_2)_{xp} = \varphi_1, \qquad \varphi_3 = \frac{\varphi_2^2 - a^2}{\varphi_1}.
\]
Eine zweigliedrige Functionengruppe: $\varphi_1(x, p)$, $\varphi_2(x, p)$, welche der Bedingung: $(\varphi_1 \varphi_2)_{xp} = \varphi_1$ genügt, ist: $\varphi_1 = p_1$, $\varphi_2 = x_1 p_1$; wir ziehen jedoch die folgende Functionengruppe:
\hypertarget{lie-tg-II-de-Kap-20-Eq-29}{}
\begin{equation}\tag{29}
\varphi_1 = p_1, \qquad \varphi_2 = x_1 p_1 + \alpha
\end{equation}
vor, weil wir durch Verfügung über die willkürliche Constante $\alpha$ einen bequemeren Ausdruck für $\varphi_3$ erhalten, als wenn wir: $\varphi_1 = p_1$, $\varphi_2 = x_1 p_1$ setzten. Aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-20-Eq-29}{(29)} ergiebt sich nun:
\[
\varphi_3 = \frac{x_1^2 p_1^2 + 2\alpha x_1 p_1 + \alpha^2 - a^2}{p_1},
\]
also, wenn wir $\alpha$ gleich $a$ wählen:
\[
\varphi_3 = x_1^2 p_1 + 2 a x_1.
\]
Eine hierher gehörige Gruppe ist daher:
\[
\varphi_1 = p_1, \qquad \varphi_2 = x_1 p_1 + a, \qquad \varphi_3 = x_1^2 p_1 + 2 a x_1.
\]
Jede andere Gruppe: $\varphi_1(x, p)$, $\varphi_2(x, p)$, $\varphi_3(x, p)$, bei welcher die Relation: $\varphi_2^2 - \varphi_1 \varphi_3 = a^2$ besteht, ist mit der eben geschriebenen durch eine Berührungstransformation von der Gestalt \hyperlink{lie-tg-II-de-Kap-20-Eq-27}{(27)} ähnlich.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{369}{Kapitel 21}{lie-II-later}{\PrintNumber{369}{369}}
\LieKapitel{lie-tg-II-de}{21}{Reducible und irreducible Gruppen von Berührungstransformationen.}{Kapitel 21. Reducible und irreducible Gruppen von Berührungstransformationen.}

Führt man in eine Gruppe $G$ von Berührungstransformationen eines $m$-fach ausgedehnten Raumes vermöge einer Berührungstransformation neue Veränderliche ein, so erhält man eine neue Gruppe, welche mit der ursprünglichen ähnlich ist. Giebt es nun unter den Gruppen von Berührungstransformationen, welche mit der Gruppe $G$ ähnlich sind, solche, welche aus lauter Punkttransformationen des $m$-fach ausgedehnten Raumes bestehen, so soll $G$ \textit{reducibel} heissen, im entgegengesetzten Falle nennen wir es \textit{irreducibel}.

Wir beschäftigen uns in dem gegenwärtigen Kapitel mit den Begriffen der Reducibilität und Irreducibilität der Gruppen von Berührungstransformationen, namentlich entwickeln wir Kriterien dafür, ob eine vorgelegte Gruppe von Berührungstransformationen reducibel ist oder irreducibel. Um uns mit der nöthigen Schärfe ausdrücken zu können, betrachten wir zunächst die Gruppen von homogenen Berührungstransformationen und darnach die Gruppen von Berührungstransformationen in $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{93}

In den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ sei eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen vorgelegt. Führen wir in diese Gruppe durch eine homogene Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-21-Eq-1}{}
\begin{equation}\tag{1}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
die neuen Veränderlichen: $x_1' \cdots x_n'$, $p_1' \cdots p_n'$ ein, so erhalten wir eine neue Gruppe von homogenen Berührungstransformationen; die charakteristischen Functionen: $K_1(x',\allowbreak{} p') \allowbreak{}\cdots K_r(x',\allowbreak{} p')$ dieser neuen Gruppe ergeben sich, indem man einfach: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-21-Eq-1}{(1)} durch die $x'$, $p'$ ausdrückt (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-18-Satz-5}{Satz~5}}, \mbox{\hyperlink{lie-tg-II-de-S-306}{S.~306}}). Soll nun die neue Gruppe: $K_1(x',\allowbreak{} p') \allowbreak{}\cdots K_r(x',\allowbreak{} p')$ aus lauter Punkttransformationen in den Veränderlichen $x_1' \cdots x_n'$ bestehen, so ist nach \mbox{\hyperlink{lie-tg-II-de-S-265}{S.~265}} nothwendig und hinreichend, dass die $r$ Functionen: $K_1(x',\allowbreak{} p') \allowbreak{}\cdots K_r(x',\allowbreak{} p')$, welche sowieso homogen von erster Ordnung in den $p'$ sind, ausserdem noch \textit{lineare} Functionen von $p_1' \cdots p_n'$ werden:
\[
K_j(x', p') = \sum_{1}^{n}{}^{i} \eta_{ji}(x_1' \cdots x_n') \mathbin{.} p_i' \range{j = 1 \cdots r}.
\]

\Folio{370}{Kapitel 21}{lie-II-later}{\PrintNumber{370}{370}}
Der Definition, welche wir in der Einleitung des Kapitels von den Begriffen Reducibilität und Irreducibilität gegeben haben, können wir nunmehr, soweit es sich um Gruppen von \textit{homogenen} Berührungstransformationen handelt, die folgende schärfere Fassung geben:

\textit{Eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$ heisst \gesperrt{reducibel}, sobald es eine homogene Berührungstransformation:}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{giebt, bei welcher die charakteristischen Functionen: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ in lineare homogene Functionen von $p_1' \cdots p_n'$ übergehen:}
\[
H_\varkappa(x, p) = \sum_{1}^{n}{}^{i} \eta_{\varkappa i}(x_1' \cdots x_n') \mathbin{.} p_i' \range{\varkappa = 1 \cdots r};
\]
\textit{sie heisst \gesperrt{irreducibel}, wenn es keine derartige Berührungstransformation giebt.}

Ist die $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen reducibel und ist:
\begin{equation}\tag{1}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
eine homogene Berührungstransformation, welche die $H_\varkappa(x, p)$ in lineare homogene Functionen der $p'$ überführt:
\[
H_\varkappa(x, p) = \sum_{1}^{n}{}^{i} \eta_{\varkappa i}(x_1' \cdots x_n') \mathbin{.} p_i' \range{\varkappa = 1 \cdots r},
\]
so bestehen vermöge \hyperlink{lie-tg-II-de-Kap-21-Eq-1}{(1)} Relationen von der Form:
\begin{gather*}
(H_\varkappa X_\nu)_{xp} = \left( \sum_{1}^{n}{}^{i} \eta_{\varkappa i}(x') p_i', \, x_\nu' \right)_{x' p'} = \eta_{\varkappa\nu}(x_1' \cdots x_n') \\
\range{\varkappa = 1 \cdots r;\; \nu = 1 \cdots n},
\end{gather*}
es ist also identisch:
\[
(H_\varkappa X_\nu)_{xp} \equiv \eta_{\varkappa\nu}(X_1 \cdots X_n) \range{\varkappa = 1 \cdots r;\; \nu = 1 \cdots n};
\]
ausserdem ist noch zu bemerken, dass $X_1(x,\allowbreak{} p) \allowbreak{}\cdots X_n(x,\allowbreak{} p)$ homogene Functionen nullter Ordnung der $p$ sind und dass sie paarweise in Involution liegen, es folgt das daraus, dass die Gleichungen \hyperlink{lie-tg-II-de-Kap-21-Eq-1}{(1)} eine homogene Berührungstransformation darstellen.

Giebt es nun umgekehrt $n$ solche unabhängige Functionen: $\Xi_1 \cdots \Xi_n$ von $x_1 \cdots x_n$, $p_1 \cdots p_n$, welche in den $p$ homogen von nullter Ordnung sind, paarweise in Involution liegen und endlich $r \mathbin{.} n$ Relationen von der Gestalt:
\Folio{371}{Kapitel 21}{lie-II-later}{\PrintNumber{371}{371}}
\hypertarget{lie-tg-II-de-Kap-21-Eq-2}{}
\begin{gather}
(H_\varkappa \Xi_\nu)_{xp} = \Phi_{\varkappa\nu}(\Xi_1 \cdots \Xi_n) \tag{2} \\
\range{\varkappa = 1 \cdots r;\; \nu = 1 \cdots n} \notag
\end{gather}
identisch erfüllen, so ist die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ reducibel.

In der That, unter den gemachten Voraussetzungen lassen sich und zwar ohne Integration (vgl. \mbox{\hyperlink{lie-tg-II-de-S-137}{S.~137}}, Satz 15) $n$ homogene Functionen erster Ordnung: $\Pi_1(x,\allowbreak{} p) \allowbreak{}\cdots \Pi_n(x,\allowbreak{} p)$ bestimmen, welche so beschaffen sind, dass: $\Xi_1 \cdots \Xi_n$, $\Pi_1 \cdots \Pi_n$ in den kanonischen Beziehungen stehen. Nach \mbox{\hyperlink{lie-tg-II-de-Thm-14}{Theorem~14}}, \mbox{\hyperlink{lie-tg-II-de-S-137}{S.~137}} ist dann:
\hypertarget{lie-tg-II-de-Kap-21-Eq-3}{}
\begin{equation}\tag{3}
x_i' = \Xi_i(x, p), \quad p_i' = \Pi_i(x, p) \range{i = 1 \cdots n}
\end{equation}
eine homogene Berührungstransformation. Führen wir vermöge derselben in die Gleichungen \hyperlink{lie-tg-II-de-Kap-21-Eq-2}{(2)} die neuen Veränderlichen $x'$, $p'$ ein, so bekommen wir:
\begin{gather*}
(H_\varkappa \Xi_\nu)_{xp} = (H_\varkappa x_\nu')_{x' p'} = \frac{\partial H_\varkappa}{\partial p_\nu'} = \Phi_{\varkappa\nu}(x_1' \cdots x_n') \\
\range{\varkappa = 1 \cdots r;\; \nu = 1 \cdots n}.
\end{gather*}
Erinnern wir uns schliesslich, dass die $H_\varkappa$ homogene Functionen erster Ordnung der $p_i'$ werden müssen, so erhalten wir sofort:
\begin{gather*}
\sum_{1}^{n}{}^{\nu} p_\nu' \frac{\partial H_\varkappa}{\partial p_\nu'} = H_\varkappa = \sum_{1}^{n}{}^{\nu} \Phi_{\varkappa\nu}(x_1' \cdots x_n') p_\nu' \\
\range{\varkappa = 1 \cdots r}.
\end{gather*}
Demnach geht die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ bei Ausführung der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-21-Eq-3}{(3)} in eine Gruppe von Punkttransformationen über und ist daher wirklich reducibel.

Damit ist das Theorem gewonnen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{59} \gesperrt{\textit{Soll eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen reducibel sein, soll sie also durch eine homogene Berührungstransformation:}}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\gesperrt{\textit{mit einer Gruppe von Punkttransformationen in den Veränderlichen $x_1' \cdots x_n'$ ähnlich sein, so ist nothwendige und hinreichende Bedingung, dass es $n$ unabhängige Functionen: $\Xi_1 \cdots \Xi_n$ von:}}
\[
x_1 \cdots x_n, \quad \frac{p_1}{p_n} \cdots \frac{p_{n-1}}{p_n}
\]
\gesperrt{\textit{giebt, welche paarweise in Involution liegen und $r \mathbin{.} n$ Relationen von der Gestalt:}}
\begin{gather*}
(H_\varkappa \Xi_\nu)_{xp} = \Phi_{\varkappa\nu}(\Xi_1 \cdots \Xi_n) \\
\range{\varkappa = 1 \cdots r;\; \nu = 1 \cdots n}
\end{gather*}
\gesperrt{\textit{erfüllen. Giebt es $n$ solche Functionen, so giebt es eine ganz}}
\Folio{372}{Kapitel 21}{lie-II-later}{\PrintNumber{372}{372}}\gesperrt{\textit{bestimmte homogene Berührungstransformation von der Form:}}
\[
x_i' = \Xi_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\gesperrt{\textit{und diese führt die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ in die Gruppe von Punkttransformationen:}}
\[
\sum_{1}^{n}{}^{\nu} \Phi_{\varkappa\nu}(x_1' \cdots x_n') p_\nu' \range{\varkappa = 1 \cdots r}
\]
\gesperrt{\textit{über.}}

Das erhaltene Kriterium für die Reducibilität einer Gruppe von homogenen Berührungstransformationen lässt sich in anderer Weise formuliren.

Wir haben gefunden, dass die Gruppe $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen reducibel ist, wenn es $n$ unabhängige homogene Functionen nullter Ordnung: $\Xi_1(x,\allowbreak{} p) \allowbreak{}\cdots \Xi_n(x,\allowbreak{} p)$ giebt, welche paarweise in Involution liegen und $r \mathbin{.} n$ Relationen von der Form:
\begin{gather*}
(H_\varkappa \Xi_\nu)_{xp} = \Phi_{\varkappa\nu}(\Xi_1 \cdots \Xi_n) \\
\range{\varkappa = 1 \cdots r;\; \nu = 1 \cdots n}
\end{gather*}
identisch befriedigen. Die Functionen: $\Xi_1(x,\allowbreak{} p) \allowbreak{}\cdots \Xi_n(x,\allowbreak{} p)$ aber sind Lösungen eines ganz bestimmten $n$-gliedrigen vollständigen Systems:
\begin{gather*}
A_i f = \sum_{1}^{n}{}^{\nu} \left\{ \alpha_{i\nu}(x, p) \frac{\partial f}{\partial x_\nu} + \beta_{i\nu}(x, p) \frac{\partial f}{\partial p_\nu} \right\} = 0 \\
\range{i = 1 \cdots n}
\end{gather*}
in den $2n$ Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ und dieses vollständige System gestattet nach Abschnitt I, Kapitel 8, Satz 1, S. 139 jede der infinitesimalen Transformationen: $(H_\varkappa f)_{xp}$ und demzufolge die ganze Gruppe: $(H_1 f)_{xp} \cdots (H_r f)_{xp}$.

Eine reducible Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ ist demnach dadurch charakterisirt, dass sie in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ ein $n$-gliedriges vollständiges System invariant lässt, dessen Lösungen in den $p$ homogen von nullter Ordnung sind und ausserdem paarweise in Involution liegen. Es ist klar, dass dieses vollständige System die Gleichung:
\[
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} = 0
\]
umfasst.

Wir können daher das in \mbox{\hyperlink{lie-tg-II-de-Thm-59}{Theorem~59}}, \mbox{\hyperlink{lie-tg-II-de-S-371}{S.~371}} enthaltene Kriterium auch folgendermassen aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{21}{1} \textit{Eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen in den Veränderlichen: $x_1 \cdots x_n$, $p_1 \cdots p_n$}
\Folio{373}{Kapitel 21}{lie-II-later}{\PrintNumber{373}{373}}\textit{ist dann und nur dann reducibel, wenn es in diesen Veränderlichen ein $n$-gliedriges vollständiges System von der Form:}
\[
A_1 f = 0, \;\cdots\; A_{n-1} f = 0, \qquad \sum_{1}^{n}{}^{i} p_i \frac{\partial f}{\partial p_i} = 0
\]
\textit{giebt, welches die $r$ infinitesimalen Transformationen: $(H_1 f)_{xp} \cdots (H_r f)_{xp}$ gestattet und ausserdem so beschaffen ist, dass seine Lösungen paarweise in Involution liegen.}

Betrachten wir für einen Augenblick $x_1 \cdots x_n$, $p_1 \cdots p_n$ als gleichberechtigte Veränderliche, so können wir jede Gruppe $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen als eine Gruppe von Punkttransformationen des $2n$-fach ausgedehnten Raumes $x_1 \cdots x_n$, $p_1 \cdots p_n$ auffassen. Eine solche Gruppe von Punkttransformationen ist (vgl. \mbox{\hyperlink{lie-tg-II-de-S-305}{S.~305}} f.) immer imprimitiv, da sie die lineare partielle Differentialgleichung:
\[
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} = 0
\]
invariant lässt. Sie kann aber noch in anderer Weise imprimitiv sein; das ist sie insbesondere sicher dann, wenn die Berührungstransformationsgruppe: $H_1 \cdots H_r$ reducibel ist. Darin liegt ein nothwendiges Kriterium für die Reducibilität einer homogenen Berührungstransformationsgruppe, dasselbe ist aber nach dem Vorangehenden keineswegs hinreichend.

Durch den \mbox{\hyperlink{lie-tg-II-de-Kap-21-Satz-1}{Satz~1}} ist die Beantwortung der Frage, ob eine vorgelegte Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen reducibel ist, auf die Untersuchung der vollständigen Systeme zurückgeführt, welche bei der Gruppe: $(H_1 f)_{xp} \cdots (H_r f)_{xp}$ invariant bleiben. Die Bestimmung dieser vollständigen Systeme verlangt allerdings im Allgemeinen Integration (vgl. Abschnitt I, das Kapitel 25 „Ueber Differentialinvarianten“ § 132), jedoch wollen wir nicht unerwähnt lassen, dass man immer ohne Integration entscheiden kann, ob ein vollständiges System vorhanden ist, welches die in \mbox{\hyperlink{lie-tg-II-de-Kap-21-Satz-1}{Satz~1}} beschriebene Beschaffenheit hat. Mit andern Worten: Man kann immer durch ausführbare Operationen entscheiden, ob eine vorgelegte $r$-gliedrige Gruppe von homogenen Berührungstransformationen reducibel ist oder nicht. Den Beweis hierfür übergehen wir.

Endlich wollen wir noch eine dritte, begriffliche Formulirung für unser Kriterium der Reducibilität einer Gruppe von homogenen Berührungstransformationen entwickeln. Zu diesem Zwecke schicken wir einige allgemeine Bemerkungen voraus.

Es sei:
\[
U_\varkappa f = \sum_{1}^{n}{}^{i} v_{\varkappa i}(u_1 \cdots u_n) \frac{\partial f}{\partial u_i} \range{\varkappa = 1 \cdots r}
\]
\Folio{374}{Kapitel 21}{lie-II-later}{\PrintNumber{374}{374}}in den Veränderlichen $u_1 \cdots u_n$ eine $r$-gliedrige Gruppe von Punkttransformationen, welche eine Schaar:
\hypertarget{lie-tg-II-de-Kap-21-Eq-4}{}
\begin{equation}\tag{4}
\Omega_\mu(u_1 \cdots u_n,\; l_1 \cdots l_h) = 0 \range{\mu = 1 \cdots m}
\end{equation}
von $\infty^h$ verschiedenen Mannigfaltigkeiten des Raumes $u_1 \cdots u_n$ invariant lässt, es gebe also (vgl. Abschn. I, Kap. 23, S. 467) in den Veränderlichen $l_1 \cdots l_h$ $r$ infinitesimale Transformationen:
\[
L_\varkappa f = \sum_{1}^{h}{}^{\tau} \lambda_{\varkappa\tau}(l_1 \cdots l_h) \frac{\partial f}{\partial l_\tau} \range{\varkappa = 1 \cdots r}
\]
von solcher Beschaffenheit, dass das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-21-Eq-4}{(4)} in den $n + h$ Veränderlichen $u_1 \cdots u_n$, $l_1 \cdots l_h$ die $r$ infinitesimalen Transformationen:
\[
X_1 f + L_1 f, \;\cdots\; X_r f + L_r f
\Sic{2-K104}\]
gestattet. Führt man nun an Stelle der $u$ neue Veränderliche: $\mathfrak{u}_1 \allowbreak{}\cdots \mathfrak{u}_n$ ein, so erhält man aus der Gruppe: $U_1 f \cdots U_r f$ eine neue Gruppe:
\[
\mathfrak{U}_\varkappa f = \sum_{1}^{n}{}^{i} \bar{\lambda}_{\varkappa i}(\mathfrak{u}_1 \cdots \mathfrak{u}_n) \frac{\partial f}{\partial \mathfrak{u}_i} \range{\varkappa = 1 \cdots r}
\Sic{2-R5.8}\]
und aus \hyperlink{lie-tg-II-de-Kap-21-Eq-4}{(4)} ein neues Gleichungensystem:
\hypertarget{lie-tg-II-de-Kap-21-Eq-4p}{}
\begin{equation}\tag{4$'$}
\mathfrak{D}_\mu(\mathfrak{u}_1 \cdots \mathfrak{u}_n,\; l_1 \cdots l_h) = 0 \range{\mu = 1 \cdots m},
\end{equation}
welches wiederum eine Schaar von $\infty^h$ verschiedenen Mannigfaltigkeiten darstellt. \textit{Diese neue Schaar von Mannigfaltigkeiten gestattet die Gruppe: $\mathfrak{U}_1 f \allowbreak{}\cdots \mathfrak{U}_r f$}, denn das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-21-Eq-4p}{(4')} in den Veränderlichen: $\mathfrak{u}_1 \allowbreak{}\cdots \mathfrak{u}_n$, $l_1 \cdots l_h$ gestattet augenscheinlich die $r$ infinitesimalen Transformationen:
\[
\mathfrak{U}_1 f + L_1 f, \;\cdots\; \mathfrak{U}_r f + L_r f
\]
in diesen Veränderlichen.

Das Gesagte soll jetzt auf reducible Gruppen von homogenen Berührungstransformationen angewendet werden.

In den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ sei irgend eine reducible Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen vorgelegt und es sei:
\hypertarget{lie-tg-II-de-Kap-21-Eq-5}{}
\begin{equation}\tag{5}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
eine homogene Berührungstransformation, welche diese Gruppe in die aus lauter Punkttransformationen bestehende Gruppe:
\hypertarget{lie-tg-II-de-Kap-21-Eq-6}{}
\begin{equation}\tag{6}
\sum_{1}^{n}{}^{i} \eta_{\varkappa i}(x_1' \cdots x_n') p_i' \range{\varkappa = 1 \cdots r}
\end{equation}
überführt.

\Folio{375}{Kapitel 21}{lie-II-later}{\PrintNumber{375}{375}}
Die Gruppe \hyperlink{lie-tg-II-de-Kap-21-Eq-6}{(6)} lässt die Schaar aller $\infty^n$ Punkte:
\hypertarget{lie-tg-II-de-Kap-21-Eq-7}{}
\begin{equation}\tag{7}
x_1' = a_1, \;\cdots\; x_n' = a_n
\end{equation}
des Raumes $x_1' \cdots x_n'$ invariant. Führt man nun rückwärts vermöge der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-21-Eq-5}{(5)} die alten Veränderlichen $x$, $p$ ein, so geht die Gruppe \hyperlink{lie-tg-II-de-Kap-21-Eq-6}{(6)} in die ursprüngliche Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ über. Zugleich verwandelt sich die Schaar \hyperlink{lie-tg-II-de-Kap-21-Eq-7}{(7)} aller Punkte des Raumes $x_1' \cdots x_n'$ in eine Schaar:
\hypertarget{lie-tg-II-de-Kap-21-Eq-7p}{}
\begin{equation}\tag{7$'$}
X_1(x, p) = a_1, \;\cdots\; X_n(x, p) = a_n
\end{equation}
von $\infty^n$ Element-$M_{n-1}$ des Raumes $x_1 \cdots x_n$ (vgl. \mbox{\hyperlink{lie-tg-II-de-S-168}{S.~168}}, Satz 7) und aus den oben gemachten Bemerkungen erhellt, dass der Inbegriff dieser $\infty^n$ Element-$M_{n-1}$ bei der Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ invariant bleibt. Ueberdies liegt auf der Hand, dass die Elemente $x$, $p$ der $\infty^n$ Element-$M_{n-1}$ \hyperlink{lie-tg-II-de-Kap-21-Eq-7p}{(7')} keine Relation befriedigen; die willkürlichen Constanten $a_1 \cdots a_n$ lassen sich ja aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-21-Eq-7p}{(7')} nicht fortschaffen.

Soll daher eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ reducibel sein, so muss es eine bei der Gruppe invariante Schaar von $\infty^n$ Element-$M_{n-1}$ des Raumes $x_1 \cdots x_n$ geben, und zwar eine Schaar, deren Elemente $x$, $p$ keine Relation befriedigen.

Diese Bedingung ist nothwendig aber auch hinreichend, denn ist sie erfüllt, so brauchen wir die betreffende Schaar von $\infty^n$ Element-$M_{n-1}$ nur durch eine geeignete homogene Berührungstransformation in die Schaar aller Punkte des $n$-fach ausgedehnten Punktraumes überzuführen, was nach \mbox{\hyperlink{lie-tg-II-de-Kap-6-Satz-8}{Satz~8}}, \mbox{\hyperlink{lie-tg-II-de-S-170}{S.~170}} immer möglich ist. Dabei geht die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ in eine neue über, welche die Schaar aller Punkte invariant lässt, also in eine Gruppe, die aus lauter Punkttransformationen besteht.

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{21}{2} \textit{Eine $r$-gliedrige Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ von homogenen Berührungstransformationen in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$ ist dann und nur dann reducibel, wenn sie eine solche Schaar von $\infty^n$ Element-$M_{n-1}$ des Raumes $x_1 \cdots x_n$ invariant lässt, deren Elemente $x$, $p$ keine Relation von der Form: $F(x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n) = 0$ erfüllen.}

Der vorstehende Satz ist nur eine neue (dritte) Formulirung des in \mbox{\hyperlink{lie-tg-II-de-Thm-59}{Theorem~59}}, \mbox{\hyperlink{lie-tg-II-de-S-371}{S.~371}} enthaltenen Kriteriums. Jede Schaar von $\infty^n$ Element-$M_{n-1}$ des Raumes $x_1 \cdots x_n$, deren Elemente keine Relation erfüllen, wird nämlich (vgl. \mbox{\hyperlink{lie-tg-II-de-S-110}{S.~110}}) durch $n$ unabhängige Gleichungen von der Form:
\hypertarget{lie-tg-II-de-Kap-21-Eq-8}{}
\begin{equation}\tag{8}
N_1(x_1 \cdots x_n,\; p_1 \cdots p_n) = a_1, \;\cdots\; N_n(x_1 \cdots x_n,\; p_1 \cdots p_n) = a_n
\end{equation}
\Folio{376}{Kapitel 21}{lie-II-later}{\PrintNumber{376}{376}}dargestellt, wo $N_1 \cdots N_n$ homogene Functionen nullter Ordnung der $p$ sind und paarweise in Involution liegen, während $a_1 \cdots a_n$ willkürliche Constanten bezeichnen. Eine solche Schaar \hyperlink{lie-tg-II-de-Kap-21-Eq-8}{(8)} aber gestattet dann und nur dann die Gruppe: $H_1(x,\allowbreak{} p) \allowbreak{}\cdots H_r(x,\allowbreak{} p)$ oder, was auf dasselbe hinauskommt, die $r$ infinitesimalen Transformationen: $(H_1 f)_{xp} \cdots (H_r f)_{xp}$, wenn $r \mathbin{.} n$ Relationen von der Form:
\begin{gather*}
(H_\varkappa N_\nu)_{xp} = \Phi_{\varkappa\nu}(N_1 \cdots N_n) \\
\range{\varkappa = 1 \cdots r;\; \nu = 1 \cdots n}
\end{gather*}
identisch bestehen, denn nur in diesem Falle giebt es $r$ infinitesimale Transformationen von der Form:
\[
(H_\varkappa f) + \sum_{1}^{n}{}^{i} \alpha_{\varkappa i}(a_1 \cdots a_n) \frac{\partial f}{\partial a_i} \range{\varkappa = 1 \cdots r},
\]
welche das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-21-Eq-8}{(8)} in den Veränderlichen $x_1 \cdots x_n$, $p_1 \cdots p_n$, $a_1 \cdots a_n$ invariant lassen (Abschn. I, S. 467 und 468). Der \mbox{\hyperlink{lie-tg-II-de-Kap-21-Satz-2}{Satz~2}} ist somit wirklich nur eine andere Form des \mbox{\hyperlink{lie-tg-II-de-Thm-59}{Theorems~59}}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{94}

Es ist leicht, die Ergebnisse des vorigen Paragraphen auf Gruppen von Berührungstransformationen in $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ zu übertragen.

Eine $r$-gliedrige Gruppe:
\[
B_\varkappa f = [W_\varkappa f]_{zxp} - W_\varkappa \frac{\partial f}{\partial z} \range{\varkappa = 1 \cdots r}
\]
von Berührungstransformationen in den Veränderlichen: $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ heisst \textit{reducibel}, wenn sie durch eine Berührungstransformation:
\begin{gather*}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
in eine Gruppe von Berührungstransformationen übergeführt werden kann, welche aus lauter Punkttransformationen des Raumes $z'$, $x_1' \cdots x_n'$ besteht. Ist eine solche Ueberführung nicht möglich, so heisst sie \textit{irreducibel}.

Soll die Gruppe: $B_1 f \cdots B_r f$ \textit{reducibel} sein, so ist nothwendig und hinreichend, dass \textit{sie eine Schaar von $\infty^{n+1}$ Element-$M_n$ des Raumes $z$, $x_1 \cdots x_n$ invariant lässt, deren Elemente $z$, $x$, $p$ keine Relation von der Form: $\Omega(z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} p_1 \allowbreak{}\cdots p_n) = 0$ erfüllen.} Eine solche Schaar von Element-$M_n$ wird durch $n + 1$ Gleichungen von der Form:
\[
\mathsf{Z}_i(z,\; x_1 \cdots x_n,\; p_1 \cdots p_n) = a_i \range{i = 1 \cdots n + 1}
\]
dargestellt, wo die $\mathsf{Z}_i$ von einander unabhängig sind und paarweise in Involution liegen, so dass die Ausdrücke: $[\mathsf{Z}_i \mathsf{Z}_\varkappa]$ alle identisch verschwinden. Das können wir auch so ausdrücken:

\par\Needspace{4\baselineskip}
\Folio{377}{Kapitel 21}{lie-II-later}{\PrintNumber{377}{377}}
\LieTheorem{lie-tg-II-de}{60} \gesperrt{\textit{Eine $r$-gliedrige Gruppe:}}
\[
B_\varkappa f = [W_\varkappa f]_{zxp} - W_\varkappa \frac{\partial f}{\partial z} \range{\varkappa = 1 \cdots r}
\]
\gesperrt{\textit{von Berührungstransformationen in den Veränderlichen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ ist dann und nur dann reducibel, wenn es in diesen Veränderlichen ein $n$-gliedriges vollständiges System giebt, welches die Gruppe gestattet und dessen Lösungen paarweise in Involution liegen.}}

Man kann natürlich auch sagen: \textit{die Gruppe: $B_1 f \cdots B_r f$ ist dann und nur dann reducibel, wenn es $n + 1$ unabhängige Functionen $\mathsf{Z}_1 \allowbreak{}\cdots \mathsf{Z}_{n+1}$ von $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ giebt, welche paarweise in Involution liegen und $r(n + 1)$ Relationen von der Form:}
\begin{gather*}
B_\varkappa \mathsf{Z}_i = \Phi_{\varkappa i}(\mathsf{Z}_1 \cdots \mathsf{Z}_{n+1}) \\
\range{\varkappa = 1 \cdots r;\; i = 1 \cdots n + 1}
\end{gather*}
\textit{identisch befriedigen.}

Ist die Gruppe: $B_1 f \cdots B_r f$ in den Veränderlichen $z$, $x_1 \cdots x_n$, $p_1 \cdots p_n$ transitiv, so enthält ihre grösste Untergruppe, welche ein Element $z$, $x$, $p$ von allgemeiner Lage invariant lässt, $r - 2n - 1$ Parameter. Soll nun die Gruppe: $B_1 f \cdots B_r f$ reducibel sein, so ist jedenfalls nothwendig, dass die eben besprochene Untergruppe in einer $(r - n)$-gliedrigen Untergruppe\Sic{2-R5.10} steckt, doch ist das noch nicht hinreichend.

Ist in den $x$, $p$ eine Berührungstransformationsgruppe von der Form:
\[
(\varphi_\varkappa f) + \left( \sum_{1}^{n}{}^{i} p_i \frac{\partial \varphi_\varkappa}{\partial p_i} - \varphi_\varkappa \right) \frac{\partial f}{\partial z} \range{\varkappa = 1 \cdots r}
\]
vorgelegt, so erkennt man leicht, dass dieselbe dann und nur dann durch eine Berührungstransformation von der Form:
\[
z' = z + \Omega(x, p), \quad x_\varkappa' = X_\varkappa(x, p), \quad p_\varkappa' = P_\varkappa(x, p)
\]
in eine Gruppe von Punkttransformationen von der Gestalt:
\[
\sum{}^{i} \xi_{\varkappa i}(x_1' \cdots x_n') \frac{\partial f}{\partial x_i'} + \zeta_\varkappa(x_1' \cdots x_n',\; z') \frac{\partial f}{\partial z'}
\]
übergeführt werden kann, wenn es $n$ unabhängige Functionen:
\[
X_\varkappa(x_1 \cdots x_n,\; p_1 \cdots p_n) \range{\varkappa = 1 \cdots n}
\]
von den $x$, $p$ giebt, welche paarweise in Involution liegen und überdies $r \mathbin{.} n$ Relationen von der Form:
\[
(\varphi_\varkappa X_i) = \xi_{\varkappa i}(X_1 \cdots X_n) \range{\varkappa = 1 \cdots r;\; i = 1 \cdots n}
\]
erfüllen; alsdann hängen die $\zeta_\varkappa(x',\allowbreak{} z')$ offenbar nur von $x_1' \cdots x_n'$ ab.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{378}{Kapitel 22}{lie-II-later}{\PrintNumber{378}{378}}
\LieKapitel{lie-tg-II-de}{22}{Erweiterung der Berührungstransformationen und der Gruppen von solchen. Differentialinvarianten derartiger Gruppen.}{Kapitel 22. Erweiterung der Berührungstransformationen und der Gruppen von solchen. Differentialinvarianten derartiger Gruppen.}

Bei einer Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-22-Eq-1}{}
\begin{gather}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \tag{1} \\
\range{i = 1 \cdots n} \notag
\end{gather}
des Raumes $z, x_1 \cdots x_n$ geht nach \mbox{\hyperlink{lie-tg-II-de-S-156}{S.~156}}~f.\ jede Element-$M_n$ dieses Raumes wieder in eine Element-$M_n$ über. Dabei zeigen aber, wie in \hyperlink{lie-tg-II-de-Kap-6}{Kapitel~6}, §\mbox{\hyperlink{lie-tg-II-de-Par-42}{§~42}}, \hyperlink{lie-tg-II-de-Par-43}{43} auseinandergesetzt worden ist, die verschiedenen Element-$M_n$ ein verschiedenes Verhalten. Hat man nämlich eine Element-$M_n$, aus deren Gleichungen gerade $m > 1$ unabhängige Relationen zwischen $z, x_1 \cdots x_n$ allein folgen, so erhält man bei Ausführung einer Berührungstransformation \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} im Allgemeinen keine Element-$M_n$, deren analytischer Ausdruck gerade $m$ unabhängige Relationen zwischen $z', x_1' \cdots x_n'$ allein liefert. Hat man dagegen eine Element-$M_n$, für welche die vorhin definirte Zahl $m$ gerade gleich $1$ ist, also eine Element-$M_n$ von der besonderen Form:
\hypertarget{lie-tg-II-de-Kap-22-Eq-2}{}
\begin{equation}
z - F(x_1 \cdots x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \; \cdots p_n - \frac{\partial F}{\partial x_n} = 0,
\tag{2}
\end{equation}
so verwandelt sich dieselbe bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} im Allgemeinen in eine Element-$M_n$, aus deren Gleichungen blos eine Relation zwischen $z', x_1' \cdots x_n'$ allein hervorgeht.

\textit{Die Element-$M_n$ von der Form \hyperlink{lie-tg-II-de-Kap-22-Eq-2}{(2)} sind also die einzigen des Raumes $z, x_1 \cdots x_n$, welche sich bei Ausführung einer Berührungstransformation \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} im Allgemeinen in Element-$M_n$ von der analogen Form:}
\hypertarget{lie-tg-II-de-Kap-22-Eq-2p}{}
\begin{equation}
z' - \Phi(x_1' \cdots x_n') = 0, \quad p_1' - \frac{\partial \Phi}{\partial x_1'} = 0, \; \cdots p_n' - \frac{\partial \Phi}{\partial x_n'} = 0
\tag{2$'$}
\end{equation}
\textit{verwandeln.} In \hyperlink{lie-tg-II-de-Kap-6}{Kapitel~6}, \mbox{\hyperlink{lie-tg-II-de-S-161}{S.~161}}~f.\ haben wir überdies gesehen, dass die Element-$M_n$ \hyperlink{lie-tg-II-de-Kap-22-Eq-2}{(2)} bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} dann und nur dann nicht in eine Element-$M_n$ von der Form \hyperlink{lie-tg-II-de-Kap-22-Eq-2p}{(2')} übergeht, wenn die Function $F(x_1 \cdots x_n)$ eine gewisse partielle Differentialgleichung befriedigt. Mit Benutzung der Bezeichnungen:
\[
\frac{\partial z}{\partial x_i} = p_i, \quad \frac{\partial^2 z}{\partial x_i \partial x_\nu} = p_{i\nu} \range{i, \nu = 1 \cdots n}
\]
und der Abkürzungen:
\begin{gather*}
\frac{\partial X_i}{\partial x_\nu} + p_i \frac{\partial X_i}{\partial z} + \sum_{1}^{n}{}^{j} p_{j\nu} \frac{\partial X_i}{\partial p_j} = \frac{d X_i}{d x_\nu} \\
\range{i, \nu = 1 \cdots n}
\Sic{2-K105}\end{gather*}
\Folio{379}{Kapitel 22}{lie-II-later}{\PrintNumber{379}{379}}lässt sich diese Differentialgleichung folgendermassen schreiben
\hypertarget{lie-tg-II-de-Kap-22-Eq-3}{}
\begin{equation}
D =
\begin{vmatrix}
\dfrac{d X_1}{d x_1} & \cdot & \dfrac{d X_n}{d x_1} \\[1.2ex]
\cdot & \cdot & \cdot \\[0.8ex]
\dfrac{d X_1}{d x_n} & \cdot & \dfrac{d X_n}{d x_n}
\end{vmatrix}
= 0.
\tag{3}
\end{equation}
Sie ist (vgl.~\mbox{\hyperlink{lie-tg-II-de-S-164}{S.~164}}) im Allgemeinen von der zweiten Ordnung, von der ersten nur dann, wenn $X_1 \cdots X_n$ sämmtlich von $p_1 \cdots p_n$ frei sind; in diesem Falle ist aber zugleich $Z$ von den $p$ frei, und die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} ist nichts anderes als eine erweiterte Punkttransformation des Raumes $z, x_1 \cdots x_n$. Wir erinnern schliesslich noch daran, dass die Determinante $D$ niemals identisch verschwindet.

Betrachtet man daher in den Gleichungen \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} das $z$ als eine beliebige Function von $x_1 \cdots x_n$, indem man nur solche Functionen ausschliesst, welche der Differentialgleichung: $D = 0$ genügen, und betrachtet man $p_1 \cdots p_n$ als die partiellen Differentialquotienten erster Ordnung von $z$ nach $x_1 \cdots x_n$, so definiren die Gleichungen \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} das $z'$ als Function von $x_1' \cdots x_n'$, und $p_1' \cdots p_n'$ werden die partiellen Differentialquotienten erster Ordnung von $z'$ nach $x_1' \cdots x_n'$. Unsere Berührungstransformation bestimmt die $p_\varkappa'$ als Functionen von $z, x_1 \cdots x_n$, $p_1 \cdots p_n$.

Offenbar liegt es nahe, zu vermuthen, dass die partiellen Differentialquotienten $m$-ter Ordnung von $z'$ nach $x_1' \cdots x_n'$ auch für $m > 1$ durch $z, x_1 \cdots x_n$ und durch die partiellen Differentialquotienten erster bis $m$-ter Ordnung des $z$ nach $x_1 \cdots x_n$ ausgedrückt werden können. Wir werden jetzt nachweisen, dass diese Vermuthung der Wahrheit entspricht.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{95}

Die partiellen Differentialquotienten zweiter Ordnung:
\[
\frac{\partial^2 z}{\partial x_i \partial x_\nu} = p_{i\nu}, \quad \frac{\partial^2 z'}{\partial x_i' \partial x_\nu'} = p_{i\nu}' \range{i, \nu = 1 \cdots n}
\]
sind bezüglich durch die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-22-Eq-4}{}
\begin{equation}
d p_i = \sum_{1}^{n}{}^{\nu} p_{i\nu} d x_\nu \range{i = 1 \cdots n}
\tag{4}
\end{equation}
und:
\hypertarget{lie-tg-II-de-Kap-22-Eq-4p}{}
\begin{equation}
d p_i' = \sum_{1}^{n}{}^{\nu} p_{i\nu}' d x_\nu' \range{i = 1 \cdots n}
\tag{4$'$}
\end{equation}
\Folio{380}{Kapitel 22}{lie-II-later}{\PrintNumber{380}{380}}definirt. Setzen wir in \hyperlink{lie-tg-II-de-Kap-22-Eq-4p}{(4')} die aus \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} folgenden Werthe von $p_1' \cdots p_n'$, $x_1' \cdots x_n'$ ein, so ergiebt sich:
\[
d P_i = \sum_{1}^{n}{}^{\nu} p_{i\nu}' d X_\nu \range{i = 1 \cdots n},
\]
ausführlicher geschrieben:
\begin{gather*}
\frac{\partial P_i}{\partial z} dz + \sum_{1}^{n}{}^{j} \frac{\partial P_i}{\partial x_j} dx_j + \sum_{1}^{n}{}^{j} \frac{\partial P_i}{\partial p_j} dp_j = \\
= \sum_{1}^{n}{}^{\nu} p_{i\nu}' \left\{ \frac{\partial X_\nu}{\partial z} dz + \sum_{1}^{n}{}^{j} \frac{\partial X_\nu}{\partial x_j} dx_j + \sum_{1}^{n}{}^{j} \frac{\partial X_\nu}{\partial p_j} dp_j \right\}.
\end{gather*}
Werden hierin $dz, dp_1 \cdots dp_n$ vermöge der Gleichungen:
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
und \hyperlink{lie-tg-II-de-Kap-22-Eq-4}{(4)} durch $dx_1 \cdots dx_n$ ausgedrückt, so entstehen $n$ Gleichungen von der Form:
\[
\sum_{1}^{n}{}^{\nu} U_{i\nu} dx_\nu = 0 \range{i = 1 \cdots n},
\]
deren jede wiederum in $n$ verschiedene Gleichungen zerfällt, denn $dx_1 \cdots dx_n$ sind ja vollkommen willkürlich. Wir bekommen also zur Bestimmung der $p_{i\varkappa}'$ die folgenden $n^2$ Gleichungen:
\begin{gather*}
\frac{\partial P_i}{\partial x_j} + p_j \frac{\partial P_i}{\partial z} + \sum_{1}^{n}{}^{\varkappa} p_{\varkappa j} \frac{\partial P_i}{\partial p_\varkappa} = \sum_{1}^{n}{}^{\nu} p_{i\nu}' \left\{ \frac{\partial X_\nu}{\partial x_j} + p_j \frac{\partial X_\nu}{\partial z} + \sum_{1}^{n}{}^{\varkappa} p_{\varkappa j} \frac{\partial X_\nu}{\partial p_\varkappa} \right\} \\
\range{i, j = 1 \cdots n},
\end{gather*}
welche sich mit Benutzung der auf \mbox{\hyperlink{lie-tg-II-de-S-378}{S.~378}} angewendeten Abkürzungen folgendermassen schreiben lassen:
\hypertarget{lie-tg-II-de-Kap-22-Eq-5}{}
\begin{equation}
\frac{d P_i}{d x_j} = \sum_{1}^{n}{}^{\nu} p_{i\nu}' \frac{d X_\nu}{d x_j} \range{i, j = 1 \cdots n}.
\tag{5}
\end{equation}
Da die Determinante $D$ nicht identisch verschwindet, lassen sich diese Gleichungen augenscheinlich nach den $n^2$ Grössen $p_{i\varkappa}'$ auflösen. Scheinbar ergeben sich dabei für $p_{i\nu}'$ und $p_{\nu i}'$ zwei verschiedene Werthe, sobald $i$ von $\nu$ verschieden ist, aber auch nur scheinbar. Es muss ja $p_{i\nu}'$ gleich $p_{\nu i}'$ sein und diese Gleichheit muss identisch stattfinden, andernfalls bestände ja eine Gleichung zwischen den $z,\allowbreak{} x_i,\allowbreak{} p_i,\allowbreak{} p_{i\nu}$ und das ist ausgeschlossen, weil wir $z$ als eine beliebige Function von $x_1 \cdots x_n$ betrachten.

Hiermit ist nachgewiesen, dass sich vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} einer Berührungstransformation die $p_{i\nu}'$ als Functionen der $z,\allowbreak{} x_i,\allowbreak{} p_i,\allowbreak{} p_{i\nu}$ darstellen lassen:
\Folio{381}{Kapitel 22}{lie-II-later}{\PrintNumber{381}{381}}
\begin{gather*}
p_{i\nu}' = P_{i\nu}(z,\; x_1 \cdots x_n,\; p_1 \cdots p_n,\; p_{11} \cdots p_{nn}) \\
\range{i, \nu = 1 \cdots n}.
\end{gather*}
Hierbei ist $P_{i\nu} \equiv P_{\nu i}$. \textit{Verhalten sich die Functionen $Z, X_1 \cdots X_n$, $P_1 \cdots P_n$ in der Umgebung von $z^0,\allowbreak{} x_1^0 \allowbreak{}\cdots x_n^0,\allowbreak{} p_1^0 \allowbreak{}\cdots p_n^0$ regulär und verschwindet die Determinante $D$ für das Werthsystem: $z^0,\allowbreak{} x_i^0,\allowbreak{} p_i^0,\allowbreak{} p_{i\nu}^0$ nicht, so verhalten sich offenbar auch die $P_{i\nu}$ in der Umgebung von: $z^0,\allowbreak{} x_i^0,\allowbreak{} p_i^0,\allowbreak{} p_{i\nu}^0$ regulär.}

Jede Berührungstransformation \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} transformirt demnach ausser den $z, x, p$ auch noch die partiellen Differentialquotienten zweiter Ordnung von $z$ und zwar durch die \textit{erweiterte} Transformation:
\hypertarget{lie-tg-II-de-Kap-22-Eq-6}{}
\begin{gather}
z' = Z, \quad x_i' = X_i, \quad p_i' = P_i, \quad p_{i\nu}' = P_{i\nu} \tag{6} \\
\range{i, \nu = 1 \cdots n}. \notag
\end{gather}
Diese erweiterte Transformation kann auch definirt werden als diejenige Transformation in den Veränderlichen $z,\allowbreak{} x_i,\allowbreak{} p_i,\allowbreak{} p_{i\nu}$, welche die Form:
\hypertarget{lie-tg-II-de-Kap-22-Eq-7}{}
\begin{gather}
z' = Z, \quad x_i' = X_i, \quad p_i' = P_i, \quad p_{i\nu}' = \Pi_{i\nu} \tag{7} \\
\range{i, \nu = 1 \cdots n} \notag
\end{gather}
besitzt und welche das System der Pfaffschen Gleichungen:
\hypertarget{lie-tg-II-de-Kap-22-Eq-8}{}
\begin{gather}
dz - \sum_{1}^{n}{}^{\nu} p_\nu dx_\nu = 0, \quad dp_i - \sum_{1}^{n}{}^{\nu} p_{i\nu} dx_\nu = 0 \tag{8} \\
\range{i = 1 \cdots n} \notag
\end{gather}
invariant lässt. Soll nämlich die Transformation \hyperlink{lie-tg-II-de-Kap-22-Eq-7}{(7)} das System \hyperlink{lie-tg-II-de-Kap-22-Eq-8}{(8)} invariant lassen, so müssen ausser der bekannten Identität:
\[
dZ - \sum_{1}^{n}{}^{\nu} P_\nu dX_\nu = \varrho(z, x, p) \cdot \left( dz - \sum_{1}^{n}{}^{\nu} p_\nu dx_\nu \right)
\]
auch noch $n$ Identitäten von der Form:
\begin{gather*}
dP_i - \sum_{1}^{n}{}^{\nu} \Pi_{i\nu} dX_\nu = \sigma_i \cdot \left( dz - \sum_{1}^{n}{}^{\nu} p_\nu dx_\nu \right) + \\
+ \sum_{1}^{n}{}^{j} \tau_{ij} \left( dp_j - \sum_{1}^{n}{}^{\nu} p_{j\nu} dx_\nu \right) \\
\range{i = 1 \cdots n}
\end{gather*}
bestehen; aus diesen Bedingungen ergeben sich zunächst eindeutig bestimmte Werthe für die $\sigma_i$ und $\tau_{ij}$ und sodann erhält man für die $\Pi_{i\nu}$ eine Reihe von Gleichungen, welche zeigen, dass jedes $\Pi_{i\nu} = P_{i\nu}$ ist.

Ebenso wie die Differentialquotienten zweiter Ordnung von $z$ werden auch diejenigen dritter Ordnung bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} transformirt. Setzt man:
\Folio{382}{Kapitel 22}{lie-II-later}{\PrintNumber{382}{382}}\[
\frac{\partial^3 z}{\partial x_i \partial x_\mu \partial x_\nu} = p_{i\mu\nu},
\]
so ist:
\[
d P_{i\mu} = \sum_{1}^{n}{}^{\nu} p_{i\mu\nu}' d X_\nu \range{i, \mu = 1 \cdots n}.
\]
Entwickelt man diese Gleichung unter Berücksichtigung der Relationen \hyperlink{lie-tg-II-de-Kap-22-Eq-8}{(8)} und zerlegt sie dann wegen der Willkürlichkeit von $dx_1 \cdots dx_n$ in je $n$ Gleichungen, so findet man:
\begin{gather*}
\frac{\partial P_{i\mu}}{\partial x_\tau} + p_\tau \frac{\partial P_{i\mu}}{\partial z} + \cdots + p_{nn\tau} \frac{\partial P_{i\mu}}{\partial p_{nn}} = \sum_{1}^{n}{}^{\nu} p_{i\mu\nu}' \frac{d X_\nu}{d x_\tau} \\
\range{i, \mu, \tau = 1 \cdots n},
\end{gather*}
woraus sich, weil $D$ nicht verschwindet, alle $p_{i\mu\nu}'$ als Functionen von den $z,\allowbreak{} x_i,\allowbreak{} p_i,\allowbreak{} p_{i\nu},\allowbreak{} p_{i\mu\nu}$ bestimmen lassen. Dass die scheinbar verschiedenen Werthe, welche man so für $p_{i\mu\nu}'$, $p_{i\nu\mu}'$ u.~s.~w.\ erhält, mit einander identisch sein müssen, ist klar; denn sonst beständen zwischen den $z,\allowbreak{} x_i,\allowbreak{} p_i,\allowbreak{} p_{i\nu},\allowbreak{} p_{i\mu\nu}$ Relationen, was unmöglich der Fall sein kann, so lange $z$ eine beliebige Function von $x_1 \cdots x_n$ ist. Findet man: $p_{i\nu\mu}' = P_{i\nu\mu}$, so ist:
\hypertarget{lie-tg-II-de-Kap-22-Eq-9}{}
\begin{gather}
z' = Z, \quad x_i' = X_i, \quad p_i' = P_i, \quad p_{i\nu}' = P_{i\nu}, \quad p_{i\mu\nu}' = P_{i\mu\nu} \tag{9} \\
\range{i, \mu, \nu = 1 \cdots n} \notag
\end{gather}
diejenige Transformation, welche angiebt, wie die dritten Differentialquotienten von $z$ bei \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} transformirt werden. Diese erweiterte Transformation \hyperlink{lie-tg-II-de-Kap-22-Eq-9}{(9)} ist offenbar dadurch vollständig definirt, dass sie das System der Pfaffschen Gleichungen:
\hypertarget{lie-tg-II-de-Kap-22-Eq-10}{}
\begin{gather}
\left\{
\begin{gathered}
dz - \sum_{1}^{n}{}^{\tau} p_\tau dx_\tau = 0, \quad dp_i - \sum_{1}^{n}{}^{\tau} p_{i\tau} dx_\tau = 0 \\[0.8ex]
dp_{i\nu} - \sum_{1}^{n}{}^{\tau} p_{i\nu\tau} dx_\tau = 0
\end{gathered}
\right. \tag{10} \\
\range{i, \nu = 1 \cdots n} \notag
\end{gather}
invariant lässt.

In dieser Weise fortfahrend, kann man bis zu Differentialquotienten von beliebiger Ordnung gelangen und findet immer, dass die Differentialquotienten $m$-ter Ordnung von $z'$ sich durch $z, x_1 \cdots x_n$ und die Differentialquotienten erster bis mit $m$-ter Ordnung von $z$ ausdrücken lassen. Man erhält dabei eine Anzahl von erweiterten Transformationen, deren jede dadurch charakterisirt ist, dass sie ein gewisses System von Pfaffschen Gleichungen invariant lässt. \textit{Die Gleichungen dieser erweiterten}
\Folio{383}{Kapitel 22}{lie-II-later}{\PrintNumber{383}{383}}\textit{Transformationen verhalten sich für jedes Werthsystem: $z^0$, $x_i{}^0$, $p_i{}^0$, $p_{i\nu}{}^0$ regulär, welches $D$ nicht zum Verschwinden bringt.}

Demnach gilt das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{61} \gesperrt{\textit{Jede Berührungstransformation:}}
\begin{gather}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \tag{1} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\gesperrt{\textit{des Raumes $z, x_1 \cdots x_n$ transformirt ausser den ersten Differentialquotienten $p_1 \cdots p_n$ des $z$ nach den $x$ auch alle Differentialquotienten höherer Ordnung von $z$. Berücksichtigt man alle Differentialquotienten von $z$ bis zu einer bestimmten Ordnung, so erhält man aus \hyperlink{lie-tg-II-de-Kap-22-Eq-1}{(1)} eine erweiterte Transformation, welche dadurch definirt ist, dass sie ein gewisses System von Pfaffschen Gleichungen invariant lässt.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{96}

Die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-22-Eq-11}{}
\begin{equation}
\left\{
\begin{gathered}
z' = Z(z, x, p; a_1 \cdots a_r), \quad x_i' = X_i(z, x, p; a), \\
p_i' = P_i(z, x, p; a) \\
\range{i = 1 \cdots n}
\end{gathered}
\right. \tag{11}
\end{equation}
mögen eine $r$-gliedrige Gruppe von Berührungstransformationen des Raumes $z, x_1 \cdots x_n$ darstellen. Wir fügen zu ihnen solche Gleichungen:
\hypertarget{lie-tg-II-de-Kap-22-Eq-12}{}
\begin{gather}
p_{i\nu}' = P_{i\nu}(z, x_1 \cdots x_n, p_1 \cdots p_n, p_{11} \cdots p_{nn}; a_1 \cdots a_r) \tag{12} \\
\range{i, \nu = 1 \cdots n} \notag
\end{gather}
hinzu, dass \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)} und \hyperlink{lie-tg-II-de-Kap-22-Eq-12}{(12)} zusammengenommen Transformationen darstellen, welche das System der Pfaffschen Gleichungen:
\begin{gather}
dz - \sum_1^n{}^\nu p_\nu dx_\nu = 0, \quad dp_i - \sum_1^n{}^\nu p_{i\nu} dx_\nu = 0 \tag{8} \\
\range{i = 1 \cdots n} \notag
\end{gather}
invariant lassen. Ausserdem bilden wir noch die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-22-Eq-13}{}
\begin{gather}
\left\{
\begin{gathered}
z'' = Z(z', x', p'; b_1 \cdots b_r), \quad x_i'' = X_i(z', x', p'; b) \\
p_i'' = P_i(z', x', p'; b), \quad p_{i\nu}'' = P_{i\nu}(z', x', p', p_{11}' \cdots p_{nn}'; b)
\end{gathered}
\right. \tag{13} \\
\range{i, \nu = 1 \cdots n}. \notag
\end{gather}
Führen wir nun zuerst die Transformation \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)}, \hyperlink{lie-tg-II-de-Kap-22-Eq-12}{(12)} aus und alsdann \hyperlink{lie-tg-II-de-Kap-22-Eq-13}{(13)}, so erhalten wir unter den gemachten Voraussetzungen eine Transformation von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-22-Eq-14}{}
\begin{equation}
\left\{
\begin{gathered}
z'' = Z(z, x, p; c_1 \cdots c_r), \quad x_i'' = X_i(z, x, p; c) \\
p_i'' = P_i(z, x, p; c), \quad p_{i\nu}'' = Q_{i\nu}(z, x, p, p_{11} \cdots p_{nn}; a, b) \\
\range{i, \nu = 1 \cdots n},
\end{gathered}
\right. \tag{14}
\end{equation}
\Folio{384}{Kapitel 22}{lie-II-later}{\PrintNumber{384}{384}}in welcher die $c$ gewisse Functionen von $a_1 \allowbreak{}\cdots a_r,\allowbreak{} b_1 \allowbreak{}\cdots b_r$ bezeichnen. Es liegt auf der Hand, dass die Transformation \hyperlink{lie-tg-II-de-Kap-22-Eq-14}{(14)} ihrerseits ebenfalls das System der Pfaffschen Gleichungen \hyperlink{lie-tg-II-de-Kap-22-Eq-8}{(8)} invariant lässt, folglich besitzt die Function $Q_{i\nu}$ die Form: $P_{i\nu}(z,\allowbreak{} x,\allowbreak{} p \cdots; c)$, das heisst: die $\infty^r$ Transformationen: \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)}, \hyperlink{lie-tg-II-de-Kap-22-Eq-12}{(12)}, welche aus den Transformationen der Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)} durch Erweiterung entstanden sind, bilden eine $r$-gliedrige Transformationsgruppe. Diese \textit{erweiterte} Gruppe ist mit der ursprünglichen Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)} gleichzusammengesetzt, denn sie hat augenscheinlich dieselbe Parametergruppe wie diese.

Die gefundene erweiterte Gruppe können wir wiederum durch die Hinzunahme der Differentialquotienten dritter Ordnung von $z$ erweitern und so fort. Kurz wir haben das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{62} \gesperrt{\textit{Bei jeder $r$-gliedrigen Gruppe:}}
\begin{equation}
\left\{
\begin{gathered}
z' = Z(z, x, p; a_1 \cdots a_r), \quad x_i' = X_i(z, x, p; a_1 \cdots a_r) \\
p_i' = P_i(z, x, p; a_1 \cdots a_r) \\
\range{i = 1 \cdots n}
\end{gathered}
\right. \tag{11}
\end{equation}
\gesperrt{\textit{von Berührungstransformationen des Raumes $z, x_1 \cdots x_n$ werden ausser den Veränderlichen $z, x, p$ auch noch die Differentialquotienten zweiter, dritter, $\cdots N$-ter Ordnung von $z$ nach den $x$ durch eine Gruppe transformirt, welche mit der ursprünglichen Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)} gleichzusammengesetzt ist.}}\EDNote{fn99}{384}{*)}{\gesperrt{Lie}, Abhandlungen der Kgl. Sächs. Ges. d. W. Bd. XIV, Nr. 12.}

Es sei wiederum:
\begin{equation}
\left\{
\begin{gathered}
z' = Z(z, x, p; a_1 \cdots a_r), \quad x_i' = X_i(z, x, p; a), \\
p_i' = P_i(z, x, p; a) \\
\range{i = 1 \cdots n}
\end{gathered}
\right. \tag{11}
\end{equation}
eine $r$-gliedrige Gruppe von Berührungstransformationen des Raumes $z, x_1 \cdots x_n$ und zwar sei dieselbe von den $r$ unabhängigen infinitesimalen Berührungstransformationen:
\begin{gather*}
B_\varkappa f = \zeta_\varkappa(z, x, p) \frac{\partial f}{\partial z} + \sum_1^n{}^\nu \xi_{\varkappa\nu}(z, x, p) \frac{\partial f}{\partial x_\nu} + \sum_1^n{}^\nu \pi_{\varkappa\nu}(z, x, p) \frac{\partial f}{\partial p_\nu} \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
erzeugt. Die identische Transformation der Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)} habe die Parameter: $a_1{}^0 \allowbreak{}\cdots a_r{}^0$ und es seien die Forderungen der SS. 14---17 und 74 des ersten Abschnitts erfüllt.

Unter diesen Voraussetzungen bestehen nach Abschnitt I, S. 33, Theorem~3 vermöge \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)} Gleichungen von der Gestalt:
\Folio{385}{Kapitel 22}{lie-II-later}{\PrintNumber{385}{385}}
\hypertarget{lie-tg-II-de-Kap-22-Eq-15}{}
\begin{equation}
\left\{
\begin{gathered}
\begin{aligned}
\zeta_\varkappa(z', x', p') &= \sum_1^r{}^j \alpha_{\varkappa j}(a) \cdot \frac{\partial z'}{\partial a_j} \\
\xi_{\varkappa i}(z', x', p') &= \sum_1^r{}^j \alpha_{\varkappa j}(a) \cdot \frac{\partial x_i'}{\partial a_j} \\
\pi_{\varkappa i}(z', x', p') &= \sum_1^r{}^j \alpha_{\varkappa j}(a) \cdot \frac{\partial p_i'}{\partial a_j}
\end{aligned} \\
\range{\varkappa = 1 \cdots r;\; i = 1 \cdots n},
\end{gathered}
\right. \tag{15}
\end{equation}
wo die Determinante der $\alpha_{\varkappa j}(a)$ für: $a_1 = a_1{}^0,\allowbreak{} \allowbreak{}\cdots a_r = a_r{}^0$ nicht verschwindet.

Ist nun:
\hypertarget{lie-tg-II-de-Kap-22-Eq-16}{}
\begin{equation}
\left\{
\begin{gathered}
z' = Z(z, x, p; a), \quad x_i' = X_i(z, x, p; a), \quad p_i' = P_i(z, x, p; a) \\
p_{i\nu}' = P_{i\nu}(z, x, p, p_{11} \cdots p_{nn}; a) \\
\range{i, \nu = 1 \cdots n}
\end{gathered}
\right. \tag{16}
\end{equation}
die zu \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)} gehörige erweiterte Gruppe, so bestehen vermöge \hyperlink{lie-tg-II-de-Kap-22-Eq-16}{(16)} Gleichungen von der Form:
\hypertarget{lie-tg-II-de-Kap-22-Eq-17}{}
\begin{equation}
\left\{
\begin{gathered}
\begin{aligned}
\bar{\zeta}_\varkappa(z', x', p', p_{11}' \cdots p_{nn}') &= \sum_1^r{}^j \bar{\alpha}_{\varkappa j}(a) \cdot \frac{\partial z'}{\partial a_j} \\
\bar{\xi}_{\varkappa i}(z', x', p', p_{11}' \cdots p_{nn}') &= \sum_1^r{}^j \bar{\alpha}_{\varkappa j}(a) \cdot \frac{\partial x_i'}{\partial a_j} \\
\bar{\pi}_{\varkappa i}(z', x', p', p_{11}' \cdots p_{nn}') &= \sum_1^r{}^j \bar{\alpha}_{\varkappa j}(a) \cdot \frac{\partial p_i'}{\partial a_j}
\end{aligned} \\
\range{\varkappa = 1 \cdots r;\; i = 1 \cdots n}
\end{gathered}
\right. \tag{17}
\end{equation}
\hypertarget{lie-tg-II-de-Kap-22-Eq-17p}{}
\begin{gather}
\pi_{\varkappa i\nu}(z', x', p', p_{11}' \cdots p_{nn}') = \sum_1^r{}^j \bar{\alpha}_{\varkappa j}(a) \cdot \frac{\partial p_{i\nu}'}{\partial a_j} \tag{17$'$} \\
\range{\varkappa = 1 \cdots r;\; i, \nu = 1 \cdots n}. \notag
\end{gather}
Aus \hyperlink{lie-tg-II-de-Kap-22-Eq-17}{(17)} geht hervor, dass die $\bar{\zeta}_\varkappa,\allowbreak{} \bar{\xi}_{\varkappa i},\allowbreak{} \bar{\pi}_{\varkappa i}$ nur von den $z', x', p'$ abhängen, nicht von $p_{11}' \allowbreak{}\cdots p_{nn}'$, und da die Functionen $\zeta_\varkappa,\allowbreak{} \xi_{\varkappa i},\allowbreak{} \pi_{\varkappa i},\allowbreak{} \alpha_{\varkappa j}(a)$ durch die Gleichungen \hyperlink{lie-tg-II-de-Kap-22-Eq-15}{(15)} eindeutig bestimmt sind, so ergiebt sich, weil die Gleichungen \hyperlink{lie-tg-II-de-Kap-22-Eq-15}{(15)} und \hyperlink{lie-tg-II-de-Kap-22-Eq-17}{(17)} in derselben Weise gebildet sind:
\begin{gather*}
\bar{\zeta}_\varkappa = \zeta_\varkappa, \quad \bar{\xi}_{\varkappa j} = \xi_{\varkappa j}, \quad \bar{\pi}_{\varkappa j} = \pi_{\varkappa j}, \quad \bar{\alpha}_{\varkappa j}(a) = \alpha_{\varkappa j}(a) \\
\range{\varkappa, j = 1 \cdots r}.
\Sic{2-K106}\end{gather*}
In Folge dessen verschwindet die Determinante der $\bar{\alpha}_{\varkappa j}(a)$ für: $a_1 = a_1{}^0,\allowbreak{} \allowbreak{}\cdots a_r = a_r{}^0$ ebenfalls nicht und wir können daher (Abschn. I, S. 74) aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-22-Eq-17}{(17)}, \hyperlink{lie-tg-II-de-Kap-22-Eq-17p}{$(17')$} schliessen, dass die erweiterte Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-16}{(16)} ihrerseits von den $r$ unabhängigen infinitesimalen Transformationen:
\Folio{386}{Kapitel 22}{lie-II-later}{\PrintNumber{386}{386}}
\begin{gather*}
\zeta_\varkappa \frac{\partial f}{\partial z} + \sum_1^n{}^i \xi_{\varkappa i} \frac{\partial f}{\partial x_i} + \sum_1^n{}^i \pi_{\varkappa i} \frac{\partial f}{\partial p_i} + \\
+ \sum_1^n{}^i \sum_1^i{}^\nu \pi_{\varkappa i\nu} \frac{\partial f}{\partial p_{i\nu}}
\end{gather*}
erzeugt ist; diese infinitesimalen Transformationen aber haben die Gestalt:
\begin{gather*}
B_\varkappa^{(1)} f = B_\varkappa f + \sum_1^n{}^i \sum_1^i{}^\nu \pi_{\varkappa i\nu} \frac{\partial f}{\partial p_{i\nu}} \\
\range{\varkappa = 1 \cdots r}.
\end{gather*}

\textit{Die erweiterte Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-16}{(16)} ist also von $r$ unabhängigen infinitesimalen Transformationen erzeugt, welche aus den infinitesimalen Transformationen der ursprünglichen Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)} durch Erweiterung entstehen.}

Um die $B_\varkappa^{(1)} f$ wirklich berechnen zu können, erinnern wir daran, dass das System der Pfaffschen Gleichungen:
\begin{gather}
dz - \sum_1^n{}^\nu p_\nu dx_\nu = 0, \quad dp_i - \sum_1^n{}^\nu p_{i\nu} dx_\nu = 0 \tag{8} \\
\range{i = 1 \cdots n} \notag
\end{gather}
alle endlichen und in Folge dessen auch alle infinitesimalen Transformationen der erweiterten Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-16}{(16)} gestattet. Wir schliessen hieraus, dass Relationen von der Gestalt:
\begin{gather*}
B_\varkappa^{(1)} \left( dp_i - \sum_1^n{}^\nu p_{i\nu} dx_\nu \right) = \sigma_{\varkappa i} \left( dz - \sum_1^n{}^\nu p_\nu dx_\nu \right) + \\
+ \sum_1^n{}^j \tau_{\varkappa ij} \left( dp_j - \sum_1^n{}^\nu p_{j\nu} dx_\nu \right)
\end{gather*}
bestehen. Die linken Seiten dieser Relationen haben die Form:
\[
d\pi_{\varkappa i} - \sum_1^n{}^\nu \pi_{\varkappa i\nu} dx_\nu - \sum_1^n{}^\nu p_{i\nu} d\xi_{\varkappa\nu}.
\]
Durch Vergleichung der Coefficienten auf beiden Seiten findet man zunächst die $\sigma_{\varkappa i},\allowbreak{} \tau_{\varkappa ij}$ und sodann erhält man:
\hypertarget{lie-tg-II-de-Kap-22-Eq-18}{}
\begin{gather}
\pi_{\varkappa i\nu} = \frac{d\pi_{\varkappa i}}{dx_\nu} - \sum_1^n{}^j p_{ij} \frac{d\xi_{\varkappa j}}{dx_\nu} \tag{18} \\
\range{\varkappa = 1 \cdots r;\; i, \nu = 1 \cdots n}, \notag
\end{gather}
wo wie gewöhnlich gesetzt ist:
\[
\frac{\partial U}{\partial x_\nu} + p_\nu \frac{\partial U}{\partial z} + \sum_1^n{}^\mu p_{\mu\nu} \frac{\partial U}{\partial p_\mu} = \frac{dU}{dx_\nu}.
\]
\Folio{387}{Kapitel 22}{lie-II-later}{\PrintNumber{387}{387}}Hiermit sind die $\pi_{\varkappa i\nu}$ bestimmt; dass die formell vorhandene Ueberbestimmung derselben nur scheinbar ist, liegt in der Natur der Sache, da die Grössen $z,\allowbreak{} x,\allowbreak{} p,\allowbreak{} p_{11} \allowbreak{}\cdots p_{nn}$ nicht durch Relationen verknüpft sind.

Zwischen den $r$ unabhängigen infinitesimalen Transformationen:
\begin{gather*}
B_\varkappa^{(1)} f = B_\varkappa f + \sum_1^n{}^i \sum_1^i{}^\nu \pi_{\varkappa i\nu} \frac{\partial f}{\partial p_{i\nu}} \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
der erweiterten Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-16}{(16)} bestehen nun Relationen von der Gestalt:
\begin{align*}
(B_\varkappa^{(1)} B_j^{(1)}) &= \sum_1^r{}^s c'_{i\varkappa s} B_s^{(1)} f \\
&= \sum_1^r{}^s c'_{i\varkappa s} \left( B_s f + \sum_1^n{}^\tau \sum_1^\tau{}^\nu \pi_{s\tau\nu} \frac{\partial f}{\partial p_{\tau\nu}} \right),
\Sic{2-K108}\end{align*}
andrerseits ist aber:
\begin{align*}
(B_\varkappa^{(1)} B_j^{(1)}) &= (B_\varkappa B_j) + \sum_1^n{}^\tau \sum_1^\tau{}^\nu \psi_{\varkappa j\tau\nu} \frac{\partial f}{\partial p_{\tau\nu}} \\
&= \sum_1^r{}^s c_{\varkappa j s} B_s f + \sum_1^n{}^\tau \sum_1^\tau{}^\nu \psi_{\varkappa j\tau\nu} \frac{\partial f}{\partial p_{\tau\nu}},
\end{align*}
also ergiebt sich:
\begin{gather*}
\sum_1^r{}^s c_{\varkappa j s} B_s f + \sum_1^n{}^\tau \sum_1^\tau{}^\nu \psi_{\varkappa j\tau\nu} \frac{\partial f}{\partial p_{\tau\nu}} = \\
= \sum_1^r{}^s c'_{\varkappa j s} B_s f + \sum_1^n{}^\tau \sum_1^\tau{}^\nu \sum_1^r{}^s c'_{i\varkappa s} \pi_{s\tau\nu} \frac{\partial f}{\partial p_{\tau\nu}},
\Sic{2-K108}\end{gather*}
woraus sofort folgt: $c'_{\varkappa j s} = c_{\varkappa j s}$. Wir erkennen auch auf diese Weise, was wir schon oben (\mbox{\hyperlink{lie-tg-II-de-S-384}{S.~384}}) sahen, dass die erweiterte Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-16}{(16)} mit der ursprünglichen Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)} gleichzusammengesetzt ist.

Genau dieselben Betrachtungen kann man natürlich anstellen, wenn man die Gruppe \hyperlink{lie-tg-II-de-Kap-22-Eq-11}{(11)} durch Mitnahme aller Differentialquotienten von $z$ bis zu einer gewissen Ordnung erweitert hat. Wir können daher sagen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{63} \gesperrt{\textit{Ist die $r$-gliedrige Gruppe:}}
\begin{gather}
z' = Z(z, x, p; a), \quad x_i' = X_i(z, x, p; a), \quad p_i' = P_i(z, x, p; a) \tag{11} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\gesperrt{\textit{von Berührungstransformationen des Raumes $z, x_1 \cdots x_n$ von $r$ unabhängigen infinitesimalen Transformationen: $B_1 f \cdots B_r f$ erzeugt, und wird dieselbe durch Mitnahme aller Differentialquotienten von $z$ bis mit $N$-ter Ordnung erweitert, so ist auch die so entstehende erweiterte Gruppe von $r$ unabhängigen infinitesimalen Transformationen:}}
\Folio{388}{Kapitel 22}{lie-II-later}{\PrintNumber{388}{388}}\[
B_1^{(N-1)} f \cdots B_r^{(N-1)} f
\]
\gesperrt{\textit{erzeugt. Stehen die $B_\varkappa f$ in den Beziehungen:}}
\[
(B_\varkappa B_j) = \sum_{1}^{r}{}^{s} c_{\varkappa j s} B_s f \range{\varkappa, j = 1 \cdots r},
\]
\gesperrt{\textit{so stehen die $B_\varkappa^{(N-1)} f$ in denselben Beziehungen:}}
\[
(B_\varkappa^{(N-1)} B_j^{(N-1)}) = \sum_{1}^{r}{}^{s} c_{\varkappa j s} B_s^{(N-1)} f \range{\varkappa, j = 1 \cdots r}.
\]

Wählt man die Zahl $N$ gross genug, so wird das vollständige System:
\[
B_1^{(N-1)} f = 0, \cdots B_r^{(N-1)} f = 0
\]
immer Lösungen besitzen, diese Lösungen sind dann Invarianten der erweiterten Gruppe: $B_1^{(N-1)} f \allowbreak{}\cdots B_r^{(N-1)} f$ und sind als \textit{Differentialinvarianten} der ursprünglichen Gruppe von Berührungstransformationen: $B_1 f \cdots B_r f$ zu betrachten. Also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{64} \gesperrt{\textit{Jede endliche continuirliche Gruppe von Berührungstransformationen des Raumes $z, x_1 \cdots x_n$ bestimmt eine unendliche Reihe von Differentialinvarianten, welche sich als die Lösungen vollständiger Systeme definiren lassen.}}\EDNote{fn100}{388}{*)}{Lie, Abhandlungen der Kgl. Sächs. Ges. d. W., Bd. XIV, Nr. 12.}

Kennt man die endlichen Gleichungen der ursprünglichen Gruppe, so kennt man auch die endlichen Gleichungen einer jeden zugehörigen erweiterten Gruppe; man kann daher alle Invarianten der letzteren, das heisst also alle Differentialinvarianten der ursprünglichen Gruppe ohne Integration bilden (vgl. Abschn. I, S. 218, Theorem~35). Unter allen Umständen aber lassen sich, wenn eine hinreichende Anzahl von Differentialinvarianten bekannt ist, beliebig viele neue durch Differentiationen herstellen. Doch soll auf diesen Punkt nicht weiter eingegangen werden.

Jedes Gleichungensystem, welches bei einer erweiterten Gruppe invariant bleibt, stellt natürlich ein System von Differentialgleichungen dar, welches die ursprüngliche Gruppe gestattet. Alle derartigen Systeme lassen sich nach den Regeln von Kap.~14 des Abschnitts I bestimmen und zwar ohne Integration, wenn die endlichen Gleichungen der ursprünglichen Gruppe vorliegen. Bei jedem einzelnen solchen Gleichungensysteme muss aber noch besonders untersucht werden, ob es die Integrabilitätsbedingungen erfüllt. Etwas Allgemeines lässt sich naturgemäss darüber nicht aussagen.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{389}{Kapitel 23}{lie-II-later}{\PrintNumber{389}{389}}
\LieAbtheilung{lie-tg-II-de}{V}{}{Abtheilung V. Specielle Untersuchungen über Gruppen von Berührungstransformationen}

Nachdem wir uns in der vorigen Abtheilung mit der allgemeinen Theorie der endlichen continuirlichen Gruppen von Berührungstransformationen beschäftigt haben, werden wir in der gegenwärtigen Abtheilung einige besonders wichtige specielle Klassen von derartigen Gruppen behandeln.

Den Anfang machen wir mit der Bestimmung aller irreducibeln Gruppen von Berührungstransformationen der Ebene. Wir werden eine sechs-, eine sieben- und eine zehngliedrige Gruppe dieser Art finden und werden zeigen, dass jede irreducible Gruppe von Berührungstransformationen der Ebene durch eine Berührungstransformation mit einer dieser drei Gruppen ähnlich ist. Insbesondere gelingt es uns die zehngliedrige Gruppe durch eine geeignete Berührungstransformation in diejenige Gruppe zu verwandeln, welche aus allen Berührungstransformationen der Ebene besteht, die Kreise in Kreise überführen. Ausserdem bestimmen wir die in der zehngliedrigen Gruppe enthaltenen grössten Untergruppen, unter denen sich die beiden irreducibeln Gruppen mit bezüglich sechs und sieben Parametern befinden (Kapitel~\hyperlink{lie-tg-II-de-Kap-23}{23} und \hyperlink{lie-tg-II-de-Kap-24}{24}).

Indem wir die angedeuteten Untersuchungen auf den Raum von $n$ Dimensionen übertragen, finden wir zwar nicht alle irreducibeln Gruppen von Berührungstransformationen dieses Raumes, aber doch drei der wichtigsten unter ihnen. Namentlich ist zu bemerken, dass wir in jedem Raume von gegebener Dimensionenzahl eine \textit{einfache} Gruppe dieser Art erhalten (\mbox{\hyperlink{lie-tg-II-de-Kap-25}{Kapitel~25}}).

Endlich leiten wir in dem Schlusskapitel der Abtheilung (im \mbox{\hyperlink{lie-tg-II-de-Kap-26}{Kapitel~26}}) einen merkwürdigen Satz ab, welcher für die Bestimmung gewisser Gruppen von Berührungstransformationen des $n$-fach ausgedehnten Raumes von grossem Werthe ist.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{23}{Bestimmung aller irreducibeln Gruppen von Berührungstransformationen der Ebene.}{Kapitel 23. Bestimmung aller irreducibeln Gruppen von Berührungstransformationen der Ebene.}

Wählen wir $z, x$ als Coordinaten der Punkte einer Ebene und:
\[
z, x, y = \frac{dz}{dx}
\]
als die Coordinaten der Linienelemente, so sind nach \mbox{\hyperlink{lie-tg-II-de-Kap-1}{Kapitel~1}} die
\Folio{390}{Kapitel 23}{lie-II-later}{\PrintNumber{390}{390}}Berührungstransformationen der betreffenden Ebene diejenigen Transformationen in $z, x, y$, welche die Pfaffsche Gleichung: $dz - y dx = 0$ invariant lassen.

Die Gruppen von Berührungstransformationen der Ebene zerfallen in zwei Kategorien, sie sind nämlich entweder \textit{reducibel} oder \textit{irreducibel}; jene sind durch Berührungstransformationen mit Gruppen von (erweiterten) Punkttransformationen der Ebene ähnlich, diese nicht (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-21}{Kap.~21}}). Da wir nun im dritten Abschnitt alle Gruppen von \textit{Punkt}transformationen der Ebene bestimmen, \textit{so dürfen wir uns hier auf die irreducibeln Gruppen von Berührungstransformationen der Ebene beschränken.}\EDNote{fn101}{390}{*)}{Die in diesem Kapitel abgeleiteten Resultate wurden zum ersten Male angegeben und bewiesen in den Abhandlungen „Ueber Gruppen von Transformationen“ und „Theorie der Transformationsgruppen“ von \gesperrt{Sophus Lie}, Göttinger Nachr. Decbr. 1874 und Archiv for Math. Bd. 3 und 4, Christiania 1878 und 1879.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{97}

Um die reducibeln Gruppen von vornherein ausschliessen zu können, müssen wir uns zunächst die Bedingungen vergegenwärtigen, unter denen eine vorgelegte Gruppe von Berührungstransformationen der Ebene reducibel ist. Wir thun das, indem wir die Entwickelungen des \mbox{\hyperlink{lie-tg-II-de-Kap-21}{Kapitels~21}} auf den besonderen Fall der Ebene übertragen und dann noch einige Bemerkungen hinzufügen, welche sich gerade in diesem besonderen Falle darbieten.

Es seien:
\begin{gather*}
B_\varkappa f = \xi_\varkappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\varkappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\varkappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
unabhängige infinitesimale Transformationen einer $r$-gliedrigen Gruppe von Berührungstransformationen der Ebene $x, z$. Diese Gruppe ist nach \mbox{\hyperlink{lie-tg-II-de-S-376}{S.~376}} dann und nur dann reducibel, wenn sich die $\infty^{3}$ Linienelemente der Ebene in $\infty^{2}$ solche Element-$M_1$ anordnen lassen, deren Inbegriff bei der Gruppe invariant bleibt, während die einzelnen Element-$M_1$ des Inbegriffs unter einander vertauscht werden. Analytisch können wir die angegebene Bedingung für die Reducibilität der Gruppe: $B_1 f \cdots B_r f$ folgendermassen aussprechen (vgl. \mbox{\hyperlink{lie-tg-II-de-S-377}{S.~377}}): \textit{Es ist nothwendig und hinreichend, dass zwei unabhängige Functionen: $u$ und $v$ von $x, z, y$ existiren, welche in Involution liegen:}
\hypertarget{lie-tg-II-de-Kap-23-Eq-1}{}
\begin{equation}
[u v] = \frac{\partial u}{\partial y} \left( \frac{\partial v}{\partial x} + y \frac{\partial v}{\partial z} \right) - \frac{\partial v}{\partial y} \left( \frac{\partial u}{\partial x} + v \frac{\partial u}{\partial z} \right) \equiv 0
\tag{1}
\Sic{2-K109}\end{equation}
\Folio{391}{Kapitel 23}{lie-II-later}{\PrintNumber{391}{391}}\textit{und welche ausserdem $2r$ Relationen von der Form:}
\hypertarget{lie-tg-II-de-Kap-23-Eq-2}{}
\begin{gather}
B_\varkappa u = \varphi_\varkappa(u, v), \quad B_\varkappa v = \chi_\varkappa(u, v) \tag{2} \\
\range{\varkappa = 1 \cdots r} \notag
\end{gather}
\textit{befriedigen.} Die Gleichungen: $u = \mathrm{const.}$, $v = \mathrm{const.}$ stellen dann eine bei der Gruppe invariante Schaar von $\infty^{2}$ Element-$M_1$ dar.

Auf Grund von \mbox{\hyperlink{lie-tg-II-de-S-377}{S.~377}} können wir auch sagen:

\textit{Unsere Gruppe: $B_1 f \cdots B_r f$ ist dann und nur dann reducibel, wenn sie eine lineare partielle Differentialgleichung:}
\hypertarget{lie-tg-II-de-Kap-23-Eq-3}{}
\begin{equation}
\alpha(x, z, y) \frac{\partial f}{\partial x} + \gamma(x, z, y) \frac{\partial f}{\partial z} + \beta(x, z, y) \frac{\partial f}{\partial y} = 0
\tag{3}
\end{equation}
\textit{invariant lässt, von welcher irgend zwei unabhängige Lösungen in Involution liegen.}

Es sei \hyperlink{lie-tg-II-de-Kap-23-Eq-3}{(3)} eine lineare partielle Differentialgleichung, welche zwei unabhängige Lösungen $u$ und $v$ besitzt, die in Involution liegen. Dann ist einerseits identisch:
\begin{gather*}
\alpha \frac{\partial u}{\partial x} + \gamma \frac{\partial u}{\partial z} + \beta \frac{\partial u}{\partial y} \equiv 0 \\
\alpha \frac{\partial v}{\partial x} + \gamma \frac{\partial v}{\partial z} + \beta \frac{\partial v}{\partial y} \equiv 0,
\end{gather*}
woraus folgt:
\hypertarget{lie-tg-II-de-Kap-23-Eq-4}{}
\begin{equation}
\frac{\alpha}{\frac{\partial u}{\partial y} \frac{\partial v}{\partial z} - \frac{\partial v}{\partial y} \frac{\partial u}{\partial z}} \equiv \frac{\gamma}{\frac{\partial v}{\partial y} \frac{\partial u}{\partial x} - \frac{\partial u}{\partial y} \frac{\partial v}{\partial x}} \equiv \frac{\beta}{\frac{\partial u}{\partial z} \frac{\partial v}{\partial x} - \frac{\partial v}{\partial z} \frac{\partial u}{\partial x}},
\tag{4}
\end{equation}
andrerseits haben wir wegen der Involutionsbeziehung zwischen $u$ und $v$:
\hypertarget{lie-tg-II-de-Kap-23-Eq-5}{}
\begin{equation}
\frac{\partial u}{\partial y} \frac{\partial v}{\partial x} - \frac{\partial v}{\partial y} \frac{\partial u}{\partial x} + y \left( \frac{\partial u}{\partial y} \frac{\partial v}{\partial z} - \frac{\partial v}{\partial y} \frac{\partial u}{\partial z} \right) \equiv 0.
\tag{5}
\end{equation}
Hieraus ergiebt sich, dass die zwei ersten Nenner in den Gleichungen \hyperlink{lie-tg-II-de-Kap-23-Eq-4}{(4)} entweder beide gleich Null sind oder beide von Null verschieden. Im ersten Falle ist nothwendig: $\alpha = \gamma = 0$, im zweiten ergiebt sich: $\gamma \equiv \alpha y$, in beiden Fällen hat mithin die Differentialgleichung \hyperlink{lie-tg-II-de-Kap-23-Eq-3}{(3)} die Gestalt:
\hypertarget{lie-tg-II-de-Kap-23-Eq-3p}{}
\begin{equation}
\alpha(x, z, y) \cdot \left( \frac{\partial f}{\partial x} + y \frac{\partial f}{\partial z} \right) + \beta(x, z, y) \cdot \frac{\partial f}{\partial y} = 0,
\tag{3$'$}
\end{equation}
wo natürlich $\alpha$ und $\beta$ nicht gleichzeitig verschwinden dürfen.

Umgekehrt ist leicht zu sehen, dass zwei unabhängige Lösungen $u$ und $v$ einer Differentialgleichung von der Form \hyperlink{lie-tg-II-de-Kap-23-Eq-3p}{$(3')$} stets in Involution liegen. Die Identitäten:
\Folio{392}{Kapitel 23}{lie-II-later}{\PrintNumber{392}{392}}
\begin{gather*}
\alpha \left( \frac{\partial u}{\partial x} + y \frac{\partial u}{\partial z} \right) + \beta \frac{\partial u}{\partial y} \equiv 0 \\
\alpha \left( \frac{\partial v}{\partial x} + y \frac{\partial v}{\partial z} \right) + \beta \frac{\partial v}{\partial y} \equiv 0
\end{gather*}
haben nämlich, da $\alpha$ und $\beta$ nicht beide verschwinden, augenscheinlich die Involutionsbeziehung \hyperlink{lie-tg-II-de-Kap-23-Eq-5}{(5)} zwischen $u$ und $v$ zur Folge.

Aus dem Gesagten geht hervor, dass der Satz gilt:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{23}{1} \textit{Eine $r$-gliedrige Gruppe:}
\begin{gather*}
B_\varkappa f = \xi_\varkappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\varkappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\varkappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
\textit{von Berührungstransformationen der Ebene $x, z$ ist dann und nur dann reducibel, wenn sie eine lineare partielle Differentialgleichung von der Form:}
\begin{equation}
\alpha(x, z, y) \cdot \left( \frac{\partial f}{\partial x} + y \frac{\partial f}{\partial z} \right) + \gamma(x, z, y) \cdot \frac{\partial f}{\partial y} = 0
\tag{3$'$}
\Sic{2-K110}\end{equation}
\textit{invariant lässt.}

Eine reducible Gruppe: $B_1 f \cdots B_r f$ von Berührungstransformationen kann insbesondere auch aus lauter (erweiterten) Punkttransformationen der Ebene $x, z$ bestehen. Wie wir anmerken wollen, tritt dieser Fall dann und nur dann ein, wenn die Gruppe eine Differentialgleichung von der Form \hyperlink{lie-tg-II-de-Kap-23-Eq-3p}{$(3')$} invariant lässt, in welcher die Function $\alpha$ verschwindet, eine Differentialgleichung also, deren Lösungen sämmtlich von $y$ frei sind; denn nur unter dieser Voraussetzung lässt die Gruppe diejenige Schaar von $\infty^{2}$ Element-$M_1$ invariant, welche von allen Punkten der Ebene $x, z$ gebildet wird. ---

Dem \mbox{\hyperlink{lie-tg-II-de-Kap-23-Satz-1}{Satze~1}} können wir noch eine andere Fassung geben. Die lineare partielle Differentialgleichung:
\begin{equation}
\alpha(x, z, y) \frac{\partial f}{\partial x} + \gamma(x, z, y) \frac{\partial f}{\partial z} + \beta(x, z, y) \frac{\partial f}{\partial y} = 0
\tag{3}
\end{equation}
und das simultane System:
\hypertarget{lie-tg-II-de-Kap-23-Eq-6}{}
\begin{equation}
\frac{dx}{\alpha} = \frac{dz}{\gamma} = \frac{dy}{\beta}
\tag{6}
\end{equation}
sind nämlich mit einander invariant verknüpft, das heisst, jede Transformation in den Veränderlichen $x, z, y$, welche \hyperlink{lie-tg-II-de-Kap-23-Eq-3}{(3)} invariant lässt, lässt auch \hyperlink{lie-tg-II-de-Kap-23-Eq-6}{(6)} invariant und umgekehrt. Folglich können wir auch sagen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{23}{2} \textit{Soll eine $r$-gliedrige Gruppe:}
\begin{gather*}
B_\varkappa f = \xi_\varkappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\varkappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\varkappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
\Folio{393}{Kapitel 23}{lie-II-later}{\PrintNumber{393}{393}}\textit{von Berührungstransformationen der Ebene $x, z$ reducibel sein, so ist nothwendig und hinreichend, dass sie ein simultanes System von der Form:}
\hypertarget{lie-tg-II-de-Kap-23-Eq-7}{}
\begin{equation}\tag{7}
\frac{dx}{\alpha(x, z, y)} = \frac{dz}{y \mathbin{.} \alpha(x, z, y)} = \frac{dy}{\beta(x, z, y)}
\end{equation}
\textit{invariant lässt.}

Endlich wollen wir noch den Satz beweisen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{23}{3} \textit{Eine irreducible Gruppe:}
\begin{gather*}
B_\varkappa f = \xi_\varkappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\varkappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\varkappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
\textit{von Berührungstransformationen der Ebene $x, z$ lässt ausser der Gleichung: $dz - ydx = 0$ keine andere Pfaffsche Gleichung:}
\[
\lambda(x, z, y) \mathbin{.} dx + \nu(x, z, y) \mathbin{.} dz + \mu(x, z, y) \mathbin{.} dy = 0
\]
\textit{invariant.}

Liesse die Gruppe nämlich die beiden von einander verschiedenen Pfaffschen Gleichungen:
\[
dz - ydx = 0, \qquad \lambda dx + \nu dz + \mu dy = 0
\]
invariant, so liesse sie auch das von denselben bestimmte simultane System:
\[
\frac{dx}{\mu} = \frac{dz}{y \mathbin{.} \mu} = \frac{dy}{-\lambda - y \mathbin{.} \nu}
\]
invariant und wäre daher nach \mbox{\hyperlink{lie-tg-II-de-Kap-23-Satz-2}{Satz~2}} nicht irreducibel, was mit der Voraussetzung des zu beweisenden Satzes in Widerspruch stände.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{98}

Die Grössen $x, z, y$ haben wir bis jetzt immer als Coordinaten der Linienelemente in der Ebene $x, z$ aufgefasst, wir können sie aber auch als Punktcoordinaten in einem dreifach ausgedehnten Raume deuten. Das wollen wir jetzt thun und uns zunächst den Zusammenhang zwischen diesen beiden verschiedenen Auffassungen klar machen.

Jedem Linienelemente der Ebene $x, z$ entspricht für die neue Auffassung im Raume $x, z, y$ ein Punkt. Jeder Element-$M_1$ der Ebene $x, z$ entspricht im Raume $x, z, y$ eine die Pfaffsche Gleichung: $dz - ydx = 0$ befriedigende Curve, mag nun die betreffende Element-$M_1$ aus allen Elementen einer Curve oder aus allen Elementen eines Punktes der Ebene $x, z$ bestehen. Umgekehrt entspricht jeder Curve des Raumes $x, z, y$, welche: $dz - ydx = 0$ befriedigt, eine Element-$M_1$ der Ebene $x, z$. Bezeichnen wir daher jede Curve des Raumes $x, z, y$, welche die Pfaffsche Gleichung: $dz - ydx = 0$ erfüllt,
\Folio{394}{Kapitel 23}{lie-II-later}{\PrintNumber{394}{394}}als eine Integralcurve dieser Gleichung, so können wir sagen: \textit{Die Element-$M_1$ der Ebene $x, z$ bilden sich im Raume $x, z, y$ als die Integralcurven der Pfaffschen Gleichung: $dz - ydx = 0$ ab und umgekehrt} (vgl. \mbox{\hyperlink{lie-tg-II-de-S-14}{S.~14}}).

Die Gleichung: $dz - ydx = 0$ ihrerseits hat für den Raum $x, z, y$ eine sehr einfache geometrische Bedeutung. Sie ordnet nämlich jedem der $\infty^{3}$ Punkte $x, z, y$ dieses Raumes $\infty^{1}$ Fortschreitungsrichtungen $dx : dy : dz$ zu, welche ein ebenes Büschel bilden. Der Inbegriff der so definirten $\infty^{3}$ Büschel von Richtungen ist augenscheinlich das vollständige geometrische Bild der Pfaffschen Gleichung: $dz - ydx = 0$.

Eine Curve des Raumes $x, z, y$ befriedigt daher die Pfaffsche Gleichung: $dz - ydx = 0$ oder, was auf dasselbe hinauskommt, sie ist eine Integralcurve dieser Gleichung, wenn in jedem Punkte der Curve die Richtung, welche von der zugehörigen Tangente der Curve bestimmt wird, in das dem Punkte zugeordnete Büschel von Richtungen hineinfällt.

Andrerseits stellt eine Berührungstransformation der Ebene $x, z$ im Raume $x, z, y$ eine Punkttransformation dar, welche den Inbegriff der besprochenen Büschel von Richtungen invariant lässt, und umgekehrt entspricht jeder Punkttransformation des Raumes $x, z, y$, welche den Inbegriff dieser Büschel invariant lässt, eine Berührungstransformation der Ebene $x, z$. Jede derartige Punkttransformation des Raumes $x, z, y$ führt die Integralcurven der Pfaffschen Gleichung: $dz - ydx = 0$ wieder in Integralcurven über, und umgekehrt ist jede Punkttransformation des Raumes $x, z, y$, welche die Integralcurven von: $dz - ydx = 0$ wieder in Integralcurven verwandelt, das Bild einer Berührungstransformation der Ebene $x, z$ (vgl. \mbox{\hyperlink{lie-tg-II-de-S-15}{S.~15}} f.).

Eine reducible Gruppe von Berührungstransformationen der Ebene $x, z$ erscheint im Raume $x, z, y$ als eine imprimitive Gruppe von Punkttransformationen; sie lässt ja eine lineare partielle Differentialgleichung von der besonderen Form:
\[
\alpha \frac{\partial f}{\partial x} + \alpha y \frac{\partial f}{\partial z} + \beta \frac{\partial f}{\partial y} = 0
\]
oder, was auf dasselbe hinauskommt, ein simultanes System von der Form:
\begin{equation}\tag{7}
\frac{dx}{\alpha(x, z, y)} = \frac{dz}{y \mathbin{.} \alpha(x, z, y)} = \frac{dy}{\beta(x, z, y)}
\end{equation}
invariant.

Unser Problem, alle irreducibeln Gruppen von Berührungstransformationen der Ebene $x, z$ zu bestimmen, lässt sich mithin auch so aussprechen: \textit{es sind alle Gruppen von Punkttransformationen des Raumes}
\Folio{395}{Kapitel 23}{lie-II-later}{\PrintNumber{395}{395}}\textit{$x, z, y$ aufzustellen, welche die Pfaffsche Gleichung: $dz - ydx = 0$, nicht aber ein simultanes System von der besonderen Form \hyperlink{lie-tg-II-de-Kap-23-Eq-7}{(7)} invariant lassen.} Die zweite dieser beiden Bedingungen liesse sich auch so ausdrücken: \textit{Es soll keine Schaar von $\infty^{2}$ Integralcurven der Gleichung: $dz - ydx = 0$ bei der Gruppe invariant bleiben.}

Da nach \mbox{\hyperlink{lie-tg-II-de-Kap-23-Satz-3}{Satz~3}}, \mbox{\hyperlink{lie-tg-II-de-S-393}{S.~393}} eine irreducible Gruppe: $B_1 f \cdots B_r f$ von Berührungstransformationen der Ebene $x, z$ nur die eine Pfaffsche Gleichung: $dz - ydx = 0$ invariant lässt, kann man leicht erkennen, dass jede solche Gruppe als Gruppe von Punkttransformationen des Raumes $x, z, y$ \textit{transitiv} ist. Denn wäre sie das nicht, so gäbe es unter allen Umständen im Raume $x, z, y$ eine Schaar von $\infty^{1}$ bei der Gruppe invarianten Flächen: $\psi(x,\allowbreak{} z,\allowbreak{} y) = \mathrm{const.}$, daraus aber würde folgen, dass bei der Gruppe die Pfaffsche Gleichung: $d\psi = 0$ invariant bliebe, welche offenbar von: $dz - ydx = 0$ verschieden ist, und das ist eben nach \mbox{\hyperlink{lie-tg-II-de-Kap-23-Satz-3}{Satz~3}} ausgeschlossen. Also:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{23}{4} \textit{Jede irreducible Gruppe:}
\begin{gather*}
B_\varkappa f = \xi_\varkappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\varkappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\varkappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
\textit{von Berührungstransformationen der Ebene $x, z$ ist, als Gruppe von Punkttransformationen des Raumes $x, z, y$ aufgefasst, \gesperrt{transitiv}.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{99}

Es seien wiederum:
\begin{gather*}
B_\varkappa f = \xi_\varkappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\varkappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\varkappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
unabhängige infinitesimale Transformationen einer $r$-gliedrigen Gruppe von Berührungstransformationen der Ebene $x, z$.

Da es uns nur um die irreducibeln Gruppen zu thun ist und da nach dem eben bewiesenen Satze jede irreducible Gruppe von Berührungstransformationen der Ebene $x, z$ als Gruppe des Raumes $x, z, y$ transitiv sein muss, so wollen wir noch die besondere Voraussetzung machen, \textit{dass die Gruppe: $B_1 f \cdots B_r f$ als Gruppe des Raumes $x, z, y$ transitiv ist.} Es wird dann zu untersuchen sein, unter welchen Bedingungen diese Gruppe $B_1 f \cdots B_r f$ zu gleicher Zeit irreducibel ist.

Wir betrachten für einen Augenblick $x, z, y$ als Functionen einer Hülfsveränderlichen $t$, welche bei unsrer Gruppe nicht transformirt wird, und erweitern die Gruppe durch Mitnahme der Differentialquotienten:
\Folio{396}{Kapitel 23}{lie-II-later}{\PrintNumber{396}{396}}\[
\frac{dx}{dt} = x', \quad \frac{dz}{dt} = z', \quad \frac{dy}{dt} = y'.
\]

Auf diese Weise erhalten wir (vgl. Abschnitt I, S. 524 f.) in den Veränderlichen $x, y, z, x', y', z'$ eine neue $r$-gliedrige Gruppe mit den $r$ unabhängigen infinitesimalen Transformationen:
\begin{gather*}
B_\varkappa' f = B_\varkappa f + \xi_\varkappa' \frac{\partial f}{\partial x'} + \zeta_\varkappa' \frac{\partial f}{\partial z'} + \eta_\varkappa' \frac{\partial f}{\partial y'} \\
\range{\varkappa = 1 \cdots r},
\end{gather*}
wo zur Abkürzung $\xi_\varkappa'$ für
\[
x' \frac{\partial \xi_\varkappa}{\partial x'} + z' \frac{\partial \xi_\varkappa}{\partial z'} + y' \frac{\partial \xi_\varkappa}{\partial y'}
\Sic{2-K111}\]
geschrieben ist, während $\zeta_\varkappa',\allowbreak{} \eta_\varkappa'$ entsprechende Bedeutungen haben.

Man kann $x', z', y'$ als homogene Coordinaten der durch den Punkt $x, z, y$ gehenden Richtungen auffassen und demnach die sechs Grössen $x, z, y, x', z', y'$ als Bestimmungsstücke der Linienelemente des Raumes $x, z, y$ (a. a. O. S.~525). Für diese Auffassung giebt die Gruppe: $B_1' f \cdots B_r' f$ an, in welcher Weise die Linienelemente des Raumes $x, z, y$ von der Gruppe: $B_1 f \cdots B_r f$ transformirt werden.

Ob man übrigens die Grössen: $x, z, y, x', z', y'$ oder die Grössen: $x, z, y, dx, dz, dy$ als Coordinaten der Linienelemente des Raumes $x, z, y$ betrachtet, das ist ganz gleichgültig; die Gruppe: $B_1' f \cdots B_r' f$ transformirt ja augenscheinlich $x, z, y, x', z', y'$ genau so, wie die Gruppe: $B_1 f \cdots B_r f$ die Grössen $x, z, y, dx, dz, dy$. Da nun $B_1 f \cdots B_r f$ als Gruppe von Berührungstransformationen der Ebene $x, z$ die Pfaffsche Gleichung: $dz - ydx = 0$ invariant lässt, so leuchtet ein, dass bei der erweiterten Gruppe: $B_1' f \cdots B_r' f$ die Gleichung:
\[
z' - y \mathbin{.} x' = 0
\]
invariant bleibt.

Jetzt denken wir uns in den $B_\varkappa f$ die $\xi_\varkappa,\allowbreak{} \zeta_\varkappa,\allowbreak{} \eta_\varkappa$ nach Potenzen von $x - x_0,\allowbreak{} z - z_0,\allowbreak{} y - y_0$ entwickelt, unter $x_0, z_0, y_0$ einen \textit{Punkt von allgemeiner Lage} verstanden, also einen, für welchen sich die $\xi_\varkappa,\allowbreak{} \zeta_\varkappa,\allowbreak{} \eta_\varkappa$ regulär verhalten (Abschnitt I, S. 118) und welcher ausserdem weder selbst bei der Gruppe: $B_1 f \cdots B_r f$ invariant bleibt, noch auf einer invarianten Curve oder invarianten Fläche des Raumes $x, z, y$ liegt. Derartige Punkte $x_0, z_0, y_0$ giebt es sicher, da $B_1 f \cdots B_r f$ nach Voraussetzung als Gruppe des Raumes $x, z, y$ transitiv ist.

Unter den infinitesimalen Transformationen: $e_1 B_1 f + \cdots + e_r B_r f$ betrachten wir insbesondere die, welche den Punkt $x_0, z_0, y_0$ invariant lassen, oder mit andern Worten die, in deren Reihenentwickelungen nach $x - x_0,\allowbreak{} z - z_0,\allowbreak{} y - y_0$ nur Glieder von erster und höherer Ordnung
\Folio{397}{Kapitel 23}{lie-II-later}{\PrintNumber{397}{397}}auftreten. Solcher Transformationen enthält die Gruppe: $B_1 f \cdots B_r f$ wegen ihrer Transitivität gerade $r - 3$ unabhängige (s. Abschnitt I, S. 217), etwa die nachstehenden:
\begin{gather*}
\mathsf{B}_j f = \mathfrak{x}_j \frac{\partial f}{\partial x} + \mathfrak{z}_j \frac{\partial f}{\partial z} + \mathfrak{y}_j \frac{\partial f}{\partial y} \\
\range{j = 1 \cdots r - 3},
\end{gather*}
wo zum Beispiel $\mathfrak{x}_j$ bei Weglassung der Glieder zweiter und höherer Ordnung die Form hat:
\[
\mathfrak{x}_j = a_{j1}(x - x_0) + a_{j2}(z - z_0) + a_{j3}(y - y_0) + \cdots,
\]
während $\mathfrak{z}_j$ und $\mathfrak{y}_j$ ähnlich gebildet sind. Natürlich erzeugen $\mathsf{B}_1 f \allowbreak{}\cdots \mathsf{B}_{r-3} f$ eine $(r - 3)$-gliedrige Untergruppe der Gruppe $B_1 f \cdots B_r f$.

Indem wir die $\mathsf{B}_j f$ ebenso erweitern wie vorhin die $B_\varkappa f$, erhalten wir $r - 3$ unabhängige infinitesimale Transformationen von der Gestalt:
\begin{gather*}
\mathsf{B}_j' f = \mathsf{B}_j f + \mathfrak{x}_j' \frac{\partial f}{\partial x'} + \mathfrak{z}_j' \frac{\partial f}{\partial z'} + \mathfrak{y}_j' \frac{\partial f}{\partial y'} \\
\range{j = 1 \cdots r - 3},
\end{gather*}
wo zum Beispiel das $\mathfrak{x}_j'$ folgendermassen lautet:
\[
\mathfrak{x}_j' = (a_{j1} + \cdots) x' + (a_{j2} + \cdots) z' + (a_{j3} + \cdots) y'.
\]
Diese Transformationen: $\mathsf{B}_1' f \allowbreak{}\cdots \mathsf{B}_{r-3}' f$ gehören selbstverständlich der Gruppe: $B_1' f \cdots B_r' f$ an und erzeugen eine $(r - 3)$-gliedrige Untergruppe derselben, eine Untergruppe, welche den Punkt $x_0, z_0, y_0$ invariant lässt, aber die Richtungen $dx : dz : dy$ oder $x' : z' : y'$ durch diesen Punkt unter einander vertauscht. Um zu erfahren, in welcher Weise die betreffenden Richtungen unter einander vertauscht werden, brauchen wir nur (Abschn. I, S. 600) in den $\mathsf{B}_j' f$ an Stelle von $x, y, z$ bezüglich $x_0, y_0, z_0$ einzusetzen; dann bekommen wir $r - 3$ infinitesimale Transformationen:
\begin{gather*}
\mathfrak{B}_j f = (a_{j1} x' + a_{j2} z' + a_{j3} y') \frac{\partial f}{\partial x'} + (c_{j1} x' + c_{j2} z' + c_{j3} y') \frac{\partial f}{\partial z'} + \\
+ (b_{j1} x' + b_{j2} z' + b_{j3} y') \frac{\partial f}{\partial y'} \\
\range{j = 1 \cdots r - 3},
\end{gather*}
welche die Richtungen durch $x_0, z_0, y_0$ genau so transformiren wie $\mathsf{B}_1' f \allowbreak{}\cdots \mathsf{B}_{r-3}' f$ und welche ihrerseits eine Gruppe erzeugen, allerdings im Allgemeinen keine $(r - 3)$-gliedrige, da sie nicht von einander unabhängig zu sein brauchen.

Wir erinnern daran (s. Abschn. I, § 149, S. 599 ff.), dass $\mathfrak{B}_1 f \allowbreak{}\cdots \mathfrak{B}_{r-3} f$ durch die Glieder erster Ordnung in den Reihenentwickelungen der infinitesimalen Transformationen der Gruppe: $\mathsf{B}_1 f \allowbreak{}\cdots \mathsf{B}_{r-3} f$ bestimmt sind. Man erkennt übrigens auch unmittelbar, dass dem so ist, denn man erhält augenscheinlich die infinitesimalen Transformationen: $\mathfrak{B}_1 f \cdot\cdot$
\Folio{398}{Kapitel 23}{lie-II-later}{\PrintNumber{398}{398}}$\mathfrak{B}_{r-3}f$, wenn man in $\mathsf{B}_1 f \allowbreak{}\cdots \mathsf{B}_{r-3}f$ alle Glieder zweiter und höherer Ordnung weglässt und ausserdem für:
\[
x - x_0, \quad z - z_0, \quad y - y_0, \quad \frac{\partial f}{\partial x}, \quad \frac{\partial f}{\partial z}, \quad \frac{\partial f}{\partial y}
\]
bezüglich schreibt:
\[
x', \quad z', \quad y', \quad \frac{\partial f}{\partial x'}, \quad \frac{\partial f}{\partial z'}, \quad \frac{\partial f}{\partial y'}.
\]
Zugleich erkennt man, dass umgekehrt die Glieder erster Ordnung in der Reihenentwickelung der allgemeinen infinitesimalen Transformation der Gruppe $\mathsf{B}_1 f \allowbreak{}\cdots \mathsf{B}_{r-3}f$ durch die infinitesimalen Transformationen: $\mathfrak{B}_1 f \allowbreak{}\cdots \mathfrak{B}_{r-3}f$ bestimmt sind.

Der Kürze wegen wollen wir für die Gruppe: $\mathfrak{B}_1 f \allowbreak{}\cdots \mathfrak{B}_{r-3}f$ die Benennung $\mathfrak{G}$ einführen.

Nach Seite 394 ordnet die Pfaffsche Gleichung: $dz - ydx = 0$ jedem Punkte des Raumes $x, z, y$ ein ebenes Büschel von $\infty^1$ hindurchgehenden Richtungen: $dx : dz : dy$ oder: $x' : z' : y'$ zu und der Inbegriff aller dieser Büschel bleibt invariant bei jeder Punkttransformation des Raumes $x, z, y$, welche eine Berührungstransformation der Ebene $x, z$ ist. Hieraus folgt, dass jede Berührungstransformation der Ebene $x, z$, welche den Punkt $x_0, z_0, y_0$ des Raumes $x, z, y$ invariant lässt, auch das diesem Punkte zugeordnete Büschel von $\infty^1$ Richtungen: $x' : y' : z'$ festhält. Mithin bleibt dieses Büschel bei der Gruppe: $\mathsf{B}_1' f \allowbreak{}\cdots \mathsf{B}_{r-3}' f$ und ebenso bei der Gruppe $\mathfrak{G}$ invariant; die $\infty^1$ Richtungen des Büschels dagegen werden von beiden Gruppen transformirt.

Das dem Punkte $x_0, z_0, y_0$ zugeordnete Büschel von Richtungen wird durch die Gleichung: $z' - y_0 \mathbin{.} x' = 0$ dargestellt, wir können daher $x'$ und $y'$ als homogene Coordinaten der Richtungen dieses Büschels benutzen. Da nun das Büschel bei der Gruppe $\mathfrak{G}$ invariant bleibt, so lässt sich sofort angeben, in welcher Weise seine $\infty^1$ Richtungen von dieser Gruppe transformirt werden. Wir brauchen nämlich blos (s. Abschnitt I, S. 233 f.) aus den infinitesimalen Transformationen $\mathfrak{B}_1 f \allowbreak{}\cdots \mathfrak{B}_{r-3}f$ von $\mathfrak{G}$ die Glieder mit $\frac{\partial f}{\partial z'}$ wegzulassen und in den übrigen Gliedern die Substitution: $z' = y_0 \mathbin{.} x'$ zu machen, dann bekommen wir in $x', y'$ $r - 3$ verkürzte infinitesimale Transformationen:
\begin{gather*}
\overline{\mathfrak{B}}_j f = ((a_{j1} + y_0 a_{j2}) x' + a_{j3} y') \frac{\partial f}{\partial x'} + ((b_{j1} + y_0 b_{j2}) x' + b_{j3} y') \frac{\partial f}{\partial y'} \\
\range{j = 1 \cdots r - 3},
\end{gather*}
welche ihrerseits eine Gruppe erzeugen und welche die Richtungen des besprochenen Büschels genau so transformiren wie $\mathfrak{B}_1 f \allowbreak{}\cdots \mathfrak{B}_{r-3}f$ und also auch wie: $\mathsf{B}_1' f \allowbreak{}\cdots \mathsf{B}_{r-3}' f$.

\Folio{399}{Kapitel 23}{lie-II-later}{\PrintNumber{399}{399}}
Die Gruppe: $\overline{\mathfrak{B}}_1 f \allowbreak{}\cdots \overline{\mathfrak{B}}_{r-3}f$, welche wir kurz mit $\overline{\mathfrak{G}}$ bezeichnen wollen, ist eine Untergruppe der allgemeinen linearen homogenen Gruppe einer zweifach ausgedehnten Mannigfaltigkeit und hat daher höchstens vier Parameter. Ist sie viergliedrig, so transformirt sie nach Abschnitt I, S. 557 f. die $\infty^1$ Richtungen $x' : y'$ unsres Büschels durch die allgemeine projective Gruppe der einfach ausgedehnten Mannigfaltigkeit und lässt daher keine Richtung $x' : y'$ stehen.

Ist die Gruppe $\overline{\mathfrak{G}}$ dreigliedrig, so sind zwei Fälle zu unterscheiden. Entweder nämlich enthält sie die infinitesimale Transformation:
\[
x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'},
\]
welche alle $\infty^1$ Richtungen $x' : y'$ in Ruhe lässt, oder sie enthält diese Transformation nicht.

Im zweiten der beiden Fälle giebt es in $\overline{\mathfrak{G}}$ offenbar drei unabhängige infinitesimale Transformationen von der Gestalt:
\begin{align*}
x' \frac{\partial f}{\partial y'} &+ \lambda \left( x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} \right) \\
x' \frac{\partial f}{\partial x'} - y' \frac{\partial f}{\partial y'} &+ \mu \left( x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} \right) \\
y' \frac{\partial f}{\partial x'} &+ \nu \left( x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} \right);
\end{align*}
hier aber sind die Constanten $\lambda, \mu, \nu$ alle drei gleich Null, wie man sich durch paarweise Combination der drei infinitesimalen Transformationen sofort überzeugt, folglich ist $\overline{\mathfrak{G}}$ in diesem Falle nichts anderes als die specielle lineare homogene Gruppe der zweifach ausgedehnten Mannigfaltigkeit und transformirt die $\infty^1$ Richtungen $x' : y'$ durch die allgemeine projective Gruppe der einfach ausgedehnten Mannigfaltigkeit. Eine bei $\overline{\mathfrak{G}}$ invariante Richtung $x' : y'$ giebt es demnach nicht.

Im ersten der beiden Fälle enthält $\overline{\mathfrak{G}}$ drei unabhängige infinitesimale Transformationen von der Form:
\begin{align*}
Y f &= x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} \\
Y_1 f &= \alpha_1 y' \frac{\partial f}{\partial x'} + \beta_1 \left( x' \frac{\partial f}{\partial x'} - y' \frac{\partial f}{\partial y'} \right) + \gamma_1 x' \frac{\partial f}{\partial y'} \\
Y_2 f &= \alpha_2 y' \frac{\partial f}{\partial x'} + \beta_2 \left( x' \frac{\partial f}{\partial x'} - y' \frac{\partial f}{\partial y'} \right) + \gamma_2 x' \frac{\partial f}{\partial y'},
\end{align*}
wo $Y_1 f$ und $Y_2 f$ der speciellen linearen homogenen Gruppe angehören und für sich offenbar eine zweigliedrige Gruppe erzeugen. Daher können
\Folio{400}{Kapitel 23}{lie-II-later}{\PrintNumber{400}{400}}wir uns nach Abschnitt I, S. 592 die infinitesimalen Transformationen: $Y_1 f$ und $Y_2 f$ von vornherein so gewählt denken, dass eine Relation von der Form:
\[
Y_1(Y_2(f)) - Y_2(Y_1(f)) = c \mathbin{.} Y_1(f)
\]
besteht. Weil nun $Y f$ die Richtungen: $x' : y'$ alle stehen lässt, so transformirt $\overline{\mathfrak{G}}$ diese Richtungen blos zweigliedrig und zwar genau so, wie die zweigliedrige Gruppe: $Y_1 f, Y_2 f$; auf diese letztere aber können wir den Satz~4 auf S. 589 des Abschnitts I anwenden, nach welchem sie jedenfalls eine Richtung: $x' : y'$ in Ruhe lässt, und wir erkennen so, dass es in dem vorliegenden Falle auch sicher eine bei der Gruppe $\overline{\mathfrak{G}}$ invariante Richtung giebt.

Enthält endlich die Gruppe $\overline{\mathfrak{G}}$ blos zwei oder noch weniger unabhängige infinitesimale Transformationen, so überzeugt man sich in ganz ähnlicher Weise, dass sie dann immer mindestens eine Richtung $x' : y'$ festhält.

Damit ist bewiesen, dass es nur zwei Fälle giebt, in denen die Gruppe $\overline{\mathfrak{G}}$ keine Richtung des zum Punkte $x_0, z_0, y_0$ gehörigen Büschels stehen lässt: in dem einen Falle ist $\overline{\mathfrak{G}}$ die allgemeine, in dem andern ist es die specielle lineare homogene Gruppe der zweifach ausgedehnten Mannigfaltigkeit.

Wir werden jetzt zeigen, dass das Vorhandensein oder Nichtvorhandensein einer bei $\overline{\mathfrak{G}}$ invarianten Richtung darüber entscheidet, ob die Gruppe: $B_1 f \cdots B_r f$ von Berührungstransformationen der Ebene $x, z$ reducibel ist oder nicht.

Es sei: $x_0' : y_0'$ eine Richtung des Büschels: $z' - y_0 x' = 0$, welche bei $\overline{\mathfrak{G}}$ und also auch bei $\mathfrak{G}$ in Ruhe bleibt. Mit dem Punkte $x_0, z_0, y_0$ zusammen bildet dann diese Richtung ein Linienelement des Raumes $x, z, y$, welches bei der $(r - 3)$-gliedrigen Gruppe: $\mathsf{B}_1' f \allowbreak{}\cdots \mathsf{B}_{r-3}' f$ seine Lage behält, denn diese Gruppe lässt den Punkt $x_0, z_0, y_0$ stehen und transformirt die hindurchgehenden Richtungen genau so, wie die Gruppe $\mathfrak{G}$. Nun aber enthält die $r$-gliedrige Gruppe: $B_1' f \cdots B_r' f$ augenscheinlich keine von: $\mathsf{B}_1' f \allowbreak{}\cdots \mathsf{B}_{r-3}' f$ unabhängige infinitesimale Transformation, welche den Punkt $x_0, z_0, y_0$, und also auch keine derartige Transformation, welche das besprochene Linienelement invariant lässt, folglich nimmt dieses Linienelement nach Abschnitt I, Theorem 85, S. 483 bei allen $\infty^r$ Transformationen der Gruppe: $B_1' f \cdots B_r' f$ im Raume $x, z, y$ gerade $\infty^3$ verschiedene Lagen an, deren Inbegriff sich dieser Gruppe gegenüber invariant verhält. Da ausserdem die Gruppe $B_1' f \cdots B_r' f$ die Punkte des Raumes $x, z, y$ transitiv transformirt und $x_0, z_0, y_0$ ein Punkt von allgemeiner Lage
\Folio{401}{Kapitel 23}{lie-II-later}{\PrintNumber{401}{401}}ist, so leuchtet ein, dass von den so erhaltenen $\infty^3$ Linienelementen zu jedem der $\infty^3$ Punkte des Raumes $x, z, y$ eines gehört. Endlich ist auch noch daran zu erinnern, dass die Gruppe: $B_1' f \cdots B_r' f$ die Gleichung: $z' - yx' = 0$ invariant lässt und dass in Folge dessen jedes der bewussten $\infty^3$ Linienelemente ebenso wie das durch den Punkt $x_0, z_0, y_0$ gehende die Gleichung: $z' - yx' = 0$ erfüllt. Unsere bei der Gruppe: $B_1' f \cdots B_r' f$ invariante Schaar von $\infty^3$ Linienelementen kann demnach durch zwei Gleichungen von der Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-8}{}
\begin{equation}\tag{8}
\frac{x'}{\alpha(x, z, y)} = \frac{z'}{y \mathbin{.} \alpha(x, z, y)} = \frac{y'}{\beta(x, z, y)}
\end{equation}
dargestellt werden.

Damit ist bewiesen: Wenn die oben definirte Gruppe $\overline{\mathfrak{G}}$ eine Richtung $x' : y'$ invariant lässt, so giebt es eine Schaar von $\infty^3$ Linienelementen $x,\allowbreak{} z,\allowbreak{} y,\allowbreak{} x' : z' : y'$ des Raumes, welche durch Gleichungen von der Form \hyperlink{lie-tg-II-de-Kap-23-Eq-8}{(8)} dargestellt wird und welche bei der Gruppe: $B_1' f \cdots B_r' f$ invariant bleibt. Hieraus aber folgt sogleich, dass die Gruppe: $B_1 f \cdots B_r f$ von Berührungstransformationen der Ebene $x, z$ ein simultanes System von der Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-9}{}
\begin{equation}\tag{9}
\frac{dx}{\alpha(x, z, y)} = \frac{dz}{y \mathbin{.} \alpha(x, z, y)} = \frac{dy}{\beta(x, z, y)}
\end{equation}
invariant lässt, mit andern Worten, dass sie reducibel ist (s. \mbox{\hyperlink{lie-tg-II-de-Kap-23-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-392}{S.~392}}).

Ist umgekehrt die Gruppe: $B_1 f \cdots B_r f$ eine reducible Gruppe von Berührungstransformationen der Ebene $x, z$, so lässt sie nach \mbox{\hyperlink{lie-tg-II-de-Kap-23-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-II-de-S-392}{S.~392}} ein simultanes System von der Form \hyperlink{lie-tg-II-de-Kap-23-Eq-9}{(9)} invariant. Folglich stellen die Gleichungen \hyperlink{lie-tg-II-de-Kap-23-Eq-8}{(8)} eine Schaar von $\infty^3$ Linienelementen dar, welche bei der zugehörigen erweiterten Gruppe: $B_1' f \cdots B_r' f$ invariant bleibt. Ist nun $x_0, z_0, y_0$ wieder ein Punkt von allgemeiner Lage, so definiren die Gleichungen:
\[
x = x_0, \quad z = z_0, \quad y = y_0, \quad \frac{x'}{\alpha(x_0, z_0, y_0)} = \frac{z'}{y_0 \mathbin{.} \alpha(x_0, z_0, y_0)} = \frac{y'}{\beta(x_0, z_0, y_0)}
\]
augenscheinlich ein durch den Punkt $x_0, z_0, y_0$ gehendes Linienelement, welches bei der Gruppe $\mathsf{B}_1' f \allowbreak{}\cdots \mathsf{B}_{r-3}' f$ invariant bleibt; zugleich ist klar, dass dieses Linienelement, welches offenbar dem Büschel $z' - y_0 x' = 0$ angehört, auch bei der Gruppe $\mathfrak{G}$ und ebenso bei der Gruppe $\overline{\mathfrak{G}}$ seine Lage behält.

Aus alledem geht hervor, dass unsre $r$-gliedrige Gruppe: $B_1 f \cdots B_r f$ von Berührungstransformationen der Ebene $x, z$ dann und nur dann irreducibel ist, wenn die zugehörige auf \mbox{\hyperlink{lie-tg-II-de-S-398}{S.~398}} f. definirte Gruppe $\overline{\mathfrak{G}}$ keine Richtung $x' : y'$ invariant lässt.

\Folio{402}{Kapitel 23}{lie-II-later}{\PrintNumber{402}{402}}
Erinnern wir uns endlich des auf \mbox{\hyperlink{lie-tg-II-de-S-400}{S.~400}} Gesagten, so können wir das gefundene Ergebniss auch folgendermassen ausdrücken:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{23}{5} \textit{Ist eine $r$-gliedrige Gruppe:}
\begin{gather*}
B_\varkappa f = \xi_\varkappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\varkappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\varkappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\varkappa = 1 \cdots r}
\end{gather*}
\textit{von Berührungstransformationen der Ebene $x, z$ als Gruppe des Raumes $x, z, y$ transitiv und soll sie zu gleicher Zeit irreducibel sein, so ist nothwendig und hinreichend, dass die zugehörige Gruppe $\overline{\mathfrak{G}}$ entweder die allgemeine oder die specielle lineare homogene Gruppe in $x', y'$ ist, dass also $\overline{\mathfrak{G}}$ eine der beiden Formen:}
\[
x' \frac{\partial f}{\partial y'}, \quad x' \frac{\partial f}{\partial x'} - y' \frac{\partial f}{\partial y'}, \quad y' \frac{\partial f}{\partial x'}, \quad x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'}
\]
\textit{und:}
\[
x' \frac{\partial f}{\partial y'}, \quad x' \frac{\partial f}{\partial x'} - y' \frac{\partial f}{\partial y'}, \quad y' \frac{\partial f}{\partial x'}
\]
\textit{besitzt.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{100}

Wir beschränken uns jetzt vorerst auf die Betrachtung einer einzelnen infinitesimalen Berührungstransformation:
\[
B f = \xi(x, z, y) \frac{\partial f}{\partial x} + \zeta(x, z, y) \frac{\partial f}{\partial z} + \eta(x, z, y) \frac{\partial f}{\partial y}
\]
der Ebene $x, z$. Unter $x_0, z_0, y_0$ verstehen wir ein beliebiges Werthsystem, in dessen Umgebung sich $\xi, \zeta, \eta$ regulär verhalten; überhaupt werden ja nur solche Werthsysteme betrachtet.

Wir versuchen zunächst durch eine Berührungstransformation der Ebene $x, z$ solche neue Veränderliche $\bar{x},\allowbreak{} \bar{z},\allowbreak{} \bar{y}$ einzuführen, dass das Werthsystem: $x = x_0$, $z = z_0$, $y = y_0$ in: $\bar{x} = 0$, $\bar{z} = 0$, $\bar{y} = 0$ übergeht. Zu dem Ende setzen wir:
\[
x = \alpha \bar{x} + \beta \bar{z} + \mu, \quad z = \gamma \bar{x} + \delta \bar{z} + \nu,
\]
wo $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \delta,\allowbreak{} \mu,\allowbreak{} \nu$ Constanten bezeichnen und wo natürlich: $\alpha\delta - \beta\gamma$ nicht verschwinden darf. Wir müssen dann vor allen Dingen noch $y$ derart als Function von $\bar{x},\allowbreak{} \bar{z},\allowbreak{} \bar{y}$ bestimmen, dass eine Gleichung von der Form:
\[
dz - ydx = \varrho(d\bar{z} - \bar{y} d\bar{x})
\]
besteht. Dabei ergiebt sich:
\[
(\gamma - \alpha y) d\bar{x} + (\delta - \beta y) d\bar{z} = \varrho(d\bar{z} - \bar{y} d\bar{x}),
\]
also wird:
\[
\varrho = \delta - \beta y, \quad -\varrho \bar{y} = \gamma - \alpha y
\]
und mithin:
\Folio{403}{Kapitel 23}{lie-II-later}{\PrintNumber{403}{403}}\[
y = \frac{\gamma + \delta\bar{y}}{\alpha + \beta\bar{y}},
\]
so dass die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-23-Eq-10}{}
\begin{equation}
\tag{10}
\left\{
\begin{gathered}
x = \alpha\bar{x} + \beta\bar{z} + \mu, \qquad z = \gamma\bar{x} + \delta z + \nu \\
y = \frac{\gamma + \delta\bar{y}}{\alpha + \beta\bar{y}}
\end{gathered}
\right.
\Sic{2-K112}\end{equation}
eine Berührungstransformation und zwar eine erweiterte Punkttransformation der Ebene $x, z$ darstellen. Die sechs Constanten $\alpha, \beta \cdots$ lassen sich nun leicht so bestimmen, dass $x, z, y$ für $\bar{x} = \bar{z} = \bar{y} = 0$ bezüglich die Werthe $x_0, z_0, y_0$ annehmen, wir brauchen nämlich blos $\mu = x_0$, $\nu = z_0$, $\alpha y_0 = \gamma$ zu machen, was sich immer erreichen lässt, ohne dass $\alpha\delta - \beta\gamma$ gleich Null wird.

Sind $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \delta,\allowbreak{} \mu,\allowbreak{} \nu$ in der angegebenen Weise gewählt, so werden offenbar $x, z, y$ gewöhnliche Potenzreihen von $\bar{x},\allowbreak{} \bar{z},\allowbreak{} \bar{y}$, und umgekehrt werden $\bar{x},\allowbreak{} \bar{z},\allowbreak{} \bar{y}$ gewöhnliche Potenzreihen von $x - x_0$, $z - z_0$, $y - y_0$. Führen wir daher vermöge der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-23-Eq-10}{(10)} in $Bf$ die neuen Veränderlichen $\bar{x},\allowbreak{} \bar{z},\allowbreak{} \bar{y}$ ein, so ist die Berührungstransformation:
\[
Bf = \mathfrak{x}(x, z, \bar{y})\frac{\partial f}{\partial \bar{x}} + \mathfrak{z}(\bar{x}, z, \bar{y})\frac{\partial f}{\partial z} + \mathfrak{y}(x, z, \bar{y})\frac{\partial f}{\partial \bar{y}} = Bf
\Sic{2-K113}\]
der Ebene $\bar{x}, \bar{z}$, welche wir auf diese Weise erhalten (s. \mbox{\hyperlink{lie-tg-II-de-Thm-45}{Theorem~45}}, \mbox{\hyperlink{lie-tg-II-de-S-276}{S.~276}}), so beschaffen, dass sich $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} \mathfrak{y}$ in der Umgebung von: $\bar{x} = \bar{z} = \bar{y} = 0$ regulär verhalten. Zugleich ergiebt sich noch auf Grund von Abschn. I, S. 196 f.: Beginnt die Reihenentwickelung von $Bf$ nach Potenzen von $x - x_0$, $z - z_0$, $y - y_0$ mit Gliedern $m$-ter Ordnung, so beginnt die Reihenentwickelung von $\bar{B}f$ nach Potenzen von $\bar{x}, z, \bar{y}$\Sic{2-K115} ebenfalls mit Gliedern $m$-ter Ordnung.

\textit{Wissen wir daher, dass eine oder mehrere infinitesimale Berührungstransformationen:}
\[
B_\varkappa f = \xi_\varkappa(x, z, y)\frac{\partial f}{\partial x} + \zeta_\varkappa(x, z, y)\frac{\partial f}{\partial z} + \eta_\varkappa(x, z, y)\frac{\partial f}{\partial y} \range{\varkappa = 1, 2 \cdots}
\]
\textit{der Ebene $x, z$ sich in der Umgebung des Werthsystems: $x = x_0$, $z = z_0$, $y = y_0$ regulär verhalten, so können wir ohne Beschränkung der Allgemeinheit annehmen, dass $x_0 = z_0 = y_0 = 0$ ist. In diesem Kapitel betrachten wir in Folge dessen nur solche Gruppen $B_1f \cdots B_rf$, deren infinitesimale Transformationen sich in der Umgebung des Werthsystems $x = y = z = 0$ regulär verhalten.}

Wir gehen jetzt dazu über, die Glieder niedrigster Ordnung in der Reihenentwickelung einer beliebigen infinitesimalen \Folio{404}{Kapitel 23}{lie-II-later}{\PrintNumber{404}{404}}Berührungstransformation der Ebene $x, z$ wirklich aufzustellen. Dabei können wir uns dem eben Gesagten zu Folge auf Reihenentwickelungen nach Potenzen von $x, z, y$ beschränken.

Nach \mbox{\hyperlink{lie-tg-II-de-Thm-39}{Theorem~39}}, \mbox{\hyperlink{lie-tg-II-de-S-253}{S.~253}} ist jede infinitesimale Berührungstransformation:
\[
Bf = \xi(x, z, y)\frac{\partial f}{\partial x} + \eta(x, z, y)\frac{\partial f}{\partial y} + \zeta(x, z, y)\frac{\partial f}{\partial z}
\]
der Ebene $x, z$ durch ihre charakteristische Function $W(x, z, y)$ vollständig bestimmt, denn es ist:
\[
\xi = \frac{\partial W}{\partial y}, \quad \eta = -\frac{\partial W}{\partial x} - y\frac{\partial W}{\partial z}, \quad \zeta = -W + y\frac{\partial W}{\partial y}.
\]
Da sich hieraus ergiebt:
\[
W = y\xi - \zeta,
\]
so \textit{verhält sich $W$ offenbar stets gleichzeitig mit $\xi, \eta, \zeta$ in der Umgebung von: $x = z = y = 0$ regulär.} Wir können uns daher auf den Fall beschränken, dass $W$ eine gewöhnliche Potenzreihe von $x, y, z$ ist:
\begin{gather*}
W = A + Bx + Cy + Dz + Ex^2 + Fxy + \\
+ Gy^2 + Hxz + Jyz + Kz^2 + \cdots.
\end{gather*}

Jedes Glied $m$-ter Ordnung in dem Ausdrucke für $W$ beeinflusst in den entsprechenden Reihenentwickelungen von $\xi$ und $\eta$ die Glieder $(m - 1)$-ter und $m$-ter Ordnung, in der Entwickelung von $\zeta$ dagegen blos die Glieder $m$-ter Ordnung. Wollen wir daher eine Uebersicht darüber gewinnen, mit welchen Gliedern nullter und erster Ordnung die Reihenentwickelung einer infinitesimalen Berührungstransformation in der Umgebung von $x = y = z = 0$ beginnen kann, so haben wir nur für $W$ eine allgemeine ganze Function zweiten Grades von $x, y, z$ einzusetzen und die zugehörigen Werthe von $\xi, \eta, \zeta$ zu berechnen. Genau dasselbe erreichen wir nun aber bequemer, wenn wir der charakteristischen Function $W$ der Reihe nach die Werthe:
\[
1, \; x, \; y, \; z, \; x^2, \; xy, \; y^2, \; xz, \; yz, \; z^2
\]
ertheilen und die entsprechenden infinitesimalen Berührungstransformationen $Bf$ uns aufschreiben. Mit Benutzung der Abkürzungen:
\[
\frac{\partial f}{\partial x} = p, \quad \frac{\partial f}{\partial y} = q, \quad \frac{\partial f}{\partial z} = r,
\]
welche wir von jetzt ab regelmässig anwenden wollen, erhalten wir dann die folgende Tafel:
\Folio{405}{Kapitel 23}{lie-II-later}{\PrintNumber{405}{405}}\hypertarget{lie-tg-II-de-Kap-23-Eq-11}{}
\begin{center}
\tablenumber{11}%
\begin{tabular}{|c|c||c|c|}
\hline
$W$ & $Bf$ & $W$ & $Bf$ \\
\hline\hline
$-1$ & $r$ & $xy$ & $xp - yq$ \\
$-x$ & $q + xr$ & $y^2$ & $2yp + y^2r$ \\
$y$ & $p$ & $-xz$ & $(z + xy)q + xzr$ \\
$-z$ & $yq + zr$ & $yz$ & $zp - y^2q$ \\
$-x^2$ & $2xq + x^2r$ & $-z^2$ & $2yzq + z^2r$ \\
\hline
\end{tabular}
\end{center}
Aus derselben können wir sofort ablesen, was für Glieder von nullter und erster Ordnung in $x, y, z$ in der Reihenentwickelung einer beliebigen infinitesimalen Berührungstransformation auftreten können. Insbesondere ist klar, dass eine infinitesimale Berührungstransformation, welche nur Glieder von erster und höherer Ordnung in $x, y, z$ enthält, nothwendig die Form besitzt:
\[
\lambda \mathbin{.} xq + \mu(xp - yq) + \nu \mathbin{.} yp + \pi(yq + zr) + \varrho \mathbin{.} zp + \sigma \mathbin{.} zq + \cdots,
\]
wo $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi,\allowbreak{} \varrho,\allowbreak{} \sigma$ Constanten bezeichnen und wo die weggelassenen Glieder von zweiter und höherer Ordnung sind.

Hieran knüpfen wir noch eine Bemerkung, welche im Folgenden bei einigen Gelegenheiten wichtige Anwendung finden wird.

Es seien $Af$ und $Bf$ zwei infinitesimale Berührungstransformationen der Ebene $x, z$ und ihre charakteristischen Functionen seien bezüglich $U(x, y, z)$ und $V(x, y, z)$. Dann ist nach \mbox{\hyperlink{lie-tg-II-de-Thm-44}{Theorem~44}}, \mbox{\hyperlink{lie-tg-II-de-S-275}{S.~275}} auch $ABf - BAf$ eine infinitesimale Berührungstransformation der Ebene $x, z$ und zwar eine mit der charakteristischen Function:
\[
\Omega = \frac{\partial U}{\partial y}\left(\frac{\partial V}{\partial x} + y\frac{\partial V}{\partial z}\right) - \frac{\partial V}{\partial y}\left(\frac{\partial U}{\partial x} + y\frac{\partial U}{\partial z}\right) - U\frac{\partial V}{\partial z} + V\frac{\partial U}{\partial z}.
\]
Wir bemerken nun, dass die Glieder niedrigster Ordnung in der Reihenentwickelung von $\Omega$ nach Potenzen von $x, y, z$ im Allgemeinen durch die Glieder niedrigster Ordnung in den Reihenentwickelungen von $U$ und $V$ bestimmt sind. Beginnen nämlich $U$ und $V$ bezüglich mit Gliedern $\mu$-ter und $\nu$-ter Ordnung:
\[
U = \alpha_\mu + \cdots, \qquad V = \beta_\nu + \cdots,
\]
so fängt $\Omega$ mit einem Gliede $(\mu + \nu - 2)$-ter Ordnung an, welches die Form:
\[
\frac{\partial \alpha_\mu}{\partial y}\frac{\partial \beta_\nu}{\partial x} - \frac{\partial \alpha_\mu}{\partial x}\frac{\partial \beta_\nu}{\partial y}
\]
besitzt. Dieser Umstand giebt zuweilen über die Form der infinitesimalen Berührungstransformation $ABf - BAf$ genaueren Aufschluss,
\Folio{406}{Kapitel 23}{lie-II-later}{\PrintNumber{406}{406}}als die direkte Berechnung der Glieder niedrigster Ordnung von $ABf - BAf$ aus den Gliedern niedrigster Ordnung von $Af$ und $Bf$ (s. Abschnitt I, S. 193).

Im Folgenden werden wir übrigens wie im ersten Abschnitt für den Ausdruck: $ABf - BAf$ die Abkürzung $(AB)$ anwenden. Man überzeugt sich leicht, dass diese Art der Abkürzung nur ein besonderer Fall des Symbols $(\varphi\psi)_{xp}$ ist. Jede infinitesimale Berührungstransformation:
\[
Bf = \xi(x, y, z)p + \eta(x, y, z)q + \zeta(x, y, z)r
\]
der Ebene $x, z$ ist ja zugleich eine infinitesimale Punkttransformation des Raumes $x, y, z$ und lässt sich daher auch als eine infinitesimale homogene Berührungstransformation in den Veränderlichen $x, y, z, p, q, r$ auffassen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{101}

Nunmehr wenden wir uns wieder zur Untersuchung der \textit{irreducibeln} Gruppen von Berührungstransformationen der Ebene $x, z$. $G$ sei eine derartige Gruppe und zwar eine $r$-gliedrige, erzeugt von den $r$ unabhängigen infinitesimalen Berührungstransformationen:
\[
B_\varkappa f = \xi_\varkappa(x, y, z)\frac{\partial f}{\partial x} + \eta_\varkappa(x, y, z)\frac{\partial f}{\partial y} + \zeta_\varkappa(x, y, z)\frac{\partial f}{\partial z} \range{\varkappa = 1 \cdots r}.
\]

Wir denken uns die infinitesimalen Transformationen von $G$ in der Umgebung eines Werthsystems $x_0, y_0, z_0$ von \textit{allgemeiner Lage} (vgl. \mbox{\hyperlink{lie-tg-II-de-S-396}{S.~396}}) nach Potenzen von $x - x_0$, $y - y_0$, $z - z_0$ entwickelt. Dabei dürfen wir aber nach \mbox{\hyperlink{lie-tg-II-de-S-403}{S.~403}} voraussetzen, dass $x_0, y_0, z_0$ alle drei gleich Null sind.

Die irreducible Gruppe $G$ von Berührungstransformationen der Ebene $x, z$ ist als Gruppe des Raumes $x, y, z$ transitiv (s. \mbox{\hyperlink{lie-tg-II-de-S-395}{S.~395}}), sie enthält daher (vgl. Abschnitt I, S. 217, Satz~5) in der Umgebung von $x = y = z = 0$ drei unabhängige infinitesimale Berührungstransformationen von der Form:
\[
A_1f = p + \cdots, \quad A_2f = q + \cdots, \quad A_3f = r + \cdots,
\]
wo die weggelassenen Glieder in $x, y, z$ von der ersten oder von höherer Ordnung sind. Nun haben die charakteristischen Functionen von $Af$ und $Bf$\Sic{2-K116}, abgesehen von den Potenzen zweiter und höherer Ordnung, die Form:
\[
U_1 = y + \mathfrak{a}z + \cdots, \quad U_2 = -x + \mathfrak{b}z + \cdots,
\]
wie man aus der Tafel \hyperlink{lie-tg-II-de-Kap-23-Eq-11}{(11)}, \mbox{\hyperlink{lie-tg-II-de-S-405}{S.~405}} sofort entnehmen kann. Die
\Folio{407}{Kapitel 23}{lie-II-later}{\PrintNumber{407}{407}}charakteristische Function der infinitesimalen Berührungstransformation: $A_1A_2f - A_2A_1f = (A_1A_2)$ lautet daher nach \mbox{\hyperlink{lie-tg-II-de-S-405}{S.~405}}:
\[
\frac{\partial}{\partial y}(y + \mathfrak{a}z) \cdot \frac{\partial}{\partial x}(-x + \mathfrak{b}z) - \frac{\partial}{\partial x}(y + \mathfrak{a}z) \cdot \frac{\partial}{\partial y}(-x + \mathfrak{b}z) + \cdots
\]
oder ausgerechnet:
\[
-1 + \cdots,
\]
wo die weggelassenen Glieder von erster und höherer Ordnung sind. Hieraus ergiebt sich, dass die Glieder nullter Ordnung von:
\[
A_1A_2f - A_2A_1f = (A_1A_2) = (p + \cdots,\quad q + \cdots)
\]
die Form: $r + ap + bq$ besitzen, dass also eine Relation von der Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-12}{}
\begin{equation}
\tag{12}
(p + \cdots,\quad q + \cdots) = r + ap + bq + \cdots
\end{equation}
besteht, in welcher $a$ und $b$ gewisse, vorläufig nicht näher bestimmbare Constanten bezeichnen und in welcher die weggelassenen Glieder sämmtlich von erster oder von höherer Ordnung in $x, y, z$ sind. Diese Formel, die natürlich auch für reducible Gruppen gilt, wird uns später wesentliche Dienste leisten.

Die Gruppe $G$ enthält $r - 3$ unabhängige infinitesimale Berührungstransformationen, welche das Werthsystem: $x = y = z = 0$ invariant lassen und eine $(r - 3)$-gliedrige Untergruppe erzeugen. Wir wollen diese $r - 3$ infinitesimalen Transformationen wie auf \mbox{\hyperlink{lie-tg-II-de-S-397}{S.~397}} mit $\mathsf{B}_1f \allowbreak{}\cdots \mathsf{B}_{r-3}f$ bezeichnen.

In den Reihenentwickelungen der infinitesimalen Berührungstransformationen: $\mathsf{B}_1f \allowbreak{}\cdots \mathsf{B}_{r-3}f$ kommen nur Glieder von erster und höherer Ordnung in $x, y, z$ vor, folglich muss (s. \mbox{\hyperlink{lie-tg-II-de-S-405}{S.~405}}) die allgemeine infinitesimale Transformation der Gruppe: $\mathsf{B}_1f \allowbreak{}\cdots \mathsf{B}_{r-3}f$ die Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-13}{}
\begin{equation}
\tag{13}
\left\{
\begin{gathered}
\lambda \mathbin{.} xq + \mu(xp - yq) + \nu \mathbin{.} yp + \pi(yq + zr) + \\
+ \varrho \mathbin{.} zp + \sigma \mathbin{.} zq + \cdots
\end{gathered}
\right.
\end{equation}
besitzen, wo die weggelassenen Glieder von zweiter und höherer Ordnung in $x, y, z$ sind und wo $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi,\allowbreak{} \varrho,\allowbreak{} \sigma$ von der besonderen Beschaffenheit der Gruppe: $\mathsf{B}_1f \allowbreak{}\cdots \mathsf{B}_{r-3}f$ abhängen. Nun gehört nach \mbox{\hyperlink{lie-tg-II-de-S-397}{S.~397}} f. zu der Gruppe: $\mathsf{B}_1f \allowbreak{}\cdots \mathsf{B}_{r-3}f$ eine gewisse lineare homogene Gruppe $\mathfrak{G}$, die angiebt, in welcher Weise die Richtungen durch den invarianten Punkt $x = y = z = 0$ von der Gruppe: $\mathsf{B}_1f \allowbreak{}\cdots \mathsf{B}_{r-3}f$ transformirt werden, diese letztere als eine Gruppe des Raumes $x, z, y$ aufgefasst. Die allgemeine infinitesimale Transformation von $\mathfrak{G}$ ist durch die Glieder erster Ordnung in den Reihenentwickelungen von $\mathsf{B}_1f \allowbreak{}\cdots \mathsf{B}_{r-3}f$ bestimmt und hat daher (s. \mbox{\hyperlink{lie-tg-II-de-S-397}{S.~397}} f.) die Form:
\Folio{408}{Kapitel 23}{lie-II-later}{\PrintNumber{408}{408}}
\hypertarget{lie-tg-II-de-Kap-23-Eq-14}{}
\begin{equation}
\left\{
\begin{gathered}
\lambda \mathbin{.} x'q' + \mu(x'p' - y'q') + \nu \mathbin{.} y'p' + \pi(y'q' + z'r') + \\
+ \varrho \mathbin{.} z'p' + \sigma \mathbin{.} z'q',
\end{gathered}
\right. \tag{14}
\end{equation}
wo $p', q', r'$ für:
\[
\frac{\partial f}{\partial x'}, \quad \frac{\partial f}{\partial y'}, \quad \frac{\partial f}{\partial z'}
\]
geschrieben ist und wo $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi,\allowbreak{} \varrho,\allowbreak{} \sigma$ dieselben Werthe haben wie in dem Ausdruck \hyperlink{lie-tg-II-de-Kap-23-Eq-13}{(13)}.

Die Gruppe $\mathfrak{G}$ ihrerseits lässt das Büschel von $\infty^1$ Richtungen: $x' : y' : z'$ invariant, welches die Pfaffsche Gleichung: $dz - ydx = 0$ dem Punkte: $x = y = z = 0$ im Raume $x, y, z$ zuordnet, und transformirt die $\infty^1$ Richtungen dieses Büschels durch eine gewisse Gruppe $\overline{\mathfrak{G}}$. Berücksichtigen wir, dass $z' = 0$ die Gleichung des betreffenden Büschels ist, und wählen wir wie auf \mbox{\hyperlink{lie-tg-II-de-S-398}{S.~398}} $x', y'$ als homogene Coordinaten der Richtungen des Büschels, so erkennen wir sofort, dass die allgemeine infinitesimale Transformation von $\overline{\mathfrak{G}}$ die Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-15}{}
\begin{equation}
\lambda \mathbin{.} x'q' + \mu(x'p' - y'q') + \nu \mathbin{.} y'p' + \pi \mathbin{.} y'q' \tag{15}
\end{equation}
besitzt. Hier haben $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi$ dieselben Werthe wie in \hyperlink{lie-tg-II-de-Kap-23-Eq-14}{(14)} und in \hyperlink{lie-tg-II-de-Kap-23-Eq-13}{(13)}.

Nun aber soll $B_1 f \cdots B_r f$ als Gruppe von Berührungstransformationen der Ebene $x, z$ irreducibel sein und dazu ist nach \mbox{\hyperlink{lie-tg-II-de-S-402}{S.~402}} nothwendig und hinreichend, dass die Gruppe $\overline{\mathfrak{G}}$ eine der beiden Formen:
\hypertarget{lie-tg-II-de-Kap-23-Eq-mathfrakA}{}
\begin{equation}
x'q', \quad x'p' - y'q', \quad y'p', \quad x'p' + y'q' \tag{$\mathfrak{A}$}
\end{equation}
und:
\hypertarget{lie-tg-II-de-Kap-23-Eq-mathfrakB}{}
\begin{equation}
x'q', \quad x'p' - y'q', \quad y'p' \tag{$\mathfrak{B}$}
\end{equation}
besitzt. Aus diesem Umstande können wir rückwärts auf die verschiedenen Formen schliessen, welche die Gruppe $\mathfrak{G}$ haben kann.

Besitzt $\overline{\mathfrak{G}}$ die Form ($\mathfrak{A}$), so stellt der Ausdruck \hyperlink{lie-tg-II-de-Kap-23-Eq-15}{(15)} die allgemeine infinitesimale Transformation von $\overline{\mathfrak{G}}$ dar, sobald man in ihm $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi$ als willkürliche Parameter betrachtet. In der allgemeinen infinitesimalen Transformation \hyperlink{lie-tg-II-de-Kap-23-Eq-14}{(14)} von $\mathfrak{G}$ sind demnach $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi$ ebenfalls willkürliche Parameter. Hieraus folgt, dass $\mathfrak{G}$ jedenfalls vier unabhängige infinitesimale Transformationen von der Form:
\begin{align*}
C_1 f &= x'q' + \alpha_1 z'p' + \beta_1 z'q' \\
C_2 f &= x'p' - y'q' + \alpha_2 z'p' + \beta_2 z'q' \\
C_3 f &= y'p' + \alpha_3 z'p' + \beta_3 z'q' \\
C_4 f &= x'p' + y'q' + 2z'r' + \alpha_4 z'p' + \beta_4 z'q'
\end{align*}
\Folio{409}{Kapitel 23}{lie-II-later}{\PrintNumber{409}{409}}enthalten muss, wo $x'p' + y'q' + 2z'r' = x'p' - y'q' + 2(y'q' + z'r')$ an Stelle von $y'q' + z'r'$ eingeführt ist, um eine gewisse Gleichberechtigung von $x'$ und $y'$ zum Ausdruck zu bringen. Ausser $C_1 f \cdots C_4 f$ kann es in $\mathfrak{G}$ möglicherweise noch infinitesimale Transformationen von der Form:
\[
Df = \lambda \mathbin{.} z'p' + \mu \mathbin{.} z'q'
\]
geben.

Enthält $\mathfrak{G}$ eine infinitesimale Transformation von der Form $Df$, so enthält es zu gleicher Zeit die Transformationen:
\[
(DC_1) = \lambda \mathbin{.} z'q', \quad (DC_3) = \mu \mathbin{.} z'p'
\]
und da $\lambda$ und $\mu$ nicht beide verschwinden können, so enthält es sowohl $z'p'$ als $z'q'$ und hat mithin die Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-16}{}
\begin{equation}
x'q', \quad x'p' - y'q', \quad y'p', \quad x'p' + y'q' + 2z'r', \quad z'p', \quad z'q'. \tag{16}
\end{equation}

Andrerseits enthalte $\mathfrak{G}$ keine infinitesimale Transformation von der Form $Df$. In diesem Falle ergiebt sich durch Combination:
\[
(C_1 C_3) = x'p' - y'q' + \beta_1 z'p' - \alpha_3 z'q',
\]
eine Transformation, welche nothwendig in $\mathfrak{G}$ enthalten sein muss; da es nun in $\mathfrak{G}$ keine Transformation von der Form $Df$ giebt, so schliessen wir, dass: $\alpha_2 = \beta_1$ und $\beta_2 = -\alpha_3$ ist und dass $C_2 f$ die Form:
\[
C_2 f = (x' + \beta_1 z')p' - (y' + \alpha_3 z')q'
\]
besitzt. Nunmehr finden wir:
\begin{align*}
(C_1 C_2) &= -2(x' + \beta_1 z')q' + \alpha_1 z'p' \\
(C_2 C_3) &= -2(y' + \alpha_3 z')p' + \beta_3 z'q',
\end{align*}
also ist: $\alpha_1 = \beta_3 = 0$. Endlich wird:
\[
(C_2 C_4) = -\beta_1 z'p' + \alpha_3 z'q' - \alpha_4 z'p' + \beta_4 z'q'
\]
und dieser Ausdruck muss natürlich verschwinden, folglich ist: $\alpha_4 = -\beta_1$ und $\beta_4 = -\alpha_3$.

Die Gruppe $\mathfrak{G}$ hat demnach die Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-17}{}
\begin{equation}
\left\{
\begin{gathered}
(x' + \alpha z')q', \quad (x' + \alpha z')p' - (y' + \beta z')q', \quad (y' + \beta z')p' \\
(x' + \alpha z')p' + (y' + \beta z')q' + 2z'(r' - \alpha p' - \beta q'),
\end{gathered}
\right. \tag{17}
\end{equation}
wo die Constanten $\alpha$ und $\beta$ vollkommen unbestimmt bleiben.

Nunmehr ist noch zu untersuchen, wie $\mathfrak{G}$ beschaffen ist, wenn $\mathfrak{G}$ die Form\Sic{2-K117} ($\mathfrak{B}$) besitzt.

In diesem Falle findet man durch Ueberlegungen, welche sich von den eben angestellten fast gar nicht unterscheiden, dass $\mathfrak{G}$ entweder die Form:
\Folio{410}{Kapitel 23}{lie-II-later}{\PrintNumber{410}{410}}
\hypertarget{lie-tg-II-de-Kap-23-Eq-18}{}
\begin{equation}
(x' + \alpha z')q', \quad (x' + \alpha z')p' - (y' + \beta z')q', \quad (y' + \beta z')p' \tag{18}
\end{equation}
besitzt oder die Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-19}{}
\begin{equation}
x'q', \quad x'p' - y'q', \quad y'p', \quad z'p', \quad z'q'. \tag{19}
\end{equation}

Damit sind alle Formen gefunden, welche $\mathfrak{G}$ haben kann, sobald $B_1 f \cdots B_r f$ eine irreducible Gruppe von Berührungstransformationen der Ebene $x, z$ ist. Zugleich wissen wir aber auch, dass umgekehrt die Gruppe: $B_1 f \cdots B_r f$ stets irreducibel ist, wenn die zugehörige Gruppe $\mathfrak{G}$ eine der gefundenen vier Formen \hyperlink{lie-tg-II-de-Kap-23-Eq-16}{(16)} bis \hyperlink{lie-tg-II-de-Kap-23-Eq-19}{(19)} besitzt; denn hat $\mathfrak{G}$ eine dieser Formen, so hat $\overline{\mathfrak{G}}$ entweder die Form ($\mathfrak{A}$) oder die Form ($\mathfrak{B}$) und daraus folgt nach \mbox{\hyperlink{lie-tg-II-de-S-402}{S.~402}} die Irreducibilität von $B_1 f \cdots B_r f$.

Durch die infinitesimalen Transformationen der Gruppe $\mathfrak{G}$ sind nach \mbox{\hyperlink{lie-tg-II-de-S-398}{S.~398}} die Glieder erster Ordnung in der Reihenentwickelung der allgemeinen infinitesimalen Transformation der Gruppe: $\mathsf{B}_1 f \allowbreak{}\cdots \mathsf{B}_{r-3} f$ vollständig bestimmt, so dass es uns möglich ist, die verschiedenen Formen, welche diese Glieder erster Ordnung haben können, alle hinzuschreiben. Solcher Formen giebt es natürlich vier, entsprechend den vier Formen von $\mathfrak{G}$; wir finden in jedem dieser vier Fälle die betreffenden Glieder erster Ordnung, indem wir die allgemeine infinitesimale Transformation von $\mathfrak{G}$ bilden und in dieser überall von $x', y', z'$ die Striche weglassen.

Nun enthält aber die Gruppe: $\mathsf{B}_1 f \allowbreak{}\cdots \mathsf{B}_{r-3} f$ alle infinitesimalen Transformationen der Gruppe: $B_1 f \cdots B_r f$, deren Reihenentwickelungen nach $x, y, z$ mit Gliedern erster oder höherer Ordnung beginnen, mit andern Worten, sie enthält alle infinitesimalen Transformationen der Gruppe: $B_1 f \cdots B_r f$, welche in den $x, y, z$ von erster oder höherer Ordnung sind (vgl. über diese Ausdrucksweise: Abschnitt I, S. 191). Kennen wir daher die Glieder erster Ordnung in der Reihenentwickelung der allgemeinen infinitesimalen Transformation der Gruppe: $\mathsf{B}_1 f \allowbreak{}\cdots \mathsf{B}_{r-3} f$, so können wir ohne Weiteres angeben, wieviele unabhängige infinitesimale Transformationen von erster Ordnung in $x, y, z$ die Gruppe: $B_1 f \cdots B_r f$ enthält und wir sind auch im Stande die Anfangsglieder in den Reihenentwickelungen dieser Transformationen erster Ordnung anzugeben.

Auf diese Weise ergiebt sich über die Form, welche die infinitesimalen Transformationen der Gruppe: $B_1 f \cdots B_r f$ haben können, Folgendes:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{65} \gesperrt{\textit{Soll eine $r$-gliedrige Gruppe: $B_1 f \cdots B_r f$ von Berührungstransformationen der Ebene $x, z$ irreducibel sein, so}}
\Folio{411}{Kapitel 23}{lie-II-later}{\PrintNumber{411}{411}}\gesperrt{\textit{ist nothwendig und hinreichend}}\EDNote{fn102}{411}{*)}{Um die Sprache zu erleichtern, beschränken wir uns im Texte stillschweigend (vgl. \mbox{\hyperlink{lie-tg-II-de-S-403}{S.~403}}) auf Gruppen, deren infinitesimale Transformationen:
\[
B_\varkappa f = \xi_\varkappa(x, y, z)p + \eta_\varkappa(x, y, z)q + \zeta_\varkappa(x, y, z)r
\]
sich nach $x, y, z$ entwickeln lassen; ferner setzen wir voraus, dass das Werthsystem $x = y = z = 0$ einen Punkt allgemeiner Lage (Abschnitt I, S. 203) des Raumes $x, y, z$ darstellt. Um eine allgemeingültige Fassung des Theorems zu erhalten, braucht man nur statt $x, y, z$ bezüglich $x - x_0,\allowbreak{} y - y_0,\allowbreak{} z - z_0$ zu schreiben und darnach hinzuzufügen, dass $x_0, y_0, z_0$ einen Punkt allgemeiner Lage bedeuten soll.}\gesperrt{\textit{, dass sie erstens drei unabhängige infinitesimale Transformationen von nullter Ordnung in $x, y, z$ enthält, welche die Form:}}
\[
p + \cdots, \quad q + \cdots, \quad r + \cdots
\]
\gesperrt{\textit{besitzen, und dass sie ausserdem zweitens entweder drei oder vier oder fünf oder sechs solche unabhängige infinitesimale Transformationen von erster Ordnung in $x, y, z$ enthält, aus denen sich keine Transformation von zweiter oder höherer Ordnung linear ableiten lässt, und zwar müssen die betreffenden infinitesimalen Transformationen erster Ordnung im ersten Falle die Form:}}
\hypertarget{lie-tg-II-de-Kap-23-Eq-I}{}
\begin{equation}
(x + \alpha z)q + \cdots, \quad (x + \alpha z)p - (y + \beta z)q + \cdots, \quad (y + \beta z)p + \cdots \tag{I}
\end{equation}
\gesperrt{\textit{haben, im zweiten Falle diese:}}
\hypertarget{lie-tg-II-de-Kap-23-Eq-II}{}
\begin{equation}
\left\{
\begin{gathered}
(x + \alpha z)q + \cdots, \quad (x + \alpha z)p - (y + \beta z)q + \cdots, \quad (y + \beta z)p + \cdots \\
(x + \alpha z)p + (y + \beta z)q + 2z(r - \alpha p - \beta q) + \cdots,
\end{gathered}
\right. \tag{II}
\end{equation}
\gesperrt{\textit{im dritten Falle diese:}}
\hypertarget{lie-tg-II-de-Kap-23-Eq-III}{}
\begin{equation}
xq + \cdots, \quad xp - yq + \cdots, \quad yp + \cdots, \quad zp + \cdots, \quad zq + \cdots, \tag{III}
\end{equation}
\gesperrt{\textit{im vierten Falle endlich diese:}}
\hypertarget{lie-tg-II-de-Kap-23-Eq-IV}{}
\begin{equation}
\left\{
\begin{gathered}
xq + \cdots, \quad xp - yq + \cdots, \quad yp + \cdots, \quad zp + \cdots, \quad zq + \cdots \\
xp + yq + 2zr + \cdots,
\end{gathered}
\right. \tag{IV}
\end{equation}
\gesperrt{\textit{wo jedesmal die weggelassenen Glieder in $x, y, z$ von der zweiten oder von höherer Ordnung sind.}}

Die angegebenen vier Fälle entsprechen bezüglich den vier Formen: \hyperlink{lie-tg-II-de-Kap-23-Eq-18}{(18)}, \hyperlink{lie-tg-II-de-Kap-23-Eq-17}{(17)}, \hyperlink{lie-tg-II-de-Kap-23-Eq-19}{(19)}, \hyperlink{lie-tg-II-de-Kap-23-Eq-16}{(16)} der Gruppe $\mathfrak{G}$.

Natürlich ist es nicht ausgeschlossen, dass die Gruppe $B_1 f \cdots B_r f$ ausser den hingeschriebenen infinitesimalen Transformationen auch noch solche enthält, deren Reihenentwickelungen nach den $x, y, z$ mit Gliedern zweiter oder höherer Ordnung beginnen.

Um alle irreducibeln Gruppen von Berührungstransformationen der Ebene $x, z$ zu finden, haben wir also nach einander die vier \Folio{412}{Kapitel 23}{lie-II-later}{\PrintNumber{412}{412}}verschiedenen Fälle \hyperlink{lie-tg-II-de-Kap-23-Eq-I}{(I)} bis \hyperlink{lie-tg-II-de-Kap-23-Eq-IV}{(IV)} zu behandeln. Wir wissen zwar noch nicht, ob jedem dieser vier Fälle wirklich Gruppen von Berührungstransformationen entsprechen, das aber wissen wir, dass jede Gruppe von Berührungstransformationen, welche einem der vier Fälle entspricht, irreducibel ist.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{102}

Zuerst suchen wir alle Gruppen\EDNote{fn103}{412}{*)}{Im Texte beschränken wir uns wie überall in den folgenden Entwickelungen dieses Kapitels auf Gruppen, deren infinitesimale Transformationen sich nach $x, y, z$ entwickeln lassen. Da wir nun ausdrücklich verlangen, dass unter den betreffenden Reihenentwickelungen drei von der Form:
\[
p + \cdots, \quad q + \cdots, \quad r + \cdots
\]
vorhanden sein sollen, so ist es sicher, dass das Werthsystem $x = y = z = 0$ einen Punkt allgemeiner Lage des Raumes $x, y, z$ darstellt.} von Berührungstransformationen, welche sechs infinitesimale Transformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-20}{}
\begin{equation}
\left\{
\begin{gathered}
p + \cdots, \quad q + \cdots, \quad r + \cdots \\
(x + \alpha z)q + \cdots, \quad (x + \alpha z)p - (y + \beta z)q + \cdots, \quad (y + \beta z)p + \cdots
\end{gathered}
\right. \tag{20}
\end{equation}
enthalten, wozu noch gewisse infinitesimale Transformationen von zweiter und höherer Ordnung in $x, y, z$ treten können, während in jeder infinitesimalen Transformation erster Ordnung der Gruppe sich die Glieder erster Ordnung aus:
\[
(x + \alpha z)q, \quad (x + \alpha z)p - (y + \beta z)q, \quad (y + \beta z)p
\]
linear ableiten lassen müssen. Ausserdem wissen wir bereits (s. \mbox{\hyperlink{lie-tg-II-de-S-407}{S.~407}}), dass eine Relation von der Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-21}{}
\begin{equation}
(p + \cdots, \; q + \cdots) = r + \lambda p + \mu q + \cdots \tag{21}
\end{equation}
besteht, in welcher alle weggelassenen Glieder von der ersten und von höherer Ordnung in $x, y, z$ sind.

Unter $G$ wollen wir ganz allgemein eine solche Gruppe von Berührungstransformationen der Ebene $x, z$ verstehen, welche den gestellten Anforderungen genügt; \textit{es ist dann von vornherein sicher, dass jede Gruppe $G$ --- wenn überhaupt eine existirt --- irreducibel ist und demzufolge keine andere Pfaffsche Gleichung invariant lässt als die bekannte: $dz - ydx = 0$.}

Zur Abkürzung führen wir durch die Transformation:
\hypertarget{lie-tg-II-de-Kap-23-Eq-22}{}
\begin{equation}
x' = x + \alpha z, \quad y' = y + \beta z, \quad z' = z \tag{22}
\end{equation}
neue Veränderliche $x', y', z'$ ein. Dabei erhalten die sechs infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-20}{(20)} unsrer Gruppe $G$ die Gestalt:
\Folio{413}{Kapitel 23}{lie-II-later}{\PrintNumber{413}{413}}
\hypertarget{lie-tg-II-de-Kap-23-Eq-20p}{}
\begin{equation}\tag{20$'$}
\left\{\begin{gathered}
p + \cdots = p' + \cdots, \quad q + \cdots = q' + \cdots, \quad r + \cdots = r' + \alpha p' + \beta q' + \cdots \\
(x + \alpha z)q + \cdots = x'q' + \cdots, \quad (y + \beta z)p + \cdots = y'p' + \cdots \\
(x + \alpha z)p - (y + \beta z)q + \cdots = x'p' - y'q' + \cdots;
\end{gathered}\right.
\end{equation}
die Gruppe $G$ selbst geht also in eine neue Gruppe $G'$ über, welche die folgenden sechs infinitesimalen Transformationen enthält:
\hypertarget{lie-tg-II-de-Kap-23-Eq-20pp}{}
\begin{equation}\tag{20$''$}
\left\{\begin{gathered}
p' + \cdots, \quad q' + \cdots, \quad r' + \cdots \\
x'q' + \cdots, \quad x'p' - y'q' + \cdots, \quad y'p' + \cdots.
\end{gathered}\right.
\end{equation}
Ausserdem kann $G'$ noch gewisse infinitesimale Transformationen von zweiter und höherer Ordnung in $x', y', z'$ enthalten, aber in jeder infinitesimalen Transformation von erster Ordnung, welche sie enthält, müssen sich die Glieder erster Ordnung aus:
\[
x'q', \quad x'p' - y'q', \quad y'p'
\]
linear ableiten lassen. Endlich besteht natürlich, entsprechend der Gleichung \hyperlink{lie-tg-II-de-Kap-23-Eq-21}{(21)}, zwischen $p' + \cdots$ und $q' + \cdots$ eine Relation von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-23-Eq-21p}{}
\begin{equation}\tag{21$'$}
(p' + \cdots,\; q' + \cdots) = r' + \lambda' p' + \mu' q' + \cdots,
\end{equation}
wo die weggelassenen Glieder von erster und höherer Ordnung in $x', y', z'$ sind.

\begin{kleindruck}
Man beachte, dass die Transformation \hyperlink{lie-tg-II-de-Kap-23-Eq-22}{(22)} im Allgemeinen keine Berührungstransformation der Ebene $x, z$ ist. Sie führt nämlich die Pfaffsche Gleichung: $dz - ydx = 0$ über in:
\hypertarget{lie-tg-II-de-Kap-23-Eq-A}{}
\begin{equation}\tag{A}
dz' - \frac{y' - \beta z'}{1 + \alpha y' - \alpha \beta z'} \cdot dx' = 0
\end{equation}
und ist daher eine Berührungstransformation nur dann, wenn $\alpha$ und $\beta$ beide gleich Null sind. Hieraus folgt zugleich, dass auch $G'$ nur dann eine Gruppe von Berührungstransformationen ist, wenn $\alpha$ und $\beta$ verschwinden, denn wie $G$ blos die eine Pfaffsche Gleichung: $dz - ydx = 0$ invariant lässt, so kann auch $G'$ blos die eine Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-23-Eq-A}{(A)} invariant lassen und keine andere.
\end{kleindruck}

Ausser den infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-20pp}{$(20'')$} werden in der Gruppe $G'$ möglicherweise noch gewisse von zweiter und höherer Ordnung in $x', y', z'$ auftreten, wir können aber annehmen (s. Abschn. I, Theorem 29, S. 192), dass höhere als solche von $s$-ter Ordnung nicht vorkommen, unter $s$ eine endliche positive ganze Zahl verstanden.

Eine infinitesimale Transformation $s$-ter Ordnung von $G'$ sei:
\[
B^{(s)}f = \xi'_s p' + \eta'_s q' + \zeta'_s r' + \cdots,
\]
wo $\xi'_s,\allowbreak{} \eta'_s,\allowbreak{} \zeta'_s$ ganze homogene Functionen $s$-ter Ordnung von $x', y', z'$ bedeuten, während die Glieder höherer Ordnung wie immer weggelassen
\Folio{414}{Kapitel 23}{lie-II-later}{\PrintNumber{414}{414}}sind. Wäre hier $\zeta'_s$ nicht Null, so erhielten wir, indem wir $B^{(s)}f$ in geeigneter Reihenfolge eine Anzahl von Malen mit $p' + \cdots$, $q' + \cdots$, $r' + \cdots$ combinirten, schliesslich eine infinitesimale Transformation erster Ordnung von einer Form, welche nach \mbox{\hyperlink{lie-tg-II-de-S-413}{S.~413}} in $G'$ nicht vorkommen kann. Auf dieselbe Weise ergiebt sich, dass $\xi'_s$ und $\eta'_s$ beide von $z'$ frei sind.

Da $\xi'_s$ und $\eta'_s$ nicht beide verschwinden können, wollen wir voraussetzen, dass $\xi'_s$ von Null verschieden ist (wenn $\xi'_s = 0$ ist und $\eta'_s \neq 0$, führt eine ganz ähnliche Rechnung zum Ziel). Combiniren wir jetzt $B^{(s)}f$ hinreichend oft nach einander mit $x'q' + \cdots$, so bekommen wir schliesslich eine Transformation von der Gestalt:
\[
x'^s p' + \bar{\eta}_s q' + \cdots
\]
und aus dieser durch Combination mit $p' + \cdots$:
\[
s x'^{s-1} p' + \frac{\partial \bar{\eta}_s}{\partial x'} q' + \cdots.
\]
Indem wir schliesslich den Ausdruck:
\[
\left(x'^{s-1} p' + \frac{1}{s}\frac{\partial \bar{\eta}_s}{\partial x'} q' + \cdots,\; x'^s p' + \bar{\eta}_s q' + \cdots\right) = x'^{2s-2} p' + \eta q' + \cdots
\]
bilden, erhalten wir eine infinitesimale Transformation $(2s - 2)$-ter Ordnung, also muss $2s - 2 \leqq s$ sein oder $s \leqq 2$. Wenn daher $s > 1$ ist, hat es nothwendig den Werth 2.

Ist $s = 2$, so enthält unsre Gruppe $G'$ eine infinitesimale Transformation von der Form:
\[
B^{(2)}f = x'^2 p' + (ax'^2 + bx'y' + cy'^2)q' + \cdots.
\]
Indem wir hier einmal mit $p' + \cdots$ und einmal mit $q' + \cdots$ combiniren und uns daran erinnern, dass keine Transformation $y'q' + \cdots$ auftritt, finden wir: $b = -2$ und $c = 0$. Combiniren wir jetzt:
\[
B^{(2)}f = x'^2 p' + (ax'^2 - 2x'y')q' + \cdots
\]
mit $x'q' + \cdots$, so kommt: $-3x'^2 q' + \cdots$ und endlich:
\[
(x'^2 p' + (ax'^2 - 2x'y')q' + \cdots,\; x'^2 q' + \cdots) = 4x'^3 q' + \cdots,
\]
also eine Transformation dritter Ordnung. Das ist ein Widerspruch. Folglich kann $s$ nicht grösser als 1 sein und unsere Gruppe $G'$ kann keine infinitesimale Transformation enthalten, welche von den sechs Transformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-20pp}{$(20'')$} unabhängig ist.

Nunmehr müssen wir die Relationen aufsuchen, welche zwischen den sechs unabhängigen infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-20pp}{$(20'')$} unsrer sechsgliedrigen Gruppe $G'$ bestehen.

\Folio{415}{Kapitel 23}{lie-II-later}{\PrintNumber{415}{415}}
Der Bequemlichkeit halber führen wir gewisse Abkürzungen ein, indem wir setzen:
\hypertarget{lie-tg-II-de-Kap-23-Eq-23}{}
\begin{equation}\tag{23}
\left\{\begin{gathered}
p' + \cdots = P, \quad q' + \cdots = Q, \quad r' + \cdot\cdot = R, \\
x'q' + \cdots = XQ, \quad x'p' - y'q' + \cdots = XP - YQ, \quad y'p' + \cdots = YP.
\end{gathered}\right.
\end{equation}
Dabei ist für uns zum Beispiel der Ausdruck $XQ$ keineswegs das Produkt zweier Grössen $X$ und $Q$, sondern nur das Symbol der infinitesimalen Transformation: $x'q' + \cdots$.

Die Relationen, welche zwischen den infinitesimalen Transformationen erster Ordnung von $G'$ bestehen, können wir, da infinitesimale Transformationen höherer Ordnung nicht vorhanden sind, sofort hinschreiben. Sie lauten:
\hypertarget{lie-tg-II-de-Kap-23-Eq-24}{}
\begin{equation}\tag{24}
\left\{\begin{gathered}
(XQ,\; XP - YQ) = -2XQ, \quad (YP,\; XP - YQ) = 2YP \\
(XQ,\; YP) = XP - YQ.
\end{gathered}\right.
\end{equation}

Ferner bestehen Relationen von der Form:
\begin{gather*}
(Q,\; XQ) = \alpha_1 \mathbin{.} XQ + \beta_1(XP - YQ) + \gamma_1 \mathbin{.} YP \\
(Q,\; XP - YQ) = -Q + \alpha_2 \mathbin{.} XQ + \beta_2(XP - YQ) + \gamma_2 \mathbin{.} YP.
\end{gather*}
Um dieselben zu vereinfachen, führen wir durch die Substitution:
\[
Q' = Q + A \mathbin{.} XQ + B(XP - YQ) + C \mathbin{.} YP
\]
$Q'$ an Stelle von $Q$ ein, wodurch die Relation \hyperlink{lie-tg-II-de-Kap-23-Eq-21p}{$(21')$}, welche offenbar ausführlich geschrieben folgendermassen lautet:
\hypertarget{lie-tg-II-de-Kap-23-Eq-21pp}{}
\begin{equation}\tag{21$''$}
\left\{\begin{gathered}
(PQ) = R + \lambda' \mathbin{.} P + \mu' \mathbin{.} Q + \nu' \mathbin{.} XQ + \pi'(XP - YQ) + \\
+ \varrho' \mathbin{.} YP,
\end{gathered}\right.
\end{equation}
nicht wesentlich geändert wird. Wir bekommen:
\begin{gather*}
(Q',\; XP - YQ) = -Q' + (\alpha_2 - A)XQ + (\beta_1 + B)(XP - YQ) + \\
+ (\gamma_1 + 3C)YP
\Sic{2-K118}\end{gather*}
und indem wir jetzt: $A = \alpha_2$, $B = -\beta_1$, $3C = -\gamma_1$ wählen, erkennen wir, dass wir in dem Ausdrucke für $(Q,\; XP - YQ)$ einfach $\alpha_2$, $\beta_2$ und $\gamma_2$ gleich Null setzen dürfen.

Wir können also annehmen, dass $(Q,\; XP - YQ) = -Q$ ist. Bilden wir aber die Identität:
\begin{gather*}
\bigl((Q,\; XQ)\,XP - YQ\bigr) + \bigl((XQ,\; XP - YQ)\,Q\bigr) + \\
+ \bigl((XP - YQ,\; Q)\,XQ\bigr) = 0,
\end{gather*}
so bekommen wir:
\[
\alpha_1 XQ + 3\beta_1(XP - YQ) + 5\gamma_1 \mathbin{.} YP = 0,
\]
also ist: $\alpha_1 = \beta_1 = \gamma_1 = 0$ und demnach:
\[
(Q,\; XQ) = 0, \qquad (Q,\; XP - YQ) = -Q.
\]

\Folio{416}{Kapitel 23}{lie-II-later}{\PrintNumber{416}{416}}
Weiter findet eine Gleichung:
\[
(Q,\; YP) = P + a \mathbin{.} XQ + b(XP - YQ) + c \mathbin{.} YP
\]
statt; hier führen wir die rechte Seite als neues $P$ ein, wodurch die Relation \hyperlink{lie-tg-II-de-Kap-23-Eq-21pp}{$(21'')$} nicht wesentlich geändert wird und bekommen:
\[
(Q,\; YP) = P.
\]
Da ausserdem in der Identität:
\[
\bigl((Q,\; YP)\,XQ\bigr) + \bigl((YP,\; XQ)\,Q\bigr) + \bigl((XQ,\; Q)\,YP\bigr) = 0
\]
die beiden letzten Glieder nur $-Q$ ergeben, wird:
\[
(P,\; XQ) = Q.
\]
Nunmehr bilden wir die Identität:
\begin{gather*}
\bigl((Q,\; YP)\,XP - YQ\bigr) + \bigl((YP,\; XP - YQ)\,Q\bigr) + \\
+ \bigl((XP - YQ,\; Q)\,YP\bigr) = 0
\end{gather*}
und finden:
\[
(P,\; XP - YQ) = P.
\]
Endlich wird:
\[
(P,\; YP) = \alpha \mathbin{.} XQ + \beta(XP - YQ) + \gamma \mathbin{.} YP,
\]
aber die Identität:
\begin{gather*}
\bigl((P,\; YP)\,XP - YQ\bigr) + \bigl((YP,\; XP - YQ)\,P\bigr) + \\
+ \bigl((XP - YQ,\; P)\,YP\bigr) = 0
\end{gather*}
liefert sofort:
\[
-5\alpha \mathbin{.} XQ - 3\beta(XP - YQ) - \gamma \mathbin{.} YP = 0,
\]
folglich ist: $\alpha = \beta = \gamma = 0$ und:
\[
(P,\; YP) = 0.
\]
Damit haben wir die nachstehenden Relationen gewonnen:
\hypertarget{lie-tg-II-de-Kap-23-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{gathered}
(P,\; XQ) = Q, \quad (P,\; XP - YQ) = P, \quad (P,\; YP) = 0 \\
(Q,\; XQ) = 0, \quad (Q,\; XP - YQ) = -Q, \quad (Q,\; YP) = P.
\end{gathered}\right.
\end{equation}

In der Gleichung \hyperlink{lie-tg-II-de-Kap-23-Eq-21pp}{$(21'')$} führen wir die rechte Seite als neues $R$ ein, dann wird:
\[
(PQ) = R.
\]
Nun ist aber:
\begin{gather*}
\bigl((PQ)\,XQ\bigr) + \bigl((Q,\; XQ)\,P\bigr) + \bigl((XQ,\; P)\,Q\bigr) = 0 \\
\bigl((PQ)\,XP - YQ\bigr) + \bigl((Q,\; XP - YQ)\,P\bigr) + \bigl((XP - YQ,\; P)\,Q\bigr) = 0 \\
\bigl((PQ)\,YP\bigr) + \bigl((Q,\; YP)\,P\bigr) + \bigl((YP,\; P)\,Q\bigr) = 0
\end{gather*}
und daraus bekommen wir mit Benutzung von \hyperlink{lie-tg-II-de-Kap-23-Eq-25}{(25)}:
\[
(R,\; XQ) = (R,\; XP - YQ) = (R,\; YP) = 0.
\]

Ferner haben wir:
\[
(PR) = \alpha' P + \beta' Q + \gamma' R + \delta' \mathbin{.} XQ + \varepsilon'(XP - YQ) + \vartheta' \mathbin{.} YP.
\]
\Folio{417}{Kapitel 23}{lie-II-later}{\PrintNumber{417}{417}}Durch Ausrechnung der Identität:
\[
\bigl((PR)\,XP - YQ\bigr) + \bigl((R,\; XP - YQ)\,P\bigr) + \bigl((XP - YQ,\; P)\,R\bigr) = 0
\]
ergiebt sich aber:
\[
\alpha' P - \beta' Q - 2\delta' XQ + 2\vartheta' YP = (PR),
\]
also wird: $(PR) = \alpha' P$ und natürlich ebenso: $(QR) = \beta'' Q$. Schliesslich liefern die beiden Identitäten:
\begin{gather*}
\bigl((PR)\,XQ\bigr) + \bigl((R,\; XQ)\,P\bigr) + \bigl((XQ,\; P)\,R\bigr) = 0 \\
\bigl((PQ)\,R\bigr) + \bigl((QR)\,P\bigr) + \bigl((RP)\,Q\bigr) = 0
\end{gather*}
die Relationen:
\[
(\alpha' - \beta'')Q = 0, \qquad -(\beta'' + \alpha')R = 0,
\]
so dass auch $\alpha'$ und $\beta''$ beide verschwinden.

Es bestehen also die Relationen:
\hypertarget{lie-tg-II-de-Kap-23-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
(R,\; XQ) = (R,\; XP - YQ) = (R,\; YP) = 0 \\
(PQ) = R, \quad (PR) = (QR) = 0.
\end{gathered}\right.
\end{equation}

Hiermit sind alle Relationen, welche zwischen den sechs unabhängigen infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-20pp}{$(20'')$} der sechsgliedrigen Gruppe $G'$ bestehen, auf eine einfache kanonische Form gebracht.

\begin{kleindruck}
Erwähnt mag werden, dass die infinitesimalen Transformationen $P, Q, R$ u. s. w. unsrer Gruppe $G'$ nunmehr nach geschehener Normierung die folgenden Formen besitzen:
\begin{gather*}
P = p' + \cdots, \quad Q = q' + \cdots, \quad R = r' + \lambda'' p' + \mu'' q' + \cdots \\
XQ = x'q' + \cdots, \quad XP - YQ = x'p' - y'q' + \cdots, \quad YP = y'p' + \cdots.
\end{gather*}
Da nun aber: $(R,\; XQ)$ und $(R,\; YP)$ verschwinden, so ergiebt sich augenscheinlich: $\lambda'' = \mu'' = 0$, so dass auch $R$ die einfache Form:
\[
R = r' + \cdots
\]
besitzt, wo die weggelassenen Glieder von erster und höherer Ordnung in $x', y', z'$ sind.
\end{kleindruck}

Es erübrigt noch, die infinitesimalen Transformationen $P, Q, R$ u. s. w. selbst zu bestimmen. Das werden wir jetzt thun und wählen dabei die Veränderlichen so, dass die Gruppe $G'$ eine möglichst einfache Form erhält.

Die drei infinitesimalen Transformationen $P, Q, R$ erzeugen in den Veränderlichen $x', y', z'$ eine einfach transitive Gruppe. Betrachten wir andrerseits die drei infinitesimalen Transformationen:
\[
p, \quad q + xr, \quad r,
\]
welche, wie beiläufig bemerkt werden mag, die Pfaffsche Gleichung: $dz - ydx = 0$ invariant lassen. Offenbar erzeugen dieselben ihrerseits
\Folio{418}{Kapitel 23}{lie-II-later}{\PrintNumber{418}{418}}in den Veränderlichen $x, y, z$ eine einfach transitive Gruppe und zwar eine, welche mit der Gruppe $P, Q, R$ gleichzusammengesetzt ist. Es giebt mithin (Abschn. I, Theorem 64, S. 340) zwischen den Veränderlichen $x', y', z'$ und $x, y, z$ eine Transformation, vermöge deren die Gleichungen:
\[ P = p, \quad Q = q + xr, \quad R = r \]
bestehen.

Bei der eben besprochenen Transformation erhält natürlich $XQ$ eine neue Form:
\[ XQ = \xi_1(x, y, z) \mathbin{.} p + \eta_1(x, y, z) \mathbin{.} q + \zeta_1(x, y, z) \mathbin{.} r, \]
wo $\xi_1,\allowbreak{} \eta_1,\allowbreak{} \zeta_1$ wegen der Relationen:
\[ (P, XQ) = Q, \quad (Q, XQ) = (R, XQ) = 0 \]
den Differentialgleichungen:
\begin{gather*}
\frac{\partial \xi_1}{\partial x} = 0, \quad \frac{\partial \eta_1}{\partial x} = 1, \quad \frac{\partial \zeta_1}{\partial x} = x \\
\frac{\partial \xi_1}{\partial y} + x\frac{\partial \xi_1}{\partial z} = \frac{\partial \eta_1}{\partial y} + x\frac{\partial \eta_1}{\partial z} = \frac{\partial \zeta_1}{\partial y} + x\frac{\partial \zeta_1}{\partial z} - \xi_1 = 0 \\
\frac{\partial \xi_1}{\partial z} = \frac{\partial \eta_1}{\partial z} = \frac{\partial \zeta_1}{\partial z} = 0
\end{gather*}
genügen müssen. Durch Integration findet man hieraus:
\[ XQ = ap + (b + x)q + \left(c + ay + \frac{x^2}{2}\right)r, \]
wo $a, b, c$ Constanten bezeichnen.

Ferner sei:
\[ YP = \xi_2 \mathbin{.} p + \eta_2 \mathbin{.} q + \zeta_2 \mathbin{.} r. \]
Dann ergeben sich für $\xi_2,\allowbreak{} \eta_2,\allowbreak{} \zeta_2$ aus den Relationen:
\[ (P, YP) = 0, \quad (Q, YP) = P, \quad (R, YP) = 0 \]
die folgenden Differentialgleichungen:
\begin{gather*}
\frac{\partial \xi_2}{\partial x} = \frac{\partial \eta_2}{\partial x} = \frac{\partial \zeta_2}{\partial x} = \frac{\partial \xi_2}{\partial z} = \frac{\partial \eta_2}{\partial z} = \frac{\partial \zeta_2}{\partial z} = 0 \\
\frac{\partial \xi_2}{\partial y} + x\frac{\partial \xi_2}{\partial z} - 1 = \frac{\partial \eta_2}{\partial y} + x\frac{\partial \eta_2}{\partial z} = \frac{\partial \zeta_2}{\partial y} + x\frac{\partial \zeta_2}{\partial z} - \xi_2 = 0
\end{gather*}
und aus diesen erhält man:
\[ YP = (\alpha + y)p + \beta q + \left(\gamma + \alpha y + \frac{y^2}{2}\right)r, \]
wo $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ ebenfalls Constanten sind. Wegen: $XP - YQ = (XQ, YP)$ kommt ausserdem:
\[ XP - YQ = (b + x)p - (\alpha + y)q - \{\beta a - b(\alpha + y)\}r. \]

\Folio{419}{Kapitel 23}{lie-II-later}{\PrintNumber{419}{419}}
Nun muss: $(XQ,\allowbreak{} XP - YQ) = -2 \mathbin{.} XQ$ sein, also:
\[ ap - 2(b + x)q + \{b(b + x) - x(b + x) + a(\alpha + y)\}r = -2 \mathbin{.} XQ, \]
woraus folgt: $a = 0$, $b^2 = -2c$. Ferner muss:
\[ (YP, XP - YQ) = 2 \mathbin{.} YP \]
werden, mithin:
\[ 2(\alpha + y)p - \beta q + \{b\beta + (\alpha + y)^2\}r = 2 \mathbin{.} YP \]
oder: $\beta = 0$, $\alpha^2 = 2\gamma$. Man hat demnach:
\begin{gather*}
XQ = (x + b)q + \frac{1}{2}(x^2 - b^2)r, \\
YP = (y + \alpha)p + \frac{1}{2}(y + \alpha)^2r, \\
XP - YQ = (x + b)p - (y + \alpha)q + b(y + \alpha)r.
\end{gather*}
Wie man sich leicht überzeugt, sind jetzt auch die Relationen:
\begin{gather*}
(P, XP - YQ) = P, \quad (Q, XP - YQ) = -Q \\
(R, XP - YQ) = 0
\end{gather*}
identisch erfüllt.

Um die Constanten $\alpha$ und $b$ fortzuschaffen, setzen wir versuchsweise:
\[ x'' = x + b, \quad y'' = y + \alpha, \quad z'' = \varphi(x, y, z), \]
was ergiebt:
\begin{gather*}
p = p'' + \frac{\partial \varphi}{\partial x} \cdot r'', \quad r = \frac{\partial \varphi}{\partial z} \cdot r'' \\
q + xr = q'' + \left(\frac{\partial \varphi}{\partial y} + x\frac{\partial \varphi}{\partial z}\right)r''.
\end{gather*}
Die infinitesimalen Transformationen $p, q + xr, r$ bleiben nun offenbar bei Einführung der neuen Veränderlichen $x'', y'', z''$ ungeändert, wenn die Gleichungen:
\[ \frac{\partial \varphi}{\partial x} = 0, \quad \frac{\partial \varphi}{\partial z} = 1, \quad \frac{\partial \varphi}{\partial y} + x\frac{\partial \varphi}{\partial z} = x'' = x + b \]
erfüllt sind, wenn also $\varphi$ die Form:
\[ \varphi = z + by + \mathrm{const.} \]
besitzt. Legen wir aber diesen Werth von $\varphi$ zu Grunde, so kommt:
\begin{gather*}
P = p'', \quad Q = q'' + x''r'', \quad R = r'' \\
XQ = x''q'' + \frac{1}{2}x''^2r'', \quad YP = y''p'' + \frac{1}{2}y''^2r'' \\
XP - YQ = x''p'' - y''q''.
\end{gather*}

Damit haben wir die sechsgliedrige Gruppe:
\hypertarget{lie-tg-II-de-Kap-23-Eq-27}{}
\begin{equation}\tag{27}
\boxed{p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r}
\end{equation}
gefunden. Mit derselben ist die auf \mbox{\hyperlink{lie-tg-II-de-S-413}{S.~413}} definirte Gruppe $G'$ durch
\Folio{420}{Kapitel 23}{lie-II-later}{\PrintNumber{420}{420}}eine Punkttransformation zwischen den Veränderlichen $x, y, z$ und $x', y', z'$ ähnlich, $G'$ aber ist seinerseits durch die Transformation \hyperlink{lie-tg-II-de-Kap-23-Eq-22}{(22)} mit der Gruppe $G$ ähnlich, auf deren Bestimmung es uns eigentlich ankommt. Mithin ergiebt sich, dass jede Gruppe $G$ von Berührungstransformationen der Ebene $x, z$, welche die im Anfange des gegenwärtigen Paragraphen angegebenen Eigenschaften besitzt, durch eine Punkttransformation in den Veränderlichen $x, y, z$ mit der Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} ähnlich ist.

Die Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} ist nun aber eine Gruppe von Berührungstransformationen der Ebene $x, z$, denn alle ihre infinitesimalen Transformationen sind infinitesimale Berührungstransformationen, das zeigt die Tabelle \hyperlink{lie-tg-II-de-Kap-23-Eq-11}{(11)} auf \mbox{\hyperlink{lie-tg-II-de-S-405}{S.~405}}. Die Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} erfüllt überdies offenbar alle im Anfange dieses Paragraphen (\mbox{\hyperlink{lie-tg-II-de-S-412}{S.~412}}) gestellten Forderungen; sie ist also irreducibel und lässt keine Pfaffsche Gleichung invariant, welche von der Gleichung $dz - ydx = 0$ verschieden ist.

Ferner wissen wir, dass jede andere Gruppe $G$ von Berührungstransformationen der Ebene $x, z$, welche die auf \mbox{\hyperlink{lie-tg-II-de-S-412}{S.~412}} angegebenen Eigenschaften besitzt, keine weitere Pfaffsche Gleichung invariant lassen kann, als eben die Gleichung $dz - ydx = 0$. Hieraus folgt, dass die Transformation in den Veränderlichen $x, y, z$, welche eine beliebige Gruppe $G$ in die Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} überführt, zu gleicher Zeit die Pfaffsche Gleichung: $dz - ydx = 0$ in sich selbst überführt, mit andern Worten, dass sie eine Berührungstransformation der Ebene $x, z$ ist.

Wir sehen demnach, dass jede irreducible Gruppe von Berührungstransformationen der Ebene $x, z$, welche die im Anfange des gegenwärtigen Paragraphen angegebenen Eigenschaften besitzt, durch eine \textit{Berührungstransformation} mit der Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} ähnlich ist.

Es scheint zweckmässig, noch einen anderen Beweis für die Irreducibilität der Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} zu erbringen.

Zunächst besteht sie nicht aus lauter erweiterten Punkttransformationen der Ebene $x, z$, denn sie enthält eine infinitesimale Berührungstransformation, nämlich: $yp + \frac{1}{2}y^2r$, welche augenscheinlich nicht durch Erweiterung einer infinitesimalen Punkttransformation:
\[ \xi(x, z)p + \eta(x, z)q \Sic{2-K119}\]
der Ebene $x, z$ entstanden ist. Wäre daher die Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} reducibel, so müsste sie (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-23-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-II-de-S-392}{S.~392}} und die nach diesem Satze gemachte Bemerkung) eine lineare partielle Differentialgleichung von der Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-28}{}
\begin{equation}\tag{28}
Af = \frac{\partial f}{\partial x} + y\frac{\partial f}{\partial z} + \omega(x, y, z)\frac{\partial f}{\partial y} = 0
\end{equation}
invariant lassen.

\Folio{421}{Kapitel 23}{lie-II-later}{\PrintNumber{421}{421}}
Um $\omega$ zu bestimmen, combiniren wir $Af$ nach einander mit: $p, r, q + xr$ und finden so die Gleichungen:
\[ \frac{\partial \omega}{\partial x} \cdot \frac{\partial f}{\partial y} = 0, \quad \frac{\partial \omega}{\partial z} \cdot \frac{\partial f}{\partial y} = 0, \quad \left(\frac{\partial \omega}{\partial y} + x\frac{\partial \omega}{\partial z}\right)\frac{\partial f}{\partial y} = 0, \]
welche unter der gemachten Voraussetzung vermöge: $Af = 0$ bestehen müssen (s. Abschn. I, Theorem 20, S. 140). Daraus folgt, dass $\omega$ eine Constante ist. Durch Combination mit: $xp - yq$ ergiebt sich nunmehr:
\[ \frac{\partial f}{\partial x} + y\frac{\partial f}{\partial z} - \omega\frac{\partial f}{\partial y}, \]
also muss $\omega$ gleich Null sein. Endlich combiniren wir:
\[ Af = \frac{\partial f}{\partial x} + y\frac{\partial f}{\partial z} \]
mit: $xq + \frac{1}{2}x^2r$ und bekommen so die Gleichung:
\[ \frac{\partial f}{\partial y} = 0, \]
welche vermöge $Af = 0$ nicht bestehen kann. Das ist ein Widerspruch, also kann die Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} keine Differentialgleichung von der besonderen Form \hyperlink{lie-tg-II-de-Kap-23-Eq-28}{(28)} invariant lassen, sie ist wirklich irreducibel.

Nunmehr können wir das folgende Theorem aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{66} \gesperrt{\textit{Enthält eine Gruppe von Berührungstransformationen der Ebene $x, z$, deren infinitesimale Transformationen sich in der Umgebung des Werthsystems $x = y = z = 0$ regulär verhalten, sechs unabhängige infinitesimale Transformationen von der Form:}}
\begin{gather*}
p + \cdots, \quad q + \cdots, \quad r + \cdots \\
(x + \alpha z)q + \cdots, \quad (y + \beta z)p + \cdots \\
(x + \alpha z)p - (y + \beta z)q + \cdots,
\end{gather*}
\gesperrt{\textit{und enthält sie keine infinitesimale Transformation von erster Ordnung in $x, y, z$, deren Glieder erster Ordnung sich nicht aus:}}
\[ (x + \alpha z)q, \quad (x + \alpha z)p - (y + \beta z)q, \quad (y + \beta z)p \]
\gesperrt{\textit{linear ableiten lassen, so ist sie sechsgliedrig und ist mit der irreducibeln Gruppe:}}
\begin{equation}\tag{27}
\boxed{p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r}
\end{equation}
\gesperrt{\textit{von Berührungstransformationen der Ebene $x, z$ durch eine Berührungstransformation dieser Ebene ähnlich.}}

Erwähnt sei noch, dass die charakteristischen Functionen der infinitesimalen Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} die folgenden sind:
\Folio{422}{Kapitel 23}{lie-II-later}{\PrintNumber{422}{422}}\[ \boxed{1,\; x,\; y,\; x^2,\; xy,\; y^2}, \]
dabei ist von der Reihenfolge und von Zahlenfaktoren der Transformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} abgesehen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{103}

Jetzt suchen wir alle Gruppen von Berührungstransformationen, welche in der Umgebung von $x = y = z = 0$ sieben infinitesimale Transformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-29}{}
\begin{equation}\tag{29}
\left\{
\begin{gathered}
p + \cdots, \quad q + \cdots, \quad r + \cdots \\
(x + \alpha z)q + \cdots, \quad (x + \alpha z)p - (y + \beta z)q + \cdots, \quad (y + \beta z)p + \cdots \\
(x + \alpha z)p + (y + \beta z)q + 2z(r - \alpha p - \beta q) + \cdots
\end{gathered}
\right.
\end{equation}
enthalten, dabei vorausgesetzt, dass sich in jeder infinitesimalen Transformation der Gruppe, welche in $x, y, z$ von der ersten Ordnung ist, die Glieder erster Ordnung aus:
\begin{gather*}
(x + \alpha z)q, \quad (x + \alpha z)p - (y + \beta z)q, \quad (y + \beta z)p \\
(x + \alpha z)p + (y + \beta z)q + 2z(r - \alpha p - \beta q)
\end{gather*}
linear ableiten lassen. Unter $G$ verstehen wir wiederum eine beliebige Gruppe, welche die gestellten Forderungen erfüllt.

Wir führen wieder die neuen Veränderlichen:
\[ x' = x + \alpha z, \quad y' = y + \beta z, \quad z' = z \]
ein und erhalten so an Stelle von $G$ eine neue Gruppe $G'$, welche in der Umgebung von $x' = y' = z' = 0$ sieben infinitesimale Transformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-29p}{}
\begin{equation}\tag{29$'$}
\left\{
\begin{gathered}
p' + \cdots, \quad q' + \cdots, \quad r' + \cdots \\
x'q' + \cdots, \quad x'p' - y'q' + \cdots, \quad y'p' + \cdots \\
x'p' + y'q' + 2z'r' + \cdots
\end{gathered}
\right.
\end{equation}
enthält. Dabei wissen wir von vornherein, dass eine Relation von der Form:
\[ (p' + \cdots, \quad q' + \cdots) = r' + \lambda p' + \mu q' + \cdots \]
besteht, wo die weggelassenen Glieder in $x', y', z'$ von der zweiten und von höherer Ordnung\Sic{2-K120} sind.

Die Gruppe $G'$ kann noch infinitesimale Transformationen von zweiter und höherer Ordnung in $x', y', z'$ enthalten, etwa bis mit zur $s$-ten Ordnung, und zwar sei:
\[ B^{(s)}f = \xi'_s \frac{\partial f}{\partial x'} + \eta'_s \frac{\partial f}{\partial y'} + \zeta'_s \frac{\partial f}{\partial z'} + \cdots \]
eine ihrer Transformationen von $s$-ter Ordnung in $x', y', z'$.

\Folio{423}{Kapitel 23}{lie-II-later}{\PrintNumber{423}{423}}
Wie im vorigen Falle erkennt man leicht, dass $\xi'_s$ und $\eta'_s$ von $z'$ frei sein müssen. Ferner können $x'$ und $y'$ unmöglich in $\zeta'_s$ vorkommen, sonst ergäbe sich nämlich durch wiederholte Combination mit: $r' + \cdots$ und wenn nöthig noch mit: $p' + \cdots,\; q' + \cdots$ eine nicht in der Gruppe vorhandene Transformation von erster Ordnung in $x', y', z'$. Also hat $B^{(s)}f$ die Form:
\[
\xi'_s(x', y') \mathbin{.} p' + \eta'_s(x', y') \mathbin{.} q' + C \mathbin{.} z'^s r' + \cdots.
\]

Wäre $C$ von Null verschieden, so würde sich durch $(s - 1)$-malige Combination mit: $r' + \cdots$ eine unzulässige Transformation erster Ordnung ergeben, nämlich: $z'r' + \cdots$, also muss $C$ verschwinden. Nunmehr aber ergiebt sich genau so wie im vorigen Paragraphen, dass die Möglichkeit $s > 1$ ausgeschlossen ist, dass also $G'$ keine infinitesimale Transformation enthält, welche von den sieben \hyperlink{lie-tg-II-de-Kap-23-Eq-29p}{$(29')$} unabhängig ist.

Für die sechs ersten der Transformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-29p}{$(29')$} führen wir wie früher die Symbole $P,\allowbreak{} Q,\allowbreak{} R,\allowbreak{} XQ,\allowbreak{} XP - YQ,\allowbreak{} YP$ ein und setzen ausserdem $x'p' + y'q' + 2z'r' + \cdots = U$; dann ist ohne Weiteres:
\hypertarget{lie-tg-II-de-Kap-23-Eq-30}{}
\begin{equation}\tag{30}
\left\{\begin{gathered}
(XQ,\; XP - YQ) = -2XQ, \quad (XQ,\; YP) = XP - YQ, \\
(YP,\; XP - YQ) = 2YP \\
(XQ,\; U) = 0, \quad (XP - YQ,\; U) = 0, \quad (YP,\; U) = 0.
\end{gathered}\right.
\end{equation}

Ferner bestehen Relationen von der Form:
\begin{gather*}
(PU) = P + \sum_{1}^{3}{}^{i} \alpha_i T_i + \beta U \\
(QU) = Q + \sum_{1}^{3}{}^{i} \gamma_i T_i + \delta U,
\end{gather*}
wo $T_1, T_2, T_3$ zur Abkürzung für $XQ, XP - YQ, YP$ geschrieben sind. Führen wir hier die rechten Seiten bezüglich als neues $P$ und als neues $Q$ ein, so wird einfach:
\hypertarget{lie-tg-II-de-Kap-23-Eq-31}{}
\begin{equation}\tag{31}
(PU) = P, \qquad (QU) = Q.
\end{equation}

Die Identität:
\[
\bigl((PU)T_i\bigr) + \bigl((UT_i)P\bigr) + \bigl((T_iP)U\bigr) = 0
\]
liefert nunmehr sofort den Werth von $(PT_i)$ und in entsprechender Weise erhalten wir den Werth von $(QT_i)$, es wird nämlich:
\hypertarget{lie-tg-II-de-Kap-23-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{gathered}
(P,\; XQ) = Q, \quad (P,\; XP - YQ) = P, \quad (P,\; YP) = 0 \\
(Q,\; YP) = P, \quad (Q,\; XP - YQ) = -Q, \quad (Q,\; XQ) = 0.
\end{gathered}\right.
\end{equation}

Wie im vorigen Falle setzen wir: $(PQ) = R$, dann finden wir durch Bildung der Identitäten:
\Folio{424}{Kapitel 23}{lie-II-later}{\PrintNumber{424}{424}}
\begin{gather*}
\bigl((PQ)T_i\bigr) + \bigl((QT_i)P\bigr) + \bigl((T_iP)Q\bigr) = 0 \\
\bigl((PQ)U\bigr) + (QP) - (PQ) = 0
\end{gather*}
die Relationen:
\hypertarget{lie-tg-II-de-Kap-23-Eq-33}{}
\begin{equation}\tag{33}
\left\{\begin{gathered}
(R,\; XQ) = (R,\; XP - YQ) = (R,\; YP) = 0 \\
(RU) = 2R.
\end{gathered}\right.
\end{equation}

Endlich ist:
\[
(PR) = \alpha' P + \beta' Q + \gamma' R + \sum_{1}^{3}{}^{i} \delta'_i T_i + \varepsilon' U,
\]
aus der Identität:
\[
\bigl((PR)U\bigr) + 2(RP) - (PR) = 0
\]
geht aber augenblicklich hervor, dass: $\alpha' = \beta' = \cdots = \varepsilon' = 0$, also bestehen die Relationen:
\hypertarget{lie-tg-II-de-Kap-23-Eq-34}{}
\begin{equation}\tag{34}
(PQ) = R, \qquad (PR) = (QR) = 0.
\end{equation}

Damit sind alle Relationen zwischen den sieben infinitesimalen Transformationen der Gruppe $G'$ auf eine kanonische Form gebracht.

Offenbar enthält $G'$ eine sechsgliedrige Untergruppe, nämlich die, welche von den sechs infinitesimalen Transformationen:
\[
P, \quad Q, \quad R, \quad XQ, \quad XP - YQ, \quad YP
\]
erzeugt wird. Da nun diese sechsgliedrige Gruppe die im Anfange des vorigen Paragraphen gestellten Forderungen erfüllt, so ist es möglich, sie durch Einführung geeigneter neuer Veränderlicher auf die Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-35}{}
\begin{equation}\tag{35}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r
\end{equation}
zu bringen.

Die neue Form: $\xi p + \eta q + \zeta r$, welche $U$ bei der betreffenden Variabelnänderung erhält, bestimmt sich aus den Relationen:
\begin{gather*}
(PU) = P, \quad (RU) = 2R, \quad (QU) = Q, \\
(XP - YQ,\; U) = 0.
\end{gather*}
Diese liefern folgende Differentialgleichungen:
\begin{gather*}
\frac{\partial \xi}{\partial x} = 1, \quad \frac{\partial \eta}{\partial x} = \frac{\partial \zeta}{\partial x} = \frac{\partial \xi}{\partial z} = \frac{\partial \eta}{\partial z} = 0, \quad \frac{\partial \zeta}{\partial z} = 2 \\
\frac{\partial \xi}{\partial y} + x\frac{\partial \xi}{\partial z} = \frac{\partial \eta}{\partial y} + x\frac{\partial \eta}{\partial z} - 1 = \frac{\partial \zeta}{\partial y} + x\frac{\partial \zeta}{\partial z} - \xi - x = 0 \\
x\frac{\partial \xi}{\partial x} - y\frac{\partial \xi}{\partial y} - \xi = x\frac{\partial \eta}{\partial x} - y\frac{\partial \eta}{\partial y} + \eta = x\frac{\partial \zeta}{\partial x} - y\frac{\partial \zeta}{\partial y} = 0,
\end{gather*}
aus denen sich durch Integration ergiebt:
\Folio{425}{Kapitel 23}{lie-II-later}{\PrintNumber{425}{425}}\[
\xi = x, \quad \eta = y, \quad \zeta = 2(z + c).
\]
Führen wir schliesslich noch $z + c$ als neues $z$ ein, wodurch die Untergruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-35}{(35)} nicht geändert wird, so erhält $U$ die Form:
\[
U = xp + yq + 2zr
\]
und befriedigt offenbar auch noch die Relationen:
\[
(XQ,\; U) = (YP,\; U) = 0.
\]

Demnach erhält die Gruppe $G'$ in den neuen Veränderlichen $x, y, z$ die Gestalt:
\hypertarget{lie-tg-II-de-Kap-23-Eq-36}{}
\begin{equation}\tag{36}
\boxed{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr
\end{gathered}}
\end{equation}

Die infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-36}{(36)} sind, wie die Tabelle \hyperlink{lie-tg-II-de-Kap-23-Eq-11}{(11)}, \mbox{\hyperlink{lie-tg-II-de-S-405}{S.~405}} zeigt, sämmtlich infinitesimale Berührungstransformationen. Demnach ist die Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-36}{(36)} eine Gruppe von Berührungstransformationen der Ebene $x, z$ und zwar eine irreducible, denn sie enthält ja die sechsgliedrige Untergruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-35}{(35)}, welche nach \mbox{\hyperlink{lie-tg-II-de-S-420}{S.~420}} irreducibel ist. Hieraus folgt gerade so wie im vorigen Paragraphen das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{67} \gesperrt{\textit{Enthält eine Gruppe von Berührungstransformationen der Ebene $x, z$, deren infinitesimale Transformationen sich in der Umgebung des Werthsystems: $x = y = z = 0$ regulär verhalten, sieben unabhängige infinitesimale Transformationen von der Form:}}
\begin{gather*}
p + \cdots, \quad q + \cdots, \quad r + \cdots \\
(x + \alpha z)q + \cdots, \quad (x + \alpha z)p - (y + \beta z)q + \cdots, \quad (y + \beta z)p + \cdots \\
(x + \alpha z)p + (y + \beta z)q + 2z(r - \alpha p - \beta q) + \cdots
\end{gather*}
\gesperrt{\textit{und enthält sie keine infinitesimale Transformation von erster Ordnung in $x, y, z$, deren Glieder erster Ordnung sich nicht aus:}}
\begin{gather*}
(x + \alpha z)q, \quad (x + \alpha z)p - (y + \beta z)q, \quad (y + \beta z)p \\
(x + \alpha z)p + (y + \beta z)q + 2z(r - \alpha p - \beta q)
\end{gather*}
\gesperrt{\textit{linear ableiten lassen, so ist sie siebengliedrig und mit der irreducibeln Gruppe:}}
\begin{equation}\tag{36}
\boxed{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr
\end{gathered}}
\end{equation}
\gesperrt{\textit{von Berührungstransformationen der Ebene $x, z$ durch eine Berührungstransformation dieser Ebene ähnlich.}}

\Folio{426}{Kapitel 23}{lie-II-later}{\PrintNumber{426}{426}}
Die charakteristischen Functionen der infinitesimalen Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-36}{(36)} lauten, wenn von der Reihenfolge und von Zahlenfaktoren abgesehen wird, folgendermassen:
\[
\boxed{1,\; x,\; y,\; z - \frac{1}{2}xy,\; x^2,\; xy,\; y^2}
\]

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{104}

Von den auf \mbox{\hyperlink{lie-tg-II-de-S-411}{S.~411}} unterschiedenen vier Fällen sind jetzt noch der dritte und der vierte zu erledigen.

In dem dritten Falle handelt es sich um die Bestimmung aller Gruppen von Berührungstransformationen, welche acht unabhängige infinitesimale Transformationen von der Form:
\begin{gather*}
p + \cdots, \quad q + \cdots, \quad r + \cdots \\
xq + \cdots, \quad xp - yq + \cdots, \quad yp + \cdots, \quad zp + \cdots, \quad zq + \cdots
\end{gather*}
enthalten, dabei vorausgesetzt, dass in jeder infinitesimalen Transformation der Gruppe, welche in den $x, y, z$ von erster Ordnung ist, die Glieder erster Ordnung aus:
\[
xq, \quad xp - yq, \quad yp, \quad zp, \quad zq
\]
linear abgeleitet werden können.

Die beiden infinitesimalen Berührungstransformationen:
\[
q + \cdots, \quad zp + \cdots
\]
haben zwei charakteristische Functionen, deren Reihenentwickelungen bezüglich lauten:
\[
-x - \alpha z + \cdots, \quad yz + \varkappa z^2 + \cdots,
\]
wo $\alpha$ und $\varkappa$ gewisse nicht näher bestimmbare Constanten bezeichnen. Nach \mbox{\hyperlink{lie-tg-II-de-S-405}{S.~405}} besitzt daher die infinitesimale Berührungstransformation $(q + \cdots,\; zp + \cdots)$ die charakteristische Function:
\begin{gather*}
-\frac{\partial}{\partial y}(x + \alpha z) \cdot \frac{\partial}{\partial x}(yz + \varkappa z^2) + \\
+ \frac{\partial}{\partial x}(x + \alpha z) \cdot \frac{\partial}{\partial y}(yz + \varkappa z^2) + \cdots = z + \cdots,
\end{gather*}
wo die weggelassenen Glieder von zweiter und höherer Ordnung in $x, y, z$ sind. Eine infinitesimale Berührungstransformation mit einer charakteristischen Function von der Form: $z + \cdots$ hat nun, wie man sich leicht überzeugt (vgl. \mbox{\hyperlink{lie-tg-II-de-S-405}{S.~405}}), die Gestalt:
\[
-(yq + zr) + \lambda \mathbin{.} xq + \mu(xp - yq) + \nu \mathbin{.} yp + \pi \mathbin{.} zp + \varrho \mathbin{.} zq + \cdots,
\]
wo $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi,\allowbreak{} \varrho$ gewisse Constanten sind und wo die weggelassenen Glieder in $x, y, z$ die zweite oder eine noch höhere Ordnung haben.
\Folio{427}{Kapitel 23}{lie-II-later}{\PrintNumber{427}{427}}Das Auftreten einer solchen infinitesimalen Transformation ist aber in unserem Falle ausgeschlossen, also kommen wir auf einen Widerspruch.

\textit{Damit ist bewiesen, dass es Gruppen von der verlangten Beschaffenheit überhaupt nicht giebt.}

Wir kommen zum vierten und letzten Falle.

Gesucht werden alle Gruppen von Berührungstransformationen der Ebene $x, z$, welche neun infinitesimale Transformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-23-Eq-37}{}
\begin{equation}\tag{37}
\left\{\begin{gathered}
P = p + \cdots, \quad Q = q + \cdots, \quad R = r + \cdots \\
XQ = xq + \cdots, \quad XP - YQ = xp - yq + \cdots, \quad YP = yp + \cdots \\
U = xp + yq + 2zr + \cdots, \quad ZP = zp + \cdots, \quad ZQ = zq + \cdots
\end{gathered}\right.
\end{equation}
enthalten. Vorausgesetzt wird, dass die betreffenden Gruppen keine infinitesimale Transformation von erster Ordnung in $x, y, z$ enthalten, deren Glieder erster Ordnung sich nicht aus:
\[
xq, \quad xp - yq, \quad yp, \quad xp + yq + 2zr, \quad zp, \quad zq
\]
linear ableiten lassen. Wir erinnern überdies daran, dass von vornherein das Bestehen einer Relation von der Form:
\[
(p + \cdots,\; q + \cdots) = r + \lambda p + \mu q + \cdots
\]
bekannt ist, wo die weggelassenen Glieder in $x, y, z$ von erster und höherer Ordnung sind (s. \mbox{\hyperlink{lie-tg-II-de-S-407}{S.~407}}).

Unter $G$ verstehen wir wieder irgend eine Gruppe, welche den gestellten Forderungen genügt.

Da die beiden infinitesimalen Berührungstransformationen: $ZP$ und $ZQ$ charakteristische Functionen von der Form: $yz + \alpha z^2 + \cdots$ und: $-xz + \beta z^2 + \cdots$ haben, so besitzt $(ZP, ZQ)$, welches natürlich ebenfalls der Gruppe $G$ angehört, nach \mbox{\hyperlink{lie-tg-II-de-S-405}{S.~405}} die charakteristische Function: $-z^2 + \cdots$ und hat daher die Form:
\[
(ZP, ZQ) = \xi_2 \mathbin{.} p + \eta_2 \mathbin{.} q + z^2 r + \cdots,
\]
wo $\xi_2$ und $\eta_2$ ganze homogene Functionen zweiten Grades von $x, y, z$ sind, während die Ordnung der weggelassenen Glieder grösser als 2 ist.

Es gebe nun in der Gruppe $G$ weitere infinitesimale Transformationen, deren Ordnung in $x, y, z$ grösser als 1 und etwa höchstens gleich $s$ ist und:
\[
B^{(s)}f = \xi_s \mathbin{.} p + \eta_s \mathbin{.} q + \zeta_s \mathbin{.} r + \cdots
\]
sei eine Transformation $s$-ter Ordnung von $G$. Wie in \mbox{\hyperlink{lie-tg-II-de-Par-102}{§~102}} ergiebt sich da zunächst, dass $\zeta_s$ die Form: $C \mathbin{.} z^s$ besitzen muss. Ist nun $s > 2$, so erhält man durch Combination von $B^{(s)}f$ mit: $\xi_2 p + \eta_2 p + z^2 r + \cdots$\Sic{2-K121}
eine Transformation $(s + 1)$-ter Ordnung:
\Folio{428}{Kapitel 23}{lie-II-later}{\PrintNumber{428}{428}}\[
\xi_{s+1}p + \eta_{s+1}q + C \mathbin{.} z^{s+1}r + \cdots,
\]
also muss $C$ den Werth Null haben; ist andrerseits $s = 2$, so kann man mit Hülfe von: $\xi_2 p + \eta_2 q + z^2 r + \cdots$ das $C$ fortschaffen. In allen Fällen kommt man also auf eine Transformation von der Gestalt:
\[
\xi_s(x, y, z)p + \eta_s(x, y, z)q + \cdots.
\]
Indem man diese Transformation wiederholt mit $zp + \cdots$ und $zq + \cdots$ combinirt, erhält man schliesslich:
\[
Az^s p + Bz^s q + \cdots,
\]
wo $A$ und $B$ nicht beide verschwinden können und durch Combination mit: $xq + \cdots$ und $yp + \cdots$ findet man die beiden Transformationen: $z^s p + \cdots$, $z^s q + \cdots$.

Die Ausdrücke:
\begin{gather*}
(z^s p + \cdots, \quad \xi_2 p + \eta_2 q + z^2 r + \cdots) \\
(z^s q + \cdots, \quad \xi_2 p + \eta_2 q + z^2 r + \cdots)
\end{gather*}
sind infinitesimale Transformationen $(s + 1)$-ter Ordnung und müssen daher identisch verschwinden. Das giebt:
\[
\frac{\partial \xi_2}{\partial x} - sz = 0, \quad \frac{\partial \eta_2}{\partial y} - sz = 0, \quad \frac{\partial \eta_2}{\partial x} = \frac{\partial \xi_2}{\partial y} = 0
\]
oder:
\[
\xi_2 = sxz + l \mathbin{.} z^2, \quad \eta_2 = syz + m \mathbin{.} z^2.
\]
Durch Combination von: $\xi_2 p + \eta_2 q + z^2 r + \cdots$ mit $r + \cdots$ erhält man also eine Transformation erster Ordnung:
\[
(sx + 2lz)p + (sy + 2mz)q + 2zr + \cdots,
\]
welche in $G$ enthalten sein muss. Das aber ist nur möglich, wenn $s = 1$ ist und dieser Fall ist gerade ausgeschlossen.

Hiermit ist bewiesen, dass $G$ ausser der infinitesimalen Transformation:
\[
\xi_2 p + \eta_2 q + z^2 r + \cdots
\]
keine infinitesimale Transformation enthalten kann, deren Ordnung in $x, y, z$ grösser als $1$ ist.

Um $\xi_2$ und $\eta_2$ zu bestimmen, bemerken wir, dass die Ausdrücke:
\begin{gather*}
(zp + \cdots, \quad \xi_2 p + \eta_2 q + z^2 r + \cdots) \\
(zq + \cdots, \quad \xi_2 p + \eta_2 q + z^2 r + \cdots)
\end{gather*}
verschwinden müssen, weil sie sonst infinitesimale Transformationen von zweiter Ordnung lieferten, die in $G$ enthalten wären, aber nicht die Form: $\xi_2 p + \eta_2 q + z^2 r + \cdots$ besässen. Daraus bekommen wir ähnlich wie vorhin:
\[
\xi_2 = xz + lz^2, \quad \eta_2 = yz + mz^2
\]
\Folio{429}{Kapitel 23}{lie-II-later}{\PrintNumber{429}{429}}und durch Combination mit: $xq + \cdots$, $yp + \cdots$ ergiebt sich endlich, dass $l$ und $m$ gleich Null sind.

Zu den schon angegebenen neun infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-37}{(37)} der Gruppe $G$ tritt demnach nur noch eine hinzu, nämlich:
\[
V = xzp + yzq + z^2 r + \cdots
\]
und zwar ist nach dem Obigen: $(ZP,\; ZQ) = V$.

Wir gehen jetzt dazu über, die Relationen aufzustellen, welche zwischen den zehn infinitesimalen Transformationen von $G$ bestehen. Dabei bezeichnen wir, wie schon in \mbox{\hyperlink{lie-tg-II-de-Par-103}{§~103}}, die Ausdrücke: $XQ$, $XP - YQ$, $YP$ gelegentlich kurz mit $T_1, T_2, T_3$.

Es ist sofort:
\hypertarget{lie-tg-II-de-Kap-23-Eq-38}{}
\begin{equation}\tag{38}
\left\{
\begin{gathered}
(XQ,\; V) = (XP - YQ,\; V) = (YP,\; V) = 0 \\
(ZP,\; V) = (ZQ,\; V) = 0, \quad (UV) = 2V \\
(ZP,\; ZQ) = V.
\end{gathered}
\right.
\end{equation}

Ferner bestehen gewisse Relationen von der Form:
\begin{gather*}
(T_i U) = a_i V \range{i = 1, 2, 3} \\
(ZP,\; U) = -ZP + bV, \quad (ZQ,\; U) = -ZQ + cV.
\end{gather*}
Indem wir hier zu jeder der Transformationen: $T_i$, $ZP$, $ZQ$ ein geeignetes Vielfaches von $V$ hinzufügen, können wir $a_i, b$ und $c$ zum Verschwinden bringen, ohne dass die Relationen \hyperlink{lie-tg-II-de-Kap-23-Eq-38}{(38)} geändert werden, wir bekommen somit:
\hypertarget{lie-tg-II-de-Kap-23-Eq-39}{}
\begin{equation}\tag{39}
\left\{
\begin{gathered}
(ZP,\; U) = -ZP, \quad (ZQ,\; U) = -ZQ \\
(XQ,\; U) = (XP - YQ,\; U) = (YP,\; U) = 0.
\end{gathered}
\right.
\end{equation}

Bilden wir die Identität zwischen $T_i, T_\varkappa$ und $U$, so finden wir, weil $(T_i U)$ und $(T_\varkappa U)$ verschwinden, dass auch $\bigl((T_i T_\varkappa)U\bigr)$ immer gleich Null ist. Nun hat $(T_i T_\varkappa)$ die Form: $\delta_{i\varkappa} T_j + \beta_{i\varkappa} V$, wo $\delta_{i\varkappa}$ einen der Werthe $-2, +1, +2$ besitzt, also muss jedes $\beta_{i\varkappa}$ gleich Null sein und es gilt:
\hypertarget{lie-tg-II-de-Kap-23-Eq-40}{}
\begin{equation}\tag{40}
\left\{
\begin{gathered}
(XQ,\; XP - YQ) = -2XQ, \quad (YP,\; XP - YQ) = 2YP \\
(XQ,\; YP) = XP - YQ.
\end{gathered}
\right.
\end{equation}

Bezeichnen wir $ZP$ und $ZQ$ mit $S_1$ und $S_2$, so bestehen Gleichungen von der Form:
\[
(T_i S_\varkappa) = \varepsilon_{i\varkappa} S_j + \gamma_{i\varkappa} V,
\]
wo $\varepsilon$ die Werthe $0, 1, -1$ haben kann. Die Identität:
\[
\bigl((T_i S_\varkappa)U\bigr) - (S_\varkappa T_i) = 0
\]
zeigt aber, dass $\gamma_{i\varkappa}$ verschwindet, folglich wird:
\hypertarget{lie-tg-II-de-Kap-23-Eq-41}{}
\begin{equation}\tag{41}
\left\{
\begin{gathered}
(ZP,\; XQ) = ZQ, \quad (ZP,\; XP - YQ) = ZP, \quad (ZP,\; YP) = 0 \\
(ZQ,\; XQ) = 0, \quad (ZQ,\; XP - YQ) = -ZQ, \quad (ZQ,\; YP) = ZP.
\end{gathered}
\right.
\end{equation}

\Folio{430}{Kapitel 23}{lie-II-later}{\PrintNumber{430}{430}}
In die Gleichung:
\[
(RU) = 2R + \Sigma \alpha_i T_i + \Sigma \beta_\varkappa S_\varkappa + \gamma U + \delta V
\]
führen wir:
\[
R + \frac{1}{2}(\Sigma \alpha_i T_i + \gamma U) + \frac{1}{3}\Sigma \beta_\varkappa S_\varkappa + \frac{1}{4}\delta V
\]
als neues $R$ ein und bekommen so: $(RU) = 2R$. Weiter ist: $(RV) = U + aV$, die Identität:
\[
\bigl((RV)U\bigr) - 2(VR) - 2(RV)
\Sic{2-K122}\]
zeigt aber, dass $a$ verschwindet, also ist: $(RV) = U$. Weiter haben wir:
\[
(RT_i) = \Sigma \lambda_i T_i + \Sigma \mu_\varkappa S_\varkappa + \nu U + \pi V,
\]
jedoch ergiebt sich aus der Identität:
\[
\bigl((RT_i)U\bigr) - 2(RT_i) = 0
\]
sofort: $(RT_i) = 0$. Es bestehen also die Relationen:
\hypertarget{lie-tg-II-de-Kap-23-Eq-42}{}
\begin{equation}\tag{42}
\left\{
\begin{gathered}
(RV) = U, \quad (RU) = 2R \\
(R,\; XQ) = (R,\; XP - YQ) = (R,\; YP) = 0
\end{gathered}
\right.
\end{equation}

Die Transformationen $P$ und $Q$ normiren wir so, dass:
\hypertarget{lie-tg-II-de-Kap-23-Eq-43}{}
\begin{equation}\tag{43}
(R,\; ZP) = P, \quad (R,\; ZQ) = Q
\end{equation}
wird. Sodann bilden wir die Identitäten:
\[
\bigl((RS_i)T_\varkappa\bigr) + \bigl((S_i T_\varkappa)R\bigr) + \bigl((T_\varkappa R)S_i\bigr) = 0,
\]
indem wir uns erinnern, dass $(RT_i) = 0$ und $(T_i S_\varkappa) = \varepsilon_{i\varkappa} S_j$ ist. Wir finden:
\hypertarget{lie-tg-II-de-Kap-23-Eq-44}{}
\begin{equation}\tag{44}
\left\{
\begin{gathered}
(P,\; XQ) = Q, \quad (P,\; XP - YQ) = P, \quad (P,\; YP) = 0 \\
(Q,\; XQ) = 0, \quad (Q,\; XP - YQ) = -Q, \quad (Q,\; YP) = P.
\end{gathered}
\right.
\end{equation}

Gerade so zeigen die Identitäten:
\begin{gather*}
\bigl((RS_\varkappa)V\bigr) + \bigl((S_\varkappa V)R\bigr) + \bigl((VR)S_\varkappa\bigr) = 0 \\
\bigl((RS_\varkappa)U\bigr) + \bigl((S_\varkappa U)R\bigr) + \bigl((UR)S_\varkappa\bigr) = 0,
\end{gather*}
dass die Relationen:
\hypertarget{lie-tg-II-de-Kap-23-Eq-45}{}
\begin{equation}\tag{45}
\left\{
\begin{gathered}
(PV) = ZP, \quad (QV) = ZQ \\
(PU) = P, \quad (QU) = Q
\end{gathered}
\right.
\end{equation}
stattfinden.

Die beiden Identitäten:
\[
\bigl((P,\; ZP)YP\bigr) = 0, \quad \bigl((P,\; ZP)XP - YQ\bigr) - 2(P,\; ZP) = 0
\]
lassen erkennen, dass in dem Ausdrucke:
\begin{gather*}
(P,\; ZP) = \alpha' \mathbin{.} XQ + \beta' \mathbin{.} (XP - YQ) + \gamma' \mathbin{.} YP + \\
+ \delta' \mathbin{.} ZP + \varepsilon' \mathbin{.} ZQ + \vartheta' \mathbin{.} U + \varkappa' \mathbin{.} V
\end{gather*}
\Folio{431}{Kapitel 23}{lie-II-later}{\PrintNumber{431}{431}}alle Coefficienten verschwinden, mit Ausnahme von $\gamma'$, dass also: $(P,\; ZP) = \gamma' \mathbin{.} YP$ ist. Ferner haben wir:
\begin{gather*}
\bigl((R,\; ZP)ZQ\bigr) + (VR) + \bigl((ZQ,\; R)ZP\bigr) = 0 \\
\bigl((P,\; ZP)XQ\bigr) + (ZQ,\; P) - (Q,\; ZP) = 0,
\end{gather*}
woraus folgt:
\[
(P,\; ZQ) - (Q,\; ZP) = U, \quad (P,\; ZQ) + (Q,\; ZP) = -\gamma'(XP - YQ)
\]
oder:
\begin{gather*}
(P,\; ZQ) = \frac{1}{2}U - \frac{1}{2}\gamma'(XP - YQ) \\
(Q,\; ZP) = -\frac{1}{2}U - \frac{1}{2}\gamma'(XP - YQ).
\end{gather*}

Aus der Identität:
\[
\bigl((P,\; ZP)ZQ\bigr) + (VP) + \bigl((ZQ,\; P)ZP\bigr) = 0
\]
ergiebt sich nunmehr:
\[
-\gamma' \mathbin{.} ZP - ZP - \frac{1}{2}ZP - \frac{1}{2}\gamma' \mathbin{.} ZP = 0
\]
also: $\gamma' = -1$, und die Identität:
\[
\bigl((Q,\; ZP)XQ\bigr) + (ZQ,\; Q) = 0
\]
liefert noch: $(Q,\; ZQ) = XQ$. Somit bestehen die Relationen:
\hypertarget{lie-tg-II-de-Kap-23-Eq-46}{}
\begin{equation}\tag{46}
\left\{
\begin{gathered}
(P,\; ZP) = -YP, \quad (P,\; ZQ) = \frac{1}{2}(XP - YQ) + \frac{1}{2}U \\
(Q,\; ZQ) = XQ, \quad (Q,\; ZP) = \frac{1}{2}(XP - YQ) - \frac{1}{2}U.
\end{gathered}
\right.
\end{equation}

Durch Bildung der Identität:
\[
\bigl((PR)U\bigr) - 3(PR) = 0
\]
bekommen wir sofort: $(PR) = 0$ und ebenso wird: $(QR) = 0$. Endlich finden wir noch aus der Identität:
\[
\bigl((R,\; ZP)Q\bigr) - \frac{1}{2}(XP - YQ - U,\; R) = 0
\]
die Relation: $(PQ) = R$. Also ist:
\hypertarget{lie-tg-II-de-Kap-23-Eq-47}{}
\begin{equation}\tag{47}
(PR) = (QR) = 0, \quad (PQ) = R.
\end{equation}

Damit sind alle Relationen zwischen den zehn infinitesimalen Transformationen von $G$ auf eine einfache kanonische Form gebracht.

Nun erzeugen die sieben infinitesimalen Transformationen:
\[
P, \quad Q, \quad R, \quad XQ, \quad XP - YQ, \quad YP, \quad U
\]
augenscheinlich eine siebengliedrige Untergruppe von $G$ und diese Untergruppe ist nach \mbox{\hyperlink{lie-tg-II-de-Thm-67}{Theorem~67}}, \mbox{\hyperlink{lie-tg-II-de-S-425}{S.~425}} durch eine Berührungstransformation der Ebene $x, z$ mit der Gruppe:
\begin{gather*}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2 r, \quad xp - yq, \quad yp + \frac{1}{2}y^2 r \\
xp + yq + 2zr
\end{gather*}
\Folio{432}{Kapitel 23}{lie-II-later}{\PrintNumber{432}{432}}ähnlich. Denken wir uns daher vermöge dieser Berührungstransformation in $G$ neue Veränderliche eingeführt, so wird:
\begin{gather*}
P = p, \quad Q = q + xr, \quad R = r, \quad U = xp + yq + 2zr \\
XQ = xq + \frac{1}{2}x^2 r, \quad XP - YQ = xp - yq, \quad YP = yp + \frac{1}{2}y^2 r.
\end{gather*}

Die neue Form: $\xi p + \eta q + \zeta r$, welche die Transformation $ZP$ in den neuen Veränderlichen erhält, bestimmt sich aus den Relationen:
\begin{gather*}
(P,\; ZP) = -\left(yp + \frac{1}{2}y^2 r\right), \quad (R,\; ZP) = p \\
(Q,\; ZP) = -(yq + zr), \quad (U,\; ZP) = ZP,
\end{gather*}
welche ergeben:
\begin{gather*}
\frac{\partial \xi}{\partial x} = -y, \quad \frac{\partial \eta}{\partial x} = 0, \quad \frac{\partial \zeta}{\partial x} = -\frac{1}{2}y^2 \\
\frac{\partial \xi}{\partial z} = 1, \quad \frac{\partial \eta}{\partial z} = \frac{\partial \zeta}{\partial z} = 0 \\
\frac{\partial \xi}{\partial y} + x\frac{\partial \xi}{\partial z} = \frac{\partial \eta}{\partial y} + x\frac{\partial \eta}{\partial z} + y = \frac{\partial \zeta}{\partial y} + x\frac{\partial \zeta}{\partial z} - \xi + z = 0 \\
x\frac{\partial \xi}{\partial x} + y\frac{\partial \xi}{\partial y} + 2z\frac{\partial \xi}{\partial z} = 2\xi, \quad x\frac{\partial \eta}{\partial x} + y\frac{\partial \eta}{\partial y} + 2z\frac{\partial \eta}{\partial z} = 2\eta \\
x\frac{\partial \zeta}{\partial x} + y\frac{\partial \zeta}{\partial y} + 2z\frac{\partial \zeta}{\partial z} = 3\zeta.
\end{gather*}

Wir finden hieraus:
\[
\xi = z - xy, \quad \eta = -\frac{1}{2}y^2, \quad \zeta = -\frac{1}{2}xy^2
\]
und mithin:
\[
ZP = (z - xy)p - \frac{1}{2}y^2 q - \frac{1}{2}xy^2 r.
\]
Ferner ist: $(ZP,\; XQ) = ZQ$, also:
\[
ZQ = \frac{1}{2}x^2 p + zq + xzr
\]
und endlich wird:
\[
(ZP,\; ZQ) = V = \left(xz - \frac{1}{2}x^2 y\right)p + \left(yz - \frac{1}{2}xy^2\right)q + \left(z^2 - \frac{1}{4}x^2 y^2\right)r.
\]
Unsre Gruppe $G$ hat demnach in den neuen Veränderlichen die Gestalt:
\hypertarget{lie-tg-II-de-Kap-23-Eq-48}{}
\begin{equation}\tag{48}
\boxed{
\begin{gathered}
p,\; q + xr,\; r,\; xq + \frac{1}{2}x^2 r,\; xp - yq,\; yp + \frac{1}{2}y^2 r \\
xp + yq + 2zr,\; (z - xy)p - \frac{1}{2}y^2 q - \frac{1}{2}xy^2 r,\; \frac{1}{2}x^2 p + zq + xzr \\
\left(xz - \frac{1}{2}x^2 y\right)p + \left(yz - \frac{1}{2}xy^2\right)q + \left(z^2 - \frac{1}{4}x^2 y^2\right)r
\end{gathered}
}
\end{equation}

Die infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-23-Eq-48}{(48)} lassen alle zehn die Pfaffsche Gleichung: $dz - ydx = 0$ invariant und sind daher infinitesimale Berührungstransformationen der Ebene $x, z$; ihre charakteristischen Functionen lauten nämlich, wenn von der Reihenfolge und von Zahlenfaktoren abgesehen wird, folgendermassen:
\Folio{433}{Kapitel 23}{lie-II-later}{\PrintNumber{433}{433}}\[
\boxed{\begin{gathered}
1, \quad x, \quad y, \quad z - \frac{1}{2}xy, \quad x^2, \quad xy, \quad y^2 \\
x\left(z - \frac{1}{2}xy\right), \quad y\left(z - \frac{1}{2}xy\right), \quad \left(z - \frac{1}{2}xy\right)^2
\end{gathered}}.
\]
Die Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-48}{(48)} ist demnach eine Gruppe von Berührungstransformationen der Ebene $x, z$ und zwar offenbar eine irreducible, denn sie enthält eine sechs- und eine siebengliedrige Untergruppe, welche beide irreducibel sind [die Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} auf \mbox{\hyperlink{lie-tg-II-de-S-419}{S.~419}} und die Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-36}{(36)} auf \mbox{\hyperlink{lie-tg-II-de-S-425}{S.~425}}].

Nunmehr können wir das Theorem aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{68} \gesperrt{\textit{Enthält eine Gruppe von Berührungstransformationen der Ebene $x, z$, deren infinitesimale Transformationen sich in der Umgebung des Werthsystems: $x = y = z = 0$ regulär verhalten, neun unabhängige infinitesimale Transformationen von der Form:}}
\begin{gather*}
p + \cdots, \quad q + \cdots, \quad r + \cdots, \\
xq + \cdots, \quad xp - yq + \cdots, \quad yp + \cdots \\
xp + yq + 2zr + \cdots, \quad zp + \cdots, \quad zq + \cdots
\end{gather*}
\gesperrt{\textit{und enthält sie keine infinitesimale Transformation von erster Ordnung in $x, y, z$, deren Glieder sich nicht aus\Sic{2-R5.11}:}}
\[
xq, \quad xp - yq, \quad yp, \quad zp, \quad zq, \quad xp + yq + 2zr
\]
\gesperrt{\textit{linear ableiten lassen, so ist sie zehngliedrig und enthält noch eine infinitesimale Transformation von zweiter Ordnung, welche die Form hat:}}
\[
xzp + yzq + z^2r + \cdots,
\]
\gesperrt{\textit{zugleich ist sie mit der irreducibeln Gruppe:}}
\begin{equation}\tag{48}
\boxed{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr, \quad (z - xy)p - \frac{1}{2}y^2q - \frac{1}{2}xy^2r, \quad \frac{1}{2}x^2p + zq + xzr \\
\left(xz - \frac{1}{2}x^2y\right)p + \left(yz - \frac{1}{2}xy^2\right)q + \left(z^2 - \frac{1}{4}x^2y^2\right)r
\end{gathered}}
\end{equation}
\gesperrt{\textit{von Berührungstransformationen der Ebene $x, z$ durch eine Berührungstransformation dieser Ebene ähnlich.}}

Fassen wir endlich die Ergebnisse des ganzen Kapitels zusammen, so erhalten wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{69} \gesperrt{\textit{Jede endliche continuirliche irreducible Gruppe von Berührungstransformationen der Ebene $x, z$ ist entweder sechs- oder sieben- oder zehngliedrig, sie ist durch eine \Folio{434}{Kapitel 24}{lie-II-later}{\PrintNumber{434}{434}}Berührungstransformation der Ebene $x, z$ entweder mit der Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-27}{(27)} auf \mbox{\hyperlink{lie-tg-II-de-S-419}{S.~419}} oder mit Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-36}{(36)} auf \mbox{\hyperlink{lie-tg-II-de-S-425}{S.~425}} oder endlich mit der Gruppe \hyperlink{lie-tg-II-de-Kap-23-Eq-48}{(48)} auf \mbox{\hyperlink{lie-tg-II-de-S-432}{S.~432}} ähnlich.}}\EDNote{fn104}{434}{*)}{Lie, Göttinger Nachrichten, Decbr. 1874; Theorie der Transformationsgruppen IV, V, Archiv for Mathematik, Christiania 1878 und 1879. Die Methode, welche in dem vorstehenden Kapitel zur Ableitung der Sätze benutzt wird, ist bereits in der an letzter Stelle genannten Abhandlung auseinandergesetzt.}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-II-de}{24}{Nähere Besprechung der irreducibeln Gruppen von Berührungstransformationen der Ebene.}{Kapitel 24. Nähere Besprechung der irreducibeln Gruppen von Berührungstransformationen der Ebene.}

Im vorigen Kapitel haben wir alle irreducibeln Gruppen von Berührungstransformationen der Ebene bestimmt und gefunden, dass es nur drei verschiedene Typen von solchen Gruppen giebt, nämlich einen sechsgliedrigen Typus, einen siebengliedrigen und einen zehngliedrigen. Jetzt wollen wir die drei Gruppen, welche wir im vorigen Kapitel als Repräsentanten dieser drei Typen gefunden haben, etwas näher besprechen. Wir untersuchen zunächst die Zusammensetzung der betreffenden Gruppen und erledigen die wichtigsten darauf bezüglichen Fragen: wir bestimmen die invarianten Untergruppen aller drei Gruppen und finden dabei insbesondere, dass die zehngliedrige Gruppe einfach ist. Hierher gehört auch noch die in einem späteren Paragraphen (in \mbox{\hyperlink{lie-tg-II-de-Par-111}{§~111}}) des Kapitels durchgeführte Bestimmung der grössten Untergruppen der zehngliedrigen. Ferner fragen wir nach den Differentialgleichungen niedrigster Ordnung, welche bei der zehngliedrigen Gruppe invariant bleiben. Endlich beschäftigen wir uns mit denjenigen Gruppen von Punkttransformationen, welche mit unsrer zehngliedrigen Gruppe von Berührungstransformationen der Ebene isomorph sind und dabei möglichst wenige Veränderliche enthalten.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{105}

In diesem Paragraphen bestimmen wir alle invarianten Untergruppen der drei irreducibeln Gruppen von Berührungstransformationen, welche wir im vorigen Kapitel gefunden haben. Wir beginnen mit der \textit{sechs}gliedrigen Gruppe:
\hypertarget{lie-tg-II-de-Kap-24-Eq-1}{}
\begin{equation}\tag{1}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r.
\end{equation}

Eine invariante Untergruppe $g$ von \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} enthält jedenfalls eine infinitesimale Transformation von der Gestalt:
\Folio{435}{Kapitel 24}{lie-II-later}{\PrintNumber{435}{435}}
\hypertarget{lie-tg-II-de-Kap-24-Eq-2}{}
\begin{equation}\tag{2}
\alpha p + \beta(q + xr) + \gamma r,
\end{equation}
denn aus jeder infinitesimalen Transformation von $g$, welche nicht die Form \hyperlink{lie-tg-II-de-Kap-24-Eq-2}{(2)} besitzt, ergiebt sich durch Combination mit $p$ oder $q + xr$ eine Transformation von der Form \hyperlink{lie-tg-II-de-Kap-24-Eq-2}{(2)}, welche $g$ angehört. Combiniren wir nun \hyperlink{lie-tg-II-de-Kap-24-Eq-2}{(2)} mit: $q + xr$ und mit: $p$, so finden wir, dass $g$ mit \hyperlink{lie-tg-II-de-Kap-24-Eq-2}{(2)} zugleich auch die beiden Transformationen: $\alpha r$ und: $\beta r$ enthält, und daraus können wir schliessen, dass $r$ unter allen Umständen in der invarianten Untergruppe $g$ vorkommt, im entgegengesetzten Falle müsste nämlich $\alpha = \beta = 0$ sein, es verschwände also auch $\gamma$, so dass $g$ gar keine infinitesimale Transformation von der Form \hyperlink{lie-tg-II-de-Kap-24-Eq-2}{(2)} und mithin überhaupt keine infinitesimale Transformation enthielte.

Offenbar erzeugt $r$ selbst eine eingliedrige invariante Untergruppe der sechsgliedrigen Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)}, es ist sogar eine ausgezeichnete infinitesimale Transformation derselben, da es mit allen Transformationen \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} vertauschbar ist (s. Abschn. I, S. 276).

Enthält die invariante Untergruppe $g$ von \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} ausser $r$ noch andere infinitesimale Transformationen, dann jedenfalls eine von der Form:
\hypertarget{lie-tg-II-de-Kap-24-Eq-3}{}
\begin{equation}\tag{3}
\alpha p + \beta(q + xr),
\end{equation}
denn jede von $r$ verschiedene Transformation, welche nicht die Form \hyperlink{lie-tg-II-de-Kap-24-Eq-2}{(3)}\Sic{2-K123} besitzt, liefert durch Combination mit $p$ oder $q + xr$ eine Transformation \hyperlink{lie-tg-II-de-Kap-24-Eq-2}{(2)}, in welcher $\alpha$ und $\beta$ nicht beide verschwinden. Combinirt man aber \hyperlink{lie-tg-II-de-Kap-24-Eq-3}{(3)} mit $xp - yq$, $xq + \frac{1}{2}x^2r$ und: $yp + \frac{1}{2}y^2r$, so kommt:
\[
\alpha p - \beta(q + xr), \quad \alpha(q + xr), \quad \beta p,
\]
also müssen $p$ und $q + xr$ beide in $g$ auftreten und wirklich ist: $p, q + xr, r$ eine invariante Untergruppe von \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)}.

Endlich könnte $g$ ausser $p, q + xr, r$ noch eine infinitesimale Transformation von der Form:
\hypertarget{lie-tg-II-de-Kap-24-Eq-4}{}
\begin{equation}\tag{4}
\lambda\left(xq + \frac{1}{2}x^2r\right) + \mu(xp - yq) + \nu\left(yp + \frac{1}{2}y^2r\right)
\end{equation}
enthalten, allein das ist unmöglich, denn durch Combination von \hyperlink{lie-tg-II-de-Kap-24-Eq-4}{(4)} mit: $xq + \frac{1}{2}x^2r$ u. s. w. würde sich sofort ergeben, dass $g$ alle drei infinitesimalen Transformationen: $xq + \frac{1}{2}x^2r$ u. s. w. enthielte, dass es also mit der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} zusammenfiele. Folglich giebt es in der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} keine andern invarianten Untergruppen als die beiden vorhin gefundenen:
\[
r; \quad p, \quad q + xr, \quad r.
\]

Wir kommen jetzt zu der siebengliedrigen Gruppe:
\hypertarget{lie-tg-II-de-Kap-24-Eq-5}{}
\begin{equation}\tag{5}
\left\{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr,
\end{gathered}\right.
\end{equation}
\Folio{436}{Kapitel 24}{lie-II-later}{\PrintNumber{436}{436}}welche aus der sechsgliedrigen \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} durch Hinzunahme der Transformation: $xp + yq + 2zr$ entsteht.

Da \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} augenscheinlich eine invariante Untergruppe der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)} ist und da von den beiden einzigen invarianten Untergruppen der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)}, nämlich von den beiden Gruppen:
\[
r; \quad p, \quad q + xr, \quad r
\]
dasselbe gilt, so brauchen wir nur noch diejenigen invarianten Untergruppen von \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)} aufzusuchen, welche nicht in der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} enthalten sind. Jede solche invariante Untergruppe von \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)} enthält, wenn sie $m$-gliedrig ist, eine $(m - 1)$-gliedrige Untergruppe, welche der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} angehört und in derselben invariant ist (vgl. Abschn. I, S. 211, Satz 7 und S.~264, Satz 10). Demnach kann es in der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)} höchstens zwei Arten von invarianten Untergruppen dieser Art geben, erstens zweigliedrige, deren infinitesimale Transformationen die Form:
\hypertarget{lie-tg-II-de-Kap-24-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{gathered}
r, \quad xp + yq + 2zr + \alpha p + \beta(q + xr) + \\
+ \gamma\left(xq + \frac{1}{2}x^2r\right) + \delta(xp - yq) + \varepsilon\left(yp + \frac{1}{2}y^2r\right)
\end{gathered}\right.
\end{equation}
besitzen, und zweitens viergliedrige von der Form:
\[
\left\{\begin{gathered}
p, \quad q + xr, \quad r, \quad xp + yq + 2zr + \\
+ \gamma'\left(xq + \frac{1}{2}x^2r\right) + \delta'(xp - yq) + \varepsilon'\left(yp + \frac{1}{2}y^2r\right).
\end{gathered}\right.
\]
Im ersten Falle würde man durch Combination mit $p$ und $q + xr$ zwei infinitesimale Transformationen von der Gestalt:
\begin{gather*}
p + \beta r + \gamma(q + xr) + \delta p \\
q + xr - \alpha r - \delta(q + xr) + \varepsilon p
\end{gather*}
finden, die sich bezüglich auf $\beta r$ und $-\alpha r$ reduciren müssten; da das unmöglich ist, so erkennen wir, dass es in der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)} keine zweigliedrige invariante Untergruppe von der Form \hyperlink{lie-tg-II-de-Kap-24-Eq-6}{(6)} giebt. Dagegen zeigt sich im zweiten Falle durch Combination mit: $xq + \frac{1}{2}x^2r$ u. s. w., dass $\gamma',\allowbreak{} \delta',\allowbreak{} \varepsilon'$ verschwinden müssen und dass:
\[
p, \quad q + xr, \quad r, \quad xp + yq + 2zr
\]
eine invariante Untergruppe von \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)} ist.

Hiermit sind alle invarianten Untergruppen von \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)} gefunden.

Endlich die zehngliedrige irreducible Berührungstransformationsgruppe:
\hypertarget{lie-tg-II-de-Kap-24-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr \\
(z - xy)p - \frac{1}{2}y^2q - \frac{1}{2}xy^2r, \quad zq + \frac{1}{2}x^2p + xzr \\
\left(xz - \frac{1}{2}x^2y\right)p + \left(yz - \frac{1}{2}xy^2\right)q + \left(z^2 - \frac{1}{4}x^2y^2\right)r
\end{gathered}\right.
\end{equation}
\Folio{437}{Kapitel 24}{lie-II-later}{\PrintNumber{437}{437}}enthält gar keine invariante Untergruppe. In einer solchen müsste nämlich, wie man sich leicht überzeugt, eine Transformation von der Form \hyperlink{lie-tg-II-de-Kap-24-Eq-2}{(2)} und also insbesondere die Transformation $r$ auftreten. Durch Combination von $r$ mit:
\[
(z - xy)p - \frac{1}{2}y^2q - \frac{1}{2}xy^2r \quad \text{u. s. w.}
\]
würden sich nunmehr: $p, q + xr$ und $xp + yq + 2zr$ ergeben und durch Combination dieser Transformationen mit: $(z - xy)p + \cdots$, u. s. w. alle noch übrigen Transformationen \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)}.

Die gewonnenen Ergebnisse liefern das wichtige

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{70} \gesperrt{\textit{Die zehngliedrige irreducible Gruppe:}}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr \\
(z - xy)p - \frac{1}{2}y^2q - \frac{1}{2}xy^2r, \quad zq + \frac{1}{2}x^2p + xzr \\
\left(xz - \frac{1}{2}x^2y\right)p + \left(yz - \frac{1}{2}xy^2\right)q + \left(z^2 - \frac{1}{4}x^2y^2\right)r
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{von Berührungstransformationen der Ebene $x, z$ ist \gesperrt{einfach}. Die siebengliedrige irreducible Gruppe:}}
\begin{equation}\tag{5}
\left\{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{enthält vier invariante Untergruppen, nämlich die sechsgliedrige irreducible:}}
\begin{equation}\tag{1}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r
\end{equation}
\gesperrt{\textit{und ausserdem noch die folgenden drei:}}
\begin{gather*}
p, \quad q + xr, \quad r, \quad xp + yq + 2zr; \\
p, \quad q + xr, \quad r; \\
r.
\end{gather*}
\gesperrt{\textit{Die sechsgliedrige irreducible Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} endlich enthält zwei invariante Untergruppen, nämlich:}}
\[
p, \quad q + xr, \quad r \qquad \text{\textit{und}} \qquad r.
\]

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{106}

Die drei Gruppen \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} sind irreducible Gruppen von Berührungstransformationen der Ebene $x, z$, sie lassen in Folge dessen weder die Schaar aller $\infty^2$ Punkte noch irgend eine Schaar:
\[
\psi(x, z, a, b) = 0
\]
von $\infty^2$ Curven der Ebene $x, z$ invariant. Es giebt daher sicher keine gewöhnliche Differentialgleichung zweiter Ordnung:
\[
\frac{d^2y}{dx^2} = \omega\left(x, z, \frac{dz}{dx}\right),
\Sic{2-K124}\]
\Folio{438}{Kapitel 24}{lie-II-later}{\PrintNumber{438}{438}}welche bei einer unsrer drei Gruppen invariant bleibt. Dagegen kann es möglicherweise gewöhnliche Differentialgleichungen dritter Ordnung geben, die unsre drei Gruppen gestatten.

Um die betreffenden Differentialgleichungen dritter Ordnung zu finden, betrachten wir $z$ als Function von $x$, $y$ aber als den Differentialquotienten von $z$ nach $x$ und erweitern die zehn infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} nach den Regeln des \mbox{\hyperlink{lie-tg-II-de-Kap-22}{Kapitels~22}} durch Hinzunahme der Differentialquotienten zweiter und dritter Ordnung von $z$. Wenden wir dabei die Abkürzungen:
\[
y = \frac{dz}{dx} = z', \quad \frac{d^2z}{dx^2} = z'', \quad \frac{d^3z}{dx^3} = z'''
\]
an, so erhalten wir die folgenden erweiterten infinitesimalen Transformationen:
\[
\begin{array}{@{}r@{\quad}c@{\quad}l@{}}
p & \text{liefert:} & \dfrac{\partial f}{\partial x} \\[1.8ex]
r & \text{,,} & \dfrac{\partial f}{\partial z} \\[1.8ex]
xr + q & \text{,,} & x\dfrac{\partial f}{\partial z} + \dfrac{\partial f}{\partial z'} \\[1.8ex]
\frac{1}{2}x^2r + xq & \text{,,} & \frac{1}{2}x^2\dfrac{\partial f}{\partial z} + x\dfrac{\partial f}{\partial z'} + \dfrac{\partial f}{\partial z''} \\[1.8ex]
xp - yq & \text{,,} & x\dfrac{\partial f}{\partial x} - z'\dfrac{\partial f}{\partial z'} - 2z''\dfrac{\partial f}{\partial z''} - 3z'''\dfrac{\partial f}{\partial z'''} \\[1.8ex]
yp + \frac{1}{2}y^2r & \text{,,} & z'\dfrac{\partial f}{\partial x} + \frac{1}{2}z'^2\dfrac{\partial f}{\partial z} - z''^2\dfrac{\partial f}{\partial z''} - 3z''z'''\dfrac{\partial f}{\partial z'''} \\[1.8ex]
xp + 2zr + yq & \text{,,} & x\dfrac{\partial f}{\partial x} + 2z\dfrac{\partial f}{\partial z} + z'\dfrac{\partial f}{\partial z'} - z'''\dfrac{\partial f}{\partial z'''}.
\end{array}
\]
Die übrigen drei erweiterten infinitesimalen Transformationen wollen wir ihrer Länge wegen nicht mit hinschreiben und nur bemerken, dass sie alle drei dem $z'''$ einen Zuwachs ertheilen, welcher den Faktor $z'''$ enthält und also zugleich mit $z'''$ verschwindet.

Die fünf ersten der obigen infinitesimalen Transformationen: $p$ u. s. w. erzeugen offenbar eine fünfgliedrige Gruppe, welche in jeder unsrer drei irreducibeln Gruppen enthalten ist. Durch die Erweiterung hat sich aus dieser Gruppe eine fünfgliedrige Gruppe in den fünf Veränderlichen $x, z, z', z'', z'''$ ergeben und zwar eine einfach transitive Gruppe, denn die Determinante ihrer fünf infinitesimalen Transformationen besitzt den nicht verschwindenden Werth $z'''$\Sic{2-K125}.
Hieraus ergiebt sich, dass die Gleichung: $z''' = 0$ die einzige Gleichung von der Form: $z''' = \chi(x,\allowbreak{} z,\allowbreak{} z',\allowbreak{} z'')$ ist, welche bei der bewussten fünfgliedrigen Gruppe invariant bleibt. Da nun: $z''' = 0$ auch die übrigen
\Folio{439}{Kapitel 24}{lie-II-later}{\PrintNumber{439}{439}}fünf erweiterten infinitesimalen Transformationen gestattet --- bei jeder derselben erhält ja $z'''$ einen Zuwachs, welcher mit $z'''$ zugleich verschwindet ---, so gestattet die Gleichung: $z''' = 0$ jede unsrer drei irreducibeln Gruppen und ist ausserdem die einzige Differentialgleichung dritter Ordnung, welche dies thut. Wir können hinzufügen, dass die zehngliedrige Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} die grösste continuirliche Gruppe von Berührungstransformationen ist, bei welcher die Differentialgleichung: $z''' = 0$ invariant bleibt. Die grösste continuirliche Gruppe von dieser Beschaffenheit ist nämlich, weil sie die zehngliedrige irreducible Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} umfasst, offenbar selbst irreducibel und ausserdem ist sie endlich\EDNote{fn105}{439}{*)}{Eine gewöhnliche Differentialgleichung zwischen $x$ und $z$, deren Ordnung grösser ist als zwei, gestattet niemals unendlich viele unabhängige infinitesimale Berührungstransformationen.}, sie kann also nach dem \mbox{\hyperlink{lie-tg-II-de-Thm-69}{Theoreme~69}}, \mbox{\hyperlink{lie-tg-II-de-S-433}{S.~433}} nicht mehr als zehn Parameter enthalten, das heisst, sie fällt mit der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} zusammen.

Demnach besteht das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{71} \gesperrt{\textit{Jede irreducible Gruppe von Berührungstransformationen der Ebene lässt nur eine einzige Differentialgleichung dritter Ordnung invariant. Hat man die Gruppe durch eine geeignete Berührungstransformation auf eine der drei Formen \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} gebracht (s. \mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}}), so erscheint die betreffende Differentialgleichung in der Gestalt:}}
\[
\frac{d^3z}{dx^3} = 0,
\]
\gesperrt{\textit{wo $x$ und $z$ Punktcoordinaten in der Ebene bedeuten. Insbesondere ist die zehngliedrige irreducible Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} die grösste continuirliche Gruppe von Berührungstransformationen der Ebene $x, z$, welche die angegebene Differentialgleichung invariant lässt.}}

Wir können das vorstehende Theorem auch folgendermassen aussprechen: Bei einer irreducibeln Gruppe von Berührungstransformationen der Ebene $x, z$ bleibt nur eine einzige Schaar von $\infty^3$ Curven der Ebene invariant; ist die Gruppe durch eine geeignete Berührungstransformation auf eine der drei Formen \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} gebracht (s. \mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}}), so lautet die Gleichung der betreffenden Schaar:
\[
z = a + 2bx + cx^2,
\]
die Schaar selbst besteht mithin aus allen den $\infty^3$ Kegelschnitten, welche die unendlich ferne Gerade in einunddemselben Punkte berühren, das heisst aus allen Kegelschnitten, welche ein (unendlich fernes) Linienelement gemein haben.

\Folio{440}{Kapitel 24}{lie-II-later}{\PrintNumber{440}{440}}
In einem späteren Paragraphen (\mbox{\hyperlink{lie-tg-II-de-Par-110}{§~110}}) gehen wir auf die Frage nach den invarianten Differentialgleichungen etwas genauer ein, werden uns aber dabei allerdings in der Hauptsache auf die zehngliedrige Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} beschränken.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{107}

Führt man in eine irreducible Gruppe von Berührungstransformationen der Ebene $x, z$ vermöge einer Berührungstransformation:
\[
\mathfrak{z} = \gamma(z, x, y), \quad \mathfrak{x} = \alpha(z, x, y), \quad \mathfrak{y} = \beta(z, x, y)
\]
die neuen Veränderlichen $\mathfrak{z},\allowbreak{} \mathfrak{x},\allowbreak{} \mathfrak{y}$ ein, so erhält man natürlich eine irreducible Gruppe von Berührungstransformationen der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$. Es giebt nun eine gewisse Berührungstransformation, welche unsre zehngliedrige irreducible Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} auf eine andere sehr bemerkenswerthe einfache Form bringt.

Die betreffende Berührungstransformation ist durch die Gleichung:
\[
4\mathfrak{x}(z - \mathfrak{z}) + x^2 = 0
\]
definirt, aus welcher wir nach den Regeln von \mbox{\hyperlink{lie-tg-II-de-Kap-1}{Kapitel~1}}, \mbox{\hyperlink{lie-tg-II-de-S-10}{S.~10}} als Gleichungen der Berührungstransformation die folgenden finden:
\hypertarget{lie-tg-II-de-Kap-24-Eq-8}{}
\begin{equation}\tag{8}
\left\{
\begin{aligned}
z &= \mathfrak{z} + \mathfrak{x}\mathfrak{y} \\
x &= 2\mathfrak{x} \cdot \sqrt{-\mathfrak{y}} \\
y &= -\sqrt{-\mathfrak{y}}.
\end{aligned}
\right.
\end{equation}
Offenbar wird:
\[
dz - ydx = d\mathfrak{z} - \mathfrak{y}d\mathfrak{x},
\]
also hat $\varrho$ den Werth $1$ und man erhält daher die charakteristischen Functionen derjenigen infinitesimalen Transformationen, in welche die infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-24-Eq-8}{(8)} übergehen, wenn man in die charakteristischen Functionen:
\[
1,\; x,\; y,\; x^2,\; xy,\; y^2,\; z - \frac{1}{2}xy,\; x(z - \frac{1}{2}xy),\; y(z - \frac{1}{2}xy),\; (z - \frac{1}{2}xy)^2
\]
der Transformationen \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} die neuen Veränderlichen $\mathfrak{z},\allowbreak{} \mathfrak{x},\allowbreak{} \mathfrak{y}$ einführt. Thut man das, so bekommt man nach Weglassung des unwesentlichen Faktors $\sqrt{-1}$ die nachstehenden charakteristischen Functionen:
\hypertarget{lie-tg-II-de-Kap-24-Eq-9}{}
\begin{equation}\tag{9}
\left\{
\begin{gathered}
1, \quad \mathfrak{z}\sqrt{\mathfrak{y}}, \quad \sqrt{\mathfrak{y}}, \quad \mathfrak{x}^2\mathfrak{y}, \quad \mathfrak{x}\mathfrak{y}, \quad \mathfrak{y}, \quad \mathfrak{z} \\
\mathfrak{x}\mathfrak{z}\sqrt{\mathfrak{y}}, \quad \mathfrak{z}\sqrt{\mathfrak{y}}, \quad \mathfrak{z}^2.
\end{gathered}
\right.
\Sic{2-K126}\end{equation}
Das also ist die Form, welche die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} in den neuen Veränderlichen $\mathfrak{z},\allowbreak{} \mathfrak{x},\allowbreak{} \mathfrak{y}$ annimmt.

Von Interesse ist es, die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-9}{(9)} als eine Gruppe von homogenen Berührungstransformationen in vier Veränderlichen: $x_1, x_2,$
\Folio{441}{Kapitel 24}{lie-II-later}{\PrintNumber{441}{441}}$p_1, p_2$ zu schreiben. Um das zu erreichen, brauchen wir blos zu setzen:
\[
\mathfrak{x} = x_1, \quad \mathfrak{z} = x_2, \quad \mathfrak{y} = -\frac{p_1}{p_2}
\]
und ausserdem jede einzelne der charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-24-Eq-9}{(9)} mit $p_2$ zu multipliciren (vgl. \mbox{\hyperlink{lie-tg-II-de-S-273}{S.~273}}, Satz 10). Auf diese Weise finden wir die folgende Gruppe von homogenen Berührungstransformationen:
\hypertarget{lie-tg-II-de-Kap-24-Eq-10}{}
\begin{equation}\tag{10}
\left\{
\begin{gathered}
p_1, \quad x_1 p_1, \quad x_1^2 p_1, \quad p_2, \quad x_2 p_2, \quad x_2^2 p_2, \\
\sqrt{p_1 p_2}, \quad x_1\sqrt{p_1 p_2}, \quad x_2\sqrt{p_1 p_2}, \quad x_1 x_2\sqrt{p_1 p_2},
\end{gathered}
\right.
\end{equation}
in deren Form eine gewisse Symmetrie zu Tage tritt.

Die Curvenschaar:
\[
z = a + 2bx + cx^2,
\]
welche bei der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} invariant bleibt, verwandelt sich natürlich bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-24-Eq-8}{(8)} in eine bei der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-9}{(9)} invariante Curvenschaar. Wollen wir die Gleichung dieser neuen Curvenschaar finden, so haben wir auf die beiden Gleichungen:
\[
z = a + 2bx + cx^2, \quad y = 2b + 2cx
\]
die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-24-Eq-8}{(8)} auszuführen und aus den entstehenden beiden Gleichungen:
\begin{gather*}
\mathfrak{z} + \mathfrak{x}\mathfrak{y} = a + 4b\mathfrak{x}\sqrt{-\mathfrak{y}} - 4c\mathfrak{x}^2\mathfrak{y} \\
-\sqrt{-\mathfrak{y}} = 2b + 4c\mathfrak{x}\sqrt{-\mathfrak{y}}
\end{gather*}
das $\mathfrak{y}$ zu entfernen. Wir finden:
\hypertarget{lie-tg-II-de-Kap-24-Eq-11}{}
\begin{equation}\tag{11}
4c\mathfrak{x}\mathfrak{z} + 4(b^2 - ac)\mathfrak{x} + \mathfrak{z} - a = 0,
\end{equation}
eine Gleichung, die alle Kegelschnitte darstellt, welche durch zwei gewisse (unendlich ferne) Punkte gehen.

Es versteht sich von selbst, dass die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-9}{(9)} die grösste continuirliche Gruppe von Berührungstransformationen ist, welche die Curvenschaar \hyperlink{lie-tg-II-de-Kap-24-Eq-11}{(11)} invariant lässt.

Wir wollen schliesslich vermittelst der Punkttransformation:
\hypertarget{lie-tg-II-de-Kap-24-Eq-12}{}
\begin{equation}\tag{12}
\mathfrak{z} = z - ix, \quad \mathfrak{x} = z + ix
\end{equation}
der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ die beiden Punkte, durch welche die $\infty^3$ Kegelschnitte \hyperlink{lie-tg-II-de-Kap-24-Eq-11}{(11)} gehen, in die beiden unendlich fernen Kreispunkte verlegen. Dabei geht die Curvenschaar \hyperlink{lie-tg-II-de-Kap-24-Eq-11}{(11)} in die Schaar aller $\infty^3$ Kreise:
\hypertarget{lie-tg-II-de-Kap-24-Eq-13}{}
\begin{equation}\tag{13}
4c(x^2 + z^2) + 4(b^2 - ac)(z + ix) + z - ix - a = 0
\end{equation}
der Ebene $x, z$ über.

\Folio{442}{Kapitel 24}{lie-II-later}{\PrintNumber{442}{442}}
Um die zehngliedrige Gruppe von Berührungstransformationen zu finden, bei welcher die Schaar \hyperlink{lie-tg-II-de-Kap-24-Eq-13}{(13)} invariant bleibt, haben wir die Punkttransformation \hyperlink{lie-tg-II-de-Kap-24-Eq-12}{(12)} zu erweitern (vgl. \mbox{\hyperlink{lie-tg-II-de-S-3}{S.~3}}) und die so erhaltene Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-24-Eq-14}{}
\begin{equation}\tag{14}
\left\{
\begin{gathered}
\mathfrak{z} = z - ix, \quad \mathfrak{x} = z + ix \\
\mathfrak{y} = \frac{y - i}{y + i}
\end{gathered}
\right.
\end{equation}
auf die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-9}{(9)} auszuführen. Da nun vermöge \hyperlink{lie-tg-II-de-Kap-24-Eq-14}{(14)} die Gleichung besteht:
\[
d\mathfrak{z} - \mathfrak{y}d\mathfrak{x} = \frac{2i}{y + i}(dz - ydx),
\]
so brauchen wir (vgl. \mbox{\hyperlink{lie-tg-II-de-S-276}{S.~276}}, \mbox{\hyperlink{lie-tg-II-de-Thm-45}{Theorem~45}}) blos die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-24-Eq-14}{(14)} auf die charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-24-Eq-9}{(9)} auszuführen und sodann jede dieser Functionen mit $(y + i)$ zu multipliciren; den Faktor $\frac{1}{2i}$ können wir natürlich weglassen. Auf diese Weise erhalten wir aus der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-9}{(9)} die folgende neue Gruppe von Berührungstransformationen:
\hypertarget{lie-tg-II-de-Kap-24-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
y + i,\; (z + ix)\sqrt{y^2 + 1},\; \sqrt{y^2 + 1},\; (z + ix)^2(y - i),\; (z + ix)(y - i) \\
y - i,\; (z - ix)(y + i),\; (z^2 + x^2)\sqrt{y^2 + 1},\; (z - ix)\sqrt{1 + y^2},\; (z - ix)^2(y + i).
\end{gathered}
\right.
\end{equation}
An Stelle der zehn imaginären infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-24-Eq-15}{(15)} können wir natürlich auch die zehn reellen Transformationen:
\hypertarget{lie-tg-II-de-Kap-24-Eq-15p}{}
\begin{equation}\tag{15$'$}
\left\{
\begin{gathered}
1,\; y,\; z - xy,\; x + zy,\; 2zx + (z^2 - x^2)y,\; z^2 - x^2 - 2xzy \\
\sqrt{y^2 + 1},\; x\sqrt{y^2 + 1},\; z\sqrt{y^2 + 1},\; (x^2 + z^2)\sqrt{y^2 + 1}
\end{gathered}
\right.
\end{equation}
setzen.

Es versteht sich von selbst, dass \hyperlink{lie-tg-II-de-Kap-24-Eq-15p}{$(15')$} die grösste continuirliche Gruppe von Berührungstransformationen ist, welche die Schaar \hyperlink{lie-tg-II-de-Kap-24-Eq-13}{(13)} aller Kreise der Ebene $x, z$ invariant lässt.

Auch die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-15p}{$(15')$} werden wir als eine Gruppe von homogenen Berührungstransformationen schreiben. Setzen wir:
\[
x = x_1, \quad z = x_2, \quad y = \frac{-p_1}{p_2},
\]
so erhalten die charakteristischen Functionen der betreffenden Gruppe von homogenen Berührungstransformationen die Gestalt:
\hypertarget{lie-tg-II-de-Kap-24-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
p_1, \quad p_2, \quad x_1 p_2 - x_2 p_1, \quad x_1 p_1 + x_2 p_2 \\
(x_1^2 - x_2^2)p_1 + 2x_1 x_2 p_2, \quad 2x_1 x_2 p_1 + (x_2^2 - x_1^2)p_2 \\
\sqrt{p_1^2 + p_2^2},\; x_1\sqrt{p_1^2 + p_2^2},\; x_2\sqrt{p_1^2 + p_2^2},\; (x_1^2 + x_2^2)\sqrt{p_1^2 + p_2^2}.
\end{gathered}
\right.
\end{equation}
\Folio{443}{Kapitel 24}{lie-II-later}{\PrintNumber{443}{443}}Von diesen Transformationen sind die ersten beiden infinitesimale \textit{Translationen} der Ebene $x_1, x_2$; die drei ersten erzeugen die Gruppe aller Bewegungen, die vier ersten die Gruppe aller Aehnlichkeitstransformationen dieser Ebene; die sechs ersten erzeugen die grösste continuirliche Gruppe von Punkttransformationen der Ebene $x_1, x_2$, bei welcher Kreise in Kreise übergehen (die grösste endliche Gruppe von conformen Punkttransformationen); endlich ist $\sqrt{p_1^2 + p_2^2}$ eine infinitesimale Paralleltransformation.

Die Hauptergebnisse des gegenwärtigen Paragraphen zusammenfassend, können wir das Theorem aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{72} \gesperrt{\textit{Es giebt in der Ebene $\infty^{10}$ Berührungstransformationen, welche Kreise in Kreise überführen. Der Inbegriff dieser Transformationen bildet eine irreducible Gruppe von Berührungstransformationen, welche in keiner grösseren endlichen continuirlichen Gruppe von Berührungstransformationen steckt. Mit der betreffenden Gruppe ist jede zehngliedrige irreducible Gruppe von Berührungstransformationen der Ebene durch eine Berührungstransformation ähnlich und darunter insbesondere diejenige zehngliedrige Gruppe von Berührungstransformationen, welche die Schaar aller $\infty^3$ Kegelschnitte mit einem gemeinsamen Linienelement invariant lässt.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{108}

Schon im vorigen Kapitel haben wir den Umstand benutzt, dass jede Gruppe von Berührungstransformationen der Ebene auch als eine Gruppe von Punkttransformationen des dreifach ausgedehnten Raumes aufgefasst werden kann. Wir werden von jetzt ab in der Hauptsache diese letztere Auffassung bei der Untersuchung der irreducibeln Gruppen von Berührungstransformationen der Ebene zu Grunde legen. Dabei gehen wir aber wieder von den im vorigen Kapitel gefundenen Formen dieser Gruppen aus, also von den drei Gruppen: \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)} und \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} auf \mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}}.

In den eben genannten drei irreducibeln Gruppen von Berührungstransformationen der Ebene $x, z$ deuten wir die Grössen $x, z, y$ als Punktcoordinaten eines dreifach ausgedehnten Raumes, dann erscheinen diese Gruppen als Gruppen von Punkttransformationen des Raumes $x, z, y$ und zwar als solche Gruppen, welche die Gleichung:
\[ dz - ydx = 0, \]
nicht aber eine von derselben verschiedene Pfaffsche Gleichung:
\[ \alpha(x, z, y)dx + \gamma(x, z, y)dz + \beta(x, z, y)dy = 0 \]
invariant lassen (s. \mbox{\hyperlink{lie-tg-II-de-S-393}{S.~393}}, Satz 3).

\Folio{444}{Kapitel 24}{lie-II-later}{\PrintNumber{444}{444}}
Sind nun diese drei Gruppen von Punkttransformationen des Raumes $x, z, y$ primitiv oder sind sie es nicht?

Eine Schaar von $\infty^1$ Flächen: $\varphi(x,\allowbreak{} z,\allowbreak{} y) = \mathrm{const.}$ des Raumes $x, z, y$ kann bei keiner unsrer drei Gruppen invariant bleiben, zugleich mit der Flächenschaar würde nämlich auch die von der Gleichung: $dz - ydx = 0$ verschiedene Pfaffsche Gleichung: $d\varphi = 0$ invariant bleiben und das ist ausgeschlossen.

Wenn daher eine unsrer Gruppen imprimitiv ist, so lässt sie jedenfalls keine Schaar von $\infty^1$ Flächen sondern nur eine Schaar von $\infty^2$ Curven des Raumes $x, z, y$ invariant. Für die sechsgliedrige und die siebengliedrige Gruppe können wir sofort eine derartige Curvenschaar angeben, denn beide enthalten nach \mbox{\hyperlink{lie-tg-II-de-Thm-70}{Theorem~70}}, \mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}} die eingliedrige invariante Untergruppe $r$ und lassen infolgedessen die Gleichung:
\[ \frac{\partial f}{\partial z} = 0 \]
oder, was auf dasselbe hinauskommt, die Curvenschaar: $x = \mathrm{const.}$, $y = \mathrm{const.}$ invariant. Beide Gruppen sind daher imprimitiv, die sechsgliedrige ist sogar systatisch, denn $r$ ist, wie schon auf \mbox{\hyperlink{lie-tg-II-de-S-435}{S.~435}} gesagt wurde, eine ausgezeichnete infinitesimale Transformation der sechsgliedrigen (vgl. Abschnitt I, S. 510, Satz 3).

Liesse die sechsgliedrige Gruppe noch eine andere von der Schaar: $x = \mathrm{const.}$, $y = \mathrm{const.}$ verschiedene Schaar von $\infty^2$ Curven invariant, so müsste sie eine von: $\frac{\partial f}{\partial z} = 0$ verschiedene lineare partielle Differentialgleichung:
\[ \lambda(x, z, y)\frac{\partial f}{\partial x} + \nu(x, z, y)\frac{\partial f}{\partial z} + \mu(x, z, y)\frac{\partial f}{\partial y} = 0 \]
invariant lassen, dann aber bliebe zugleich das System der beiden Gleichungen:
\[ \frac{\partial f}{\partial z} = 0, \qquad \lambda\frac{\partial f}{\partial x} + \mu\frac{\partial f}{\partial y} = 0 \]
invariant und demnach auch die Pfaffsche Gleichung:
\[ \mu dx - \lambda dy = 0, \]
in welcher $\lambda$ und $\mu$ nicht beide gleich Null wären. Das ist nach \mbox{\hyperlink{lie-tg-II-de-S-393}{S.~393}}, Satz 3 ausgeschlossen, also giebt es ausser der Schaar: $x = \mathrm{const.}$, $y = \mathrm{const.}$ keine Schaar von $\infty^2$ Curven, welche bei der sechsgliedrigen Gruppe invariant bleibt. Für die siebengliedrige Gruppe, in welcher ja die sechsgliedrige als Untergruppe enthalten ist, gilt natürlich dasselbe.

Endlich die zehngliedrige Gruppe, von welcher wieder die \Folio{445}{Kapitel 24}{lie-II-later}{\PrintNumber{445}{445}}siebengliedrige eine Untergruppe ist, lässt nicht einmal die Curvenschaar: $x = \mathrm{const.}$, $y = \mathrm{const.}$ invariant, da sie augenscheinlich die Gleichung $\frac{\partial f}{\partial z} = 0$ nicht invariant lässt, sie ist also primitiv.

Wir können daher sagen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{73} \gesperrt{\textit{Fasst man die drei Gruppen: \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} auf \mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}}, welche irreducible Gruppen von Berührungstransformationen der Ebene $x, z$ sind, als Gruppen von Punkttransformationen des dreifach ausgedehnten Raumes $x, z, y$ auf, so ist nur die zehngliedrige Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} primitiv, die beiden andern dagegen sind imprimitiv, die sechsgliedrige sogar systatisch. Die sechsgliedrige und die siebengliedrige Gruppe lassen beide die Schaar der $\infty^2$ Curven: $x = \mathrm{const.}$, $y = \mathrm{const.}$ invariant, es giebt aber keine andere Schaar von $\infty^2$ Curven und insbesondere auch keine Schaar von $\infty^1$ Flächen, welche bei einer dieser beiden Gruppen invariant bleibt.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{109}

Als Gruppen von Berührungstransformationen der Ebene $x, z$ liessen unsre drei Gruppen die Schaar der $\infty^3$ Curven:
\[ z = a + 2bx + cx^2 \]
invariant. Da nun jeder Curve: $z = \varphi(x)$ der Ebene $x, z$ eine Curve des Raumes $x, z, y$ entspricht, welche die Pfaffsche Gleichung:
\[ dz - ydx = 0 \]
befriedigt, nämlich die Curve: $z = \varphi(x)$, $y = \varphi'(x)$, so müssen unsre drei Gruppen, als Gruppen des Raumes $x, z, y$ aufgefasst, die Schaar der $\infty^3$ Integralcurven:
\hypertarget{lie-tg-II-de-Kap-24-Eq-17}{}
\begin{equation}\tag{17}
z = a + 2bx + cx^2, \qquad y = 2b + 2cx
\end{equation}
der Pfaffschen Gleichung: $dz - ydx = 0$ invariant lassen.

Da die Gleichungen \hyperlink{lie-tg-II-de-Kap-24-Eq-17}{(17)} sich auch schreiben lassen:
\hypertarget{lie-tg-II-de-Kap-24-Eq-17p}{}
\begin{equation}\tag{17$'$}
z - \frac{1}{2}xy = a + bx, \qquad \frac{1}{2}y = b + cx,
\end{equation}
so liegt es nahe, an Stelle von $x, z, y$ durch die Transformation:
\hypertarget{lie-tg-II-de-Kap-24-Eq-18}{}
\begin{equation}\tag{18}
x_1 = x, \qquad z_1 = z - \frac{1}{2}xy, \qquad y_1 = \frac{1}{2}y
\end{equation}
die neuen Veränderlichen $x_1, z_1, y_1$ einzuführen. Auf diese Weise erhalten wir an Stelle von \hyperlink{lie-tg-II-de-Kap-24-Eq-17}{(17)} die linearen Gleichungen:
\hypertarget{lie-tg-II-de-Kap-24-Eq-19}{}
\begin{equation}\tag{19}
z_1 = a + bx_1, \qquad y_1 = b + cx_1,
\end{equation}
welche, wenn $x_1, z_1, y_1$ als rechtwinklige Coordinaten eines dreifach ausgedehnten Raumes aufgefasst werden, eine Schaar von $\infty^3$ Geraden des betreffenden Raumes darstellen. Selbstverständlich sind diese $\infty^3$
\Folio{446}{Kapitel 24}{lie-II-later}{\PrintNumber{446}{446}}Geraden sämmtlich Integralcurven derjenigen Pfaffschen Gleichung, welche aus: $dz - ydx = 0$ durch Einführung von $x_1, y_1, z_1$ entsteht, also Integralcurven der Pfaffschen Gleichung:
\hypertarget{lie-tg-II-de-Kap-24-Eq-20}{}
\begin{equation}\tag{20}
dz_1 + x_1 dy_1 - y_1 dx_1 = 0.
\end{equation}

In den neuen Veränderlichen $x_1, z_1, y_1$ erhalten wir an Stelle unsrer drei Gruppen \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} (\mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}}) der Reihe nach die folgenden Gruppen von Punkttransformationen des Raumes $x_1, z_1, y_1$:
\hypertarget{lie-tg-II-de-Kap-24-Eq-21}{}
\begin{equation}\tag{21}
\boxed{p_1 - y_1 r_1, \quad q_1 + x_1 r_1, \quad r_1, \quad x_1 q_1, \quad x_1 p_1 - y_1 q_1, \quad y_1 p_1}
\end{equation}
\hypertarget{lie-tg-II-de-Kap-24-Eq-22}{}
\begin{equation}\tag{22}
\boxed{
\begin{gathered}
p_1 - y_1 r_1, \quad q_1 + x_1 r_1, \quad r_1, \quad x_1 q_1, \quad x_1 p_1 - y_1 q_1, \quad y_1 p_1 \\
x_1 p_1 + y_1 q_1 + 2z_1 r_1
\end{gathered}
}
\end{equation}
\hypertarget{lie-tg-II-de-Kap-24-Eq-23}{}
\begin{equation}\tag{23}
\boxed{
\begin{gathered}
p_1 - y_1 r_1,\; q_1 + x_1 r_1,\; r_1,\; x_1 q_1,\; x_1 p_1 - y_1 q_1,\; y_1 p_1,\; x_1 p_1 + y_1 q_1 + 2z_1 r_1 \\
z_1 p_1 - y_1(x_1 p_1 + y_1 q_1 + z_1 r_1), \quad z_1 q_1 + x_1(x_1 p_1 + y_1 q_1 + z_1 r_1) \\
z_1(x_1 p_1 + y_1 q_1 + z_1 r_1)
\end{gathered}
}
\end{equation}
Dieselben lassen natürlich die Pfaffsche Gleichung:
\begin{equation}\tag{20}
dz_1 + x_1 dy_1 - y_1 dx_1 = 0
\end{equation}
invariant, nicht aber eine von derselben verschiedene Pfaffsche Gleichung:
\[ \lambda(x_1, y_1, z_1)dx_1 + \mu(x_1, y_1, z_1)dy_1 + \nu(x_1, y_1, z_1)dz_1 = 0, \]
ausserdem lassen sie die Schaar der $\infty^3$ Geraden:
\begin{equation}\tag{19}
z_1 = a + bx_1, \qquad y_1 = b + cx_1
\end{equation}
invariant.

Durch jeden Punkt des Raumes $x_1, y_1, z_1$ gehen offenbar genau $\infty^1$ verschiedene Gerade der Schaar \hyperlink{lie-tg-II-de-Kap-24-Eq-19}{(19)}; da nun alle Geraden der Schaar \hyperlink{lie-tg-II-de-Kap-24-Eq-19}{(19)} die in $dx_1, dy_1, dz_1$ lineare und homogene Gleichung \hyperlink{lie-tg-II-de-Kap-24-Eq-20}{(20)} befriedigen, so erkennt man sofort, dass die $\infty^1$ Geraden der Schaar \hyperlink{lie-tg-II-de-Kap-24-Eq-19}{(19)}, welche durch einen beliebig gewählten Punkt $x_1, y_1, z_1$ gehen, stets in einer und derselben Ebene liegen. Andrerseits überzeugt man sich leicht, dass in jeder Ebene des Raumes $x_1, y_1, z_1$ auch genau $\infty^1$ verschiedene Gerade der Schaar \hyperlink{lie-tg-II-de-Kap-24-Eq-19}{(19)} liegen und dass diese $\infty^1$ Geraden immer durch einen Punkt\Sic{2-K127} der betreffenden Ebene gehen. Die Schaar der $\infty^3$ Geraden \hyperlink{lie-tg-II-de-Kap-24-Eq-19}{(19)} ordnet demnach jedem Punkte des Raumes $x_1, y_1, z_1$ eine hindurchgehende Ebene eindeutig zu und jeder Ebene dieses Raumes einen darin liegenden Punkt. Nun führt jede Transformation, welche einer der drei Gruppen \hyperlink{lie-tg-II-de-Kap-24-Eq-21}{(21)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-22}{(22)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} angehört,
\Folio{447}{Kapitel 24}{lie-II-later}{\PrintNumber{447}{447}}jeden Punkt des Raumes $x_1, z_1, y_1$ wieder in einen Punkt über und jede Gerade der Schaar \hyperlink{lie-tg-II-de-Kap-24-Eq-19}{(19)} wieder in eine Gerade dieser Schaar, sie muss daher auch die einem beliebigen Punkte zugeordnete durch ihn hindurchgehende Ebene wieder in eine Ebene verwandeln und in Folge dessen überhaupt jede Ebene wieder in eine Ebene. Hieraus geht hervor, dass die drei Gruppen \hyperlink{lie-tg-II-de-Kap-24-Eq-21}{(21)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-22}{(22)}, \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} sämmtlich Untergruppen der allgemeinen projectiven Gruppe des Raumes $x_1, z_1, y_1$ sind. Wir hätten das allerdings auch schon den infinitesimalen Transformationen unsrer Gruppen ansehen können, denn die sind alle projectiv (Abschnitt I, S. 554 f.).

Dreifach unendliche Geradenschaaren von der Beschaffenheit der oben gefundenen Schaar \hyperlink{lie-tg-II-de-Kap-24-Eq-19}{(19)} hat zuerst \textit{Möbius} betrachtet und als „Nullsysteme“ in die Wissenschaft eingeführt; später hat sie besonders \textit{Chasles} verwerthet. Von \textit{Plücker} wurde für eine solche Geradenschaar die Bezeichnung „linearer Liniencomplex“ eingeführt, wofür man auch kürzer sagt „linearer Complex“.

\textit{Plücker} zeigte, dass der allgemeinste lineare Complex durch die allgemeinste lineare homogene Gleichung zwischen den nach ihm benannten sechs Liniencoordinaten dargestellt wird. Als Coordinaten einer geraden Linie des Raumes $x_1, y_1, z_1$ wählte er die sechs Grössen:
\begin{gather*}
x_1 - x_2, \quad y_1 - y_2, \quad z_1 - z_2 \\
x_1 y_2 - y_1 x_2, \quad y_1 z_2 - z_1 y_2, \quad z_1 x_2 - x_1 z_2,
\Sic{2-K128}\end{gather*}
wo $x_1, y_1, z_1$ und $x_2, y_2, z_2$ zwei beliebige Punkte auf der betreffenden Geraden sind. Lässt man nun insbesondere die drei Grössen $x_2, y_2, z_2$ bezüglich von $x_1, y_1, z_1$ unendlich wenig verschieden sein, so kommt man auf die Liniencoordinaten:
\[ dx_1, \quad dy_1, \quad dz_1, \quad x_1 dy_1 - y_1 dx_1, \quad y_1 dz_1 - z_1 dy_1, \quad z_1 dx_1 - x_1 dz_1. \]
Eine homogene Gleichung ersten Grades zwischen diesen Grössen, also eine Gleichung von der Form:
\begin{gather*}
Adx_1 + Bdy_1 + Cdz_1 + D(x_1 dy_1 - y_1 dx_1) + \\
+ E(y_1 dz_1 - z_1 dy_1) + F(z_1 dx_1 - x_1 dz_1) = 0
\end{gather*}
mit constanten Coefficienten stellt dann den allgemeinsten linearen Complex des Raumes $x_1, y_1, z_1$ dar. Wir sehen hieraus, dass es in dem dreifach ausgedehnten Raume $x_1, y_1, z_1$ gerade $\infty^5$ verschiedene lineare Complexe giebt. Andrerseits bemerken wir, dass die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-24-Eq-20}{(20)} einen gewissen linearen Complex darstellt; es ist das offenbar derjenige, welcher von den $\infty^3$ Geraden \hyperlink{lie-tg-II-de-Kap-24-Eq-19}{(19)} gebildet wird.

Bei einer projectiven Transformation des Raumes $x_1, y_1, z_1$ geht selbstverständlich jeder lineare Complex dieses Raumes in einen linearen
\Folio{448}{Kapitel 24}{lie-II-later}{\PrintNumber{448}{448}}Complex über. Da es nun in dem Raume $x_1, y_1, z_1$ gerade $\infty^{15}$ projective Transformationen giebt, aber nur $\infty^5$ lineare Complexe, so folgt, dass jeder lineare Complex mindestens $\infty^{10}$ projective Transformationen zulässt (vgl. Abschnitt I, S. 482, Satz 10). Die obigen Entwickelungen bestätigen das, denn sie zeigen, dass der lineare Complex:
\begin{equation}\tag{20}
dz_1 + x_1 dy_1 - y_1 dx_1 = 0
\end{equation}
die zehngliedrige projective Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} gestattet.

Wir könnten aus der Liniengeometrie als bekannt voraussetzen, dass jeder lineare Complex, der nicht aus allen Geraden besteht, die eine feste Gerade schneiden, durch projective Transformationen in jeden andern übergeführt werden kann; daraus könnten wir unmittelbar schliessen, dass jeder solche Complex gerade $\infty^{10}$ und nicht mehr Collineationen zulässt und dieser Schluss würde auch auf den Complex \hyperlink{lie-tg-II-de-Kap-24-Eq-20}{(20)} Anwendung finden, denn derselbe besteht offenbar nicht aus lauter solchen Geraden, die eine feste Gerade treffen. Allein es ist gar nicht nöthig, diese Sätze der Liniengeometrie zu benutzen, wir gelangen zu demselben Ergebniss durch die nachstehenden Ueberlegungen:

Die zehngliedrige Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} auf \mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}}, welche die Pfaffsche Gleichung: $dz - ydx = 0$ invariant lässt, steckt in keiner grösseren endlichen continuirlichen Gruppe, welche ebenfalls die Pfaffsche Gleichung: $dz - ydx = 0$ invariant lässt; eine solche grössere Gruppe hätten wir ja nothwendig im vorigen Kapitel mit finden müssen. Genau dasselbe gilt natürlich von der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} in Bezug auf die Pfaffsche Gleichung: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$. Insbesondere kann daher die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} auch in keiner grösseren continuirlichen projectiven Gruppe enthalten sein, welche den linearen Complex:
\begin{equation}\tag{20}
dz_1 + x_1 dy_1 - y_1 dx_1 = 0
\end{equation}
invariant lässt.

Man kann sich übrigens auch ganz direkt davon überzeugen, dass die zehngliedrige Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} die grösste continuirliche projective Gruppe ist, welche der lineare Complex \hyperlink{lie-tg-II-de-Kap-24-Eq-20}{(20)} gestattet; sucht man nämlich alle infinitesimalen Collineationen des Raumes $x_1, y_1, z_1$, welche die Gleichung: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ invariant lassen, so findet man, dass es gerade zehn unabhängige Transformationen dieser Art giebt, eben die Transformationen \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)}.

Es wäre schliesslich noch denkbar, dass die grösste projective Gruppe $\Gamma$, welche die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-24-Eq-20}{(20)} invariant lässt, aus einer Reihe discreter Schaaren von Transformationen bestände. Allein auch das ist nicht der Fall, die Gruppe $\Gamma$ fällt vielmehr mit der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} zusammen. Man kann das dadurch beweisen, dass man
\Folio{449}{Kapitel 24}{lie-II-later}{\PrintNumber{449}{449}}die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} in allgemeinster Weise holoedrisch isomorph auf sich bezieht und sodann die allgemeinste Transformation in $x_1, y_1, z_1$ sucht, welche die Gruppe in sich überführt, man wird dabei finden, dass diese allgemeinste Transformation eben die allgemeinste Transformation der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} ist.

Im Vorstehenden sind die Entwickelungen des Kapitels~18 in Abschnitt I benutzt, aus denen folgt, dass die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} als die grösste in $\Gamma$ enthaltene continuirliche Gruppe bei allen Transformationen von $\Gamma$ invariant bleibt. Es ist von methodischem Interesse das hier hervorzuheben, denn ähnliche Ueberlegungen finden sehr oft praktische Anwendung.

Wir wollen jetzt die Ergebnisse des gegenwärtigen Paragraphen in einem Theoreme zusammenfassen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{74} \gesperrt{\textit{Jede zehngliedrige irreducible Gruppe von Berührungstransformationen der Ebene $x, z$ ist gleichzusammengesetzt mit der zehngliedrigen projectiven Gruppe eines linearen Complexes eines dreifach ausgedehnten Raumes. Deutet man die $\infty^3$ Linienelemente der Ebene, welche von der ersten Gruppe transformirt werden, als Punkte eines dreifach ausgedehnten Raumes, so erhält man eine Gruppe von Punkttransformationen dieses Raumes, welche mit der Gruppe des linearen Complexes durch eine Punkttransformation ähnlich ist.}}

In entsprechender Weise ist die siebengliedrige irreducible Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)} (s. \mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}}) mit der siebengliedrigen projectiven Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-22}{(22)} (s. \mbox{\hyperlink{lie-tg-II-de-S-446}{S.~446}}) des dreifach ausgedehnten Raumes gleichzusammengesetzt und wenn man will ähnlich. Diese siebengliedrige projective Gruppe lässt den linearen Complex:
\[ dz_1 + x_1 dy_1 - y_1 dx_1 = 0 \]
invariant und ausserdem noch die unendlich ferne Ebene, sowie auf dieser Ebene den Punkt: $x_1 = y_1 = 0$, welcher derselben von dem linearen Complex zugeordnet ist. Man überzeugt sich überdies leicht, dass die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-22}{(22)} die allgemeinste projective Gruppe ist, welche die angegebenen Figuren invariant lässt.

Endlich die sechsgliedrige irreducible Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} (s. \mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}}) ist mit der sechsgliedrigen projectiven Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-21}{(21)} (s. \mbox{\hyperlink{lie-tg-II-de-S-446}{S.~446}}) gleichzusammengesetzt und wenn man will ähnlich. Diese letztere unterscheidet sich von der siebengliedrigen projectiven Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-22}{(22)} nur dadurch, dass sie auch alle Volumina des Raumes $x_1, y_1, z_1$ invariant lässt.

Die beiden Gruppen \hyperlink{lie-tg-II-de-Kap-24-Eq-1}{(1)} und \hyperlink{lie-tg-II-de-Kap-24-Eq-5}{(5)} waren, als Gruppen des Raumes
\Folio{450}{Kapitel 24}{lie-II-later}{\PrintNumber{450}{450}}$x, y, z$ aufgefasst, imprimitiv (vgl. \mbox{\hyperlink{lie-tg-II-de-S-445}{S.~445}}), ebenso müssen natürlich die beiden projectiven Gruppen \hyperlink{lie-tg-II-de-Kap-24-Eq-22}{(22)} und \hyperlink{lie-tg-II-de-Kap-24-Eq-21}{(21)} des Raumes $x_1, y_1, z_1$ imprimitiv sein. In der That tritt auch ihre Imprimitivität unmittelbar zu Tage, sie lassen ja beide einen Punkt und in Folge dessen auch das Bündel der $\infty^2$ durch diesen Punkt gehenden Geraden invariant.

Für manche Zwecke ist es wünschenswerth, die Gruppe des linearen Complexes in homogener Form zu haben. Wir wollen diese homogene Form angeben und aus ihr einige Schlüsse ableiten.

Ersetzen wir die nichthomogenen Veränderlichen $x_1, y_1, z_1$ nach Anleitung von Abschnitt I, S. 578 f. durch vier homogene Veränderliche $x_1 \cdots x_4$, so nimmt die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} des linearen Complexes: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ die Form an:
\hypertarget{lie-tg-II-de-Kap-24-Eq-24}{}
\begin{equation}\tag{24}
\boxed{\begin{gathered}
x_4 p_1 - x_2 p_3, \quad x_4 p_2 + x_1 p_3, \quad x_4 p_3 \\
x_1 p_2, \quad x_1 p_1 - x_2 p_2, \quad x_2 p_1, \quad x_3 p_3 - x_4 p_4 \\
x_3 p_1 + x_2 p_4, \quad x_3 p_2 - x_1 p_4, \quad x_3 p_4
\end{gathered}}
\end{equation}
und der lineare Complex selbst erscheint in der Gestalt:
\hypertarget{lie-tg-II-de-Kap-24-Eq-25}{}
\begin{equation}\tag{25}
x_1 dx_2 - x_2 dx_1 + x_4 dx_3 - x_3 dx_4 = 0.
\end{equation}

Aus der Form \hyperlink{lie-tg-II-de-Kap-24-Eq-24}{(24)} lässt sich erkennen, dass unsre Gruppe jeden Punkt des dreifach ausgedehnten Raumes in jeden andern überführen kann, darin liegt zugleich, dass sie auch jede Ebene in jede andere verwandeln kann, denn jedem Punkte des Raumes ist ja vermöge des linearen Complexes eine hindurchgehende Ebene und jeder Ebene ist ein darin liegender Punkt eindeutig umkehrbar zugeordnet.

Halten wir andrerseits irgend einen Punkt fest, so kann bei den übrig bleibenden Transformationen unsrer Gruppe offenbar noch jede durch den Punkt gehende Gerade des Complexes in jede andere übergehen und ebenso jede durch den Punkt gehende nicht dem Complexe angehörige Gerade in jede andere, der Punkt selbst aber kann von unsrer Gruppe in jeden andern übergeführt werden, also ergiebt sich, dass unsre Gruppe jede der $\infty^3$ Geraden des Complexes in jede andere überführen kann und ebenso jede Gerade, welche nicht dem Complexe angehört, in jede andere.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{110}

Durch Betrachtung der zehngliedrigen projectiven Gruppe eines linearen Complexes kann man in einfacher Weise verschiedene neue Sätze über die zehngliedrige irreducible \Folio{451}{Kapitel 24}{lie-II-later}{\PrintNumber{451}{451}}Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} (s. \mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}}) ableiten. Zum Beispiel hat es auf diesem Wege gar keine Schwierigkeit zu entscheiden, was für Curvenschaaren der Ebene $x, z$ bei der letzteren Gruppe invariant bleiben, vorausgesetzt, dass man sich auf Schaaren mit nicht mehr als acht Parametern beschränkt.

Um die gestellte Aufgabe zu lösen, ist es nur erforderlich, alle Curvenschaaren des Raumes von drei Dimensionen zu finden, welche die Gleichung: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ erfüllen, die zehngliedrige projective Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} gestatten und dabei nicht mehr als acht Parameter enthalten.

Jede Raumcurve, welche einer Schaar von der beschriebenen Beschaffenheit angehört, lässt mindestens $\infty^2$ Collineationen des Raumes zu und ist daher\EDNote{fn106}{451}{*)}{s. Klein und Lie, Comptes Rendus 1870.} entweder eine gewundene Curve dritter Ordnung oder eine ebene Curve; eine ebene krumme Curve kann sie nicht sein, denn alle Tangenten der Curve sind Complexgerade, alle Complexgeraden, die in einer Ebene liegen, umhüllen aber einen Punkt und keine Curve, folglich ist die betreffende Curve entweder eine gewundene Raumcurve dritter Ordnung oder eine Complexgerade.

Eine invariante Curvenschaar von der verlangten Beschaffenheit ist demnach die uns schon bekannte Schaar der $\infty^3$ Geraden des linearen Complexes: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$, jede andere der gesuchten Curvenschaaren muss aus gewundenen Curven dritter Ordnung bestehen. Nun ist bekannt, dass die Tangenten einer gewundenen Curve dritter Ordnung stets einem eindeutig bestimmten linearen Complexe angehören, der bei allen $\infty^3$ Collineationen, welche die betreffende Curve invariant lassen, ebenfalls in Ruhe bleibt. Umgekehrt stehen zu einem linearen Complexe stets Curven dritter Ordnung in der angegebenen Beziehung, zu dem Complexe: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ zum Beispiel die Curve:
\hypertarget{lie-tg-II-de-Kap-24-Eq-26}{}
\begin{equation}\tag{26}
x_1 = t, \quad y_1 = t^2, \quad z_1 = -\frac{1}{3} t^3,
\end{equation}
denn diese Curve befriedigt offenbar die Gleichung des Complexes, sie gestattet auch wirklich gerade eine dreigliedrige Untergruppe der zehngliedrigen Gruppe des Complexes, nämlich die dreigliedrige Gruppe:
\begin{gather*}
p_1 + 2x_1 q_1 - y_1 r_1, \quad x_1 p_1 + 2y_1 q_1 + 3z_1 r_1, \\
x_1^2 p_1 + x_1 y_1 q_1 + x_1 z_1 r_1 + z_1 q_1 - \frac{2}{3} y_1 p_1.
\end{gather*}
Bei der ganzen zehngliedrigen Gruppe des Complexes nimmt die Curve \hyperlink{lie-tg-II-de-Kap-24-Eq-26}{(26)} natürlich gerade $\infty^7$ verschiedene Lagen an.

Aus dem Gesagten geht hervor, dass jede der gesuchten \Folio{452}{Kapitel 24}{lie-II-later}{\PrintNumber{452}{452}}Curvenschaaren, welche nicht mit der Schaar aller $\infty^3$ Geraden unsres linearen Complexes zusammenfällt, gerade sieben Parameter enthält und aus lauter gewundenen Curven dritter Ordnung besteht.

Indem wir diese Ergebnisse auf die zehngliedrige Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} (s. \mbox{\hyperlink{lie-tg-II-de-S-437}{S.~437}}) der Ebene $x, z$ übertragen, erkennen wir, dass diese Gruppe ausser der Differentialgleichung dritter Ordnung: $z''' = 0$ (s. \mbox{\hyperlink{lie-tg-II-de-S-439}{S.~439}}) nur noch eine oder mehrere gewöhnliche Differentialgleichungen siebenter Ordnung zwischen $z$ und $x$ invariant lässt, sonst aber keine Differentialgleichung, deren Ordnung die achte nicht übersteigt. Es bleibt noch übrig, die betreffenden Differentialgleichungen siebenter Ordnung wirklich zu bestimmen. Man wird zu diesem Zwecke die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-7}{(7)} erweitern, indem man die Differentialquotienten von $z$ nach $x$ bis mit zur siebenten Ordnung einschliesslich mitnimmt; durch Determinantenbildung findet man dann erstens die invariante Differentialgleichung dritter Ordnung: $z''' = 0$ und zweitens noch eine invariante Differentialgleichung siebenter Ordnung, welche sich nicht mehr in Faktoren zerspalten lässt. Wir wollen diese Differentialgleichung nicht hinschreiben, sondern wollen uns begnügen das Theorem auszusprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{75} \gesperrt{\textit{Jede zehngliedrige irreducible Gruppe von Berührungstransformationen einer Ebene lässt nur zwei gewöhnliche Differentialgleichungen invariant, deren Ordnung nicht grösser ist als acht, nämlich erstens eine Differentialgleichung von dritter und zweitens eine von siebenter Ordnung.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{111}

Wir wenden uns jetzt zur Bestimmung der grössten Untergruppen der zehngliedrigen projectiven Gruppe eines linearen Complexes. Die Kenntniss dieser Untergruppen ist zu manchen Zwecken nützlich, unter Anderm für die Integrationstheorie.

Zunächst erinnern wir an das auf \mbox{\hyperlink{lie-tg-II-de-S-450}{S.~450}} Gesagte. Wir sahen damals, dass die zehngliedrige projective Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} des linearen Complexes: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ jeden der $\infty^3$ Punkte des Raumes $x_1, y_1, z_1$ in jeden andern überführen kann und ebenso jede der $\infty^3$ Geraden des Complexes in jede andere. Hieraus geht nun hervor, dass es innerhalb der zehngliedrigen Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} --- wir wollen sie der Kürze halber die $G_{10}$ nennen --- zwei verschiedene Schaaren von je $\infty^3$ siebengliedrigen Untergruppen giebt. Jede Untergruppe, welche der einen Schaar angehört, besteht aus allen Transformationen der $G_{10}$, welche einen bestimmten Punkt festhalten; mit dem betreffenden Punkte bleibt dann natürlich zugleich auch die Ebene invariant, welche
\Folio{453}{Kapitel 24}{lie-II-later}{\PrintNumber{453}{453}}von den $\infty^1$ hindurchgehenden Complexgeraden gebildet wird. Jede Untergruppe der andern Schaar besteht aus allen Transformationen der $G_{10}$, welche eine Complexgerade invariant lassen. Die Untergruppen jeder einzelnen Schaar sind selbstverständlich innerhalb der $G_{10}$ mit einander gleichberechtigt.

Als Repräsentant der ersten Schaar kann die siebengliedrige Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-22}{(22)} auf \mbox{\hyperlink{lie-tg-II-de-S-446}{S.~446}} gelten, bei welcher der invariante Punkt im Unendlichen liegt. Um einen Repräsentanten der andern Schaar zu haben, wählen wir als invariante Complexgerade die Axe des Ebenenbüschels: $y = \mathrm{const.}$ und finden so die siebengliedrige Gruppe:
\hypertarget{lie-tg-II-de-Kap-24-Eq-27}{}
\begin{equation}\tag{27}
\boxed{
\begin{gathered}
p_1 - y_1 r_1, \quad q_1 + x_1 r_1, \quad r_1, \quad x_1 p_1 - y_1 q_1, \quad y_1 p_1 \\
x_1 p_1 + y_1 q_1 + 2 z_1 r_1, \quad z_1 p_1 - y_1 (x_1 p_1 + y_1 q_1 + z_1 r_1)
\end{gathered}
}.
\end{equation}

Die siebengliedrige Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-27}{(27)} ist mit der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-22}{(22)} nicht gleichzusammengesetzt, denn während die letztere Gruppe eine eingliedrige invariante Untergruppe enthält, nämlich: $r_1$, giebt es in der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-27}{(27)} keine eingliedrige invariante Untergruppe.

In der That, soll:
\begin{gather*}
S = \alpha (p_1 - y_1 r_1) + \beta (q_1 + x_1 r_1) + \gamma r_1 + \delta (x_1 p_1 - y_1 q_1) + \varepsilon \mathbin{.} y_1 p_1 + \\
+ \vartheta (x_1 p_1 + y_1 q_1 + 2 z_1 r_1) + \varkappa (z_1 p_1 - y_1 (x_1 p_1 + y_1 q_1 + z_1 r_1))
\end{gather*}
eine eingliedrige invariante Untergruppe der Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-27}{(27)} sein, so darf:
\[
(r_1, S) = 2 \vartheta r_1 + \varkappa (p_1 - y_1 r_1)
\]
sich von $S$ nur durch einen constanten Faktor unterscheiden, es müssen also $\vartheta$ und $\varkappa$ beide verschwinden; in entsprechender Weise erkennt man durch Betrachtung der beiden Ausdrücke:
\begin{gather*}
(p_1 - y_1 r_1, S) = 2 \beta \mathbin{.} r_1 + \delta (p_1 - y_1 r_1) \\
(q_1 + x_1 r_1, S) = - 2 \alpha \mathbin{.} r_1 - \delta (q_1 + x_1 r_1) + \varepsilon (p_1 - y_1 r_1),
\end{gather*}
dass $\delta$ und $\varepsilon$, $\alpha$ und $\beta$ sämmtlich verschwinden; endlich zeigt noch:
\[
(S, z_1 p_1 - y_1 (x_1 p_1 + y_1 q_1 + z_1 r_1)) = \gamma (p_1 - y_1 r_1),
\]
dass auch $\gamma$ nicht von Null verschieden sein kann. Damit ist bewiesen, dass die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-27}{(27)} wirklich keine eingliedrige invariante Untergruppe enthält.

Da unsere $G_{10}$, wie wir vorhin gesehen haben, siebengliedrige Untergruppen enthält, so werden wir ihre grössten Untergruppen finden, wenn wir alle ihre Untergruppen bestimmen, welche sieben oder mehr Parameter enthalten. Das soll jetzt geschehen.

\Folio{454}{Kapitel 24}{lie-II-later}{\PrintNumber{454}{454}}
Wir beweisen zuvörderst, dass jede Untergruppe der $G_{10}$ imprimitiv ist und zwar in der Art, dass sie eine den ganzen Raum $x_1, y_1, z_1$ ausfüllende Schaar von $\infty^2$ Curven invariant lässt.

Wenn wir die Punkte des Raums $x_1, y_1, z_1$ vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-24-Eq-18}{(18)}, \mbox{\hyperlink{lie-tg-II-de-S-445}{S.~445}} auf die Linienelemente $x, y, z$ der Ebene $x, z$ abbilden, so entspricht der $G_{10}$ eine zehngliedrige irreducible Gruppe von Berührungstransformationen der Ebene $x, z$, zugleich entspricht natürlich jeder Untergruppe $g$ der $G_{10}$ eine gewisse Berührungstransformationsgruppe $\gamma$ der Ebene. Ist nun $\gamma$ irreducibel, so hat es entweder sechs oder sieben Parameter und es ergiebt sich daher aus den Entwickelungen der Seiten 443 ff., dass die entsprechende Untergruppe $g$ der $G_{10}$ imprimitiv ist und eine Schaar von $\infty^2$ Curven des Raumes $x_1, y_1, z_1$ invariant lässt. Ist andrerseits die Berührungstransformationsgruppe $\gamma$ reducibel, so giebt es nach \mbox{\hyperlink{lie-tg-II-de-Kap-23}{Kap.~23}}, \mbox{\hyperlink{lie-tg-II-de-S-390}{S.~390}} in der Ebene $x, z$ eine bei $\gamma$ invariante Schaar von $\infty^2$ Element-$M_1$ und dieser Schaar entspricht natürlich im Raume $x_1, y_1, z_1$ eine bei $g$ invariante Schaar von $\infty^2$ Curven, welche sämmtlich die Pfaffsche Gleichung: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ erfüllen, also, wie man sich ausdrückt, eine bei $g$ invariante Schaar von $\infty^2$ Complexcurven des linearen Complexes: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$.

Damit ist bewiesen, dass jede Untergruppe der $G_{10}$ eine Schaar von $\infty^2$ Curven des Raumes $x_1, y_1, z_1$ invariant lässt; es ist überdies klar, dass in jedem einzelnen Falle die Curven der betreffenden invarianten Schaar den ganzen Raum erfüllen, denn man sieht unmittelbar, dass durch jeden Punkt des Raumes eine Curve der Schaar geht.

Wir wollen nun dieses Ergebniss zur Untersuchung der sieben- und mehrgliedrigen Untergruppen der $G_{10}$ anwenden.

Enthält eine Untergruppe $g$ der $G_{10}$ sieben oder mehr Parameter, so gestattet jede unter den $\infty^2$ Curven der bei $g$ invarianten Curvenschaar mindestens $\infty^5$ projective Transformationen und ist in Folge dessen entweder eine ebene krumme Curve oder eine Gerade.

Der erste dieser beiden Fälle kann, wie beiläufig bemerkt sein mag, nur dann eintreten, wenn die invariante Curvenschaar nicht aus Complexcurven besteht, denn ebene krumme Curven können die Gleichung: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ nicht erfüllen, das haben wir schon oben (auf \mbox{\hyperlink{lie-tg-II-de-S-451}{S.~451}}) gesehen.

Tritt nun der erste Fall ein, so umhüllen die $\infty^2$ Ebenen der betreffenden Curven entweder eine bei $g$ invariante krumme Fläche oder eine invariante Curve oder einen invarianten Punkt. Tritt dagegen der zweite Fall ein, so haben wir eine invariante Schaar von $\infty^2$ Geraden, also ein Strahlensystem, welches bei $g$ invariant bleibt.
\Folio{455}{Kapitel 24}{lie-II-later}{\PrintNumber{455}{455}}Dieses Strahlensystem besitzt immer eine natürlich ebenfalls invariante Brennfigur, nämlich entweder eine Brennfläche oder eine Brenncurve oder einen Brennpunkt; die etwaige Brennfläche kann selbstverständlich keine Ebene sein.

Wir sehen mithin, dass jede in der $G_{10}$ enthaltene Untergruppe $g$, welche sieben oder mehr Parameter besitzt, entweder eine krumme Fläche oder eine Curve oder einen Punkt invariant lässt.

Früher ist gezeigt, dass jeder Punkt des Raumes $x_1, y_1, z_1$ blos $\infty^7$ Transformationen der $G_{10}$ gestattet (s. \mbox{\hyperlink{lie-tg-II-de-S-452}{S.~452}}). Bleibt daher bei $g$ ein Punkt invariant, so enthält $g$ gerade sieben Parameter und ist identisch mit der grössten in der $G_{10}$ enthaltenen Untergruppe, bei welcher dieser Punkt in Ruhe bleibt.

Lässt $g$ andrerseits eine krumme Fläche invariant, so gestattet diese Fläche mindestens $\infty^7$ Collineationen, jede ihrer $\infty^1$ Haupttangentencurven gestattet in Folge dessen deren $\infty^6$, also können diese Curven nicht gewunden, sondern sie müssen nach einem bekannten Satze gerade Linien sein. Wäre nun die Fläche abwickelbar mit einer gewundenen Curve als Rückkehrkante, so müsste diese Curve ebenfalls invariant bleiben und das ist unmöglich, da eine gewundene Curve nur $\infty^3$ Collineationen gestattet. Andrerseits kann die Fläche auch keine nicht ausgeartete Fläche zweiten Grades sein, denn eine solche gestattet blos $\infty^6$ Collineationen. Folglich kann die Fläche nur ein Kegel sein. Bleibt aber bei $g$ ein Kegel invariant, so bleibt auch die Spitze desselben stehen, wir kommen demnach hier auf den schon erledigten Fall eines invarianten Punktes.

Uebrig bleibt der Fall, dass $g$ eine Curve invariant lässt. Diese Curve kann offenbar nicht gewunden sein, wäre sie ferner eben aber krumm, so bliebe ihre Ebene stehen und in dieser Ebene der von dem linearen Complex zugeordnete Punkt, wir hätten also wieder den schon oben erledigten Fall. Folglich muss die Curve eine Gerade sein und zwar eine Complexgerade, denn jede andere Gerade nimmt ja bei der $G_{10}$ gerade $\infty^4$ verschiedene Lagen an und gestattet daher blos eine sechsgliedrige Untergruppe, dagegen gestattet jede der $\infty^3$ Complexgeraden eine siebengliedrige.

Hiermit sind alle Untergruppen der $G_{10}$ gefunden, welche sieben oder mehr Parameter haben, wir können daher sagen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{76} \gesperrt{\textit{Die zehngliedrige projective Gruppe eines linearen Complexes im dreifach ausgedehnten Raume enthält keine Untergruppe mit mehr als sieben Parametern und von siebengliedrigen enthält sie nur zwei Arten: jede siebengliedrige Untergruppe der einen Art besteht aus allen Transformationen}}
\Folio{456}{Kapitel 24}{lie-II-later}{\PrintNumber{456}{456}}\gesperrt{\textit{der zehngliedrigen Gruppe, welche einen bestimmten Punkt invariant lassen, jede der anderen Art aus allen Transformationen, welche eine bestimmte Complexgerade invariant lassen.}}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

Wir werden jetzt noch eine neue und im Grunde einfachere Methode zur Bestimmung der grössten Untergruppen unsrer zehngliedrigen Gruppe kurz auseinandersetzen.

Die zehngliedrige projective Gruppe $G_{10}$ des linearen Complexes: $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ enthält eine und nur eine infinitesimale Translation, nämlich $r_1$. Stellen wir, wie in Abschnitt I auf S. 577, jede infinitesimale Translation durch ein Flächenelement des Raumes $x_1, y_1, z_1$ dar, so erhalten wir als Bild der infinitesimalen Translation $r_1$ ein Flächenelement, das aus der unendlich fernen Ebene und aus dem Punkte besteht, welcher der unendlich fernen Ebene von dem linearen Complexe zugeordnet ist.

Berücksichtigen wir nun, dass die eingliedrige Untergruppe $r_1$ der $G_{10}$ in der siebengliedrigen Untergruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-22}{(22)} invariant ist, nicht aber in einer grösseren Untergruppe der $G_{10}$, so erkennen wir, dass die $G_{10}$ gerade $\infty^3$ verschiedene infinitesimale Transformationen enthält, welche in ihr und natürlich auch in der allgemeinen projectiven Gruppe des Raumes $x_1, y_1, z_1$ mit der infinitesimalen Translation $r_1$ gleichberechtigt sind. Diese $\infty^3$ mit $r_1$ gleichberechtigten Transformationen werden natürlich durch $\infty^3$ Flächenelemente des Raumes $x_1, y_1, z_1$ dargestellt und zwar liegt in jeder Ebene des Raumes ein solches Flächenelement, welches aus der betreffenden Ebene und dem ihr vom linearen Complexe zugeordneten Punkte besteht.

Ausser den eben beschriebenen $\infty^3$ infinitesimalen Transformationen giebt es in der $G_{10}$ keine infinitesimale Transformation, welche innerhalb der allgemeinen projectiven Gruppe des Raumes $x_1, y_1, z_1$ mit einer infinitesimalen Translation gleichberechtigt ist. Wäre nämlich $S$ eine derartige infinitesimale Transformation, so könnten wir die Ebene des zu $S$ gehörigen Flächenelements durch eine geeignete Transformation der $G_{10}$ in die unendlich ferne Ebene überführen; es wäre daher $S$ auch innerhalb der $G_{10}$ mit einer infinitesimalen Translation gleichberechtigt, das aber ist unmöglich, denn $r_1$ ist die einzige in der $G_{10}$ enthaltene infinitesimale Translation und $S$ sollte eben nicht zu den $\infty^3$ infinitesimalen Transformationen gehören, welche innerhalb der $G_{10}$ mit $r_1$ gleichberechtigt sind.

Enthält eine Untergruppe der $G_{10}$ alle die $\infty^3$ mit $r_1$ \Folio{457}{Kapitel 24}{lie-II-later}{\PrintNumber{457}{457}}gleichberechtigten infinitesimalen Transformationen, so enthält sie, wie man sich durch Combination überzeugen kann, überhaupt alle infinitesimalen Transformationen der $G_{10}$, sie fällt demnach mit der $G_{10}$ selbst zusammen. Hieraus folgt, dass jede neungliedrige Untergruppe der $G_{10}$ gerade $\infty^2$ infinitesimale Transformationen enthält, welche innerhalb der $G_{10}$ mit $r_1$ gleichberechtigt sind. Dementsprechend enthält jede achtgliedrige Untergruppe der $G_{10}$ entweder $\infty^1$ oder $\infty^2$ derartige Transformationen, endlich jede siebengliedrige Untergruppe entweder $\infty^0$ oder $\infty^1$ oder $\infty^2$. Dabei versteht es sich von selbst, dass der Inbegriff aller mit $r_1$ gleichberechtigten infinitesimalen Transformationen, welche in der Untergruppe enthalten sind, gegenüber dieser Untergruppe invariant bleibt. Erinnern wir uns nun, dass jede mit $r_1$ gleichberechtigte infinitesimale Transformation durch ein Flächenelement dargestellt wird, so erkennen wir, dass jede Untergruppe der $G_{10}$, welche neun, acht oder sieben Parameter enthält, eine Schaar von $\infty^2$ oder $\infty^1$ oder $\infty^0$ Flächenelementen invariant lässt und daraus folgt schliesslich, dass jede solche Untergruppe entweder eine krumme Fläche oder eine Curve oder einen Punkt festhält.

Damit sind wir wieder auf dem Standpunkt angelangt, welchen wir bereits auf \mbox{\hyperlink{lie-tg-II-de-S-455}{S.~455}} erreicht hatten, nur damals auf Grund anderer Ueberlegungen. Von jetzt ab würden wir, um die Bestimmung der betreffenden Untergruppen wirklich durchzuführen, nur früher Gesagtes wiederholen müssen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{112}

Die Ergebnisse des vorigen Paragraphen wollen wir jetzt benutzen, um in möglichst wenig Veränderlichen alle Gruppen von Punkttransformationen zu bestimmen, welche mit der $G_{10}$ des linearen Complexes oder, was auf dasselbe hinauskommt, mit einer zehngliedrigen irreducibeln Berührungstransformationsgruppe der Ebene gleichzusammengesetzt sind.

Da die $G_{10}$ des linearen Complexes nur siebengliedrige Untergruppen enthält, dagegen keine neungliedrigen und auch keine achtgliedrigen, so kann es zehngliedrige Gruppen von Punkttransformationen mit der verlangten Zusammensetzung nur in drei und mehr Veränderlichen geben; wir werden uns deshalb auf die Aufsuchung der betreffenden Gruppen in drei Veränderlichen beschränken.

Eine zehngliedrige Gruppe von Punkttransformationen des dreifach ausgedehnten Raumes, welche mit der $G_{10}$ des linearen Complexes gleichzusammengesetzt ist, ist nothwendig transitiv, ja sogar primitiv, denn liesse sie eine Schaar von $\infty^1$ Flächen oder eine von $\infty^2$ Curven
\Folio{458}{Kapitel 24}{lie-II-later}{\PrintNumber{458}{458}}invariant, so müsste sie offenbar eine neungliedrige oder eine achtgliedrige Untergruppe enthalten, was nicht der Fall ist.

Zunächst können wir nach den Regeln von Abschn. I, Theor. 81, S.~446 sehr leicht entscheiden, wie viele verschiedene Typen von Gruppen von der verlangten Beschaffenheit es giebt. Wir wissen nämlich, dass es in der $G_{10}$ eines linearen Complexes blos zwei verschiedene Arten von siebengliedrigen Untergruppen giebt. Repräsentant der einen Art ist die siebengliedrige Untergruppe $g_7$, welche einen Punkt invariant lässt, Repräsentant der andern Art die siebengliedrige Untergruppe $\gamma_7$, welche eine Complexgerade festhält. Da die $G_{10}$ einfach ist, so enthält weder die $g_7$ noch die $\gamma_7$ eine in der $G_{10}$ invariante Untergruppe, es entspricht also jeder dieser beiden Untergruppen ein Typus von Gruppen von der verlangten Beschaffenheit; diese beiden Typen sind überdies von einander verschieden, da die beiden Untergruppen $g_7$ und $\gamma_7$ nicht gleichzusammengesetzt sind (s. \mbox{\hyperlink{lie-tg-II-de-S-453}{S.~453}}) und da es in Folge dessen nicht möglich ist, die $G_{10}$ derart holoedrisch isomorph auf sich zu beziehen, dass die $g_7$ der $\gamma_7$ entspricht. Es giebt somit gerade zwei verschiedene Typen von Gruppen von der verlangten Beschaffenheit.

Um nun für jeden dieser beiden Typen einen Repräsentanten zu finden, verfahren wir nach Anleitung der Theoreme~85 und 86 auf S.~483 und 489 des Abschnitts I. Wir nehmen in dem Raume des linearen Complexes irgend zwei Figuren $F_1$ und $F_2$, von denen die erste bei der $g_7$, die zweite bei der $\gamma_7$ invariant bleibt, während keine von beiden die $G_{10}$ gestattet. Auf diese Figuren führen wir alle $\infty^{10}$ Transformationen der $G_{10}$ aus und charakterisiren die $\infty^{3}$ Lagen, welche $F_1$ dabei annimmt, und die $\infty^{3}$ Lagen, welche $F_2$ annimmt, durch je drei Parameter. Dann erhalten wir in jedem dieser Systeme von drei Parametern eine zehngliedrige mit der Gruppe des linearen Complexes gleichzusammengesetzte Gruppe und die beiden so gefundenen Gruppen sind augenscheinlich Repräsentanten der beiden erwähnten Gruppentypen.

Als Figur $F_1$ können wir einen beliebigen Punkt des Raumes $x_1, y_1, z_1$ wählen; Repräsentant des durch $g_7$ bestimmten Gruppentypus ist daher die Gruppe \hyperlink{lie-tg-II-de-Kap-24-Eq-23}{(23)} (s. \mbox{\hyperlink{lie-tg-II-de-S-446}{S.~446}}) des linearen Complexes selbst.

Als Figur $F_2$ können wir eine beliebige Complexgerade wählen, wir ziehen es jedoch vor, einen etwas andern Weg einzuschlagen.

Wir wissen, dass es in der Ebene eine zehngliedrige irreducible Gruppe von Berührungstransformationen giebt, welche die Schaar aller Kreise:
\[
(x - a)^2 + (z - c)^2 + b^2 = 0
\]
\Folio{459}{Kapitel 24}{lie-II-later}{\PrintNumber{459}{459}}invariant lässt (s. \mbox{\hyperlink{lie-tg-II-de-S-443}{S.~443}}). Schreiben wir nun die Schaar aller Kreise als eine Schaar von Element-$M_1$ der Ebene $x, z$, also folgendermassen:
\hypertarget{lie-tg-II-de-Kap-24-Eq-28}{}
\begin{equation}
\tag{28}
\left\{
\begin{gathered}
(x - a)^2 + (z - c)^2 + b^2 = 0 \\
x - a + y(z - c) = 0
\end{gathered}
\right.
\end{equation}
und deuten wir $x, y, z$ als Punktcoordinaten eines dreifach ausgedehnten Raumes, so erscheint jene zehngliedrige Gruppe von Berührungstransformationen der Ebene $x, z$ als eine Gruppe von Punkttransformationen des Raumes $x, y, z$ und zwar als eine Gruppe, welche die Schaar der $\infty^{3}$ Curven \hyperlink{lie-tg-II-de-Kap-24-Eq-28}{(28)} invariant lässt.

Wir wollen die eben definirte zehngliedrige Gruppe von Punkttransformationen kurz $\mathfrak{G}_{10}$ nennen. Es ist klar, dass diese $\mathfrak{G}_{10}$ mit der Gruppe des linearen Complexes durch eine Punkttransformation ähnlich ist, welche die $\infty^{3}$ Curven \hyperlink{lie-tg-II-de-Kap-24-Eq-28}{(28)} in die $\infty^{3}$ Complexgeraden überführt. Wir können deshalb den noch fehlenden Repräsentanten für den durch $\gamma_7$ bestimmten Gruppentypus auch in der Weise finden, dass wir die Gruppe berechnen, durch welche die Parameter $a, b, c$ der Curvenschaar \hyperlink{lie-tg-II-de-Kap-24-Eq-28}{(28)} bei der $\mathfrak{G}_{10}$ transformirt werden.

Die betreffende Gruppe erhalten wir nun so: Sind:
\[
\xi_\varkappa(x, y, z) \frac{\partial f}{\partial x} + \eta_\varkappa(x, y, z) \frac{\partial f}{\partial y} + \zeta_\varkappa(x, y, z) \frac{\partial f}{\partial z} \range{\varkappa = 1 \cdots 10}
\]
die infinitesimalen Transformationen der $\mathfrak{G}_{10}$, so berechnen wir für jedes $\varkappa$ drei solche Functionen $\alpha_\varkappa,\allowbreak{} \beta_\varkappa,\allowbreak{} \gamma_\varkappa$ von $a, b, c$, dass das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-24-Eq-28}{(28)} in den sechs Veränderlichen $x, y, z, a, b, c$ die infinitesimale Transformation:
\[
\xi_\varkappa \frac{\partial f}{\partial x} + \eta_\varkappa \frac{\partial f}{\partial y} + \zeta_\varkappa \frac{\partial f}{\partial z} + \alpha_\varkappa \frac{\partial f}{\partial a} + \beta_\varkappa \frac{\partial f}{\partial b} + \gamma_\varkappa \frac{\partial f}{\partial c}
\]
gestattet. Dann sind:
\[
\alpha_\varkappa(a, b, c) \frac{\partial f}{\partial a} + \beta_\varkappa(a, b, c) \frac{\partial f}{\partial b} + \gamma_\varkappa(a, b, c) \frac{\partial f}{\partial c} \range{\varkappa = 1 \cdots 10}
\]
die infinitesimalen Transformationen der gesuchten Gruppe. Diese infinitesimalen Transformationen lauten:
\hypertarget{lie-tg-II-de-Kap-24-Eq-29}{}
\begin{equation}
\tag{29}
\left\{
\begin{gathered}
\frac{\partial f}{\partial a}, \quad \frac{\partial f}{\partial b}, \quad \frac{\partial f}{\partial c} \\
c \frac{\partial f}{\partial b} - b \frac{\partial f}{\partial c}, \quad a \frac{\partial f}{\partial c} - c \frac{\partial f}{\partial a}, \quad b \frac{\partial f}{\partial a} - a \frac{\partial f}{\partial b} \\
a \frac{\partial f}{\partial a} + b \frac{\partial f}{\partial b} + c \frac{\partial f}{\partial c}
\end{gathered}
\right.
\end{equation}
\Folio{460}{Kapitel 24}{lie-II-later}{\PrintNumber{460}{460}}
\begin{equation}
\tag{29}
\left\{
\begin{aligned}
& (a^2 - b^2 - c^2) \frac{\partial f}{\partial a} + 2ab \frac{\partial f}{\partial b} + 2ac \frac{\partial f}{\partial c} \\
& 2ba \frac{\partial f}{\partial a} + (b^2 - c^2 - a^2) \frac{\partial f}{\partial b} + 2bc \frac{\partial f}{\partial c} \\
& 2ca \frac{\partial f}{\partial a} + 2cb \frac{\partial f}{\partial b} + (c^2 - a^2 - b^2) \frac{\partial f}{\partial c},
\end{aligned}
\right.
\end{equation}
von ihnen erzeugen die ersten drei die Gruppe aller Translationen eines dreifach ausgedehnten Raumes, die ersten sechs die Gruppe aller Bewegungen.

Die zehngliedrige Gruppe aller Berührungstransformationen der Ebene, welche Kreise in Kreise überführen, verwandelt natürlich zwei unendlich benachbarte Kreise, welche sich berühren, in ebensolche Kreise. Nun ist: $da^2 + db^2 + dc^2 = 0$ die Bedingung dafür, dass sich die beiden unendlich benachbarten Kreise mit den Parametern: $a, b, c$ und: $a + da,\allowbreak{} b + db,\allowbreak{} c + dc$ berühren, folglich können wir schliessen, dass die infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-24-Eq-29}{(29)} sämmtlich die Gleichung: $da^2 + db^2 + dc^2 = 0$ invariant lassen, dass sie also conforme infinitesimale Transformationen sind. Man könnte sogar leicht beweisen, dass sich die allgemeinste conforme infinitesimale Transformation des Raumes $a, b, c$ aus den zehn Transformationen \hyperlink{lie-tg-II-de-Kap-24-Eq-29}{(29)} linear ableiten lässt.

Wir haben hiermit das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{77} \gesperrt{\textit{In drei Veränderlichen giebt es nur zwei Typen solcher Gruppen von Punkttransformationen, welche mit einer zehngliedrigen irreducibeln Gruppe von Berührungstransformationen der Ebene gleichzusammengesetzt sind. Repräsentanten dieser beiden Gruppentypen sind: erstens die projective Gruppe eines linearen Complexes und zweitens die Gruppe aller conformen Punkttransformationen des Raumes.}}

Hierzu fügen wir noch den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{24}{1} \textit{Die projective Gruppe eines linearen Complexes im dreifach ausgedehnten Raume und die Gruppe aller conformen Transformationen dieses Raumes sind gleichzusammengesetzt, sie sind beide einfach und enthalten beide Untergruppen mit sieben, dagegen keine Untergruppen mit mehr als sieben Parametern.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{461}{Kapitel 25}{lie-II-later}{\PrintNumber{461}{461}}
\LieKapitel{lie-tg-II-de}{25}{Eine Klasse von irreducibeln Berührungstransformationsgruppen des $(n + 1)$-fach ausgedehnten Raumes.}{Kapitel 25. Eine Klasse von irreducibeln Berührungstransformationsgruppen des (n + 1)-fach ausgedehnten Raumes.}

Entwickelungen, ganz analog denen, welche wir in \mbox{\hyperlink{lie-tg-II-de-Kap-23}{Kapitel~23}} für die Ebene angestellt haben, lassen sich auch für den Raum von $n + 1$ Dimensionen durchführen. Freilich macht sich dabei ein wesentlicher Unterschied bemerkbar. In der Ebene lieferten unsere Betrachtungen \textit{alle} irreducibeln endlichen continuirlichen Gruppen von Berührungstransformationen; bei der Verallgemeinerung dagegen, welche wir jetzt vornehmen, werden wir nur eine einzelne, aber gerade die wichtigste Klasse von irreducibeln Berührungstransformationsgruppen des $(n + 1)$-fach ausgedehnten Raumes finden. Die Analogie zwischen dem Folgenden und dem in \mbox{\hyperlink{lie-tg-II-de-Kap-23}{Kapitel~23}} Gesagten ist übrigens so in die Augen fallend, dass wir hier Manches etwas kürzer fassen können.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{113}

Um die Berührungstransformationsgruppen, welche wir in dem gegenwärtigen Kapitel bestimmen wollen, scharf bezeichnen zu können, müssen wir Einiges vorausschicken.

Eine Berührungstransformation des $(n + 1)$-fach ausgedehnten Raumes: $z, x_1 \cdots x_n$ ist nach \mbox{\hyperlink{lie-tg-II-de-Kap-5}{Kapitel~5}} eine Transformation in den $2n + 1$ Veränderlichen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$, bei welcher die Pfaffsche Gleichung:
\[
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\]
invariant bleibt. Wir schreiben hier $y_1 \cdots y_n$ an Stelle der in \mbox{\hyperlink{lie-tg-II-de-Kap-5}{Kapitel~5}} benutzten $p_1 \cdots p_n$, weil wir später $p_1 \cdots p_n$ in einem andern Sinne verwenden werden (s. \mbox{\hyperlink{lie-tg-II-de-S-464}{S.~464}}). \textit{Es sind demnach in diesem ganzen Kapitel die Grössen $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$ als die Coordinaten der Elemente des Raumes $z, x_1 \cdots x_n$ zu betrachten.}

Jede infinitesimale Berührungstransformation:
\[
Bf = \sum_{1}^{n}{}^{i} \xi_i(x, y, z) \frac{\partial f}{\partial x_i} + \sum_{1}^{n}{}^{i} \eta_i(x, y, z) \frac{\partial f}{\partial y_i} + \zeta(x, y, z) \frac{\partial f}{\partial z}
\]
des Raumes $z, x_1 \cdots x_n$ ist nach \mbox{\hyperlink{lie-tg-II-de-Thm-39}{Theorem~39}}, \mbox{\hyperlink{lie-tg-II-de-S-253}{S.~253}} durch eine gewisse Function $W$ von $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$, ihre sogenannte charakteristische Function vollständig bestimmt, es ist nämlich:
\hypertarget{lie-tg-II-de-Kap-25-Eq-1}{}
\begin{equation}
\tag{1}
\xi_i = \frac{\partial W}{\partial y_i}, \quad \eta_i = -\frac{\partial W}{\partial x_i} - y_i \frac{\partial W}{\partial z}, \quad \zeta = -W + \sum_{1}^{n}{}^{\nu} y_\nu \frac{\partial W}{\partial y_\nu} \range{i = 1 \cdots n}.
\end{equation}
\Folio{462}{Kapitel 25}{lie-II-later}{\PrintNumber{462}{462}}Umgekehrt ist auch die charakteristische Function $W$ der infinitesimalen Berührungstransformation $Bf$ durch diese Transformation vollständig bestimmt, denn es ist:
\hypertarget{lie-tg-II-de-Kap-25-Eq-2}{}
\begin{equation}
\tag{2}
W = \sum_{1}^{n}{}^{\nu} y_\nu \xi_\nu - \zeta.
\end{equation}
Die allgemeinste infinitesimale Berührungstransformation des Raumes $z, x_1 \cdots x_n$ erhalten wir, wenn wir die charakteristische Function $W$ gleich einer willkürlichen Function von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ setzen.

Verhalten sich in der infinitesimalen Berührungstransformation $Bf$ die Functionen $\xi_i, \eta_i, \zeta$ sämmtlich regulär in der Umgebung des Werthsystems $x_1^0 \allowbreak{}\cdots x_n^0,\allowbreak{} y_1^0 \allowbreak{}\cdots y_n^0,\allowbreak{} z^0$, so verhält sich die charakteristische Function $W$ von $Bf$ in der Umgebung desselben Werthsystems regulär. Das Umgekehrte gilt natürlich auch: verhält sich $W$ an der Stelle $x_i^0, y_i^0, z^0$ regulär, so besitzen die $\xi_i, \eta_i, \zeta$ dieselbe Eigenschaft. Aehnlich wie in \mbox{\hyperlink{lie-tg-II-de-Kap-23}{Kapitel~23}} (s. \mbox{\hyperlink{lie-tg-II-de-S-402}{S.~402}} f.) lässt sich nun zeigen, dass man stets vermöge einer Berührungstransformation des Raumes $z, x_1 \cdots x_n$ solche neue Veränderliche $\bar{x}_1 \allowbreak{}\cdots \bar{x}_n,\allowbreak{} \bar{y}_1 \allowbreak{}\cdots \bar{y}_n,\allowbreak{} \bar{z}$ einführen kann, dass das Werthsystem: $x_i^0, y_i^0, z^0$ übergeht in: $\bar{x}_i = \bar{y}_i = \bar{z} = 0$; verhalten sich die $\xi_i, \eta_i, \zeta$ in der Umgebung von $x_i^0, y_i^0, z^0$ regulär, so verwandelt sich $Bf$ bei der betreffenden Berührungstransformation in eine infinitesimale Berührungstransformation:
\[
Bf = \sum_{1}^{n}{}^{i} \mathfrak{x}_i(\bar{x}, \bar{y}, \bar{z}) \frac{\partial f}{\partial \bar{x}_i} + \sum_{1}^{n}{}^{i} \mathfrak{y}_i(\bar{x}, \bar{y}, \bar{z}) \frac{\partial f}{\partial \bar{y}_i} + \mathfrak{z}(\bar{x}, \bar{y}, \bar{z}) \frac{\partial f}{\partial \bar{z}} = \bar{B}f,
\]
bei welcher sich die $\mathfrak{x}_i,\allowbreak{} \mathfrak{y}_i,\allowbreak{} \mathfrak{z}$ in der Umgebung von $\bar{x}_i = \bar{y}_i = \bar{z} = 0$ regulär verhalten; von der charakteristischen Function:
\[
\mathfrak{W}(\bar{x}, \bar{y}, \bar{z}) = \sum_{1}^{n}{}^{\nu} \bar{y}_\nu \mathfrak{x}_\nu - \mathfrak{z}
\]
der infinitesimalen Transformation $\bar{B}f$ gilt natürlich dasselbe.

Ist:
\[
B_\varkappa f = \sum_{1}^{n}{}^{i} \xi_{\varkappa i}(x, y, z) \frac{\partial f}{\partial x_i} + \sum_{1}^{n}{}^{i} \eta_{\varkappa i}(x, y, z) \frac{\partial f}{\partial y_i} + \zeta_\varkappa(x, y, z) \frac{\partial f}{\partial z} \range{\varkappa = 1 \cdots r}
\]
eine $r$-gliedrige Gruppe von Berührungstransformationen des Raumes $z, x_1 \cdots x_n$, so setzen wir immer voraus (s. Abschnitt I, S. 171), dass sich sämmtliche Functionen $\xi_{\varkappa i},\allowbreak{} \eta_{\varkappa i},\allowbreak{} \zeta_\varkappa$ in der Umgebung eines und desselben Werthsystems: $x_i^0, y_i^0, z^0$ von allgemeiner Lage regulär verhalten. Nach dem eben Gesagten dürfen wir aber ohne Beschränkung der Allgemeinheit annehmen, dass $x_1^0 \allowbreak{}\cdots x_n^0,\allowbreak{} y_1^0 \allowbreak{}\cdots y_n^0,\allowbreak{} z^0$ sämmtlich
\Folio{463}{Kapitel 25}{lie-II-later}{\PrintNumber{463}{463}}gleich Null sind. \textit{Wir brauchen daher im Folgenden überall nur diejenigen Gruppen von Berührungstransformationen des Raumes $z, x_1 \cdots x_n$ zu betrachten, deren infinitesimale Transformationen: $B_1 f \cdots B_r f$ solche charakteristische Functionen: $W_1 \cdots W_r$ besitzen, welche gewöhnliche Potenzreihen nach $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ sind:}
\[
W_\varkappa = \mathfrak{A}_\varkappa + \sum_{1}^{n}{}^{\nu} (\mathfrak{B}_{\varkappa\nu} x_\nu + \mathfrak{C}_{\varkappa\nu} y_\nu) + \mathfrak{D}_\varkappa z + \cdots;
\]
hierin bezeichnen die $\mathfrak{A},\allowbreak{} \mathfrak{B},\allowbreak{} \mathfrak{C},\allowbreak{} \mathfrak{D}$ u. s. w. natürlich Constanten.

Es seien $B_1 f$ und $B_2 f$ zwei infinitesimale Berührungstransformationen mit den charakteristischen Functionen $W_1$ und $W_2$; dann ist, wie wir früher gesehen haben (\mbox{\hyperlink{lie-tg-II-de-Thm-44}{Theorem~44}}, \mbox{\hyperlink{lie-tg-II-de-S-275}{S.~275}}) auch: $B_1 B_2 f - B_2 B_1 f$ eine infinitesimale Berührungstransformation und zwar eine mit der charakteristischen Function:
\begin{gather*}
\Omega = \sum_{1}^{n}{}^{\nu} \left[ \frac{\partial W_1}{\partial y_\nu} \left( \frac{\partial W_2}{\partial x_\nu} + y_\nu \frac{\partial W_2}{\partial z} \right) - \frac{\partial W_2}{\partial y_\nu} \left( \frac{\partial W_1}{\partial x_\nu} + y_\nu \frac{\partial W_1}{\partial z} \right) \right] - \\
- W_1 \frac{\partial W_2}{\partial z} + W_2 \frac{\partial W_1}{\partial z}.
\end{gather*}
Für diese charakteristische Function $\Omega$ wollen wir von jetzt ab das auf \mbox{\hyperlink{lie-tg-II-de-S-320}{S.~320}} eingeführte Symbol:
\[
\Omega = \{ W_1 W_2 \}
\]
benutzen und wir wollen kurz sagen, \textit{dass die charakteristische Function $\{ W_1 W_2 \}$ durch Combination der beiden charakteristischen Functionen $W_1$ und $W_2$ entsteht.}

Aus den Gliedern niedrigster Ordnung in den Reihenentwickelungen von $W_1$ und $W_2$ kann man im Allgemeinen das Glied niedrigster Ordnung in der Reihenentwickelung von $\{ W_1 W_2 \}$ berechnen. Die Reihenentwickelungen für $W_1$ und $W_2$ mögen nämlich etwa mit Gliedern von bezüglich $\mu$-ter und $\nu$-ter Ordnung beginnen und daher die Form haben:
\[
W_1 = \alpha_\mu(x, y, z) + \cdots, \qquad W_2 = \beta_\nu(x, y, z) + \cdots,
\]
wo $\alpha_\mu$ und $\beta_\nu$ ganze homogene Functionen $\mu$-ter bezüglich $\nu$-ter Ordnung von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ bezeichnen, während die Glieder höherer Ordnung weggelassen sind. Alsdann ist das Glied niedrigster Ordnung in der Entwickelung von $\{ W_1 W_2 \}$ gewöhnlich von der Ordnung $\mu + \nu - 2$ und hat die Form:
\Folio{464}{Kapitel 25}{lie-II-later}{\PrintNumber{464}{464}}
\hypertarget{lie-tg-II-de-Kap-25-Eq-3}{}
\begin{equation}\tag{3}
\sum_{1}^{n}{}^{i} \left( \frac{\partial \alpha_\mu}{\partial y_i} \frac{\partial \beta_\nu}{\partial x_i} - \frac{\partial \alpha_\mu}{\partial x_i} \frac{\partial \beta_\nu}{\partial y_i} \right);
\end{equation}
sollte jedoch dieser Ausdruck identisch verschwinden, so ist das Glied niedrigster Ordnung von $\{ W_1 W_2 \}$ immer noch in einem Falle durch $\alpha_\mu$ und $\beta_\nu$ vollständig bestimmt, nämlich dann, wenn $\alpha_\mu$ und $\beta_\nu$ beide von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$ frei sind; in diesem Falle beginnt die Entwickelung von $\{ W_1 W_2 \}$ mit einem Gliede $(\mu + \nu - 1)$-ter Ordnung, welches die Form besitzt:
\hypertarget{lie-tg-II-de-Kap-25-Eq-4}{}
\begin{equation}\tag{4}
- \alpha_\mu \frac{\partial \beta_\nu}{\partial z} + \beta_\nu \frac{\partial \alpha_\mu}{\partial z}.
\Sic{2-K129}\end{equation}
Wenn dagegen der Ausdruck \hyperlink{lie-tg-II-de-Kap-25-Eq-3}{(3)} identisch verschwindet, ohne dass $\alpha_\mu$ und $\beta_\nu$ beide von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$ frei sind, so kann man nur behaupten, dass die Reihenentwickelung von $\{ W_1 W_2 \}$ mit einem Gliede $(\mu + \nu - 1)$-ter oder höherer Ordnung beginnt, ohne über die Form des Anfangsgliedes etwas aussagen zu können.

Betrachtet man die infinitesimale Berührungstransformation $Bf$, welche der charakteristischen Function $W$ entspricht, so bemerkt man, dass jedes in $W$ vorkommende Glied $m$-ter Ordnung in der Reihenentwickelung von $\xi_1 \allowbreak{}\cdots \xi_n,\allowbreak{} \eta_1 \allowbreak{}\cdots \eta_n$ die Glieder $(m - 1)$-ter und $m$-ter Ordnung beeinflusst, in der Entwickelung von $\zeta$ dagegen nur die Glieder $m$-ter Ordnung. Beginnt also die Reihenentwickelung von $Bf$ mit einem Gliede nullter oder erster Ordnung in den $x_i, y_i, z$, so beginnt $W$ mit einem Gliede von nullter oder erster oder höchstens zweiter Ordnung.

Wollen wir daher wissen, welche Form die Glieder niedrigster Ordnung in einer solchen infinitesimalen Berührungstransformation haben können, deren Reihenentwickelung mit Gliedern von nullter oder erster Ordnung beginnt, so brauchen wir nur der charakteristischen Function $W$ der Reihe nach die Werthe:
\begin{gather*}
1, \quad x_i, \quad y_i, \quad x_i x_\varkappa, \quad x_i y_\varkappa, \quad y_i y_\varkappa, \quad z^2 \\
\range{i, \varkappa = 1 \cdots n}
\Sic{2-K130}\end{gather*}
zu ertheilen und die zugehörigen infinitesimalen Berührungstransformationen $Bf$ zu berechnen. Auf diese Weise und mit Benutzung der Abkürzungen:
\[
\frac{\partial f}{\partial x_i} = p_i, \quad \frac{\partial f}{\partial y_i} = q_i, \quad \frac{\partial f}{\partial z} = r,
\]
welche von jetzt ab regelmässig angewendet werden sollen, erhalten wir die folgende Tabelle:
\Folio{465}{Kapitel 25}{lie-II-later}{\PrintNumber{465}{465}}\hypertarget{lie-tg-II-de-Kap-25-Eq-5}{}
\begin{center}
\tablenumber{5}%
\begin{tabular}{|c|c||c|c|}
\hline
$W$ & $Bf$ & $W$ & $Bf$ \\
\hline\hline
$-1$ & $r$ & $x_i y_\varkappa$ & $x_i p_\varkappa - y_\varkappa q_i$ \\
$-x_i$ & $q_i + x_i r$ & $y_i y_\varkappa$ & $y_i p_\varkappa + y_\varkappa p_i + y_i y_\varkappa r$ \\
$y_i$ & $p_i$ & $-x_i z$ & $\displaystyle z q_i + x_i \sum_{1}^{n}{}^{\nu} y_\nu q_\nu + x_i z r$ \\
$-z$ & $\displaystyle \sum_{1}^{n}{}^{\nu} y_\nu q_\nu + z r$ & $y_i z$ & $\displaystyle z p_i - y_i \sum_{1}^{n}{}^{\nu} y_\nu q_\nu$ \\
$-x_i x_\varkappa$ & $x_i q_\varkappa + x_\varkappa q_i + x_i x_\varkappa r$ & $-z^2$ & $\displaystyle 2z \sum_{1}^{n}{}^{\nu} y_\nu q_\nu + z^2 r$ \\
\hline
\end{tabular}
\end{center}
Aus derselben lässt sich sofort ablesen, was für Glieder von nullter und erster Ordnung in der Reihenentwickelung einer infinitesimalen Berührungstransformation auftreten können; insbesondere ergiebt sich, dass eine infinitesimale Berührungstransformation, welche nur Glieder von erster und höherer Ordnung in den $x_i, y_i, z$ enthält, nothwendig die Form besitzt:
\hypertarget{lie-tg-II-de-Kap-25-Eq-6}{}
\begin{equation}\tag{6}
\left\{
\begin{aligned}
&\sum_{i\varkappa}^{1 \cdots n} \{ \alpha_{i\varkappa} (x_i q_\varkappa + x_\varkappa q_i) + \beta_{i\varkappa} (x_i p_\varkappa - y_\varkappa q_i) + \gamma_{i\varkappa} (y_i p_\varkappa + y_\varkappa p_i) \} + \\
&\qquad + \sum_{1}^{n}{}^{i} (\delta_i \mathbin{.} z p_i + \varepsilon_i \mathbin{.} z q_i) + \vartheta \left( \sum_{1}^{n}{}^{i} y_i q_i + z r \right) + \cdots;
\end{aligned}
\right.
\end{equation}
hier bezeichnen die $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \delta,\allowbreak{} \varepsilon,\allowbreak{} \vartheta$ Constanten, die Glieder von zweiter und höherer Ordnung in den $x_i, y_i, z$ sind weggelassen.

Aus dem eben Gesagten erhellt, dass eine Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$ in der Umgebung des Werthsystems: $x_i = y_i = z = 0$ höchstens:
\[
2 \left( \frac{n(n - 1)}{1 \mathbin{.} 2} + n \right) + n^2 + 2n + 1 = (n + 1)(2n + 1)
\]
solche unabhängige infinitesimale Transformationen von erster Ordnung in den $x_i, y_i, z$ enthält, aus denen sich keine Transformation von zweiter oder höherer Ordnung linear ableiten lässt (vgl. Abschnitt I, S. 191).

Wir wollen jetzt die Betrachtungen, welche wir auf \mbox{\hyperlink{lie-tg-II-de-S-393}{S.~393}} ff. bei den Berührungstransformationen der Ebene angestellt haben, auf den vorliegenden Fall übertragen, das heisst, \textit{wir wollen die Veränderlichen:}
\Folio{466}{Kapitel 25}{lie-II-later}{\PrintNumber{466}{466}}\textit{$x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ als Punktcoordinaten in einem $(2n + 1)$-fach ausgedehnten Raume deuten.}

Für diese Auffassung ordnet die Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-25-Eq-7}{}
\begin{equation}\tag{7}
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\end{equation}
jedem Punkte des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ ein ebenes Bündel von $\infty^{2n - 1}$ Richtungen zu und der Inbegriff der so definirten $\infty^{2n + 1}$ Bündel ist offenbar das vollkommene geometrische Bild der Pfaffschen Gleichung. \textit{Die Berührungstransformationen des Raumes $z, x_1 \cdots x_n$ lassen sich in Folge dessen auch definiren als diejenigen Punkttransformationen des Raumes: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$, welche den Inbegriff der besprochenen Bündel von Richtungen invariant lassen, dagegen die einzelnen Bündel unter einander vertauschen.}

Denken wir uns nunmehr irgend eine infinitesimale Berührungstransformation:
\[
Bf = \sum_{1}^{n}{}^{i} \xi_i(x, y, z) p_i + \sum_{1}^{n}{}^{i} \eta_i(x, y, z) q_i + \zeta(x, y, z) r
\]
des Raumes $z, x_1 \cdots x_n$ vorgelegt, welche als infinitesimale Punkttransformation des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ den Punkt: $x_i = y_i = z = 0$ invariant lässt. Werden nur diejenigen Glieder von $Bf$ geschrieben, welche in den $x_i, y_i, z$ von erster Ordnung sind, so hat $Bf$ nach \mbox{\hyperlink{lie-tg-II-de-S-465}{S.~465}} die Form \hyperlink{lie-tg-II-de-Kap-25-Eq-6}{(6)}:
\begin{equation}\tag{6}
\left\{
\begin{aligned}
&Bf = \sum_{i\varkappa}^{1 \cdots n} \{ \alpha_{i\varkappa} (x_i q_\varkappa + x_\varkappa q_i) + \beta_{i\varkappa} (x_i p_\varkappa - y_\varkappa q_i) + \\
&+ \gamma_{i\varkappa} (y_i p_\varkappa + y_\varkappa p_i) \} + \sum_{1}^{n}{}^{i} (\delta_i \mathbin{.} z p_i + \varepsilon_i \mathbin{.} z q_i) + \\
&\qquad\qquad + \vartheta \left( \sum_{1}^{n}{}^{\nu} y_\nu q_\nu + z r \right) + \cdots.
\end{aligned}
\right.
\end{equation}

Die infinitesimale Transformation $Bf$ vertauscht die $\infty^{2n}$ Richtungen: $dx_i : dy_i : dz$, welche durch den Punkt: $x_i = y_i = z = 0$ gehen, unter einander und zwar durch eine infinitesimale Transformation $\mathfrak{B}f$, welche durch die in $Bf$ vorkommenden Glieder erster Ordnung vollständig bestimmt ist (s. Abschnitt I, S. 600 f.). Wählen wir $x_1' \allowbreak{}\cdots x_n',\allowbreak{} y_1' \allowbreak{}\cdots y_n',\allowbreak{} z'$ zu homogenen Coordinaten der betreffenden Richtungen und setzen wir:
\[
\frac{\partial f}{\partial x_i'} = p_i', \quad \frac{\partial f}{\partial y_i'} = q_i', \quad \frac{\partial f}{\partial z'} = r',
\]
\Folio{467}{Kapitel 25}{lie-II-later}{\PrintNumber{467}{467}}so erscheint $\mathfrak{B}f$ in der Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-6p}{}
\begin{equation}\tag{6$'$}
\left\{
\begin{aligned}
&\mathfrak{B}f = \sum_{i\varkappa}^{1 \cdots n} \{ \alpha_{i\varkappa} (x_i' q_\varkappa' + x_\varkappa' q_i') + \beta_{i\varkappa} (x_i' p_\varkappa' - y_\varkappa' q_i') + \\
&+ \gamma_{i\varkappa} (y_i' p_\varkappa' + y_\varkappa' p_i') \} + \sum_{1}^{n}{}^{i} (\delta_i \mathbin{.} z' p_i' + \varepsilon_i \mathbin{.} z' q_i') + \\
&\qquad\qquad + \vartheta \left( \sum_{1}^{n}{}^{\nu} y_\nu' q_\nu' + z' r' \right).
\end{aligned}
\right.
\end{equation}

Da die infinitesimale Transformation $Bf$ die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-7}{(7)} und ausserdem noch den Punkt: $x_i = y_i = z = 0$ invariant lässt, muss sie zugleich das diesem Punkte von der Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-7}{(7)} zugeordnete Bündel von $\infty^{2n - 1}$ Richtungen invariant lassen. Hieraus folgt, dass auch $\mathfrak{B}f$ dieses Bündel in Ruhe lässt, wovon man sich übrigens direkt überzeugen kann, wenn man beachtet, dass das betreffende Bündel durch die Gleichung: $z' = 0$ dargestellt wird. Während nun das Bündel: $z' = 0$ in Ruhe bleibt, werden die einzelnen Richtungen des Bündels von der infinitesimalen Transformation $\mathfrak{B}f$ unter einander vertauscht und zwar durch eine infinitesimale Transformation $\overline{\mathfrak{B}}f$, welche, wenn man $x_1' \allowbreak{}\cdots x_n',\allowbreak{} y_1' \allowbreak{}\cdots y_n'$ zu homogenen Coordinaten der Richtungen des Bündels wählt, die Gestalt:
\hypertarget{lie-tg-II-de-Kap-25-Eq-6pp}{}
\begin{equation}\tag{6$''$}
\left\{
\begin{aligned}
&\overline{\mathfrak{B}}f = \sum_{i\varkappa}^{1 \cdots n} \{ \alpha_{i\varkappa} (x_i' q_\varkappa' + x_\varkappa' q_i') + \beta_{i\varkappa} (x_i' p_\varkappa' - y_\varkappa' q_i') + \\
&\qquad\quad + \gamma_{i\varkappa} (y_i' p_\varkappa' + y_\varkappa' p_i') \} + \vartheta \mathbin{.} \sum_{1}^{n}{}^{\nu} y_\nu' q_\nu'
\end{aligned}
\right.
\end{equation}
erhält.

Soll die infinitesimale Transformation $\overline{\mathfrak{B}}f$ jede einzelne der $\infty^{2n - 1}$ Richtungen: $x_1' \allowbreak{}\cdots x_n',\allowbreak{} y_1' \allowbreak{}\cdots y_n'$ des Bündels: $z' = 0$ stehen lassen, so ist nothwendig und hinreichend, dass sie die Form:
\[
\lambda \left( \sum_{1}^{n}{}^{\nu} x_\nu' p_\nu' + \sum_{1}^{n}{}^{\nu} y_\nu' q_\nu' \right)
\]
besitzt, wo $\lambda$ eine Constante bezeichnet, die natürlich auch den Werth Null haben kann. Dieser Fall tritt, wie man sich leicht überzeugt, dann und nur dann ein, wenn erstens alle $\alpha_{i\varkappa}$ und $\gamma_{i\varkappa}$ und zweitens alle $\beta_{i\varkappa}$, in denen $i$ von $\varkappa$ verschieden ist, verschwinden und wenn endlich drittens zwischen $\beta_{11} \allowbreak{}\cdots \beta_{nn}$ und $\vartheta$ die Relationen:
\[
\vartheta = 2\beta_{11} = 2\beta_{22} = \cdots = 2\beta_{nn}
\]
\Folio{468}{Kapitel 25}{lie-II-later}{\PrintNumber{468}{468}}bestehen. Da nun $\mathfrak{B}f$ die Richtungen des Bündels: $z' = 0$ genau so transformirt wie $\overline{\mathfrak{B}}f$, so ergiebt sich, dass $\mathfrak{B}f$ dann und nur dann jede einzelne Richtung dieses Bündels stehen lässt, wenn es die Form besitzt:
\[
\beta_{11} \left( \sum_1^n{}^\nu x'_\nu p'_\nu + \sum_1^n{}^\nu y'_\nu q'_\nu + 2 z' r' \right) + \sum_1^n{}^i (\delta_i \mathbin{.} z' p'_i + \varepsilon_i \mathbin{.} z' q'_i),
\]
wenn es sich also aus den $2n + 1$ infinitesimalen Transformationen:
\[
z' p'_1, \cdots z' p'_n, \quad z' q'_1, \cdots z' q'_n, \quad \sum_1^n{}^\nu (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z' r'
\]
linear ableiten lässt. Bedenken wir andrerseits, dass sich die allgemeinste infinitesimale Transformation von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-6p}{$(6')$} aus den $(n + 1)(2n + 1)$ unabhängigen infinitesimalen Transformationen:
\begin{gather*}
x'_i q'_\varkappa + x'_\varkappa q'_i, \quad x'_i p'_\varkappa - y'_\varkappa q'_i, \quad y'_i p'_\varkappa + y'_\varkappa p'_i \\
z' p'_i, \quad z' q'_i, \quad \sum_1^n{}^\nu (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z' r' \\
\range{i, \varkappa = 1 \cdots n}
\end{gather*}
linear ableiten lässt, so erkennen wir, dass es nicht mehr als $n(2n + 1)$ unabhängige infinitesimale Transformationen von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-6p}{$(6')$} giebt, welche die Richtungen des Bündels: $z' = 0$ wirklich transformiren und aus denen sich keine infinitesimale Transformation linear ableiten lässt, welche jede einzelne Richtung dieses Bündels stehen lässt. Zugleich ergiebt sich, dass eine infinitesimale Transformation von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-6p}{$(6')$} die Richtungen des Bündels: $z' = 0$ dann und nur dann wirklich transformirt, wenn sie aus $n(2n + 1)$ infinitesimalen Transformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-8}{}
\begin{gather}
\left\{
\begin{aligned}
&x'_i q'_\varkappa + x'_\varkappa q'_i + \sum_1^n{}^j (\mathfrak{a}_{i\varkappa j} z' p'_j + \mathfrak{b}_{i\varkappa j} z' q'_j) + \mathfrak{c}_{i\varkappa} \left( \sum_1^n{}^\nu (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z' r' \right) \\
&x'_i p'_\varkappa - y'_\varkappa q'_i + \sum_1^n{}^j (\mathfrak{a}'_{i\varkappa j} z' p'_j + \mathfrak{b}'_{i\varkappa j} z' q'_j) + \mathfrak{c}'_{i\varkappa} \left( \sum_1^n{}^\nu (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z' r' \right) \\
&y'_i p'_\varkappa + y'_\varkappa p'_i + \sum_1^n{}^j (\mathfrak{a}''_{i\varkappa j} z' p'_j + \mathfrak{b}''_{i\varkappa j} z' q'_j) + \mathfrak{c}''_{i\varkappa} \left( \sum_1^n{}^\nu (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z' r' \right)
\end{aligned}
\right. \tag{8} \\
\range{i, \varkappa = 1 \cdots n} \notag
\end{gather}
linear abgeleitet werden kann; dabei ist vorausgesetzt, dass die Coefficienten:
\[
\mathfrak{a}_{i\varkappa j}, \quad \mathfrak{b}_{i\varkappa j}, \quad \mathfrak{c}_{i\varkappa}, \quad \mathfrak{a}''_{i\varkappa j}, \quad \mathfrak{b}''_{i\varkappa j}, \quad \mathfrak{c}''_{i\varkappa}
\]
ihre Werthe nicht ändern, wenn man $i$ mit $\varkappa$ vertauscht.

\Folio{469}{Kapitel 25}{lie-II-later}{\PrintNumber{469}{469}}
Wenden wir die gewonnenen Ergebnisse auf die infinitesimalen Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-6}{(6)} an, so ergiebt sich Folgendes:

Beginnt die Reihenentwickelung einer infinitesimalen Berührungstransformation $Bf$ des Raumes $z, x_1 \cdots x_n$ mit Gliedern von zweiter oder höherer Ordnung in den $x_i, y_i, z$, so lässt diese Transformation aufgefasst als infinitesimale Punkttransformation des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ überhaupt jede durch den Punkt: $x_i = y_i = z = 0$ gehende Richtung invariant; es folgt das daraus, dass die Constanten $\alpha_{i\varkappa},\allowbreak{} \beta_{i\varkappa},\allowbreak{} \gamma_{i\varkappa},\allowbreak{} \delta_i,\allowbreak{} \varepsilon_i,\allowbreak{} \vartheta$ für die betreffende Transformation $Bf$ alle den Werth Null haben und dass mithin die zugehörige infinitesimale Transformation $\mathfrak{B}f$ identisch verschwindet.

Beginnt dagegen die Reihenentwickelung einer infinitesimalen Berührungstransformation $Bf$ mit Gliedern erster Ordnung in den $x_i, y_i, z$ oder, was auf dasselbe hinauskommt, ist $Bf$ eine infinitesimale Transformation von erster Ordnung in den $x_i, y_i, z$, so sind zwei Fälle zu unterscheiden: entweder lässt $Bf$ aufgefasst als infinitesimale Punkttransformation des Raumes $x_i, y_i, z$ jede einzelne Richtung des Bündels: $z' = 0$ stehen oder es transformirt die Richtungen dieses Bündels wirklich.

Im ersten Falle hat $Bf$ bei Weglassung der Glieder von zweiter und höherer Ordnung die Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-9}{}
\begin{equation}\tag{9}
\sum_1^n{}^i \delta_i \mathbin{.} z p_i + \sum_1^n{}^i \varepsilon_i \mathbin{.} z q_i + \vartheta \left( \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots,
\end{equation}
wo die Constanten $\delta_i,\allowbreak{} \varepsilon_i,\allowbreak{} \vartheta$ alle möglichen Werthe haben können, nur dürfen sie natürlich nicht sämmtlich verschwinden.

Im zweiten Falle muss sich $Bf$ aus $n(2n + 1)$ infinitesimalen Transformationen erster Ordnung von der Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-10}{}
\begin{gather}
\left\{
\begin{aligned}
&x_i q_\varkappa + x_\varkappa q_i + \sum_1^n{}^j (\mathfrak{a}_{i\varkappa j} z p_j + \mathfrak{b}_{i\varkappa j} z q_j) + \mathfrak{c}_{i\varkappa} \left( \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots \\
&x_i p_\varkappa - y_\varkappa q_i + \sum_1^n{}^j (\mathfrak{a}'_{i\varkappa j} z p_j + \mathfrak{b}'_{i\varkappa j} z q_j) + \mathfrak{c}'_{i\varkappa} \left( \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots \\
&y_i p_\varkappa + y_\varkappa p_i + \sum_1^n{}^j (\mathfrak{a}''_{i\varkappa j} z p_j + \mathfrak{b}''_{i\varkappa j} z q_j) + \mathfrak{c}''_{i\varkappa} \left( \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots
\end{aligned}
\right. \tag{10} \\
\range{i, \varkappa = 1 \cdots n} \notag
\end{gather}
linear ableiten lassen; hierbei ist vorausgesetzt, dass die Constanten:
\[
\mathfrak{a}_{i\varkappa j}, \quad \mathfrak{b}_{i\varkappa j}, \quad \mathfrak{c}_{i\varkappa}, \quad \mathfrak{a}''_{i\varkappa j}, \quad \mathfrak{b}''_{i\varkappa j}, \quad \mathfrak{c}''_{i\varkappa}
\]
\Folio{470}{Kapitel 25}{lie-II-later}{\PrintNumber{470}{470}}bei Vertauschung von $i$ mit $\varkappa$ ihre Werthe nicht ändern; die weggelassenen Glieder sind von zweiter und höherer Ordnung in den $x_i, y_i, z$.

Wir sehen also: \textit{Unter denjenigen infinitesimalen Berührungstransformationen des Raumes $z, x_1 \cdots x_n$, die aufgefasst als infinitesimale Punkttransformationen des Raumes: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ den Punkt: $x_i = y_i = z = 0$ stehen lassen, giebt es nicht mehr als $n(2n + 1)$ von einander unabhängige, welche die $\infty^{n-1}$ Richtungen\Sic{2-K131} des Bündels: $z' = 0$ wirklich transformiren und aus denen sich keine infinitesimale Transformation linear ableiten lässt, welche jede einzelne Richtung dieses Bündels festhält. Hat man gerade $n(2n + 1)$ unabhängige infinitesimale Berührungstransformationen von der eben beschriebenen Beschaffenheit, so kann man dieselben stets aus $n(2n + 1)$ infinitesimalen Transformationen erster Ordnung von der Form} \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} \textit{linear ableiten.}

Nunmehr sind wir endlich im Stande, die Berührungstransformationsgruppen des Raumes $z, x_1 \cdots x_n$, welche wir in dem gegenwärtigen Kapitel bestimmen wollen, zu definiren. Wir verlangen von diesen Gruppen zweierlei:

\textit{Jede der gesuchten Gruppen soll \gesperrt{erstens} als Gruppe von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ transitiv sein und sie soll \gesperrt{zweitens} unter denjenigen ihrer infinitesimalen Transformationen, welche den Punkt von allgemeiner Lage: $x_i = y_i = z = 0$ invariant lassen, möglichst viele, also genauer gesagt gerade $n(2n + 1)$ solche von einander unabhängige enthalten, aus denen sich keine infinitesimale Transformation linear ableiten lässt, welche jede einzelne Richtung des Bündels: $z' = 0$ festhält.}

Es wird sich zeigen, dass jede Gruppe von Berührungstransformationen des Raumes $z, x_1 \cdots x_n$, welche die angegebenen beiden Eigenschaften besitzt, \textit{irreducibel} ist.

Die erste der aufgestellten beiden Forderungen besagt nach Abschnitt I, S. 217, Satz 5, dass die Gruppe in der Umgebung von: $x_i = y_i = z = 0$ gerade $2n + 1$ unabhängige infinitesimale Transformationen enthalten soll, welche in den $x_i, y_i, z$ von der nullten Ordnung sind und aus denen sich keine infinitesimale Transformation von erster Ordnung linear ableiten lässt. Mit andern Worten: \textit{die Gruppe soll $2n + 1$ infinitesimale Transformationen von der Form:}
\hypertarget{lie-tg-II-de-Kap-25-Eq-11}{}
\begin{gather}
p_i + \cdots, \quad q_i + \cdots, \quad r + \cdots \tag{11} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{enthalten, wo die weggelassenen Glieder von der ersten und von höherer Ordnung in den $x_i, y_i, z$ sind.}

\Folio{471}{Kapitel 25}{lie-II-later}{\PrintNumber{471}{471}}
Die zweite Forderung verlangt, dass die Gruppe in der Umgebung von $x_i = y_i = z = 0$ gerade $n(2n + 1)$ unabhängige infinitesimale Transformationen erster Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} enthalten soll. Ausserdem kann die Gruppe natürlich noch eine oder mehrere infinitesimale Transformationen erster Ordnung von der Form:
\begin{equation}\tag{9}
\sum_1^n{}^i \delta_i \mathbin{.} z p_i + \sum_1^n{}^i \varepsilon_i \mathbin{.} z q_i + \vartheta \left( \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots
\end{equation}
enthalten, denn unsere Forderungen sagen nichts darüber aus, wieviele infinitesimale Transformationen die Gruppe enthält, welche jede Richtung des Bündels: $z' = 0$ stehen lassen.

Erwähnt sei noch, dass die Gruppe ausser den $n(2n + 1)$ infinitesimalen Transformationen von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} und ausser gewissen von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-9}{(9)} keine andern infinitesimalen Transformationen von der ersten Ordnung in den $x_i, y_i, z$ enthalten kann, denn sie ist ja eine Gruppe von Berührungstransformationen des Raumes $z, x_1 \cdots x_n$ und alle ihre infinitesimalen Transformationen erster Ordnung haben daher nothwendig die Form \hyperlink{lie-tg-II-de-Kap-25-Eq-6}{(6)}.

\begin{kleindruck}
Die oben gegebene Definition der hier gesuchten Gruppen kann noch etwas anders gefasst werden. Da es nämlich nicht mehr als $n(2n + 1)$ unabhängige infinitesimale Berührungstransformationen giebt, welche den Punkt: $x_i = y_i = z = 0$ stehen lassen und aus denen sich keine infinitesimale Transformation linear ableiten lässt, welche jede Richtung des Bündels: $z' = 0$ festhält, so ist von vornherein klar, dass eine Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$ bei Festhaltung des Punktes: $x_i = y_i = z = 0$ die Richtungen des Bündels: $z' = 0$ höchstens $n(2n + 1)$-gliedrig transformiren kann. Hieraus ergiebt sich, dass wir die zweite unsrer beiden Forderungen auch so aussprechen können: Jede der gesuchten Gruppen soll als Gruppe von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ so beschaffen sein, dass sie, wenn man einen Punkt von allgemeiner Lage festhält, die $\infty^{2n-1}$ Richtungen des diesem Punkte zugeordneten Bündels in möglichst allgemeiner Weise, also gerade $n(2n + 1)$-gliedrig transformirt.
\end{kleindruck}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{114}

Von den Gruppen, um deren Bestimmung es sich handelt, wissen wir bereits, dass sie in der Umgebung von: $x_i = y_i = z = 0$ $n(2n + 1)$ unabhängige infinitesimale Transformationen erster Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} enthalten. Fraglich ist, ob noch andere infinitesimale Transformationen erster Ordnung auftreten, doch können wir schon soviel sagen, dass derartige Transformationen, wenn sie überhaupt auftreten, nothwendig die Form:
\Folio{472}{Kapitel 25}{lie-II-later}{\PrintNumber{472}{472}}
\begin{equation}\tag{9}
\sum_1^n{}^i \delta_i \mathbin{.} z p_i + \sum_1^n{}^i \varepsilon_i \mathbin{.} z q_i + \vartheta \left( \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots
\end{equation}
haben müssen.

Betrachten wir zunächst diejenigen Gruppen von der verlangten Beschaffenheit, welche keine Transformation von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-9}{(9)} enthalten. $G$ sei eine derartige Gruppe.

Die Gruppe $G$ enthält zugleich mit den Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} auch noch alle diejenigen, welche durch paarweise Combination der Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} entstehen. Nun wird bei paarweiser Combination der Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} jeder Ausdruck von der Form:
\[
x_i q_\varkappa + x_\varkappa q_i, \quad x_i p_\varkappa - y_\varkappa q_i, \quad y_i p_\varkappa + y_\varkappa p_i
\]
reproducirt, dagegen der Ausdruck:
\[
\sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r
\]
niemals, wären daher nicht alle $\mathfrak{c}_{i\varkappa},\allowbreak{} \mathfrak{c}'_{i\varkappa},\allowbreak{} \mathfrak{c}''_{i\varkappa}$ gleich Null, so müsste $G$ jedenfalls eine Transformation von der Form:
\[
\sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \sum_1^n{}^i (\delta_i \mathbin{.} z p_i + \varepsilon_i \mathbin{.} z q_i) + \cdots
\]
enthalten, was ausgeschlossen ist. Folglich müssen die $\mathfrak{c}_{i\varkappa},\allowbreak{} \mathfrak{c}'_{i\varkappa},\allowbreak{} \mathfrak{c}''_{i\varkappa}$ sämmtlich verschwinden.

Um die übrigen in \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} vorkommenden Coefficienten zu bestimmen, bemerken wir, dass in $G$ jedenfalls zwei Transformationen von der Form:
\begin{gather*}
x_i q_i + \sum_1^n{}^j (\alpha_{ij} z p_j + \beta_{ij} z q_j) + \cdots \\
y_i p_i + \sum_1^n{}^j (\alpha''_{ij} z p_j + \beta''_{ij} z q_j) + \cdots
\end{gather*}
auftreten; aus diesen erhalten wir durch Combination:
\[
x_i p_i - y_i q_i + \beta_{ii} z p_i - \alpha''_{ii} z q_i
\Sic{2-K132}\]
und indem wir diese Transformation wieder mit den beiden ersten combiniren, ergiebt sich:
\begin{align*}
- 2 x_i q_i &+ \alpha_{ii} z p_i - 2 \beta_{ii} z q_i + \cdots \\
2 y_i p_i &+ 2 \alpha''_{ii} z p_i - \beta''_{ii} z q_i + \cdots,
\end{align*}
lauter Transformationen, welche der Gruppe $G$ angehören.

\Folio{473}{Kapitel 25}{lie-II-later}{\PrintNumber{473}{473}}
Da $G$ keine Transformation von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-9}{(9)} enthält, so müssen $\alpha_{ii}$ und $\beta''_{ii}$ verschwinden und wir haben die Transformationen:
\begin{gather*}
(x_i + \beta_{ii} z) q_i + \cdots, \quad (y_i + \alpha''_{ii} z) p_i + \cdots \\
(x_i + \beta_{ii} z) p_i - (y_i + \alpha''_{ii} z) q_i + \cdots,
\end{gather*}
oder wenn wir zur Abkürzung setzen:
\[
x_i + \beta_{ii} z = x'_i, \quad y_i + \alpha''_{ii} z = y'_i
\]
die Transformationen:
\begin{gather*}
x'_i q'_i + \cdots, \quad x'_i p'_i - y'_i q'_i + \cdots, \quad y'_i p'_i + \cdots \\
\range{i = 1 \cdots n}.
\end{gather*}
Die übrigen Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} lassen sich jetzt schreiben:
\begin{gather*}
x'_i q'_\varkappa + x'_\varkappa q'_i + \sum_1^n{}^j (\lambda_{i\varkappa j} z p'_j + \mu_{i\varkappa j} z q'_j) + \cdots \\
x'_i p'_\varkappa - y'_\varkappa q'_i + \sum_1^n{}^j (\lambda'_{i\varkappa j} z p'_j + \mu'_{i\varkappa j} z q'_j) + \cdots \\
y'_i p'_\varkappa + y'_\varkappa p'_i + \sum_1^n{}^j (\lambda''_{i\varkappa j} z p'_j + \mu''_{i\varkappa j} z q'_j) + \cdots \\
\range{i, \varkappa = 1 \cdots n;\; i \neq \varkappa}.
\end{gather*}
Combiniren wir aber hier die erste Reihe mit: $x'_i p'_i - y'_i q'_i + \cdots$, so kommt:
\[
x'_i q'_\varkappa + x'_\varkappa q'_i - \lambda_{i\varkappa i} z p'_i + \mu_{i\varkappa i} z q'_i + \cdots
\]
und durch Vertauschung von $i$ mit $\varkappa$:
\[
x'_\varkappa q'_i + x'_i q'_\varkappa - \lambda_{\varkappa i \varkappa} z p'_\varkappa + \mu_{\varkappa i \varkappa} z q'_\varkappa + \cdots,
\]
also müssen alle $\lambda_{i\varkappa j}$ und alle $\mu_{i\varkappa j}$ gleich Null sein. In entsprechender Weise finden wir, dass auch die $\lambda'',\allowbreak{} \mu'',\allowbreak{} \lambda',\allowbreak{} \mu'$ alle verschwinden.

\textit{Enthält demnach eine Gruppe $G$ von der verlangten Beschaffenheit nur $n(2n + 1)$ infinitesimale Transformationen erster Ordnung von der Form} \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)}, \textit{aber keine Transformation von der Form} \hyperlink{lie-tg-II-de-Kap-25-Eq-9}{(9)}, \textit{so enthält sie gerade $n(2n + 1)$ unabhängige infinitesimale Transformationen erster Ordnung von der Gestalt:}
\hypertarget{lie-tg-II-de-Kap-25-Eq-I}{}
\begin{equation}\tag{I}
\left\{
\begin{gathered}
(x_i + \alpha_i z) q_\varkappa + (x_\varkappa + \alpha_\varkappa z) q_i + \cdots, \quad (y_i + \beta_i z) p_\varkappa + (y_\varkappa + \beta_\varkappa z) p_i + \cdots \\
(x_i + \alpha_i z) p_\varkappa - (y_\varkappa + \beta_\varkappa z) q_i + \cdots \\
\range{i, \varkappa = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
\textit{dagegen enthält sie keine infinitesimale Transformation von erster Ordnung in den $x_i, y_i, z$, in welcher sich die Glieder erster Ordnung nicht aus den Gliedern erster Ordnung der Transformationen} \hyperlink{lie-tg-II-de-Kap-25-Eq-I}{(I)} \textit{linear ableiten lassen. Die $2n$ Constanten $\alpha_1 \allowbreak{}\cdots \alpha_n,\allowbreak{} \beta_1 \allowbreak{}\cdots \beta_n$ bleiben hierbei vollständig unbestimmt.}

\Folio{474}{Kapitel 25}{lie-II-later}{\PrintNumber{474}{474}}
Wir kommen zu denjenigen Gruppen von der verlangten Beschaffenheit, welche ausser $n(2n + 1)$ Transformationen von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} wenigstens eine infinitesimale Transformation erster Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-9}{(9)} enthalten.

Enthält eine solche Gruppe $G$ keine Transformation von der besonderen Gestalt:
\hypertarget{lie-tg-II-de-Kap-25-Eq-12}{}
\begin{equation}\tag{12}
\sum_1^n{}^i \delta_i \mathbin{.} z p_i + \sum_1^n{}^i \varepsilon_i \mathbin{.} z q_i + \cdots,
\end{equation}
so kann sie ausser $n(2n + 1)$ infinitesimalen Transformationen erster Ordnung von der Gestalt \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} nur noch eine erster Ordnung von der Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-13}{}
\begin{equation}\tag{13}
\sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \sum_1^n{}^i \delta'_i \mathbin{.} z p_i + \sum_1^n{}^i \varepsilon'_i \mathbin{.} z q_i + \cdots
\end{equation}
enthalten. In diesem Falle kann man offenbar in den Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} die Coefficienten $\mathfrak{c}_{i\varkappa},\allowbreak{} \mathfrak{c}'_{i\varkappa},\allowbreak{} \mathfrak{c}''_{i\varkappa}$ alle gleich Null setzen und findet dann genau so wie vorhin, dass die Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} die Gestalt \hyperlink{lie-tg-II-de-Kap-25-Eq-I}{(I)} haben. Durch Combination von \hyperlink{lie-tg-II-de-Kap-25-Eq-13}{(13)} mit:
\[
(x_i + \alpha_i z) p_i - (y_i + \beta_i z) q_i + \cdots
\]
findet man dann:
\[
- \alpha_i z p_i + \beta_i z q_i - \delta'_i \mathbin{.} z p_i + \varepsilon'_i \mathbin{.} z q_i + \cdots,
\]
eine Transformation, welche von der zweiten Ordnung in den $x_i, y_i, z$ sein muss, da Transformationen von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-12}{(12)} in $G$ nicht vorkommen. Demnach ergiebt sich: $\delta'_i = - \alpha_i$, $\varepsilon'_i = - \beta_i$, so dass die Transformation \hyperlink{lie-tg-II-de-Kap-25-Eq-13}{(13)} in der Gestalt:
\[
\sum_1^n{}^\nu ((x_\nu + \alpha_\nu z) p_\nu + (y_\nu + \beta_\nu z) q_\nu) + 2 z \left( r - \sum_1^n{}^\nu (\alpha_\nu p_\nu + \beta_\nu q_\nu) \right) + \cdots
\]
erscheint.

Es bleibt noch der Fall übrig, dass die Gruppe $G$ ausser $n(2n + 1)$ Transformationen erster Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} noch wenigstens eine von der Gestalt:
\begin{equation}\tag{12}
\sum_1^n{}^i \delta_i \mathbin{.} z p_i + \sum_1^n{}^i \varepsilon_i \mathbin{.} z q_i + \cdots
\end{equation}
enthält.

In diesem Falle können wir zunächst voraussetzen, dass in den Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} alle $\mathfrak{c}_{i\varkappa},\allowbreak{} \mathfrak{c}'_{i\varkappa},\allowbreak{} \mathfrak{c}''_{i\varkappa}$ gleich Null sind. Enthält nämlich $G$ keine Transformation von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-13}{(13)}, so erkennen wir, wie auf \mbox{\hyperlink{lie-tg-II-de-S-472}{S.~472}} durch paarweise Combination der Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)}, dass
\Folio{475}{Kapitel 25}{lie-II-later}{\PrintNumber{475}{475}}die $\mathfrak{c},\allowbreak{} \mathfrak{c}',\allowbreak{} \mathfrak{c}''$ gleich Null sind, enthält dagegen $G$ eine Transformation von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-13}{(13)}, so können wir die $\mathfrak{c},\allowbreak{} \mathfrak{c}',\allowbreak{} \mathfrak{c}''$ vermöge dieser letzteren gleich Null machen.

Combiniren wir nun \hyperlink{lie-tg-II-de-Kap-25-Eq-12}{(12)} mit den Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)}, nachdem wir in denselben alle $\mathfrak{c},\allowbreak{} \mathfrak{c}',\allowbreak{} \mathfrak{c}''$ gleich Null gesetzt haben, so finden wir sofort, dass $G$ überhaupt alle die $2n$ infinitesimalen Transformationen:
\[
z p_i + \cdots, \quad z q_i + \cdots \range{i = 1 \cdots n}
\]
enthält; zu diesen Transformationen kann natürlich noch eine von der Form:
\[
\sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \cdots
\]
kommen.

Aus den eben durchgeführten Entwickelungen ergiebt sich Folgendes:

\textit{Enthält eine Gruppe $G$ von der verlangten Beschaffenheit ausser $n(2n + 1)$ Transformationen erster Ordnung von der Form} \hyperlink{lie-tg-II-de-Kap-25-Eq-10}{(10)} \textit{noch wenigstens eine von der Form} \hyperlink{lie-tg-II-de-Kap-25-Eq-9}{(9)}, \textit{so enthält sie entweder $n(2n + 1) + 1$ unabhängige infinitesimale Transformationen erster Ordnung von der Gestalt:}
\hypertarget{lie-tg-II-de-Kap-25-Eq-II}{}
\begin{equation}\tag{II}
\left\{
\begin{gathered}
(x_i + \alpha_i z) q_\varkappa + (x_\varkappa + \alpha_\varkappa z) q_i + \cdots, \quad (y_i + \beta_i z) p_\varkappa + (y_\varkappa + \beta_\varkappa z) p_i + \cdots \\
(x_i + \alpha_i z) p_\varkappa - (y_\varkappa + \beta_\varkappa z) q_i + \cdots \\
\sum_1^n{}^\nu ((x_\nu + \alpha_\nu z) p_\nu + (y_\nu + \beta_\nu z) q_\nu) + 2 z \left( r - \sum_1^n{}^\nu (\alpha_\nu p_\nu + \beta_\nu q_\nu) \right) + \cdots \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
\textit{oder $n(2n + 3)$ solche von der Gestalt:}
\hypertarget{lie-tg-II-de-Kap-25-Eq-III}{}
\begin{equation}\tag{III}
\left\{
\begin{gathered}
x_i q_\varkappa + x_\varkappa q_i + \cdots, \quad x_i p_\varkappa - y_\varkappa q_i + \cdots, \quad y_i p_\varkappa + y_\varkappa p_i + \cdots \\
z p_i + \cdots, \quad z q_i + \cdots \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
\textit{oder endlich $(n + 1)(2n + 1)$ solche von der Gestalt:}
\hypertarget{lie-tg-II-de-Kap-25-Eq-IV}{}
\begin{equation}\tag{IV}
\left\{
\begin{gathered}
x_i q_\varkappa + x_\varkappa q_i + \cdots, \quad x_i p_\varkappa - y_\varkappa q_i + \cdots, \quad y_i p_\varkappa + y_\varkappa p_i + \cdots \\
z p_i + \cdots, \quad z q_i + \cdot\cdot. \\
\sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \cdots \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
\textit{In jedem einzelnen dieser drei Fälle enthält die Gruppe nur solche}
\Folio{476}{Kapitel 25}{lie-II-later}{\PrintNumber{476}{476}}\textit{infinitesimale Transformationen erster Ordnung, deren Glieder erster Ordnung sich aus den Gliedern erster Ordnung der in dem betreffenden Falle angegebenen Transformationen linear ableiten lassen.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{115}

Auf Grund der bisherigen Entwickelungen können wir über die gesuchten Gruppen Folgendes aussagen:

\textit{Erstens.} Jede der gesuchten Gruppen enthält in der Umgebung von: $x_i = y_i = z = 0$ gerade $2n + 1$ unabhängige infinitesimale Transformationen nullter Ordnung von der Form:
\begin{gather}
p_i + \cdots, \quad q_i + \cdots, \quad r + \cdots \tag{11} \\
\range{i = 1 \cdots n}. \notag
\end{gather}

\textit{Zweitens.} Was die in einer solchen Gruppe vorkommenden infinitesimalen Transformationen von erster Ordnung in den $x_i, y_i, z$ anbetrifft, so sind vier verschiedene Fälle zu unterscheiden; die Gruppe kann nämlich entweder $n(2n + 1)$ oder $n(2n + 1) + 1$ oder $n(2n + 3)$ oder endlich $(n + 1)(2n + 1)$ unabhängige infinitesimale Transformationen von erster Ordnung enthalten, aus denen sich keine infinitesimale Transformation von zweiter oder höherer Ordnung linear ableiten lässt; die betreffenden infinitesimalen Transformationen erster Ordnung haben bezüglich die Formen: \hyperlink{lie-tg-II-de-Kap-25-Eq-I}{(I)}, \hyperlink{lie-tg-II-de-Kap-25-Eq-II}{(II)}, \hyperlink{lie-tg-II-de-Kap-25-Eq-III}{(III)}, \hyperlink{lie-tg-II-de-Kap-25-Eq-IV}{(IV)}.

Es fragt sich nunmehr noch, was für infinitesimale Transformationen von zweiter und höherer Ordnung in unsern Gruppen auftreten können.

Um die Beantwortung dieser Frage zu erleichtern, wollen wir uns den Umstand zu Nutze machen, dass wir Gruppen von Berührungstransformationen suchen, dass also alle vorkommenden infinitesimalen Transformationen infinitesimale Berührungstransformationen sind und als solche durch ihre charakteristischen Functionen vollständig bestimmt sind. Wir werden deshalb von jetzt ab statt der in unsern Gruppen enthaltenen infinitesimalen Transformationen die zugehörigen charakteristischen Functionen betrachten.

Zunächst gehen wir die infinitesimalen Berührungstransformationen, welche in den $x_i, y_i, z$ von der nullten oder von erster Ordnung sind, einzeln durch und schreiben uns für jede solche Transformation $Bf$ die Reihenentwickelung der zugehörigen charakteristischen Function $W$ auf; an der Hand der Tabelle \hyperlink{lie-tg-II-de-Kap-25-Eq-5}{(5)}, \mbox{\hyperlink{lie-tg-II-de-S-465}{S.~465}} hat das gar keine Schwierigkeit. Dadurch erhalten wir die folgende neue Tabelle:
\Folio{477}{Kapitel 25}{lie-II-later}{\PrintNumber{477}{477}}\hypertarget{lie-tg-II-de-Kap-25-Eq-14}{}
\begin{center}
\tablenumber{14}%
\begin{tabular}{|c|c|}
\hline
$Bf$ & $W$ \\
\hline\hline
$r + \cdots$ & $- 1 + \cdots$ \\
$p_i + \cdots$ & $y_i + \mu_i z + \cdots$ \\
$q_i + \cdots$ & $- x_i - \lambda_i z + \cdots$ \\
$x_i q_\varkappa + x_\varkappa q_i + \cdots$ & $- x_i x_\varkappa - \lambda_{i\varkappa} z^2 + \cdots$ \\
$x_i p_\varkappa - y_\varkappa q_i + \cdots$ & $x_i y_\varkappa + \mu_{i\varkappa} z^2 + \cdots$ \\
$y_i p_\varkappa + y_\varkappa p_i + \cdots$ & $y_i y_\varkappa + \nu_{i\varkappa} z^2 + \cdots$ \\
$\displaystyle \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \cdots$ & $- 2 z + \cdots$ \\
$z p_i + \cdots$ & $y_i z + \sigma_i z^2 + \cdots$ \\
$z q_i + \cdots$ & $- x_i z - \tau_i z^2 + \cdots$ \\
\hline
\end{tabular}~.
\end{center}
Hier sind die $\lambda_i,\allowbreak{} \mu_i,\allowbreak{} \lambda_{i\varkappa},\allowbreak{} \mu_{i\varkappa},\allowbreak{} \nu_{i\varkappa},\allowbreak{} \sigma_i,\allowbreak{} \tau_i$ gewisse Constanten, die unbestimmt bleiben, und die weggelassenen Glieder sind überall von höherer Ordnung in den $x_i, y_i, z$ als die geschriebenen.

Die Tabelle \hyperlink{lie-tg-II-de-Kap-25-Eq-14}{(14)} liefert offenbar im Allgemeinen auch umgekehrt für jede charakteristische Function $W$, deren Reihenentwickelung nach den $x_i, y_i, z$ mit Gliedern nullter, erster oder zweiter Ordnung beginnt, die Glieder niedrigster Ordnung in der Entwickelung der zugehörigen infinitesimalen Berührungstransformation $Bf$. Ausgenommen sind nur die charakteristischen Functionen von der Form: $1 + \cdots,\allowbreak{} \; z + \cdots,\allowbreak{} \; z^2 + \cdots$. Zu: $1 + \cdots$ gehört nämlich eine infinitesimale Transformation nullter Ordnung von der Form:
\[
- r + \sum_1^n{}^i \alpha'_i p_i + \sum_1^n{}^i \beta'_i q_i + \cdots
\]
und zu: $- 2 z + \cdots$ eine infinitesimale Transformation erster Ordnung von der Form:
\begin{gather*}
\sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \sum_{i\varkappa}^{1 \cdots n} \{ \alpha'_{i\varkappa} (x_i q_\varkappa + x_\varkappa q_i) + \\
+ \beta'_{i\varkappa} (x_i p_\varkappa - y_\varkappa q_i) + \gamma'_{i\varkappa} (y_i p_\varkappa + y_\varkappa p_i) \} + \\
+ \sum_1^n{}^i (\delta'_i \mathbin{.} z p_i + \varepsilon'_i \mathbin{.} z q_i) + \cdots;
\end{gather*}
hier bleiben die Constanten $\alpha'_i,\allowbreak{} \beta'_i,\allowbreak{} \alpha'_{i\varkappa},\allowbreak{} \beta'_{i\varkappa},\allowbreak{} \gamma'_{i\varkappa},\allowbreak{} \delta'_i,\allowbreak{} \varepsilon'_i$ unbestimmt. Zu: $z^2 + \cdots$ dagegen gehört eine infinitesimale Berührungstransformation, welche in den $x_i, y_i, z$ von der zweiten Ordnung ist.

\Folio{478}{Kapitel 25}{lie-II-later}{\PrintNumber{478}{478}}
Wir wollen jetzt die gemachten Bemerkungen auf die von uns gesuchten Gruppen anwenden. Dabei behandeln wir die vier Fälle, welche gemäss den vier möglichen Formen der infinitesimalen Transformationen erster Ordnung zu unterscheiden sind, jeden für sich.

\textit{Erster Fall.} Jede hierher gehörige Gruppe enthält $2n + 1$ infinitesimale Transformationen nullter Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-11}{(11)} und $n(2n + 1)$ solche erster Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-I}{(I)}; zu diesen infinitesimalen Transformationen gehören die nachstehenden charakteristischen Functionen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \lambda_i z + \cdots, \quad y_i + \mu_i z + \cdots \\
(x_i + \alpha_i z)(x_\varkappa + \alpha_\varkappa z) + \lambda_{i\varkappa} z^2 + \cdots, \quad (y_i + \beta_i z)(y_\varkappa + \beta_\varkappa z) + \nu_{i\varkappa} z^2 + \cdots \\
(x_i + \alpha_i z)(y_\varkappa + \beta_\varkappa z) + \mu_{i\varkappa} z^2 + \cdots \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Die vorhin gemachten Bemerkungen zeigen überdies, dass die Gruppe keine charakteristische Function von der Form: $z + \cdots$ enthalten kann, und dass sie ebensowenig eine von der Form:
\[
\sum_1^n{}^i (\delta_i \mathbin{.} x_i z + \varepsilon_i \mathbin{.} y_i z) + \vartheta z^2 + \cdots
\]
enthalten kann, in welcher die Constanten: $\delta_1 \allowbreak{}\cdots \delta_n,\allowbreak{} \varepsilon_1 \allowbreak{}\cdots \varepsilon_n$ nicht sämmtlich verschwinden. Die Gruppe enthält demnach ausser denen von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-15}{(15)} keine charakteristische Function, deren Reihenentwickelung mit Gliedern nullter, erster oder zweiter Ordnung beginnt, nur das Vorhandensein oder Nichtvorhandensein einer charakteristischen Function von der Form: $z^2 + \cdots$ bleibt vorläufig noch unentschieden.

Combiniren wir die charakteristischen Functionen, welche in der zweiten und dritten Reihe von \hyperlink{lie-tg-II-de-Kap-25-Eq-15}{(15)} stehen, paarweise mit einander, so bekommen wir nach \mbox{\hyperlink{lie-tg-II-de-S-463}{S.~463}} f. $n(2n + 1)$ Functionen von der Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
(x_i + \alpha_i z)(x_\varkappa + \alpha_\varkappa z) + \cdots, \quad (y_i + \beta_i z)(y_\varkappa + \beta_\varkappa z) + \cdots \\
(x_i + \alpha_\varkappa z)(y_\varkappa + \beta_\varkappa z) + \cdots,
\end{gathered}
\right.
\Sic{2-K134}\end{equation}
welche natürlich ebenfalls in der Gruppe enthalten sein müssen, folglich können wir ohne Beschränkung der Allgemeinheit die $\lambda_{i\varkappa},\allowbreak{} \mu_{i\varkappa},\allowbreak{} \nu_{i\varkappa}$ alle gleich Null setzen. Um die $\lambda_i, \mu_i$ zu bestimmen, combiniren wir:
\[
x_i + \lambda_i z + \cdots, \quad y_i + \mu_i z + \cdots
\]
mit den Functionen \hyperlink{lie-tg-II-de-Kap-25-Eq-16}{(16)} und finden die charakteristischen Functionen:
\[
x_i + \alpha_i z + \cdots, \quad y_i + \beta_i z + \cdots,
\]
nun aber tritt eine charakteristische Function von der Form: $z + \cdots$ nicht auf, also schliessen wir, dass $\lambda_i = \alpha_i$ und $\mu_i = \beta_i$ ist.

\Folio{479}{Kapitel 25}{lie-II-later}{\PrintNumber{479}{479}}
Im ersten Falle besitzen demnach die charakteristischen Functionen der auftretenden infinitesimalen Transformationen nullter und erster Ordnung die Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-Ip}{}
\begin{equation}\tag{I$'$}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \alpha_i z + \cdots, \quad y_i + \beta_i z + \cdots \\
(x_i + \alpha_i z)(x_\varkappa + \alpha_\varkappa z) + \cdots, \quad (y_i + \beta_i z)(y_\varkappa + \beta_\varkappa z) + \cdots \\
(x_i + \alpha_i z)(y_\varkappa + \beta_\varkappa z) + \cdots \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Keine der betreffenden Gruppen enthält eine charakteristische Function von der Form: $z + \cdots$; sollte eine charakteristische Function vorkommen, deren Reihenentwickelung mit Gliedern zweiter Ordnung beginnt und deren Glieder niedrigster Ordnung sich nicht aus:
\begin{gather*}
(x_i + \alpha_i z)(x_\varkappa + \alpha_\varkappa z), \quad (x_i + \alpha_i z)(y_\varkappa + \beta_\varkappa z), \quad (y_i + \beta_i z)(y_\varkappa + \beta_\varkappa z) \\
\range{i, \varkappa = 1 \cdots n}
\end{gather*}
linear ableiten lassen, so müsste die nothwendig auf die Form: $z^2 + \cdots$ gebracht werden können.

Im \textit{zweiten Falle} erkennen wir genau in derselben Weise, dass die infinitesimalen Transformationen nullter und erster Ordnung der dahin gehörigen Gruppen die charakteristischen Functionen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-IIp}{}
\begin{equation}\tag{II$'$}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \alpha_i z + \cdots, \quad y_i + \beta_i z + \cdots, \quad z + \cdots \\
(x_i + \alpha_i z)(x_\varkappa + \alpha_\varkappa z) + \cdots, \quad (y_i + \beta_i z)(y_\varkappa + \beta_\varkappa z) + \cdots \\
(x_i + \alpha_i z)(y_\varkappa + \beta_\varkappa z) + \cdots \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
besitzen. Von solchen charakteristischen Functionen, deren Reihenentwickelungen mit andern Gliedern zweiter Ordnung beginnen, kann höchstens noch: $z^2 + \cdots$ hinzukommen.

Im \textit{dritten Falle} erhalten wir die charakteristischen Functionen:
\begin{gather*}
1 + \cdots, \quad x_i + \lambda_i z + \cdots, \quad y_i + \mu_i z + \cdots \\
x_i x_\varkappa + \lambda_{i\varkappa} z^2 + \cdots, \quad x_i y_\varkappa + \mu_{i\varkappa} z^2 + \cdots, \quad y_i y_\varkappa + \nu_{i\varkappa} z^2 + \cdots \\
z x_i + \sigma_i z^2 + \cdots, \quad z y_i + \tau_i z^2 + \cdots \\
\range{i, \varkappa = 1 \cdots n},
\end{gather*}
eine Function von der Form: $z + \cdots$ kann nicht auftreten. Nun ergiebt sich aber durch Combination der beiden charakteristischen Functionen: $y_i + \mu_i z^2 + \cdots$\Sic{2-K135} und: $z x_i + \sigma_i z^2 + \cdots$ doch die Function: $z + \cdots$, wir kommen also auf einen Widerspruch, \textit{folglich kann es überhaupt keine Berührungstransformationsgruppen geben, welche unter den dritten Fall gehören.}

Endlich im \textit{vierten Falle} haben die charakteristischen Functionen der auftretenden infinitesimalen Transformationen nullter und erster Ordnung die Form:
\Folio{480}{Kapitel 25}{lie-II-later}{\PrintNumber{480}{480}}
\begin{gather*}
1 + \cdots, \quad x_i + \lambda_i z + \cdots, \quad y_i + \mu_i z + \cdots, \quad z + \cdots \\
x_i x_\varkappa + \lambda_{i\varkappa} z^2 + \cdots, \quad x_i y_\varkappa + \mu_{i\varkappa} z^2 + \cdots, \quad y_i y_\varkappa + \nu_{i\varkappa} z^2 + \cdots \\
z x_i + \sigma_i z^2 + \cdots, \quad z y_i + \tau_i z^2 + \cdots \\
\range{i, \varkappa = 1 \cdots n}.
\end{gather*}
Hier finden wir sofort durch Combination der Functionen:
\[
x_i + \lambda_i z + \cdots, \quad y_i + \mu_i z + \cdots, \quad z x_i + \sigma_i z^2 + \cdots, \quad z y_i + \tau_i z^2 + \cdots
\]
mit: $x_i y_i + \mu_{ii} z^2 + \cdots$, dass wir alle $\lambda_i,\allowbreak{} \mu_i,\allowbreak{} \sigma_i,\allowbreak{} \tau_i$ gleich Null setzen können; dass wir auch die $\lambda_{i\varkappa},\allowbreak{} \mu_{i\varkappa},\allowbreak{} \nu_{i\varkappa}$ gleich Null setzen können, sehen wir in derselben Weise wie auf \mbox{\hyperlink{lie-tg-II-de-S-478}{S.~478}} ein. Nun ergiebt sich aber:
\[
\{y_i z + \cdots, \quad x_i z + \cdots\} = z^2 + \cdots,
\]
also kommen in den hierher gehörigen Gruppen die folgenden charakteristischen Functionen vor:
\hypertarget{lie-tg-II-de-Kap-25-Eq-IVp}{}
\begin{equation}\tag{IV$'$}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \cdots, \quad y_i + \cdots, \quad z + \cdots \\
x_i x_\varkappa + \cdots, \quad x_i y_\varkappa + \cdots, \quad y_i y_\varkappa + \cdots \\
z x_i + \cdots, \quad z y_i + \cdots, \quad z^2 + \cdots \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Abgesehen von: $z^2 + \cdots$ sind das die charakteristischen Functionen aller vorhandenen infinitesimalen Transformationen nullter und erster Ordnung.

Drei Fälle bleiben demnach zu unterscheiden und in jedem dieser drei Fälle kennen wir die Anfangsglieder aller auftretenden charakteristischen Functionen, deren Reihenentwickelungen mit Gliedern nullter, erster oder zweiter Ordnung beginnen. Ausgenommen ist allerdings die Function: $z^2 + \cdots$, deren Auftreten in den beiden ersten Fällen noch ungewiss ist, während sie im letzten Falle sicher vorhanden ist.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{116}

Zu den schon vorhandenen charakteristischen Functionen können in jedem unsrer drei Fälle möglicherweise noch andere hinzukommen, nämlich ausser: $z^2 + \cdots$ auch solche, deren Reihenentwickelungen mit Gliedern dritter oder noch höherer Ordnung beginnen. Da wir es aber mit endlichen continuirlichen Gruppen zu thun haben, so muss es nach Abschn. I, Theor. 29, S.~192 für jede der verlangten Gruppen eine endliche positive ganze Zahl $s' \geqq 1$ geben von solcher Beschaffenheit, dass die betreffende Gruppe zwar infinitesimale Transformationen von $s'$-ter oder niedrigerer Ordnung in den $x_i, y_i, z$ enthält, aber keine
\Folio{481}{Kapitel 25}{lie-II-later}{\PrintNumber{481}{481}}von $(s' + 1)$-ter oder höherer Ordnung. Hieraus folgt sogleich, dass zu jeder der verlangten Gruppen eine endliche positive ganze Zahl $s > 2$\Sic{2-K136} gehört von solcher Beschaffenheit, dass die Gruppe zwar charakteristische Functionen enthält, deren Reihenentwickelungen mit Gliedern $s$-ter oder niedrigerer Ordnung beginnen, nicht aber solche, in welchen die Anfangsglieder von $(s + 1)$-ter oder höherer Ordnung in den $x, y, z$ sind. Die Zahl $s$ ist dann offenbar entweder gleich $s'$ oder gleich $s' + 1$.

Um nun die Anfangsglieder der etwa noch hinzukommenden charakteristischen Functionen zu bestimmen, gehen wir davon aus, dass in jedem der drei zu besprechenden Fälle charakteristische Functionen von der Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{gathered}
1 + \cdots \\
(x_i + \alpha_i z)(x_\varkappa + \alpha_\varkappa z) + \cdots, \quad (y_i + \beta_i z)(y_\varkappa + \beta_\varkappa z) + \cdots \\
(x_i + \alpha_i z)(y_\varkappa + \beta_\varkappa z) + \cdots \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
auftreten. Unter $G$ verstehen wir irgend eine Gruppe, welche unter einen der drei Fälle gehört. Ist $s$ die vorhin definirte zu $G$ gehörige ganze Zahl, so sei:
\hypertarget{lie-tg-II-de-Kap-25-Eq-18}{}
\begin{equation}\tag{18}
\psi^{(s)}(x_1 \cdots x_n, y_1 \cdots y_n, z) + \cdots
\end{equation}
eine in $G$ vorkommende charakteristische Function, deren Reihenentwickelung mit Gliedern $s$-ter Ordnung beginnt; dabei bedeutet $\psi^{(s)}$ eine ganze homogene Function $s$-ter Ordnung seiner Argumente, die fortgelassenen Glieder sind von $(s + 1)$-ter und höherer Ordnung.

Der Kürze wegen setzen wir:
\begin{gather*}
x_i + \alpha_i z = x_i', \quad y_i + \beta_i z = y_i' \\
\range{i = 1 \cdots n},
\end{gather*}
so dass die charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-25-Eq-17}{(17)} die Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-17p}{}
\begin{gather}
1 + \cdots, \quad x_i' x_\varkappa' + \cdots, \quad x_i' y_\varkappa' + \cdots, \quad y_i' y_\varkappa' + \cdots \tag{17$'$} \\
\range{i, \varkappa = 1 \cdots n} \notag
\end{gather}
erhalten, während: $\psi^{(s)} + \cdots$ etwa die Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-18p}{}
\begin{equation}\tag{18$'$}
\bar{\psi}^{(s)}(x_1' \cdots x_n', y_1' \cdots y_n', z) + \cdots
\end{equation}
annimmt.

Für die Rechnung mit den charakteristischen Functionen macht die Einführung der $x', y'$ an Stelle der $x, y$ so gut wie keinen Unterschied. Haben wir nämlich zwei charakteristische Functionen:
\[
F^{(\lambda)}(x, y, z) + \cdots, \quad F^{(\mu)}(x, y, z) + \cdots,
\]
deren Glieder niedrigster Ordnung: $F^{(\lambda)}$ und $F^{(\mu)}$ bezüglich von den
\Folio{482}{Kapitel 25}{lie-II-later}{\PrintNumber{482}{482}}Ordnungen $\lambda$ und $\mu$ sind, und combiniren wir diese beiden Functionen mit einander, so bekommen wir nach \mbox{\hyperlink{lie-tg-II-de-S-463}{S.~463}} f. eine charakteristische Function, deren Glied niedrigster Ordnung die Ordnung $\lambda + \mu - 2$ hat und die Form besitzt:
\[
\sum_1^n{}^i \left(\frac{\partial F^{(\lambda)}}{\partial y_i} \frac{\partial F^{(\mu)}}{\partial x_i} - \frac{\partial F^{(\lambda)}}{\partial x_i} \frac{\partial F^{(\mu)}}{\partial y_i}\right);
\]
in $x_1' \allowbreak{}\cdots x_n',\allowbreak{} y_1' \allowbreak{}\cdots y_n',\allowbreak{} z$ schreibt sich aber dieses Glied niedrigster Ordnung ganz in derselben Weise, denn es erhält die Form:
\[
\sum_1^n{}^i \left(\frac{\partial F^{(\lambda)}}{\partial y_i'} \frac{\partial F^{(\mu)}}{\partial x_i'} - \frac{\partial F^{(\lambda)}}{\partial x_i'} \frac{\partial F^{(\mu)}}{\partial y_i'}\right).
\]
Diese Form ist es, welche wir im Folgenden vorzugsweise benutzen werden.

Es sei \textit{erstens} $\bar{\psi}^{(s)}(x',\allowbreak{} y',\allowbreak{} z)$ nicht ganz von $x_1' \allowbreak{}\cdots x_n',\allowbreak{} y_1' \allowbreak{}\cdots y_n'$ frei. Dann schaffen wir zunächst alle $y_i'$ fort, indem wir die Function \hyperlink{lie-tg-II-de-Kap-25-Eq-18p}{$(18')$} mit gewissen der Functionen:
\[
x_1^{\prime 2} + \cdots, \cdots x_n^{\prime 2} + \cdots
\]
genügend oft combiniren. Auf diese Weise erhalten wir eine der Gruppe $G$ angehörige charakteristische Function von der Form:
\[
\chi^{(s)}(x_1' \cdots x_n', z) + \cdots,
\]
wo $\chi^{(s)}$ wieder eine ganze homogene Function seiner Argumente ist und in Folge der gemachten Voraussetzung weder identisch verschwindet noch von allen $x_i'$ frei ist. Um nunmehr alle vorhandenen $x_i'$ mit Ausnahme von $x_1'$ zu entfernen, combiniren wir hinreichend oft mit geeigneten unter den Functionen:
\[
x_1' y_\varkappa' + \cdots \range{\varkappa = 2 \cdots n}
\]
und kommen so auf eine charakteristische Function:
\[
\omega^{(s)}(x_1', z) + \cdots,
\]
wo $\omega^{(s)}$ wiederum homogen von $s$-ter Ordnung ist und $x_1'$ sicher enthält. Hat die höchste in $\omega^{(s)}$ vorkommende Potenz von $x_1'$ den Exponenten $m$, wo $0 < m \leqq s$ ist, so combiniren wir die Function: $\omega^{(s)} + \cdots$ $m$ Male hintereinander mit: $y_1^{\prime 2} + \cdots$ und finden so die charakteristische Function:
\hypertarget{lie-tg-II-de-Kap-25-Eq-19}{}
\begin{equation}\tag{19}
y_1^{\prime m} \mathbin{.} z^{s-m} + \cdots,
\end{equation}
welche natürlich ebenfalls in $G$ enthalten ist. Durch ebenso oft wiederholte Combination mit: $x_1^{\prime 2} + \cdots$ folgt hieraus:
\[
x_1^{\prime m} \mathbin{.} z^{s-m} + \cdots
\]
\Folio{483}{Kapitel 25}{lie-II-later}{\PrintNumber{483}{483}}und diese charakteristische Function ergiebt endlich mit \hyperlink{lie-tg-II-de-Kap-25-Eq-19}{(19)} combinirt:
\[
x_1^{\prime m-1} \mathbin{.} y_1^{\prime m-1} \mathbin{.} z^{2s-2m} + \cdots,
\]
also eine Function, deren Reihenentwickelung mit einem Gliede $(2s - 2)$-ter Ordnung beginnt. Hier muss nothwendig: $2s - 2 \leqq s$ sein, oder, da $s > 1$ ist: $s = 2$. Die oben angenommene charakteristische Function \hyperlink{lie-tg-II-de-Kap-25-Eq-18p}{$(18')$} beginnt demnach mit Gliedern zweiter Ordnung, welche nicht blos von $z$ allein abhängen. Was aber für charakteristische Functionen von dieser Beschaffenheit in $G$ vorkommen können, das wissen wir bereits.

Es sei \textit{zweitens} --- eine dritte Möglichkeit ist nicht vorhanden --- $\overline{\psi}^{(s)}$ von $x'_1 \cdots x'_n$, $y'_1 \cdots y'_n$ frei, so dass die charakteristische Function \hyperlink{lie-tg-II-de-Kap-25-Eq-18}{(18)} die Form:
\[
z^s + \cdots
\]
besitzt. In diesem Falle combiniren wir: $z^s + \cdots$ mit: $1 + \cdots$ und bekommen nach \mbox{\hyperlink{lie-tg-II-de-S-464}{S.~464}} die Function:
\[
z^{s-1} + \cdots,
\]
welche ihrerseits mit: $z^s + \cdots$ combinirt die Function:
\[
z^{2s-2} + \cdots
\]
liefert, es muss also $2s - 2 \leqq s$ sein oder $s = 2$. Wir schliessen hieraus:

\textit{Zu den bereits bekannten charakteristischen Functionen kann höchstens noch: $z^2 + \cdots$ hinzukommen, diese tritt aber jedenfalls nur dann auf, wenn auch: $z + \cdots$ vorkommt.}

Jetzt betrachten wir die drei Fälle einzeln.

\textit{Erster Fall.} Weil: $z + \cdots$ nicht vorkommt, treten nur die bekannten Functionen \hyperlink{lie-tg-II-de-Kap-25-Eq-Ip}{(I$'$)} auf (s. \mbox{\hyperlink{lie-tg-II-de-S-479}{S.~479}}).

\textit{Zweiter Fall.} Setzen wir zur Abkürzung:
\[
x_i + \alpha_i z = x'_i, \quad y_i + \beta_i z = y'_i \range{i = 1 \cdots n},
\]
so enthält jede hierher gehörige Gruppe $G$ folgende infinitesimale Transformationen von nullter und erster Ordnung in den $x', y', z$:
\hypertarget{lie-tg-II-de-Kap-25-Eq-IIpp}{}
\begin{equation}\tag{II$''$}
\left\{
\begin{gathered}
p'_i + \cdots, \quad q'_i + \cdots, \quad r + \cdots \\
x'_i q'_\varkappa + x'_\varkappa q'_i + \cdots, \quad x'_i p'_\varkappa - y'_\varkappa q'_i + \cdots, \quad y'_i p'_\varkappa + y'_\varkappa p'_i + \cdots \\
\sum_1^n{}^\nu (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z r + \cdots \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Träte ausser den schon bekannten charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-25-Eq-IIp}{(II$'$)} auf \mbox{\hyperlink{lie-tg-II-de-S-479}{S.~479}} auch noch: $z^2 + \cdots$ auf, so enthielte $G$ eine infinitesimale Transformation zweiter Ordnung:
\Folio{484}{Kapitel 25}{lie-II-later}{\PrintNumber{484}{484}}\[
\sum_1^n{}^i (\xi_i^{(2)} p'_i + \eta_i^{(2)} q'_i) + z^2 r + \cdots,
\]
unter den $\xi_i^{(2)}$, $\eta_i^{(2)}$ ganze homogene Functionen zweiter Ordnung von $x'_1 \cdots x'_n$, $y'_1 \cdots y'_n$, $z$ verstanden. Käme nun $z$ in einer der $2n$ Functionen $\xi_i^{(2)}$, $\eta_i^{(2)}$ vor, so ergäbe sich durch Combination mit einer der Transformationen: $p'_i + \cdots$, $q'_i + \cdots$, $r + \cdots$ eine Transformation:
\begin{gather*}
\sum_{i\varkappa}^{1 \cdots n} (\lambda_{i\varkappa} x'_i p'_\varkappa + \mu_{i\varkappa} x'_i q'_\varkappa + \nu_{i\varkappa} y'_i p'_\varkappa + \varrho_{i\varkappa} y'_i q'_\varkappa) + \\
+ \sum_1^n{}^i (a_i z p'_i + b_i z q'_i) + 2 \varepsilon z r + \cdots,
\end{gather*}
in welcher die $a_i$ und $b_i$ nicht sämmtlich verschwänden. Eine solche Transformation ist aber ausgeschlossen, da alle in $G$ vorkommenden infinitesimalen Transformationen erster Ordnung aus den Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-IIpp}{(II$''$)} auf \mbox{\hyperlink{lie-tg-II-de-S-483}{S.~483}} linear abgeleitet werden können (wenigstens soweit es auf die Glieder erster Ordnung ankommt). Wären andrerseits die $\xi_i^{(2)}$, $\eta_i^{(2)}$ sämmtlich von $z$ frei, so ergäbe sich durch Combination mit: $r + \cdots$ die ebenfalls nicht vorkommende Transformation: $z r + \cdots$. Folglich kann $G$ die charakteristische Function: $z^2 + \cdots$ nicht enthalten, sondern nur die auf \mbox{\hyperlink{lie-tg-II-de-S-479}{S.~479}} angegebenen Functionen \hyperlink{lie-tg-II-de-Kap-25-Eq-IIp}{(II$'$)}.

\textit{Letzter Fall.} Jede hierher gehörige Gruppe $G$ enthält die charakteristischen Functionen:
\begin{equation}\tag{IV$'$}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \cdots, \quad y_i + \cdots, \quad z + \cdots \\
x_i x_\varkappa + \cdots, \quad x_i y_\varkappa + \cdots, \quad y_i y_\varkappa + \cdots \\
z x_i + \cdots, \quad z y_i + \cdots, \quad z^2 + \cdots \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
sonst aber keine weiter. Der Function: $z^2 + \cdots$ entspricht nun eine infinitesimale Transformation von der Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-20}{}
\begin{equation}\tag{20}
\sum_1^n{}^i (\xi_i^{(2)} p_i + \eta_i^{(2)} q_i) + z^2 r + \cdots,
\end{equation}
offenbar die einzige in $G$ vorkommende infinitesimale Transformation zweiter Ordnung, während Transformationen dritter Ordnung überhaupt gar nicht auftreten. Unter $\xi_i^{(2)}$, $\eta_i^{(2)}$ verstehen wir natürlich ganze homogene Functionen zweiten Grades von $x_1 \cdots x_n$, $y_1 \cdots y_n$, $z$.

Combiniren wir die infinitesimale Transformation \hyperlink{lie-tg-II-de-Kap-25-Eq-20}{(20)} mit:
\[
z p_\nu + \cdots, \quad y_\nu p_\nu + \cdots,
\]
so erhalten wir infinitesimale Transformationen von der Gestalt:
\Folio{485}{Kapitel 25}{lie-II-later}{\PrintNumber{485}{485}}
\hypertarget{lie-tg-II-de-Kap-25-Eq-21}{}
\begin{equation}\tag{21}
\left\{
\begin{gathered}
\sum_1^n{}^i z \frac{\partial \xi_i^{(2)}}{\partial x_\nu} p_\nu + \sum_1^n{}^i z \frac{\partial \eta_i^{(2)}}{\partial x_\nu} q_\nu - z^2 p_\nu + \cdots \\
\sum_1^n{}^i y_\nu \frac{\partial \xi_i^{(2)}}{\partial x_\nu} p_\nu + \sum_1^n{}^i y_\nu \frac{\partial \eta_i^{(2)}}{\partial x_\nu} q_\nu - \eta_\nu^{(2)} p_\nu + \cdots \\
\range{\nu = 1 \cdots n},
\end{gathered}
\right.
\Sic{2-K138}\end{equation}
wo die weggelassenen Glieder von höherer als der zweiten Ordnung sind. Nun enthält $G$ blos eine infinitesimale Transformation von zweiter Ordnung, nämlich \hyperlink{lie-tg-II-de-Kap-25-Eq-20}{(20)}, die Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-21}{(21)} aber, die auch von der zweiten sind, haben nicht die Form \hyperlink{lie-tg-II-de-Kap-25-Eq-20}{(20)}, folglich müssen sie identisch verschwinden. Insbesondere müssen daher in \hyperlink{lie-tg-II-de-Kap-25-Eq-21}{(21)} auch alle Glieder zweiter Ordnung verschwinden, setzen wir aber die Glieder zweiter Ordnung, mit welchen $p_\nu$ multiplicirt ist, gleich Null, so bekommen wir:
\[
\frac{\partial \xi_\nu^{(2)}}{\partial x_\nu} = z, \quad y_\nu \frac{\partial \xi_\nu^{(2)}}{\partial x_\nu} = \eta_\nu^{(2)},
\]
also: $\eta_\nu^{(2)} = y_\nu z$. Ebenso wird selbstverständlich: $\xi_\nu^{(2)} = x_\nu z$, so dass die infinitesimale Transformation zweiter Ordnung \hyperlink{lie-tg-II-de-Kap-25-Eq-20}{(20)} die Gestalt hat:
\hypertarget{lie-tg-II-de-Kap-25-Eq-20p}{}
\begin{equation}\tag{20$'$}
\sum_1^n{}^\nu z (x_\nu p_\nu + y_\nu q_\nu) + z^2 r + \cdots.
\end{equation}

Nunmehr kennen wir für alle die gesuchten Gruppen die Glieder niedrigster Ordnung der auftretenden charakteristischen Functionen und der auftretenden infinitesimalen Transformationen. Wir können daher insbesondere schon jetzt übersehen, wieviele Parameter die gesuchten Gruppen haben können. Zum Beispiel enthält jede Gruppe, welche unter den ersten Fall gehört, gerade
\[
2n + 1 + n(2n + 1) = (n + 1)(2n + 1)
\]
unabhängige infinitesimale Transformationen und ist daher
\[
(n + 1)(2n + 1)\text{-\textit{gliedrig}}.
\]
Jede unter den zweiten Fall gehörige Gruppe ist
\[
\bigl((n + 1)(2n + 1) + 1\bigr)\text{-\textit{gliedrig}},
\]
im letzten Falle ergeben sich endlich Gruppen, welche
\[
(n + 2)(2n + 1) + 1 = (n + 1)(2n + 3)
\]
Parameter enthalten.

Es bleibt noch übrig die Relationen aufzustellen, welche zwischen den infinitesimalen Transformationen der gesuchten Gruppen bestehen und sodann diese Gruppen selbst zu bestimmen.

\par\Needspace{5\baselineskip}
\Folio{486}{Kapitel 25}{lie-II-later}{\PrintNumber{486}{486}}
\LiePar{lie-tg-II-de}{117}

\begin{center}
\textbf{Erster Fall.}
\end{center}

Hier sind alle $(n + 1)(2n + 1)$-gliedrigen Gruppen von Berührungstransformationen zu bestimmen, welche in der Umgebung des Werthsystems: $x_i = y_i = z = 0$ von allgemeiner Lage $2n + 1$ infinitesimale Transformationen nullter Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-11}{(11)} (s. \mbox{\hyperlink{lie-tg-II-de-S-470}{S.~470}}) und $2n + 1$ Transformationen erster Ordnung\Sic{2-K139} von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-I}{(I)} (s. \mbox{\hyperlink{lie-tg-II-de-S-473}{S.~473}}) enthalten.

Es ist bequem, für die infinitesimalen Transformationen der gesuchten Gruppen solche Symbole einzuführen, welche an die Anfangsglieder der zugehörigen charakteristischen Functionen:
\begin{equation}\tag{I$'$}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \alpha_i z + \cdots, \quad y_i + \beta_i z + \cdots \\
(x_i + \alpha_i z)(x_\varkappa + \alpha_\varkappa z) + \cdots, \quad (y_i + \beta_i z)(y_\varkappa + \beta_\varkappa z) + \cdots \\
(x_i + \alpha_i z)(y_\varkappa + \beta_\varkappa z) + \cdots \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
erinnern. Wir setzen deshalb:
\hypertarget{lie-tg-II-de-Kap-25-Eq-22}{}
\begin{equation}\tag{22}
\left\{
\begin{gathered}
- r + \cdots = N, \quad - q_i + \cdots = X_i, \quad p_i + \cdots = Y_i \\
- (x_i + \alpha_i z) q_\varkappa - (x_\varkappa + \alpha_\varkappa z) q_i + \cdots = X_{i\varkappa} \\
(x_i + \alpha_i z) p_\varkappa - (y_\varkappa + \beta_\varkappa z) q_i + \cdots = T_{i\varkappa} \\
(y_i + \beta_i z) p_\varkappa + (y_\varkappa + \beta_\varkappa z) p_i + \cdots = Y_{i\varkappa} \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Diese Bezeichnungen haben abgesehen von ihrer Kürze noch den Vortheil, dass dieselben sehr leicht im Gedächtniss haften bleiben.

Man könnte $N$, $X_i$, $Y_i$, $X_{i\varkappa}$, $T_{i\varkappa}$, $Y_{i\varkappa}$ natürlich auch als Symbole für die charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-25-Eq-Ip}{(I$'$)} auffassen und geradezu mit diesen Functionen rechnen, dann aber müsste man im Folgenden durchgängig das Zeichen $\{\quad\}$ an Stelle des Zeichens $(\quad)$ anwenden. Was übrigens das Zeichen $(\quad)$ betrifft, so vergleiche man die auf \mbox{\hyperlink{lie-tg-II-de-S-406}{S.~406}} gemachte Bemerkung.

Setzen wir wie gewöhnlich fest, dass $\varepsilon_{i\varkappa}$ verschwinden soll, wenn $i$ von $\varkappa$ verschieden ist, dass dagegen $\varepsilon_{ii}$ den Werth $1$ haben soll, so können wir die Relationen, welche zwischen den infinitesimalen Transformationen: $X_{i\varkappa}$, $T_{i\varkappa}$, $Y_{i\varkappa}$ bestehen, folgendermassen schreiben:
\hypertarget{lie-tg-II-de-Kap-25-Eq-23}{}
\begin{equation}\tag{23}
\left\{
\begin{gathered}
(X_{i\varkappa} X_{\nu\pi}) = 0, \quad (T_{i\varkappa} T_{\nu\pi}) = \varepsilon_{\varkappa\nu} T_{i\pi} - \varepsilon_{\pi i} T_{\nu\varkappa}, \quad (Y_{i\varkappa} Y_{\nu\pi}) = 0 \\
(T_{\nu\pi} X_{i\varkappa}) = \varepsilon_{\pi i} X_{\nu\varkappa} + \varepsilon_{\pi\varkappa} X_{\nu i}, \quad (Y_{i\varkappa} T_{\nu\pi}) = \varepsilon_{i\nu} Y_{\varkappa\pi} + \varepsilon_{\varkappa\nu} Y_{i\pi} \\
(Y_{\nu\pi} X_{i\varkappa}) = \varepsilon_{\nu i} T_{\varkappa\pi} + \varepsilon_{\nu\varkappa} T_{i\pi} + \varepsilon_{\pi i} T_{\varkappa\nu} + \varepsilon_{\pi\varkappa} T_{i\nu} \\
\range{i, \varkappa, \nu, \pi = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Hierbei ist namentlich hervorzuheben, dass $T_{ii}$ bei der Combination jedes $X_{\nu\pi}$, $T_{\nu\pi}$, $Y_{\nu\pi}$, in welchem einer von den beiden Indices den
\Folio{487}{Kapitel 25}{lie-II-later}{\PrintNumber{487}{487}}Werth $i$ hat, mit einem der fünf Faktoren: $0, +1, -1, +2, -2$ reproducirt. Auch auf die Formeln:
\hypertarget{lie-tg-II-de-Kap-25-Eq-24}{}
\begin{equation}\tag{24}
\left\{
\begin{gathered}
\left( X_{i\varkappa},\; \sum_1^n{}^\nu T_{\nu\nu} \right) = - 2 X_{i\varkappa}, \quad \left( Y_{i\varkappa},\; \sum_1^n{}^\nu T_{\nu\nu} \right) = 2 Y_{i\varkappa} \\
\left( T_{i\varkappa},\; \sum_1^n{}^\nu T_{\nu\nu} \right) = 0,
\end{gathered}
\right.
\end{equation}
welche für alle Werthe von $i$ und $\varkappa$ gelten, mag aufmerksam gemacht werden.

Ferner besteht zwischen $X_1$ und $T_{11}$ eine Gleichung von der Form:
\[
(X_1 T_{11}) = - X_1 + \sum_{i\varkappa}^{1 \cdots n} (\mathfrak{a}_{i\varkappa} X_{i\varkappa} + \mathfrak{b}_{i\varkappa} T_{i\varkappa} + \mathfrak{c}_{i\varkappa} Y_{i\varkappa}),
\]
führen wir daher:
\[
X_1 - \sum_{i\varkappa}^{2 \cdots n} (\mathfrak{a}_{i\varkappa} X_{i\varkappa} + \mathfrak{b}_{i\varkappa} T_{i\varkappa} + \mathfrak{c}_{i\varkappa} Y_{i\varkappa})
\]
als neues $X_1$ ein, so erhalten wir eine Relation von der einfacheren Gestalt:
\[
(X_1 T_{11}) = - X_1 + \sum_1^n{}^\varkappa (\mathfrak{a}_\varkappa X_{1\varkappa} + \mathfrak{b}_\varkappa T_{1\varkappa} + \mathfrak{c}_\varkappa T_{\varkappa 1} + \mathfrak{d}_\varkappa Y_{1\varkappa}).
\]
Ausserdem zeigt die Identität:
\[
\bigl((X_1 T_{11}) T_{ii}\bigr) - \bigl((X_1 T_{ii}) T_{11}\bigr) = 0 \range{i > 1}
\]
bei Einsetzung des Werthes von $(X_1 T_{11})$, dass nunmehr auch $(X_1 T_{ii})$ nur Glieder mit wenigstens einem Index $1$ enthält. Also wird insbesondere:
\[
\left( X_1,\; \sum_1^n{}^i T_{ii} \right) = - X_1 + \sum_1^n{}^\varkappa (\mathfrak{a}'_\varkappa X_{1\varkappa} + \mathfrak{b}'_\varkappa T_{1\varkappa} + \mathfrak{c}'_\varkappa T_{\varkappa 1} + \mathfrak{d}'_\varkappa Y_{1\varkappa}).
\]

Um $X_1$ vollständig zu normiren setzen wir:
\[
X'_1 = X_1 + \sum_1^n{}^j (\lambda_j X_{1j} + \mu_j T_{1j} + \nu_j T_{j1} + \pi_j Y_{1j})
\]
und bekommen unter Berücksichtigung von \hyperlink{lie-tg-II-de-Kap-25-Eq-24}{(24)}:
\begin{gather*}
\left( X'_1,\; \sum_1^n{}^i T_{ii} \right) = - X'_1 + \sum_1^n{}^\varkappa \{ (\mathfrak{a}'_\varkappa - \lambda_\varkappa) X_{1\varkappa} + (\mathfrak{d}'_\varkappa + 3 \pi_\varkappa) Y_{1\varkappa} \} + \\
+ (\mathfrak{b}'_1 + \mathfrak{c}'_1 + \mu_1 + \nu_1) T_{11} + \sum_2^n{}^\varkappa \{ (\mathfrak{b}'_\varkappa + \mu_\varkappa) T_{1\varkappa} + (\mathfrak{c}'_\varkappa + \nu_\varkappa) T_{\varkappa 1} \}.
\end{gather*}
\Folio{488}{Kapitel 25}{lie-II-later}{\PrintNumber{488}{488}}Wählen wir daher die $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi$ in geeigneter Weise und schreiben wir für $X_1'$ wieder $X_1$, so haben wir die Relation:
\[
\left(X_1, \sum_1^n{}^i T_{ii}\right) = - X_1.
\]
Jetzt bilden wir für $\varkappa \geqq 1$ die Identität:
\[
\left(\left(X_1, \sum_1^n{}^i T_{ii}\right) T_{\varkappa\varkappa}\right) - \left((X_1 T_{\varkappa\varkappa}) \sum_1^n{}^i T_{ii}\right) = 0,
\]
welche sofort die Gestalt:
\[
(X_1 T_{\varkappa\varkappa}) + \left((X_1 T_{\varkappa\varkappa}) \sum_1^n{}^i T_{ii}\right) = 0
\]
annimmt. Da nun $(X_1 T_{\varkappa\varkappa})$ die Form:
\[
(X_1 T_{\varkappa\varkappa}) = - \varepsilon_{1\varkappa} X_1 + \sum_1^n{}^j \{ \mathfrak{a}_j^\varkappa X_{1j} + \mathfrak{b}_j^\varkappa T_{1j} + \mathfrak{c}_j^\varkappa T_{j1} + \mathfrak{d}_j^\varkappa Y_{1j} \}
\]
besitzt, erhalten wir:
\[
\sum_1^n{}^j \{ - \mathfrak{a}_j^\varkappa X_{1j} + \mathfrak{b}_j^\varkappa T_{1j} + \mathfrak{c}_j^\varkappa T_{j1} + 3 \mathfrak{d}_j^\varkappa Y_{1j} \} = 0,
\]
woraus sofort folgt:
\[
\mathfrak{b}_1^\varkappa + \mathfrak{c}_1^\varkappa = 0, \quad \mathfrak{a}_j^\varkappa = \mathfrak{b}_j^\varkappa = \mathfrak{c}_j^\varkappa = \mathfrak{d}_j^\varkappa = 0
\Sic{2-K140}\]
und somit:
\[
(X_1 T_{\varkappa\varkappa}) = - \varepsilon_{1\varkappa} X_1.
\]

Die Identität:
\[
\bigl((X_1 X_{11}) T_{11}\bigr) + 3 (X_1 X_{11}) = 0
\]
zeigt augenblicklich, dass $(X_1 X_{11})$ verschwindet. Weiter geht aus:
\[
\bigl((X_1 T_{11}) X_{\varkappa\varkappa}\bigr) - \bigl((X_1 X_{\varkappa\varkappa}) T_{11}\bigr) = 0 \range{\varkappa > 1}
\]
hervor, dass $(X_1 X_{\varkappa\varkappa})$ nur Glieder mit mindestens einem Index $1$ enthält; da ausserdem:
\[
\bigl((X_1 X_{\varkappa\varkappa}) T_{\varkappa\varkappa}\bigr) + 2 (X_1 X_{\varkappa\varkappa}) = 0
\]
ist und $T_{\varkappa\varkappa}$ keines der in $(X_1 X_{\varkappa\varkappa})$ auftretenden Glieder mit dem Faktor $- 2$ reproducirt, muss $(X_1 X_{\varkappa\varkappa}) = 0$ sein.

Wenn wir $X_2 \cdots X_n$ ebenso normiren wie $X_1$, erhalten wir die Relationen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-A}{}
\begin{gather}
(X_i X_{\varkappa\varkappa}) = 0, \quad (X_i T_{\varkappa\varkappa}) = - \varepsilon_{i\varkappa} X_\varkappa \tag{A} \\
\range{i, \varkappa = 1 \cdots n}. \notag
\end{gather}

$Y_i$ normiren wir so, dass: $(X_i Y_{ii}) = - 2 Y_i$ wird. Nun ist für beliebige $i$ und $\varkappa$:
\Folio{489}{Kapitel 25}{lie-II-later}{\PrintNumber{489}{489}}
\begin{align*}
&\bigl((X_i Y_{ii}) T_{\varkappa\varkappa}\bigr) - 2 \varepsilon_{i\varkappa} (X_i Y_{ii}) + \varepsilon_{i\varkappa} (X_i Y_{ii}) = 0 \\
&\bigl((X_i Y_{ii}) X_{\varkappa\varkappa}\bigr) - 4 \varepsilon_{i\varkappa} (X_i T_{ii}) = 0,
\end{align*}
also ergiebt sich:
\[
(Y_i T_{\varkappa\varkappa}) = \varepsilon_{i\varkappa} Y_i, \quad (Y_i X_{\varkappa\varkappa}) = 2 \varepsilon_{i\varkappa} X_i.
\]
Die Identität:
\[
\bigl((Y_i Y_{\varkappa\varkappa}) T_{\varkappa\varkappa}\bigr) - 2 (Y_i Y_{\varkappa\varkappa}) - \varepsilon_{i\varkappa} (Y_i Y_{\varkappa\varkappa}) = 0
\]
liefert, wenn $i = \varkappa$ ist, sofort: $(Y_i Y_{ii}) = 0$, ist dagegen $i \neq \varkappa$, so zeigt sie nur, dass $(Y_i Y_{\varkappa\varkappa})$ die Form: $\lambda_{i\varkappa} Y_{\varkappa\varkappa}$ besitzt, aber die Identität:
\[
\bigl((Y_i Y_{\varkappa\varkappa}) X_{\varkappa\varkappa}\bigr) - 4 (Y_i T_{\varkappa\varkappa}) = 0
\]
beweist, dass auch $\lambda_{i\varkappa}$ verschwindet. Endlich geht aus:
\[
\bigl((Y_i X_{ii}) Y_{\varkappa\varkappa}\bigr) + 4 \varepsilon_{i\varkappa} (Y_i T_{ii}) = 0
\]
noch hervor:
\[
(X_i Y_{\varkappa\varkappa}) = - 2 \varepsilon_{i\varkappa} Y_i.
\]
Insgesammt haben wir daher:
\hypertarget{lie-tg-II-de-Kap-25-Eq-B}{}
\begin{gather}
\left\{\begin{gathered}
(X_i X_{\varkappa\varkappa}) = 0, \quad (X_i T_{\varkappa\varkappa}) = - \varepsilon_{i\varkappa} X_\varkappa, \quad (X_i Y_{\varkappa\varkappa}) = - 2 \varepsilon_{i\varkappa} Y_i \\
(Y_i Y_{\varkappa\varkappa}) = 0, \quad (Y_i T_{\varkappa\varkappa}) = \varepsilon_{i\varkappa} Y_i, \quad (Y_i X_{\varkappa\varkappa}) = 2 \varepsilon_{i\varkappa} X_i
\end{gathered}\right. \tag{B} \\
\range{i, \varkappa = 1 \cdots n}. \notag
\end{gather}

Wir bilden für $i \neq \varkappa$ die Identitäten:
\begin{align*}
&\left((X_i X_{i\varkappa}) \sum_1^n{}^\nu T_{\nu\nu}\right) + 3 (X_i X_{i\varkappa}) = 0 \\
&\left((X_i T_{i\varkappa}) \sum_1^n{}^\nu T_{\nu\nu}\right) + (X_i T_{i\varkappa}) = 0,
\end{align*}
da nun $(X_i X_{i\varkappa})$ und $(X_i T_{i\varkappa})$, wenn $i$ von $\varkappa$ verschieden ist, beide nur Glieder von der Form $X_{\mu\pi},\allowbreak{} T_{\mu\pi},\allowbreak{} Y_{\mu\pi}$ ${\scriptstyle (\mu,\allowbreak{} \pi = 1 \allowbreak{}\cdots n)}$ enthalten und $\sum T_{\nu\nu}$ jedes dieser Glieder mit einem der Faktoren: $- 2, 0, + 2$ reproducirt, so schliessen wir, dass $(X_i X_{i\varkappa})$ und $(X_i T_{i\varkappa})$ für $i \neq \varkappa$ verschwinden. Nach \hyperlink{lie-tg-II-de-Kap-25-Eq-B}{(B)} ist aber: $(X_i X_{ii}) = 0$ und $(X_i T_{ii}) = - X_i$, also bekommen wir allgemein:
\hypertarget{lie-tg-II-de-Kap-25-Eq-C}{}
\begin{gather}
(X_i X_{i\varkappa}) = 0, \quad (X_i T_{i\varkappa}) = - \varepsilon_{i\varkappa} X_i \tag{C} \\
\range{i, \varkappa = 1 \cdots n}. \notag
\end{gather}
Auf genau dieselbe Weise finden wir:
\hypertarget{lie-tg-II-de-Kap-25-Eq-D}{}
\begin{gather}
(Y_i Y_{i\varkappa}) = 0, \quad (Y_i T_{\varkappa i}) = \varepsilon_{i\varkappa} Y_i \tag{D} \\
\range{i, \varkappa = 1 \cdots n}. \notag
\end{gather}
Andrerseits ist für $i \neq \varkappa$:
\[
(X_i T_{\varkappa i}) = - X_\varkappa + \sum_{\nu j}^{1 \cdots n} \{ \mathfrak{a}''_{\nu j} X_{\nu j} + \mathfrak{b}''_{\nu j} T_{\nu j} + \mathfrak{c}''_{\nu j} Y_{\nu j} \},
\]
\Folio{490}{Kapitel 25}{lie-II-later}{\PrintNumber{490}{490}}die Identität:
\[
\left((X_i T_{\varkappa i}) \sum_1^n{}^\pi T_{\pi\pi}\right) + (X_i T_{\varkappa i}) = 0
\]
zeigt aber wegen der Relationen \hyperlink{lie-tg-II-de-Kap-25-Eq-24}{(24)}, dass alle $\mathfrak{a}''$, $\mathfrak{b}''$, $\mathfrak{c}''$ verschwinden, dass also: $(X_i T_{\varkappa i}) = - X_\varkappa$ ist. Nunmehr ergiebt sich aus der Identität:
\[
\bigl((X_i T_{\varkappa i}) Y_{\varkappa\varkappa}\bigr) + 2 (X_i Y_{i\varkappa}) = 0 \range{i \neq \varkappa}
\]
auch noch: $(X_i Y_{i\varkappa}) = - Y_\varkappa$ ${\scriptstyle (i \neq \varkappa)}$. Verbinden wir hiermit die unter den Formeln \hyperlink{lie-tg-II-de-Kap-25-Eq-B}{(B)} enthaltenen Relationen:
\[
(X_i T_{ii}) = - X_i \quad \text{und} \quad (X_i Y_{ii}) = - 2 Y_i,
\]
so bekommen wir allgemein:
\hypertarget{lie-tg-II-de-Kap-25-Eq-E}{}
\begin{gather}
(X_i T_{\varkappa i}) = - X_\varkappa, \quad (X_i Y_{i\varkappa}) = - \varepsilon_{i\varkappa} Y_i - Y_\varkappa \tag{E} \\
\range{i, \varkappa = 1 \cdots n}. \notag
\end{gather}
Ebenso wird augenscheinlich:
\hypertarget{lie-tg-II-de-Kap-25-Eq-F}{}
\begin{gather}
(Y_i T_{i\varkappa}) = Y_\varkappa, \quad (Y_i X_{i\varkappa}) = X_\varkappa + \varepsilon_{i\varkappa} X_i \tag{F} \\
\range{i, \varkappa = 1 \cdots n}. \notag
\end{gather}

Es seien jetzt $i$, $\varkappa$ und $j$ drei von einander verschiedene Indices, dann ist:
\begin{align*}
&\left((X_i X_{\varkappa j}) \sum_1^n{}^\nu T_{\nu\nu}\right) + 3 (X_i X_{\varkappa j}) = 0 \\
&\left((X_i T_{\varkappa j}) \sum_1^n{}^\nu T_{\nu\nu}\right) + (X_i T_{\varkappa j}) = 0 \\
&\left((X_i Y_{\varkappa j}) \sum_1^n{}^\nu T_{\nu\nu}\right) - (X_i Y_{\varkappa j}) = 0.
\end{align*}
Nun enthalten: $(X_i X_{\varkappa j})$, $(X_i T_{\varkappa j})$, $(X_i Y_{\varkappa j})$ unter den gemachten Voraussetzungen nur Glieder von der Form: $X_{\mu\pi}$, $T_{\mu\pi}$, $Y_{\mu\pi}$ und jedes dieser Glieder wird von $\sum T_{\nu\nu}$ mit einem der Faktoren: $- 2$, $0$, $+ 2$ reproducirt, also ergiebt sich, dass $(X_i X_{\varkappa j})$, $(X_i T_{\varkappa j})$, $(X_i Y_{\varkappa j})$ alle drei verschwinden. Dasselbe gilt natürlich von: $(Y_i X_{\varkappa j})$, $(Y_i T_{\varkappa j})$, $(Y_i Y_{\varkappa j})$, wenn $i, \varkappa, j$ von einander verschieden sind.

Fassen wir die eben gefundenen Relationen mit den früher gewonnenen: \hyperlink{lie-tg-II-de-Kap-25-Eq-A}{(A)} bis \hyperlink{lie-tg-II-de-Kap-25-Eq-F}{(F)} zusammen, so haben wir:
\hypertarget{lie-tg-II-de-Kap-25-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{gathered}
(X_i X_{\varkappa j}) = 0, \quad (Y_i Y_{\varkappa j}) = 0 \\
(X_i T_{\varkappa j}) = - \varepsilon_{ij} X_\varkappa, \quad (Y_i T_{\varkappa j}) = \varepsilon_{i\varkappa} Y_j \\
(X_i Y_{\varkappa j}) = - \varepsilon_{i\varkappa} Y_j - \varepsilon_{ij} Y_\varkappa, \quad (Y_i X_{\varkappa j}) = \varepsilon_{i\varkappa} X_j + \varepsilon_{ij} X_\varkappa \\
\range{i, \varkappa, j = 1 \cdots n}.
\end{gathered}\right.
\end{equation}

\Folio{491}{Kapitel 25}{lie-II-later}{\PrintNumber{491}{491}}
Die charakteristische Function, welche zu der infinitesimalen Transformation: $(Y_1 X_1)$ gehört, hat die Form:
\[
\{ y_1 + \beta_1 z + \cdots, \quad x_1 + \alpha_1 z + \cdots \} = 1 + \cdots,
\]
also ist:
\begin{gather*}
(Y_1 X_1) = N + \sum_1^n{}^i (a_i X_i + b_i Y_i) + \\
+ \sum_{i\varkappa}^{1 \cdots n} \{ \lambda_{i\varkappa} X_{i\varkappa} + \mu_{i\varkappa} T_{i\varkappa} + \nu_{i\varkappa} Y_{i\varkappa} \},
\end{gather*}
führen wir die rechte Seite als neues $N$ ein, so bekommen wir:
\hypertarget{lie-tg-II-de-Kap-25-Eq-G}{}
\begin{equation}\tag{G}
(Y_1 X_1) = N.
\end{equation}

Wir bemerken ferner, dass die charakteristische Function der infinitesimalen Transformation $(X_i X_\varkappa)$ ${\scriptstyle (i \neq \varkappa)}$ die Form hat:
\[
\{ x_i + \alpha_i z + \cdots, \quad x_\varkappa + \alpha_\varkappa z + \cdots \} = 0 + \cdots,
\]
wo die weggelassenen Glieder von erster und höherer Ordnung in den $x, y, z$ sind, es ist also:
\[
(X_i X_\varkappa) = \sum_1^n{}^j (a'_j X_j + b'_j Y_j) + \sum_{\nu j}^{1 \cdots n} \{ a_{\nu j} X_{\nu j} + b_{\nu j} T_{\nu j} + c_{\nu j} Y_{\nu j} \}.
\]
Die Identitäten:
\[
\bigl((X_i X_\varkappa) T_{ii}\bigr) + (X_i X_\varkappa) = 0, \quad \bigl((X_i X_\varkappa) T_{\varkappa\varkappa}\bigr) + (X_i X_\varkappa) = 0
\]
lassen nun erkennen, dass sich der Ausdruck für $(X_i X_\varkappa)$ auf:
\[
(X_i X_\varkappa) = \lambda_{i\varkappa} X_{i\varkappa}
\]
reducirt, und aus der Identität: $\bigl((X_i X_\varkappa) T_{i\varkappa}\bigr) = 0$ erhellt, dass auch $\lambda_{i\varkappa}$ verschwindet, es ist also: $(X_i X_\varkappa) = 0$ und natürlich ebenso: $(Y_i Y_\varkappa) = 0$. Aus: $\bigl((Y_i X_{ii}) Y_\varkappa\bigr) = 0$ ${\scriptstyle (i \neq \varkappa)}$ folgt überdies: $(X_i Y_\varkappa) = 0$, so dass wir haben:
\hypertarget{lie-tg-II-de-Kap-25-Eq-H}{}
\begin{gather}
(X_i X_\varkappa) = 0, \quad (X_i Y_\varkappa) = 0, \quad (Y_i Y_\varkappa) = 0 \tag{H} \\
\range{i, \varkappa = 1 \cdots n; \; i \neq \varkappa}. \notag
\end{gather}

Um $(Y_i X_i)$ zu bestimmen, bilden wir die Identität:
\[
\bigl((Y_1 T_{1i}) X_i\bigr) + (X_1 Y_1) + \bigl((X_i Y_1) T_{1i}\bigr) = 0 \range{i > 1},
\]
welche mit Berücksichtigung von \hyperlink{lie-tg-II-de-Kap-25-Eq-G}{(G)} und \hyperlink{lie-tg-II-de-Kap-25-Eq-H}{(H)} liefert: $(Y_i X_i) = N$. Es ist demnach:
\hypertarget{lie-tg-II-de-Kap-25-Eq-J}{}
\begin{gather}
(X_i X_\varkappa) = 0, \quad (Y_i X_\varkappa) = \varepsilon_{i\varkappa} N, \quad (Y_i Y_\varkappa) = 0 \tag{J} \\
\range{i, \varkappa = 1 \cdots n}. \notag
\end{gather}

In den Identitäten:
\Folio{492}{Kapitel 25}{lie-II-later}{\PrintNumber{492}{492}}
\begin{align*}
&\bigl((Y_1 X_1) X_{i\varkappa}\bigr) - \varepsilon_{1i} (X_\varkappa X_1) - \varepsilon_{1\varkappa} (X_i X_1) = 0 \\
&\bigl((Y_1 X_1) T_{i\varkappa}\bigr) - \varepsilon_{1\varkappa} (X_i Y_1) - \varepsilon_{1i} (Y_\varkappa X_1) = 0 \\
&\bigl((Y_1 X_1) Y_{i\varkappa}\bigr) - \varepsilon_{1i} (Y_\varkappa Y_1) - \varepsilon_{1\varkappa} (Y_i Y_1) = 0
\end{align*}
können wir auf Grund von \hyperlink{lie-tg-II-de-Kap-25-Eq-J}{(J)} jedesmal die beiden letzten Glieder berechnen und finden:
\hypertarget{lie-tg-II-de-Kap-25-Eq-K}{}
\begin{gather}
(N X_{i\varkappa}) = 0, \quad (N T_{i\varkappa}) = 0, \quad (N Y_{i\varkappa}) = 0 \tag{K} \\
\range{i, \varkappa = 1 \cdots n}. \notag
\end{gather}

Endlich ist:
\[
(N X_1) = \varrho N + \sum_1^n{}^i (\sigma_i X_i + \tau_i Y_i) + \sum_{i\varkappa}^{1 \cdots n} (\varrho_{i\varkappa} X_{i\varkappa} + \sigma_{i\varkappa} T_{i\varkappa} + \tau_{i\varkappa} Y_{i\varkappa}),
\]
die Identitäten:
\[
\bigl((N X_1) T_{11}\bigr) + (N X_1) = 0, \quad \bigl((N X_1) T_{ii}\bigr) = 0 \range{i > 1}
\]
zeigen aber, dass rechts alle Coefficienten verschwinden ausser $\sigma_1$, es ist demnach:
\[
(N X_1) = \sigma X_1
\]
und ebenso:
\[
(N Y_1) = \tau Y_1.
\]
Durch Bildung der Identitäten:
\begin{align*}
&\bigl((X_1 Y_1) N\bigr) + \bigl((Y_1 N) X_1\bigr) + \bigl((N X_1) Y_1\bigr) = 0 \\
&\bigl((N X_1) Y_{11}\bigr) + 2 (N Y_1) = 0
\end{align*}
bekommen wir nunmehr:
\[
- \tau N - \sigma N = 0, \quad - 2 \sigma Y_1 + 2 \tau Y_1 = 0,
\]
also verschwinden auch $\sigma$ und $\tau$ und wir finden überhaupt:
\hypertarget{lie-tg-II-de-Kap-25-Eq-L}{}
\begin{equation}\tag{L}
(N X_i) = 0, \quad (N Y_i) = 0 \range{i = 1 \cdots n}.
\end{equation}

Fassen wir schliesslich die Relationen \hyperlink{lie-tg-II-de-Kap-25-Eq-G}{(G)} bis \hyperlink{lie-tg-II-de-Kap-25-Eq-L}{(L)} zusammen, so erhalten wir:
\hypertarget{lie-tg-II-de-Kap-25-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
(N X_{i\varkappa}) = (N T_{i\varkappa}) = (N Y_{i\varkappa}) = 0 \\
(X_i X_\varkappa) = 0, \quad (Y_i X_\varkappa) = \varepsilon_{i\varkappa} N, \quad (Y_i Y_\varkappa) = 0 \\
(N X_i) = (N Y_i) = 0 \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}\right.
\end{equation}

Man wird bemerken, dass die infinitesimale Transformation $N$ jetzt nach geschehener Normirung die Form hat:
\[
N = - r + \sum_1^n{}^\nu (\alpha'_\nu p_\nu + \beta'_\nu q_\nu) + \cdots,
\]
wo die $\alpha'_\nu,\allowbreak{} \beta'_\nu$ Constanten bezeichnen und wo die weggelassenen Glieder von höherer als der nullten Ordnung sind. Um die $\alpha'_\nu,\allowbreak{} \beta'_\nu$ zu bestimmen,
\Folio{493}{Kapitel 25}{lie-II-later}{\PrintNumber{493}{493}}gehen wir davon aus, dass der Ausdruck $(N T_{ii})$ für jedes $i$ verschwindet; nun aber ist:
\begin{align*}
(N T_{ii}) &= (N, \quad (x_i + \alpha_i z) p_i - (y_i + \beta_i z) q_i + \cdots) \\
&= (\alpha'_i - \alpha_i) p_i - (\beta'_i - \beta_i) q_i + \cdots
\end{align*}
und hier müssen offenbar die Glieder nullter Ordnung für sich verschwinden, also ergiebt sich: $\alpha'_i = \alpha_i$, $\beta'_i = \beta_i$, so dass $N$ die Form hat:
\[
N = - r + \sum_1^n{}^\nu (\alpha_\nu p_\nu + \beta_\nu q_\nu) + \cdots.
\]

Im Vorstehenden sind alle Relationen, welche zwischen den infinitesimalen Transformationen einer Gruppe von der hier verlangten Beschaffenheit bestehen, durch geeignete Normirung dieser infinitesimalen Transformationen auf eine einfache kanonische Form gebracht. Jetzt müssen wir noch die infinitesimalen Transformationen selbst durch Einführung geeigneter neuer Veränderlicher auf eine möglichst einfache Form zu bringen suchen.

Die $2n + 1$ infinitesimalen Transformationen nullter Ordnung:
\begin{gather*}
X_i = - q_i + \cdots, \quad Y_i = p_i + \cdots, \quad N = - r + \sum_1^n{}^\nu (\alpha_\nu p_\nu + \beta_\nu q_\nu) + \cdots \\
\range{i = 1 \cdots n}
\end{gather*}
in den Veränderlichen: $x_1 \cdots x_n$, $y_1 \cdots y_n$, $z$ erzeugen augenscheinlich eine $(2n + 1)$-gliedrige einfach transitive Gruppe. Mit dieser Gruppe ist die $(2n + 1)$-gliedrige einfach transitive Gruppe:
\begin{gather*}
- (q'_i + x'_i r'), \quad p'_i, \quad - r' \\
\range{i = 1 \cdots n}
\end{gather*}
in den Veränderlichen: $x'_1 \cdots x'_n$, $y'_1 \cdots y'_n$, $z'$ gleichzusammengesetzt, es giebt daher nach Abschnitt I, Theorem 64, S. 340 zwischen den Veränderlichen $x, y, z$ und $x', y', z'$ eine Transformation:
\hypertarget{lie-tg-II-de-Kap-25-Eq-27}{}
\begin{equation}\tag{27}
\left\{
\begin{gathered}
x'_i = \mathsf{A}_i(x_1 \cdots x_n,\; y_1 \cdots y_n,\; z), \quad y'_i = \mathsf{B}_i(x_1 \cdots x_n,\; y_1 \cdots y_n,\; z) \\
z' = \Gamma(x_1 \cdots x_n,\; y_1 \cdots y_n,\; z) \\
\range{i = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
vermöge deren die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-28}{}
\begin{gather}
X_i = - (q'_i + x'_i r'), \quad Y_i = p'_i, \quad N = - r' \tag{28} \\
\range{i = 1 \cdots n} \notag
\end{gather}
bestehen. Wir wollen diese Transformation \hyperlink{lie-tg-II-de-Kap-25-Eq-27}{(27)} insbesondere so wählen, dass $x'_1 \allowbreak{}\cdots x'_n,\allowbreak{} y'_1 \allowbreak{}\cdots y'_n,\allowbreak{} z'$ zugleich mit $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$
\Folio{494}{Kapitel 25}{lie-II-later}{\PrintNumber{494}{494}}verschwinden, und dass die $x', y', z'$ gewöhnliche Potenzreihen der $x, y, z$ werden und umgekehrt die $x, y, z$ gewöhnliche Potenzreihen der $x', y', z'$. Die Möglichkeit einer derartigen Wahl der Transformation \hyperlink{lie-tg-II-de-Kap-25-Eq-27}{(27)} ist leicht einzusehen, wenn man auf Grund des angezogenen Theorems zunächst die allgemeinste Transformation \hyperlink{lie-tg-II-de-Kap-25-Eq-27}{(27)} bestimmt, welche die Gleichungen \hyperlink{lie-tg-II-de-Kap-25-Eq-28}{(28)} befriedigt, und sodann das Theorem~12, S.~91 des Abschnitts I anwendet.

Bei der Transformation \hyperlink{lie-tg-II-de-Kap-25-Eq-27}{(27)} erhalten die infinitesimalen Transformationen $Y_{ii}$ und $X_{ii}$ gewisse neue Formen:
\begin{align*}
Y_{ii} &= \sum_1^n{}^\nu (\xi_{i\nu}(x', y', z') p'_\nu + \eta_{i\nu}(x', y', z') q'_\nu) + \zeta_i(x', y', z') r' \\
X_{ii} &= \sum_1^n{}^\nu (\Xi_{i\nu} p'_\nu + \mathsf{H}_{i\nu} q'_\nu) + \mathsf{Z}_i r',
\end{align*}
welche den Relationen:
\begin{gather*}
\begin{aligned}
(Y_j Y_{ii}) &= (N Y_{ii}) = 0, & (X_j Y_{ii}) &= - 2 \varepsilon_{ij} Y_i \\
(X_j X_{ii}) &= (N X_{ii}) = 0, & (Y_j X_{ii}) &= 2 \varepsilon_{ij} X_i
\end{aligned} \\
\range{j = 1 \cdots n}
\end{gather*}
genügen müssen. Aus diesen Relationen geht hervor, dass die $\xi, \eta, \zeta$ von $x'_1 \cdots x'_n, z'$ frei sind, die $\Xi, \mathsf{H}$ von $y'_1 \cdots y'_n$ und die $\Xi,\allowbreak{} \mathsf{H},\allowbreak{} \mathsf{Z}$ von $z'$, überdies ergeben sich aus ihnen die Differentialgleichungen:
\begin{gather*}
\frac{\partial \xi_{ii}}{\partial y'_i} = 2, \quad \frac{\partial \xi_{i\varkappa}}{\partial y'_j} = 0, \quad \frac{\partial \eta_{i\varkappa}}{\partial y'_j} = 0, \quad \frac{\partial \zeta_i}{\partial y'_j} = \xi_{ij} \\
\frac{\partial \mathsf{H}_{ii}}{\partial x'_i} = - 2, \quad \frac{\partial \Xi_{i\varkappa}}{\partial x'_j} = 0, \quad \frac{\partial \mathsf{H}_{i\varkappa}}{\partial x'_j} = 0, \\
\frac{\partial \mathsf{Z}_i}{\partial x'_j} = - 2 \varepsilon_{ij} x'_i, \quad \frac{\partial \mathsf{Z}_i}{\partial y'_j} = \Xi_{ij},
\end{gather*}
durch deren Integration man findet:
\begin{align*}
\frac{1}{2} Y_{ii} &= y'_i p'_i + \sum_1^n{}^\varkappa (a_{i\varkappa} p'_\varkappa + b_{i\varkappa} q'_\varkappa) + \left( c_i + \sum_1^n{}^\varkappa a_{i\varkappa} y'_\varkappa + \frac{1}{2} y_i^{\prime 2} \right) r' \\
- \frac{1}{2} X_{ii} &= x'_i q'_i + \sum_1^n{}^\varkappa (\alpha_{i\varkappa} p'_\varkappa + \beta_{i\varkappa} q'_\varkappa) + \left( \gamma_i + \sum_1^n{}^\varkappa \alpha_{i\varkappa} y'_\varkappa + \frac{1}{2} x_i^{\prime 2} \right) r',
\end{align*}
wo die $a,\allowbreak{} b,\allowbreak{} c,\allowbreak{} \alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ Constanten bezeichnen. Nun aber ist die Transformation \hyperlink{lie-tg-II-de-Kap-25-Eq-27}{(27)} so beschaffen, dass die $x', y', z'$ gewöhnliche Potenzreihen der $x, y, z$ sind und zugleich mit den $x, y, z$ verschwinden, und dass umgekehrt die $x, y, z$ gewöhnliche Potenzreihen der $x', y', z'$ sind, sie führt daher nach Abschnitt I, S. 197,
\Folio{495}{Kapitel 25}{lie-II-later}{\PrintNumber{495}{495}}Satz 1 die infinitesimalen Transformationen $Y_{ii}, X_{ii}$, welche in den $x, y, z$ von der ersten Ordnung sind, in solche infinitesimale Transformationen über, welche in den $x', y', z'$ von der ersten Ordnung sind. Hieraus folgt sofort, dass in den oben für $Y_{ii}$ und $X_{ii}$ gefundenen Ausdrücken die Constanten $a_{i\varkappa},\allowbreak{} b_{i\varkappa},\allowbreak{} c_i,\allowbreak{} \alpha_{i\varkappa},\allowbreak{} \beta_{i\varkappa},\allowbreak{} \gamma_i$ gleich Null sind, und dass $Y_{ii}, X_{ii}$ die einfache Form:
\begin{align*}
\frac{1}{2} Y_{ii} &= y'_i p'_i + \frac{1}{2} y_i^{\prime 2} r' \\
- \frac{1}{2} X_{ii} &= x'_i q'_i + \frac{1}{2} x_i^{\prime 2} r'
\end{align*}
besitzen. Zugleich wird wegen: $(Y_{ii},\allowbreak{} X_{ii}) = 4 T_{ii}$ auch noch:
\[
T_{ii} = x'_i p'_i - y'_i q'_i.
\]

Um jetzt $X_{i\varkappa} \; {\scriptstyle (i \neq \varkappa)}$ zu berechnen, bemerken wir, dass:
\[
(T_{ii} X_{i\varkappa}) = X_{i\varkappa}, \quad (T_{\varkappa\varkappa} X_{i\varkappa}) = X_{i\varkappa}
\]
werden muss; hat daher $X_{i\varkappa}$ die Form:
\[
X_{i\varkappa} = \sum_1^n{}^\nu (\xi_{i\varkappa\nu} p'_\nu + \eta_{i\varkappa\nu} q'_\nu) + \zeta_{i\varkappa} r',
\]
und verstehen wir unter $F$ eine beliebige der Functionen: $\xi_{i\varkappa\nu},\allowbreak{} \eta_{i\varkappa\nu},\allowbreak{} \zeta_{i\varkappa}$, so muss $F$ die Differentialgleichungen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-29}{}
\begin{equation}\tag{29}
x'_i \frac{\partial F}{\partial x'_i} - y'_i \frac{\partial F}{\partial y'_i} = F \; {\scriptstyle (\nu \neq i)}, \quad x'_\varkappa \frac{\partial F}{\partial x'_\varkappa} - y'_\varkappa \frac{\partial F}{\partial y'_\varkappa} = F \; {\scriptstyle (\nu \neq \varkappa)}
\end{equation}
befriedigen. Ferner ist:
\[
(N X_{i\varkappa}) = (X_j X_{i\varkappa}) = 0, \quad (Y_i X_{i\varkappa}) = X_\varkappa, \quad (Y_\varkappa X_{i\varkappa}) = X_i,
\]
also bekommen wir:
\begin{gather*}
\frac{\partial F}{\partial z'} = \frac{\partial \xi_{i\varkappa\nu}}{\partial y'_j} = \frac{\partial \eta_{i\varkappa\nu}}{\partial y'_j} = \frac{\partial \xi_{i\varkappa\nu}}{\partial x'_j} = 0 \\
\frac{\partial \zeta_{i\varkappa}}{\partial y'_j} = \xi_{i\varkappa j}, \quad \frac{\partial \eta_{i\varkappa\nu}}{\partial x'_i} = - \varepsilon_{\varkappa\nu}, \quad \frac{\partial \eta_{i\varkappa\nu}}{\partial x'_\varkappa} = - \varepsilon_{i\nu}, \quad \frac{\partial \zeta_{i\varkappa}}{\partial x'_i} = - x'_\varkappa
\end{gather*}
und mit Benutzung von \hyperlink{lie-tg-II-de-Kap-25-Eq-29}{(29)}:
\[
\xi_{i\varkappa\nu} = 0, \quad \eta_{i\varkappa\nu} = - \varepsilon_{\varkappa\nu} x'_i - \varepsilon_{i\nu} x'_\varkappa, \quad \zeta_{i\varkappa} = - x'_i x'_\varkappa,
\]
das heisst:
\[
- X_{i\varkappa} = x'_i q'_\varkappa + x'_\varkappa q'_i + x'_i x'_\varkappa r'.
\]
Endlich wird noch:
\begin{align*}
\frac{1}{2} (Y_{\varkappa\varkappa} X_{i\varkappa}) &= T_{i\varkappa} = x'_i p'_\varkappa - y'_\varkappa q'_i \\
\frac{1}{2} (Y_{ii} T_{i\varkappa}) &= Y_{i\varkappa} = y'_i p'_\varkappa + y'_\varkappa p'_i + y'_i y'_\varkappa r'.
\end{align*}

Jede Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$, welche die im Anfange dieses Paragraphen angegebenen Eigenschaften
\Folio{496}{Kapitel 25}{lie-II-later}{\PrintNumber{496}{496}}besitzt, ist also durch eine Transformation von der Gestalt \hyperlink{lie-tg-II-de-Kap-25-Eq-27}{(27)} mit der $(n + 1)(2n + 1)$-gliedrigen Gruppe:
\hypertarget{lie-tg-II-de-Kap-25-Eq-30}{}
\begin{equation}\tag{30}
\boxed{
\begin{gathered}
p_i, \quad q_i + x_i r, \quad r \\
x_i q_\varkappa + x_\varkappa q_i + x_i x_\varkappa r, \quad x_i p_\varkappa - y_\varkappa q_i, \quad y_i p_\varkappa + y_\varkappa p_i + y_i y_\varkappa r \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
}
\end{equation}
ähnlich.

Die infinitesimalen Transformationen der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} sind, wie aus der Tabelle \hyperlink{lie-tg-II-de-Kap-25-Eq-5}{(5)} auf \mbox{\hyperlink{lie-tg-II-de-S-465}{S.~465}} hervorgeht, sämmtlich infinitesimale Berührungstransformationen des Raumes: $z, x_1 \cdots x_n$; die zu ihnen gehörigen charakteristischen Functionen lauten, wenn von der Reihenfolge und vom Vorzeichen abgesehen wird, folgendermassen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-31}{}
\begin{equation}\tag{31}
\boxed{
\begin{gathered}
1, \quad x_i, \quad y_i, \quad x_i x_\varkappa, \quad x_i y_\varkappa, \quad y_i y_\varkappa \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
}.
\end{equation}
Die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} ist demnach eine Gruppe von Berührungstransformationen des Raumes $z, x_1 \cdots x_n$.

Aus dem Gesagten erhellt, dass die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} die Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-25-Eq-32}{}
\begin{equation}\tag{32}
dz - \sum_1^n{}^\nu y_\nu dx_\nu = 0
\end{equation}
invariant lässt. Wir behaupten, dass dies die einzige bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} invariante Pfaffsche Gleichung ist.

In der That, es sei:
\hypertarget{lie-tg-II-de-Kap-25-Eq-33}{}
\begin{equation}\tag{33}
\mathsf{Z} dz + \sum_1^n{}^\nu (\Xi_\nu dx_\nu + \mathsf{H}_\nu dy_\nu) = 0
\end{equation}
irgend eine Pfaffsche Gleichung, welche bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} invariant bleibt, oder, was auf dasselbe hinauskommt, eine Pfaffsche Gleichung, welche alle infinitesimalen Transformationen von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} gestattet (vgl. Abschnitt I, S. 530 f.).

Denken wir uns \hyperlink{lie-tg-II-de-Kap-25-Eq-33}{(33)} nach irgend einem der darin vorkommenden Differentiale aufgelöst, so müssen wir natürlich wieder eine Pfaffsche Gleichung erhalten, welche alle infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} und also auch insbesondere die Transformationen: $r, p_1, \cdots p_n$ gestattet. Hieraus folgt offenbar, dass in der aufgelösten Gleichung alle Coefficienten von $z, x_1 \cdots x_n$ frei sind. Wir können daher von vornherein
\Folio{497}{Kapitel 25}{lie-II-later}{\PrintNumber{497}{497}}voraussetzen, dass auch die Coefficienten der nicht aufgelösten Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-33}{(33)} nur von $y_1 \cdots y_n$ abhängen.

Wäre $\mathsf{Z} = 0$, so hätten wir eine Pfaffsche Gleichung von der Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-34}{}
\begin{equation}\tag{34}
\sum_1^n{}^\nu \Xi_\nu(y_1 \cdots y_n) dx_\nu + \sum_1^n{}^\nu \mathsf{H}_\nu(y_1 \cdots y_n) dy_\nu = 0.
\end{equation}
Denken wir uns diese nach einem der Differentiale $dx_\nu, dy_\nu$ aufgelöst und berücksichtigen wir, dass die so erhaltene Pfaffsche Gleichung die $n$ infinitesimalen Transformationen: $q_i + x_i r$ gestattet, so erkennen wir, dass in der aufgelösten Gleichung alle Coefficienten von $y_1 \cdots y_n$ frei und demnach blose Constanten sind. Folglich kann \hyperlink{lie-tg-II-de-Kap-25-Eq-34}{(34)} durch eine Gleichung von der Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-34p}{}
\begin{equation}\tag{34$'$}
\sum_1^n{}^\nu A_\nu dx_\nu + \sum_1^n{}^\nu B_\nu dy_\nu = 0
\end{equation}
ersetzt werden, wo die $A_\nu$ und $B_\nu$ Constanten bezeichnen. Aber \hyperlink{lie-tg-II-de-Kap-25-Eq-34p}{$(34')$} muss auch die $2n$ infinitesimalen Transformationen:
\[
x_i q_i + \frac{1}{2} x_i^2 r, \quad y_i p_i + \frac{1}{2} y_i^2 r \range{i = 1 \cdots n}
\]
gestatten, es müssen also die $2n$ Ausdrücke:
\[
B_i dx_i, \quad A_i dy_i \range{i = 1 \cdots n}
\]
sämmtlich vermöge \hyperlink{lie-tg-II-de-Kap-25-Eq-34p}{$(34')$} verschwinden, was offenbar nur möglich ist, wenn alle $A_i$ und $B_i$ gleich Null sind. Der Fall $\mathsf{Z} = 0$ liefert also überhaupt keine bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} invariante Pfaffsche Gleichung.

Ist andrerseits $\mathsf{Z} \neq 0$, so können wir $\mathsf{Z} = 1$ setzen und haben eine Gleichung von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-25-Eq-35}{}
\begin{equation}\tag{35}
dz + \sum_1^n{}^\nu \Xi_\nu(y_1 \cdots y_n) dx_\nu + \sum_1^n{}^\nu \mathsf{H}_\nu(y_1 \cdots y_n) dy_\nu = 0.
\end{equation}
Diese gestattet nun die $2n$ infinitesimalen Transformationen:
\[
y_i p_i + \frac{1}{2} y_i^2 r \qquad x_i q_i + \frac{1}{2} x_i^2 r
\]
dann und nur dann, wenn die $2n$ Ausdrücke:
\begin{gather*}
y_i dy_i + \Xi_i dy_i \\
x_i dx_i + \sum_1^n{}^\nu x_i \frac{\partial \Xi_\nu}{\partial y_i} dx_\nu + \mathsf{H}_i dx_i + \sum_1^n{}^\nu x_i \frac{\partial \mathsf{H}_\nu}{\partial y_i} dy_\nu
\end{gather*}
alle vermöge \hyperlink{lie-tg-II-de-Kap-25-Eq-35}{(35)} verschwinden. Hieraus ergiebt sich sofort:
\begin{gather*}
y_i + \Xi_i = 0, \quad \mathsf{H}_i + x_i + x_i \frac{\partial \Xi_i}{\partial y_i} = 0 \\
\range{i = 1 \cdots n}
\end{gather*}
\Folio{498}{Kapitel 25}{lie-II-later}{\PrintNumber{498}{498}}oder, da $\Xi_i = - y_i$ ist:
\[
y_i + \Xi_i = 0, \quad \mathsf{H}_i = 0 \range{i = 1 \cdots n}.
\]

\textit{Die Gleichung:}
\begin{equation}\tag{32}
dz - \sum_1^n{}^i y_i dx_i = 0
\end{equation}
\textit{ist mithin wirklich die einzige Pfaffsche Gleichung in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$, welche bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} invariant bleibt.}

Hieraus können wir sofort einen wichtigen Schluss ziehen.

Ist nämlich $G$ eine Berührungstransformationsgruppe von der im Anfange dieses Paragraphen (auf \mbox{\hyperlink{lie-tg-II-de-S-486}{S.~486}}) verlangten Beschaffenheit, so giebt es, wie wir auf \mbox{\hyperlink{lie-tg-II-de-S-493}{S.~493}} ff. gesehen haben, eine Transformation von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-27}{(27)}, bei welcher $G$ in die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} übergeht. Nun wissen wir, dass die Gruppen $G$ und \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} beide die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-32}{(32)} invariant lassen, von der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} aber haben wir soeben bewiesen, dass sie keine von \hyperlink{lie-tg-II-de-Kap-25-Eq-32}{(32)} verschiedene Pfaffsche Gleichung invariant lässt, folglich können wir schliessen, dass auch bei der Gruppe $G$ ausser der Pfaffschen Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-32}{(32)} keine andere invariant bleibt, zugleich ergiebt sich, dass die Transformation \hyperlink{lie-tg-II-de-Kap-25-Eq-27}{(27)}, welche $G$ in die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} verwandelt, die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-32}{(32)} in sich überführt, dass sie also eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ ist. Mit andern Worten:

\textit{Jede Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$, welche die auf \mbox{\hyperlink{lie-tg-II-de-S-486}{S.~486}} angegebenen Eigenschaften besitzt, ist mit der Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} durch eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ ähnlich.}

Endlich werden wir noch beweisen, dass die Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} irreducibel ist.

Zu diesem Zwecke suchen wir in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ alle vollständigen Systeme, welche die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} gestatten.

Ist: $A_1 f = 0,\allowbreak{} A_2 f = 0,\allowbreak{} \cdots$ ein derartiges vollständiges System, so denken wir uns dasselbe nach sovielen Differentialquotienten von $f$ aufgelöst, als es unabhängige Gleichungen enthält; das aufgelöste vollständige System muss dann insbesondere die $n + 1$ infinitesimalen Transformationen: $r, p_1, \cdots p_n$ gestatten, also müssen alle seine Coefficienten von $z, x_1 \cdots x_n$ frei sein (vgl. Abschn. I, Theorem 20, S. 140). Wir können daher von vornherein annehmen, dass auch in den Gleichungen: $A_1 f = 0,\allowbreak{} A_2 f = 0,\allowbreak{} \cdots$ des nicht aufgelösten vollständigen Systems alle Coefficienten von $z, x_1 \cdots x_n$ frei sind.

\Folio{499}{Kapitel 25}{lie-II-later}{\PrintNumber{499}{499}}
Es sei nun:
\hypertarget{lie-tg-II-de-Kap-25-Eq-36}{}
\begin{equation}\tag{36}
\sum_1^n{}^i \left(\lambda_i(y_1 \cdots y_n) \frac{\partial f}{\partial x_i} + \mu_i(y_1 \cdots y_n) \frac{\partial f}{\partial y_i}\right) + \nu(y_1 \cdots y_n) \frac{\partial f}{\partial z} = 0
\end{equation}
irgend eine Gleichung des vollständigen Systems: $A_1 f = 0, \cdots$, dann erkennen wir durch Anwendung der infinitesimalen Transformationen: $y_i p_\varkappa + y_\varkappa p_i + y_i y_\varkappa r$, dass auch alle Gleichungen von der Form:
\begin{gather*}
\mu_i \left(\frac{\partial f}{\partial x_\varkappa} + y_\varkappa \frac{\partial f}{\partial z}\right) + \mu_\varkappa \left(\frac{\partial f}{\partial x_i} + y_i \frac{\partial f}{\partial z}\right) = 0 \\
\range{i, \varkappa = 1 \cdots n}
\end{gather*}
dem Systeme angehören. Verschwänden hier nicht alle $\mu_i$, so enthielte das System offenbar die $n$ Gleichungen:
\[
\frac{\partial f}{\partial x_1} + y_1 \frac{\partial f}{\partial z} = 0, \cdots \frac{\partial f}{\partial x_n} + y_n \frac{\partial f}{\partial z} = 0,
\]
ausserdem enthielte es, weil es die $n$ infinitesimalen Transformationen: $x_i q_i + \frac{1}{2} x_i^2 r$ gestatten muss, die Gleichungen:
\[
\frac{\partial f}{\partial y_1} = 0, \cdots \frac{\partial f}{\partial y_n} = 0,
\]
und endlich, weil es ein vollständiges System ist, auch noch die Gleichung:
\[
\left(\frac{\partial f}{\partial y_1}, \quad \frac{\partial f}{\partial x_1} + y_1 \frac{\partial f}{\partial z}\right) = \frac{\partial f}{\partial z} = 0,
\]
es besässe also ausser der nichtssagenden Lösung: $f = \mathrm{const.}$ gar keine Lösung und wäre überhaupt kein eigentliches vollständiges System. Demnach müssen in der Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-36}{(36)} die Coefficienten $\mu_1 \cdots \mu_n$ alle verschwinden, oder was auf dasselbe hinauskommt: das vollständige System: $A_1 f = 0, \cdots$ ist von den $n$ Differentialquotienten:
\[
\frac{\partial f}{\partial y_1} \cdots \frac{\partial f}{\partial y_n}
\]
frei.

Wir sehen hieraus, dass jedes vollständige System, welches die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} gestattet, die $n$ Lösungen: $y_1, \cdots y_n$ besitzt; weil es nun aber die infinitesimalen Transformationen: $x_i q_i + \frac{1}{2} x_i^2 r$ gestattet, muss es zu gleicher Zeit die $n$ Lösungen:
\[
x_i \frac{\partial y_i}{\partial y_i} + \frac{1}{2} x_i^2 \frac{\partial y_i}{\partial z} = x_i \range{i = 1 \cdots n}
\]
besitzen, und da es nicht $2n + 1$ unabhängige Lösungen haben kann, muss es die Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-37}{}
\begin{equation}\tag{37}
\frac{\partial f}{\partial z} = 0
\end{equation}
\Folio{500}{Kapitel 25}{lie-II-later}{\PrintNumber{500}{500}}haben. Man erkennt überdies sofort, dass die Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-37}{(37)} wirklich die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} gestattet.

\textit{Die Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-37}{(37)} ist demnach das einzige vollständige System in den Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$, welches bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} invariant bleibt.}

Nunmehr ist nach \mbox{\hyperlink{lie-tg-II-de-Thm-60}{Theorem~60}}, \mbox{\hyperlink{lie-tg-II-de-S-377}{S.~377}} die Irreducibilität der Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} klar, denn die $2n$ unabhängigen Lösungen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$ des einzigen bei der Gruppe invarianten vollständigen Systems \hyperlink{lie-tg-II-de-Kap-25-Eq-37}{(37)} liegen augenscheinlich nicht paarweise in Involution. Damit ist zugleich bewiesen, dass alle Berührungstransformationsgruppen, welche die auf \mbox{\hyperlink{lie-tg-II-de-S-486}{S.~486}} angegebenen Eigenschaften besitzen, irreducibel sind.

Die Ergebnisse des gegenwärtigen Paragraphen können unter Berücksichtigung der früheren Entwickelungen die folgende Fassung erhalten:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{78}\EDNote{fn107}{500}{*)}{Der Bequemlichkeit wegen sprechen wir dieses und die folgenden Theoreme nur für das Werthsystem: $x_i = y_i = z = 0$ aus; will man sie für ein Werthsystem $x_i^0, y_i^0, z^0$ von allgemeiner Lage aussprechen, so hat man nur überall für $x_i, y_i, z$ bezüglich zu schreiben: $x_i - x_i^0,\allowbreak{} y_i - y_i^0,\allowbreak{} z - z^0$\Sic{2-K142}.} \gesperrt{\textit{Enthält eine endliche continuirliche Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$, deren infinitesimale Transformationen sich in der Umgebung von: $x_i = y_i = z = 0$ regulär verhalten, $(n + 1)(2n + 1)$ infinitesimale Transformationen von der Form:}}
\begin{gather*}
p_i + \cdots, \quad q_i + \cdots, \quad r + \cdots \\
(x_i + \alpha_i z) q_\varkappa + (x_\varkappa + \alpha_\varkappa z) q_i + \cdots, \quad (y_i + \beta_i z) p_\varkappa + (y_\varkappa + \beta_\varkappa z) p_i + \cdots \\
(x_i + \alpha_i z) p_\varkappa - (y_\varkappa + \beta_\varkappa z) q_i + \cdots \\
\range{i, \varkappa = 1 \cdots n},
\end{gather*}
\gesperrt{\textit{enthält sie dagegen keine infinitesimale Transformation von erster Ordnung in den $x, y, z$, welche die Form:}}
\[
\vartheta \left\{ \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right\} + \sum_1^n{}^\nu (\delta_\nu z p_\nu + \varepsilon_\nu z q_\nu) + \cdots
\]
\gesperrt{\textit{besitzt, so ist sie $(n + 1)(2n + 1)$-gliedrig, sie ist ausserdem irreducibel und mit der irreducibeln Berührungstransformationsgruppe:}}
\begin{equation}\tag{30}
\boxed{\begin{gathered}
p_i, \quad q_i + x_i r, \quad r \\
x_i q_\varkappa + x_\varkappa q_i + x_i x_\varkappa r, \quad x_i p_\varkappa - y_\varkappa q_i, \quad y_i p_\varkappa + y_\varkappa p_i + y_i y_\varkappa r \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}}
\end{equation}
\Folio{501}{Kapitel 25}{lie-II-later}{\PrintNumber{501}{501}}\gesperrt{\textit{durch eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ ähnlich.}}

Wir wollen noch erwähnen, dass die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} als Gruppe von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ imprimitiv ist, allerdings nur in einer Weise; sie lässt ja die Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-37}{(37)} invariant und transformirt daher die $2n$ Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$ für sich. Die Gruppe ist sogar systatisch, denn sie hat eine ausgezeichnete infinitesimale Transformation, nämlich $r$ (s. Abschn. I, S. 510, Satz 3).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{118}
\begin{center}\textbf{Zweiter Fall.}\end{center}

Hier sollen alle diejenigen Berührungstransformationsgruppen mit $(n + 1)(2n + 1) + 1$ Parametern bestimmt werden, welche in der Umgebung des Werthsystems: $x_i = y_i = z = 0$ von allgemeiner Lage $2n + 1$ infinitesimale Transformationen nullter Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-11}{(11)} (s. \mbox{\hyperlink{lie-tg-II-de-S-470}{S.~470}}) und $n(2n + 1) + 1$ Transformationen erster Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-II}{(II)} (s. \mbox{\hyperlink{lie-tg-II-de-S-475}{S.~475}}) enthalten.

Wie im vorigen Paragraphen setzen wir:
\hypertarget{lie-tg-II-de-Kap-25-Eq-38}{}
\begin{gather}
\left\{\begin{gathered}
- r + \cdots = N, \quad - q_i + \cdots = X_i, \quad p_i + \cdots = Y_i, \\
- (x_i + \alpha_i z) q_\varkappa - (x_\varkappa + \alpha_\varkappa z) q_i + \cdots = X_{i\varkappa} \\
(x_i + \alpha_i z) p_\varkappa - (y_\varkappa + \beta_\varkappa z) q_i + \cdots = T_{i\varkappa} \\
(y_i + \beta_i z) p_\varkappa + (y_\varkappa + \beta_\varkappa z) p_i + \cdots = Y_{i\varkappa}
\end{gathered}\right. \tag{38} \\
\range{i, \varkappa = 1 \cdots n}, \notag
\end{gather}
ausserdem bezeichnen wir noch die infinitesimale Transformation:
\[
\sum_1^n{}^\nu \{(x_\nu + \alpha_\nu z) p_\nu + (y_\nu + \beta_\nu z) q_\nu\} + 2 z \left\{ r - \sum_1^n{}^\nu (\alpha_\nu p_\nu + \beta_\nu q_\nu) \right\} + \cdots
\]
kurz mit $U$.

Zwischen den infinitesimalen Transformationen erster Ordnung $X_{i\varkappa},\allowbreak{} T_{i\varkappa},\allowbreak{} Y_{i\varkappa},\allowbreak{} U$ bestehen ausser den Relationen \hyperlink{lie-tg-II-de-Kap-25-Eq-23}{(23)} auf \mbox{\hyperlink{lie-tg-II-de-S-486}{S.~486}} noch die folgenden:
\hypertarget{lie-tg-II-de-Kap-25-Eq-39}{}
\begin{gather}
(X_{i\varkappa} U) = (T_{i\varkappa} U) = (Y_{i\varkappa} U) = 0 \tag{39} \\
\range{i, \varkappa = 1 \cdots n}. \notag
\end{gather}

Die $X_i$ und $Y_i$ normiren wir so, dass die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-40}{}
\begin{gather}
(X_i U) = X_i, \quad (Y_i U) = Y_i \tag{40} \\
\range{i = 1 \cdots n} \notag
\end{gather}
erfüllt sind. Ferner bilden wir, indem wir unter $S_{\varkappa j}$ eine beliebige der Transformationen: $X_{\varkappa j},\allowbreak{} T_{\varkappa j},\allowbreak{} Y_{\varkappa j}$ verstehen, die Identität:
\[
\bigl((X_i U) S_{\varkappa j}\bigr) + \bigl((U S_{\varkappa j}) X_i\bigr) + \bigl((S_{\varkappa j} X_i) U\bigr) = 0.
\]
\Folio{502}{Kapitel 25}{lie-II-later}{\PrintNumber{502}{502}}Hier verschwindet das zweite Glied identisch, es wird also:
\[
(X_i S_{\varkappa j}) = - \bigl((S_{\varkappa j} X_i) U\bigr).
\]
Nun aber hat $(X_i S_{\varkappa j})$ die Form:
\[
\sum_1^n{}^\nu (\sigma_\nu X_\nu + \tau_\nu Y_\nu) + \sum_{i\varkappa}^{1 \cdots n} \{\lambda_{i\varkappa} X_{i\varkappa} + \mu_{i\varkappa} T_{i\varkappa} + \nu_{i\varkappa} Y_{i\varkappa}\} + \varrho U,
\]
wo wir die Coefficienten $\sigma_\nu, \tau_\nu$ berechnen können, also wird:
\[
- \bigl((S_{\varkappa j} X_i) U\bigr) = \sum_1^n{}^\nu (\sigma_\nu X_\nu + \tau_\nu Y_\nu) = (X_i S_{\varkappa j}).
\]
Auf diese Weise finden wir:
\hypertarget{lie-tg-II-de-Kap-25-Eq-41}{}
\begin{gather}
\left\{\begin{aligned}
(X_i X_{\varkappa j}) &= 0, &\quad (X_i T_{\varkappa j}) &= - \varepsilon_{ij} X_\varkappa, &\quad (X_i Y_{\varkappa j}) &= - \varepsilon_{i\varkappa} Y_j - \varepsilon_{ij} Y_\varkappa \\
(Y_i Y_{\varkappa j}) &= 0, &\quad (Y_i T_{\varkappa j}) &= \varepsilon_{i\varkappa} Y_j, &\quad (Y_i X_{\varkappa j}) &= \varepsilon_{i\varkappa} X_j + \varepsilon_{ij} X_\varkappa
\end{aligned}\right. \tag{41} \\
\range{i, \varkappa, j = 1 \cdots n}. \notag
\end{gather}

Die Identitäten:
\begin{gather*}
\bigl((X_i X_\varkappa) U\bigr) - 2(X_i X_\varkappa) = 0, \quad \bigl((Y_i X_\varkappa) U\bigr) - 2(Y_i X_\varkappa) = 0 \\
\range{i \neq \varkappa}
\end{gather*}
zeigen, dass $(X_i X_\varkappa)$ und $(Y_i X_\varkappa)$, welche beide nur Glieder mit $X_\nu,\allowbreak{} Y_\nu,\allowbreak{} X_{\nu\pi},\allowbreak{} T_{\nu\pi},\allowbreak{} Y_{\nu\pi},\allowbreak{} U$ enthalten (vgl. \mbox{\hyperlink{lie-tg-II-de-S-491}{S.~491}}), verschwinden. Ebenso ist: $(Y_i Y_\varkappa) = 0$.

Die Transformation $N$ normiren wir wie auf \mbox{\hyperlink{lie-tg-II-de-S-491}{S.~491}} so, dass $(Y_1 X_1) = N$ wird, dann beweist die Identität:
\[
\bigl((Y_1 T_{1i}) X_i\bigr) - (Y_1 X_1) = 0 \range{i > 1}
\]
sofort, dass $(Y_i X_i) = (Y_1 X_1) = N$ ist. Weiter bilden wir:
\begin{align*}
&\bigl((Y_1 X_1) U\bigr) - 2(Y_1 X_1) = 0 \\
&\bigl((Y_1 X_1) S_{i\varkappa}\bigr) + \bigl((X_1 S_{i\varkappa}) Y_1\bigr) + \bigl((S_{i\varkappa} Y_1) X_1\bigr) = 0
\end{align*}
und finden durch Ausrechnung, dass der Ausdruck:
\[
\bigl((X_1 S_{i\varkappa}) Y_1\bigr) + \bigl((S_{i\varkappa} Y_1) X_1\bigr)
\]
immer verschwindet, wir bekommen somit:
\[
(N U) = 2 N, \quad (N S_{i\varkappa}) = 0.
\]
Endlich ergiebt sich aus:
\[
\bigl((N X_i) U\bigr) + \bigl((X_i U) N\bigr) + \bigl((U N) X_i\bigr) = 0
\]
die Gleichung:
\[
\bigl((N X_i) U\bigr) = 3(N X_i),
\]
also ist: $(N X_i) = 0$ und ebenso: $(N Y_i) = 0$.

Wir haben demnach:
\Folio{503}{Kapitel 25}{lie-II-later}{\PrintNumber{503}{503}}
\hypertarget{lie-tg-II-de-Kap-25-Eq-42}{}
\begin{equation}\tag{42}
\left\{\begin{gathered}
(X_i U) = X_i, \quad (Y_i U) = Y_i, \quad (NU) = 2N \\
(N X_{i\varkappa}) = 0, \quad (N T_{i\varkappa}) = 0, \quad (N Y_{i\varkappa}) = 0 \\
(X_i X_\varkappa) = 0, \quad (Y_i X_\varkappa) = \varepsilon_{i\varkappa} N, \quad (Y_i Y_\varkappa) = 0 \\
(X_i N) = (Y_i N) = 0 \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}\right.
\end{equation}
Damit sind alle Relationen zwischen den infinitesimalen Transformationen der gesuchten Gruppen auf eine kanonische Form gebracht.

Die $(n + 1)(2n + 1)$ infinitesimalen Transformationen $N,\allowbreak{} X_i,\allowbreak{} Y_i,\allowbreak{} X_{i\varkappa},\allowbreak{} T_{i\varkappa},\allowbreak{} Y_{i\varkappa}$ erzeugen augenscheinlich eine Untergruppe, welche nach den Entwickelungen des vorigen Paragraphen durch eine geeignete Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-25-Eq-43}{}
\begin{gather}
x_i' = \mathsf{A}_i(x, y, z), \quad y_i' = \mathsf{B}_i(x, y, z), \quad z' = \Gamma(x, y, z) \tag{43} \\
\range{i = 1 \cdots n} \notag
\end{gather}
auf die Form:
\begin{gather*}
N = - r', \quad X_i = - (q_i' + x_i' r'), \quad Y_i = p_i' \\
X_{i\varkappa} = - (x_i' q_\varkappa' + x_\varkappa' q_i' + x_i' x_\varkappa' r'), \quad Y_{i\varkappa} = y_i' p_\varkappa' + y_\varkappa' p_i' + y_i' y_\varkappa' r' \\
T_{i\varkappa} = x_i' p_\varkappa' - y_\varkappa' q_i'
\end{gather*}
gebracht werden kann. Dabei können wir voraussetzen, dass die $x', y', z'$ zugleich mit den $x, y, z$ verschwinden und dass sowohl die $x', y', z'$ gewöhnliche Potenzreihen der $x, y, z$ sind als auch die $x, y, z$ gewöhnliche Potenzreihen der $x', y', z'$.

Bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-25-Eq-43}{(43)} erhält die infinitesimale Transformation $U$ eine gewisse neue Form:
\[
U = \sum_1^n{}^\nu (\xi_\nu p_\nu' + \eta_\nu q_\nu') + \zeta r',
\]
welche den Relationen:
\[
(Y_i U) = Y_i, \quad (X_i U) = X_i, \quad (NU) = 2N, \quad (T_{ii} U) = 0
\]
genügen muss; für $\xi_\nu,\allowbreak{} \eta_\nu,\allowbreak{} \zeta$ ergeben sich daher die Differentialgleichungen:
\begin{gather*}
\frac{\partial \xi_\nu}{\partial x_i'} = \varepsilon_{i\nu}, \quad \frac{\partial \eta_\nu}{\partial x_i'} = \frac{\partial \zeta}{\partial x_i'} = 0, \quad \frac{\partial \xi_\nu}{\partial z'} = \frac{\partial \eta_\nu}{\partial z'} = 0, \quad \frac{\partial \zeta}{\partial z'} = 2 \\
\frac{\partial \xi_\nu}{\partial y_i'} + x_i' \frac{\partial \xi_\nu}{\partial z'} = 0, \quad \frac{\partial \eta_\nu}{\partial y_i'} + x_i' \frac{\partial \eta_\nu}{\partial z'} = \varepsilon_{i\nu}, \quad \frac{\partial \zeta}{\partial y_i'} + x_i' \frac{\partial \zeta}{\partial z'} = \xi_i + x_i' \\
x_i' \frac{\partial \xi_\nu}{\partial x_i'} - y_i' \frac{\partial \xi_\nu}{\partial y_i'} = \varepsilon_{i\nu} \xi_\nu, \quad x_i' \frac{\partial \eta_\nu}{\partial x_i'} - y_i' \frac{\partial \eta_\nu}{\partial y_i'} = - \varepsilon_{i\nu} \eta_\nu,
\end{gather*}
durch deren Integration man findet:
\[
\xi_\nu = x_\nu', \quad \eta_\nu = y_\nu', \quad \zeta = 2(z' + c).
\]
\Folio{504}{Kapitel 25}{lie-II-later}{\PrintNumber{504}{504}}Nun aber muss $U$ auch in den $x', y', z'$ eine infinitesimale Transformation von erster Ordnung sein (vgl. \mbox{\hyperlink{lie-tg-II-de-S-494}{S.~494}} f.), also muss $c$ verschwinden und wir bekommen:
\[
U = \sum_1^n{}^\nu (x_\nu' p_\nu' + y_\nu' q_\nu') + 2 z' r'.
\]
Dieser Ausdruck genügt offenbar auch allen andern Relationen, welche wir oben zwischen $U$ und den übrigen infinitesimalen Transformationen gefunden haben.

Durch das Vorstehende ist bewiesen, dass jede Berührungstransformationsgruppe $G$, welche die auf \mbox{\hyperlink{lie-tg-II-de-S-501}{S.~501}} angegebenen Eigenschaften besitzt, mit der Gruppe:
\hypertarget{lie-tg-II-de-Kap-25-Eq-44}{}
\begin{equation}\tag{44}
\boxed{\begin{gathered}
p_i, \quad q_i + x_i r, \quad r, \quad \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \\
x_i q_\varkappa + x_\varkappa q_i + x_i x_\varkappa r, \quad x_i p_\varkappa - y_\varkappa q_i, \quad y_i p_\varkappa + y_\varkappa p_i + y_i y_\varkappa r \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}}
\end{equation}
vermöge einer Berührungstransformation ähnlich ist.

Die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} ist eine Berührungstransformationsgruppe, denn sie ist von lauter infinitesimalen Berührungstransformationen erzeugt; die zu diesen gehörigen charakteristischen Functionen sind, von der Reihenfolge und von Zahlenfaktoren abgesehen, die nachstehenden:
\hypertarget{lie-tg-II-de-Kap-25-Eq-45}{}
\begin{equation}\tag{45}
\boxed{\begin{gathered}
1, \quad x_i, \quad y_i, \quad z - \frac{1}{2}(x_1 y_1 + \cdots + x_n y_n), \quad x_i x_\varkappa, \quad x_i y_\varkappa, \quad y_i y_\varkappa \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}}.
\end{equation}
Die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} ist überdies irreducibel, sie enthält ja eine irreducible Untergruppe, nämlich die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} auf \mbox{\hyperlink{lie-tg-II-de-S-500}{S.~500}}.

Damit haben wir das Theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{79} \gesperrt{\textit{Enthält eine endliche continuirliche Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$, deren infinitesimale Transformationen sich in der Umgebung von $x_i = y_i = z = 0$ regulär verhalten, $(n + 1)(2n + 1) + 1$ infinitesimale Transformationen von der Form:}}
\begin{gather*}
p_i + \cdots, \quad q_i + \cdots, \quad r + \cdots \\
(x_i + \alpha_i z) q_\varkappa + (x_\varkappa + \alpha_\varkappa z) q_i + \cdots, \quad (y_i + \beta_i z) p_\varkappa + (y_\varkappa + \beta_\varkappa z) p_i + \cdots \\
(x_i + \alpha_i z) p_\varkappa - (y_\varkappa + \beta_\varkappa z) q_i + \cdots \\
\sum_1^n{}^\nu \{ (x_\nu + \alpha_\nu z) p_\nu + (y_\nu + \beta_\nu z) q_\nu \} + 2z \left\{ r - \sum_1^n{}^\nu (\alpha_\nu p_\nu + \beta_\nu q_\nu) \right\} + \cdots \\
\range{i, \varkappa = 1 \cdots n},
\end{gather*}
\Folio{505}{Kapitel 25}{lie-II-later}{\PrintNumber{505}{505}}\gesperrt{\textit{enthält sie dagegen keine infinitesimale Transformation von erster Ordnung in den $x, y, z$, welche die Form hat:}}
\[
\sum_1^n{}^\nu (\delta_\nu \mathbin{.} z p_\nu + \varepsilon_\nu \mathbin{.} z q_\nu) + \cdots,
\]
\gesperrt{\textit{so hat sie gerade $(n + 1)(2n + 1) + 1$ Parameter, sie ist ausserdem irreducibel und mit der irreducibeln Berührungstransformationsgruppe:}}
\begin{equation}\tag{44}
\boxed{\begin{gathered}
p_i, \quad q_i + x_i r, \quad r, \quad \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \\
x_i q_\varkappa + x_\varkappa q_i + x_i x_\varkappa r, \quad x_i p_\varkappa - y_\varkappa q_i, \quad y_i p_\varkappa + y_\varkappa p_i + y_i y_\varkappa r \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}}
\end{equation}
\gesperrt{\textit{durch eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ ähnlich.}}

Als Gruppe von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ ist die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} imprimitiv, denn sie lässt ebenso wie die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} auf \mbox{\hyperlink{lie-tg-II-de-S-500}{S.~500}} die Gleichung:
\[
\frac{\partial f}{\partial z} = 0
\]
invariant, es ist diese Gleichung aber natürlich das einzige bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} invariante vollständige System in den Veränderlichen $x, y, z$. Selbstverständlich ist auch, dass es ausser der bekannten Gleichung: $dz - y_1 dx_1 - \cdots - y_n dx_n = 0$ keine andere Pfaffsche Gleichung giebt, welche bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} invariant bleibt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{119}

\begin{center}\textbf{Letzter Fall.}\end{center}

Gesucht werden alle Berührungstransformationsgruppen, welche $(n + 1)(2n + 3)$ Parameter haben und in der Umgebung des Werthsystems $x_i = y_i = z = 0$ von allgemeiner Lage $(2n + 1)$ infinitesimale Transformationen nullter Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-11}{(11)} (s. \mbox{\hyperlink{lie-tg-II-de-S-470}{S.~470}}), $(n + 1)(2n + 1)$ solche erster Ordnung von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-IV}{(IV)} (s. \mbox{\hyperlink{lie-tg-II-de-S-475}{S.~475}}) und endlich eine zweiter Ordnung von der Form:
\[
\sum_1^n{}^\nu (z x_\nu p_\nu + z y_\nu q_\nu) + z^2 r + \cdots.
\]

Wir setzen entsprechend den in den §\mbox{\hyperlink{lie-tg-II-de-Par-117}{§~117}} und 118 gebrauchten Bezeichnungen:
\Folio{506}{Kapitel 25}{lie-II-later}{\PrintNumber{506}{506}}
\begin{gather*}
- r + \cdots = N, \quad - q_i + \cdots = X_i, \quad p_i + \cdots = Y_i \\
\sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \cdots = U \\
- (x_i q_\varkappa + x_\varkappa q_i) + \cdots = X_{i\varkappa}, \quad y_i p_\varkappa + y_\varkappa p_i + \cdots = Y_{i\varkappa} \\
x_i p_\varkappa - y_\varkappa q_i + \cdots = T_{i\varkappa}
\end{gather*}
und erinnern daran (s. \mbox{\hyperlink{lie-tg-II-de-S-480}{S.~480}}), dass die zu diesen infinitesimalen Transformationen gehörigen charakteristischen Functionen bezüglich die Form haben:
\begin{gather*}
1 + \cdots, \quad x_i + \cdots, \quad y_i + \cdots, \quad - 2z + \cdots \\
x_i x_\varkappa + \cdots, \quad y_i y_\varkappa + \cdots, \quad x_i y_\varkappa + \cdots.
\end{gather*}
Ferner führen wir noch die Bezeichnungen ein:
\begin{gather*}
- z q_i + \cdots = Z_{x_i}, \quad z p_i + \cdots = Z_{y_i}, \\
- \sum_1^n{}^\nu (z x_\nu p_\nu + z y_\nu q_\nu) - z^2 r + \cdots = V \\
\range{i = 1 \cdots n}.
\end{gather*}
Die infinitesimalen Transformationen $Z_{x_i}, Z_{y_i}$ und $V$ haben dann die charakteristischen Functionen:
\[
z x_i + \cdots, \quad z y_i + \cdots, \quad z^2 + \cdots.
\]
Endlich wollen wir noch festsetzen, dass wir unter $S_{i\varkappa}$ irgend eine der Transformationen: $X_{i\varkappa},\allowbreak{} T_{i\varkappa},\allowbreak{} Y_{i\varkappa}$ verstehen und unter $\mathfrak{Z}_i$ irgend eine der Transformationen: $Z_{x_i}, Z_{y_i}$.

Gewisse Relationen zwischen den infinitesimalen Transformationen $S_{i\varkappa},\allowbreak{} U,\allowbreak{} \mathfrak{Z}_j,\allowbreak{} V$ können wir sofort angeben. Wenn wir blos die Form der infinitesimalen Transformationen ins Auge fassen, erhalten wir:
\hypertarget{lie-tg-II-de-Kap-25-Eq-46}{}
\begin{equation}\tag{46}
\left\{\begin{gathered}
(X_{i\varkappa} V) = (T_{i\varkappa} V) = (Y_{i\varkappa} V) = 0 \\
(UV) = 2V, \quad (Z_{x_i} V) = (Z_{y_i} V) = 0 \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}\right.
\end{equation}
Berücksichtigen wir aber auch die Form der charakteristischen Functionen, so bekommen wir noch:
\hypertarget{lie-tg-II-de-Kap-25-Eq-47}{}
\begin{equation}\tag{47}
\left\{\begin{gathered}
(Z_{x_i} X_{\varkappa j}) = 0, \quad (Z_{y_i} Y_{\varkappa j}) = 0 \\
(Z_{x_i} T_{\varkappa j}) = - \varepsilon_{ij} Z_{x_\varkappa}, \quad (Z_{y_i} T_{\varkappa j}) = \varepsilon_{i\varkappa} Z_{y_j} \\
(Z_{x_i} Y_{\varkappa j}) = - \varepsilon_{i\varkappa} Z_{y_j} - \varepsilon_{ij} Z_{y_\varkappa}, \quad (Z_{y_i} X_{\varkappa j}) = \varepsilon_{i\varkappa} Z_{x_j} + \varepsilon_{ij} Z_{x_\varkappa} \\
(Z_{x_i} Z_{x_\varkappa}) = 0, \quad (Z_{y_i} Z_{x_\varkappa}) = \varepsilon_{i\varkappa} V, \quad (Z_{y_i} Z_{y_\varkappa}) = 0 \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}\right.
\end{equation}
und ausserdem noch die Relationen \hyperlink{lie-tg-II-de-Kap-25-Eq-23}{(23)} auf \mbox{\hyperlink{lie-tg-II-de-S-486}{S.~486}}.

\Folio{507}{Kapitel 25}{lie-II-later}{\PrintNumber{507}{507}}
Der Ausdruck $(S_{i\varkappa} U)$ hat die Form: $\lambda_{i\varkappa} V$, in der Identität:
\[
\bigl((S_{i\varkappa} S_{\nu\pi}) U\bigr) + \bigl((S_{\nu\pi} U) S_{i\varkappa}\bigr) + \bigl((U S_{i\varkappa}) S_{\nu\pi}\bigr) = 0
\]
verschwinden daher wegen der Relationen \hyperlink{lie-tg-II-de-Kap-25-Eq-46}{(46)} die beiden letzten Glieder identisch, es ist also immer:
\[
\bigl((S_{i\varkappa} S_{\nu\pi}) U\bigr) = 0.
\]
Nun aber zeigen die vorhin angeführten Formeln \hyperlink{lie-tg-II-de-Kap-25-Eq-23}{(23)}, dass jede Transformation $S_{\varrho\tau}$ bei geeigneter Wahl der Transformationen $S_{i\varkappa}$ und $S_{\nu\pi}$ in der Form $(S_{i\varkappa} S_{\nu\pi})$ dargestellt werden kann, also ist $(S_{\varrho\tau} U)$ immer gleich Null. Andrerseits folgt aus der Identität:
\[
\bigl((Z_{x_i} T_{ii}) U\bigr) + \bigl((U Z_{x_i}) T_{ii}\bigr) = 0
\]
wegen der Relationen \hyperlink{lie-tg-II-de-Kap-25-Eq-47}{(47)} sofort:
\[
(Z_{x_i} U) = \bigl((U Z_{x_i}) T_{ii}\bigr),
\]
es ist aber: $(Z_{x_i} U) = - Z_{x_i} + \mu_i V$, also wird:
\[
(Z_{x_i} U) = (Z_{x_i} T_{ii}) = - Z_{x_i}
\]
und ebenso: $(Z_{y_i} U) = - Z_{y_i}$. Damit haben wir:
\hypertarget{lie-tg-II-de-Kap-25-Eq-48}{}
\begin{equation}\tag{48}
\left\{\begin{gathered}
(X_{i\varkappa} U) = (T_{i\varkappa} U) = (Y_{i\varkappa} U) = 0 \\
(Z_{x_i} U) = - Z_{x_i}, \quad (Z_{y_i} U) = - Z_{y_i} \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}\right.
\end{equation}

Nunmehr müssen wir suchen die infinitesimalen Transformationen $N, Y_i, X_i$ in solcher Weise zu normiren, dass sie mit den übrigen infinitesimalen Transformationen und unter einander durch möglichst einfache Relationen verknüpft sind.

Es ist:
\[
(NU) = 2N + \sum \beta_{i\varkappa} S_{i\varkappa} + \sum \gamma_i \mathfrak{Z}_i + \delta U + \varepsilon V
\]
oder wenn wir:
\[
N + \frac{1}{2}\left(\sum \beta_{i\varkappa} S_{i\varkappa} + \delta U\right) + \frac{1}{3}\sum \gamma_i \mathfrak{Z}_i + \frac{1}{4}\varepsilon V
\]
als neues $N$ einführen:
\[
(NU) = 2N.
\]
Ausserdem ist:
\[
(NV) = U + \alpha V,
\]
die Identität:
\[
\bigl((NV) U\bigr) - 2(VN) - 2(NV) = 0
\]
zeigt aber, dass $\alpha$ verschwindet. Bilden wir überdies die Identität:
\[
\bigl((N S_{i\varkappa}) U\bigr) - 2(N S_{i\varkappa}) = 0,
\]
so finden wir, dass $(N S_{i\varkappa})$, welches die Form:
\Folio{508}{Kapitel 25}{lie-II-later}{\PrintNumber{508}{508}}\[
\sum \lambda_{\nu\pi} S_{\nu\pi} + \sum \mu_\pi \mathfrak{Z}_\pi + \varrho U + \sigma V
\]
besitzt, gleich Null ist. Kurz wir bekommen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-49}{}
\begin{equation}\tag{49}
\left\{
\begin{gathered}
(N U) = 2 N, \quad (N V) = 2 U \\
(N X_{i\varkappa}) = (N T_{i\varkappa}) = (N Y_{i\varkappa}) = 0 \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\right.
\Sic{2-K143}\end{equation}

Die $Y_i$, $X_i$ normiren wir derart, dass:
\hypertarget{lie-tg-II-de-Kap-25-Eq-50}{}
\begin{equation}\tag{50}
\begin{gathered}
(N Z_{x_i}) = - X_i, \quad (N Z_{y_i}) = - Y_i \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
wird, dann können wir in der Identität:
\[
\bigl((N \mathfrak{Z}_i) S_{\varkappa j}\bigr) + \bigl((\mathfrak{Z}_i S_{\varkappa j}) N\bigr) + \bigl((S_{\varkappa j} N) \mathfrak{Z}_i\bigr) = 0
\]
die letzten beiden Glieder immer berechnen und finden so die Werthe von $(X_i S_{\varkappa j})$ und $(Y_i S_{\varkappa j})$, nämlich:
\hypertarget{lie-tg-II-de-Kap-25-Eq-51}{}
\begin{equation}\tag{51}
\left\{
\begin{gathered}
\begin{aligned}
(X_i X_{\varkappa j}) &= 0, & (X_i T_{\varkappa j}) &= - \varepsilon_{ij} X_\varkappa, & (X_i Y_{\varkappa j}) &= - \varepsilon_{i\varkappa} Y_j - \varepsilon_{ij} Y_\varkappa \\
(Y_i Y_{\varkappa j}) &= 0, & (Y_i T_{\varkappa j}) &= \varepsilon_{i\varkappa} Y_j, & (Y_i X_{\varkappa j}) &= \varepsilon_{i\varkappa} X_j + \varepsilon_{ij} X_\varkappa
\end{aligned} \\
\range{i, \varkappa, j = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Geradeso liefern die Identitäten:
\begin{gather*}
\bigl((N \mathfrak{Z}_i) V\bigr) + \bigl((\mathfrak{Z}_i V) N\bigr) + \bigl((V N) \mathfrak{Z}_i\bigr) = 0 \\
\bigl((N \mathfrak{Z}_i) U\bigr) + \bigl((\mathfrak{Z}_i U) N\bigr) + \bigl((U N) \mathfrak{Z}_i\bigr) = 0
\end{gather*}
die Relationen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-52}{}
\begin{equation}\tag{52}
\left\{
\begin{gathered}
\begin{aligned}
(X_i V) &= - Z_{x_i}, & (Y_i V) &= - Z_{y_i} \\
(X_i U) &= X_i, & (Y_i U) &= Y_i
\end{aligned} \\
\range{i = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}

Aus der Identität:
\[
\bigl((Y_i Z_{y_\varkappa}) T_{jj}\bigr) + \varepsilon_{\varkappa j} (Z_{y_\varkappa} Y_i) - \varepsilon_{ij} (Y_i Z_{y_\varkappa}) = 0
\]
erhellt, dass in:
\[
(Y_i Z_{y_\varkappa}) = \sum \alpha'_{\nu\pi} S_{\nu\pi} + \sum \beta'_\nu \mathfrak{Z}_\nu + \gamma' U + \delta' V
\]
alle Glieder wegfallen bis auf eins, es wird nämlich:
\[
(Y_i Z_{y_\varkappa}) = \alpha'_{i\varkappa} Y_{i\varkappa}.
\]
Ferner ist:
\begin{gather*}
\bigl((N Z_{y_i}) Z_{x_\varkappa}\bigr) - \varepsilon_{i\varkappa} (N V) + (X_\varkappa Z_{y_i}) = 0 \\
\bigl((Y_i Z_{y_\varkappa}) X_{\varkappa\varkappa}\bigr) - 2 (Y_i Z_{x_\varkappa}) - 2 \varepsilon_{i\varkappa} (X_\varkappa Z_{y_\varkappa}) = 0
\end{gather*}
und somit:
\begin{align*}
- (Y_i Z_{x_\varkappa}) + (X_\varkappa Z_{y_i}) &= \varepsilon_{i\varkappa} U \\
(Y_i Z_{x_\varkappa}) + \varepsilon_{i\varkappa} (X_\varkappa Z_{y_i}) &= \alpha'_{i\varkappa} (1 + \varepsilon_{i\varkappa}) T_{\varkappa i},
\end{align*}
woraus sich durch Auflösung ergiebt:
\Folio{509}{Kapitel 25}{lie-II-later}{\PrintNumber{509}{509}}
\begin{align*}
(Y_i Z_{x_\varkappa}) &= \alpha'_{i\varkappa} T_{\varkappa i} - \frac{1}{2} \varepsilon_{i\varkappa} U \\
(X_\varkappa Z_{y_i}) &= \alpha'_{i\varkappa} T_{\varkappa i} + \frac{1}{2} \varepsilon_{i\varkappa} U.
\end{align*}
Schliesslich stellen wir die Identität:
\[
\bigl((X_\varkappa Z_{y_i}) X_{ii}\bigr) - 2 (X_\varkappa Z_{x_i}) = 0
\]
auf und finden daraus:
\[
(X_\varkappa Z_{x_i}) = \alpha'_{i\varkappa} X_{i\varkappa}.
\]
Die Grösse $\alpha'_{i\varkappa}$ bestimmen wir mit Hülfe der Identität:
\[
\bigl((Y_i Z_{y_\varkappa}) Z_{x_\varkappa}\bigr) - (Y_i V) - \bigl((Y_i Z_{x_\varkappa}) Z_{y_\varkappa}\bigr) = 0,
\]
durch deren Ausrechnung wir erhalten:
\[
\alpha'_{i\varkappa} (1 + \varepsilon_{i\varkappa}) Z_{y_i} + Z_{y_i} + \alpha'_{i\varkappa} Z_{y_i} + \frac{1}{2} \varepsilon_{i\varkappa} Z_{y_\varkappa} = 0,
\]
es wird also $\alpha'_{i\varkappa} = - \frac{1}{2}$, mag nun $i$ gleich $\varkappa$ sein oder nicht.

Insgesammt haben wir nunmehr:
\hypertarget{lie-tg-II-de-Kap-25-Eq-53}{}
\begin{equation}\tag{53}
\left\{
\begin{gathered}
\begin{aligned}
(X_i Z_{x_\varkappa}) &= - \frac{1}{2} X_{i\varkappa}, & (X_i Z_{y_\varkappa}) &= - \frac{1}{2} T_{i\varkappa} + \frac{1}{2} \varepsilon_{i\varkappa} U \\
(Y_i Z_{y_\varkappa}) &= - \frac{1}{2} Y_{i\varkappa}, & (Y_i Z_{x_\varkappa}) &= - \frac{1}{2} T_{\varkappa i} - \frac{1}{2} \varepsilon_{i\varkappa} U
\end{aligned} \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}

Die Identitäten:
\[
\bigl((N X_i) U\bigr) - 3 (N X_i) = 0, \quad \bigl((N Y_i) U\bigr) - 3 (N Y_i) = 0
\]
ergeben augenblicklich: $(N X_i) = (N Y_i) = 0$, endlich liefert:
\begin{align*}
&\bigl((N Z_{y_i}) X_\varkappa\bigr) + \frac{1}{2} (T_{\varkappa i} - \varepsilon_{i\varkappa} U,\; N) = 0 \\
&\bigl((N Z_{y_i}) Y_\varkappa\bigr) + \frac{1}{2} (Y_{i\varkappa},\; N) = 0
\end{align*}
noch: $(Y_i X_\varkappa) = \varepsilon_{i\varkappa} N$, $(Y_i Y_\varkappa) = 0$ und ebenso wird: $(X_i X_\varkappa) = 0$. Demnach bestehen die Relationen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-54}{}
\begin{equation}\tag{54}
\left\{
\begin{gathered}
(X_i X_\varkappa) = 0, \quad (Y_i X_\varkappa) = \varepsilon_{i\varkappa} N, \quad (Y_i Y_\varkappa) = 0 \\
(N X_i) = 0, \quad (N Y_i) = 0 \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}

Jetzt liegen die Relationen zwischen den infinitesimalen Transformationen der gesuchten Gruppen in der gewünschten einfachen Gestalt vor, es bleibt noch übrig, die infinitesimalen Transformationen selbst durch geeignete Wahl der Veränderlichen auf eine möglichst einfache Form zu bringen.

Die $(n + 1)(2n + 1) + 1$ infinitesimalen Transformationen: $N$, $X_i$, $Y_i$, $X_{i\varkappa}$, $T_{i\varkappa}$, $Y_{i\varkappa}$, $U$ erzeugen augenscheinlich für sich eine Gruppe von der im vorigen Paragraphen betrachteten Beschaffenheit; diese Gruppe kann daher nach \mbox{\hyperlink{lie-tg-II-de-Thm-79}{Theorem~79}}, \mbox{\hyperlink{lie-tg-II-de-S-504}{S.~504}} durch eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ auf die Form:
\Folio{510}{Kapitel 25}{lie-II-later}{\PrintNumber{510}{510}}
\begin{gather*}
N = - r, \quad X_i = - (q_i + x_i r), \quad Y_i = p_i \\
X_{i\varkappa} = - (x_i q_\varkappa + x_\varkappa q_i + x_i x_\varkappa r), \quad Y_{i\varkappa} = y_i p_\varkappa + y_\varkappa p_i + y_i y_\varkappa r \\
T_{i\varkappa} = x_i p_\varkappa - y_\varkappa q_i, \quad U = \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \\
\range{i, \varkappa = 1 \cdots n}
\end{gather*}
gebracht werden. Hier sind, wie wir wissen, die Transformationen: $N$, $X_i$, $Y_i$, $X_{i\varkappa}$, $T_{i\varkappa}$, $Y_{i\varkappa}$, $U$ sämmtlich infinitesimale Berührungstransformationen des Raumes $z, x_1 \cdots x_n$.

Die infinitesimale Transformation $Z_{y_i}$ erhält in den neuen Veränderlichen $x, y, z$ eine neue Form:
\[
Z_{y_i} = \sum_1^n{}^\nu (\xi_{i\nu} p_\nu + \eta_{i\nu} q_\nu) + \zeta_i r,
\]
welche die Relationen:
\begin{align*}
&(N Z_{y_i}) = - p_i, \quad (Y_j Z_{y_i}) = - \frac{1}{2} (y_i p_j + y_j p_i + y_i y_j r) \\
&(X_j Z_{y_i}) = - \frac{1}{2} (x_j p_i - y_i q_j) + \frac{1}{2} \varepsilon_{ij} \left\{ \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right\} \\
&(U Z_{y_i}) = \sum_1^n{}^\nu (\xi_{i\nu} p_\nu + \eta_{i\nu} q_\nu) + \zeta_i r
\end{align*}
befriedigen muss. Wir bekommen daher für die $\xi_{i\nu}$, $\eta_{i\nu}$, $\zeta_i$ die Differentialgleichungen:
\begin{gather*}
\frac{\partial \xi_{i\nu}}{\partial z} = \varepsilon_{i\nu}, \quad \frac{\partial \eta_{i\nu}}{\partial z} = \frac{\partial \zeta_i}{\partial z} = 0 \\
\frac{\partial \xi_{i\nu}}{\partial x_j} = - \frac{1}{2} (\varepsilon_{i\nu} y_j + \varepsilon_{j\nu} y_i), \quad \frac{\partial \eta_{i\nu}}{\partial x_j} = 0, \quad \frac{\partial \zeta_i}{\partial x_j} = - \frac{1}{2} y_i y_j \\
\frac{\partial \xi_{i\nu}}{\partial y_j} + x_j \frac{\partial \xi_{i\nu}}{\partial z} = \frac{1}{2} (\varepsilon_{i\nu} x_j - \varepsilon_{ij} x_\nu) \\
\frac{\partial \eta_{i\nu}}{\partial y_j} + x_j \frac{\partial \eta_{i\nu}}{\partial z} = - \frac{1}{2} (\varepsilon_{\nu j} y_i + \varepsilon_{ij} y_\nu) \\
\frac{\partial \zeta_i}{\partial y_j} + x_j \frac{\partial \zeta_i}{\partial z} - \xi_{ij} = - \varepsilon_{ij} z \\
\sum_1^n{}^j \left( x_j \frac{\partial \xi_{i\nu}}{\partial x_j} + y_j \frac{\partial \xi_{i\nu}}{\partial y_j} \right) + 2 z \frac{\partial \xi_{i\nu}}{\partial z} = 2 \xi_{i\nu} \\
\sum_1^n{}^j \left( x_j \frac{\partial \eta_{i\nu}}{\partial x_j} + y_j \frac{\partial \eta_{i\nu}}{\partial y_j} \right) + 2 z \frac{\partial \eta_{i\nu}}{\partial z} = 2 \eta_{i\nu} \\
\sum_1^n{}^j \left( x_j \frac{\partial \zeta_i}{\partial x_j} + y_j \frac{\partial \zeta_i}{\partial y_j} \right) + 2 z \frac{\partial \zeta_i}{\partial z} = 3 \zeta_i
\end{gather*}
\Folio{511}{Kapitel 25}{lie-II-later}{\PrintNumber{511}{511}}und finden:
\begin{gather*}
\xi_{i\nu} = \varepsilon_{i\nu} \left( z - \frac{1}{2} \sum_1^n{}^j x_j y_j \right) - \frac{1}{2} x_\nu y_i \\
\eta_{i\nu} = - \frac{1}{2} y_i y_\nu, \quad \zeta_i = - \frac{1}{2} y_i \sum_1^n{}^j x_j y_j,
\end{gather*}
also wird:
\[
Z_{y_i} = \left( z - \frac{1}{2} \sum_1^n{}^j x_j y_j \right) p_i - \frac{1}{2} y_i \left( \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + \sum_1^n{}^j x_j y_j \mathbin{.} r \right).
\]

Die Transformation $Z_{y_i}$ ist eine infinitesimale Berührungstransformation, denn bilden wir die infinitesimale Berührungstransformation, welche den Ausdruck:
\[
\sum_1^n{}^\nu y_\nu \xi_{i\nu} - \zeta_i = y_i \left( z - \frac{1}{2} \sum_1^n{}^j x_j y_j \right)
\]
zur charakteristischen Function besitzt, so erhalten wir eben die infinitesimale Transformation $Z_{y_i}$. Natürlich ist auch: $\frac{1}{2}(Z_{y_i} X_{ii}) = Z_{x_i}$ eine infinitesimale Berührungstransformation und da $X_{ii}$ die charakteristische Function $x_i^2$ hat, so ergiebt sich für die charakteristische Function von $Z_{x_i}$ die nachstehende Form:
\[
\frac{1}{2} \left\{ y_i \left( z - \frac{1}{2} \sum_1^n{}^j x_j y_j \right),\; x_i^2 \right\} = x_i \left( z - \frac{1}{2} \sum_1^n{}^j x_j y_j \right);
\]
endlich ist auch $(Z_{y_i} Z_{x_i}) = V$ eine infinitesimale Berührungstransformation mit der charakteristischen Function:
\[
\left\{ y_i \left( z - \frac{1}{2} \sum_1^n{}^j x_j y_j \right),\; x_i \left( z - \frac{1}{2} \sum_1^n{}^j x_j y_j \right) \right\} = \left( z - \frac{1}{2} \sum_1^n{}^j x_j y_j \right)^2.
\]

Wir sehen also, dass die infinitesimalen Transformationen der gesuchten Berührungstransformationsgruppen durch eine geeignete Berührungstransformation des Raumes in solche infinitesimale Berührungstransformationen übergeführt werden können, welche die charakteristischen Functionen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-55}{}
\begin{equation}\tag{55}
\boxed{\begin{gathered}
1, \quad x_i, \quad y_i, \quad z - \frac{1}{2} \sum_1^n{}^\nu x_\nu y_\nu \\
x_i x_\varkappa, \quad x_i y_\varkappa, \quad y_i y_\varkappa \\
x_i \left( z - \frac{1}{2} \sum_1^n{}^\nu x_\nu y_\nu \right), \quad y_i \left( z - \frac{1}{2} \sum_1^n{}^\nu x_\nu y_\nu \right), \quad \left( z - \frac{1}{2} \sum_1^n{}^\nu x_\nu y_\nu \right)^2 \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}}
\end{equation}
\Folio{512}{Kapitel 25}{lie-II-later}{\PrintNumber{512}{512}}besitzen. Man überzeugt sich überdies leicht, dass die charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-25-Eq-55}{(55)} alle die oben aufgestellten Relationen befriedigen, wenn man nur das Zeichen $(\;)$ durch $\{\;\}$ ersetzt, die zu den Functionen \hyperlink{lie-tg-II-de-Kap-25-Eq-55}{(55)} gehörigen infinitesimalen Berührungstransformationen erfüllen daher diese Relationen ebenfalls.

Die charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-25-Eq-55}{(55)} definiren eine Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$, welche $(n + 1)(2n + 3)$ Parameter enthält. Diese Gruppe ist irreducibel, denn sie enthält zwei irreducible Untergruppen, die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} auf \mbox{\hyperlink{lie-tg-II-de-S-500}{S.~500}} und die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} auf \mbox{\hyperlink{lie-tg-II-de-S-504}{S.~504}}. Also haben wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{80} \gesperrt{\textit{Enthält eine endliche continuirliche Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$, deren infinitesimale Transformationen sich in der Umgebung von $x_i = y_i = z$\Sic{2-K144} regulär verhalten, $(n + 2)(2n + 1)$ infinitesimale Transformationen von der Form:}}
\begin{gather*}
p_i + \cdots, \quad q_i + \cdots, \quad r + \cdots, \quad \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \cdots \\
x_i q_\varkappa + x_\varkappa q_i + \cdots, \quad x_i p_\varkappa - y_\varkappa q_i + \cdots, \quad y_i p_\varkappa + y_\varkappa p_i + \cdots \\
z p_i + \cdots, \quad z q_i + \cdots \\
\range{i, \varkappa = 1 \cdots n},
\end{gather*}
\gesperrt{\textit{so ist sie $(n + 1)(2n + 3)$-gliedrig und enthält ausser den angegebenen Transformationen noch eine von der Gestalt:}}
\[
\sum_1^n{}^\nu (z x_\nu p_\nu + z y_\nu q_\nu) + z^2 r + \cdots,
\]
\gesperrt{\textit{sie ist überdies irreducibel und mit der irreducibeln Berührungstransformationsgruppe:}}
\hypertarget{lie-tg-II-de-Kap-25-Eq-56}{}
\begin{equation}\tag{56}
\boxed{\begin{gathered}
p_i, \quad q_i + x_i r, \quad r, \quad \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \\
x_i q_\varkappa + x_\varkappa q_i + x_i x_\varkappa r, \quad x_i p_\varkappa - y_\varkappa q_i, \quad y_i p_\varkappa + y_\varkappa p_i + y_i y_\varkappa r \\
\left( z - \frac{1}{2} \sum_1^n{}^\nu x_\nu y_\nu \right) (p_i + y_i r) - \frac{1}{2} y_i \left( \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) \\
\left( z - \frac{1}{2} \sum_1^n{}^\nu x_\nu y_\nu \right) q_i + \frac{1}{2} x_i \left( \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) \\
\left( z - \frac{1}{2} \sum_1^n{}^\nu x_\nu y_\nu \right)^2 r - \left( z - \frac{1}{2} \sum_1^n{}^\nu x_\nu y_\nu \right) \left( \sum_1^n{}^\nu (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}}
\end{equation}
\Folio{513}{Kapitel 25}{lie-II-later}{\PrintNumber{513}{513}}\gesperrt{\textit{durch eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ ähnlich. Die charakteristischen Functionen der infinitesimalen Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} haben die Form \hyperlink{lie-tg-II-de-Kap-25-Eq-55}{(55)}.}}

Da die Gleichung:
\[
\frac{\partial f}{\partial z} = 0
\]
das einzige vollständige System in den Veränderlichen $x, y, z$ ist, welches die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} auf \mbox{\hyperlink{lie-tg-II-de-S-500}{S.~500}} gestattet, und da diese Gleichung bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} augenscheinlich nicht invariant bleibt, so erkennen wir, \textit{dass die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} als Gruppe des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ primitiv ist.} Ausserdem ist noch zu erwähnen, dass es ausser der Gleichung:
\[
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\]
keine Pfaffsche Gleichung giebt, welche bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} invariant bleibt.

Nunmehr ist die Aufgabe erledigt, welche wir uns auf \mbox{\hyperlink{lie-tg-II-de-S-470}{S.~470}} gestellt haben, die daselbst definirten Berührungstransformationsgruppen sind alle gefunden. Wir können daher sagen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{81} \gesperrt{\textit{Deutet man die endliche continuirliche Berührungstransformationsgruppe $G$ des Raumes $z, x_1 \cdots x_n$ als eine Gruppe von Punkttransformationen des $(2n + 1)$-fach ausgedehnten Raumes $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$ und verlangt man, dass $G$ als Gruppe dieses letzteren Raumes erstens transitiv ist und dass es zweitens, sobald man einen Punkt $z^0,\allowbreak{} x_1^0 \allowbreak{}\cdots x_n^0,\allowbreak{} y_1^0 \allowbreak{}\cdots y_n^0$ von allgemeiner Lage festhält, die $\infty^{2n-1}$ Richtungen des ebenen Bündels von Richtungen, welches diesem Punkte durch die Pfaffsche Gleichung:}}
\[
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\]
\gesperrt{\textit{zugeordnet wird, in möglichst allgemeiner Weise transformirt, so ergiebt sich Folgendes: Die Berührungstransformationsgruppe $G$ ist irreducibel und hat entweder $(n + 1)(2n + 1)$ oder $(n + 1)(2n + 1) + 1$ oder endlich $(n + 1)(2n + 3)$ Parameter und sie ist mit einer der drei irreducibeln Berührungstransformationsgruppen: \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} auf \mbox{\hyperlink{lie-tg-II-de-S-500}{S.~500}}, \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} auf \mbox{\hyperlink{lie-tg-II-de-S-504}{S.~504}}, \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} auf \mbox{\hyperlink{lie-tg-II-de-S-512}{S.~512}} durch eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ ähnlich.}}

Wir wollen jetzt die gefundenen Berührungstransformationsgruppen noch etwas näher untersuchen.

\par\Needspace{5\baselineskip}
\Folio{514}{Kapitel 25}{lie-II-later}{\PrintNumber{514}{514}}
\LiePar{lie-tg-II-de}{120}

Die drei Berührungstransformationsgruppen des Raumes $z, x_1 \cdots x_n$, welche wir gefunden haben, sind sämmtlich irreducibel, es bleibt daher bei keiner unter ihnen eine solche Schaar von $\infty^{n+1}$ Element-$M_n$ des Raumes $z, x_1 \cdots x_n$ invariant, deren Elemente $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$ keine Relation von der Form:
\[
\Omega(z,\; x_1 \cdots x_n,\; y_1 \cdots y_n) = 0
\]
befriedigen (vgl. \mbox{\hyperlink{lie-tg-II-de-S-376}{S.~376}}). Dagegen kann es sehr gut andere Schaaren von Element-$M_n$ geben, welche bei unsern Gruppen invariant bleiben, namentlich ist es wünschenswerth, unter den betreffenden Schaaren diejenigen zu kennen, welche möglichst wenige Parameter enthalten. Wir wollen die hiermit bezeichnete Aufgabe wenigstens für den Fall vollständig erledigen, dass die invariante Schaar von Element-$M_n$ aus lauter $n$-fach ausgedehnten Punktmannigfaltigkeiten von der Form:
\[
z = \Phi(x_1 \cdots x_n)
\]
besteht.

Gestattet eine Schaar von Punktmannigfaltigkeiten des Raumes $z, x_1 \cdots x_n$ die Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} auf \mbox{\hyperlink{lie-tg-II-de-S-500}{S.~500}}, so gestattet sie insbesondere auch alle in dieser Gruppe enthaltenen infinitesimalen Punkttransformationen des Raumes $z, x_1 \cdots x_n$, unter anderen also die nachstehenden:
\hypertarget{lie-tg-II-de-Kap-25-Eq-57}{}
\begin{gather}
\frac{\partial f}{\partial z}, \quad x_i \frac{\partial f}{\partial z}, \quad x_i x_\varkappa \frac{\partial f}{\partial z} \tag{57} \\
\range{i, \varkappa = 1 \cdots n}. \notag
\end{gather}
Ist demnach: $z = \Phi(x_1 \allowbreak{}\cdots x_n)$ eine Mannigfaltigkeit der Schaar, so müssen zugleich alle Mannigfaltigkeiten, welche aus: $z = \Phi$ durch Ausführung der eingliedrigen Gruppen \hyperlink{lie-tg-II-de-Kap-25-Eq-57}{(57)} entstehen, der Schaar angehören. Ausser: $z = \Phi$ muss also die Schaar auch noch alle Mannigfaltigkeiten von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-25-Eq-58}{}
\begin{equation}\tag{58}
z = \Phi(x_1 \cdots x_n) + a + \sum_{1}^{n}{}^{i} b_i x_i + \sum_{1}^{n}{}^{i} \sum_{1}^{i}{}^{\varkappa} c_{i\varkappa} x_i x_\varkappa
\end{equation}
enthalten, unter den $a,\allowbreak{} b_i,\allowbreak{} c_{i\varkappa}$ willkürliche Parameter verstanden.

Hiermit ist nachgewiesen, dass unsre Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} keine Schaar von Mannigfaltigkeiten von der Form:
\[
z = \Phi(x_1 \cdots x_n,\; a_1,\; a_2 \cdots)
\]
invariant lässt, in welcher die Zahl der Parameter: $a_1, a_2 \cdots$ kleiner ist als:
\Folio{515}{Kapitel 25}{lie-II-later}{\PrintNumber{515}{515}}\[
1 + n + \frac{n(n + 1)}{2} = \frac{(n + 1)(n + 2)}{2}.
\]
Vielleicht giebt es aber invariante Schaaren mit gerade $\frac{1}{2}(n + 1)(n + 2)$ Parametern, wir müssen zusehen.

Giebt es eine invariante Schaar mit $\frac{1}{2}(n + 1)(n + 2)$ Parametern, so muss dieselbe nothwendig die Form \hyperlink{lie-tg-II-de-Kap-25-Eq-58}{(58)} besitzen, wo die Function $\Phi$ von den Parametern $a,\allowbreak{} b_i,\allowbreak{} c_{i\varkappa}$ unabhängig ist. Nun enthält die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} ausser den infinitesimalen Punkttransformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-57}{(57)} noch die folgenden:
\hypertarget{lie-tg-II-de-Kap-25-Eq-59}{}
\begin{equation}\tag{59}
\frac{\partial f}{\partial x_\mu}, \quad x_\nu \frac{\partial f}{\partial x_\mu} \range{\mu, \nu = 1 \cdots n}.
\end{equation}
Soll aber die Schaar \hyperlink{lie-tg-II-de-Kap-25-Eq-58}{(58)} die infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-59}{(59)} gestatten, so ist nach Abschnitt I, S. 467 nothwendig und hinreichend, dass es in den $\frac{1}{2}(n + 1)(n + 2)$ Veränderlichen $a,\allowbreak{} b_i,\allowbreak{} c_{i\varkappa}$ gewisse infinitesimale Transformationen: $A_\mu f,\allowbreak{} A_{\nu\mu} f$ giebt, welche so beschaffen sind, dass die Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-58}{(58)} in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} a,\allowbreak{} b_i,\allowbreak{} c_{i\varkappa}$ die infinitesimalen Transformationen:
\[
\frac{\partial f}{\partial x_\mu} + A_\mu f, \quad x_\nu \frac{\partial f}{\partial x_\mu} + A_{\nu\mu} f
\]
gestattet. Berücksichtigt man, dass $\Phi$ von den $a,\allowbreak{} b_i,\allowbreak{} c_{i\varkappa}$ nicht abhängt, so erkennt man zunächst, dass die $A_\mu f$ und $A_{\nu\mu} f$ den $a,\allowbreak{} b_i,\allowbreak{} c_{i\varkappa}$ solche unendlich kleine Zuwachse ertheilen müssen, welche von den $a,\allowbreak{} b_i,\allowbreak{} c_{i\varkappa}$ linear abhängen, zugleich sieht man, dass die Function $\Phi$ Bedingungen von der Form:
\begin{align*}
\frac{\partial \Phi}{\partial x_\mu} &= \alpha + \sum_{1}^{n}{}^{i} \beta_i x_i + \sum_{1}^{n}{}^{i} \sum_{1}^{i}{}^{\varkappa} \gamma_{i\varkappa} x_i x_\varkappa \\
x_\nu \frac{\partial \Phi}{\partial x_\mu} &= \alpha' + \sum_{1}^{n}{}^{i} \beta'_i x_i + \sum_{1}^{n}{}^{i} \sum_{1}^{i}{}^{\varkappa} \gamma'_{i\varkappa} x_i x_\varkappa
\end{align*}
befriedigen muss, wo die $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \alpha',\allowbreak{} \beta',\allowbreak{} \gamma'$ Constanten bezeichnen. Demnach hat $\Phi$ selbst die Form:
\[
\Phi = \alpha'' + \sum_{1}^{n}{}^{i} \beta''_i x_i + \sum_{1}^{n}{}^{i} \sum_{1}^{i}{}^{\varkappa} \gamma''_{i\varkappa} x_i x_\varkappa
\]
und es ergiebt sich, dass jede etwa vorhandene invariante Schaar mit $\frac{1}{2}(n + 1)(n + 2)$ Parametern die Gestalt:
\hypertarget{lie-tg-II-de-Kap-25-Eq-60}{}
\begin{equation}\tag{60}
z = \mathfrak{a} + \sum_{1}^{n}{}^{i} \mathfrak{b}_i x_i + \sum_{i\varkappa}^{1 \cdots n} \mathfrak{c}_{i\varkappa} x_i x_\varkappa
\end{equation}
haben muss, wo wir $\mathfrak{c}_{i\varkappa} = \mathfrak{c}_{\varkappa i}$ annehmen können. Von der Schaar \hyperlink{lie-tg-II-de-Kap-25-Eq-60}{(60)}
\Folio{516}{Kapitel 25}{lie-II-later}{\PrintNumber{516}{516}}steht dann jedenfalls fest, dass sie bei den infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-57}{(57)} und \hyperlink{lie-tg-II-de-Kap-25-Eq-59}{(59)} invariant bleibt.

Die Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-60}{(60)} mit den Parametern $\mathfrak{a},\allowbreak{} \mathfrak{b}_i,\allowbreak{} \mathfrak{c}_{i\varkappa}$ stellt die allgemeinste Lösung des folgenden Systems von Differentialgleichungen dar:
\hypertarget{lie-tg-II-de-Kap-25-Eq-61}{}
\begin{equation}\tag{61}
\frac{\partial^3 z}{\partial x_i \partial x_\varkappa \partial x_j} = 0 \range{i, \varkappa, j = 1 \cdots n}.
\end{equation}
Hieraus folgt, dass das System \hyperlink{lie-tg-II-de-Kap-25-Eq-61}{(61)} die infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-57}{(57)} und \hyperlink{lie-tg-II-de-Kap-25-Eq-59}{(59)} gestattet. Wollen wir andrerseits wissen, ob die Schaar der Mannigfaltigkeiten \hyperlink{lie-tg-II-de-Kap-25-Eq-60}{(60)} auch noch die übrigen infinitesimalen Transformationen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-62}{}
\begin{equation}\tag{62}
y_i \frac{\partial f}{\partial x_\varkappa} + y_\varkappa \frac{\partial f}{\partial x_i} + y_i y_\varkappa \frac{\partial f}{\partial z} \range{i, \varkappa = 1 \cdots n}
\end{equation}
der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} gestattet, so brauchen wir nur zu untersuchen, ob das System der Differentialgleichungen \hyperlink{lie-tg-II-de-Kap-25-Eq-61}{(61)} diese infinitesimalen Transformationen gestattet. Zu diesem Zwecke betrachten wir $z$ als Function von $x_1 \cdots x_n$, so dass:
\[
y_1 = \frac{\partial z}{\partial x_1}, \cdots y_n = \frac{\partial z}{\partial x_n}
\]
wird, und wir erweitern die infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-62}{(62)} durch Hinzunahme der Differentialquotienten zweiter und dritter Ordnung von $z$ (vgl. \mbox{\hyperlink{lie-tg-II-de-Kap-22}{Kap.~22}}). Wir finden, dass die Differentialquotienten dritter Ordnung von $z$ bei den infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-62}{(62)} solche unendlich kleine Zuwachse erhalten, welche vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-25-Eq-61}{(61)} verschwinden. Mit andern Worten: das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-25-Eq-61}{(61)} gestattet die infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-25-Eq-62}{(62)}, da es nun nach dem Früheren alle übrigen infinitesimalen Transformationen der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} zulässt, so bleibt es überhaupt bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} invariant. Genau in derselben Weise lässt sich einsehen, dass das Gleichungensystem \hyperlink{lie-tg-II-de-Kap-25-Eq-61}{(61)} auch bei unsern andern beiden Berührungstransformationsgruppen \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} und \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} invariant bleibt.

Damit ist das folgende wichtige Theorem bewiesen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{82} \gesperrt{\textit{Die drei irreducibeln Berührungstransformationsgruppen: \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} auf \mbox{\hyperlink{lie-tg-II-de-S-500}{S.~500}}, \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} auf \mbox{\hyperlink{lie-tg-II-de-S-504}{S.~504}} und \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} auf \mbox{\hyperlink{lie-tg-II-de-S-512}{S.~512}} lassen keine Schaar:}}
\[
z = \Phi(x_1 \cdots x_n,\; a_1,\; a_2 \cdots)
\]
\gesperrt{\textit{von $n$-fach ausgedehnten Punktmannigfaltigkeiten des Raumes $z, x_1 \cdots x_n$ invariant, welche weniger als $\frac{1}{2}(n + 1)(n + 2)$ Parameter enthält, und nur eine Schaar mit gerade $\frac{1}{2}(n + 1)(n + 2)$ Parametern, nämlich die Schaar:}}
\Folio{517}{Kapitel 25}{lie-II-later}{\PrintNumber{517}{517}}
\begin{equation}\tag{60}
z = \mathfrak{a} + \sum_{1}^{n}{}^{i} \mathfrak{b}_i x_i + \sum_{i\varkappa}^{1 \cdots n} \mathfrak{c}_{i\varkappa} x_i x_\varkappa;
\end{equation}
\gesperrt{\textit{dieselbe besteht aus allen $n$-fach ausgedehnten Mannigfaltigkeiten zweiter Ordnung, welche ein unendlich fernes Element des Raumes $z, x_1 \cdots x_n$ gemein haben.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{121}

Führt man in eine irreducible Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$ vermöge einer Berührungstransformation dieses Raumes neue Veränderliche ein, so erhält man natürlich wieder eine Berührungstransformationsgruppe, welche irreducibel ist. Unter den unendlich vielen verschiedenen Formen, welche die irreducible Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} auf \mbox{\hyperlink{lie-tg-II-de-S-512}{S.~512}} in der angegebenen Weise erhalten kann, befindet sich nun eine von bemerkenswerther Einfachheit; in dem besonderen Falle $n = 1$ haben wir das bereits auf \mbox{\hyperlink{lie-tg-II-de-S-440}{S.~440}} f. gesehen, es gilt aber auch für beliebiges $n$.

Um die angekündigte Umformung der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} durchzuführen, denken wir uns diese Gruppe zunächst als eine Gruppe von homogenen Berührungstransformationen in den $2n + 2$ Veränderlichen $x'_1 \allowbreak{}\cdots x'_{n+1},\allowbreak{} p'_1 \allowbreak{}\cdots p'_{n+1}$ geschrieben. Wir setzen also:
\begin{gather*}
x_1 = x'_1, \cdots x_n = x'_n, \quad z = x'_{n+1} \\
y_1 = -\frac{p'_1}{p'_{n+1}}, \cdots y_n = -\frac{p'_n}{p'_{n+1}},
\end{gather*}
drücken die charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-25-Eq-55}{(55)} der infinitesimalen Transformationen unsrer Gruppe alle durch $x'_1 \allowbreak{}\cdots x'_{n+1},\allowbreak{} p'_1 \allowbreak{}\cdots p'_{n+1}$ aus und multipliciren jede der erhaltenen Functionen mit $p'_{n+1}$ (vgl. \mbox{\hyperlink{lie-tg-II-de-S-273}{S.~273}}, Satz 10). In die so erhaltene Gruppe von homogenen Berührungstransformationen führen wir neue Veränderliche $\mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_{n+1},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\cdots \mathfrak{p}_{n+1}$ ein vermöge der homogenen Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-25-Eq-63}{}
\begin{gather}
\left\{
\begin{gathered}
x'_i = 2\mathfrak{x}_i \sqrt{\frac{\mathfrak{p}_i}{\mathfrak{p}_{n+1}}}, \quad x'_{n+1} = \mathfrak{x}_{n+1} - \sum_{1}^{n}{}^{\nu} \mathfrak{x}_\nu \frac{\mathfrak{p}_\nu}{\mathfrak{p}_{n+1}} \\
p'_i = \sqrt{\mathfrak{p}_i \mathfrak{p}_{n+1}}, \quad p'_{n+1} = \mathfrak{p}_{n+1}
\end{gathered}
\right. \tag{63} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
dann erscheint unsre Gruppe in der nachstehenden merkwürdigen Gestalt:
\hypertarget{lie-tg-II-de-Kap-25-Eq-64}{}
\begin{equation}\tag{64}
\boxed{\begin{gathered}
\sqrt{\mathfrak{p}_i \mathfrak{p}_\varkappa}, \quad \mathfrak{x}_i \sqrt{\mathfrak{p}_i \mathfrak{p}_\varkappa}, \quad \mathfrak{x}_i \mathfrak{x}_\varkappa \sqrt{\mathfrak{p}_i \mathfrak{p}_\varkappa} \\
\range{i, \varkappa = 1 \cdots n + 1}
\end{gathered}},
\end{equation}
welche den Vorzug einer gewissen Symmetrie besitzt.

\Folio{518}{Kapitel 25}{lie-II-later}{\PrintNumber{518}{518}}
Oben sahen wir, dass die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} eine Schaar von $n$-fach ausgedehnten Punktmannigfaltigkeiten des Raumes $z, x_1 \cdots x_n$ invariant lässt, nämlich diese:
\[
z = a + \sum_{1}^{n}{}^{i} b_i x_i + \frac{1}{4} \sum_{i\varkappa}^{1 \cdots n} c_{i\varkappa} x_i x_\varkappa.
\]
Schreiben wir diese Schaar als eine Schaar von Element-$M_n$ des Raumes $z, x_1 \cdots x_n$ und benutzen wir dabei die oben definirten homogenen Elementcoordinaten: $x_1' \allowbreak{}\cdots x_{n+1}',\; p_1' \allowbreak{}\cdots p_{n+1}'$, so erhält sie die Form:
\hypertarget{lie-tg-II-de-Kap-25-Eq-65}{}
\begin{equation}\tag{65}
\begin{gathered}
\left\{
\begin{aligned}
x_{n+1}' &= a + \sum_{1}^{n}{}^{i} b_i x_i' + \frac{1}{4} \sum_{i\varkappa}^{1 \cdots n} c_{i\varkappa} x_i' x_\varkappa' \\
\frac{-p_\nu'}{p_{n+1}'} &= b_\nu + \frac{1}{2} \sum_{1}^{n}{}^{\varkappa} c_{\nu\varkappa} x_\varkappa'
\end{aligned}
\right. \\
\range{\nu = 1 \cdots n},
\end{gathered}
\end{equation}
wo die Relation: $c_{i\varkappa} = c_{\varkappa i}$ benutzt ist. Führen wir auf diese Gleichungen die homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-25-Eq-63}{(63)} aus, so ergeben sich die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-25-Eq-66}{}
\begin{equation}\tag{66}
\begin{gathered}
\left\{
\begin{aligned}
\mathfrak{x}_{n+1} - \sum_{1}^{n}{}^{i} \mathfrak{x}_i \frac{\mathfrak{p}_i}{\mathfrak{p}_{n+1}} &= a + 2 \sum_{1}^{n}{}^{i} b_i \mathfrak{x}_i \sqrt{\frac{\mathfrak{p}_i}{\mathfrak{p}_{n+1}}} + \\
&\quad + \sum_{i\varkappa}^{1 \cdots n} c_{i\varkappa} \mathfrak{x}_i \mathfrak{x}_\varkappa \sqrt{\frac{\mathfrak{p}_i}{\mathfrak{p}_{n+1}}} \cdot \sqrt{\frac{\mathfrak{p}_\varkappa}{\mathfrak{p}_{n+1}}} \\
-\sqrt{\frac{\mathfrak{p}_\nu}{\mathfrak{p}_{n+1}}} &= b_\nu + \sum_{1}^{n}{}^{\varkappa} c_{\nu\varkappa} \mathfrak{x}_\varkappa \sqrt{\frac{\mathfrak{p}_\varkappa}{\mathfrak{p}_{n+1}}}
\end{aligned}
\right. \\
\range{\nu = 1 \cdots n},
\end{gathered}
\end{equation}
welche natürlich eine Schaar von Element-$M_n$ des Raumes $\mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_{n+1}$ darstellen, die bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-64}{(64)} invariant bleibt. Da sich überdies aus den eben geschriebenen Gleichungen bei Fortschaffung der $\mathfrak{p}$ nur eine Relation zwischen den $\mathfrak{x}$ ergiebt, so muss diese Schaar von Element-$M_n$ wiederum aus $n$-fach ausgedehnten Punktmannigfaltigkeiten bestehen.

Es hat keine Schwierigkeit, die Gleichung dieser Schaar von Punktmannigfaltigkeiten anzugeben, man kann ihre Gleichung sogar auf eine recht elegante Form bringen.

Die erste der Gleichungen \hyperlink{lie-tg-II-de-Kap-25-Eq-66}{(66)} lässt sich nämlich durch die folgende ersetzen:
\[
\mathfrak{x}_{n+1} = a + \sum_{1}^{n}{}^{i} b_i \mathfrak{x}_i \sqrt{\frac{\mathfrak{p}_i}{\mathfrak{p}_{n+1}}},
\]
\Folio{519}{Kapitel 25}{lie-II-later}{\PrintNumber{519}{519}}verbindet man hiermit die übrigen $n$ Gleichungen und schafft man die $\mathfrak{p}$ fort, so kommt:
\[
\begin{vmatrix}
c_{11}\mathfrak{x}_1 + 1 & c_{12}\mathfrak{x}_2 & \cdot & c_{1n}\mathfrak{x}_n & b_1 \\
c_{21}\mathfrak{x}_1 & c_{22}\mathfrak{x}_2 + 1 & \cdot & c_{2n}\mathfrak{x}_n & b_2 \\
\cdot & \cdot & \cdot & \cdot & \cdot \\
c_{n1}\mathfrak{x}_1 & c_{n2}\mathfrak{x}_2 & \cdot & c_{nn}\mathfrak{x}_n + 1 & b_n \\
b_1\mathfrak{x}_1 & b_2\mathfrak{x}_2 & \cdot & b_n\mathfrak{x}_n & a - \mathfrak{x}_{n+1}
\end{vmatrix} = 0.
\]
Um hier die linke Seite symmetrischer zu gestalten, setzen wir:
\begin{gather*}
\frac{b_i}{\sqrt{a}} = \mathfrak{c}_{i,n+1}, \quad c_{i\varkappa} - \mathfrak{c}_{i,n+1}\mathfrak{c}_{\varkappa,n+1} = \mathfrak{c}_{i\varkappa} \\
-\frac{1}{a} = \mathfrak{c}_{n+1,n+1},
\end{gather*}
dann wird unsre Gleichung einfach:
\hypertarget{lie-tg-II-de-Kap-25-Eq-67}{}
\begin{equation}\tag{67}
\begin{vmatrix}
\mathfrak{c}_{11}\mathfrak{x}_1 + 1 & \mathfrak{c}_{12}\mathfrak{x}_2 & \cdot & \cdot & \mathfrak{c}_{1,n+1}\mathfrak{x}_{n+1} \\
\mathfrak{c}_{21}\mathfrak{x}_1 & \mathfrak{c}_{22}\mathfrak{x}_2 + 1 & \cdot & \cdot & \mathfrak{c}_{2,n+1}\mathfrak{x}_{n+1} \\
\cdot & \cdot & & \cdot & \cdot \\
\cdot & \cdot & \cdot & \cdot & \cdot \\
\mathfrak{c}_{n+1,1}\mathfrak{x}_1 & \mathfrak{c}_{n+2,2}\mathfrak{x}_2 & \cdot & \cdot & \mathfrak{c}_{n+1,n+1}\mathfrak{x}_{n+1} + 1
\end{vmatrix} = 0,
\Sic{2-K145}\end{equation}
wobei $\mathfrak{c}_{i\varkappa} = \mathfrak{c}_{\varkappa i}$ ist.

Die Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-67}{(67)} stellt eine Schaar von $n$-fach ausgedehnten Punktmannigfaltigkeiten des Raumes $\mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_{n+1}$ dar, welche $\frac{1}{2}(n + 1)(n + 2)$ Parameter enthält und bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-64}{(64)} von homogenen Berührungstransformationen dieses Raumes invariant bleibt.

Bei der Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} liessen wir es dahin gestellt, ob sie Schaaren von Element-$M_n$ des Raumes $z, x_1 \cdots x_n$ invariant lässt, welche nicht aus $n$-fach ausgedehnten Punktmannigfaltigkeiten des Raumes $z, x_1 \cdots x_n$ bestehen. Bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-64}{(64)} nun können wir die entsprechende Frage ohne Schwierigkeit beantworten. Es gilt nämlich das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{83} \gesperrt{\textit{Jede bei der Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-64}{(64)} invariante Schaar von Element-$M_n$ des Raumes $\mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_{n+1}$ besteht aus $n$-fach ausgedehnten Punktmannigfaltigkeiten dieses Raumes.}}

\gesperrt{Beweis}. Nach \mbox{\hyperlink{lie-tg-II-de-S-84}{S.~84}}, Satz 3 und \mbox{\hyperlink{lie-tg-II-de-S-108}{S.~108}} ff. lässt sich jede Element-$M_n$ des Raumes $\mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_{n+1}$ durch eine Anzahl von Gleichungen zwischen den $\mathfrak{x}$ allein definiren. Es sei daher:
\Folio{520}{Kapitel 25}{lie-II-later}{\PrintNumber{520}{520}}\[
\mathfrak{x}_\mu - \psi_\mu(\mathfrak{x}_{m+1} \cdots \mathfrak{x}_{n+1}) = 0 \range{\mu = 1 \cdots m}
\]
irgend eine Element-$M_n$, welche einer bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-64}{(64)} invarianten Schaar von Element-$M_n$ angehört. Dann gehören auch alle Element-$M_n$ von der Form:
\[
\mathfrak{x}_\mu - \psi_\mu(\mathfrak{x}_{m+1} \cdots \mathfrak{x}_{n+1}) = a_\mu \range{\mu = 1 \cdots m}
\]
dieser Schaar an, denn die Schaar gestattet ja alle endlichen Transformationen der $m$ eingliedrigen Gruppen:
\[
(\mathfrak{p}_\mu, f)_{\mathfrak{x}\mathfrak{p}} = \frac{\partial f}{\partial \mathfrak{x}_\mu} \range{\mu = 1 \cdots m}.
\]
Daraus folgt, dass jede bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-64}{(64)} invariante Schaar von Element-$M_n$, wenigstens soviele Parameter enthält, als Gleichungen zwischen den $\mathfrak{x}$ allein zu ihrer Darstellung nöthig sind und dass diese Gleichungen nach ebensovielen unter den vorkommenden Parametern auflösbar sind.

Es sei demnach:
\hypertarget{lie-tg-II-de-Kap-25-Eq-68}{}
\begin{equation}\tag{68}
\begin{gathered}
\varphi_\mu(\mathfrak{x}_1 \cdots \mathfrak{x}_{n+1},\; a_{m+1},\; a_{m+2} \cdots) = a_\mu \\
\range{\mu = 1 \cdots m}
\end{gathered}
\end{equation}
eine invariante Schaar von Element-$M_n$ und zwar seien die Gleichungen \hyperlink{lie-tg-II-de-Kap-25-Eq-68}{(68)} auflösbar nach $\mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_m$; die Zahl $m$ ist dabei nothwendig kleiner als $n + 1$, denn der Inbegriff aller Punkte des Raumes $\mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_{n+1}$ bleibt bei der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-64}{(64)} offenbar nicht invariant.

Betrachten wir nun andrerseits die Schaar der $\infty^{n+1-m}$ ebenen $m$-fach ausgedehnten Punktmannigfaltigkeiten:
\hypertarget{lie-tg-II-de-Kap-25-Eq-69}{}
\begin{equation}\tag{69}
\mathfrak{x}_{m+1} = b_{m+1}, \cdots \mathfrak{x}_{n+1} = b_{n+1}.
\end{equation}
In der Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-64}{(64)} giebt es eine Untergruppe, welche jede einzelne dieser $\infty^{n+1-m}$ Mannigfaltigkeiten stehen lässt, nämlich die Untergruppe:
\hypertarget{lie-tg-II-de-Kap-25-Eq-70}{}
\begin{equation}\tag{70}
\begin{gathered}
\sqrt{\mathfrak{p}_i \mathfrak{p}_\varkappa}, \quad \mathfrak{x}_i \sqrt{\mathfrak{p}_i \mathfrak{p}_\varkappa}, \quad \mathfrak{x}_i \mathfrak{x}_\varkappa \sqrt{\mathfrak{p}_i \mathfrak{p}_\varkappa} \\
\range{i, \varkappa = 1 \cdots m},
\end{gathered}
\end{equation}
welche für jede dieser Mannigfaltigkeiten ganz dieselbe Bedeutung hat wie die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-64}{(64)} für den Raum $\mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_{n+1}$.

Natürlich bleibt bei der Untergruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-70}{(70)} auch die Schaar der Element-$M_n$ \hyperlink{lie-tg-II-de-Kap-25-Eq-68}{(68)} invariant. Aber jede Element-$M_n$ der Schaar \hyperlink{lie-tg-II-de-Kap-25-Eq-68}{(68)} schneidet jede ebene Punktmannigfaltigkeit von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-69}{(69)} im Allgemeinen nur in einem isolirten Punkte und umgekehrt geht jeder Punkt einer ebenen Mannigfaltigkeit\Sic{2-K146} von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-69}{(69)} stets mindestens durch eine Element-$M_n$ der Schaar \hyperlink{lie-tg-II-de-Kap-25-Eq-68}{(68)}. Folglich muss die Untergruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-70}{(70)} die Punkte einer jeden ebenen Mannigfaltigkeit von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-69}{(69)} unter einander vertauschen, das aber tritt nur dann ein,
\Folio{521}{Kapitel 25}{lie-II-later}{\PrintNumber{521}{521}}wenn $m = 1$ ist, denn für $m > 1$ ist \hyperlink{lie-tg-II-de-Kap-25-Eq-70}{(70)} eine irreducible Berührungstransformationsgruppe einer $m$-fach ausgedehnten ebenen Mannigfaltigkeit von der Form \hyperlink{lie-tg-II-de-Kap-25-Eq-69}{(69)} und lässt den Inbegriff aller Punkte dieser Mannigfaltigkeit nicht invariant.

Damit ist unser Theorem bewiesen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{122}

Für den besonderen Fall $n = 1$ haben wir die invarianten Untergruppen der drei Gruppen \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)}, \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} und \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} bereits bestimmt (s. \mbox{\hyperlink{lie-tg-II-de-S-434}{S.~434}} ff.). Bei beliebigem $n$ führt eine ganz ähnliche Rechnung zum Ziel, wir wollen uns daher begnügen, die Ergebnisse dieser Rechnung zusammenzustellen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{84} \gesperrt{\textit{Von den drei irreducibeln Berührungstransformationsgruppen: \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} auf \mbox{\hyperlink{lie-tg-II-de-S-500}{S.~500}}, \hyperlink{lie-tg-II-de-Kap-25-Eq-44}{(44)} auf \mbox{\hyperlink{lie-tg-II-de-S-504}{S.~504}}, \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} auf \mbox{\hyperlink{lie-tg-II-de-S-512}{S.~512}} des Raumes $z, x_1 \cdots x_n$ enthält die erste zwei invariante Untergruppen, nämlich:}}
\[
p_i, \quad q_i + x_i r, \quad r \range{i = 1 \cdots n} \quad \text{\gesperrt{\textit{und}}} \quad r,
\]
\gesperrt{\textit{die zweite enthält deren vier, nämlich erstens die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-30}{(30)} und ausserdem noch die folgenden drei:}}
\begin{gather*}
p_i, \quad q_i + x_i r, \quad r, \quad \sum_{1}^{n}{}^{\nu} (x_\nu p_\nu + y_\nu q_\nu) + 2zr \range{i = 1 \cdots n} \\
p_i, \quad q_i + x_i r, \quad r \range{i = 1 \cdots n} \\
r,
\end{gather*}
\gesperrt{\textit{die dritte endlich enthält gar keine invariante Untergruppe und ist daher einfach.}}

Auch die Entwickelungen des \mbox{\hyperlink{lie-tg-II-de-Par-109}{§~109}}, \mbox{\hyperlink{lie-tg-II-de-S-445}{S.~445}} ff. lassen sich ohne Schwierigkeit auf den Fall eines beliebigen $n$ übertragen. Wir wollen uns jedoch darüber möglichst kurz fassen.

Betrachten wir die irreducible Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} auf \mbox{\hyperlink{lie-tg-II-de-S-512}{S.~512}} als eine Gruppe von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\; y_1 \allowbreak{}\cdots y_n,\; z$ und führen wir vermöge der Punkttransformation:
\hypertarget{lie-tg-II-de-Kap-25-Eq-71}{}
\begin{equation}\tag{71}
\begin{gathered}
x_i' = x_i, \quad y_i' = \frac{1}{2} y_i, \quad z' = z - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
in diese Gruppe die neuen Veränderlichen $x', y', z'$ ein, so erhalten wir die folgende Gruppe von Punkttransformationen des Raumes: $x_1' \allowbreak{}\cdots x_n',\; y_1' \allowbreak{}\cdots y_n',\; z'$:
\Folio{522}{Kapitel 25}{lie-II-later}{\PrintNumber{522}{522}}
\hypertarget{lie-tg-II-de-Kap-25-Eq-72}{}
\begin{equation}\tag{72}
\boxed{
\begin{gathered}
p_i' - y_i' r', \quad q_i' + x_i' r', \quad r', \quad \sum_{1}^{n}{}^{\nu} (x_\nu' p_\nu' + y_\nu' q_\nu') + 2 z' r' \\
x_i' q_\varkappa' + x_\varkappa' q_i', \quad x_i' p_\varkappa' - y_\varkappa' q_i', \quad y_i' p_\varkappa' + y_\varkappa' p_i' \\
z' p_i' - y_i' \left( \sum_{1}^{n}{}^{\nu} (x_\nu' p_\nu' + y_\nu' q_\nu') + z' r' \right) \\
z' q_i' + x_i' \left( \sum_{1}^{n}{}^{\nu} (x_\nu' p_\nu' + y_\nu' q_\nu') + z' r' \right) \\
z' \left( \sum_{1}^{n}{}^{\nu} (x_\nu' p_\nu' + y_\nu' q_\nu') + z' r' \right) \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
}.
\end{equation}
Zugleich erhält die Pfaffsche Gleichung:
\[
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\]
in den neuen Veränderlichen die Gestalt:
\hypertarget{lie-tg-II-de-Kap-25-Eq-73}{}
\begin{equation}\tag{73}
dz' + \sum_{1}^{n}{}^{\nu} (x_\nu' dy_\nu' - y_\nu' dx_\nu') = 0.
\end{equation}

Die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-72}{(72)}, welche aus lauter \textit{projectiven} Transformationen besteht, lässt natürlich die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-73}{(73)} invariant, sonst aber keine Pfaffsche Gleichung, sie ist zugleich die grösste continuirliche projective Gruppe des Raumes $x', y', z'$, welche die Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-73}{(73)} invariant lässt. Das letztere folgt daraus, dass die irreducible Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-56}{(56)} in keiner grösseren endlichen continuirlichen Berührungstransformationsgruppe enthalten ist, eine solche grössere Gruppe hätten wir nämlich, wenn sie existirte, nothwendig bei den früheren Entwickelungen mit finden müssen.

Ueberträgt man die im Raume von drei Dimensionen gebräuchliche Benennungsweise auf den Raum von $2n + 1$ Dimensionen, so kann man sagen, dass die Pfaffsche Gleichung \hyperlink{lie-tg-II-de-Kap-25-Eq-73}{(73)} einen \textit{linearen Complex} des Raumes $x_1' \allowbreak{}\cdots x_n',\; y_1' \allowbreak{}\cdots y_n',\; z'$ darstellt. Die Gruppe \hyperlink{lie-tg-II-de-Kap-25-Eq-72}{(72)} würde dann als die projective Gruppe des linearen Complexes \hyperlink{lie-tg-II-de-Kap-25-Eq-73}{(73)} zu bezeichnen sein.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{523}{Kapitel 26}{lie-II-later}{\PrintNumber{523}{523}}
\LieKapitel{lie-tg-II-de}{26}{Allgemeines über die Bestimmung von endlichen continuirlichen Berührungstransformationsgruppen des Raumes $z, x_1 \cdots x_n$.}{Kapitel 26. Allgemeines über die Bestimmung von endlichen continuirlichen Berührungstransformationsgruppen des Raumes z, x 1 ... x n.}

Bisher --- in \mbox{\hyperlink{lie-tg-II-de-Kap-23}{Kapitel~23}} und ebenso in dem vorstehenden Kapitel --- haben wir bei der Bestimmung von Berührungstransformationsgruppen des Raumes $z, x_1 \cdots x_n$ meistens mit den Reihenentwickelungen der infinitesimalen Transformationen dieser Gruppen gerechnet, dagegen die Reihenentwickelungen der zugehörigen charakteristischen Functionen mehr blos nebenbei benutzt. Dieses Verfahren ist nicht ganz befriedigend. Erstens reichen ja die Glieder niedrigster Ordnung in der Reihenentwickelung einer infinitesimalen Berührungstransformation keineswegs hin, diese Transformation als eine Berührungstransformation zu kennzeichnen, es muss daher jedes Mal noch besonders Rücksicht darauf genommen werden, dass man es mit infinitesimalen Berührungstransformationen zu thun hat. Zweitens aber ist die charakteristische Function entschieden die naturgemässeste analytische Darstellung einer infinitesimalen Berührungstransformation und es erscheint daher wünschenswerth bei solchen Rechnungen, wie den in Kap.~\hyperlink{lie-tg-II-de-Kap-23}{23} und \hyperlink{lie-tg-II-de-Kap-25}{25} ausgeführten, möglichst nur mit den charakteristischen Functionen zu arbeiten.

Dieses wünschenswerthe Ziel wird erreichbar sein, sobald es möglich ist, mit den Reihenentwickelungen von charakteristischen Functionen ebenso zu rechnen, wie es nach Abschnitt I, Theorem 30, S. 193 möglich ist, mit den Reihenentwickelungen von infinitesimalen Transformationen zu rechnen, wenn man also aus den Anfangsgliedern in den Reihenentwickelungen zweier charakteristischer Functionen $U$ und $V$ die Anfangsglieder in der Reihenentwickelung der charakteristischen Function $\{UV\}$ finden kann.

Wir werden jetzt zunächst zeigen, dass man wirklich in dieser Art mit den Reihenentwickelungen von charakteristischen Functionen rechnen kann, vorausgesetzt, dass man die Glieder der betreffenden Reihenentwickelungen in geeigneter Weise anordnet. Sodann werden wir unter Benutzung der Rechnung mit charakteristischen Functionen erstens über die Bestimmung von Berührungstransformationsgruppen des Raumes $z, x_1 \cdots x_n$ einige allgemeine Bemerkungen machen und zweitens einen wichtigen Satz ableiten, welcher die Bestimmung einer grossen Anzahl von solchen Gruppen ausserordentlich erleichtert.

Zu erwähnen ist schliesslich noch, dass wir die im vorigen Kapitel angewandten Bezeichnungen auch im gegenwärtigen beibehalten, wir
\Folio{524}{Kapitel 26}{lie-II-later}{\PrintNumber{524}{524}}wählen demnach als Coordinaten der Elemente des Raumes $z, x_1 \cdots x_n$ die Grössen: $z,\allowbreak{} x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$ und verstehen demzufolge unter einer Berührungstransformation des Raumes $z, x_1 \cdots x_n$ eine solche Transformation in den Veränderlichen: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$, welche die Pfaffsche Gleichung:
\hypertarget{lie-tg-II-de-Kap-26-Eq-1}{}
\begin{equation}\tag{1}
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\end{equation}
invariant lässt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{123}

Es seien $U(x, y, z)$ und $V(x, y, z)$ zwei charakteristische Functionen in den Veränderlichen $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ und zwar $U$ und $V$ beide gewöhnliche Potenzreihen der $x, y, z$; auf diesen Fall können wir uns ja nach \mbox{\hyperlink{lie-tg-II-de-S-462}{S.~462}} beschränken. Was lässt sich aus den Anfangsgliedern der Reihenentwickelungen von $U$ und $V$ über die Anfangsglieder in der Reihenentwickelung der charakteristischen Function
\begin{gather*}
\{UV\} = \sum_{1}^{n}{}^{\nu} \left[ \frac{\partial U}{\partial y_\nu} \left( \frac{\partial V}{\partial x_\nu} + y_\nu \frac{\partial V}{\partial z} \right) - \frac{\partial V}{\partial y_\nu} \left( \frac{\partial U}{\partial x_\nu} + y_\nu \frac{\partial U}{\partial z} \right) \right] - \\
- U \frac{\partial V}{\partial z} + V \frac{\partial U}{\partial z}
\end{gather*}
schliessen?

Ordnen wir die Reihenentwickelungen von $U$ und $V$ in der gebräuchlichen Weise nach Potenzen von $x, y, z$, indem wir mit den Gliedern von niedrigster Ordnung in den $x, y, z$ beginnen und die Glieder von höherer Ordnung in den $x, y, z$ ihrer Ordnung nach folgen lassen, so sind die Anfangsglieder, also die Glieder niedrigster Ordnung von $\{UV\}$ zwar im Allgemeinen durch die Anfangsglieder von $U$ und $V$ bestimmt, es treten aber doch, wie wir auf \mbox{\hyperlink{lie-tg-II-de-S-463}{S.~463}} f. gesehen haben, verschiedene Ausnahmefälle ein. Wir müssen daher versuchen, ob wir nicht bei einer andern Anordnung der Glieder in den Reihenentwickelungen von $U$ und $V$ zu einem besseren Ergebniss gelangen. Zu diesem Zwecke stellen wir die folgenden Ueberlegungen an:

Bei der gebräuchlichen Anordnung einer Potenzreihe in den $x, y, z$ erscheint die Reihe in der Form:
\[
\sum_{0}^{\infty}{}^{\varkappa} \alpha_\varkappa(x_1 \cdots x_n, y_1 \cdots y_n, z),
\]
wo $\alpha_\varkappa$ eine ganze homogene Function $\varkappa$-ter Ordnung bezeichnet, es werden also jedesmal diejenigen Glieder der Reihe zusammengefasst, welche bei Ausführung der Operation:
\Folio{525}{Kapitel 26}{lie-II-later}{\PrintNumber{525}{525}}
\hypertarget{lie-tg-II-de-Kap-26-Eq-2}{}
\begin{equation}\tag{2}
\sum_{1}^{n}{}^{i} \left( x_i \frac{\partial f}{\partial x_i} + y_i \frac{\partial f}{\partial y_i} \right) + z \frac{\partial f}{\partial z}
\end{equation}
mit demselben ganzzahligen Faktor reproducirt werden. Nun aber kann man von vornherein erkennen, dass eine derartige Anordnung der Potenzreihen bei den Reihenentwickelungen von charakteristischen Functionen unangebracht ist. Jede charakteristische Function in den $x, y, z$ definirt ja eine infinitesimale Berührungstransformation des Raumes $z, x_1 \cdots x_n$, das Operationssymbol \hyperlink{lie-tg-II-de-Kap-26-Eq-2}{(2)} aber stellt, wie die Tabelle auf \mbox{\hyperlink{lie-tg-II-de-S-465}{S.~465}} zeigt, keine infinitesimale Berührungstransformation dar und besitzt daher, wenn es sich um Berührungstransformationen handelt, nichts ausgezeichnetes. Hingegen stellt das Operationssymbol:
\hypertarget{lie-tg-II-de-Kap-26-Eq-3}{}
\begin{equation}\tag{3}
\sum_{1}^{n}{}^{i} \left( x_i \frac{\partial f}{\partial x_i} + y_i \frac{\partial f}{\partial y_i} \right) + 2z \frac{\partial f}{\partial z} = Bf
\end{equation}
eine infinitesimale Berührungstransformation des Raumes $z, x_1 \cdots x_n$ dar und zwar eine mit der charakteristischen Function:
\hypertarget{lie-tg-II-de-Kap-26-Eq-4}{}
\begin{equation}\tag{4}
- 2z + \sum_{1}^{n}{}^{i} x_i y_i,
\end{equation}
es liegt daher nahe zu versuchen, ob man nicht einen besseren Erfolg hat, wenn man die Reihenentwickelungen der charakteristischen Functionen derart anordnet, dass man jedes Mal diejenigen Glieder zusammenfasst, welche bei der Operation $Bf$ mit demselben ganzzahligen Faktor reproducirt werden. Es wird sich zeigen, dass das wirklich der Fall ist.

Wir wollen in einer gewöhnlichen Potenzreihe der $x, y, z$ ein Glied:
\[
x_1^{\lambda_1} \cdots x_n^{\lambda_n} \cdot y_1^{\mu_1} \cdots y_n^{\mu_n} \cdot z^\nu
\]
dann als \textit{ein Glied von $\varkappa$-ter Stufe in den $x, y, z$} bezeichnen, wenn es bei der Operation $Bf$ mit der ganzen Zahl $\varkappa$ als Faktor reproducirt wird, wenn also die ganzen Zahlen $\lambda_1 \allowbreak{}\cdots \lambda_n,\allowbreak{} \mu_1 \allowbreak{}\cdots \mu_n,\allowbreak{} \nu$ der Bedingung:
\[
\lambda_1 + \cdots + \lambda_n + \mu_1 + \cdots + \mu_n + 2\nu = \varkappa
\]
genügen. Eine ganze Function von den $x, y, z$, welche nur Glieder $\varkappa$-ter Stufe enthält, nennen wir eine \textit{ganze Function von $\varkappa$-ter Stufe in den $x, y, z$}. Auf Grund dieser Definition können wir jede gewöhnliche Potenzreihe in den $x, y, z$ in der Form darstellen:
\[
\sum_{0}^{\infty}{}^{\varkappa} g_\varkappa(x_1 \cdots x_n, y_1 \cdots y_n, z),
\]
wo $g_\varkappa$ eine ganze Function von $\varkappa$-ter Stufe in den $x, y, z$ bezeichnet.

\Folio{526}{Kapitel 26}{lie-II-later}{\PrintNumber{526}{526}}
Ferner wollen wir sagen\EDNote{fn108}{526}{*)}{Der \textit{Begriff}: „charakteristische Function von $m$-ter Stufe in den $x, y, z$“, rührt von Lie her. Die \textit{Benennung} „Stufe“ ist von Engel vorgeschlagen.}: „\textit{die charakteristische Function $U(x, y, z)$ ist von der $m$-ten Stufe in den $x, y, z$}“, sobald ihre Reihenentwickelung kein Glied von nullter, erster, $\cdots (m - 1)$-ter Stufe in den $x, y, z$ enthält, während nicht alle Glieder $m$-ter Stufe verschwinden. Eine charakteristische Function von der $m$-ten Stufe in den $x, y, z$ werden wir dann folgendermassen schreiben können:
\[
g_m(x, y, z) + \cdots,
\]
wo $g_m$ eine nicht verschwindende ganze Function $m$-ter Stufe bezeichnet, während die weggelassenen Glieder alle von der $(m + 1)$-ten oder von höherer Stufe in den $x, y, z$ sind.

Die allgemeine Form einer charakteristischen Function von der nullten Stufe in den $x, y, z$ ist daher:
\[
\mathfrak{A} + \cdots,
\]
die Form einer Function von erster Stufe ist:
\[
\sum_{1}^{n}{}^{i} (\mathfrak{A}_i x_i + \mathfrak{B}_i y_i) + \cdots,
\]
jede charakteristische Function von zweiter Stufe in den $x, y, z$ hat die Gestalt:
\[
\sum_{i\varkappa}^{1 \cdots n} (\mathfrak{A}_{i\varkappa} x_i x_\varkappa + \mathfrak{B}_{i\varkappa} x_i y_\varkappa + \mathfrak{C}_{i\varkappa} y_i y_\varkappa) + \mathfrak{D} z + \cdots,
\]
hier bezeichnen die $\mathfrak{A},\allowbreak{} \mathfrak{B},\allowbreak{} \mathfrak{C},\allowbreak{} \mathfrak{D}$ Constanten und die weggelassenen Glieder sind immer von höherer Stufe in den $x, y, z$ als die geschriebenen.

Man kann sich die Anordnung der Reihenentwickelung einer charakteristischen Function $U(x, y, z)$ nach der Stufenzahl ihrer Glieder auch so vorstellen, dass man sich $U(x, y, z)$ in der üblichen Weise als eine Potenzreihe von $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$ und $\sqrt{z}$ geschrieben denkt, wobei natürlich nur gerade Potenzen von $\sqrt{z}$ auftreten.

Wir wenden uns jetzt wieder zur Betrachtung der beiden charakteristischen Functionen: $U(x, y, z)$ und $V(x, y, z)$, wollen aber jetzt voraussetzen, dass $U$ in den $x, y, z$ von der $\varkappa$-ten Stufe ist, $V$ von der $m$-ten Stufe. Es soll also sein:
\[
U = \alpha_\varkappa(x, y, z) + \cdots, \quad V = \beta_m(x, y, z) + \cdots,
\]
wo $\alpha_\varkappa$ und $\beta_m$ ganze Functionen von bezüglich $\varkappa$-ter und $m$-ter Stufe
\Folio{527}{Kapitel 26}{lie-II-later}{\PrintNumber{527}{527}}in den $x, y, z$ sind und wo die weggelassenen Glieder jedes Mal von höherer Stufe sind, als die geschriebenen.

Bedenken wir, dass jede Differentiation nach einer der Veränderlichen $x_1 \allowbreak{}\cdots y_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n$\Sic{2-K147}
die Stufenzahl einer charakteristischen Function um eins erniedrigt, dass dagegen jede Differentiation nach $z$ die Stufenzahl um zwei erniedrigt, beachten wir ausserdem, dass das Produkt zweier charakteristischer Functionen von $l$-ter und $p$-ter Stufe eine solche von der Stufe $l + p$ liefert, so erkennen wir sofort, dass die charakteristische Function $\{UV\}$ die Form hat:
\[
\{UV\} = \{\alpha_\varkappa \beta_m\} + \cdots,
\]
wo:
\begin{gather*}
\{\alpha_\varkappa \beta_m\} = \sum_{1}^{n}{}^{\nu} \left[ \frac{\partial \alpha_\varkappa}{\partial y_\nu} \left( \frac{\partial \beta_m}{\partial x_\nu} + y_\nu \frac{\partial \beta_m}{\partial z} \right) - \frac{\partial \beta_m}{\partial y_\nu} \left( \frac{\partial \alpha_\varkappa}{\partial x_\nu} + y_\nu \frac{\partial \alpha_\varkappa}{\partial z} \right) \right] - \\
- \alpha_\varkappa \frac{\partial \beta_m}{\partial z} + \beta_m \frac{\partial \alpha_\varkappa}{\partial z}
\end{gather*}
eine ganze Function von der $(\varkappa + m - 2)$-ten Stufe ist, und wo die weggelassenen Glieder in den $x, y, z$ von $(\varkappa + m - 1)$-ter und höherer Stufe sind.

Damit haben wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{85} \gesperrt{\textit{Sind $U(x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z)$ und $V(x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z)$ die charakteristischen Functionen zweier infinitesimaler Berührungstransformationen des Raumes $z, x_1 \cdots x_n$ und beginnen die Reihenentwickelungen von $U$ und $V$ nach Potenzen der $x, y, z$ mit Gliedern von bezüglich $\varkappa$-ter und $m$-ter Stufe in den $x, y, z$, so enthält die Reihenentwickelung der charakteristischen Function $\{UV\}$ nur Glieder von $(\varkappa + m - 2)$-ter und höherer Stufe in den $x, y, z$. Die in $\{UV\}$ auftretenden Glieder $(\varkappa + m - 2)$-ter Stufe sind durch die Glieder $\varkappa$-ter Stufe von $U$ und durch die Glieder $m$-ter Stufe von $V$ vollständig bestimmt. Ist insbesondere die Summe $\varkappa + m - 2$ negativ, so beginnt die Reihenentwickelung von $\{UV\}$ mit Gliedern nullter oder höherer Stufe.}}

Wir müssen jetzt noch untersuchen, wie sich die Stufenzahl einer charakteristischen Function verhält, wenn man an Stelle der $x, y, z$ durch eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ neue Veränderliche einführt.

Es sei $Af$ eine infinitesimale Berührungstransformation des Raumes $z, x_1 \cdots x_n$ und $U(x, y, z)$ sei die zugehörige charakteristische Function. Führen wir auf $Af$ eine endliche Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-26-Eq-5}{}
\begin{equation}\tag{5}
\begin{gathered}
\mathfrak{x}_i = \Xi_i(x, y, z), \quad \mathfrak{y}_i = \mathsf{H}_i(x, y, z), \quad \mathfrak{z} = \mathsf{Z}(x, y, z) \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
\Folio{528}{Kapitel 26}{lie-II-later}{\PrintNumber{528}{528}}des Raumes $z, x_1 \cdots x_n$ aus, so erhalten wir eine infinitesimale Berührungstransformation $\mathfrak{A}f$ des Raumes $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_n$, deren charakteristische Function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ zu $U(x, y, z)$ in der Beziehung steht:
\hypertarget{lie-tg-II-de-Kap-26-Eq-6}{}
\begin{equation}\tag{6}
\mathfrak{U}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) = \varrho(x, y, z) \cdot U(x, y, z),
\end{equation}
wo die Function $\varrho(x, y, z)$ aus der Identität:
\hypertarget{lie-tg-II-de-Kap-26-Eq-7}{}
\begin{equation}\tag{7}
d\mathsf{Z} - \sum_{1}^{n}{}^{i} \mathsf{H}_i d\Xi_i = \varrho \left( dz - \sum_{1}^{n}{}^{i} y_i dx_i \right)
\end{equation}
zu entnehmen ist (s. \mbox{\hyperlink{lie-tg-II-de-Thm-45}{Theorem~45}}, \mbox{\hyperlink{lie-tg-II-de-S-276}{S.~276}}).

Um den Zusammenhang zwischen den beiden charakteristischen Functionen $U(x, y, z)$ und $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ bequemer ausdrücken zu können, wollen wir in Zukunft sagen\EDNote{fn109}{528}{*)}{Nach einem Vorschlage von Engel.}, \textit{dass die charakteristische Function $U(x, y, z)$ bei Ausführung der Berührungstransformation} \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} \textit{in die charakteristische Function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ übergeht} oder \textit{dass die Berührungstransformation} \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} \textit{die erste charakteristische Function in die zweite überführt}. Auf diese Weise haben wir den Vortheil, dass wir von den infinitesimalen Berührungstransformationen, welche zu unsern beiden charakteristischen Functionen gehören, gar nicht mehr zu sprechen brauchen. Missverständnisse sind auch nicht zu befürchten, wenn man nur sich immer vergegenwärtigt, dass man die neue charakteristische Function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ findet, sobald man in den Ausdruck: $\varrho(x,\allowbreak{} y,\allowbreak{} z) \mathbin{.} U(x,\allowbreak{} y,\allowbreak{} z)$ vermöge der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} die neuen Veränderlichen $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ einführt.

Die charakteristische Function $U(x, y, z)$ verhalte sich nun insbesondere in der Umgebung des Werthsystems: $x_i = y_i = z = 0$ regulär und sei von der $\varkappa$-ten Stufe in den $x, y, z$, sie habe also die Form:
\[
U(x, y, z) = \alpha_\varkappa(x, y, z) + \cdots,
\]
wo $\alpha_\varkappa$ eine nicht identisch verschwindende ganze Function von $\varkappa$-ter Stufe in den $x, y, z$ bezeichnet, während die weggelassenen Glieder von höherer als der $\varkappa$-ten Stufe sind. In der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} andrerseits mögen die $\Xi_i,\allowbreak{} \mathsf{H}_i,\allowbreak{} \mathsf{Z}$ gewöhnliche Potenzreihen der $x, y, z$ sein und für $x_\nu = y_\nu = z = 0$ verschwinden und es mögen sich auch umgekehrt die $x, y, z$ als gewöhnliche, für $\mathfrak{x}_\nu = \mathfrak{y}_\nu = \mathfrak{z} = 0$ verschwindende Potenzreihen der $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ darstellen lassen.

Unter diesen Voraussetzungen führt die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} die charakteristische Function $U(x, y, z)$ in eine charakteristische Function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ über, welche sich in der Umgebung von $\mathfrak{x}_i = \mathfrak{y}_i = \mathfrak{z} = 0$
\Folio{529}{Kapitel 26}{lie-II-later}{\PrintNumber{529}{529}}regulär verhält (vgl. \mbox{\hyperlink{lie-tg-II-de-S-462}{S.~462}}) und welche durch die Gleichung \hyperlink{lie-tg-II-de-Kap-26-Eq-6}{(6)} definirt ist. Wir werden untersuchen, von welcher Stufe $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ ist, und werden zeigen, wie man die Glieder niedrigster Stufe von $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ aus den Gliedern niedrigster Stufe von $U(x, y, z)$ finden kann.

Die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} hat bei den gemachten Annahmen jedenfalls die folgende Form:
\hypertarget{lie-tg-II-de-Kap-26-Eq-5p}{}
\begin{equation}\tag{5$'$}
\left\{
\begin{gathered}
\begin{aligned}
\mathfrak{x}_i &= \sum_{1}^{n}{}^{\nu} (a_{i\nu} x_\nu + b_{i\nu} y_\nu) + c_i z + \cdots \\
\mathfrak{y}_i &= \sum_{1}^{n}{}^{\nu} (\mathfrak{a}_{i\nu} x_\nu + \mathfrak{b}_{i\nu} y_\nu) + \mathfrak{c}_i z + \cdots \\
\mathfrak{z} &= \sum_{1}^{n}{}^{\nu} (\mathfrak{A}_\nu x_\nu + \mathfrak{B}_\nu y_\nu) + \mathfrak{C} z + \cdots
\end{aligned} \\
\range{i = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Hier sind auf den rechten Seiten alle Glieder weggelassen, welche in den $x, y, z$ von höherer als der ersten Ordnung sind. Von selbst versteht es sich, dass die nach den $x, y, z$ genommene Functionaldeterminante der Glieder erster Ordnung auf den rechten Seiten von \hyperlink{lie-tg-II-de-Kap-26-Eq-5p}{$(5')$} nicht verschwindet, denn nur wenn sie nicht verschwindet, lassen sich auch umgekehrt die $x, y, z$ als gewöhnliche Potenzreihen der $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ darstellen.

Setzen wir die unter \hyperlink{lie-tg-II-de-Kap-26-Eq-5p}{$(5')$} angegebenen Ausdrücke für die $\Xi_i,\allowbreak{} \mathsf{H}_i,\allowbreak{} \mathsf{Z}$ in die Identität \hyperlink{lie-tg-II-de-Kap-26-Eq-7}{(7)} ein, berücksichtigen wir ausserdem, dass $\varrho$ jedenfalls eine gewöhnliche Potenzreihe der $x, y, z$ ist und daher die Form hat: $\varrho(x,\allowbreak{} y,\allowbreak{} z) = \varrho_0 + \cdots$, vergleichen wir endlich auf beiden Seiten von \hyperlink{lie-tg-II-de-Kap-26-Eq-7}{(7)} die Glieder von nullter Ordnung in den $x, y, z$, so finden wir, dass alle $\mathfrak{A}_\nu$ und $\mathfrak{B}_\nu$ verschwinden und dass $\varrho_0 = \mathfrak{C}$ ist. Mit andern Worten: die Reihenentwickelung für $\mathfrak{z}$ enthält nur Glieder von zweiter und höherer Stufe in den $x, y, z$. Demnach hat unsre Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} die Gestalt:
\hypertarget{lie-tg-II-de-Kap-26-Eq-5pp}{}
\begin{equation}\tag{5$''$}
\left\{
\begin{gathered}
\mathfrak{x}_i = \sum_{1}^{n}{}^{\nu} (a_{i\nu} x_\nu + b_{i\nu} y_\nu) + \cdots \\
\mathfrak{y}_i = \sum_{1}^{n}{}^{i} (\mathfrak{a}_{i\nu} x_\nu + \mathfrak{b}_{i\nu} y_\nu) + \cdots \\
\mathfrak{z} = \mathfrak{C} z + \sum_{\mu\nu}^{1 \cdots n} (\delta_{\mu\nu} x_\mu x_\nu + \varepsilon_{\mu\nu} x_\mu y_\nu + \vartheta_{\mu\nu} y_\mu y_\nu) + \cdots \\
\range{i = 1 \cdots n},
\end{gathered}
\right.
\Sic{2-K148}\end{equation}
\Folio{530}{Kapitel 26}{lie-II-later}{\PrintNumber{530}{530}}wo nunmehr auf der rechten Seite blos die Glieder von niedrigster Stufe in den $x, y, z$ geschrieben sind. Die Constante $\mathfrak{C}$ muss natürlich von Null verschieden sein, ebenso die aus den $(2n)^2$ Grössen $a_{i\nu},\allowbreak{} b_{i\nu},\allowbreak{} \mathfrak{a}_{i\nu},\allowbreak{} \mathfrak{b}_{i\nu}$ gebildete $2n$-reihige Determinante.

Denkt man sich die Gleichungen \hyperlink{lie-tg-II-de-Kap-26-Eq-5pp}{$(5'')$} nach den $x, y, z$ aufgelöst, so bekommt man augenscheinlich Gleichungen von der Form:
\hypertarget{lie-tg-II-de-Kap-26-Eq-5ppp}{}
\begin{equation}\tag{5$'''$}
\left\{
\begin{gathered}
x_i = \sum_{1}^{n}{}^{\nu} (a'_{i\nu} \mathfrak{x}_\nu + b'_{i\nu} \mathfrak{y}_\nu) + \cdots \\
y_i = \sum_{1}^{n}{}^{\nu} (\mathfrak{a}'_{i\nu} \mathfrak{x}_\nu + \mathfrak{b}'_{i\nu} \mathfrak{y}_\nu) + \cdots \\
z = \frac{1}{\mathfrak{C}} \mathfrak{z} + \sum_{\mu\nu}^{1 \cdots n} (\delta'_{\mu\nu} \mathfrak{x}_\mu \mathfrak{x}_\nu + \varepsilon'_{\mu\nu} \mathfrak{x}_\mu \mathfrak{y}_\nu + \vartheta'_{\mu\nu} \mathfrak{y}_\mu \mathfrak{y}_\nu) + \cdots \\
\range{i = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
wo auf den rechten Seiten nur die Glieder von niedrigster Stufe in den $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ angegeben sind. Die $a'_{i\nu},\allowbreak{} b'_{i\nu} \allowbreak{}\cdots \vartheta'_{\mu\nu}$ sind hier, wie man leicht sieht, durch die $a_{i\nu},\allowbreak{} b_{i\nu} \allowbreak{}\cdots \vartheta_{\mu\nu},\allowbreak{} \mathfrak{C}$ vollständig bestimmt und werden erhalten, wenn man die aus \hyperlink{lie-tg-II-de-Kap-26-Eq-5pp}{$(5'')$} entstehenden verkürzten Transformationsgleichungen:
\hypertarget{lie-tg-II-de-Kap-26-Eq-8}{}
\begin{equation}\tag{8}
\left\{
\begin{gathered}
\mathfrak{x}_i = \sum_{1}^{n}{}^{\nu} (a_{i\nu} x_\nu + b_{i\nu} y_\nu) \\
\mathfrak{y}_i = \sum_{1}^{n}{}^{\nu} (\mathfrak{a}_{i\nu} x_\nu + \mathfrak{b}_{i\nu} y_\nu) \\
\mathfrak{z} = \mathfrak{C} z + \sum_{\mu\nu}^{1 \cdots n} (\delta_{\mu\nu} x_\mu x_\nu + \varepsilon_{\mu\nu} x_\mu y_\nu + \vartheta_{\mu\nu} y_\mu y_\nu)
\end{gathered}
\right.
\end{equation}
nach den $x, y, z$ auflöst.

Aus der Gleichung \hyperlink{lie-tg-II-de-Kap-26-Eq-6}{(6)} erhalten wir nunmehr:
\[
\mathfrak{U}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) = (\mathfrak{C} + \cdots) \bigl(\alpha_\varkappa(x, y, z) + \cdots\bigr)
\]
oder, wenn wir auf der rechten Seite ausmultipliciren:
\[
\mathfrak{U}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) = \mathfrak{C} \mathbin{.} \alpha_\varkappa(x, y, z) + \cdots,
\]
wo alle weggelassenen Glieder in den $x, y, z$ von höherer Stufe sind als der $\varkappa$-ten. Wir haben schliesslich noch die $x, y, z$ vermöge \hyperlink{lie-tg-II-de-Kap-26-Eq-5ppp}{$(5''')$} durch die $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ auszudrücken, und bekommen:
\[
\mathfrak{U}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) = \bar{\alpha}_\varkappa(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) + \cdots,
\]
wo $\bar{\alpha}_\varkappa$ eine ganze Function von $\varkappa$-ter Stufe in den $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ bezeichnet,
\Folio{531}{Kapitel 26}{lie-II-later}{\PrintNumber{531}{531}}während die weggelassenen Glieder von höherer Stufe sind. Die ganze Function $\bar{\alpha}_\varkappa(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ finden wir augenscheinlich, wenn wir die $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ vermöge der verkürzten Transformation \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} in die ganze Function: $\mathfrak{C} \mathbin{.} \alpha_\varkappa(x,\allowbreak{} y,\allowbreak{} z)$ einführen. Hierin liegt, dass $\bar{\alpha}_\varkappa$ nicht identisch verschwindet.

Schliesslich wollen wir noch erwähnen, dass die verkürzte Transformation \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} ihrerseits eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ ist. Setzen wir nämlich die aus \hyperlink{lie-tg-II-de-Kap-26-Eq-5pp}{$(5'')$} folgenden Werthe der $\Xi_i,\allowbreak{} \mathsf{H}_i,\allowbreak{} \mathsf{Z}$ in die Identität \hyperlink{lie-tg-II-de-Kap-26-Eq-7}{(7)} ein und berücksichtigen wir, dass auf beiden Seiten die Glieder von erster Stufe in den $x, y, z$ übereinstimmen müssen, so ergeben sich gewisse Relationen für die Glieder erster Stufe in der Reihenentwickelung von $\varrho(x, y, z)$, ausserdem aber erkennen wir, dass vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} eine Relation von der Form:
\hypertarget{lie-tg-II-de-Kap-26-Eq-9}{}
\begin{equation}\tag{9}
d\mathfrak{z} - \sum_{1}^{n}{}^{i} \mathfrak{y}_i d\mathfrak{x}_i = \mathfrak{C} \left( dz - \sum_{1}^{n}{}^{i} y_i dx_i \right)
\end{equation}
besteht. Demnach stellen die Gleichungen \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} wirklich eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ dar.

Durch die vorstehenden Ueberlegungen ist bewiesen, dass jede charakteristische Function $U(x, y, z)$, welche in den $x, y, z$ von der $\varkappa$-ten Stufe ist, bei jeder Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} von der auf \mbox{\hyperlink{lie-tg-II-de-S-528}{S.~528}} definirten Beschaffenheit in eine charakteristische Function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ übergeht, welche ihrerseits in den $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ von der $\varkappa$-ten Stufe ist.

Auch die Glieder von $\varkappa$-ter Stufe in der Function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ lassen sich in sehr einfacher Weise definiren. Denkt man sich nämlich aus $U(x, y, z)$ alle Glieder von $(\varkappa + 1)$-ter und höherer Stufe in den $x, y, z$ weg und aus $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ alle Glieder von $(\varkappa + 1)$-ter und höherer Stufe in den $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$, so erhält man zwei verkürzte charakteristische Functionen: $\alpha_\varkappa(x,\allowbreak{} y,\allowbreak{} z)$ und $\bar{\alpha}_\varkappa(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$, welche beide ganze Functionen von $\varkappa$-ter Stufe in ihren Argumenten sind. Man erhält nun die verkürzte charakteristische Function $\bar{\alpha}_\varkappa(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$, indem man auf die verkürzte charakteristische Function $\alpha_\varkappa(x,\allowbreak{} y,\allowbreak{} z)$ die verkürzte Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} ausführt; diese verkürzte Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} aber entsteht dadurch, dass man in den Gleichungen \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} aus den $\Xi_i, \mathsf{H}_i$ alle Glieder von zweiter und höherer Stufe in den $x, y, z$ weglässt und aus $\mathsf{Z}$ alle Glieder von dritter und höherer Stufe.

Zu jeder Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} von der auf \mbox{\hyperlink{lie-tg-II-de-S-528}{S.~528}} definirten Beschaffenheit gehört eine verkürzte Berührungstransformation von der
\Folio{532}{Kapitel 26}{lie-II-later}{\PrintNumber{532}{532}}Form \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} und umgekehrt kann man sich jede Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} aus einer Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} durch Verkürzung entstanden denken. Will man daher wissen, wie die Glieder niedrigster Stufe einer charakteristischen Function $U(x, y, z)$ bei der allgemeinsten Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} von der auf \mbox{\hyperlink{lie-tg-II-de-S-528}{S.~528}} definirten Beschaffenheit transformirt werden, so braucht man nur zu untersuchen wie diese Glieder niedrigster Stufe sich bei der allgemeinsten Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} verhalten.

Der Inbegriff aller Berührungstransformationen von der Form \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} bildet augenscheinlich eine gewisse Gruppe $\Gamma$. Diese Gruppe $\Gamma$ braucht allerdings nicht continuirlich zu sein, sie enthält aber jedenfalls (s. Abschnitt I, Kap. 18) eine continuirliche Untergruppe $\gamma$, welche von infinitesimalen Berührungstransformationen erzeugt ist. Man sieht leicht, dass $\gamma$ gerade $n(2n + 1) + 1$ unabhängige infinitesimale Transformationen von der Form:
\hypertarget{lie-tg-II-de-Kap-26-Eq-10}{}
\begin{equation}\tag{10}
\left\{
\begin{gathered}
x_i q_\varkappa + x_\varkappa q_i + x_i x_\varkappa r, \quad x_i p_\varkappa - y_\varkappa q_i, \quad y_i p_\varkappa + y_\varkappa p_i + y_i y_\varkappa r \\
\sum_{1}^{n}{}^{\nu} (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
enthält, dass es also $\bigl(n(2n + 1) + 1\bigr)$-gliedrig ist. Die charakteristischen Functionen, welche zu den infinitesimalen Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-26-Eq-10}{(10)} gehören, sind sämmtlich von der zweiten Stufe in den $x, y, z$ und lauten, wenn vom Vorzeichen und von Zahlenfaktoren abgesehen wird, folgendermassen:
\hypertarget{lie-tg-II-de-Kap-26-Eq-11}{}
\begin{equation}\tag{11}
\left\{
\begin{gathered}
x_i x_\varkappa, \quad x_i y_\varkappa, \quad y_i y_\varkappa, \quad z - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}

Es mag dahingestellt bleiben, ob die continuirliche Gruppe $\gamma$, welche von den infinitesimalen Transformationen \hyperlink{lie-tg-II-de-Kap-26-Eq-10}{(10)} erzeugt wird, mit der vorhin definirten Gruppe $\Gamma$ zusammenfällt oder nicht.

Hat eine charakteristische Function $U(x, y, z)$ in den $x, y, z$ die \textit{Stufen}zahl $m$, so ist die \textit{Ordnungs}zahl der zugehörigen infinitesimalen Berührungstransformation:
\hypertarget{lie-tg-II-de-Kap-26-Eq-A}{}
\begin{equation}\tag{A}
\sum_{1}^{n}{}^{i} \left( \xi_i(x, y, z) \frac{\partial f}{\partial x_i} + \eta_i(x, y, z) \frac{\partial f}{\partial y_i} \right) + \zeta(x, y, z) \frac{\partial f}{\partial z}
\end{equation}
höchstens gleich $m$, das sieht man den Ausdrücken:
\[
\xi_i = \frac{\partial U}{\partial y_i}, \quad \eta_i = -\frac{\partial U}{\partial x_i} - y_i \frac{\partial U}{\partial z}, \quad \zeta = -U + \sum_{1}^{n}{}^{\nu} y_\nu \frac{\partial U}{\partial y_\nu}
\]
der $\xi, \eta, \zeta$ unmittelbar an. Auf der andern Seite gehört zu jeder infinitesimalen Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-A}{(A)}, welche in den $x, y, z$ von der $m$-ten \textit{Ordnung} ist, eine charakteristische Function:
\Folio{533}{Kapitel 26}{lie-II-later}{\PrintNumber{533}{533}}\[
\sum_{1}^{n}{}^{\nu} y_\nu \xi_\nu(x, y, z) - \zeta(x, y, z),
\]
deren \textit{Stufen}zahl in den $x, y, z$ mindestens den Werth $m$ und höchstens den Werth $2m + 1$ besitzt.

Insbesondere ergiebt sich, dass eine infinitesimale Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-A}{(A)} in den $x, y, z$ dann und nur dann von der ersten oder von höherer Ordnung ist, wenn sie eine charakteristische Function von zweiter oder höherer Stufe besitzt. Also können wir sagen:

\textit{Soll eine infinitesimale Berührungstransformation des Raumes $z, x_1 \cdots x_n$ als infinitesimale Punkttransformation des Raumes $x_1 \allowbreak{}\cdots x_n,\; y_1 \allowbreak{}\cdots y_n,\; z$ aufgefasst den Punkt $x_i = y_i = z = 0$ invariant lassen, so ist nothwendig und hinreichend, dass ihre charakteristische Function in den $x, y, z$ von zweiter oder höherer Stufe ist.}

Nach \mbox{\hyperlink{lie-tg-II-de-S-466}{S.~466}} ordnet die Pfaffsche Gleichung:
\[
dz - \sum_{1}^{n}{}^{i} y_i dx_i = 0
\]
dem Punkte $x_i = y_i = z = 0$ des Raumes $x_1 \allowbreak{}\cdots x_n,\; y_1 \allowbreak{}\cdots y_n,\; z$ ein ebenes Bündel von $\infty^{2n-1}$ Richtungen zu, welches durch die Gleichung: $z' = 0$ dargestellt wird, wofern man $x_1' \allowbreak{}\cdots x_n',\; y_1' \allowbreak{}\cdots y_n',\; z'$ als homogene Coordinaten der $\infty^{2n}$ durch den Punkt: $x_i = y_i = z = 0$ gehenden Richtungen auffasst. Jede infinitesimale Berührungstransformation des Raumes $z, x_1 \cdots x_n$, welche als infinitesimale Punkttransformation des Raumes $x_i, y_i, z$ den Punkt: $x_i = y_i = z = 0$ festhält, lässt natürlich auch das ihm zugeordnete Bündel: $z' = 0$ stehen, transformirt aber im Allgemeinen die einzelnen Richtungen: $x_1' \allowbreak{}\cdots x_n',\; y_1' \allowbreak{}\cdots y_n'$ dieses Bündels; wir wollen näher untersuchen, in welcher Weise sie die betreffenden Richtungen transformirt.

Zu einer charakteristischen Function $U(x, y, z)$, welche in den $x, y, z$ von der vierten oder von höherer Stufe ist, gehört eine infinitesimale Berührungstransformation von mindestens zweiter Ordnung in den $x, y, z$; diese Transformation lässt als infinitesimale Punkttransformation des Raumes $x_i, y_i, z$ aufgefasst jede einzelne Richtung $x_1' \allowbreak{}\cdots x_n',\; y_1' \allowbreak{}\cdots y_n',\; z'$ und demnach auch jede einzelne Richtung des Bündels: $z' = 0$ invariant (vgl. \mbox{\hyperlink{lie-tg-II-de-S-469}{S.~469}}).

Ist die charakteristische Function $U(x, y, z)$ von der dritten Stufe in den $x, y, z$, so hat sie die Form:
\[
\sum_{1}^{n}{}^{i} (\alpha_i x_i z + \beta_i y_i z) + \psi^{(3)}(x, y) + \cdots,
\]
wo $\psi^{(3)}$ eine ganze homogene Function dritter Ordnung von $x_1 \allowbreak{}\cdots x_n,\; y_1 \allowbreak{}\cdots y_n$ bezeichnet und wo die weggelassenen Glieder in den $x, y, z$ von der vierten und von höherer Stufe sind; die zugehörige infinitesimale Berührungstransformation lautet daher bei Weglassung aller Glieder von zweiter und höherer Ordnung:
\[
- \sum_{1}^{n}{}^{i} \alpha_i z q_i + \sum_{1}^{n}{}^{i} \beta_i z p_i + \cdots.
\]
\Folio{534}{Kapitel 26}{lie-II-later}{\PrintNumber{534}{534}}Eine infinitesimale Transformation von dieser Form lässt aber nach \mbox{\hyperlink{lie-tg-II-de-S-469}{S.~469}} ebenfalls jede einzelne Richtung des Bündels: $z' = 0$ stehen.

Endlich sei die charakteristische Function $U(x, y, z)$ von der zweiten Stufe in den $x, y, z$, sie habe also die Form:
\[
U(x, y, z) = g^{(2)}(x, y, z) + \cdots,
\]
wo $g^{(2)}$ eine ganze Function von zweiter Stufe bezeichnet, während die weggelassenen Glieder von höherer Stufe sind. In diesem Falle transformirt die zu $U$ gehörige infinitesimale Berührungstransformation die Richtungen des Bündels: $z' = 0$ offenbar genau so, wie die infinitesimale Berührungstransformation mit der nachstehenden charakteristischen Function:
\[
\mathfrak{U}(x, y, z) = g^{(2)}(x, y, z),
\]
welche aus $U$ durch Weglassung aller Glieder von höherer als der zweiten Stufe entsteht.

Die charakteristische Function $\mathfrak{U}(x,\allowbreak{} y,\allowbreak{} z)$ ist eine ganze Function von zweiter Stufe, sie lässt sich also aus den $n(2n + 1) + 1$ Functionen:
\begin{equation}\tag{11}
\left\{
\begin{gathered}
x_i x_\varkappa, \quad x_i y_\varkappa, \quad y_i y_\varkappa, \quad z - \tfrac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
linear ableiten; hieraus ergiebt sich wiederum, dass die infinitesimale Berührungstransformation mit der charakteristischen Function $\mathfrak{U}(x,\allowbreak{} y,\allowbreak{} z)$ der $\bigl(n(2n + 1) + 1\bigr)$-gliedrigen Berührungstransformationsgruppe:
\begin{equation}\tag{10}
\left\{
\begin{gathered}
x_i q_\varkappa + x_\varkappa q_i + x_i x_\varkappa r, \quad x_i p_\varkappa - y_\varkappa q_i, \quad y_i p_\varkappa + y_\varkappa p_i + y_i y_\varkappa r \\
\sum_{1}^{n}{}^{\nu} (x_\nu p_\nu + y_\nu q_\nu) + 2zr \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
angehört. Endlich wissen wir von früher her (s. \mbox{\hyperlink{lie-tg-II-de-S-466}{S.~466}} ff.), dass die $\infty^{2n-1}$ Richtungen $x_1' \allowbreak{}\cdots x_n',\; y_1' \allowbreak{}\cdots y_n'$ des Bündels: $z' = 0$ bei den infinitesimalen Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-26-Eq-10}{(10)} durch gewisse infinitesimale Transformationen von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-26-Eq-10p}{}
\begin{equation}\tag{10$'$}
\left\{
\begin{gathered}
x_i' q_\varkappa' + x_\varkappa' q_i', \quad x_i' p_\varkappa' - y_\varkappa' q_i', \quad y_i' p_\varkappa' + y_\varkappa' p_i' \\
\sum_{1}^{n}{}^{\nu} x_\nu' p_\nu' + \sum_{1}^{n}{}^{\nu} y_\nu' q_\nu' \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
transformirt werden, welche ihrerseits eine $\bigl(n(2n + 1) + 1\bigr)$-gliedrige Gruppe in den Veränderlichen $x_1' \allowbreak{}\cdots x_n',\; y_1' \allowbreak{}\cdots y_n'$ erzeugen.

\textit{Ist also eine charakteristische Function $U(x, y, z)$ in den $x, y, z$ von der dritten oder von höherer Stufe, so lässt die zu ihr gehörige infinitesimale Berührungstransformation alle $\infty^{2n-1}$ Richtungen: $x_1' \allowbreak{}\cdots x_n',\; y_1' \allowbreak{}\cdots y_n'$ des Bündels: $z' = 0$ stehen; ist dagegen die charakteristische Function von der zweiten Stufe in den $x, y, z$, so transformirt die zugehörige infinitesimale Berührungstransformation die Richtungen des Bündels: $z' = 0$ durch eine in der Gruppe \hyperlink{lie-tg-II-de-Kap-26-Eq-10p}{$(10')$} enthaltene infinitesimale Transformation, welche durch}
\Folio{535}{Kapitel 26}{lie-II-later}{\PrintNumber{535}{535}}\textit{die Glieder zweiter Stufe in der betreffenden charakteristischen Function vollständig bestimmt ist.}

Nicht unerwähnt bleiben darf der Umstand, dass die Functionen von der Form:
\[
z - \tfrac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu + \cdots
\]
die einzigen charakteristischen Functionen von zweiter Stufe sind, deren zugehörige infinitesimale Berührungstransformationen jede einzelne Richtung des Bündels: $z' = 0$ festhalten.

\medskip
Man kann den Begriff „charakteristische Function von $m$-ter Stufe“ auch auf solche charakteristische Functionen übertragen, welche gewöhnliche Potenzreihen von $x_1 - x_1^0,\allowbreak{} \allowbreak{}\cdots x_n - x_n^0,\; y_1 - y_1^0,\allowbreak{} \allowbreak{}\cdots y_n - y_n^0,\; z - z^0$ sind. Zu diesem Zwecke braucht man sich nur die betreffenden Functionen nach Potenzen der $2n + 1$ Grössen:
\begin{gather*}
x_i - x_i^0, \quad y_i - y_i^0, \quad z - z^0 - \sum_{1}^{n}{}^{\nu} y_\nu^0 (x_\nu - x_\nu^0) \\
\range{i = 1 \cdots n}
\end{gather*}
entwickelt zu denken und jedes Glied von der Form:
\[
\prod_{1}^{n}{}^{i} (x_i - x_i^0)^{\alpha_i} \mathbin{.} (y_i - y_i^0)^{\beta_i} \left( z - z^0 - \sum_{1}^{n}{}^{\nu} y_\nu^0 (x_\nu - x_\nu^0) \right)^{\gamma}
\]
als ein Glied von der Stufe: $\Sigma(\alpha_i + \beta_i) + 2\gamma$ in den $x_i - x_i^0,\; y_i - y_i^0,\; z - z^0 - \Sigma y_\nu^0 (x_\nu - x_\nu^0)$ zu bezeichnen. Dann erhält man ein dem \mbox{\hyperlink{lie-tg-II-de-Thm-85}{Theoreme~85}}, \mbox{\hyperlink{lie-tg-II-de-S-527}{S.~527}} analoges Theorem, denn setzt man:
\[
x_i - x_i^0 = \bar{x}_i, \quad y_i - y_i^0 = \bar{y}_i, \quad z - z_0 - \sum_{1}^{n}{}^{\nu} y_\nu^0 (x_\nu - x_\nu^0) = \bar{z},
\Sic{2-K150}\]
und versteht man unter $U$ und $V$ gewöhnliche Potenzreihen der $\bar{x},\allowbreak{} \bar{y},\allowbreak{} \bar{z}$, so wird augenscheinlich:
\begin{gather*}
\{UV\} = \sum_{1}^{n}{}^{i} \left[ \frac{\partial U}{\partial \bar{y}_i} \left( \frac{\partial V}{\partial \bar{x}_i} + \bar{y}_i \frac{\partial V}{\partial \bar{z}} \right) - \frac{\partial V}{\partial \bar{y}_i} \left( \frac{\partial U}{\partial \bar{x}_i} + \bar{y}_i \frac{\partial U}{\partial \bar{z}} \right) \right] - \\
- U \frac{\partial V}{\partial \bar{z}} - V \frac{\partial U}{\partial \bar{z}}.
\Sic{2-K151}\end{gather*}

Wir werden jedoch von dieser allgemeineren Auffassung des Stufenbegriffs keinen Gebrauch machen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{124}

Sind: $U_1(x,\allowbreak{} y,\allowbreak{} z) \allowbreak{}\cdots U_m(x,\allowbreak{} y,\allowbreak{} z)$ charakteristische Functionen und $c_1 \cdots c_m$ irgend welche Constanten, so wollen wir sagen, \textit{dass die charakteristische Function:}
\Folio{536}{Kapitel 26}{lie-II-later}{\PrintNumber{536}{536}}\[
c_1 \mathbin{.} U_1(x, y, z) + \cdots + c_m \mathbin{.} U_m(x, y, z)
\]
\textit{aus den Functionen: $U_1 \cdots U_m$ linear abgeleitet ist;} es entspricht das der Redeweise, welche wir in Abschnitt I auf S. 61 für infinitesimale Transformationen eingeführt haben. Ferner erinnern wir noch einmal daran, dass wir unter der Combination zweier charakteristischer Functionen $U$ und $V$ die Bildung der charakteristischen Function: $\{UV\}$ verstehen.

Endlich muss erwähnt werden, dass für drei beliebige charakteristische Functionen: $U(x,\allowbreak{} y,\allowbreak{} z),\; V(x,\allowbreak{} y,\allowbreak{} z),\; W(x,\allowbreak{} y,\allowbreak{} z)$ stets die Gleichung:
\hypertarget{lie-tg-II-de-Kap-26-Eq-12}{}
\begin{equation}\tag{12}
\bigl\{\{UV\}W\bigr\} + \bigl\{\{VW\}U\bigr\} + \bigl\{\{WU\}V\bigr\} = 0
\end{equation}
identisch erfüllt ist.

Sind nämlich $Af$, $Bf$ und $Cf$ die drei infinitesimalen Berührungstransformationen mit den charakteristischen Functionen: $U$, $V$, $W$ und setzen wir:
\[
ABf - BAf = (AB), \quad \text{\textit{u. s. w.},}
\]
so besteht, wie wir wissen, die Identität:
\[
\bigl((AB)C\bigr) + \bigl((BC)A\bigr) + \bigl((CA)B\bigr) \equiv 0.
\]
Nun aber ist die linke Seite dieser Identität das Symbol einer infinitesimalen Berührungstransformation, deren charakteristische Function nach \mbox{\hyperlink{lie-tg-II-de-Thm-44}{Theorem~44}}, \mbox{\hyperlink{lie-tg-II-de-S-275}{S.~275}} durch die linke Seite der Gleichung \hyperlink{lie-tg-II-de-Kap-26-Eq-12}{(12)} dargestellt wird, andrerseits ist die charakteristische Function einer infinitesimalen Berührungstransformation, deren Symbol identisch verschwindet, selbst identisch Null (s. \mbox{\hyperlink{lie-tg-II-de-S-255}{S.~255}}), also ist die Gleichung \hyperlink{lie-tg-II-de-Kap-26-Eq-12}{(12)} eine Identität.

Sind $U$, $V$ und $W$ alle von $z$ frei, so fällt die Identität \hyperlink{lie-tg-II-de-Kap-26-Eq-12}{(12)} offenbar mit der \textit{Jacobi}schen Identität (s. \mbox{\hyperlink{lie-tg-II-de-S-171}{S.~171}}) zusammen.

Nach diesen Vorbemerkungen wenden wir uns zur Untersuchung der endlichen continuirlichen Berührungstransformationsgruppen des Raumes $z, x_1 \cdots x_n$.

\medskip
Sollen $r$ charakteristische Functionen: $U_1(x,\allowbreak{} y,\allowbreak{} z) \allowbreak{}\cdots U_r(x,\allowbreak{} y,\allowbreak{} z)$ eine $r$-gliedrige Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$ bestimmen, sollen also die zugehörigen infinitesimalen Berührungstransformationen eine $r$-gliedrige Gruppe erzeugen, so ist nach \mbox{\hyperlink{lie-tg-II-de-Thm-53}{Theorem~53}}, \mbox{\hyperlink{lie-tg-II-de-S-321}{S.~321}} nothwendig und hinreichend, dass erstens keine der Functionen $U_1 \cdots U_r$ sich aus den übrigen linear ableiten lässt und dass zweitens Relationen von der Form:
\Folio{537}{Kapitel 26}{lie-II-later}{\PrintNumber{537}{537}}
\hypertarget{lie-tg-II-de-Kap-26-Eq-13}{}
\begin{equation}\tag{13}
\{U_i U_\varkappa\} = \sum_{1}^{r}{}^{\tau} c_{i\varkappa\tau} U_\tau \range{i, \varkappa = 1 \cdots r}
\end{equation}
bestehen. Sind diese Bedingungen erfüllt, so nennen wir die durch $U_1 \cdots U_r$ bestimmte $r$-gliedrige Berührungstransformationsgruppe einfach \textit{die Gruppe: $U_1 \cdots U_r$} (s. \mbox{\hyperlink{lie-tg-II-de-S-321}{S.~321}}).

Bestimmen $U_1 \cdots U_r$ in dem angegebenen Sinne eine $r$-gliedrige Berührungstransformationsgruppe, so stellt der Ausdruck:
\[
e_1 U_1 + \cdots + e_r U_r
\]
mit den $r$ willkürlichen Parametern $e_1 \cdots e_r$ offenbar die allgemeinste in dieser Gruppe enthaltene charakteristische Function dar; sind andrerseits $V$ und $W$ irgend zwei charakteristische Functionen der betreffenden Gruppe, so gehört stets auch die durch Combination von $V$ und $W$ entstehende charakteristische Function $\{VW\}$ der Gruppe an.

Es sei: $U_1(x,\allowbreak{} y,\allowbreak{} z) \allowbreak{}\cdots U_r(x,\allowbreak{} y,\allowbreak{} z)$ irgend eine $r$-gliedrige Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$. Führen wir nun an Stelle der $x, y, z$ neue Veränderliche $x', y', z'$ ein vermöge einer beliebigen Berührungstransformation:
\begin{gather*}
x_i' = \Phi_i(x, y, z), \quad y_i' = \Psi_i(x, y, z), \quad z' = \mathsf{X}(x, y, z) \\
\range{i = 1 \cdots n}
\end{gather*}
des Raumes $z, x_1 \cdots x_n$, so gehen die $r$ charakteristischen Functionen: $U_1(x,\allowbreak{} y,\allowbreak{} z) \allowbreak{}\cdots U_r(x,\allowbreak{} y,\allowbreak{} z)$ in gewisse neue charakteristische Functionen: $V_1(x',\allowbreak{} y',\allowbreak{} z') \allowbreak{}\cdots V_r(x',\allowbreak{} y',\allowbreak{} z')$ über und zwar gelten die Gleichungen:
\hypertarget{lie-tg-II-de-Kap-26-Eq-14}{}
\begin{equation}\tag{14}
V_\varkappa(x', y', z') = \varrho(x, y, z) \mathbin{.} U_\varkappa(x, y, z) \range{\varkappa = 1 \cdots r},
\end{equation}
wo die Function $\varrho(x, y, z)$ aus der Identität:
\[
d\mathsf{X} - \sum_{1}^{n}{}^{i} \Psi_i d\Phi_i = \varrho \left( dz - \sum_{1}^{n}{}^{i} y_i dx_i \right)
\]
zu entnehmen ist. Zu gleicher Zeit verwandelt sich die charakteristische Function:
\begin{gather*}
\{U_i U_\varkappa\}_{xyz} = \sum_{1}^{n}{}^{\nu} \left[ \frac{\partial U_i}{\partial y_\nu} \left( \frac{\partial U_\varkappa}{\partial x_\nu} + y_\nu \frac{\partial U_\varkappa}{\partial z} \right) - \frac{\partial U_\varkappa}{\partial y_\nu} \left( \frac{\partial U_i}{\partial x_\nu} + y_\nu \frac{\partial U_i}{\partial z} \right) \right] - \\
- U_i \frac{\partial U_\varkappa}{\partial z} + U_\varkappa \frac{\partial U_i}{\partial z}
\end{gather*}
augenscheinlich in die charakteristische Function:
\begin{gather*}
\{V_i V_\varkappa\}_{x'y'z'} = \sum_{1}^{n}{}^{\nu} \left[ \frac{\partial V_i}{\partial y_\nu'} \left( \frac{\partial V_\varkappa}{\partial x_\nu'} + y_\nu' \frac{\partial V_\varkappa}{\partial z'} \right) - \frac{\partial V_\varkappa}{\partial y_\nu'} \left( \frac{\partial V_i}{\partial x_\nu'} + y_\nu' \frac{\partial V_i}{\partial z'} \right) \right] - \\
- V_i \frac{\partial V_\varkappa}{\partial z'} + V_\varkappa \frac{\partial V_i}{\partial z'},
\end{gather*}
\Folio{538}{Kapitel 26}{lie-II-later}{\PrintNumber{538}{538}}es wird also:
\[
\{ V_i V_\varkappa \}_{x'y'z'} = \varrho(x, y, z) \mathbin{.} \{ U_i U_\varkappa \}_{xyz},
\]
oder wegen der Relationen \hyperlink{lie-tg-II-de-Kap-26-Eq-13}{(13)} und \hyperlink{lie-tg-II-de-Kap-26-Eq-14}{(14)}:
\[
\{ V_i V_\varkappa \}_{x'y'z'} = \sum_{1}^{r}{}^{\tau} c_{i\varkappa\tau} V_\tau(x', y', z') \range{i, \varkappa = 1 \cdots r}.
\]

Demnach sind die Relationen \hyperlink{lie-tg-II-de-Kap-26-Eq-13}{(13)} von der Wahl der Veränderlichen unabhängig, vorausgesetzt natürlich, dass man nur solche Variabelnänderungen zulässt, welche Berührungstransformationen des Raumes $z, x_1 \cdots x_n$ sind.

Wir denken uns jetzt die charakteristischen Functionen der Gruppe $U_1 \cdots U_r$ nach Potenzen von $x_i - x_i^0,\allowbreak{} y_i - y_i^0,\allowbreak{} z - z^0$ entwickelt, unter $x_i^0, y_i^0, z^0$ ein Werthsystem von allgemeiner Lage verstanden (s. Abschnitt I, S. 203) und zwar ein solches, für das nicht alle $r$ Functionen $U_1(x,\allowbreak{} y,\allowbreak{} z) \allowbreak{}\cdots U_r(x,\allowbreak{} y,\allowbreak{} z)$ verschwinden. Der Einfachheit wegen wollen wir aber wie auf \mbox{\hyperlink{lie-tg-II-de-S-462}{S.~462}} die Veränderlichen vermittelst einer geeigneten Berührungstransformation von vornherein so wählen, dass die Grössen $x_i^0, y_i^0, z^0$ sämmtlich gleich Null werden.

\textit{Im Folgenden setzen wir daher, sobald wir von Berührungstransformationsgruppen im Allgemeinen reden, immer voraus, dass die charakteristischen Functionen der betreffenden Gruppen gewöhnliche Potenzreihen der $x, y, z$ sind und für $x_i = y_i = z = 0$ nicht alle verschwinden; unter $x_i = y_i = z = 0$ verstehen wir dabei jedes Mal ein Werthsystem von allgemeiner Lage.}

Da die charakteristischen Functionen der Gruppe $U_1 \cdots U_r$ unter den gemachten Voraussetzungen für: $x_i = y_i = z = 0$ nicht alle verschwinden, so enthält unsre Gruppe jedenfalls eine charakteristische Function, welche in den $x, y, z$ von nullter Stufe ist und die Form besitzt:
\[
1 + \cdots,
\]
wo die weggelassenen Glieder in den $x, y, z$ von der ersten oder von höherer Stufe sind.

Andrerseits gehört zu der Gruppe: $U_1 \cdots U_r$ eine endliche positive ganze Zahl $s$ von solcher Beschaffenheit, dass die Gruppe zwar charakteristische Functionen von $s$-ter Stufe in den $x, y, z$ enthält, dagegen keine charakteristische Function von $(s + 1)$-ter oder höherer Stufe.

In der That, die Gruppe $U_1 \cdots U_r$ ist endlich, es giebt daher nach Abschnitt I, Theorem 29, S. 192 eine endliche positive Zahl $s'$ von solcher Beschaffenheit, dass die Gruppe in der Umgebung von
\Folio{539}{Kapitel 26}{lie-II-later}{\PrintNumber{539}{539}}$x_i = y_i = z = 0$ keine infinitesimale Transformation enthält, deren Reihenentwickelung nach den $x, y, z$ mit Gliedern von höherer als der $s'$-ten Ordnung beginnt. Nun gehört zu jeder infinitesimalen Berührungstransformation, deren Reihenentwickelung nach den $x, y, z$ mit Gliedern $l$-ter Ordnung beginnt, eine charakteristische Function von höchstens $(2l + 1)$-ter Stufe in den $x, y, z$ (s. \mbox{\hyperlink{lie-tg-II-de-S-533}{S.~533}}). Folglich enthält die Gruppe: $U_1 \cdots U_r$ jedenfalls keine charakteristische Function, deren Stufenzahl in den $x, y, z$ grösser ist als $2s' + 1$, mit andern Worten, es giebt wirklich eine endliche positive ganze Zahl $s$ von der oben definirten Beschaffenheit; $s$ ist offenbar $\leqq 2s' + 1$.

Aus dem Gesagten ergiebt sich, dass jede charakteristische Function: $e_1 U_1 + \cdots + e_r U_r$ der Gruppe $U_1 \cdots U_r$ in den $x, y, z$ entweder von $s$-ter oder von niedrigerer Stufe ist. Folglich muss die Gruppe für jedes ganzzahlige $\varkappa$, welches der Bedingung: $0 \leqq \varkappa \leqq s$ genügt, eine gewisse Anzahl, etwa $m_\varkappa \geqq 0$ charakteristische Functionen:
\[
V_1^{(\varkappa)} \cdots V_{m_\varkappa}^{(\varkappa)}
\]
enthalten, die in den $x, y, z$ von der $\varkappa$-ten Stufe sind und aus denen sich keine charakteristische Function von $(\varkappa + 1)$-ter oder höherer Stufe linear ableiten lässt. Die Summe der $s + 1$ hierdurch definirten ganzen Zahlen: $m_0, m_1 \cdots m_s$ ist augenscheinlich gleich $r$; die Zahl $m_0$ insbesondere hat den Werth $1$, die Zahl $m_s$ ist unter den gemachten Voraussetzungen grösser als Null; ob auch die Zahlen $m_1 \cdots m_{s-1}$ sämmtlich von Null verschieden sind, das wollen wir unentschieden lassen.

Denken wir uns in der Gruppe $U_1 \cdots U_r$ für jedes $\varkappa \leqq s$ $m_\varkappa$ charakteristische Functionen:
\[
V_1^{(\varkappa)} \cdots V_{m_\varkappa}^{(\varkappa)}
\]
von der angegebenen Beschaffenheit ausgewählt, so erscheint unsre Gruppe in der Form:
\hypertarget{lie-tg-II-de-Kap-26-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
N = 1 + \cdots \\
V_{i_\varkappa}^{(\varkappa)} = v_{i_\varkappa}^{(\varkappa)}(x, y, z) + \cdots \range{i_\varkappa = 1 \cdots m_\varkappa} \\
\range{\varkappa = 1 \cdots s}.
\end{gathered}
\right.
\end{equation}
Hier bezeichnen die $v_{i_\varkappa}^{(\varkappa)}$ ganze Functionen von $\varkappa$-ter Stufe in den $x, y, z$ und zwar sind die $m_\varkappa$ ganzen Functionen: $v_1^{(\varkappa)} \allowbreak{}\cdots v_{m_\varkappa}^{(\varkappa)}$ immer so beschaffen, dass sich keine von ihnen aus den übrigen linear ableiten lässt; die weggelassenen Glieder sind in jedem einzelnen Falle von höherer Stufe in den $x, y, z$ als die geschriebenen.

\Folio{540}{Kapitel 26}{lie-II-later}{\PrintNumber{540}{540}}
Zu den schon getroffenen Festsetzungen wollen wir jetzt noch die hinzufügen, dass unsre Berührungstransformationsgruppe: $U_1 \cdots U_r$ als Gruppe von Punkttransformationen des $(2n + 1)$-fach ausgedehnten Raumes: $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ \textit{transitiv} sein soll, sie soll also in der Umgebung des Werthsystems: $x_i = y_i = z = 0$ von allgemeiner Lage $2n + 1$ unabhängige infinitesimale Transformationen nullter Ordnung enthalten, aus denen sich keine infinitesimale Transformation von erster oder höherer Ordnung linear ableiten lässt. Da jede infinitesimale Transformation von nullter Ordnung in den $x, y, z$ eine charakteristische Function von nullter oder erster Stufe besitzt, so kommt unser Verlangen offenbar darauf hinaus, dass die Gruppe $2n + 1$ charakteristische Functionen von nullter oder erster Stufe enthalten soll, aus denen sich keine charakteristische Function von zweiter oder höherer Stufe in den $x, y, z$ linear ableiten lässt. Folglich muss es in unsrer Gruppe $2n + 1$ charakteristische Functionen von der Form:
\[
1 + \cdots, \quad x_i + \cdots, \quad y_i + \cdots \range{i = 1 \cdots n}
\]
geben. Wir können demnach sagen:

\textit{Ist die $r$-gliedrige Berührungstransformationsgruppe $U_1 \cdots U_r$ des Raumes $z, x_1 \cdots x_n$ als Gruppe von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ transitiv, so enthält sie $r$ charakteristische Functionen von der Form:}
\hypertarget{lie-tg-II-de-Kap-26-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
N = 1 + \cdots, \quad X_i = x_i + \cdots, \quad Y_i = y_i + \cdots \\
V_{i_\varkappa}^{(\varkappa)} = v_{i_\varkappa}^{(\varkappa)}(x, y, z) + \cdots \\
\range{i = 1 \cdots n;\; i_\varkappa = 1 \cdots m_\varkappa;\; \varkappa = 2 \cdots s}.
\end{gathered}
\right.
\end{equation}
Hier bedürfen die $v^{(\varkappa)}(x,\allowbreak{} y,\allowbreak{} z)$ wohl keiner nochmaligen Erklärung. Die Summe: $2n + 1 + m_2 + \cdots + m_s$ ist selbstverständlich gleich $r$.

Während wir vorhin unentschieden liessen, ob alle die Zahlen: $m_2 \cdots m_{s-1}$ von Null verschieden sind, können wir in dem gegenwärtigen Falle beweisen, dass keine einzige dieser Zahlen gleich Null ist. Wir brauchen dabei natürlich nur den Fall: $s > 2$ zu berücksichtigen.

Da $m_s$ sicher grösser ist als Null, so giebt es in unsrer Gruppe mindestens eine charakteristische Function von $s$-ter Stufe; wir wählen eine aus, etwa:
\[
V_1^{(s)} = v_1^{(s)}(x, y, z) + \cdots
\]
und combiniren sie mit $X_1 \allowbreak{}\cdots X_n,\allowbreak{} Y_1 \allowbreak{}\cdots Y_n$. Auf diese Weise bekommen wir die folgenden $2n$ in unsrer Gruppe enthaltenen charakteristischen Functionen:
\Folio{541}{Kapitel 26}{lie-II-later}{\PrintNumber{541}{541}}
\begin{align*}
\left\{ X_i V_1^{(s)} \right\} &= - \frac{\partial v_1^{(s)}}{\partial y_i} - x_i \frac{\partial v_1^{(s)}}{\partial z} + \cdots \\
\left\{ Y_i V_1^{(s)} \right\} &= \frac{\partial v_1^{(s)}}{\partial x_i} + y_i \frac{\partial v_1^{(s)}}{\partial z} - y_i \frac{\partial v_1^{(s)}}{\partial z} + \cdots,
\end{align*}
wo die weggelassenen Glieder von $s$-ter und höherer Stufe in den $x, y, z$ sind. Gäbe es nun in unsrer Gruppe keine charakteristische Function $(s - 1)$-ter Stufe, so müssten die ganzen Functionen $(s - 1)$-ter Stufe:
\[
\frac{\partial v_1^{(s)}}{\partial x_i}, \quad \frac{\partial v_1^{(s)}}{\partial y_i} + x_i \frac{\partial v_1^{(s)}}{\partial z} \range{i = 1 \cdots n}
\]
sämmtlich identisch verschwinden, es müsste also $v_1^{(s)}$ von allen $x, y, z$ frei sein, das aber ist unmöglich, denn $v_1^{(s)}$ ist eine ganze Function von $s$-ter Stufe und $s$ können wir $> 2$ voraussetzen. Demnach enthält unsre Gruppe mindestens eine charakteristische\Sic{2-R6.13} $(s - 1)$-ter Stufe und
die Zahl $m_{s-1}$ ist jedenfalls $> 0$. Hieraus folgt in derselben Weise, dass auch $m_{s-2} > 0$ ist u. s. w., kurz man sieht, dass unter den Zahlen $m_2 \cdots m_{s-1}$ keine verschwinden kann.

Wir wollen von jetzt an, um uns bequemer ausdrücken zu können, die $r$-gliedrige Berührungstransformationsgruppe, welche durch die $r$ charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-26-Eq-16}{(16)} bestimmt ist, kurz die Gruppe $G$ nennen.

Combinirt man die $m_2$ charakteristischen Functionen zweiter Stufe:
\[
V_j^{(2)} = v_j^{(2)}(x, y, z) + \cdots \range{j = 1 \cdots m_2}
\]
paarweise mit einander, so erhält man nach \mbox{\hyperlink{lie-tg-II-de-Thm-85}{Theorem~85}}, \mbox{\hyperlink{lie-tg-II-de-S-527}{S.~527}}:
\hypertarget{lie-tg-II-de-Kap-26-Eq-17}{}
\begin{equation}\tag{17}
\begin{gathered}
\left\{ V_i^{(2)} V_j^{(2)} \right\} = \left\{ v_i^{(2)} v_j^{(2)} \right\} + \cdots \\
\range{i, j = 1 \cdots m_2},
\end{gathered}
\end{equation}
wo $\left\{ v_i^{(2)} v_j^{(2)} \right\}$ eine ganze Function zweiter Stufe ist, während die weggelassenen Glieder von dritter und höherer Stufe sind. Da sich nun die Functionen \hyperlink{lie-tg-II-de-Kap-26-Eq-17}{(17)} offenbar aus den $r - 2n - 1$ Functionen:
\hypertarget{lie-tg-II-de-Kap-26-Eq-18}{}
\begin{equation}\tag{18}
\left\{
\begin{gathered}
V_{i_\varkappa}^{(\varkappa)} = v_{i_\varkappa}^{(\varkappa)}(x, y, z) + \cdots \\
\range{i_\varkappa = 1 \cdots m_\varkappa;\; \varkappa = 2 \cdots s}
\end{gathered}
\right.
\end{equation}
linear ableiten lassen müssen, so ergiebt sich, dass jedes $\left\{ v_i^{(2)} v_j^{(2)} \right\}$ aus $v_1^{(2)} \allowbreak{}\cdots v_{m_2}^{(2)}$ linear abgeleitet werden kann, mit andern Worten: die $m_2$ ganzen Functionen zweiter Stufe:
\Folio{542}{Kapitel 26}{lie-II-later}{\PrintNumber{542}{542}}
\hypertarget{lie-tg-II-de-Kap-26-Eq-19}{}
\begin{equation}\tag{19}
\overline{V}_j^{(2)} = v_j^{(2)}(x, y, z) \range{j = 1 \cdots m_2}
\end{equation}
bestimmen als charakteristische Functionen aufgefasst eine Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$. Diese Gruppe, welche $g$ heissen mag, ist augenscheinlich $m_2$-gliedrig und eine Untergruppe der $(n(2n + 1) + 1)$-gliedrigen Berührungstransformationsgruppe:
\hypertarget{lie-tg-II-de-Kap-26-Eq-20}{}
\begin{equation}\tag{20}
\begin{gathered}
x_i x_\varkappa, \quad x_i y_\varkappa, \quad y_i y_\varkappa, \quad z - \tfrac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu \\
\range{i, \varkappa = 1 \cdots n}.
\end{gathered}
\end{equation}

Wir sehen also: \textit{Zu jeder $r$-gliedrigen Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$, welche als Gruppe von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ transitiv ist\EDNote{fn110}{542}{*)}{Eigentlich müsste noch hinzugefügt werden, dass sich die charakteristischen Functionen von $G$ alle in der Umgebung von $x_i = y_i = z = 0$ regulär verhalten sollen und dass $x_i = y_i = z = 0$ ein Punkt von allgemeiner Lage sein soll; vgl.\ jedoch das auf \mbox{\hyperlink{lie-tg-II-de-S-538}{S.~538}} Gesagte.}, gehört eine ganz bestimmte Untergruppe der Berührungstransformationsgruppe} \hyperlink{lie-tg-II-de-Kap-26-Eq-20}{(20)}. Die allgemeinste charakteristische Function dieser Untergruppe wird gebildet von den Gliedern zweiter Stufe der allgemeinsten in der Gruppe $G$ enthaltenen charakteristischen Function von zweiter Stufe.

Die Gruppe $g$ hat eine sehr einfache Bedeutung.

Wir bemerken zunächst, dass auch die $r - 2n - 1$ charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-26-Eq-18}{(18)} für sich genommen eine $(r - 2n - 1)$-gliedrige Berührungstransformationsgruppe $G'$ bestimmen, welche in $G$ als Untergruppe enthalten ist. Als Gruppe von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\allowbreak{} y_1 \allowbreak{}\cdots y_n,\allowbreak{} z$ aufgefasst, lässt $G'$ den Punkt: $x_i = y_i = z = 0$ invariant, ja es ist sogar die grösste in $G$ enthaltene continuirliche Untergruppe, welche diesen Punkt invariant lässt, das folgt ohne Weiteres aus der auf \mbox{\hyperlink{lie-tg-II-de-S-533}{S.~533}} gemachten Bemerkung. Nun ordnet die Pfaffsche Gleichung:
\[
dz - \sum_{1}^{n}{}^{\nu} y_\nu dx_\nu = 0
\]
dem Punkte $x_i = y_i = z = 0$ ein gewisses ebenes Bündel von $\infty^{2n-1}$ Richtungen: $x_1' \allowbreak{}\cdots x_n',\allowbreak{} y_1' \allowbreak{}\cdots y_n',\allowbreak{} z'$ zu, welches durch die Gleichung $z' = 0$ dargestellt wird. Bei der Gruppe $G'$ bleibt dieses Bündel natürlich ebenfalls invariant, dagegen werden die einzelnen Richtungen des Bündels im Allgemeinen unter einander vertauscht. Erinnern wir uns schliesslich daran, dass nach \mbox{\hyperlink{lie-tg-II-de-S-533}{S.~533}} f. jede charakteristische Function, welche von dritter oder höherer Stufe ist, eine infinitesimale \Folio{543}{Kapitel 26}{lie-II-later}{\PrintNumber{543}{543}}Berührungstransformation liefert, welche als infinitesimale Punkttransformation des Raumes $x_1 \allowbreak{}\cdots x_n,\; y_1 \allowbreak{}\cdots y_n,\; z$ aufgefasst, jede einzelne Richtung des Bündels $z' = 0$ stehen lässt, so ergiebt sich: die Gruppen $G'$ und $g$ transformiren die $\infty^{2n-1}$ Richtungen des Bündels: $z' = 0$ beide in genau derselben Weise.

\textit{Deuten wir demnach die Gruppe $G$ als eine Gruppe von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\; y_1 \allowbreak{}\cdots y_n,\; z$ und halten wir den Punkt $x_i = y_i = z = 0$ fest, so werden die $\infty^{2n-1}$ Richtungen des Bündels: $z' = 0$ bei den übrig bleibenden Transformationen von $G$ genau so transformirt wie bei der Gruppe $g$.}

Denken wir uns jetzt in die Gruppe $G$ an Stelle der $x, y, z$ neue Veränderliche $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ eingeführt vermöge einer Berührungstransformation:
\begin{equation}\tag{5}
\begin{gathered}
\mathfrak{x}_i = \Xi_i(x, y, z), \quad \mathfrak{y}_i = \mathsf{H}_i(x, y, z), \quad \mathfrak{z} = \mathsf{Z}(x, y, z) \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
von der auf \mbox{\hyperlink{lie-tg-II-de-S-528}{S.~528}} definirten Beschaffenheit. Die Berührungstransformationsgruppe des Raumes $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_n$, welche wir so erhalten, möge $\mathfrak{G}$ heissen. Ihre charakteristischen Functionen ergeben sich durch Ausführung der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} auf die charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-26-Eq-16}{(16)}, sie haben daher nach den Entwickelungen der SS. 528 ff. die Gestalt:
\hypertarget{lie-tg-II-de-Kap-26-Eq-21}{}
\begin{equation}\tag{21}
\left\{
\begin{gathered}
\mathfrak{V}_{i_\varkappa}^{(\varkappa)} = \mathfrak{v}_{i_\varkappa}^{(\varkappa)}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) + \cdots \\
\range{i_\varkappa = 1 \cdots m_\varkappa; \; \varkappa = 0, 1 \cdots s; \; m_0 = 1, m_1 = 2n},
\end{gathered}
\right.
\end{equation}
wo $\mathfrak{v}_1^{(\varkappa)} \allowbreak{}\cdots \mathfrak{v}_{m_\varkappa}^{(\varkappa)}$ ganze Functionen von $\varkappa$-ter Stufe in den $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ sind und zwar solche ganze Functionen, unter denen sich keine aus den übrigen linear ableiten lässt.

Will man die ganze Function $\mathfrak{v}_{i_\varkappa}^{(\varkappa)}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ wirklich berechnen, so hat man nur nach Anleitung von \mbox{\hyperlink{lie-tg-II-de-S-531}{S.~531}} die zu \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} gehörige verkürzte Berührungstransformation:
\begin{equation}\tag{8}
\left\{
\begin{gathered}
\mathfrak{x}_i = \sum_{1}^{n}{}^{\nu} (a_{i\nu} x_\nu + b_{i\nu} y_\nu) \\
\mathfrak{y}_i = \sum_{1}^{n}{}^{\nu} (\mathfrak{a}_{i\nu} x_\nu + \mathfrak{b}_{i\nu} y_\nu) \\
\mathfrak{z} = \mathfrak{C} z + \sum_{\mu\nu}^{1 \cdots n} (\delta_{\mu\nu} x_\mu x_\nu + \varepsilon_{\mu\nu} x_\mu y_\nu + \vartheta_{\mu\nu} y_\mu y_\nu) \\
\range{i = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
\Folio{544}{Kapitel 26}{lie-II-later}{\PrintNumber{544}{544}}zu bilden, dann besteht vermöge \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} die Gleichung:
\[
\mathfrak{v}_{i_\varkappa}^{(\varkappa)}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) = \mathfrak{C} \mathbin{.} v_{i_\varkappa}^{(\varkappa)}(x, y, z),
\]
es ist also $\mathfrak{v}_{i_\varkappa}^{(\varkappa)}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ diejenige charakteristische Function, in welche die charakteristische Function $v_{i_\varkappa}^{(\varkappa)}(x,\allowbreak{} y,\allowbreak{} z)$ bei der verkürzten Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} übergeht.

Die Gruppe $\mathfrak{G}$ ist natürlich aufgefasst als Gruppe von Punkttransformationen des Raumes $\mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_n,\; \mathfrak{y}_1 \allowbreak{}\cdots \mathfrak{y}_n,\; \mathfrak{z}$ transitiv, es gehört daher nach \mbox{\hyperlink{lie-tg-II-de-S-542}{S.~542}} zu ihr eine gewisse Untergruppe $\mathfrak{g}$ der Berührungstransformationsgruppe:
\begin{gather*}
\mathfrak{x}_i \mathfrak{x}_\varkappa, \quad \mathfrak{x}_i \mathfrak{y}_\varkappa, \quad \mathfrak{y}_i \mathfrak{y}_\varkappa, \quad \mathfrak{z} - \frac{1}{2} \sum_{1}^{n}{}^{\nu} \mathfrak{x}_\nu \mathfrak{y}_\nu \\
\range{i, \varkappa = 1 \cdots n};
\end{gather*}
diese Untergruppe $\mathfrak{g}$ ist augenscheinlich $m_2$-gliedrig und hat die Form:
\[
\overline{\mathfrak{V}}_j^{(2)} = \mathfrak{v}_j^{(2)}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) \range{j = 1 \cdots m_2}.
\]

Erinnern wir uns aber des vorhin auseinandergesetzten Zusammenhangs zwischen $v_j^{(2)}(x, y, z)$ und $\mathfrak{v}_j^{(2)}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$, so erkennen wir unmittelbar, dass $\mathfrak{g}$ mit der früher definirten Gruppe $g$ durch die verkürzte Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} ähnlich ist. Also können wir sagen:

\textit{Sind die beiden $r$-gliedrigen Berührungstransformationsgruppen $G$ und $\mathfrak{G}$ des Raumes $z, x_1 \cdots x_n$ aufgefasst als Gruppen von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\; y_1 \allowbreak{}\cdots y_n,\; z$ transitiv und sind sie durch eine Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} von der auf \mbox{\hyperlink{lie-tg-II-de-S-528}{S.~528}} definirten Beschaffenheit mit einander ähnlich, so sind die beiden nach \mbox{\hyperlink{lie-tg-II-de-S-542}{S.~542}} zu ihnen gehörigen Untergruppen $g$ und $\mathfrak{g}$ der Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-26-Eq-20}{(20)} durch die zu \hyperlink{lie-tg-II-de-Kap-26-Eq-5}{(5)} gehörige verkürzte Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} mit einander ähnlich.}

Die vorstehenden Ueberlegungen führen uns zu einer naturgemässen Eintheilung der Berührungstransformationsgruppen des Raumes $z, x_1 \cdots x_n$, welche als Gruppen von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\; y_1 \allowbreak{}\cdots y_n,\; z$ transitiv sind. \textit{Wir wollen nämlich zwei solche Gruppen $G$ und $\mathfrak{G}$ immer dann in dieselbe Klasse rechnen, wenn die zu ihnen gehörigen Untergruppen $g$ und $\mathfrak{g}$ der Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-26-Eq-20}{(20)} durch eine Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} mit einander ähnlich sind; dagegen rechnen wir $G$ und $\mathfrak{G}$ zu verschiedenen Klassen, wenn $g$ und $\mathfrak{g}$ nicht durch eine Berührungstransformation von der Form \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} ähnlich sind.}

\Folio{545}{Kapitel 26}{lie-II-later}{\PrintNumber{545}{545}}
Man vergesse nicht, dass der Inbegriff aller Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} eine Gruppe bildet, in welcher die Gruppe \hyperlink{lie-tg-II-de-Kap-26-Eq-20}{(20)} als grösste continuirliche Gruppe steckt (s. \mbox{\hyperlink{lie-tg-II-de-S-532}{S.~532}}). Sollte es sich herausstellen, dass der Inbegriff aller Berührungstransformationen \hyperlink{lie-tg-II-de-Kap-26-Eq-8}{(8)} mit dem Inbegriff aller endlichen Transformationen der Gruppe \hyperlink{lie-tg-II-de-Kap-26-Eq-20}{(20)} zusammenfällt, so würde unsre Klassifikation einfach so zu verstehen sein, dass $G$ und $\mathfrak{G}$ dann und nur dann in dieselbe Klasse gehören, wenn die zugehörigen Gruppen $g$ und $\mathfrak{g}$ innerhalb der Gruppe \hyperlink{lie-tg-II-de-Kap-26-Eq-20}{(20)} mit einander gleichberechtigt sind.

Die soeben auseinandergesetzte Klassifikation der Berührungstransformationsgruppen des Raumes $z, x_1 \cdots x_n$, welche als Gruppen von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\; y_1 \allowbreak{}\cdots y_n,\; z$ transitiv sind, könnten wir nun ähnlich wie in Abschnitt I, S. 605 ff. benutzen, um einen Ansatz zur Bestimmung aller dieser Gruppen zu geben. Wir wollen das jedoch unterlassen und wollen in den beiden nächsten Paragraphen nur noch einen besonderen Fall erledigen, der allerdings von grosser Wichtigkeit ist.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{125}

Combiniren wir die charakteristische Function zweiter Stufe:
\[
Z = z - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu + \cdots
\]
mit der charakteristischen Function $m$-ter Stufe:
\[
W = w^{(m)}(x, y, z) + \cdots,
\]
wo $w^{(m)}$ eine ganze Function $m$-ter Stufe bezeichnet, so ergiebt sich:
\begin{align*}
\{ Z W \} &= \left\{ z - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu,\; w^{(m)} \right\} + \cdots \\
&= - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu \left( \frac{\partial w^{(m)}}{\partial x_\nu} + y_\nu \frac{\partial w^{(m)}}{\partial z} \right) - \\
&\quad - \frac{1}{2} \sum_{1}^{n}{}^{\nu} y_\nu \frac{\partial w^{(m)}}{\partial y_\nu} + w^{(m)} - \\
&\quad - \left( z - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu \right) \frac{\partial w^{(m)}}{\partial z} + \cdots
\end{align*}
oder mit Benutzung der Relation:
\[
\sum_{1}^{n}{}^{\nu} \left( x_\nu \frac{\partial w^{(m)}}{\partial x_\nu} + y_\nu \frac{\partial w^{(m)}}{\partial y_\nu} \right) + 2 z \frac{\partial w^{(m)}}{\partial z} = m \mathbin{.} w^{(m)}
\]
einfach:
\Folio{546}{Kapitel 26}{lie-II-later}{\PrintNumber{546}{546}}\[
\{ Z W \} = \frac{2 - m}{2} \cdot w^{(m)}(x, y, z) + \cdots,
\]
wo die weggelassenen Glieder von der $(m + 1)$-ten und von höherer Stufe sind. Es gilt also der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{26}{1} \textit{Combinirt man die charakteristische Function:}
\[
Z = z - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu + \cdots
\]
\textit{mit einer charakteristischen Function $W$, welche in den $x, y, z$ von der $m$-ten Stufe ist, so wird die entstehende charakteristische Function $\{Z W\}$ wieder von der $m$-ten Stufe\Sic{2-K154} in den $x, y, z$ und zwar ergeben sich ihre Glieder $m$-ter Stufe aus den Gliedern $m$-ter Stufe von $W$ durch Multiplication mit $\frac{1}{2}(2 - m)$.}

Den vorstehenden Satz wollen wir jetzt auf gewisse Gruppen von Berührungstransformationen anwenden.

Es sei:
\begin{gather*}
W_{i_\varkappa}^{(\varkappa)} = w_{i_\varkappa}^{(\varkappa)}(x, y, z) + \cdots \\
\range{\varkappa = 0, 1 \cdots s;\; i_\varkappa = 1 \cdots m_\varkappa}
\end{gather*}
irgend eine $(m_0 + m_1 + \cdots + m_s)$-gliedrige Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$, welche für jedes $\varkappa \leqq s$ gerade $m_\varkappa$ charakteristische Functionen: $W_1^{(\varkappa)} \allowbreak{}\cdots W_{m_\varkappa}^{(\varkappa)}$ von $\varkappa$-ter Stufe enthält, aus denen sich keine Function von $(\varkappa + 1)$-ter oder höherer Stufe linear ableiten lässt. Dabei setzen wir nicht gerade voraus, dass die Zahlen $m_0,\allowbreak{} m_1 \allowbreak{}\cdots m_{s-1}$ alle von Null verschieden sind, während $m_s$ natürlich nicht verschwinden darf. Dagegen wollen wir annehmen, dass unter den $m_2$ charakteristischen Functionen zweiter Stufe in unsrer Gruppe eine Function von der Gestalt:
\[
Z = z - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu + \cdots
\]
vorhanden ist.

Unter den gemachten Voraussetzungen bestehen zwischen $Z$ und den charakteristischen Functionen $s$-ter Stufe: $W_1^{(s)} \allowbreak{}\cdots W_{m_s}^{(s)}$ Relationen von der Gestalt:
\hypertarget{lie-tg-II-de-Kap-26-Eq-22}{}
\begin{equation}\tag{22}
\left\{ Z W_j^{(s)} \right\} = \frac{2 - s}{2} \cdot W_j^{(s)} \range{j = 1 \cdots m_s}.
\end{equation}
Ferner bestehen zwischen $Z$ und den charakteristischen Functionen $(s - 1)$-ter Stufe: $W_1^{(s-1)} \allowbreak{}\cdots W_{m_{s-1}}^{(s-1)}$ Relationen von der Gestalt:
\Folio{547}{Kapitel 26}{lie-II-later}{\PrintNumber{547}{547}}\[
\left\{ Z W_j^{(s-1)} \right\} = \frac{3 - s}{2} \cdot W_j^{(s-1)} + \sum_{1}^{m_s}{}^{\tau} C_{j\tau} W_\tau^{(s)}
\]
oder, wenn wir setzen:
\[
\mathfrak{W}_j^{(s-1)} = W_j^{(s-1)} + \sum_{1}^{m_s}{}^{\tau} \lambda_{j\tau} W_\tau^{(s)},
\]
die nachstehenden:
\[
\left\{ Z \mathfrak{W}_j^{(s-1)} \right\} = \frac{3 - s}{2} \cdot \mathfrak{W}_j^{(s-1)} + \sum_{1}^{m_s}{}^{\tau} \left( C_{j\tau} - \frac{1}{2} \lambda_{j\tau} \right) W_\tau^{(s)};
\]
wählen wir daher $\lambda_{j\tau} = 2 C_{j\tau}$ und schreiben wir für $\mathfrak{W}_j^{(s-1)}$ wieder $W_j^{(s-1)}$, so haben wir einfach:
\[
\left\{ Z W_j^{(s-1)} \right\} = \frac{3 - s}{2} W_j^{(s-1)} \range{j = 1 \cdots m_{s-1}}.
\]
Hiermit sind alle charakteristischen Functionen $(s - 1)$-ter Stufe in unsrer Gruppe normirt (vgl. Abschnitt I, S. 610).

In derselben Weise können wir die charakteristischen Functionen $(s - 2)$-ter Stufe normiren, setzen wir nämlich:
\begin{gather*}
\mathfrak{W}_j^{(s-2)} = W_j^{(s-2)} + \sum_{1}^{m_{s-1}}{}^{\tau} \mathsf{K}_{j\tau} W_\tau^{(s-1)} + \sum_{1}^{m_s}{}^{\tau} \Lambda_{j\tau} W_\tau^{(s)} \\
\range{j = 1 \cdots m_{s-2}},
\end{gather*}
verfügen wir über die $\mathsf{K}$ und $\Lambda$ in geeigneter Weise und schreiben wir zuletzt wieder $W_j^{(s-2)}$ für $\mathfrak{W}_j^{(s-2)}$, so erhalten wir:
\[
\left\{ Z W_j^{(s-2)} \right\} = \frac{4 - s}{2} W_j^{(s-2)} \range{j = 1 \cdots m_{s-2}}.
\]

Fahren wir in dieser Weise fort, so gelangen wir schliesslich soweit, dass alle charakteristischen Functionen unsrer Gruppe normirt sind, mit alleiniger Ausnahme der Function $Z$ selbst, und dass Relationen von der einfachen Form:
\hypertarget{lie-tg-II-de-Kap-26-Eq-23}{}
\begin{equation}\tag{23}
\begin{gathered}
\left\{ Z W_{i_\varkappa}^{(\varkappa)} \right\} = \frac{2 - \varkappa}{2} W_{i_\varkappa}^{(\varkappa)} \\
\range{\varkappa = 0, 1 \cdots s;\; i_\varkappa = 1 \cdots m_\varkappa}
\end{gathered}
\end{equation}
bestehen.

Andrerseits sind nun irgend zwei charakteristische Functionen: $W_{i_\varkappa}^{(\varkappa)}$ und $W_{j_l}^{(l)}$ unsrer Gruppe durch eine Relation von der Gestalt:
\Folio{548}{Kapitel 26}{lie-II-later}{\PrintNumber{548}{548}}
\hypertarget{lie-tg-II-de-Kap-26-Eq-24}{}
\begin{equation}\tag{24}
\left\{
\begin{gathered}
\begin{aligned}
\{ W_{i_\varkappa}^{(\varkappa)} W_{j_l}^{(l)} \} &= \sum_{1}^{m_{\varkappa+l-2}}{}^{\tau} c_{i_\varkappa j_l \tau} W_{\tau}^{(\varkappa+l-2)} + \\
&\quad + \sum_{\varkappa+l-1}^{s}{}^{\pi} \sum_{\tau_\pi}^{1 \cdots m_\pi} C_{i_\varkappa j_l \tau_\pi}^{(\pi)} W_{\tau_\pi}^{(\pi)}
\end{aligned} \\
\range{i_\varkappa = 1 \cdots m_\varkappa;\; j_l = 1 \cdots m_l;\; \varkappa, l = 0,\; 1 \cdots s}
\end{gathered}
\right.
\end{equation}
verknüpft, in welcher die $c_{i_\varkappa j_l \tau}$ durch die Glieder niedrigster Stufe von $W_{i_\varkappa}^{(\varkappa)}$ und $W_{j_l}^{(l)}$ vollständig bestimmt sind und jedesmal verschwinden, sobald $\varkappa + l - 2 > s$ oder $< 0$ ist. Um auch die $C$ zu finden, bilden wir die Identität:
\[
\Bigl\{ Z \bigl\{ W_{i_\varkappa}^{(\varkappa)} W_{j_l}^{(l)} \bigr\} \Bigr\} + \Bigl\{ W_{i_\varkappa}^{(\varkappa)} \bigl\{ W_{j_l}^{(l)} Z \bigr\} \Bigr\} + \Bigl\{ W_{j_l}^{(l)} \bigl\{ Z W_{i_\varkappa}^{(\varkappa)} \bigr\} \Bigr\} = 0,
\]
welche bei Benutzung der Relationen \hyperlink{lie-tg-II-de-Kap-26-Eq-23}{(23)} die Form:
\[
\Bigl\{ Z \bigl\{ W_{i_\varkappa}^{(\varkappa)} W_{j_l}^{(l)} \bigr\} \Bigr\} = \frac{4 - \varkappa - l}{2} \bigl\{ W_{i_\varkappa}^{(\varkappa)} W_{j_l}^{(l)} \bigr\}
\]
annimmt. Setzen wir in diese Identität an Stelle von $\{ W_{i_\varkappa}^{(\varkappa)} W_{j_l}^{(l)} \}$ den Ausdruck \hyperlink{lie-tg-II-de-Kap-26-Eq-24}{(24)} ein, so bekommen wir nach Fortlassung der sich weghebenden Glieder mit $W_{\tau}^{(\varkappa+l-2)}$ die Relation:
\[
\sum_{\varkappa+l-1}^{s}{}^{\pi} \sum_{\tau_\pi}^{1 \cdots m_\pi} \frac{2 - \pi}{2} \cdot C_{i_\varkappa j_l \tau_\pi}^{(\pi)} W_{\tau_\pi}^{(\pi)} = \frac{4 - \varkappa - l}{2} \sum_{\varkappa+l-1}^{s}{}^{\pi} \sum_{\tau_\pi}^{1 \cdots m_\pi} C_{i_\varkappa j_l \tau_\pi}^{(\pi)} W_{\tau_\pi}^{(\pi)},
\]
welche sich in die folgenden zerlegt:
\begin{gather*}
(2 + \pi - \varkappa - l) C_{i_\varkappa j_l \tau_\pi}^{(\pi)} = 0 \\
\range{\pi = \varkappa + l - 1,\; \varkappa + l,\; \cdots s},
\end{gather*}
es müssen also die $C$ sämmtlich verschwinden.

Um dieses Ergebniss bequem aussprechen zu können, wollen wir darauf aufmerksam machen, dass zu jeder Berührungstransformationsgruppe:
\begin{gather*}
W_{i_\varkappa}^{(\varkappa)} = w_{i_\varkappa}^{(\varkappa)}(x, y, z) + \cdots \\
\range{\varkappa = 0,\; 1 \cdots s;\; i_\varkappa = 1 \cdots m_\varkappa}
\end{gather*}
eine ebensovielgliedrige verkürzte Berührungstransformationsgruppe:
\begin{gather*}
\overline{W}_{i_\varkappa}^{(\varkappa)} = w_{i_\varkappa}^{(\varkappa)}(x, y, z) \\
\range{\varkappa = 0,\; 1 \cdots s;\; i_\varkappa = 1 \cdots m_\varkappa}
\end{gather*}
gehört, deren charakteristische Functionen $\varkappa$-ter Stufe aus den $m_\varkappa$ Functionen $\varkappa$-ter Stufe: $W_{i_\varkappa}^{(\varkappa)}$ dadurch entstehen, dass man alle Glieder
\Folio{549}{Kapitel 26}{lie-II-later}{\PrintNumber{549}{549}}$(\varkappa + 1)$-ter und höherer Stufe weglässt. Wenn wir das berücksichtigen, können wir sagen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-de}{26}{2} \textit{Enthält eine $(m_0 + m_1 + \cdots + m_s)$-gliedrige Berührungstransformationsgruppe des Raumes $z$, $x_1 \cdots x_n$ für jedes $\varkappa \leqq s$ gerade $m_\varkappa$ charakteristische Functionen $\varkappa$-ter Stufe:}
\[
W_{i_\varkappa}^{(\varkappa)} = w_{i_\varkappa}^{(\varkappa)}(x, y, z) + \cdots \range{i_\varkappa = 1 \cdots m_\varkappa},
\]
\textit{aus denen sich keine Function von $(\varkappa + 1)$-ter oder höherer Stufe linear ableiten lässt, und enthält sie insbesondere eine charakteristische Function zweiter Stufe von der Form:}
\[
Z = z - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu + \cdots,
\]
\textit{so ist sie gleichzusammengesetzt mit der verkürzten Berührungstransformationsgruppe:}
\begin{gather*}
\overline{W}_{i_\varkappa}^{(\varkappa)} = w_{i_\varkappa}^{(\varkappa)}(x, y, z) \\
\range{\varkappa = 0,\; 1 \cdots s;\; i_\varkappa = 1 \cdots m_\varkappa},
\end{gather*}
\textit{deren charakteristische Functionen $\varkappa$-ter Stufe $\overline{W}_{i_\varkappa}^{(\varkappa)}$ aus den Functionen $W_{i_\varkappa}^{(\varkappa)}$ durch Fortlassung aller Glieder $(\varkappa + 1)$-ter und höherer Stufe entstehen; zugleich ist es stets möglich, die charakteristischen Functionen $W_{i_\varkappa}^{(\varkappa)}$ so zu normiren, dass zwischen den $W_{i_\varkappa}^{(\varkappa)}$ dieselben Beziehungen:}
\begin{gather*}
\{ W_{i_\varkappa}^{(\varkappa)} W_{j_l}^{(l)} \} = \sum_{1}^{m_{\varkappa+l-2}}{}^{\tau} c_{i_\varkappa j_l \tau} W_{\tau}^{(\varkappa+l-2)} \\
\range{\varkappa, l = 0,\; 1 \cdots s;\; i_\varkappa = 1 \cdots m_\varkappa;\; j_l = 1 \cdots m_l}
\end{gather*}
\textit{mit denselben Constanten bestehen, wie zwischen den $\overline{W}_{i_\varkappa}^{(\varkappa)}$:}
\begin{gather*}
\{ \overline{W}_{i_\varkappa}^{(\varkappa)} \overline{W}_{j_l}^{(l)} \} = \sum_{1}^{m_{\varkappa+l-2}}{}^{\tau} c_{i_\varkappa j_l \tau} \overline{W}_{\tau}^{(\varkappa+l-2)} \\
\range{\varkappa, l = 0,\; 1 \cdots s;\; i_\varkappa = 1 \cdots m_\varkappa;\; j_l = 1 \cdots m_l}.
\end{gather*}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-II-de}{126}

Die Ergebnisse des vorigen Paragraphen wollen wir jetzt auf den besonderen Fall anwenden, dass die betreffende Berührungstransformationsgruppe des Raumes $z$, $x_1 \cdots x_n$ als Gruppe von Punkttransformationen des Raumes $x_1 \cdots x_n$, $y_1 \cdots y_n$, $z$ transitiv ist.

Wir betrachten also jetzt eine $(2n + 1 + m_2 + \cdots + m_s)$-gliedrige Berührungstransformationsgruppe, welche $2n + 1$ charakteristische Functionen nullter und erster Stufe von der Form:
\Folio{550}{Kapitel 26}{lie-II-later}{\PrintNumber{550}{550}}
\begin{gather*}
N = 1 + \cdots, \quad X_i = x_i + \cdots, \quad Y_i = y_i + \cdots \\
\range{i = 1 \cdots n}
\end{gather*}
enthält und ausserdem noch für jedes $\varkappa$, das der Bedingung: $2 \leqq \varkappa \leqq s$ genügt, gerade $m_\varkappa$ charakteristische Functionen $\varkappa$-ter Stufe:
\[
W_{i_\varkappa}^{(\varkappa)} = w_{i_\varkappa}^{(\varkappa)}(x, y, z) + \cdots \range{i_\varkappa = 1 \cdots m_\varkappa},
\]
aus denen sich keine Function $(\varkappa + 1)$-ter oder höherer Stufe linear ableiten lässt. Insbesondere setzen wir natürlich voraus, dass es unter den charakteristischen Functionen zweiter Stufe unsrer Gruppe eine von der Form:
\[
Z = z - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu + \cdots
\]
giebt. Erwähnt mag auch werden, dass die Zahlen $m_2$, $m_3 \cdots m_s$ sämmtlich von Null verschieden sind (vgl. \mbox{\hyperlink{lie-tg-II-de-S-540}{S.~540}} f.).

Auf Grund der Entwickelungen des vorigen Paragraphen wollen wir uns von vornherein die charakteristischen Functionen $N$, $X_i$, $Y_i$, $W_{i_\varkappa}^{(\varkappa)}$ unsrer Gruppe so normirt denken, dass zwischen ihnen genau dieselben Beziehungen bestehen, wie zwischen den charakteristischen Functionen:
\begin{gather*}
\overline{N} = 1, \quad \overline{X}_i = x_i, \quad \overline{Y}_i = y_i \\
\overline{W}_{i_\varkappa}^{(\varkappa)} = w_{i_\varkappa}^{(\varkappa)}(x, y, z) \\
\range{i = 1 \cdots n,\; \varkappa = 2 \cdots s;\; i_\varkappa = 1 \cdots m_\varkappa}
\end{gather*}
der zugehörigen verkürzten Berührungstransformationsgruppe. Es werden demnach die $2n + 2$ charakteristischen Functionen:
\hypertarget{lie-tg-II-de-Kap-26-Eq-25}{}
\begin{equation}\tag{25}
\left\{
\begin{gathered}
N = 1 + \cdots, \quad X_i = x_i + \cdots, \quad Y_i = y_i + \cdots \\
Z = z - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu + \cdots \\
\range{i = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
für sich genommen eine $(2n + 2)$-gliedrige Berührungstransformationsgruppe bestimmen, deren Zusammensetzung durch die Relationen:
\hypertarget{lie-tg-II-de-Kap-26-Eq-26}{}
\begin{equation}\tag{26}
\left\{
\begin{gathered}
\{ X_i X_\varkappa \} = 0, \quad \{ Y_i X_\varkappa \} = \varepsilon_{i\varkappa} N, \quad \{ Y_i Y_\varkappa \} = 0 \\
\{ N X_i \} = 0, \quad \{ N Y_i \} = 0 \\
\{ Z N \} = N, \quad \{ Z X_i \} = \frac{1}{2} X_i, \quad \{ Z Y_i \} = \frac{1}{2} Y_i \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
dargestellt wird.

Wir schreiben jetzt die Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-26-Eq-25}{(25)} nach Anleitung von \mbox{\hyperlink{lie-tg-II-de-S-273}{S.~273}}, Satz 10 als eine Gruppe von homogenen
\Folio{551}{Kapitel 26}{lie-II-later}{\PrintNumber{551}{551}}Berührungstransformationen in den $2n + 2$ Veränderlichen: $\mathfrak{x}_1 \allowbreak{}\cdots \mathfrak{x}_{n+1}$, $\mathfrak{p}_1 \allowbreak{}\cdots \mathfrak{p}_{n+1}$, wir setzen also:
\hypertarget{lie-tg-II-de-Kap-26-Eq-27}{}
\begin{equation}\tag{27}
\left\{
\begin{aligned}
x_1 &= \mathfrak{x}_1, \cdots x_n = \mathfrak{x}_n, \quad z = \mathfrak{x}_{n+1} \\
y_1 &= - \frac{\mathfrak{p}_1}{\mathfrak{p}_{n+1}}, \cdots y_n = - \frac{\mathfrak{p}_n}{\mathfrak{p}_{n+1}}
\end{aligned}
\right.
\end{equation}
und multipliciren ausserdem noch jede einzelne der charakteristischen Functionen \hyperlink{lie-tg-II-de-Kap-26-Eq-25}{(25)} mit: $- \mathfrak{p}_{n+1}$. Auf diese Weise erhalten wir die $(2n + 2)$-gliedrige homogene Berührungstransformationsgruppe:
\hypertarget{lie-tg-II-de-Kap-26-Eq-25p}{}
\begin{equation}\tag{25$'$}
\left\{
\begin{gathered}
\begin{aligned}
\mathfrak{X}_i(\mathfrak{x}, \mathfrak{p}) &= - \mathfrak{p}_{n+1} X_i, & \quad &\mathfrak{X}_{n+1}(\mathfrak{x}, \mathfrak{p}) = - \mathfrak{p}_{n+1} Z \\
\mathfrak{P}_i(\mathfrak{x}, \mathfrak{p}) &= - \mathfrak{p}_{n+1} Y_i, & \quad &\mathfrak{P}_{n+1} = - \mathfrak{p}_{n+1} N
\end{aligned} \\
\range{i = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
deren Zusammensetzung nach den Entwickelungen der \hyperlink{lie-tg-II-de-S-274}{SS. 274} und \hyperlink{lie-tg-II-de-S-275}{275} durch die Relationen:
\hypertarget{lie-tg-II-de-Kap-26-Eq-26p}{}
\begin{equation}\tag{26$'$}
\left\{
\begin{gathered}
(\mathfrak{X}_i \mathfrak{X}_\varkappa)_{\mathfrak{x}\mathfrak{p}} = 0, \quad (\mathfrak{P}_i \mathfrak{X}_\varkappa)_{\mathfrak{x}\mathfrak{p}} = \varepsilon_{i\varkappa} \mathfrak{P}_{n+1}, \quad (\mathfrak{P}_i \mathfrak{P}_\varkappa)_{\mathfrak{x}\mathfrak{p}} = 0 \\
(\mathfrak{P}_{n+1} \mathfrak{X}_i)_{\mathfrak{x}\mathfrak{p}} = 0, \quad (\mathfrak{P}_{n+1} \mathfrak{P}_i)_{\mathfrak{x}\mathfrak{p}} = 0 \\
(\mathfrak{X}_{n+1} \mathfrak{P}_{n+1})_{\mathfrak{x}\mathfrak{p}} = \mathfrak{P}_{n+1}, \quad (\mathfrak{X}_{n+1} \mathfrak{X}_i)_{\mathfrak{x}\mathfrak{p}} = \frac{1}{2} \mathfrak{X}_i, \quad (\mathfrak{X}_{n+1} \mathfrak{P}_i)_{\mathfrak{x}\mathfrak{p}} = \frac{1}{2} \mathfrak{P}_i \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
definirt ist. Man beachte nun, dass die $2n + 2$ Functionen:
\begin{gather*}
\mathfrak{X}_i' = - \mathfrak{x}_i' \mathfrak{p}_{n+1}', \quad \mathfrak{X}_{n+1}' = - \mathfrak{x}_{n+1}' \mathfrak{p}_{n+1}' - \frac{1}{2} \sum_{1}^{n}{}^{\nu} \mathfrak{x}_\nu' \mathfrak{p}_\nu' \\
\mathfrak{P}_i' = \mathfrak{p}_i', \quad \mathfrak{P}_{n+1}' = - \mathfrak{p}_{n+1}' \\
\range{i = 1 \cdots n}
\end{gather*}
ihrerseits Relationen von der Form:
\hypertarget{lie-tg-II-de-Kap-26-Eq-26pp}{}
\begin{equation}\tag{26$''$}
\left\{
\begin{gathered}
(\mathfrak{X}_i' \mathfrak{X}_\varkappa')_{\mathfrak{x}'\mathfrak{p}'} = 0, \quad (\mathfrak{P}_i' \mathfrak{X}_\varkappa')_{\mathfrak{x}'\mathfrak{p}'} = \varepsilon_{i\varkappa} \mathfrak{P}_{n+1}', \quad (\mathfrak{P}_i' \mathfrak{P}_\varkappa')_{\mathfrak{x}'\mathfrak{p}'} = 0 \\
(\mathfrak{P}_{n+1}' \mathfrak{X}_i')_{\mathfrak{x}'\mathfrak{p}'} = 0, \quad (\mathfrak{P}_{n+1}' \mathfrak{P}_i')_{\mathfrak{x}'\mathfrak{p}'} = 0 \\
(\mathfrak{X}_{n+1}' \mathfrak{P}_{n+1}')_{\mathfrak{x}'\mathfrak{p}'} = \mathfrak{P}_{n+1}', \quad (\mathfrak{X}_{n+1}' \mathfrak{X}_i')_{\mathfrak{x}'\mathfrak{p}'} = \frac{1}{2} \mathfrak{X}_i', \quad (\mathfrak{X}_{n+1}' \mathfrak{P}_i')_{\mathfrak{x}'\mathfrak{p}'} = \frac{1}{2} \mathfrak{P}_i' \\
\range{i, \varkappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
erfüllen und demnach auch eine $(2n + 2)$-gliedrige homogene Berührungstransformationsgruppe bestimmen. Man beachte ferner, dass sowohl $\mathfrak{X}_1 \allowbreak{}\cdots \mathfrak{X}_{n+1}$, $\mathfrak{P}_1 \allowbreak{}\cdots \mathfrak{P}_{n+1}$ unabhängige Functionen der $\mathfrak{x},\allowbreak{} \mathfrak{p}$ sind, als auch $\mathfrak{X}_1' \allowbreak{}\cdots \mathfrak{X}_{n+1}'$, $\mathfrak{P}_1' \allowbreak{}\cdots \mathfrak{P}_{n+1}'$ unabhängige Functionen der $\mathfrak{x}',\allowbreak{} \mathfrak{p}'$. Hieraus folgt sofort (s. \mbox{\hyperlink{lie-tg-II-de-Thm-52}{Theorem~52}}, \mbox{\hyperlink{lie-tg-II-de-S-311}{S.~311}}), dass es zwischen den Veränderlichen $\mathfrak{x},\allowbreak{} \mathfrak{p}$ und $\mathfrak{x}',\allowbreak{} \mathfrak{p}'$ eine homogene Berührungstransformation giebt, welche $\mathfrak{X}_1 \allowbreak{}\cdots \mathfrak{X}_{n+1}$, $\mathfrak{P}_1 \allowbreak{}\cdots \mathfrak{P}_{n+1}$ bezüglich in $\mathfrak{X}_1' \allowbreak{}\cdots \mathfrak{X}_{n+1}'$, $\mathfrak{P}_1' \allowbreak{}\cdots \mathfrak{P}_{n+1}'$ überführt. Diese homogene Berührungstransformation ist augenscheinlich durch die $2n + 2$ Gleichungen:
\hypertarget{lie-tg-II-de-Kap-26-Eq-28}{}
\begin{equation}\tag{28}
\left\{
\begin{aligned}
\mathfrak{X}_1' &= \mathfrak{X}_1, \cdots \mathfrak{X}_{n+1}' = \mathfrak{X}_{n+1} \\
\mathfrak{P}_1' &= \mathfrak{P}_1, \cdots \mathfrak{P}_{n+1}' = \mathfrak{P}_{n+1}
\end{aligned}
\right.
\end{equation}
\Folio{552}{Kapitel 26}{lie-II-later}{\PrintNumber{552}{552}}vollständig bestimmt, denn dieselben lassen sich sowohl nach den $\mathfrak{x}',\allowbreak{} \mathfrak{p}'$ als nach den $\mathfrak{x},\allowbreak{} \mathfrak{p}$ auflösen.

Um die homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-28}{(28)} als eine Berührungstransformation des Raumes $z$, $x_1 \cdots x_n$ zu schreiben, müssen wir (vgl. \mbox{\hyperlink{lie-tg-II-de-S-139}{S.~139}} ff.) vermöge der Gleichungen \hyperlink{lie-tg-II-de-Kap-26-Eq-27}{(27)} und der Gleichungen:
\begin{gather*}
\mathfrak{x}_1' = x_1', \cdots \mathfrak{x}_n' = x_n', \quad \mathfrak{x}_{n+1}' = z' \\
- \frac{\mathfrak{p}_1'}{\mathfrak{p}_{n+1}'} = y_1', \cdots - \frac{\mathfrak{p}_n'}{\mathfrak{p}_{n+1}'} = y_n'
\end{gather*}
an Stelle der $\mathfrak{x}$, $\mathfrak{p}$, $\mathfrak{x}'$, $\mathfrak{p}'$ die Veränderlichen $z$, $x$, $y$, $z'$, $x'$, $y'$ einführen, dann bekommen wir aus den Gleichungen \hyperlink{lie-tg-II-de-Kap-26-Eq-28}{(28)} die nachstehenden:
\begin{gather*}
x_i' = \frac{X_i}{N}, \quad y_i' = \frac{Y_i}{N}, \quad z' - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu' y_\nu' = \frac{Z}{N} \\
\range{i = 1 \cdots n},
\end{gather*}
welche sich unmittelbar nach $x_1' \cdots x_n'$, $z'$, $y_1' \cdots y_n'$ auflösen lassen:
\hypertarget{lie-tg-II-de-Kap-26-Eq-29}{}
\begin{equation}\tag{29}
\left\{
\begin{gathered}
x_1' = \frac{X_1}{N}, \cdots x_n' = \frac{X_n}{N}, \quad z' = \frac{Z}{N} + \frac{1}{2} \sum_{1}^{n}{}^{\nu} \frac{X_\nu}{N} \frac{Y_\nu}{N} \\
y_1' = \frac{Y_1}{N}, \cdots y_n' = \frac{Y_n}{N}.
\end{gathered}
\right.
\end{equation}
Die Gleichungen \hyperlink{lie-tg-II-de-Kap-26-Eq-29}{(29)} stellen natürlich eine Berührungstransformation des Raumes $z$, $x_1 \cdots x_n$ dar und zwar besteht vermöge ihrer augenscheinlich die Relation:
\[
dz' - \sum_{1}^{n}{}^{\nu} y_\nu' dx_\nu' = \frac{1}{N} \left( dz - \sum_{1}^{n}{}^{\nu} y_\nu dx_\nu \right).
\]

Es folgt aus dem vorhin über die homogene Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-28}{(28)} Gesagten und ist auch unmittelbar ersichtlich, dass die $(2n + 2)$-gliedrige Berührungstransformationsgruppe \hyperlink{lie-tg-II-de-Kap-26-Eq-25}{(25)} bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-29}{(29)} die einfache Form:
\hypertarget{lie-tg-II-de-Kap-26-Eq-30}{}
\begin{equation}\tag{30}
\left\{
\begin{gathered}
\overline{N} = 1, \quad \overline{X}_i = x_i', \quad \overline{Y}_i = y_i' \\
\overline{Z} = z' - \frac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu' y_\nu' \\
\range{i = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
erhält. Nunmehr muss noch untersucht werden, wie sich die übrigen charakteristischen Functionen $V_{i_\varkappa}^{(\varkappa)}$\Sic{2-K155} unsrer Gruppe bei der Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-29}{(29)} verhalten.

Wir bemerken zunächst, dass die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-29}{(29)} die einfache Form:
\Folio{553}{Kapitel 26}{lie-II-later}{\PrintNumber{553}{553}}
\begin{gather*}
x_i' = x_i + \cdots, \quad y_i' = y_i + \cdots, \quad z' = z + \cdots \\
\range{i = 1 \cdots n}
\end{gather*}
besitzt, wo auf der rechten Seite die weggelassenen Glieder stets von höherer Stufe in den $x, y, z$ sind als die geschriebenen. Es werden demnach auch umgekehrt die $x, y, z$ gewöhnliche Potenzreihen der $x', y', z'$ und zwar:
\begin{gather*}
x_i = x_i' + \cdots, \quad y_i = y_i' + \cdots, \quad z = z' + \cdots \\
\range{i = 1 \cdots n}.
\end{gather*}
Führen wir nun die Berührungstransformation \hyperlink{lie-tg-II-de-Kap-26-Eq-29}{(29)} auf die charakteristische Function $\varkappa$-ter Stufe:
\[
V_{i_\varkappa}^{(\varkappa)} = v_{i_\varkappa}^{(\varkappa)}(x, y, z) + \cdots
\]
aus, so erhalten wir nach \mbox{\hyperlink{lie-tg-II-de-S-528}{S.~528}} ff. eine charakteristische Function von der Form:
\[
\overline{V}_{i_\varkappa}^{(\varkappa)} = \frac{1}{N} V_{i_\varkappa}^{(\varkappa)} = v_{i_\varkappa}^{(\varkappa)}(x, y, z) + \cdots,
\]
wo die weggelassenen Glieder von $(\varkappa + 1)$-ter oder höherer Stufe in den $x, y, z$ sind. Augenscheinlich wird $\overline{V}_{i_\varkappa}^{(\varkappa)}$ auch in den $x', y', z'$ von der $\varkappa$-ten Stufe und erhält einfach die Gestalt:
\[
\overline{V}_{i_\varkappa}^{(\varkappa)} = v_{i_\varkappa}^{(\varkappa)}(x', y', z') + \cdots,
\]
wo die weggelassenen Glieder von $(\varkappa + 1)$-ter und höherer Stufe in den $x', y', z'$ sind.

Schliesslich ist noch zu beachten, dass zwischen $Z$ und $V_{i_\varkappa}^{(\varkappa)}$ eine Relation von der Form:
\[
\left\{ Z V_{i_\varkappa}^{(\varkappa)} \right\}_{x,y,z} = \frac{2 - \varkappa}{2} V_{i_\varkappa}^{(\varkappa)}
\]
besteht, zwischen $\overline{Z}$ und $\overline{V}_{i_\varkappa}^{(\varkappa)}$ wird daher (vgl. \mbox{\hyperlink{lie-tg-II-de-S-537}{S.~537}} f.) eine Relation von der entsprechenden Form:
\[
\left\{ \overline{Z}\, \overline{V}_{i_\varkappa}^{(\varkappa)} \right\}_{x',y',z'} = \frac{2 - \varkappa}{2} \overline{V}_{i_\varkappa}^{(\varkappa)}
\]
bestehen. Hieraus ergiebt sich wegen der Form von $\overline{Z}$, dass in der Reihenentwickelung von $\overline{V}_{i_\varkappa}^{(\varkappa)}$ kein Glied von $(\varkappa + 1)$-ter oder höherer Stufe in den $x', y', z'$ vorkommen kann, dass $\overline{V}_{i_\varkappa}^{(\varkappa)}$ vielmehr eine ganze Function $\varkappa$-ter Stufe der $x', y', z'$ sein muss:
\begin{gather*}
\overline{V}_{i_\varkappa}^{(\varkappa)} = v_{i_\varkappa}^{(\varkappa)}(x', y', z') \\
\range{\varkappa = 2 \cdots s;\; i_\varkappa = 1 \cdots m_\varkappa}.
\end{gather*}

\Folio{554}{Kapitel 26}{lie-II-later}{\PrintNumber{554}{554}}
Damit haben wir das wichtige

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-de}{86} \gesperrt{\textit{Es sei $G$ eine endliche continuirliche Berührungstransformationsgruppe des Raumes $z, x_1 \cdots x_n$ und zwar eine, die als Gruppe von Punkttransformationen des Raumes $x_1 \allowbreak{}\cdots x_n,\; y_1 \allowbreak{}\cdots y_n,\; z$ transitiv ist, $G$ enthalte also in der Umgebung des Werthsystems $x_i = y_i = z = 0$ von allgemeiner Lage $2n + 1$ charakteristische Functionen nullter und erster Stufe von der Form:}}
\begin{gather*}
N = 1 + \cdots, \quad X_i = x_i + \cdots, \quad Y_i = y_i + \cdots \\
\range{i = 1 \cdots n}
\end{gather*}
\gesperrt{\textit{und ausserdem noch für jedes $\varkappa$, welches der Bedingung $2 \leqq \varkappa \leqq s$ genügt, gerade $m_\varkappa > 0$ charakteristische Functionen $\varkappa$-ter Stufe von der Form:}}
\[
V_{i_\varkappa}^{(\varkappa)} = v_{i_\varkappa}^{(\varkappa)}(x, y, z) + \cdots \range{i_\varkappa = 1 \cdots m},
\Sic{2-K156}\]
\gesperrt{\textit{aus denen sich keine Function von $(\varkappa + 1)$-ter oder höherer Stufe linear ableiten lässt. Hierbei bezeichnet $v_{i_\varkappa}^{(\varkappa)}$ eine ganze Function $\varkappa$-ter Stufe von den $x, y, z$, die weggelassenen Glieder sind von $(\varkappa + 1)$-ter oder höherer Stufe; die Summe $2n + 1 + m_2 + \cdots + m_s$ ist die Gliederzahl der Gruppe $G$. Enthält nun $G$ unter seinen charakteristischen Functionen zweiter Stufe insbesondere eine von der Form:}}
\[
Z = z - \tfrac{1}{2} \sum_{1}^{n}{}^{\nu} x_\nu y_\nu + \cdots,
\]
\gesperrt{\textit{so ist es durch eine Berührungstransformation des Raumes $z, x_1 \cdots x_n$ mit der verkürzten Berührungstransformationsgruppe:}}
\begin{gather*}
N = 1, \quad \overline{X}_i = x_i, \quad \overline{Y}_i = y_i \\
\overline{V}_{i_\varkappa}^{(\varkappa)} = v_{i_\varkappa}^{(\varkappa)}(x, y, z) \\
\range{i = 1 \cdots n;\; \varkappa = 2 \cdots s;\; i_\varkappa = 1 \cdots m_\varkappa}
\Sic{2-K157}\end{gather*}
\gesperrt{\textit{ähnlich, deren charakteristische Functionen $m$-ter Stufe aus den charakteristischen Functionen $m$-ter Stufe von $G$ durch Weglassung aller Glieder von $(m + 1)$-ter und höherer Stufe entstehen.}}

Auf Grund der Entwickelungen des gegenwärtigen Kapitels, namentlich mit Hülfe des vorstehenden Theorems würden sich die Untersuchungen des vorhergehenden Kapitels wesentlich vereinfachen lassen; wir wollen uns jedoch mit dem Hinweise hierauf begnügen. ---

\begin{center}
\rule{3cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-II-bilingual-lie-tg-II-de-S-[555]}]{Printed corrections}

\Folio{[555]}{Corrections}{lie-II-later}{\PrintNumber{[555]}{[555]}}
\begin{center}
{\large\gesperrt{Berichtigungen.}}\\[0.4em]
\rule{1.2cm}{0.4pt}
\end{center}

\begin{center}
\gesperrt{Zu Abschnitt I.}
\end{center}

\noindent S.~17, Z.~17 v.~u.: statt (1) lies: (2).

\noindent S.~159, Z.~14 v.~o.: statt $Z_m f$ und $m$-gliedrige lies: $Z_l f$ und $l$-gliedrige.

\noindent S.~193, Z.~9 v.~u. lies: $\dfrac{\partial f}{\partial x_j}$.

\noindent S.~241, Z.~11 v.~u. lies: Allgemeinen.

\noindent S.~252, Z.~8 v.~o.: statt $X_\varkappa f$ lies: $X'_\varkappa f$.

\noindent S.~291, Z.~18 v.~o. ist das Wort „offenbar“ zu tilgen.

\noindent S.~402, Z.~6 v.~u.: statt jetzt lies: da.

\noindent S.~552, Z.~16 v.~u.: statt doch lies: jedoch.

\noindent S.~606, Z.~4 v.~o.: statt $T_\varkappa^{(1)}$ lies: $T_j^{(1)}$.

\begin{center}
\gesperrt{Zu Abschnitt II.}
\end{center}

\noindent S.~\Go{lie-tg-II-de-S-25}{25}, Z.~11 v.~u.: statt Punkt lies: Fusspunkt.

\noindent S.~\Go{lie-tg-II-de-S-27}{27}, Z.~3 v.~o.: statt $\dfrac{\partial X}{\partial x}$ lies: $\dfrac{\partial X}{\partial y}$.

\noindent S.~\Go{lie-tg-II-de-S-96}{96} ist in der ersten Zeile der Formeln (18) hinzuzufügen: $= 0$.

\noindent S.~\Go{lie-tg-II-de-S-141}{141}, Z.~22 v.~o.: statt $\sigma(z, x, p)$ lies: $\varrho(z, x, p)$.

\noindent S.~\Go{lie-tg-II-de-S-177}{177}, Z.~2 v.~o. lies: transformationen.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

%% file: en.tex
\bookmark[level=0,dest=Lie-II-bilingual-lie-tg-II-en-S-I]{English AI translation}

\bookmark[level=1,dest={Lie-II-bilingual-lie-tg-II-en-S-I}]{Title}

\Folio{I}{Title}{lie-II-contents}{\PrintNumber{I}{I}\,\PrintNumber{II}{II}} \begin{center}
{\LARGE THEORY}\\[1.2\baselineskip]
{\small OF}\\[1.2\baselineskip]
{\LARGE TRANSFORMATION GROUPS}\\[1.5\baselineskip]
\rule{2.5cm}{0.4pt}\\[1.2\baselineskip]
{\large SECOND VOLUME}\\[1.2\baselineskip]
\rule{2.5cm}{0.4pt}\\[1.5\baselineskip]
{\normalsize WITH THE COLLABORATION OF \textsc{Prof.\ Dr.} FRIEDRICH ENGEL}\\[2\baselineskip]
{\small WRITTEN}\\[0.8\baselineskip]
{\footnotesize BY}\\[0.8\baselineskip]
{\large\textbf{SOPHUS LIE,}}\\[0.4\baselineskip]
{\scriptsize PROFESSOR OF GEOMETRY AT THE UNIVERSITY OF LEIPZIG}\\[3\baselineskip]
{\normalsize LEIPZIG}\\[0.6\baselineskip]
{\footnotesize PRINTED AND PUBLISHED BY B. G. TEUBNER}\\[0.4\baselineskip]
{\small 1890}
\end{center}

\clearpage

\bookmark[level=1,dest={Lie-II-bilingual-lie-tg-II-en-S-III}]{Preface}

\Folio{III}{Preface}{lie-II-contents}{\PrintNumber{III}{III}} \begin{center}
{\large Preface.}\\[0.4em]
\rule{1.2cm}{0.4pt}
\end{center}

The original plan was to bring out the second and third volumes of the Theorie der Transformationsgruppen as one (see p.~VII of the preface to the first volume); in the end, however, this proved impracticable, so the second now appears on its own. The third and last volume will not follow until later; it is to include a subject index to the entire work, and it will also give us an opportunity to take account of Schur's very important recent investigations.

This second volume contains the theory of contact transformations and of groups of such transformations. It is divided into five parts: the first two develop the concept and properties of contact transformations, the third deals with infinitesimal contact transformations, and the last two give the theory of finite continuous groups of contact transformations. The reader may also consult the introductions to the individual parts.

We have taken several steps to make the work as easy as possible for the reader to understand.

First of all, we should mention that the results of the first volume are not used at all in the first two parts of the present one, that is, in \hyperlink{lie-tg-II-en-Kap-1}{Chapters~1}--\hyperlink{lie-tg-II-en-Kap-13}{13} (\hyperlink{lie-tg-II-en-S-1}{pp.~1}--\hyperlink{lie-tg-II-en-S-249}{249}). Even readers who do not know the first volume at all will therefore be able to understand these first two parts.

Further, in \hyperlink{lie-tg-II-en-Kap-1}{Chapters~1} and \hyperlink{lie-tg-II-en-Kap-3}{3} the concept of a contact transformation is developed first for the two simplest cases, the plane and ordinary space. Only from \hyperlink{lie-tg-II-en-Kap-4}{Chapter~4} onward do the investigations take place in space of arbitrarily many dimensions.

As in the first volume, passages that can be skipped on a first reading without making what follows harder to understand are marked by smaller type.

Finally, we should draw attention to \hyperlink{lie-tg-II-en-Kap-23}{Chapters~23} and \hyperlink{lie-tg-II-en-Kap-24}{24}. They seem especially well suited as an introduction to the general theory of groups of contact transformations, since they deal with the most important groups of contact transformations of the plane and require only that the reader be acquainted with the main contents of \hyperlink{lie-tg-II-en-Kap-1}{Chapters~1}, \hyperlink{lie-tg-II-en-Kap-14}{14}, \hyperlink{lie-tg-II-en-Kap-15}{15}, \hyperlink{lie-tg-II-en-Kap-18}{18}, and \hyperlink{lie-tg-II-en-Kap-21}{21}.

\leavevmode \Folio{IV}{Preface}{lie-II-contents}{\PrintNumber{IV}{IV}} As in the first volume, the new concepts introduced and the new theories set out in the second are almost all Lie's own; the few exceptions are expressly pointed out in each case. Likewise, the newly introduced terms come from Lie almost without exception. Engel's contribution to the second volume has been on the same scale as his contribution to the first.

\medskip A few particular remarks to close.

In laying the foundations for the theory of contact transformations of space of $n + 1$ dimensions in \hyperlink{lie-tg-II-en-Kap-4}{Chapters~4} and \hyperlink{lie-tg-II-en-Kap-5}{5}, we have followed, in the main, the line of thought that originally led Lie to the propositions in question on contact transformations. For this reason, A.~Mayer's beautiful and simple proof of the main theorem in the theory of contact transformations has not been included.

The heading of \hyperlink{lie-tg-II-en-Kap-13}{Chapter~13} calls for an explanation that, unfortunately, is not given in the chapter itself. We must therefore explain here what is meant by the ``composition of a function group''.

In the first volume we introduced the concept of the composition of an $r$-term transformation group\deutsch{$r$-gliedrige Transformationsgruppe} and said that the composition of such a group $X_1 f, \dots, X_r f$ is determined by the constants $c_{i\kappa s}$ in the relations
\begin{gather*}
X_i(X_\kappa(f)) - X_\kappa(X_i(f)) = \sum_{s=1}^r c_{i\kappa s} X_s f \\
\range{i, \kappa = 1 \cdots r}.
\end{gather*}
The concept of the composition of an $r$-term function group\deutsch{Zusammensetzung einer Functionengruppe} is entirely analogous: we simply say that the composition of such a function group
\[
\varphi_1(x, p), \dots, \varphi_r(x, p)
\]
is determined by the functions $\Omega_{i\kappa}$ in the relations
\[
(\varphi_i \varphi_\kappa)_{xp} = \Omega_{i\kappa}(\varphi_1, \dots, \varphi_r) \range{i, \kappa = 1 \cdots r}.
\]
On this understanding, the contents of \hyperlink{lie-tg-II-en-Kap-13}{Chapter~13} can be described briefly as follows: \textit{First}, it decides under what conditions $r^2$ given functions
\[
\Omega_{i\kappa}(\varphi_1, \dots, \varphi_r)
\]
can determine the composition of an $r$-term function group
\[
\varphi_1(x, p), \dots, \varphi_r(x, p),
\]
and \textit{second}, it develops a method for finding all $r$-term function groups of given composition.

\medskip Leipzig, January 1890.

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-II-bilingual-lie-tg-II-en-S-V}]{Printed contents}

\Folio{V}{Printed contents}{lie-II-contents}{\PrintNumber{V}{V}} \begin{center}
{\Large Table of Contents.}

\medskip
\rule{2cm}{0.4pt}

\medskip
{\large\textbf{Second Volume.}}

\smallskip
\textbf{Theory of Contact Transformations and of Groups of Contact Transformations.}
\end{center}

\medskip
\begin{center}
\hyperlink{lie-tg-II-en-Abth-I}{\textbf{Part I.}}
\end{center}
\noindent\hfill{\small Page}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Abth-I}{\makebox[2.2cm][l]{}\emph{The Concept of a Contact Transformation}}~\dotfill~\hyperlink{lie-tg-II-en-S-1}{1}--\hyperlink{lie-tg-II-en-S-176}{176}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-1}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{1.}}Contact Transformations in the Plane}~\dotfill~\hyperlink{lie-tg-II-en-S-1}{1}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-2}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{2.}}Some Definitions and General Propositions}~\dotfill~\hyperlink{lie-tg-II-en-S-35}{35}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-3}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{3.}}The Contact Transformations of Ordinary Space}~\dotfill~\hyperlink{lie-tg-II-en-S-44}{44}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-4}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{4.}}A Generalization of the Problem of Integrating a Partial Differential Equation of First Order}~\dotfill~\hyperlink{lie-tg-II-en-S-77}{77}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-5}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{5.}}Contact Transformations in Any Number of Variables}~\dotfill~\hyperlink{lie-tg-II-en-S-114}{114}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-6}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{6.}}Determination of All Contact Transformations without Integration. Their Characteristic Properties}~\dotfill~\hyperlink{lie-tg-II-en-S-146}{146}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-7}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{7.}}Poisson's Theorem, the Jacobi Identity and Jacobi's Method of Integration}~\dotfill~\hyperlink{lie-tg-II-en-S-171}{171}

\medskip
\begin{center}
\hyperlink{lie-tg-II-en-Abth-II}{\textbf{Part II.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Abth-II}{\makebox[2.2cm][l]{}\emph{The Invariant Theory of Contact Transformations}}~\dotfill~\hyperlink{lie-tg-II-en-S-176}{176}--\hyperlink{lie-tg-II-en-S-249}{249}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-8}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{8.}}Function Groups and Their Excellent Functions}~\dotfill~\hyperlink{lie-tg-II-en-S-178}{178}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-9}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{9.}}The Canonical Forms and the Invariant Properties of Function Groups}~\dotfill~\hyperlink{lie-tg-II-en-S-193}{193}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-10}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{10.}}Solution of a General Transformation Problem}~\dotfill~\hyperlink{lie-tg-II-en-S-207}{207}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-11}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{11.}}Homogeneous Function Groups and Their Excellent Functions}~\dotfill~\hyperlink{lie-tg-II-en-S-213}{213}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-12}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{12.}}The Canonical Forms and the Invariant Properties of Homogeneous Function Groups. Solution of a General Transformation Problem}~\dotfill~\hyperlink{lie-tg-II-en-S-220}{220}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-13}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{13.}}The Composition of a Function Group}~\dotfill~\hyperlink{lie-tg-II-en-S-233}{233}

\medskip
\begin{center}
\hyperlink{lie-tg-II-en-Abth-III}{\textbf{Part III.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Abth-III}{\makebox[2.2cm][l]{}\emph{Infinitesimal Contact Transformations}}~\dotfill~\hyperlink{lie-tg-II-en-S-250}{250}--\hyperlink{lie-tg-II-en-S-292}{292}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-14}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{14.}}The Form of the Infinitesimal Contact Transformations}~\dotfill~\hyperlink{lie-tg-II-en-S-250}{250}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-15}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{15.}}Calculating with Infinitesimal Contact Transformations}~\dotfill~\hyperlink{lie-tg-II-en-S-265}{265}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-16}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{16.}}A Generalization of the Theory of Homogeneous Function Groups. Function Groups Regarded as Infinite Transformation Groups}~\dotfill~\hyperlink{lie-tg-II-en-S-282}{282}

\par\Needspace{5\baselineskip}
\Folio{VI}{Printed contents}{lie-II-contents}{\PrintNumber{VI}{VI}} \begin{center}
\hyperlink{lie-tg-II-en-Abth-IV}{\textbf{Part IV.}}
\end{center}
\noindent\hfill{\small Page}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Abth-IV}{\makebox[2.2cm][l]{}\emph{General Theory of the Finite Continuous Groups of Contact Transformations}}~\dotfill~\hyperlink{lie-tg-II-en-S-292}{292}--\hyperlink{lie-tg-II-en-S-388}{388}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-17}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{17.}}Proof That Groups with a Given Composition Exist}~\dotfill~\hyperlink{lie-tg-II-en-S-294}{294}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-18}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{18.}}Generalities on Finite Continuous Groups of Contact Transformations}~\dotfill~\hyperlink{lie-tg-II-en-S-298}{298}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-19}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{19.}}The Group Dualistic to the Adjoint Group}~\dotfill~\hyperlink{lie-tg-II-en-S-327}{327}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-20}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{20.}}Determination of All Groups of Contact Transformations That Have a Given Composition}~\dotfill~\hyperlink{lie-tg-II-en-S-336}{336}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-21}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{21.}}Reducible and Irreducible Groups of Contact Transformations}~\dotfill~\hyperlink{lie-tg-II-en-S-369}{369}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-22}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{22.}}Prolongation of Contact Transformations and of Groups of Contact Transformations. Differential Invariants of Such Groups}~\dotfill~\hyperlink{lie-tg-II-en-S-378}{378}

\medskip
\begin{center}
\hyperlink{lie-tg-II-en-Abth-V}{\textbf{Part V.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Abth-V}{\makebox[2.2cm][l]{}\emph{Special Investigations on Groups of Contact Transformations}}~\dotfill~\hyperlink{lie-tg-II-en-S-389}{389}--\hyperlink{lie-tg-II-en-S-554}{554}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-23}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{23.}}Determination of All Irreducible Groups of Contact Transformations of the Plane}~\dotfill~\hyperlink{lie-tg-II-en-S-389}{389}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-24}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{24.}}A Closer Look at the Irreducible Groups of Contact Transformations of the Plane}~\dotfill~\hyperlink{lie-tg-II-en-S-434}{434}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-25}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{25.}}A Class of Irreducible Groups of Contact Transformations of $(n + 1)$-Times Extended Space}~\dotfill~\hyperlink{lie-tg-II-en-S-461}{461}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-II-en-Kap-26}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{26.}}Generalities on the Determination of Finite Continuous Groups of Contact Transformations of the Space $z, x_1, \dots, x_n$}~\dotfill~\hyperlink{lie-tg-II-en-S-523}{523}

\begin{center}\rule{2cm}{0.4pt}\end{center}

\clearpage

\bookmark[level=1,dest={Lie-II-bilingual-lie-tg-II-en-S-[VII]}]{Half-title}

\Folio{[VII]}{Half-title}{lie-II-contents}{\PrintNumber{[VII]}{[VII]}\,\PrintNumber{[VIII]}{[VIII]}} \begin{center}
{\Large\emph{Second Volume.}}

\bigskip
\rule{2cm}{0.4pt}

\bigskip
{\Large\textbf{Theory of Contact Transformations}}\\[0.5\baselineskip]
{\Large\textbf{and of Groups of Contact Transformations.}}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{1}{Chapter 1}{lie-II-contents}{\PrintNumber{1}{1}}

\LieAbtheilung{lie-tg-II-en}{I}{The Concept of a Contact Transformation.}{Part I. The Concept of a Contact Transformation.}

In this first part\deutsch{Abtheilung} we introduce the general concept of \textit{contact transformations}\deutsch{Berührungstransformationen} and derive their most striking properties.

To get a deeper understanding of the nature of these important transformations, it is necessary, or at least desirable, to keep in mind the connection between the theory of contact transformations and the theory of integrating partial differential equations of first order. For this reason, \hyperlink{lie-tg-II-en-Kap-4}{Chapters~4} and \hyperlink{lie-tg-II-en-Kap-7}{7} give a very brief account of the theory of partial differential equations of first order. Our main emphasis is on developing the concepts; we try to present these \textit{concepts} in their \textit{true generality}. We by no means give a complete theory of integrating partial differential equations of first order, even though we include more of the theory of partial differential equations than would be strictly necessary.

To make the extremely important but abstract \hyperlink{lie-tg-II-en-Kap-4}{Chapter~4} easier to understand, we first develop the theory of contact transformations of a plane briefly in \hyperlink{lie-tg-II-en-Kap-1}{Chapter~1} and likewise the theory of contact transformations of thrice-extended space in \hyperlink{lie-tg-II-en-Kap-3}{Chapter~3}.

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{1}{Contact Transformations in the Plane.}{Chapter 1. Contact Transformations in the Plane.}

In this chapter we develop the concept of contact transformations of a plane and derive a series of simple propositions about such transformations. Our insight into the \Folio{2}{Chapter 1}{lie-II-contents}{\PrintNumber{2}{2}} nature of contact transformations is furthered in particular by introducing another important concept, which embraces\deutsch{umfasst} the concepts of a point and a curve in the plane as special cases, and indeed as its only special cases.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{1}

Suppose we are given a transformation in two variables
\hypertarget{lie-tg-II-en-Kap-1-Eq-1}{}
\begin{equation}
x_1 = X(x, y), \quad y_1 = Y(x, y). \tag{1}
\end{equation}
Let $x, y$ and $x_1, y_1$ be interpreted as the coordinates of two points in one and the same plane and in one and the same rectangular coordinate system. The transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)} then appears as an operation that transfers the point with coordinates $x, y$ to a point with coordinates $x_1, y_1$.

On this interpretation, all points of a curve $y - \varphi(x) = 0$ are transferred\deutsch{übergeführt} by the transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)} to the points of a new curve, or, more briefly, every curve $y - \varphi(x) = 0$ becomes a new curve. The equation of this new curve is found by using \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)} to eliminate the variables $x, y$ from $y - \varphi(x) = 0$. In general it can obviously be put in the analogous form $y_1 - \varphi_1(x_1) = 0$; we set aside the cases where this is not possible.

At every point $x, y$ of the curve $y - \varphi(x) = 0$ the differential quotient\deutsch{Differentialquotient}
\[
\frac{dy}{dx} = y'
\]
has a certain value, and at the corresponding point $x_1 = X$, $y_1 = Y$ of the transformed curve $y_1 - \varphi_1(x_1) = 0$ the differential quotient
\[
\frac{dy_1}{dx_1} = y_1'
\]
has a certain value. There is a relation between the quantities $y_1'$ and $y'$ that we want to derive.

If $x + dx$, $y + dy$ is a point of the curve $y - \varphi(x) = 0$ infinitely close\deutsch{unendlich benachbart} to its point $x, y$, then the equation $dy - y' dx = 0$ holds. Likewise, for the corresponding point $x_1 + dx_1$, $y_1 + dy_1$ of the transformed curve we have $dy_1 - y_1' dx_1 = 0$. If in this last equation we use \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)} to express $x_1$ and $y_1$ in terms of $x$ and $y$, we get
\[
dY - y_1' dX = \left(\frac{\partial Y}{\partial x} - y_1' \frac{\partial X}{\partial x}\right) dx + \left(\frac{\partial Y}{\partial y} - y_1' \frac{\partial X}{\partial y}\right) dy = 0.
\]
\Folio{3}{Chapter 1}{lie-II-contents}{\PrintNumber{3}{3}} Now, under our assumption, $dx$ and $dy$ are linked only by the relation $dy - y' dx = 0$ and are otherwise entirely arbitrary. So the equation just found between $dx$ and $dy$ must be capable of taking the form $dy - y' dx = 0$; there must therefore be a quantity $\rho$ such that the equation
\[
\left(\frac{\partial Y}{\partial x} - y_1' \frac{\partial X}{\partial x}\right) dx + \left(\frac{\partial Y}{\partial y} - y_1' \frac{\partial X}{\partial y}\right) dy = \rho(dy - y' dx)
\]
holds for all values of $dx$ and $dy$. Comparing the coefficients of $dx$ and $dy$ gives us
\hypertarget{lie-tg-II-en-Kap-1-Eq-2}{}
\begin{equation}
\left\{\begin{aligned}
\frac{\partial Y}{\partial y} - y_1' \frac{\partial X}{\partial y} &= \rho, \\
\frac{\partial Y}{\partial x} - y_1' \frac{\partial X}{\partial x} &= -\rho y'
\end{aligned}\right. \tag{2}
\end{equation}
and hence, on eliminating $\rho$ and solving with respect to $y_1'$,
\hypertarget{lie-tg-II-en-Kap-1-Eq-3}{}
\begin{equation}
y_1' = \frac{\frac{\partial Y}{\partial x} + y' \frac{\partial Y}{\partial y}}{\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}}, \tag{3}
\end{equation}
a very familiar formula.

We have thus expressed $y_1'$ in terms of $x, y, y'$. Now \hyperlink{lie-tg-II-en-Kap-1-Eq-3}{(3)} can obviously be solved with respect to $y'$, so with the help of \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)} we can also express $y'$ in terms of $x_1, y_1, y_1'$. Thus we see that \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)} and \hyperlink{lie-tg-II-en-Kap-1-Eq-3}{(3)}, taken together,
\hypertarget{lie-tg-II-en-Kap-1-Eq-4}{}
\begin{equation}
\left\{\begin{aligned}
x_1 &= X(x, y), \quad y_1 = Y(x, y) \\
y_1' &= \frac{\frac{\partial Y}{\partial x} + y' \frac{\partial Y}{\partial y}}{\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}} = P(x, y, y')
\end{aligned}\right. \tag{4}
\end{equation}
represent a transformation in the three variables $x, y, y'$.

The transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)} transforms not only $x$ and $y$ but also the quantity $y'$, in just the way given by the transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)}. We therefore say that the transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} in the variables $x, y, y'$ arises from the transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)} by \textit{prolongation}\deutsch{Erweiterung}, and refer to \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} simply \textit{as the prolonged transformation associated with \textup{\hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)}}.}

As its derivation shows, the prolonged transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} is such that an identity of the form
\hypertarget{lie-tg-II-en-Kap-1-Eq-5}{}
\begin{equation}
dY - P dX \equiv \rho(dy - y' dx) \tag{5}
\end{equation}
holds, where $\rho$ has the value
\[
\rho = \frac{\frac{\partial X}{\partial x} \frac{\partial Y}{\partial y} - \frac{\partial X}{\partial y} \frac{\partial Y}{\partial x}}{\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}}
\]
\Folio{4}{Chapter 1}{lie-II-contents}{\PrintNumber{4}{4}} and is therefore a completely determined function of $x, y, y'$. This means that the transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} leaves the Pfaffian equation $dy - y' dx = 0$ invariant. The preceding derivation also shows that, given $X(x, y)$ and $Y(x, y)$, the identity \hyperlink{lie-tg-II-en-Kap-1-Eq-5}{(5)} determines the quantities $\rho$ and $P$ uniquely as functions of $x, y, y'$; so we can say:

\textit{The prolonged transformation \textup{\hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)}} associated with \textup{\hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)}} is the only transformation of the form}
\hypertarget{lie-tg-II-en-Kap-1-Eq-6}{}
\begin{equation}
x_1 = X(x, y), \quad y_1 = Y(x, y), \quad y_1' = \Pi(x, y, y') \tag{6}
\end{equation}
\textit{that leaves the Pfaffian equation $dy - y' dx = 0$ invariant.}

The tangent to the curve $y - \varphi(x) = 0$ at the point $x, y$ is determined by the values of $x, y, y'$ belonging to that point; indeed, its equation is
\[
\mathfrak{y} - y = y'(\mathfrak{x} - x).
\]
The tangent to the transformed curve at the point $x_1 = X$, $y_1 = Y$ has the equation
\[
\mathfrak{y} - y_1 = y_1'(\mathfrak{x} - x_1),
\]
where the value of $y_1'$ is taken from \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)}. It follows \textit{that under the transformation \textup{\hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)}} all curves that have the point $x, y$ and its tangent in common with the curve $y - \varphi(x) = 0$ go over into curves that have the point $x_1 = X$, $y_1 = Y$ and its tangent in common with the curve $y_1 - \varphi_1(x_1) = 0$.} More briefly: \textit{The transformation \textup{\hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)}} transforms curves of the plane that touch at a common point into curves that touch at a common point.}

The pair of quantities $x, y$ is represented in the plane by a point. If we add the third quantity $y'$, we associate to the point $x, y$ a certain straight line through it, namely the common tangent
\hypertarget{lie-tg-II-en-Kap-1-Eq-7}{}
\begin{equation}
\mathfrak{y} - y = y'(\mathfrak{x} - x) \tag{7}
\end{equation}
to all curves that pass through the point $x, y$ and for which the quantity $\frac{dy}{dx}$ has precisely the value $y'$ at that point. It is natural, then, to take the point $x, y$ together with the straight line \hyperlink{lie-tg-II-en-Kap-1-Eq-7}{(7)} through it as the geometric picture of the system of values\deutsch{Werthsystem} $x, y, y'$. We call the figure so defined, that is, \textit{the point $x, y$ and the straight line \textup{\hyperlink{lie-tg-II-en-Kap-1-Eq-7}{(7)}} through it taken together}, a \textit{line element}\deutsch{Linienelement} or, more briefly still, an \textit{element}\deutsch{Element} of the plane $x, y$. We take the quantities $x, y, y'$ as the \textit{coordinates} of this line element.

\leavevmode \Folio{5}{Chapter 1}{lie-II-contents}{\PrintNumber{5}{5}} With the concept of a line element in hand, we can call \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} a line-element transformation of the plane $x, y$, in contrast to \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)}, which is a \textit{point} transformation of this plane. Moreover, since \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} is the prolonged transformation associated with \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)}, we see:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{1}{1}\textit{Every point transformation}
\begin{equation}
x_1 = X(x, y), \quad y_1 = Y(x, y) \tag{1}
\end{equation}
\textit{of the plane $x, y$ determines a transformation of the line elements of this plane. The analytic expression for the latter transformation is the prolonged transformation associated with \textup{\hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)}}:}
\begin{equation}
x_1 = X(x, y), \quad y_1 = Y(x, y), \quad y_1' = \frac{\frac{\partial Y}{\partial x} + y' \frac{\partial Y}{\partial y}}{\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}}, \tag{4}
\end{equation}
\textit{which is characterized by leaving the Pfaffian equation $dy - y' dx = 0$ invariant.}

However generally we choose the point transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-1}{(1)}, the transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} of line elements will still not be a general one; it plainly has the following two special properties: \textit{First}, it always transforms line elements that have their point in common into line elements with a common point, and \textit{second}, by \hyperlink{lie-tg-II-en-Kap-1-Satz-1}{Proposition~1} it leaves the Pfaffian equation
\[
dy - y' dx = 0
\]
invariant.

It is easy to see that only transformations of the form \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} have both of these properties. Indeed, any line-element transformation that has the first of the two properties is plainly of the form
\begin{equation}
x_1 = X(x, y), \quad y_1 = Y(x, y), \quad y_1' = \Pi(x, y, y'). \tag{6}
\end{equation}
But if a transformation of this kind leaves the Pfaffian equation $dy - y' dx = 0$ invariant, then by \hyperlink{lie-tg-II-en-S-4}{p.~4} it is the prolonged transformation associated with
\[
x_1 = X(x, y), \quad y_1 = Y(x, y),
\]
so it is of the form \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)}.

\textit{We see from this that transformations of the form \textup{\hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)}} are completely defined by the two properties just given.}

Now it is plain that the second of the two properties does not follow from the first; but it is by no means immediately clear whether the first might not follow from the second. After all, the prolonged point transformations \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} might conceivably be the only transformations in $x, y, y'$ that leave the \Folio{6}{Chapter 1}{lie-II-contents}{\PrintNumber{6}{6}} Pfaffian equation $dy - y'dx = 0$ invariant. We will show that this conjecture is \textit{not} true: besides the prolonged point transformations \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)}, there are in fact infinitely many other transformations in $x, y, y'$ that leave that Pfaffian equation invariant. It is natural to use a common name for these transformations and the prolonged point transformations. \textit{We therefore call every transformation in $x, y, y'$ that leaves the Pfaffian equation}
\[
dy - y'dx = 0
\]
\textit{invariant a \emph{contact transformation}\deutsch{Berührungstransformation}\EDNote{fn1}{6}{*)}{Sophus Lie, Göttinger Nachrichten, February 1870 and October 1872; Comptes rendus de l'Académie des sciences, Paris, October 1870; Verhandlungen der Gesellschaft der Wissenschaften zu Christiania 1870--1873; Mathematische Annalen, vol.~V and vol.~VIII.} of the plane $x, y$.} The prolonged point transformations \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} can simply be characterized as those contact transformations that always transfer line elements with the same point to line elements that again have the same point.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{2}

Our next task, then, is to find all transformations in $x, y, y'$ that are contact transformations of the plane $x, y$.

Consider an arbitrary contact transformation
\hypertarget{lie-tg-II-en-Kap-1-Eq-8}{}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y'). \tag{8}
\end{equation}
Since it leaves the Pfaffian equation $dy - y'dx = 0$ invariant, it satisfies an identity of the form
\[
dY - PdX \equiv \rho(dy - y'dx),
\]
where $\rho$ denotes a function of $x, y, y'$.

The function $\rho$ cannot vanish identically, since the identity
\[
dY - PdX \equiv 0
\]
would imply the following three:
\[
\frac{\partial Y}{\partial x} - P\frac{\partial X}{\partial x} = \frac{\partial Y}{\partial y} - P\frac{\partial X}{\partial y} = \frac{\partial Y}{\partial y'} - P\frac{\partial X}{\partial y'} \equiv 0.
\]
Then all the $2 \times 2$ determinants of the matrix
\[
\begin{vmatrix}
\frac{\partial X}{\partial x} & \frac{\partial X}{\partial y} & \frac{\partial X}{\partial y'} \\
\frac{\partial Y}{\partial x} & \frac{\partial Y}{\partial y} & \frac{\partial Y}{\partial y'}
\end{vmatrix}
\]
would be identically zero, so that $X, Y$ would not be independent functions of $x, y, y'$ and the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)} would not represent a transformation at all.

\leavevmode \Folio{7}{Chapter 1}{lie-II-contents}{\PrintNumber{7}{7}} Imagine now eliminating $y_1'$ and $y'$ from the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)} of our contact transformation. We must get at least one relation between $x, y, x_1, y_1$ alone; but it is also conceivable that we might get two independent relations of this kind.

The second case can occur only when $X$ and $Y$ do not contain $y'$, that is, when \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)} is of the form
\[
x_1 = X(x, y), \quad y_1 = Y(x, y), \quad y_1' = P(x, y, y').
\]
But by \hyperlink{lie-tg-II-en-S-4}{p.~4} this transformation leaves the Pfaffian equation $dy - y'dx = 0$ invariant if and only if it arises by prolongation from the point transformation
\[
x_1 = X(x, y), \quad y_1 = Y(x, y).
\]
Thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{1}{2}\textit{Every contact transformation}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y') \tag{8}
\end{equation}
\textit{of the plane $x, y$ whose equations imply two independent relations between $x, y, x_1, y_1$ alone has the form}
\[
x_1 = X(x, y), \quad y_1 = Y(x, y), \quad y_1' = \frac{\frac{\partial Y}{\partial x} + y'\frac{\partial Y}{\partial y}}{\frac{\partial X}{\partial x} + y'\frac{\partial X}{\partial y}}
\]
\textit{and is therefore a prolonged point transformation of this plane.}

Now consider the case where the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)} of our contact transformation give only one relation between $x, y, x_1, y_1$ alone, say the following:
\[
\Omega(x, y, x_1, y_1) = 0.
\]

It is clear that in this case only a single relation between $dx, dy, dx_1, dy_1$ that does not involve $y'$ or $y_1'$ can follow from \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)}, namely the relation
\[
\frac{\partial \Omega}{\partial x}\,dx + \frac{\partial \Omega}{\partial y}\,dy + \frac{\partial \Omega}{\partial x_1}\,dx_1 + \frac{\partial \Omega}{\partial y_1}\,dy_1 = 0.
\]
But \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)} is supposed to be a contact transformation of the plane $x, y$, so an equation of the form
\[
dy_1 - y_1'dx_1 - \rho(x, y, y')\{dy - y'dx\} = 0
\]
must hold. If in this equation we use \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)} to express $y_1'$ and $y'$ in terms of $x, y, x_1, y_1$, as we can under our assumption, we get a relation between $dx, dy, dx_1, dy_1$ that does not involve $y'$ or $y_1'$ and that must be identical with the one we just found. In other words, the equations \Folio{8}{Chapter 1}{lie-II-contents}{\PrintNumber{8}{8}}
\[
\frac{\partial \Omega}{\partial x} : \frac{\partial \Omega}{\partial y} : \frac{\partial \Omega}{\partial x_1} : \frac{\partial \Omega}{\partial y_1} = \rho y' : -\rho : -y_1' : 1
\]
must follow from the transformation equations \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)}. It is then easy to show that none of the differential quotients of $\Omega$ vanishes by virtue of \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)}; otherwise all four differential quotients of $\Omega$ would vanish, which is plainly impossible.

From this we see that the three equations
\[
\Omega(x, y, x_1, y_1) = 0, \quad \frac{\partial \Omega}{\partial x} + y'\frac{\partial \Omega}{\partial y} = 0, \quad \frac{\partial \Omega}{\partial x_1} + y_1'\frac{\partial \Omega}{\partial y_1} = 0
\]
hold identically by virtue of \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)}. But since they are independent of one another, the system they form must be equivalent to \hyperlink{lie-tg-II-en-Kap-1-Eq-8}{(8)}. Thus:

\textit{Every contact transformation of the plane $xy$ whose equations $(8)$ imply just one relation $\Omega(x,\allowbreak{} y,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ between $x, y, x_1, y_1$ alone is determined by the three equations}
\hypertarget{lie-tg-II-en-Kap-1-Eq-8p}{}
\begin{equation}
\Omega = 0, \quad \frac{\partial \Omega}{\partial x} + y'\frac{\partial \Omega}{\partial y} = 0, \quad \frac{\partial \Omega}{\partial x_1} + y_1'\frac{\partial \Omega}{\partial y_1} = 0. \tag{8$'$}
\end{equation}

Conversely, suppose we are given any function $\Omega$ of $x, y, x_1, y_1$ such that the three equations \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} can be solved both with respect to $x_1, y_1, y_1'$ and with respect to $x, y, y'$. Then these three equations define a contact transformation of the plane $x, y$. Indeed, under the transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} the equation
\[
\frac{\partial \Omega}{\partial x}\,dx + \frac{\partial \Omega}{\partial y}\,dy + \frac{\partial \Omega}{\partial x_1}\,dx_1 + \frac{\partial \Omega}{\partial y_1}\,dy_1 = 0
\]
becomes
\[
\frac{\partial \Omega}{\partial y_1}\{dy_1 - y_1'dx_1\} + \frac{\partial \Omega}{\partial y}\{dy - y'dx\} = 0,
\]
so the transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} really does leave the Pfaffian equation $dy - y'dx = 0$ invariant. The corresponding function $\rho(x, y, y')$ has the value
\[
\rho = -\frac{\frac{\partial \Omega}{\partial y}}{\frac{\partial \Omega}{\partial y_1}}.
\]

Thus, to decide whether a given system of equations of the form \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} determines a contact transformation, we need only find out whether it can be solved both with respect to $x_1, y_1, y_1'$ and with respect to $x, y, y'$.

If the system \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} is to admit both solutions, then all four variables $x, y, x_1, y_1$ must in any case occur in $\Omega$. If this condition is met, then \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} \Folio{9}{Chapter 1}{lie-II-contents}{\PrintNumber{9}{9}} will certainly determine the quantities $x_1, y_1, y_1'$ as functions of $x, y, y'$ provided the two equations
\[
\Omega = 0, \quad \frac{\partial \Omega}{\partial x} + y'\frac{\partial \Omega}{\partial y} = 0
\]
can be solved with respect to $x_1, y_1$, or, what amounts to the same thing, provided the three equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-9}{}
\begin{equation}
\Omega = 0, \quad -y' + \lambda\frac{\partial \Omega}{\partial x} = 0, \quad 1 + \lambda\frac{\partial \Omega}{\partial y} = 0 \tag{9}
\end{equation}
can be solved with respect to $x_1, y_1, \lambda$. To see whether this is so, we use a familiar rule to form the determinant
\[
\begin{vmatrix}
0 & \frac{\partial \Omega}{\partial x} & \frac{\partial \Omega}{\partial y} \\
\frac{\partial \Omega}{\partial x_1} & \lambda\frac{\partial^2 \Omega}{\partial x \partial x_1} & \lambda\frac{\partial^2 \Omega}{\partial y \partial x_1} \\
\frac{\partial \Omega}{\partial y_1} & \lambda\frac{\partial^2 \Omega}{\partial x \partial y_1} & \lambda\frac{\partial^2 \Omega}{\partial y \partial y_1}
\end{vmatrix}.
\]
Dividing it by $\lambda$ gives the determinant
\[
\Delta = \begin{vmatrix}
0 & \frac{\partial \Omega}{\partial x} & \frac{\partial \Omega}{\partial y} \\
\frac{\partial \Omega}{\partial x_1} & \frac{\partial^2 \Omega}{\partial x \partial x_1} & \frac{\partial^2 \Omega}{\partial y \partial x_1} \\
\frac{\partial \Omega}{\partial y_1} & \frac{\partial^2 \Omega}{\partial x \partial y_1} & \frac{\partial^2 \Omega}{\partial y \partial y_1}
\end{vmatrix},
\]
and we now have to see whether $\Delta$ vanishes by virtue of \hyperlink{lie-tg-II-en-Kap-1-Eq-9}{(9)}, or, what amounts to the same thing, whether it vanishes by virtue of $\Omega = 0$. If it does not, the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} can certainly be solved with respect to $x_1, y_1, y_1'$.

The determinant $\Delta$ is plainly symmetric in the two pairs of quantities $x, y$ and $x_1, y_1$. If $\Delta$ does not vanish by virtue of $\Omega = 0$, the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} must therefore be solvable with respect to $x, y, y'$ as well. Since, as we have just seen, they can also be solved with respect to $x_1, y_1, y_1'$, they represent a transformation, and by the observation above it is a contact transformation.

It follows from the preceding discussion that the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} determine a contact transformation if and only if $\Omega$ contains all four variables $x, y, x_1, y_1$ and $\Delta$ does not vanish by virtue of $\Omega = 0$. But it is easy to see that the latter condition is sufficient on its own: if $\Omega$ does not contain all four quantities $x, y, x_1, y_1$, then $\Delta$ is identically zero.

\leavevmode \Folio{10}{Chapter 1}{lie-II-contents}{\PrintNumber{10}{10}} One might also ask whether the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} always give a contact transformation whenever $\Omega$ contains all four variables $x, y, x_1, y_1$. But the answer is no.~For if, for example,
\[
\Omega = \alpha(x, y) + \beta(x_1, y_1),
\]
then the determinant $\Delta$ vanishes identically, whatever functions of their arguments $\alpha$ and $\beta$ may be.

We can state the result as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{1}\textit{If the function $\Omega$ of the four variables $x, y, x_1, y_1$ is such that the determinant}
\[
\Delta = \begin{vmatrix}
0 & \frac{\partial \Omega}{\partial x} & \frac{\partial \Omega}{\partial y} \\
\frac{\partial \Omega}{\partial x_1} & \frac{\partial^2 \Omega}{\partial x \partial x_1} & \frac{\partial^2 \Omega}{\partial y \partial x_1} \\
\frac{\partial \Omega}{\partial y_1} & \frac{\partial^2 \Omega}{\partial x \partial y_1} & \frac{\partial^2 \Omega}{\partial y \partial y_1}
\end{vmatrix}
\]
\textit{does not vanish by virtue of $\Omega = 0$, then the equations}
\begin{equation}
\Omega(x, y, x_1, y_1) = 0, \quad \frac{\partial \Omega}{\partial x} + y'\frac{\partial \Omega}{\partial y} = 0, \quad \frac{\partial \Omega}{\partial x_1} + y_1'\frac{\partial \Omega}{\partial y_1} = 0 \tag{8$'$}
\end{equation}
\textit{can be solved both with respect to $x_1, y_1, y_1'$ and with respect to $x, y, y'$ and determine a contact transformation of the plane $xy$. If we choose $\Omega$ as generally as possible subject to $\Delta$ not vanishing by virtue of $\Omega = 0$, then \hyperlink{lie-tg-II-en-Kap-1-Eq-8p}{$(8')$} gives the most general contact transformation}
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y')
\]
\textit{whose equations imply just one relation between $x, y, x_1, y_1$ alone. All other contact transformations of the plane $xy$ are prolonged point transformations of that plane.\EDNote{fn2}{10}{*)}{\textsc{Lie}, Verhandlungen der Ges. der W. zu Christiania 1871, Math. Ann. vol.~V, p.~159, vols.~VIII and XI; Archiv for Mathematik og Naturvidenskab, vol.~I, Christiania 1876.}}

\emph{Examples}. If we set
\[
\Omega = y + y_1 - xx_1,
\]
we find $\Delta = 1$, so $\Delta$ does not vanish by virtue of $\Omega = 0$. The equations
\[
y + y_1 - xx_1 = 0, \quad -x_1 + y' = 0, \quad -x + y_1' = 0
\]
must therefore determine a contact transformation. Indeed, they give
\hypertarget{lie-tg-II-en-Kap-1-Eq-10}{}
\begin{equation}
x_1 = y', \quad y_1 = xy' - y, \quad y_1' = x \tag{10}
\end{equation}
\Folio{11}{Chapter 1}{lie-II-contents}{\PrintNumber{11}{11}} and, in the other direction,
\[
x = y_1', \quad y = x_1 y_1' - y_1, \quad y' = x_1,
\]
and at the same time we have
\[
dy_1 - y_1' dx_1 = d(x y' - y) - x dy' = - (dy - y' dx).
\]
Thus for this contact transformation the function $\rho(x, y, y')$ has the value $- 1$.

For
\[
\Omega = (x - x_1) x_1 + (y - y_1) y_1
\]
the value of $\Delta$ is
\[
\Delta = (2 x_1 - x) x_1 + (2 y_1 - y) y_1,
\]
which does not vanish by virtue of $\Omega = 0$. Consequently the equations
\begin{gather*}
(x - x_1) x_1 + (y - y_1) y_1 = 0 \\
x_1 + y' y_1 = 0, \quad x - 2 x_1 + (y - 2 y_1) y_1' = 0
\end{gather*}
must determine a contact transformation. Solved explicitly, it reads
\hypertarget{lie-tg-II-en-Kap-1-Eq-11}{}
\begin{equation}
x_1 = y' \frac{x y' - y}{y^{\prime 2} + 1}, \quad y_1 = - \frac{x y' - y}{y^{\prime 2} + 1}, \quad y_1' = \frac{x + 2 y y' - x y^{\prime 2}}{y - 2 x y' - y y^{\prime 2}}. \tag{11}
\end{equation}

We have now found all the contact transformations of a plane $x, y$, as promised. In particular, \hyperlink{lie-tg-II-en-Thm-1}{Theorem~1} shows that, as we claimed on \hyperlink{lie-tg-II-en-S-6}{p.~6}, besides the prolonged point transformations there really is a wide class of element transformations that leave the Pfaffian equation $dy - y' dx = 0$ invariant.

The following important proposition follows easily from the definition of contact transformations:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{1}{3}\textit{If two contact transformations}
\hypertarget{lie-tg-II-en-Kap-1-Eq-12}{}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y') \tag{12}
\end{equation}
\textit{and}
\hypertarget{lie-tg-II-en-Kap-1-Eq-12p}{}
\begin{equation}
x_2 = \Xi(x_1, y_1, y_1'), \quad y_2 = H(x_1, y_1, y_1'), \quad y_2' = \Pi(x_1, y_1, y_1') \tag{12$'$}
\end{equation}
\textit{of the plane $x, y$ are executed one after the other, the resulting transformation}
\hypertarget{lie-tg-II-en-Kap-1-Eq-12pp}{}
\begin{equation}
x_2 = A(x, y, y'), \quad y_2 = B(x, y, y'), \quad y_2' = C(x, y, y') \tag{12$''$}
\end{equation}
\textit{is again a contact transformation of this plane.}

Indeed, under the hypotheses of this proposition, \hyperlink{lie-tg-II-en-Kap-1-Eq-12}{(12)} gives a relation of the form
\[
dy_1 - y_1' dx_1 = \rho(x, y, y') \cdot (dy - y' dx)
\]
\Folio{12}{Chapter 1}{lie-II-contents}{\PrintNumber{12}{12}} and \hyperlink{lie-tg-II-en-Kap-1-Eq-12p}{$(12')$} gives one of the form
\[
dy_2 - y_2' dx_2 = \sigma(x_1, y_1, y_1') \cdot (dy_1 - y_1' dx_1). \Sic{2-K001} \]
If we use \hyperlink{lie-tg-II-en-Kap-1-Eq-12}{(12)} to eliminate the variables $x_1, y_1, y_1'$ from these two equations, we get a relation
\[
dy_2 - y_2' dx_2 = \sigma(X, Y, P) \cdot \rho(x, y, y') \cdot (dy - y' dx)
\]
that holds by virtue of the equations found from \hyperlink{lie-tg-II-en-Kap-1-Eq-12}{(12)} and \hyperlink{lie-tg-II-en-Kap-1-Eq-12p}{$(12')$} by eliminating $x_1, y_1, y_1'$. Now when $x_1, y_1, y_1'$ are eliminated from \hyperlink{lie-tg-II-en-Kap-1-Eq-12}{(12)} and \hyperlink{lie-tg-II-en-Kap-1-Eq-12p}{$(12')$}, they give precisely the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-12pp}{$(12'')$}, so \hyperlink{lie-tg-II-en-Kap-1-Eq-12pp}{$(12'')$} really is a contact transformation too.

On the other hand, it goes without saying that \textit{solving a given contact transformation $(12)$ gives an \emph{inverse} transformation}
\[
x = U(x_1, y_1, y_1'), \quad y = V(x_1, y_1, y_1'), \quad y' = W(x_1, y_1, y_1')
\]
\textit{that is itself a contact transformation.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{3}

This paragraph introduces an important concept that embraces the concepts of curve and point as special cases.

Among the $\infty^{3}$ line elements $x, y, y'$ of the plane $x, y$, every curve $y - f(x) = 0$ singles out certain $\infty^{1}$ elements, which we will simply call \textit{the line elements of the curve}. Each of these line elements consists of a point of the curve and the tangent at that point; they are plainly determined by the two equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-13}{}
\begin{equation}
y - f(x) = 0, \quad y' - f'(x) = 0, \tag{13}
\end{equation}
where $f'(x)$ denotes the differential quotient of $f(x)$ with respect to $x$.

If we differentiate \hyperlink{lie-tg-II-en-Kap-1-Eq-13}{(13)} once and add the two equations thus found,
\hypertarget{lie-tg-II-en-Kap-1-Eq-13p}{}
\begin{equation}
dy - f'(x) \cdot dx = 0, \quad dy' - f''(x) \cdot dx = 0, \tag{13$'$}
\end{equation}
to \hyperlink{lie-tg-II-en-Kap-1-Eq-13}{(13)}, we get a system of four equations, \hyperlink{lie-tg-II-en-Kap-1-Eq-13}{(13)} \hyperlink{lie-tg-II-en-Kap-1-Eq-13p}{$(13')$}, with the evident property that all systems of values $x,\allowbreak{} y,\allowbreak{} y',\allowbreak{} dx,\allowbreak{} dy,\allowbreak{} dy'$ satisfying \hyperlink{lie-tg-II-en-Kap-1-Eq-13}{(13)} \hyperlink{lie-tg-II-en-Kap-1-Eq-13p}{$(13')$} also satisfy the Pfaffian equation $dy - y' dx = 0$. In other words, the Pfaffian equation $dy - y' dx = 0$ holds by virtue of the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-13}{(13)} and \hyperlink{lie-tg-II-en-Kap-1-Eq-13p}{$(13')$} taken together.

If a system of equations
\[
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0
\]
has the property that the Pfaffian equation $dy - y' dx = 0$ holds by virtue of the four equations
\[
\Phi = 0, \quad \Psi = 0, \quad d\Phi = 0, \quad d\Psi = 0,
\]
\Folio{13}{Chapter 1}{lie-II-contents}{\PrintNumber{13}{13}} we will simply say \textit{that the system of equations in question, $\Phi = 0$, $\Psi = 0$, \emph{conforms to} the Pfaffian equation $dy - y' dx = 0$, or that it \emph{satisfies} it, or \emph{fulfils} it.}

With this wording we can state our result above simply as follows:

\textit{The system of equations}
\begin{equation}
y - f(x) = 0, \quad y' - f'(x) = 0, \tag{13}
\end{equation}
\textit{which determines the $\infty^{1}$ line elements of the curve $y - f(x) = 0$, satisfies the Pfaffian equation $dy - y' dx = 0$.}

It is easy to see that besides systems of the form \hyperlink{lie-tg-II-en-Kap-1-Eq-13}{(13)}, each of which represents all the line elements of a curve, there are other systems of equations
\[
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0
\]
that satisfy the Pfaffian equation $dy - y' dx = 0$.

Indeed, consider the family\deutsch{Schaar} of all line elements $x, y, y'$ that have the same point $x_0, y_0$, or, more briefly, \textit{the line elements of the point $x_0, y_0$}. The equations of this family are
\hypertarget{lie-tg-II-en-Kap-1-Eq-14}{}
\begin{equation}
x = x_0, \quad y = y_0, \tag{14}
\end{equation}
and on differentiating them once we get
\hypertarget{lie-tg-II-en-Kap-1-Eq-14p}{}
\begin{equation}
dx = 0, \quad dy = 0, \tag{14$'$}
\end{equation}
so the equation $dy - y' dx = 0$ holds by virtue of \hyperlink{lie-tg-II-en-Kap-1-Eq-14}{(14)} and \hyperlink{lie-tg-II-en-Kap-1-Eq-14p}{$(14')$}. Thus every system of equations of the form \hyperlink{lie-tg-II-en-Kap-1-Eq-14}{(14)} also satisfies the Pfaffian equation $dy - y' dx = 0$.

We will now prove that systems of the forms \hyperlink{lie-tg-II-en-Kap-1-Eq-13}{(13)} and \hyperlink{lie-tg-II-en-Kap-1-Eq-14}{(14)} are the only ones that satisfy the Pfaffian equation $dy - y' dx = 0$. We do this by finding directly all systems of equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-15}{}
\begin{equation}
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0 \tag{15}
\end{equation}
with this property.

From \hyperlink{lie-tg-II-en-Kap-1-Eq-15}{(15)} we get either two relations between $x, y$ alone or just one. In the first case \hyperlink{lie-tg-II-en-Kap-1-Eq-15}{(15)} can be put in the form $x = a$, $y = b$, so it represents all the line elements of a point. In the second case the single relation between $x$ and $y$ plainly cannot be free of $y$, so it can be put in the form $y - f(x) = 0$. Differentiating gives $dy - f'(x) dx = 0$; if, then, the system \hyperlink{lie-tg-II-en-Kap-1-Eq-15}{(15)} is to satisfy the Pfaffian equation $dy - y' dx = 0$, the expression $(f' - y') dx$ \Folio{14}{Chapter 1}{lie-II-contents}{\PrintNumber{14}{14}} must vanish for every $dx$ by virtue of \hyperlink{lie-tg-II-en-Kap-1-Eq-15}{(15)}. Hence our system \hyperlink{lie-tg-II-en-Kap-1-Eq-15}{(15)} can be put in the form \hyperlink{lie-tg-II-en-Kap-1-Eq-13}{(13)}:
\[
y - f(x) = 0, \quad y' - f'(x) = 0 .
\]
Thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{2}\textit{If a system of equations}
\[
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0
\]
\textit{satisfies the Pfaffian equation $dy - y' dx = 0$, then the $\infty^{1}$ line elements it defines are either the line elements of a curve $y - f(x) = 0$ or those of a point $x = x_0$, $y = y_0$.}\EDNote{fn3}{14}{*)}{\textsc{Lie}, Göttinger Nachrichten, October 1872; Verhandlungen der Gesellsch. d. W. zu Christiania 1871, May 1872 and Nov. 1874; Math. Ann. vols.~V and IX.}

It is natural to use a \textit{common} name for the families of line elements defined in this way. \textit{We therefore call a family of $\infty^{1}$ line elements $x, y, y'$ an \emph{element manifold}\deutsch{Element-Mannigfaltigkeit}\EDMark{fn3}{*)} or, more briefly, an \emph{element}-$M_1$ of the plane $xy$ if the system of equations}
\[
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0
\]
\textit{of this family satisfies the Pfaffian equation $dy - y' dx = 0$.}

This gives us the general concept announced above (\hyperlink{lie-tg-II-en-S-2}{pp.~2} and \hyperlink{lie-tg-II-en-S-12}{12}), which embraces the concepts of ``curve'' and ``point'' as special cases.

Every element-$M_1$ is a figure of \textit{line elements}; but since it consists either of all the line elements of a point or of all those of a curve, it can also be viewed as a \textit{point} figure, and as a point figure it is \textit{either} a point \textit{or} a curve.

Notice that the element-$M_1$'s just found in the plane $x, y$ include all points but not all curves. In finding all element-$M_1$'s, we did not get the curves of the form $x = a$, that is, the straight lines parallel to the $y$-axis. The reason lies in the coordinates $x, y, y'$ we have used for the line elements. These coordinates are unusable for any line element whose straight line is parallel to the $y$-axis, since $y'$ is then infinitely large. Later, when we carry out these investigations for arbitrarily many variables, we will meet element coordinates with no such defect.

One may ask whether, besides the equation $dy - y' dx = 0$, there are other Pfaffian equations that are satisfied by all element-$M_1$'s \Folio{15}{Chapter 1}{lie-II-contents}{\PrintNumber{15}{15}} of the plane $x, y$. This question is easy to answer.

If the Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-1-Eq-16}{}
\begin{equation}
\mathfrak{a}(x, y, y') \cdot dx + \mathfrak{b}(x, y, y') \cdot dy + \mathfrak{c}(x, y, y') \cdot dy' = 0 \tag{16}
\end{equation}
is satisfied by all element-$M_1$'s of the plane $x, y$, then in particular it is satisfied by all systems of equations of the form
\[
y - f(x) = 0, \quad y' - f'(x) = 0.
\]
It follows that equation \hyperlink{lie-tg-II-en-Kap-1-Eq-16}{(16)} holds by virtue of the equations
\begin{gather*}
y - f(x) = 0, \quad y' - f'(x) = 0, \quad dy - f'(x) dx = 0, \\
dy' - f''(x) dx = 0,
\end{gather*}
whatever function of $x$ we choose for $f$, or, what amounts to the same thing, that the equation
\[
\{\mathfrak{a}(x, f, f') + f' \cdot \mathfrak{b}(x, f, f') + f'' \cdot \mathfrak{c}(x, f, f')\} dx = 0
\]
holds identically for all values of $dx$ and for every function $f(x)$. But this is possible only if the two equations
\[
\mathfrak{c}(x, f, f') = 0, \quad \mathfrak{a}(x, f, f') + f' \cdot \mathfrak{b}(x, f, f') = 0
\]
hold identically for all numerical values of the quantities $x, f, f'$, so only if \hyperlink{lie-tg-II-en-Kap-1-Eq-16}{(16)} has the form
\[
\mathfrak{b}(x, y, y') \cdot (dy - y' dx) = 0
\]
and is therefore equivalent to the equation $dy - y' dx = 0$.

This gives us the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{1}{4}\textit{The equation $dy - y' dx = 0$ is the only Pfaffian equation that \emph{all} element-$M_1$'s of the plane $x, y$ satisfy. It is even the only Pfaffian equation that \emph{all} element-$M_1$'s of the special form}
\[
y - f(x) = 0, \quad y' - f'(x) = 0
\]
\textit{satisfy.}

This proposition will be useful to us shortly.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{4}

The reasoning in the preceding paragraph leads to a new property of contact transformations, one that characterizes them and therefore gives a new definition of contact transformations.

The property is simply \textit{that when a contact transformation is executed, every element-$M_1$ of the plane $xy$ becomes an element-$M_1$.}

Indeed, if the equations
\[
\Phi(x, y, y') = 0, \quad \Psi(x, y, y') = 0
\]
\Folio{16}{Chapter 1}{lie-II-contents}{\PrintNumber{16}{16}} represent an element-$M_1$, then, as we know, the equation $dy - y'dx = 0$ holds by virtue of the four equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-17}{}
\begin{equation}
\Phi = 0, \qquad \Psi = 0, \qquad d\Phi = 0, \qquad d\Psi = 0. \tag{17}
\end{equation}
If we now use a contact transformation to introduce the new variables $x_1, y_1, y_1'$ in place of $x, y, y'$, then $\Phi$ and $\Psi$ become certain functions $\Phi_1$ and $\Psi_1$ of $x_1, y_1, y_1'$. The system \hyperlink{lie-tg-II-en-Kap-1-Eq-17}{(17)} thus becomes
\hypertarget{lie-tg-II-en-Kap-1-Eq-17p}{}
\begin{equation}
\Phi_1 = 0, \qquad \Psi_1 = 0, \qquad d\Phi_1 = 0, \qquad d\Psi_1 = 0; \tag{17$'$}
\end{equation}
on the other hand, from $dy - y'dx = 0$ we get the new equation $dy_1 - y_1'dx_1 = 0$, which now plainly holds in its turn by virtue of \hyperlink{lie-tg-II-en-Kap-1-Eq-17p}{(17')}. Hence the equations $\Phi_1 = 0$, $\Psi_1 = 0$ too always represent an element-$M_1$.

Conversely, if a transformation
\hypertarget{lie-tg-II-en-Kap-1-Eq-18}{}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P_1(x, y, y') \tag{18}
\end{equation}
is such that it transfers every element-$M_1$ of the plane $xy$ to an element-$M_1$, then it is a contact transformation.

To prove this, imagine executing the transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-18}{(18)} on an arbitrary element-$M_1$ of the form
\hypertarget{lie-tg-II-en-Kap-1-Eq-19}{}
\begin{equation}
y - f(x) = 0, \qquad y' - f'(x) = 0. \tag{19}
\end{equation}
Whatever choice we make for the function $f(x)$, from \hyperlink{lie-tg-II-en-Kap-1-Eq-19}{(19)} we must then get a system of equations
\[
\Phi_1(x_1, y_1, y_1') = 0, \qquad \Psi_1(x_1, y_1, y_1') = 0
\]
that satisfies the Pfaffian equation $dy_1 - y_1'dx_1 = 0$. Thus, if we use \hyperlink{lie-tg-II-en-Kap-1-Eq-18}{(18)} to go back from $x_1, y_1, y_1'$ to the old variables $x, y, y'$, then $dy_1 - y_1'dx_1 = 0$ becomes a certain Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-1-Eq-20}{}
\begin{equation}
dy_1 - y_1'dx_1 = A(x, y, y')dx + B(x, y, y')dy + C(x, y, y')dy' = 0, \tag{20}
\end{equation}
which all systems of equations of the form \hyperlink{lie-tg-II-en-Kap-1-Eq-19}{(19)} plainly satisfy. But by \hyperlink{lie-tg-II-en-Kap-1-Satz-4}{Proposition~4}, \hyperlink{lie-tg-II-en-S-15}{p.~15}, $dy - y'dx = 0$ is the only Pfaffian equation with this property, so the expression
\[
A(x, y, y')dx + B(x, y, y')dy + C(x, y, y')dy'
\]
must be of the form $B(dy - y'dx)$. Thus by virtue of \hyperlink{lie-tg-II-en-Kap-1-Eq-18}{(18)} we have a relation of the form
\[
dy_1 - y_1'dx_1 = B(x, y, y') \cdot (dy - y'dx);
\]
that is, \hyperlink{lie-tg-II-en-Kap-1-Eq-18}{(18)} really is a contact transformation.

This proves that the property just stated characterizes contact transformations of the plane, so we can say:

\par\Needspace{4\baselineskip}
\Folio{17}{Chapter 1}{lie-II-contents}{\PrintNumber{17}{17}} \LieSatz{lie-tg-II-en}{1}{5}\textit{The contact transformations of the plane $x, y$ can also be defined as those line-element transformations of this plane that transfer every element-$M_1$ to an element-$M_1$.}

As we know, an element-$M_1$ of the plane consists either of the $\infty^1$ elements of a curve or of the $\infty^1$ elements of a point. It follows from the new definition of contact transformations that under a contact transformation the $\infty^1$ elements of a curve go over either into the $\infty^1$ elements of a curve or into those of a point. More briefly, under a contact transformation a curve becomes either a curve or a point; on the other hand, a point likewise becomes either a curve or a point.

It is clear that the prolonged point transformations \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)} are the only contact transformations of the plane that transfer every point to a point again.

Now consider a contact transformation that is not a prolonged point transformation, hence one whose equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-21}{}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y') \tag{21}
\end{equation}
give just one relation
\[
\Omega(x, y, x_1, y_1) = 0
\]
between $x, y, x_1, y_1$ alone.

The contact transformation in question transfers the $\infty^1$ line elements of the point $x = a$, $y = b$ to $\infty^1$ line elements whose points satisfy the equation of the curve $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$. Now since these new $\infty^1$ line elements form an element-$M_1$, they are (\hyperlink{lie-tg-II-en-Thm-2}{Theorem~2}, \hyperlink{lie-tg-II-en-S-14}{p.~14}) precisely the line elements of the curve in question. We see, then, that \textit{our contact transformation transforms the point $x = a$, $y = b$ into the curve $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$.} In the same way we see that \textit{it transfers the curve $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ to the point $x_1 = a_1$, $y_1 = b_1$.}\EDNote{fn4}{17}{*)}{In his Analytisch-geometrischen Entwickelungen, Part~2, Plücker considers an arbitrary equation $\Omega(x,\allowbreak{} y,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ and interprets $x, y$ as the coordinates of one point and $x_1, y_1$ as those of a second point. On this interpretation the equation $\Omega = 0$ associates to each point $x = a$, $y = b$ the curve $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$, and correspondingly to each point $x_1 = a_1$, $y_1 = b_1$ the curve $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$. Plücker also points out explicitly that the curves associated to the points $x_1, y_1$ of the curve $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ all pass through a common point. \textit{Probably} Plücker \textit{intended} to show in later work that the equation $\Omega = 0$, or, as he puts it, ``the aequatio directrix $\Omega = 0$'', sets up a correspondence between \textit{all} curves of the plane, associating to curves that touch at a point curves with the same property. In fact, very little needs to be added to Plücker's account to arrive at the starting point of the geometric theory of contact transformations of a plane; it should be said, however, that precisely the same is true of Lagrange's investigations of singular solutions. Lagrange came almost as close as Plücker to the concept of a contact transformation of the plane. (Cf. Lagrange's Leçons sur le calcul des fonctions.)}

\leavevmode \Folio{18}{Chapter 1}{lie-II-contents}{\PrintNumber{18}{18}} \emph{Examples}. By \hyperlink{lie-tg-II-en-S-10}{p.~10} the equation
\[
y + y_1 - xx_1 = 0
\]
defines a contact transformation. Under it the point $x = a$, $y = b$ goes over into the straight line $y_1 - ax_1 + b = 0$, that is, into its \textit{polar} with respect to the conic section $2y - x^2 = 0$. The straight line $y - a_1 x + b_1 = 0$ is transformed into the point $x_1 = a_1$, $y_1 = b_1$, that is, into its \textit{pole} with respect to this conic section.

The contact transformation defined by the equation
\[
(x - x_1)x_1 + (y - y_1)y_1 = 0
\]
transforms every point $x = a$, $y = b$ into a circle that passes through that point and the origin of coordinates and has the segment joining these two points as its diameter. It transfers every straight line to a point, namely the \textit{foot} of the perpendicular dropped to it from the origin of coordinates.

We add a few general remarks here.

If the equation
\[
\Omega(x, y, x_1, y_1) = 0
\]
defines a contact transformation, then under this contact transformation every curve $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ becomes the point $x_1 = a_1$, $y_1 = b_1$; we saw this above.

Conversely, to know whether a given equation of the form
\[
\Omega(x, y, x_1, y_1) = 0
\]
determines a contact transformation, we have to check, by \hyperlink{lie-tg-II-en-S-9}{p.~9}, whether the two equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-22}{}
\begin{equation}
\Omega(x, y, x_1, y_1) = 0, \qquad y' = -\frac{\frac{\partial\Omega}{\partial x}}{\frac{\partial\Omega}{\partial y}} \tag{22}
\end{equation}
can be solved with respect to $x_1$ and $y_1$, or whether they give a relation
\[
V(x, y, y') = 0
\]
\Folio{19}{Chapter 1}{lie-II-contents}{\PrintNumber{19}{19}} between $x, y, y'$ alone. Only in the first case does $\Omega = 0$ determine a contact transformation.

Now if we give the quantities $x_1$ and $y_1$ the fixed values $x_1 = a_1$, $y_1 = b_1$ in equations \hyperlink{lie-tg-II-en-Kap-1-Eq-22}{(22)}, these equations define the line elements of a curve in the family of curves $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$. Combining this observation with what was said above gives us the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{1}{6}\textit{If the family of curves $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ with parameters $a_1, b_1$ is such that the line elements $x, y, y'$ of all the curves of the family satisfy no relation $V(x, y, y') = 0$, then there is one and only one contact transformation}
\[
x_1 = X(x, y, y'), \qquad y_1 = Y(x, y, y'), \qquad y_1' = P(x, y, y')
\]
\textit{that transfers each curve $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ to the point $x_1 = a_1$, $y_1 = b_1$. The equations of this contact transformation are found by solving the equations}
\[
\Omega(x, y, x_1, y_1) = 0, \qquad \frac{\partial\Omega}{\partial x} + y'\frac{\partial\Omega}{\partial y} = 0, \qquad \frac{\partial\Omega}{\partial x_1} + y_1'\frac{\partial\Omega}{\partial y_1} = 0
\]
\textit{for $x_1, y_1, y_1'$.}

If the line elements $x, y, y'$ of all the curves of the family $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ satisfy a relation $V(x, y, y') = 0$, then all curves of this family are integral curves of the differential equation of first order
\[
V\left(x, y, \frac{dy}{dx}\right) = 0.
\]
Since this differential equation has only $\infty^1$ integral curves, the family $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ likewise contains not $\infty^2$ distinct curves, as it seems to, but only $\infty^1$. Thus to say that the line elements of all the curves of a family $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ satisfy no relation of the form $V(x, y, y') = 0$ is to say that the family $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ contains $\infty^2$ distinct curves. This observation gives us an interpretation and leads to a generalization of the proposition just stated.

Suppose we are given an arbitrary family of $\infty^2$ distinct curves, say
\[
W(x, y, \alpha, \beta) = 0.
\]
We assign the curves of this family to the points of the plane by some rule of our choosing, so that each curve of the family corresponds to one point of the plane and each point to one curve of the family. If, then, $a, b$ are the coordinates of the point corresponding to the curve $W(x,\allowbreak{} y,\allowbreak{} \alpha,\allowbreak{} \beta) = 0$ with parameters $\alpha, \beta$, we set
\hypertarget{lie-tg-II-en-Kap-1-Eq-23}{}
\begin{equation}
a = A(\alpha, \beta), \qquad b = B(\alpha, \beta), \tag{23}
\end{equation}
\Folio{20}{Chapter 1}{lie-II-contents}{\PrintNumber{20}{20}} where $A$ and $B$ denote arbitrary independent functions of their arguments.

If we solve equations \hyperlink{lie-tg-II-en-Kap-1-Eq-23}{(23)} with respect to $\alpha$ and $\beta$,
\[
\alpha = \mathfrak{A}(a, b), \qquad \beta = \mathfrak{B}(a, b),
\]
and substitute the resulting expressions for $\alpha, \beta$ into the equation $W(x,\allowbreak{} y,\allowbreak{} \alpha,\allowbreak{} \beta) = 0$, we get an equation
\[
W(x, y, \mathfrak{A}, \mathfrak{B}) = \Omega(x, y, a, b) = 0
\]
that represents exactly the same family of $\infty^2$ curves of the plane $x, y$. By \hyperlink{lie-tg-II-en-Kap-1-Satz-6}{Proposition~6}, then, there is a contact transformation that transfers each curve $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ to the point $x_1 = a$, $y_1 = b$.

This gives us the announced generalization of \hyperlink{lie-tg-II-en-Kap-1-Satz-6}{Proposition~6}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{1}{7}\textit{If we have any family of $\infty^2$ curves $W(x,\allowbreak{} y,\allowbreak{} \alpha,\allowbreak{} \beta) = 0$ in the plane $x, y$ and have associated these curves to the points of the plane by any rule such that one point corresponds to each curve and one curve to each point, there is always one and only one contact transformation of the plane $x, y$ that transfers the curves of the family to the points of the plane, each curve to the point associated to it.}

\emph{Example}. All circles of the same radius $r_0$ taken together form a doubly infinite family of curves
\hypertarget{lie-tg-II-en-Kap-1-Eq-24}{}
\begin{equation}
(x - a)^2 + (y - b)^2 = r_0^2. \tag{24}
\end{equation}
If we assign each of these $\infty^2$ circles its centre, then one of the circles corresponds to each point of the plane, so we have a correspondence of the kind described in \hyperlink{lie-tg-II-en-Kap-1-Satz-7}{Proposition~7}. The contact transformation that transfers each of the $\infty^2$ circles \hyperlink{lie-tg-II-en-Kap-1-Eq-24}{(24)} to its centre is defined by the equations
\begin{gather*}
(x - x_1)^2 + (y - y_1)^2 = r_0^2, \qquad x - x_1 + (y - y_1)y' = 0, \\
x - x_1 + (y - y_1)y_1' = 0 .
\end{gather*}
Solved explicitly, it reads
\hypertarget{lie-tg-II-en-Kap-1-Eq-25}{}
\begin{equation}
x_1 = x + \frac{r_0 y'}{\sqrt{1 + y'^2}}, \qquad y_1 = y - \frac{r_0}{\sqrt{1 + y'^2}}, \qquad y_1' = y', \tag{25}
\end{equation}
so it transfers every line element to a \textit{parallel} one.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{5}

We now want to round out the developments of the last two paragraphs by giving the Pfaffian equation $dy - y'dx = 0$ \Folio{21}{Chapter 1}{lie-II-contents}{\PrintNumber{21}{21}} a conceptual interpretation. In this way we also gain a deeper insight into the nature of element-$M_1$'s.

Suppose we are given any family of $\infty^1$ elements $x, y, y'$ of the plane, say by expressing $x, y, y'$ as functions of an independent variable $t$.

Consider any two infinitely close values $t_0$ and $t_0 + \Delta t$ of $t$, and suppose only that the three differential quotients $\frac{dx}{dt},\allowbreak{} \frac{dy}{dt},\allowbreak{} \frac{dy'}{dt}$ do not all vanish for $t = t_0$. To the values $t_0$ and $t_0 + \Delta t$ correspond two infinitely close elements of our family, $x_0, y_0, y_0'$ and $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y,\allowbreak{} y_0' + \Delta y'$. The points $x_0, y_0$ and $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y$ differ from each other at most by a quantity of the order of $\Delta t$\Sic{2-K003}. In general, the point $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y$ also deviates by a quantity of the same order from the straight line
\[
\mathfrak{y} - y_0 = y_0'(\mathfrak{x} - x_0)
\]
of the element $x_0, y_0, y_0'$, for the expression
\[
\Delta y - y_0' \Delta x,
\]
which can be taken as a measure of this deviation, is in general of first order in $\Delta t$. It can happen, however, that the expression $\Delta y - y_0' \Delta x$ is of second order in $\Delta t$. Then the point $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y$ deviates from the straight line of the element $x_0, y_0, y_0'$ by only a quantity that is infinitely small compared with the separation of the two points $x_0, y_0$ and $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y$. In this case we say \textit{that the two elements of our family, $x_0, y_0, y_0'$ and $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y,\allowbreak{} y_0' + \Delta y'$, are in united position.}

This definition can be put more precisely as follows:

\textit{In the family of $\infty^1$ elements}
\[
x = \alpha(t), \qquad y = \beta(t), \qquad y' = \gamma(t)
\]
\textit{the element $t_0$ is in \emph{united position}\deutsch{vereinigt}\EDNote{fn5}{21}{*)}{\textsc{Lie}, Göttinger Nachrichten, October 1872.} with the infinitely close element $t_0 + \Delta t$ of the family if the expression}
\[
\frac{dy}{dt} - y' \frac{dx}{dt}
\]
\textit{vanishes for $t = t_0$ without all three of $\frac{dx}{dt},\allowbreak{} \frac{dy}{dt},\allowbreak{} \frac{dy'}{dt}$ taking the value zero for $t = t_0$.}

If the expression $\frac{dy}{dt} - y' \frac{dx}{dt}$ vanishes for all values of $t$, \Folio{22}{Chapter 1}{lie-II-contents}{\PrintNumber{22}{22}} then the family of $\infty^1$ elements in question forms an element-$M_1$. Hence in an element-$M_1$ every element is in united position with the infinitely close one. This property can be used directly to define the concept of an element-$M_1$.

The elements of a curve all form an element-$M_1$ because the tangent to the curve at the point $x, y$ deviates from the infinitely close point $x + dx, y + dy$ of the curve by only a quantity infinitely small compared with the separation of the points $x, y$ and $x + dx, y + dy$. The elements of a point $x_0, y_0$ form an element-$M_1$ because they all have the same point and because, as a result, the point of the element $x_0,\allowbreak{} y_0,\allowbreak{} y_0' + dy_0'$ lies on the straight line of the element $x_0, y_0, y_0'$, whatever value $y_0'$ may have.

Using the concept of the united position of two infinitely close elements, we can define the contact transformations of the plane $x, y$ directly as those \textit{element transformations of this plane that transfer infinitely close elements in united position to elements of the same kind.} Now since in an element-$M_1$ every element is in united position with the infinitely close element of the element-$M_1$, a property of contact transformations that we proved earlier is now obvious, namely that under a contact transformation every element-$M_1$ goes over into an element-$M_1$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{6}

We have seen that a contact transformation of the plane $x, y$ transforms every element-$M_1$ of the plane into an element-$M_1$. Since element-$M_1$'s can also be viewed as point figures, we can also say that a contact transformation transfers every curve either to a curve or to a point, and likewise every point either to a curve or to a point. It is clear in itself, by the way, that a curve in general goes over into a curve again: the equation for all curves of the plane depends on an arbitrary function of one argument, whereas the general equations of a point depend on only two arbitrary \textit{parameters}.

Two curves that touch at a common point have a line element in common when viewed as element-$M_1$'s. \textit{Now a contact transformation transforms two element-$M_1$'s with a common line element into two element-$M_1$'s in the same relation to each other.} We thus see that \textit{two curves that touch \Folio{23}{Chapter 1}{lie-II-contents}{\PrintNumber{23}{23}} in general go over under a contact transformation into two curves that again touch. Hence the name \emph{contact} transformation. But it can also happen that one of the two curves becomes a point, which then lies on the curve that the other becomes.}

If the contact transformation arises from a point transformation by prolongation, it of course transforms the points and curves of the plane $x, y$ in exactly the same way as that point transformation. There is nothing further to say about this.

On the other hand, let us consider a contact transformation that is not a prolonged point transformation and see how it transforms given points and given curves.

Let the equation between $x, y, x_1, y_1$ that determines our contact transformation be
\[
\Omega(x, y, x_1, y_1) = 0.
\]
We already know, then (cf. \hyperlink{lie-tg-II-en-S-17}{p.~17}), that under the contact transformation every point $x = a, y = b$ becomes the curve $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$, and every curve $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ becomes the point $x_1 = a_1, y_1 = b_1$. We may add that the $\infty^2$ curves $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ are the only curves of the plane that are transformed into points; this is immediately clear.

Now suppose we are given any curve $\varphi(x, y) = 0$ that is not one of the curves $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ and hence certainly goes over into a curve and not a point.

We can find the curve that $\varphi(x, y) = 0$ becomes as follows:

The $\infty^1$ points of the curve $\varphi(x, y) = 0$ go over into $\infty^1$ curves whose general equation we get by taking the quantities $x^0, y^0$ in
\[
\Omega(x^0, y^0, x_1, y_1) = 0
\]
to be parameters satisfying the equation $\varphi(x^0,\allowbreak{} y^0) = 0$. Every point of the curve $\varphi(x, y) = 0$ has a line element in common with the curve, so the curve $\varphi(x, y) = 0$ becomes a curve that has a line element in common with each of the $\infty^1$ curves
\[
\Omega(x^0, y^0, x_1, y_1) = 0;
\]
in short, it becomes the envelope of these $\infty^1$ curves. To find this envelope, we use familiar rules to form the equations
\[
\frac{\partial \Omega^0}{\partial x^0}\, dx^0 + \frac{\partial \Omega^0}{\partial y^0}\, dy^0 = 0, \qquad \frac{\partial \varphi^0}{\partial x^0}\, dx^0 + \frac{\partial \varphi^0}{\partial y^0}\, dy^0 = 0,
\]
\Folio{24}{Chapter 1}{lie-II-contents}{\PrintNumber{24}{24}} in which $\Omega^0$ and $\varphi^0$ are written for $\Omega(x^0,\allowbreak{} y^0,\allowbreak{} x_1,\allowbreak{} y_1)$ and $\varphi(x^0, y^0)$ for brevity. Eliminating $dx^0$ and $dy^0$ gives
\[
\frac{\partial \Omega^0}{\partial x^0} \frac{\partial \varphi^0}{\partial y^0} - \frac{\partial \Omega^0}{\partial y^0} \frac{\partial \varphi^0}{\partial x^0} = 0,
\]
and if we use $\Omega^0 = 0$ and $\varphi^0 = 0$ to eliminate the parameters $x^0, y^0$ from this equation, we get the equation of the curve we seek.

Here is another way: \textit{Every curve $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$ that touches the curve $\varphi(x, y) = 0$ goes over under the contact transformation into a point $x_1 = a, y_1 = b$ that plainly lies on the curve we are looking for.} Thus we need only find the equation $\psi(a, b) = 0$ that must hold between $a, b$ for the curve $\varphi(x, y) = 0$ to be touched by the curve $\Omega(x,\allowbreak{} y,\allowbreak{} a,\allowbreak{} b) = 0$; then $\psi(x_1, y_1) = 0$ is at once the equation of the curve we are looking for. To find $\psi(a, b) = 0$, we plainly form the equations
\begin{gather*}
\Omega(x, y, a, b) = 0, \qquad \varphi(x, y) = 0 \\
\frac{\frac{\partial \Omega(x, y, a, b)}{\partial x}}{\frac{\partial \Omega(x, y, a, b)}{\partial y}} = \frac{\frac{\partial \varphi(x, y)}{\partial x}}{\frac{\partial \varphi(x, y)}{\partial y}}
\end{gather*}
and then eliminate $x$ and $y$. This agrees with the first method.

Finally, we can proceed purely analytically. By \hyperlink{lie-tg-II-en-S-8}{p.~8} our contact transformation is defined by the equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-26}{}
\begin{equation}
\Omega(x, y, x_1, y_1) = 0, \quad y' = - \frac{\frac{\partial \Omega}{\partial x}}{\frac{\partial \Omega}{\partial y}}, \quad y_1' = - \frac{\frac{\partial \Omega}{\partial x_1}}{\frac{\partial \Omega}{\partial y_1}} . \tag{26}
\end{equation}
The line elements $x, y, y'$ of the curve $\varphi(x, y) = 0$ are given by
\hypertarget{lie-tg-II-en-Kap-1-Eq-27}{}
\begin{equation}
\varphi(x, y) = 0, \qquad \frac{\partial \varphi}{\partial x} + y' \frac{\partial \varphi}{\partial y} = 0. \tag{27}
\end{equation}
Thus to find the line elements of the transformed curve, we need only eliminate $x, y$ and $y'$ from the five equations \hyperlink{lie-tg-II-en-Kap-1-Eq-26}{(26)} and \hyperlink{lie-tg-II-en-Kap-1-Eq-27}{(27)}. We find the equation of the transformed curve itself by eliminating $y_1'$ as well.

Eliminating $y'$ and $y_1'$ gives the equations we already found above,
\[
\frac{\partial \Omega}{\partial x} \frac{\partial \varphi}{\partial y} - \frac{\partial \Omega}{\partial y} \frac{\partial \varphi}{\partial x} = 0, \qquad \Omega = 0, \qquad \varphi = 0,
\]
from which $x$ and $y$ still have to be eliminated. The direct analytic method thus leads to the same calculations as the arguments above.

\leavevmode \Folio{25}{Chapter 1}{lie-II-contents}{\PrintNumber{25}{25}} To state these results briefly, we will call a contact transformation that does not arise by prolonging a point transformation a \textit{proper} contact transformation\deutsch{eigentliche Berührungstransformation}. Then we can say:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{3}\textit{If a proper contact transformation of the plane $x, y$ determines the relation $\Omega(x,\allowbreak{} y,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ between the quantities $x, y, x_1, y_1$, then the connection between a curve $\varphi(x, y) = 0$ and the transformed curve $\varphi_1(x_1,\allowbreak{} y_1) = 0$ can be defined in the following two ways. As the point $x = a, y = b$ runs along the curve $\varphi = 0$, the corresponding curve $\Omega(a,\allowbreak{} b,\allowbreak{} x_1,\allowbreak{} y_1) = 0$ envelops the transformed curve $\varphi_1 = 0$; conversely, as the point $x_1 = a_1, y_1 = b_1$ runs along the curve $\varphi_1 = 0$, the corresponding curve $\Omega(x,\allowbreak{} y,\allowbreak{} a_1,\allowbreak{} b_1) = 0$ envelops the curve $\varphi = 0$.\EDNote{fn6}{25}{*)}{This proposition was first stated in the paper Over en Classe geometriske Transformationer af \textsc{Sophus Lie}, Verhandl. der Ges. d. W. zu Christiania 1871; cf. also Math. Ann. vol.~V, p.~149.}}

\emph{Examples}. The contact transformation defined by the equation
\[
y + y_1 - x x_1 = 0
\]
transfers every point $x = a, y = b$, by \hyperlink{lie-tg-II-en-S-18}{p.~18}, to its polar $y_1 - a x_1 + b = 0$ with respect to the conic section $2y - x^2 = 0$. It therefore plainly transforms every curve into its polar curve with respect to the conic section. The only curves that go over into points rather than curves are the straight lines.

We see that this contact transformation is identical with Poncelet's transformation by reciprocal polars.

The equation
\[
(x - x_1) x_1 + (y - y_1) y_1 = 0
\]
defined a contact transformation that transformed each straight line into the foot of the perpendicular\Sic{2-R1.8} that can be dropped to it from the origin of coordinates. This contact transformation transfers an arbitrary curve to its \textit{pedal curve} with respect to the origin of coordinates. We see this at once when we reflect that the image curve in question must consist of all the points into which the tangents to the original curve go over.

This transformation, too, was considered long ago.

Finally, the equation
\[
(x - x_1)^2 + (y - y_1)^2 = r_0^2
\]
defines a contact transformation that transfers every curve to a \textit{parallel curve}.

\par\Needspace{5\baselineskip}
\Folio{26}{Chapter 1}{lie-II-contents}{\PrintNumber{26}{26}}

\LiePar{lie-tg-II-en}{7}

If the equations
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y')
\]
determine a contact transformation, an identity of the form
\hypertarget{lie-tg-II-en-Kap-1-Eq-28}{}
\begin{equation}
dY - PdX = \rho(x, y, y') \cdot (dy - y'dx) \tag{28}
\end{equation}
holds or, what amounts to the same thing, the three identities
\hypertarget{lie-tg-II-en-Kap-1-Eq-29}{}
\begin{equation}
\left\{
\begin{aligned}
\frac{\partial Y}{\partial x} - P \frac{\partial X}{\partial x} &= -\rho y', \\
\frac{\partial Y}{\partial y} - P \frac{\partial X}{\partial y} &= \rho, \\
\frac{\partial Y}{\partial y'} - P \frac{\partial X}{\partial y'} &= 0
\end{aligned}
\right. \tag{29}
\end{equation}
hold. If we eliminate the quantities $\rho$ and $P$ from these, we see that the following holds identically:
\[
\frac{\partial X}{\partial y'} \left(\frac{\partial Y}{\partial x} + y' \frac{\partial Y}{\partial y}\right) - \frac{\partial Y}{\partial y'} \left(\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}\right) \equiv 0.
\]

Using the customary abbreviation
\[
\frac{\partial F}{\partial y'} \left(\frac{\partial \Phi}{\partial x} + y' \frac{\partial \Phi}{\partial y}\right) - \frac{\partial \Phi}{\partial y'} \left(\frac{\partial F}{\partial x} + y' \frac{\partial F}{\partial y}\right) = [F\Phi],
\]
we can therefore state the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{1}{8}\textit{If the equations}
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y')
\]
\textit{determine a contact transformation\Sic{2-K004}, then the functions $X$ and $Y$ satisfy the identity $[XY] \equiv 0$.}

Conversely, suppose we are given two independent functions $X$ and $Y$ that stand in the relation $[XY] \equiv 0$. Then the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-29}{(29)} are plainly compatible with one another; moreover, they determine $\rho$ and $P$ uniquely.

Indeed, eliminating $\rho$ from \hyperlink{lie-tg-II-en-Kap-1-Eq-29}{(29)} gives the two compatible equations
\begin{gather*}
\frac{\partial Y}{\partial x} + y' \frac{\partial Y}{\partial y} - P\left(\frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}\right) = 0 \\
\frac{\partial Y}{\partial y'} - P \frac{\partial X}{\partial y'} = 0.
\end{gather*}
In any case, these could fail to determine the quantity $P$ only if the two expressions
\[
\frac{\partial X}{\partial y'}, \; \frac{\partial X}{\partial x} + y' \frac{\partial X}{\partial y}
\]
vanished identically, that is, if $X$ were free of all three variables $x, y, y'$; but this is ruled out. So $P$ is \Folio{27}{Chapter 1}{lie-II-contents}{\PrintNumber{27}{27}} uniquely determined; an analogous argument shows that $P$ does not vanish identically. The quantity $\rho$ is uniquely determined by
\[
\frac{\partial Y}{\partial y} - P \frac{\partial X}{\partial y} = \rho, \Sic{2-K005} \]
and plainly $\rho$ cannot vanish identically, since from
\[
\frac{\partial Y}{\partial x} - P \frac{\partial X}{\partial x} = \frac{\partial Y}{\partial y} - P \frac{\partial X}{\partial y} = \frac{\partial Y}{\partial y'} - P \frac{\partial X}{\partial y'} \equiv 0
\]
it would follow in the familiar way (cf. \hyperlink{lie-tg-II-en-S-6}{p.~6}) that $X$ and $Y$ were not independent of one another.

If $P$ and $\rho$ are determined so that equations \hyperlink{lie-tg-II-en-Kap-1-Eq-29}{(29)} become identities, then the equation
\[
dY - PdX = \rho(dy - y'dx)
\]
is also satisfied identically, and the equations
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y')
\]
therefore represent a contact transformation, provided only that the three functions $X, Y, P$ are independent of one another. But they are. Indeed, if $P = \Omega(XY)$, then $dY - PdX$ could be put in the form $V(XY) dU(XY)$. We would then have $dy - y'dx = \frac{V}{\rho} dU$, which is not the case.

This gives us the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{4}\textit{If two independent functions $X$ and $Y$ of the variables $x, y, y'$ stand in the relation $[XY] \equiv 0$, it is always possible, but possible in only one way, to give a function $P$ of $x, y, y'$ such that the equations}
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y')
\]
\textit{represent a contact transformation of the plane $xy$. Conversely, if a contact transformation is determined by the equations $x_1 = X$, $y_1 = Y$, $y_1' = P$, then $[XY] \equiv 0$.}\EDNote{fn7}{27}{*)}{\textsc{Lie}, Kurzes Résumé mehrerer neuen Theorien, Verh. d. Ges. d. W. zu Christiania, April 1871, and Zur analytischen Theorie der Berührungstransformationen, in the same proceedings, June 1873.}

\begin{kleindruck}

Consider any two equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-30}{}
\begin{equation}
x_1 = A(x, y, y'), \quad y_1 = B(x, y, y'), \tag{30}
\end{equation}
where $A$ and $B$ are independent functions of their arguments. It is easy to see that, in a certain sense, these equations associate to each curve $y - f(x) = 0$ of the plane another curve of the same plane. Indeed, to every line element $x, y, y'$ of the curve $y - f(x) = 0$ there corresponds by \hyperlink{lie-tg-II-en-Kap-1-Eq-30}{(30)} a certain point $x_1, y_1$. The points that \Folio{28}{Chapter 1}{lie-II-contents}{\PrintNumber{28}{28}} correspond in this way to the $\infty^1$ line elements of our curve in general form a curve, which is the one that equations \hyperlink{lie-tg-II-en-Kap-1-Eq-30}{(30)} associate to the curve $y - f(x) = 0$.

If, in particular, the independent functions $A$ and $B$ stand in the relation $[AB] \equiv 0$, then by \hyperlink{lie-tg-II-en-Thm-4}{Theorem~4} there is always one and only one contact transformation of the form
\[
x_1 = A(x, y, y'), \quad y_1 = B(x, y, y'), \quad y_1' = C(x, y, y').
\]
It is clear that this contact transformation transfers the curve $y - f(x) = 0$ to exactly the curve already associated to it by the two equations \hyperlink{lie-tg-II-en-Kap-1-Eq-30}{(30)}, as just described.

We return to the case in which equations \hyperlink{lie-tg-II-en-Kap-1-Eq-30}{(30)} are entirely arbitrary and first explain how to find the curve that equations \hyperlink{lie-tg-II-en-Kap-1-Eq-30}{(30)} associate to a given curve $y - f(x) = 0$.

By \hyperlink{lie-tg-II-en-S-12}{p.~12} the $\infty^1$ line elements of the curve $y - f(x) = 0$ are represented by the equations
\[
y - f(x) = 0, \quad y' - f'(x) = 0.
\]
The locus of the $\infty^1$ points $x_1, y_1$ corresponding to these $\infty^1$ line elements by virtue of \hyperlink{lie-tg-II-en-Kap-1-Eq-30}{(30)} is the curve we seek. We therefore find its equation by eliminating $x$ from the two equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-31}{}
\begin{equation}
x_1 = A(x, f(x), f'(x)), \quad y_1 = B(x, f(x), f'(x)) . \tag{31}
\end{equation}
In general, the equation in question can be put in the form $y_1 - f_1(x_1) = 0$.

By equations \hyperlink{lie-tg-II-en-Kap-1-Eq-31}{(31)}, each value of $x$ corresponds to a certain point of the curve $y_1 - f_1(x_1) = 0$. At this point the differential quotient
\[
y_1' = \frac{dy_1}{dx_1} = f_1'(x_1)
\]
has the value
\hypertarget{lie-tg-II-en-Kap-1-Eq-32}{}
\begin{equation}
y_1' = \frac{\frac{dB}{dx}}{\frac{dA}{dx}} = \frac{\frac{\partial B}{\partial x} + y' \frac{\partial B}{\partial y} + y'' \frac{\partial B}{\partial y'}}{\frac{\partial A}{\partial x} + y' \frac{\partial A}{\partial y} + y'' \frac{\partial A}{\partial y'}}, \tag{32}
\end{equation}
where $y''$ is written for $\frac{dy'}{dx}$ and on the right-hand side the substitution
\[
y = f(x), \quad y' = f'(x), \quad y'' = f''(x)
\]
is understood to have been made.

From this we see that in general $y_1'$ is not a function of $x, y, y'$ alone but also depends on the quantity $y''$. Geometrically this comes down to the following. If two curves $y - f(x) = 0$ and $y - \varphi(x) = 0$ touch at a common point $\bar{x}, \bar{y}$, so that they have a line element $\bar{x},\allowbreak{} \bar{y},\allowbreak{} \bar{y}'$ in common, then the two curves $y_1 - f_1(x_1) = 0$ and $y_1 - \varphi_1(x_1) = 0$ that correspond to them by virtue of \hyperlink{lie-tg-II-en-Kap-1-Eq-30}{(30)} do have the point
\[
\bar{x}_1 = A(\bar{x}, \bar{y}, \bar{y}'), \quad \bar{y}_1 = B(\bar{x}, \bar{y}, \bar{y}')
\]
\Folio{29}{Chapter 1}{lie-II-contents}{\PrintNumber{29}{29}} in common, but in general they have different tangents at this point. Only if the two curves $y - f(x) = 0$, $y - \varphi(x) = 0$ osculate at the point $\bar{x}, \bar{y}$ is it certain from the outset that the corresponding curves $y_1 - f_1(x_1) = 0$, $y_1 - \varphi_1(x_1) = 0$ touch each other at the point $\bar{x}_1, \bar{y}_1$.

What, then, must the functions $A$ and $B$ be like if the equations
\begin{equation}
x_1 = A(x, y, y'), \quad y_1 = B(x, y, y') \tag{30}
\end{equation}
are to associate, at least in general, two curves that touch to two curves that merely touch? In other words, under what circumstances is the expression \hyperlink{lie-tg-II-en-Kap-1-Eq-32}{(32)} for $y_1'$\Sic{2-K006} a function of $x, y, y'$ alone, independent of $y''$? Plainly, it is necessary and sufficient that $A$ and $B$ satisfy the equation
\[
\frac{\frac{\partial B}{\partial x} + y' \frac{\partial B}{\partial y}}{\frac{\partial A}{\partial x} + y' \frac{\partial A}{\partial y}} = \frac{\frac{\partial B}{\partial y'}}{\frac{\partial A}{\partial y'}}
\]
or the equivalent equation
\[
\frac{\partial A}{\partial y'} \left(\frac{\partial B}{\partial x} + y' \frac{\partial B}{\partial y}\right) - \frac{\partial B}{\partial y'} \left(\frac{\partial A}{\partial x} + y' \frac{\partial A}{\partial y}\right) = [AB] = 0 
\]
identically. Hence this occurs if and only if the equations \hyperlink{lie-tg-II-en-Kap-1-Eq-30}{(30)} can be completed to a contact transformation by adding an equation of the form
\[
y_1' = C(x, y, y') .
\]

We state this result as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{1}{9}\textit{If $A$ and $B$ are independent functions of $x, y, y'$, then the equations}
\begin{equation}
x_1 = A(x, y, y'), \quad y_1 = B(x, y, y') \tag{30}
\end{equation}
\textit{associate to the $\infty^1$ line elements of a curve in general $\infty^1$ points $x_1, y_1$ that form a new curve, and in this way a new curve corresponds to every curve of the plane. If two given curves touch, the two corresponding curves in general do not touch; they always touch if and only if the expression $[AB]$ vanishes identically. In this case a contact transformation transfers all curves of the plane to the curves that} \hyperlink{lie-tg-II-en-Kap-1-Eq-30}{(30)} \textit{associates to them.}

\end{kleindruck}

Besides the identity $[X, Y] \equiv 0$, there is another similar identity between the functions $X, Y$ and $P$ of a contact transformation
\hypertarget{lie-tg-II-en-Kap-1-Eq-33}{}
\begin{equation}
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = P(x, y, y') \tag{33}
\end{equation}
of the plane $xy$, which we can easily find.

Since \hyperlink{lie-tg-II-en-Kap-1-Eq-33}{(33)} is a contact transformation, we have
\[
dY - PdX \equiv \rho(x, y, y') \cdot (dy - y'dx).
\]
\Folio{30}{Chapter 1}{lie-II-contents}{\PrintNumber{30}{30}} But identically
\[
dY - PdX \equiv d(Y - PX) + XdP,
\]
so we also have
\[
d(Y - PX) + XdP \equiv \rho(x, y, y') \cdot (dy - y'dx).
\]
That is, the equations
\[
x_2 = -P, \quad y_2 = Y - PX, \quad y_2' = X
\]
must also represent a contact transformation of the plane $xy$. By \hyperlink{lie-tg-II-en-Kap-1-Satz-8}{Proposition~8} above, \hyperlink{lie-tg-II-en-S-26}{p.~26}, we therefore also have
\hypertarget{lie-tg-II-en-Kap-1-Eq-34}{}
\begin{equation}
[P, Y - PX] \equiv 0. \tag{34}
\end{equation}

\begin{kleindruck}

A couple of applications will show how fruitful this observation is.

We can ask for all contact transformations that leave the direction of each element unchanged.

The transformations in question plainly have the form
\[
x_1 = X(x, y, y'), \quad y_1 = Y(x, y, y'), \quad y_1' = y'.
\]
From identity \hyperlink{lie-tg-II-en-Kap-1-Eq-34}{(34)} it follows that $Y - PX$ satisfies the partial differential equation of first order
\[
[Pf] = [y'f] = 0
\]
in the three variables $x, y, y'$. But we know two independent solutions of this differential equation, namely $y'$ and $y - xy'$, so we have
\[
Y - PX = y_1 - y_1' x_1 = \Omega(y', y - xy').
\]
If we substitute this value together with $P = y'$ into the equation
\[
d(Y - PX) + XdP = \rho(dy - y'dx) ,
\]
then by setting the coefficient of $dy'$ equal to zero we find
\[
X = -\frac{\partial}{\partial y'} \Omega(y', y - xy').
\]
Thus the transformations we seek have the form
\hypertarget{lie-tg-II-en-Kap-1-Eq-35}{}
\begin{equation}
\left\{
\begin{aligned}
x_1 &= -\frac{\partial}{\partial y'} \Omega(y', y - xy'), \quad y_1' = y', \\
y_1 &= \Omega(y', y - xy') - y' \cdot \frac{\partial}{\partial y'} \Omega(y', y - xy').
\end{aligned}
\right. \tag{35}
\end{equation}
Here the function $\Omega$ is completely arbitrary, since by virtue of equations \hyperlink{lie-tg-II-en-Kap-1-Eq-35}{(35)} we have
\[
dy_1 - y_1' dx_1 = \frac{\partial \Omega}{\partial y} (dy - y'dx),
\]
whatever function of its arguments $\Omega$ may be.

In much the same way we find all contact transformations that transfer parallel line elements to parallel ones. Their general form is:

\end{kleindruck}

\leavevmode \Folio{31}{Chapter 1}{lie-II-contents}{\PrintNumber{31}{31}}
\begin{align*}
x_1 &= - \frac{\frac{\partial}{\partial y'} \Omega(y', y - xy')}{F'(y')}, \qquad y_1' = F(y'), \\
y_1 &= \Omega(y', y - xy') - \frac{F(y')}{F'(y')} \cdot \frac{\partial}{\partial y'} \Omega(y', y - xy'),
\end{align*}
where $F(y')$ and $\Omega(y', y - xy')$ denote arbitrary functions of their arguments.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{8}

The theory of contact transformations of a plane developed above is of importance for the theory of ordinary differential equations in two variables.

First, introducing the concepts of a line element and an element-$M_1$ leads us to generalize the problem of integrating an ordinary differential equation of the \textit{first} order
\[
W(x, y, y') = 0 .
\]
We can plainly replace this problem with the following, slightly more general one: \textit{find all element-$M_1$'s whose line elements $x, y, y'$ satisfy the equation $W(x, y, y') = 0$.}\EDNote{fn8}{31}{*)}{\textsc{Lie}, Göttinger Nachrichten, October 1872; cf. also the Verhandlungen der Ges. d. W. zu Christiania 1871 and 1874, and Math. Ann. vols.~V and IX.}

On this understanding, curves are not the only admissible solutions of the differential equation $W = 0$; every point whose line elements satisfy the equation $W = 0$ counts as a solution as well.

It is easy to see, further, that every known contact transformation lets us write down an unlimited number of immediately integrable differential equations of first order.

A contact transformation is determined by two independent functions $X(x, y, y')$ and $Y(x, y, y')$ that stand in the relation $[X, Y] \equiv 0$. Now it is clear that the equations $X = a$, $Y = b$ define those line elements $x, y, y'$ that the contact transformation in question transfers to the line elements of the point $x_1 = a$, $y_1 = b$. These line elements of course form an element-$M_1$, so we have, first of all, the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{1}{10}\textit{If $X$ and $Y$ are independent functions of $x, y, y'$ that stand in the relation $[XY] \equiv 0$, then for every system of values $a, b$ the two equations $X = a$, $Y = b$ represent the line elements of an element-$M_1$.}

\leavevmode \Folio{32}{Chapter 1}{lie-II-contents}{\PrintNumber{32}{32}} Now suppose we are given any differential equation of the form $Y - \Omega(X) = 0$. Then plainly we also have
\[
[Y - \Omega(X), X] \equiv 0,
\]
so for each value of $a$ the equations
\[
Y - \Omega(X) = 0, \qquad X = a
\]
represent an element-$M_1$, and indeed one whose line elements satisfy the equation $Y - \Omega(X) = 0$. If, then, we eliminate the quantity $y'$ from the equations just written, we get an equation between $x, y$ and $a$ that for every value of the arbitrary constant $a$ represents an integral curve of the differential equation $Y - \Omega(X) = 0$. We get $\infty^1$ integral curves of this differential equation and hence a complete solution.

Here it is of course assumed that $X$, and hence $Y$ as well, contains the quantity $y'$, so that the contact transformation
\[
x_1 = X, \qquad y_1 = Y, \qquad y_1' = \frac{\frac{\partial Y}{\partial y'}}{\frac{\partial X}{\partial y'}}
\]
is not merely a prolonged point transformation. With this assumption, we can therefore state the proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{1}{11}\textit{If the functions $X(x, y, y')$ and $Y(x, y, y')$, both of which actually contain $y'$, stand in the relation $[X, Y] \equiv 0$, then every differential equation of the form $Y - \Omega(X) = 0$ is immediately integrable. Its complete solution is found by eliminating $y'$ from the two equations}
\[
Y - \Omega(X) = 0, \qquad X = a
\]
\textit{and taking $a$ as the integration constant.}

The preceding proposition has a very simple meaning. When the contact transformation
\hypertarget{lie-tg-II-en-Kap-1-Eq-36}{}
\begin{equation}
x_1 = X, \qquad y_1 = Y, \qquad y_1' = \frac{\frac{\partial Y}{\partial y'}}{\frac{\partial X}{\partial y'}} \tag{36}
\end{equation}
is executed, the differential equation $Y - \Omega(X) = 0$ goes over into the differential equation $y_1 - \Omega(x_1) = 0$, which does not contain $y_1'$. The latter defines the family of $\infty^2$ line elements whose points lie on the curve $y_1 - \Omega(x_1) = 0$. We can therefore immediately give $\infty^1$ element-$M_1$'s that satisfy the equation $y_1 - \Omega(x_1) = 0$: every point of the curve $y_1 - \Omega(x_1) = 0$ is just such an element-$M_1$. If we now look for the $\infty^1$ curves that go over into the $\infty^1$ points of the curve $y_1 - \Omega(x_1) = 0$ \Folio{33}{Chapter 1}{lie-II-contents}{\PrintNumber{33}{33}} under the contact transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-36}{(36)}, we find the $\infty^1$ integral curves of the differential equation $Y - \Omega(X) = 0$ given in the proposition.

\textit{The problem of integrating a differential equation of first order $W(x, y, y') = 0$ can thus be solved by finding a contact transformation that brings the equation $W(x, y, y') = 0$ into the form $w(x_1, y_1) = 0$ or, if we wish, into the form $y_1 = 0$.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{9}

Finally, one more application of contact transformations to ordinary differential equations of second order in $x$ and $y$.

An ordinary differential equation of second order
\[
y'' = u(x, y, y')
\]
has $\infty^2$ integral curves
\[
U(x, y, a, b) = 0.
\]
Now we know from \hyperlink{lie-tg-II-en-S-19}{p.~19}, \hyperlink{lie-tg-II-en-Kap-1-Satz-6}{Proposition~6}, that the equation
\[
U(x, y, x_1, y_1) = 0
\]
defines a certain contact transformation of the $xy$-plane, which we find by solving the equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-37}{}
\begin{equation}
U(x, y, x_1, y_1) = 0, \quad \frac{\partial U}{\partial x} + y' \frac{\partial U}{\partial y} = 0, \quad \frac{\partial U}{\partial x_1} + y_1' \frac{\partial U}{\partial y_1} = 0 \tag{37}
\end{equation}
with respect to $x_1, y_1, y_1'$\Sic{2-K009}. This contact transformation transfers the curve $U(x, y, a, b) = 0$ with parameters $a, b$ to the point $x_1 = a$, $y_1 = b$. So we see:

\textit{For every ordinary differential equation of second order}
\[
y'' = u(x, y, y')
\]
\textit{we can give a contact transformation that transfers the $\infty^2$ integral curves of this differential equation to the $\infty^2$ points of the plane $x, y$.}

The arguments on \hyperlink{lie-tg-II-en-S-19}{p.~19} f. also show that besides the contact transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-37}{(37)} there are infinitely many other contact transformations, easy to specify, that do the same thing.

Now suppose we are given any other differential equation of second order, say
\[
y'' = v(x, y, y'),
\]
with the $\infty^2$ integral curves
\[
V(x, y, a, b) = 0.
\]
We can at once give a contact transformation that transfers \Folio{34}{Chapter 1}{lie-II-contents}{\PrintNumber{34}{34}} the points of the plane to the integral curves of $y'' = v(x, y, y')$: we find it by solving the equations
\hypertarget{lie-tg-II-en-Kap-1-Eq-38}{}
\begin{equation}
V(x_2, y_2, x_1, y_1) = 0, \quad \frac{\partial V}{\partial x_2} + y_2' \frac{\partial V}{\partial y_2} = 0, \quad \frac{\partial V}{\partial x_1} + y_1' \frac{\partial V}{\partial y_1} = 0 \tag{38}
\end{equation}
with respect to $x_2, y_2, y_2'$.

We now have two contact transformations, the first of which transfers the integral curves of the equation $y'' = u(x, y, y')$ to the points of the plane, while the second turns the points of the plane into the integral curves of $y'' = v(x, y, y')$. If we apply these two contact transformations one after the other, we get another contact transformation, by \hyperlink{lie-tg-II-en-S-11}{p.~11}, and plainly one that transfers the integral curves of $y'' = u(x, y, y')$ to the integral curves of $y'' = v(x, y, y')$. But every differential equation of second order is completely defined by its $\infty^2$ integral curves, so the contact transformation we have found clearly also turns the differential equation $y'' = u(x, y, y')$ into the equation $y'' = v(x, y, y')$. Here we can replace the contact transformation \hyperlink{lie-tg-II-en-Kap-1-Eq-37}{(37)} by any other contact transformation that transfers the integral curves of the differential equation $y'' = u(x, y, y')$ to the points of the plane.

We find the equations of the contact transformation just discussed, which transfers the differential equation $y'' = u(x, y, y')$ to $y'' = v(x, y, y')$, of course by eliminating $x_1, y_1, y_1'$ from \hyperlink{lie-tg-II-en-Kap-1-Eq-37}{(37)} and \hyperlink{lie-tg-II-en-Kap-1-Eq-38}{(38)} and solving the resulting equations with respect to $x_2, y_2, y_2'$.

Since the two differential equations $y'' = u(x, y, y')$ and $y'' = v(x, y, y')$ are entirely arbitrary, we have the following important theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{5}\textit{Every ordinary differential equation of second order $y'' - \varphi(x,\allowbreak{} y,\allowbreak{} y') = 0$ in the plane can be transferred to any other such equation by a \gesperrt{contact transformation}; there are even infinitely many contact transformations that do this}.\EDNote{fn9}{34}{*)}{Cf. \textsc{Lie}, Gött. Nachr. 1874, pp.~538--539, and also Oct. 1872. In light of the arguments in the text, which agree with the notes just cited, a claim in the footnote on p.~1029 of Clebsch's Vorlesungen über Geometrie, revised and edited by Lindemann, 1876, needs to be amended. We may take this occasion to recall that the discussion of contact transformations in this work, excellent in many respects, is \textit{not} Clebsch's, but was written only several years after his death, drawing on the literature that had appeared in the meantime. Although the editor, who deserves much credit, presented the essentials correctly, the inaccurate \textit{title} of the work has nevertheless led to several misunderstandings. In particular, it is \textit{wrong} for some authors to ascribe the important concept of an element manifold to Clebsch (cf. the footnote on \hyperlink{lie-tg-II-en-S-14}{p.~14}).}

\leavevmode \Folio{35}{Chapter 2}{lie-II-contents}{\PrintNumber{35}{35}} This means that an ordinary differential equation of second order has no property that remains invariant under all contact transformations. Every ordinary differential equation of third order $y''' - w(x,\allowbreak{} y,\allowbreak{} y',\allowbreak{} y'') = 0$, on the other hand, and every one of higher order, has such properties.

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{2}{Some Definitions and General Propositions.}{Chapter 2. Some Definitions and General Propositions.}

In this chapter we bring together some definitions that we will use often in the investigations that follow. We also give, without proof, a few familiar propositions that are often applied in the theory of differential equations and that we, too, will use continually in what follows.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{10}

When we consider a system of equations
\hypertarget{lie-tg-II-en-Kap-2-Eq-1}{}
\begin{equation}
\Phi_1(x_1, \dots, x_n) = 0, \dots, \Phi_q(x_1, \dots, x_n) = 0 \tag{1}
\end{equation}
among certain variables $x_1, \dots, x_n$, we always assume, as in Vol.~I (cf. p.~108 there), \textit{that not all the $q \times q$ determinants of the matrix
\hypertarget{lie-tg-II-en-Kap-2-Eq-2}{}
\begin{equation}
\begin{vmatrix}
\frac{\partial \Phi_1}{\partial x_1} & \cdots & \frac{\partial \Phi_1}{\partial x_n} \\[1ex]
\cdot & \cdots & \cdot \\[1ex]
\frac{\partial \Phi_q}{\partial x_1} & \cdots & \frac{\partial \Phi_q}{\partial x_n}
\end{vmatrix} \tag{2}
\end{equation}
vanish as a consequence of the system} \hyperlink{lie-tg-II-en-Kap-2-Eq-1}{(1)}. A system that meets this requirement contains exactly $q$ independent equations; we therefore sometimes call it, for short, \textit{$q$-term}. In general, we exclude systems of equations that do not meet our requirement.

Suppose, for example, that the determinant
\[
\sum \pm \frac{\partial \Phi_1}{\partial x_1} \cdots \frac{\partial \Phi_q}{\partial x_q}
\]
does not vanish as a consequence of \hyperlink{lie-tg-II-en-Kap-2-Eq-1}{(1)}. Then the differential equations \Folio{36}{Chapter 2}{lie-II-contents}{\PrintNumber{36}{36}}
\[
\sum_{i=1}^n \frac{\partial \Phi_1}{\partial x_i} dx_i = 0, \dots, \sum_{i=1}^n \frac{\partial \Phi_q}{\partial x_i} dx_i = 0
\]
can be solved with respect to $dx_1, \dots, dx_q$, and the coefficients in the resulting formulas are in general regular for the systems of values $x_1, \dots, x_n$ that satisfy \hyperlink{lie-tg-II-en-Kap-2-Eq-1}{(1)}. But from this it follows, as is well known, that the finite equations \hyperlink{lie-tg-II-en-Kap-2-Eq-1}{(1)} can be solved with respect to the variables $x_1, \dots, x_q$. If
\[
x_1 = \varphi_1(x_{q+1}, \dots, x_n), \dots, x_q = \varphi_q(x_{q+1}, \dots, x_n)
\]
is the solved form, the equations
\[
\Phi_1(\varphi_1, \dots, \varphi_q, x_{q+1}, \dots, x_n) = 0, \dots, \Phi_q(\varphi_1, \dots, \varphi_q, x_{q+1}, \dots, x_n) = 0
\]
hold identically for all values of $x_{q+1}, \dots, x_n$.

If a system of equations
\[
\Omega_1(x_1, \dots, x_n) = 0, \dots, \Omega_m(x_1, \dots, x_n) = 0 \range{m \leqslant q}
\]
is satisfied by all systems of values $x_1, \dots, x_n$ that satisfy the $q$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$, we say that it holds as a consequence of the latter system of equations, or simply that it is a consequence of it.

Two $q$-term systems of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$ and $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_q = 0$ are called \textit{equivalent} if every system of values $x_1, \dots, x_n$ that satisfies one also satisfies the other, so that each system of equations is a consequence of the other. For equivalence it is necessary and sufficient that \textit{one} solved form $x_1 = \varphi_1,\allowbreak{} \allowbreak{}\dots, x_q = \varphi_q$ of the first system satisfy the second identically. If this condition is met, then every solved form of either system also satisfies the other identically, so that of two equivalent systems of equations either can be replaced by the other.

If a given system of equations
\begin{equation}
\Phi_1(x_1, \dots, x_n) = 0, \dots, \Phi_q(x_1, \dots, x_n) = 0 \tag{1}
\end{equation}
in the $n$ variables $x_1, \dots, x_n$ meets the requirement that not all the $q \times q$ determinants of the corresponding matrix \hyperlink{lie-tg-II-en-Kap-2-Eq-2}{(2)} vanish as a consequence of it, then the \textit{extended} system of equations
\hypertarget{lie-tg-II-en-Kap-2-Eq-3}{}
\begin{equation}
\left\{
\begin{gathered}
\Phi_1(x_1, \dots, x_n) = 0, \dots, \Phi_q(x_1, \dots, x_n) = 0 \\
\sum_{i=1}^n \frac{\partial \Phi_1}{\partial x_i} dx_i = 0, \dots, \sum_{i=1}^n \frac{\partial \Phi_q}{\partial x_i} dx_i = 0
\end{gathered}
\right. \tag{3}
\end{equation}
in the $2n$ variables $x_1, \dots, x_n,\allowbreak{} dx_1, \dots, dx_n$ is likewise such that not all the $2q \times 2q$ determinants of its corresponding \Folio{37}{Chapter 2}{lie-II-contents}{\PrintNumber{37}{37}} matrix vanish as a consequence of it. Indeed, these $2q \times 2q$ determinants include the squares of the $q \times q$ determinants of the matrix \hyperlink{lie-tg-II-en-Kap-2-Eq-2}{(2)}.

\textit{If the two systems of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$} and \textit{$\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_q = 0$ in the variables $x_1, \dots, x_n$ are equivalent, then the extended systems of equations}
\begin{equation}
\Phi_1 = 0, \dots, \Phi_q = 0, \sum_{i=1}^n \frac{\partial \Phi_1}{\partial x_i} dx_i = 0, \dots, \sum_{i=1}^n \frac{\partial \Phi_q}{\partial x_i} dx_i = 0 \tag{3}
\end{equation}
\textit{and}
\hypertarget{lie-tg-II-en-Kap-2-Eq-3p}{}
\begin{equation}
\Psi_1 = 0, \dots, \Psi_q = 0, \sum_{i=1}^n \frac{\partial \Psi_1}{\partial x_i} dx_i = 0, \dots, \sum_{i=1}^n \frac{\partial \Psi_q}{\partial x_i} dx_i = 0 \tag{3$'$}
\end{equation}
\textit{in the $2n$ variables $x_1, \dots, x_n,\allowbreak{} dx_1, \dots, dx_n$ are equivalent to each other;} in other words, \textit{under this assumption every system of values $x_1, \dots, x_n,\allowbreak{} dx_1, \dots, dx_n$ that satisfies \textup{\hyperlink{lie-tg-II-en-Kap-2-Eq-3}{(3)}} also satisfies \textup{\hyperlink{lie-tg-II-en-Kap-2-Eq-3p}{(3')}}, and conversely.}

Thus if, after the substitution
\hypertarget{lie-tg-II-en-Kap-2-Eq-4}{}
\begin{equation}
dx_1 = \xi_1(x_1, \dots, x_n) \cdot dt, \dots, dx_n = \xi_n(x_1, \dots, x_n) \cdot dt, \tag{4}
\end{equation}
the system of equations \hyperlink{lie-tg-II-en-Kap-2-Eq-3}{(3)} is satisfied by all systems of values $x_1, \dots, x_n$ that satisfy the equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$, then after the substitution \hyperlink{lie-tg-II-en-Kap-2-Eq-4}{(4)} the system of equations \hyperlink{lie-tg-II-en-Kap-2-Eq-3p}{(3')} is in turn satisfied by all systems of values $x_1, \dots, x_n$ that satisfy $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_q = 0$. We can also put this as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{2}{1}\textit{If the two $q$-term systems of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$ and $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_q = 0$ in the variables $x_1, \dots, x_n$ are equivalent to each other, and the $q$ equations}
\[
\sum_{i=1}^n \xi_i(x_1, \dots, x_n) \frac{\partial \Phi_\kappa}{\partial x_i} = 0 \range{\kappa = 1 \cdots q}
\]
\textit{all hold as a consequence of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$, then the $q$ equations}
\[
\sum_{i=1}^n \xi_i(x_1, \dots, x_n) \frac{\partial \Psi_\kappa}{\partial x_i} = 0 \range{\kappa = 1 \cdots q}
\]
\textit{all hold as a consequence of $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_q = 0$ as well.}

We will make important use of this self-evident proposition in what follows, but for convenience we will first put it in another form. To do so, we introduce the \textit{expression} ``\textit{infinitesimal transformation}''.

We say (just as in Vol.~I, pp.~53 ff.) that $n$ equations of the form
\[
dx_1 = \xi_1(x_1, \dots, x_n) \cdot dt, \dots, dx_n = \xi_n(x_1, \dots, x_n) \cdot dt,
\]
\Folio{38}{Chapter 2}{lie-II-contents}{\PrintNumber{38}{38}} \textit{in which $dt$ denotes any infinitely small quantity, determine an \emph{infinitesimal transformation}\deutsch{infinitesimale Transformation} of the variables $x_1, \dots, x_n$.}

We expressly point out that in this first Part of the present volume we use the \textit{expression} ``infinitesimal transformation'' \textit{only as a shorthand}. We will not take as known the connection between the \textit{concept} ``infinitesimal transformation'' and the concept of a one-term group introduced in Vol.~I until the third Part of this volume.

We also say (in agreement with Vol.~I): \textit{The $q$-term system of equations}
\[
\Omega_1(x_1, \dots, x_n) = 0, \dots, \Omega_q(x_1, \dots, x_n) = 0
\]
\textit{\emph{admits}\deutsch{gestattet} the infinitesimal transformation}
\[
dx_1 = \xi_1(x_1, \dots, x_n) \cdot dt, \dots, dx_n = \xi_n(x_1, \dots, x_n) \cdot dt
\]
\textit{if the $q$ equations}
\[
\xi_1(x_1 \cdot\cdot x_n) \frac{\partial \Omega_\kappa}{\partial x_1} + \cdots + \xi_n(x_1, \dots, x_n) \frac{\partial \Omega_\kappa}{\partial x_n} = 0 \range{\kappa = 1 \cdots q}
\]
\textit{all hold as a consequence of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$.} We also sometimes use the word \textit{allow} in place of admit.

With this terminology, we can state the proposition above as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{2}{2}\textit{If a $q$-term system of equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ in the variables $x_1, \dots, x_n$ admits the infinitesimal transformation}
\[
dx_1 = \xi_1(x_1, \dots, x_n) \cdot dt, \dots, dx_n = \xi_n(x_1, \dots, x_n) \cdot dt,
\]
\textit{then every equivalent system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$ also admits this infinitesimal transformation.}

In many cases it would be cumbersome actually to write down the $n$ equations
\begin{equation}
dx_1 = \xi_1(x_1, \dots, x_n) \cdot dt, \dots, dx_n = \xi_n(x_1, \dots, x_n) \cdot dt \tag{4}
\end{equation}
that determine an infinitesimal transformation. As in Vol.~I, we avoid this inconvenience by introducing a symbol for the infinitesimal transformation \hyperlink{lie-tg-II-en-Kap-2-Eq-4}{(4)}.

In fact, if we take $f$ to be an arbitrary function of $x_1, \dots, x_n$, we can read off the $n$ functions $\xi_1, \dots, \xi_n$ directly from the expression
\[
\xi_1(x_1, \dots, x_n) \frac{\partial f}{\partial x_1} + \cdots + \xi_n(x_1, \dots, x_n) \frac{\partial f}{\partial x_n} = Xf,
\]
so that the single \Folio{39}{Chapter 2}{lie-II-contents}{\PrintNumber{39}{39}} expression $Xf$ completely determines the $n$ equations \hyperlink{lie-tg-II-en-Kap-2-Eq-4}{(4)} and can therefore replace them altogether. For this reason, as in Vol.~I, we introduce the expression $Xf$ as a symbol for the infinitesimal transformation \hyperlink{lie-tg-II-en-Kap-2-Eq-4}{(4)}, and speak simply of the infinitesimal transformation $Xf$.

Now we can say: \textit{The $q$-term system of equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ admits the infinitesimal transformation $Xf$ if the $q$ expressions $X\Omega_1,\allowbreak{} \allowbreak{}\dots, X\Omega_q$ vanish as a consequence of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$.}

To illustrate what we have just said, let us look a little more closely at the case $n = 3$.

If we interpret $x_1, x_2, x_3$ as rectangular coordinates in thrice-extended space, then \textit{the infinitesimal transformation
\hypertarget{lie-tg-II-en-Kap-2-Eq-5}{}
\begin{equation}
dx_i = \xi_i(x_1, x_2, x_3) \cdot dt \range{i = 1, 2, 3} \tag{5}
\end{equation}
assigns a definite direction $dx_1 : dx_2 : dx_3$ to every point $x_1, x_2, x_3$ at which $\xi_1, \xi_2, \xi_3$ do not all vanish.}

\textit{Now if the equation $\Omega(x_1,\allowbreak{} x_2,\allowbreak{} x_3) = 0$ admits the infinitesimal transformation \textup{\hyperlink{lie-tg-II-en-Kap-2-Eq-5}{(5)}}, then either $\xi_1, \xi_2, \xi_3$ all vanish at every point of the surface $\Omega(x_1,\allowbreak{} x_2,\allowbreak{} x_3) = 0$, or at each of its points this surface is touched by the direction $dx_1 : dx_2 : dx_3$ that the infinitesimal transformation \textup{\hyperlink{lie-tg-II-en-Kap-2-Eq-5}{(5)}} associates to that point. This geometric interpretation of what it means for $\Omega = 0$ to admit the infinitesimal transformation \textup{\hyperlink{lie-tg-II-en-Kap-2-Eq-5}{(5)}} also gives us the proposition above: every equation equivalent to $\Omega = 0$ likewise allows the infinitesimal transformation \textup{\hyperlink{lie-tg-II-en-Kap-2-Eq-5}{(5)}}.}

If a two-term system of equations
\[
\Omega_1(x_1, x_2, x_3) = 0, \qquad \Omega_2(x_1, x_2, x_3) = 0
\]
admits the infinitesimal transformation \hyperlink{lie-tg-II-en-Kap-2-Eq-5}{(5)}, then either $\xi_1, \xi_2, \xi_3$ vanish at every point of the curve $\Omega_1 = 0,\allowbreak{} \Omega_2 = 0$, or the directions $dx_1 : dx_2 : dx_3$ that the infinitesimal transformation \hyperlink{lie-tg-II-en-Kap-2-Eq-5}{(5)} associates to the points of the curve $\Omega_1 = 0,\allowbreak{} \Omega_2 = 0$ always coincide with the corresponding tangents to the curve.

Finally, if a three-term system of equations
\[
x_1 = a_1, \qquad x_2 = a_2, \qquad x_3 = a_3
\]
admits the infinitesimal transformation \hyperlink{lie-tg-II-en-Kap-2-Eq-5}{(5)}, then $\xi_1, \xi_2, \xi_3$ all vanish at the point $x_1 = a_1,\allowbreak{} x_2 = a_2,\allowbreak{} x_3 = a_3$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{11}

We call an equation of the form
\hypertarget{lie-tg-II-en-Kap-2-Eq-6}{}
\begin{equation}
\alpha_1(x_1, \dots, x_n) dx_1 + \cdots + \alpha_n(x_1, \dots, x_n) dx_n = 0 \tag{6}
\end{equation}
\Folio{40}{Chapter 2}{lie-II-contents}{\PrintNumber{40}{40}} a \textit{Pfaffian \emph{equation}}, and call its left-hand side a \textit{Pfaffian \emph{expression}}.

If we use a transformation
\[
x_i' = f_i(x_1, \dots, x_n) \range{i = 1 \cdots n}
\]
to introduce the new variables $x'$ in place of the $x$ in the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-2-Eq-6}{(6)}, we get a new Pfaffian equation in the $x'$:
\[
\bar{\alpha}_1(x_1', \dots, x_n') dx_1' + \cdots + \bar{\alpha}_n(x_1', \dots, x_n') dx_n' = 0.
\]
This equation may have the same form as the original, in that it differs from the equation
\[
\alpha_1(x_1', \dots, x_n') dx_1' + \cdots + \alpha_n(x_1', \dots, x_n') dx_n' = 0
\]
only by a factor that is a function of $x_1', \dots, x_n'$. In this case we say that the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-2-Eq-6}{(6)} \textit{remains invariant} under the transformation in question, or that it \textit{admits} or \textit{allows} the transformation.

A necessary and sufficient condition for the Pfaffian \textit{equation} \hyperlink{lie-tg-II-en-Kap-2-Eq-6}{(6)} to be invariant under the transformation
\[
x_1' = f_1, \dots, x_n' = f_n
\]
is therefore that an equation of the form
\[
\sum_{i=1}^n \alpha_i(x_1', \dots, x_n') dx_i' = \rho \sum_{i=1}^n \alpha_i(x_1, \dots, x_n) dx_i
\]
hold identically, where $\rho$ denotes a function of $x_1, \dots, x_n$. If the Pfaffian \textit{expression} $\sum \alpha_i dx_i$ is itself to remain invariant, then the function $\rho$ must have the particular value $1$.

If the Pfaffian equation
\begin{equation}
\alpha_1(x_1, \dots, x_n) dx_1 + \cdots + \alpha_n(x_1, \dots, x_n) dx_n = 0 \tag{6}
\end{equation}
is satisfied by all systems of values $x_1, \dots, x_n,\allowbreak{} dx_1, \dots, dx_n$ that satisfy both the system of equations
\hypertarget{lie-tg-II-en-Kap-2-Eq-7}{}
\begin{equation}
\Phi_1(x_1, \dots, x_n) = 0, \dots, \Phi_q(x_1, \dots, x_n) = 0 \tag{7}
\end{equation}
and the system derived from it by differentiation,
\hypertarget{lie-tg-II-en-Kap-2-Eq-7p}{}
\begin{equation}
\sum_{i=1}^n \frac{\partial \Phi_1}{\partial x_i} dx_i = 0, \dots, \sum_{i=1}^n \frac{\partial \Phi_q}{\partial x_i} dx_i = 0, \tag{7$'$}
\end{equation}
or if, in other words, the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-2-Eq-6}{(6)} follows from \hyperlink{lie-tg-II-en-Kap-2-Eq-7}{(7)} and \hyperlink{lie-tg-II-en-Kap-2-Eq-7p}{(7')} taken together, we say \textit{that the system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$ \emph{fulfils} the Pfaffian equation} \hyperlink{lie-tg-II-en-Kap-2-Eq-6}{(6)}, or that it \textit{\emph{satisfies}} it, or that it \textit{\emph{conforms to it}}.

\leavevmode \Folio{41}{Chapter 2}{lie-II-contents}{\PrintNumber{41}{41}} This definition implies that every system of equations equivalent to \hyperlink{lie-tg-II-en-Kap-2-Eq-7}{(7)} also fulfils the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-2-Eq-6}{(6)} whenever \hyperlink{lie-tg-II-en-Kap-2-Eq-7}{(7)} does. Thus, if
\[
x_1 - \varphi_1(x_{q+1}, \dots, x_n) = 0, \dots, x_q - \varphi_q(x_{q+1}, \dots, x_n) = 0
\]
is any solved form of \hyperlink{lie-tg-II-en-Kap-2-Eq-7}{(7)}, then \hyperlink{lie-tg-II-en-Kap-2-Eq-7}{(7)} satisfies the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-2-Eq-6}{(6)} if and only if the expression
\[
\alpha_1(x_1, \dots, x_n) dx_1 + \cdots + \alpha_n(x_1, \dots, x_n) dx_n
\]
vanishes identically under the substitution
\[
x_1 = \varphi_1, \dots, x_q = \varphi_q, \quad dx_1 = \sum_{\kappa=q+1}^n \frac{\partial \varphi_1}{\partial x_\kappa} dx_\kappa, \dots, dx_q = \sum_{\kappa=q+1}^n \frac{\partial \varphi_q}{\partial x_\kappa} dx_\kappa
\]
for all values of $x_{q+1}, \dots, x_n$, $dx_{q+1}, \dots, dx_n$.

It is also easy to see that the following proposition holds:

\textit{If in a system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$ that fulfils the Pfaffian equation $\alpha_1 dx_1 + \cdots + \alpha_n dx_n = 0$ we introduce new variables $x_1', \dots, x_n'$ in place of $x_1, \dots, x_n$, the resulting system of equations in $x_1', \dots, x_n'$ satisfies the Pfaffian equation that we get by introducing the new variables into $\alpha_1 dx_1 + \cdots + \alpha_n dx_n = 0$.}

If the system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$ fulfils the Pfaffian equation $\alpha_1 dx_1 + \cdots + \alpha_n dx_n = 0$, then for each system of values $x_1, \dots, x_n$ satisfying $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$ there are $q$ numbers $\lambda_1, \dots, \lambda_q$ such that the equation
\[
\sum_{i=1}^n \alpha_i(x) dx_i = \lambda_1 \sum_{i=1}^n \frac{\partial \Phi_1}{\partial x_i} dx_i + \cdots + \lambda_q \sum_{i=1}^n \frac{\partial \Phi_q}{\partial x_i} dx_i
\]
holds for that system of values, whatever values we assign to $dx_1, \dots, dx_n$. The equation just written plainly splits into the following $n$:
\[
\alpha_i(x) = \lambda_1 \frac{\partial \Phi_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Phi_q}{\partial x_i} \range{i = 1 \cdots n}.
\]
If we eliminate the $q$ quantities $\lambda_1, \dots, \lambda_q$ from these, we get equations that all hold for every system of values $x_1, \dots, x_n$ satisfying $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$, and that all therefore follow from the system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_q = 0$.

Suppose the $n + s$ variables $x_1, \dots, x_n$, $y_1, \dots, y_s$ are linked by $m + q$ independent relations that can be solved with respect to exactly $m$ of the $y$ and hence yield exactly $q$ independent relations \Folio{42}{Chapter 2}{lie-II-contents}{\PrintNumber{42}{42}} among the $x$ alone, so that the $m + q$ relations in question can be put in the form
\hypertarget{lie-tg-II-en-Kap-2-Eq-8}{}
\begin{equation}\tag{8}
\left\{\begin{gathered}
y_1 - \omega_1(y_{m+1}, \dots, y_s, x_1, \dots, x_n) = 0, \dots, y_m - \omega_m(y_{m+1}, \dots, y_s, x_1, \dots, x_n) = 0 \\
\Omega_1(x_1, \dots, x_n) = 0, \dots, \Omega_q(x_1, \dots, x_n) = 0.
\end{gathered}\right.
\end{equation}

Under these assumptions the $n + s$ differentials $dx_1, \dots, dx_n$, $dy_1, \dots, dy_s$ are likewise linked by exactly $m + q$ independent relations, which can be written in the form
\hypertarget{lie-tg-II-en-Kap-2-Eq-8p}{}
\begin{equation}\tag{8$'$}
\left\{\begin{gathered}
dy_1 - d\omega_1 = 0, \dots, dy_m - d\omega_m = 0 \\
\sum_{i=1}^n \frac{\partial \Omega_1}{\partial x_i} dx_i = 0, \dots, \sum_{i=1}^n \frac{\partial \Omega_q}{\partial x_i} dx_i = 0.
\end{gathered}\right.
\end{equation}
The relations are thus solved with respect to $m$ of the $dy$, while $q$ independent relations among them do not involve the $dy$ and contain only the $dx$.

If the system of equations \hyperlink{lie-tg-II-en-Kap-2-Eq-8}{(8)} fulfils any Pfaffian equation that does not involve the $dy$,
\hypertarget{lie-tg-II-en-Kap-2-Eq-9}{}
\begin{equation}\tag{9}
\alpha_1(x_1, \dots, x_n, y_1, \dots, y_s) dx_1 + \cdots + \alpha_n(x_1, \dots, x_n, y_1, \dots, y_s) dx_n = 0,
\end{equation}
then, by what we said earlier, equation \hyperlink{lie-tg-II-en-Kap-2-Eq-9}{(9)} is a consequence of \hyperlink{lie-tg-II-en-Kap-2-Eq-8}{(8)} and \hyperlink{lie-tg-II-en-Kap-2-Eq-8p}{(8')} taken together. But in this case, plainly, \hyperlink{lie-tg-II-en-Kap-2-Eq-9}{(9)} must already follow from \hyperlink{lie-tg-II-en-Kap-2-Eq-8}{(8)} and
\hypertarget{lie-tg-II-en-Kap-2-Eq-8pp}{}
\begin{equation}\tag{8$''$}
\sum_{i=1}^n \frac{\partial \Omega_1}{\partial x_i} dx_i = 0, \dots, \sum_{i=1}^n \frac{\partial \Omega_q}{\partial x_i} dx_i = 0 
\end{equation}
taken together. Thus for each system of values $x_1, \dots, x_n$, $y_1, \dots, y_s$ satisfying the system of equations \hyperlink{lie-tg-II-en-Kap-2-Eq-8}{(8)}, there must be $q$ numbers $\lambda_1, \dots, \lambda_q$ such that the equation
\[
\sum_{i=1}^n \alpha_i(x, y) dx_i = \lambda_1 \sum_{i=1}^n \frac{\partial \Omega_1}{\partial x_i} dx_i + \cdots + \lambda_q \sum_{i=1}^n \frac{\partial \Omega_q}{\partial x_i} dx_i
\]
holds for that system of values, whatever values we assign to the $dx$.

The last equation plainly splits into the following $n$:
\[
\alpha_i(x, y) = \lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i} \range{i = 1 \cdots n}.
\]
\textit{If we eliminate the quantities $\lambda_1, \dots, \lambda_q$ from these, we must get equations that are all satisfied by every system of values $x_1, \dots, x_n$, $y_1, \dots, y_s$ satisfying \hyperlink{lie-tg-II-en-Kap-2-Eq-8}{(8)}, and are all therefore consequences of the system of equations \hyperlink{lie-tg-II-en-Kap-2-Eq-8}{(8)}.}

It is now easy to see that \textit{every system of equations in the variables $x_1, \dots, x_n$, $y_1, \dots, y_s$ that satisfies the Pfaffian equation} \Folio{43}{Chapter 2}{lie-II-contents}{\PrintNumber{43}{43}}
\begin{equation}\tag{9}
\alpha_1(x_1, \dots, x_n, y_1, \dots, y_s) dx_1 + \cdots + \alpha_n(x_1, \dots, x_n, y_1, \dots, y_s) dx_n = 0
\end{equation}
\textit{either embraces the $n$ equations}
\hypertarget{lie-tg-II-en-Kap-2-Eq-10}{}
\begin{equation}\tag{10}
\alpha_1(x, y) = 0, \dots, \alpha_n(x, y) = 0
\end{equation}
\textit{or yields a relation among $x_1, \dots, x_n$ alone.} For if the system in question yields no relation among $x_1, \dots, x_n$ alone, then there is also no relation linking the differentials $dx_1, \dots, dx_n$ among themselves. The system can therefore satisfy the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-2-Eq-9}{(9)} only if the $n$ functions $\alpha_1(x,\allowbreak{} y), \dots, \alpha_n(x,\allowbreak{} y)$ vanish as a consequence of it. Of course, this can happen only if there are any systems of values $x, y$ at all that make all $n$ functions $\alpha$ vanish.

If we add to equations \hyperlink{lie-tg-II-en-Kap-2-Eq-10}{(10)} any further equations $W_1(x, y) = 0$, $W_2(x,\allowbreak{} y) = 0,\allowbreak{} \dots$ compatible with one another and with equations \hyperlink{lie-tg-II-en-Kap-2-Eq-10}{(10)}, we always get a system of equations
\[
\alpha_1 = 0, \dots, \alpha_n = 0, \quad W_1 = 0, \quad W_2 = 0, \dots
\]
that fulfils the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-2-Eq-9}{(9)}.

\textit{If, on the other hand, we choose any $q$ independent equations among the $x$}
\hypertarget{lie-tg-II-en-Kap-2-Eq-11}{}
\begin{equation}\tag{11}
\Omega_1(x_1, \dots, x_n) = 0, \dots, \Omega_q(x_1, \dots, x_n) = 0
\end{equation}
\textit{and add to them the independent equations that follow from}
\hypertarget{lie-tg-II-en-Kap-2-Eq-12}{}
\begin{equation}\tag{12}
\alpha_i(x, y) = \lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i} \range{i = 1 \cdots n}
\end{equation}
\textit{by eliminating the $\lambda$, namely}
\[
U_1(x, y) = 0, \dots, U_l(x, y) = 0,
\]
\textit{then whenever equations \hyperlink{lie-tg-II-en-Kap-2-Eq-11}{(11)} and \hyperlink{lie-tg-II-en-Kap-2-Eq-12}{(12)} are compatible, we get a system of equations}
\hypertarget{lie-tg-II-en-Kap-2-Eq-13}{}
\begin{equation}\tag{13}
\Omega_1 = 0, \dots, \Omega_q = 0, \quad U_1 = 0, \dots, U_l = 0
\end{equation}
\textit{that fulfils the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-2-Eq-9}{(9)}.} Notice that the system of equations \hyperlink{lie-tg-II-en-Kap-2-Eq-13}{(13)} does not always contain $n$ independent equations, and that the equations $U_1 = 0,\allowbreak{} \allowbreak{}\dots, U_l = 0$ may very well imply new relations among the $x$ alone.

Finally, if we add to equations \hyperlink{lie-tg-II-en-Kap-2-Eq-13}{(13)}\Sic{2-K011} any number of further equations $V_1(x, y) = 0$, $V_2(x,\allowbreak{} y) = 0,\allowbreak{} \dots$ compatible with one another and with \hyperlink{lie-tg-II-en-Kap-2-Eq-13}{(13)}, the resulting system of equations \Folio{44}{Chapter 3}{lie-II-contents}{\PrintNumber{44}{44}}
\[
\Omega_1 = 0, \dots, \Omega_q = 0, \quad U_1 = 0, \dots, U_l = 0, \quad V_1 = 0, \quad V_2 = 0, \dots
\]
again fulfils the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-2-Eq-9}{(9)}.

It would be easy to show that in this way we get \textit{all} systems of equations that fulfil the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-2-Eq-9}{(9)}. We should note, however, that in general we cannot single out all the \textit{smallest} systems of equations of this kind without integration. If, for example, we apply the procedure just described to the general Pfaffian equation
\[
X_1(x_1, \dots, x_n) dx_1 + \cdots + X_n(x_1, \dots, x_n) dx_n = 0,
\]
the systems of equations we find in general have the trivial form
\[
x_1 = \mathrm{const.}, \dots, x_n = \mathrm{const.}
\]

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{3}{The Contact Transformations of Ordinary Space.}{Chapter 3. The Contact Transformations of Ordinary Space.}

To arrive at the contact transformations of ordinary space, we proceed much as we did in \hyperlink{lie-tg-II-en-Kap-1}{Chapter~1} with the contact transformations of the plane.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{12}

In the transformation
\hypertarget{lie-tg-II-en-Kap-3-Eq-1}{}
\begin{equation}\tag{1}
x_1 = X(x, y, z), \quad y_1 = Y(x, y, z), \quad z_1 = Z(x, y, z)
\end{equation}
we take the quantities $x, y, z$ to be rectangular coordinates of a point in thrice-extended space, and the quantities $x_1, y_1, z_1$ to be rectangular coordinates of a second point. We use the same coordinate system in both cases.

Seen in this way, the transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)} is an operation that gives each point of space a new position: it transfers the point with coordinates $x, y, z$ to the point with coordinates $x_1, y_1, z_1$.

Under the transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)}, the points of a surface $z - \varphi(x,\allowbreak{} y) = 0$ go over into points that in turn form a surface. We can therefore say that our transformation transfers every surface $z - \varphi(x,\allowbreak{} y) = 0$ to a new surface. We find the equation of this new surface by using \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)} to eliminate $x, y, z$ from $z - \varphi(x,\allowbreak{} y) = 0$; plainly, in general\,---\,and here we restrict ourselves to this case\,---\,it can be put in the analogous form
\[
z_1 - \varphi_1(x_1, y_1) = 0 .
\]

\leavevmode \Folio{45}{Chapter 3}{lie-II-contents}{\PrintNumber{45}{45}} To each point $x, y, z$ of the surface $z - \varphi(x,\allowbreak{} y) = 0$ there correspond certain values of the partial differential quotients
\[
\frac{\partial z}{\partial x} = p, \quad \frac{\partial z}{\partial y} = q;
\]
likewise, to the corresponding point $x_1 = X$, $y_1 = Y$, $z_1 = Z$ of the transformed surface $z_1 - \varphi_1(x_1,\allowbreak{} y_1) = 0$ there correspond certain values of the differential quotients
\[
\frac{\partial z_1}{\partial x_1} = p_1, \quad \frac{\partial z_1}{\partial y_1} = q_1.
\]
We will work out the analytic relation between the quantities $p_1, q_1$ and $p, q$.

If by $x + dx$, $y + dy$, $z + dz$ we mean any point of the surface $z - \varphi = 0$ infinitely close to the point $x, y, z$, then the equation $dz - pdx - qdy = 0$ holds. Likewise, for the corresponding point $x_1 + dx_1$, $y_1 + dy_1$, $z_1 + dz_1$ of the surface $z_1 - \varphi_1 = 0$ we have $dz_1 - p_1 dx_1 - q_1 dy_1 = 0$. If we use \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)} to express $x_1, y_1, z_1$ in terms of $x, y, z$ in this equation, we get
\[
dZ - p_1 dX - q_1 dY = 0,
\]
or, written out in full,
\begin{gather*}
\left(\frac{\partial Z}{\partial x} - p_1 \frac{\partial X}{\partial x} - q_1 \frac{\partial Y}{\partial x}\right) dx + \left(\frac{\partial Z}{\partial y} - p_1 \frac{\partial X}{\partial y} - q_1 \frac{\partial Y}{\partial y}\right) dy + \\
+ \left(\frac{\partial Z}{\partial z} - p_1 \frac{\partial X}{\partial z} - q_1 \frac{\partial Y}{\partial z}\right) dz = 0.
\end{gather*}
But $x + dx$, $y + dy$, $z + dz$ was to be any point of the surface $z - \varphi = 0$ infinitely close to the point $x, y, z$. Thus $dx, dy, dz$ are subject only to the condition $dz - pdx - qdy = 0$, and are otherwise entirely arbitrary. So the relation we have just found among $dx, dy, dz$ must be capable of taking the form $dz - pdx - qdy = 0$. That is, there must be a quantity $\rho$ such that the equation
\[
dZ - p_1 dX - q_1 dY = \rho (dz - pdx - qdy)
\]
holds for all values of $dx, dy, dz$.

Comparing the coefficients of $dx, dy, dz$ on the two sides, we get
\hypertarget{lie-tg-II-en-Kap-3-Eq-2}{}
\begin{equation}\tag{2}
\left\{\begin{aligned}
\frac{\partial Z}{\partial z} - p_1 \frac{\partial X}{\partial z} - q_1 \frac{\partial Y}{\partial z} &= \rho \\
\frac{\partial Z}{\partial x} - p_1 \frac{\partial X}{\partial x} - q_1 \frac{\partial Y}{\partial x} &= -\rho p \\
\frac{\partial Z}{\partial y} - p_1 \frac{\partial X}{\partial y} - q_1 \frac{\partial Y}{\partial y} &= -\rho q
\end{aligned}\right.
\end{equation}
and \Folio{46}{Chapter 3}{lie-II-contents}{\PrintNumber{46}{46}} hence, on eliminating $\rho$,
\hypertarget{lie-tg-II-en-Kap-3-Eq-3}{}
\begin{equation}
\left\{
\begin{aligned}
p_1\left(\frac{\partial X}{\partial x} + p\frac{\partial X}{\partial z}\right) + q_1\left(\frac{\partial Y}{\partial x} + p\frac{\partial Y}{\partial z}\right) &= \frac{\partial Z}{\partial x} + p\frac{\partial Z}{\partial z} \\
p_1\left(\frac{\partial X}{\partial y} + q\frac{\partial X}{\partial z}\right) + q_1\left(\frac{\partial Y}{\partial y} + q\frac{\partial Y}{\partial z}\right) &= \frac{\partial Z}{\partial y} + q\frac{\partial Z}{\partial z}.
\end{aligned}
\right.
\tag{3}
\end{equation}

Here the determinant
\[
\begin{vmatrix}
\frac{\partial X}{\partial x} + p\frac{\partial X}{\partial z} & \frac{\partial Y}{\partial x} + p\frac{\partial Y}{\partial z} \\[1ex]
\frac{\partial X}{\partial y} + q\frac{\partial X}{\partial z} & \frac{\partial Y}{\partial y} + q\frac{\partial Y}{\partial z}
\end{vmatrix}
\]
can be zero only for special surfaces $z - \varphi(x,\allowbreak{} y) = 0$. For if it vanished for every surface $z - \varphi = 0$, it would have to vanish for all values of $x, y, z, p, q$. But that is impossible, since all the $2 \times 2$ determinants of the matrix
\[
\begin{vmatrix}
\frac{\partial X}{\partial x} & \frac{\partial X}{\partial y} & \frac{\partial X}{\partial z} \\[1ex]
\frac{\partial Y}{\partial x} & \frac{\partial Y}{\partial y} & \frac{\partial Y}{\partial z}
\end{vmatrix}
\]
would then be identically zero, and the equations \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)} would not represent a transformation at all. Thus equations \hyperlink{lie-tg-II-en-Kap-3-Eq-3}{(3)} determine the quantities $p_1$ and $q_1$ as functions of $x, y, z, p$ and $q$:
\[
p_1 = P(x, y, z, p, q), \qquad q_1 = Q(x, y, z, p, q);
\]
at the same time, by \hyperlink{lie-tg-II-en-Kap-3-Eq-2}{(2)}, $\rho$ too becomes a function of $x, y, z, p, q$. If we now note also that the equations $p_1 = P$, $q_1 = Q$ can be solved with respect to $p$ and $q$\,---\,we see this at once from the equivalent equations \hyperlink{lie-tg-II-en-Kap-3-Eq-2}{(2)}\,---\,we see that the five equations
\hypertarget{lie-tg-II-en-Kap-3-Eq-4}{}
\begin{equation}
\left\{
\begin{gathered}
x_1 = X(x, y, z), \quad y_1 = Y(x, y, z), \quad z_1 = Z(x, y, z) \\
p_1 = P(x, y, z, p, q), \quad q_1 = Q(x, y, z, p, q)
\end{gathered}
\right.
\tag{4}
\end{equation}
taken together represent a transformation in the five variables $x, y, z, p, q$.

Thus, along with $x, y, z$, the transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)} also transforms the quantities $p, q$, in just the way the transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)} specifies. We therefore say that the transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)} in the variables $x, y, z, p, q$ comes from the transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)} by \textit{prolongation}, and refer to \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)} simply as \textit{the \emph{prolonged} transformation corresponding to} \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)}.

By the way it was derived, \textit{the prolonged transformation} \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)} \textit{is such that an identity of the form
\hypertarget{lie-tg-II-en-Kap-3-Eq-5}{}
\begin{equation}
dZ - PdX - QdY = \rho(dz - pdx - qdy)
\tag{5}
\end{equation}
\Folio{47}{Chapter 3}{lie-II-contents}{\PrintNumber{47}{47}} holds}, where $\rho$ is a definite function of $x, y, z, p, q$. Thus \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)} leaves the Pfaffian equation $dz - pdx - qdy = 0$ invariant. Our arguments above also show that, given $X, Y, Z$, the functions $\rho, P, Q$ are uniquely determined by the identity \hyperlink{lie-tg-II-en-Kap-3-Eq-5}{(5)}. We can therefore say:

\textit{The prolonged transformation} \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)} \textit{corresponding to} \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)} \textit{is the only transformation of the form
\hypertarget{lie-tg-II-en-Kap-3-Eq-6}{}
\begin{equation}
\left\{
\begin{gathered}
x_1 = X(x, y, z), \quad y_1 = Y(x, y, z), \quad z_1 = Z(x, y, z) \\
p_1 = \Pi(x, y, z, p, q), \quad q_1 = K(x, y, z, p, q)
\end{gathered}
\right.
\tag{6}
\end{equation}
that leaves the Pfaffian equation $dz - pdx - qdy = 0$ invariant.}

The tangent plane to the surface $z - \varphi(x,\allowbreak{} y) = 0$ at the point $x, y, z$ is determined by the values of $x, y, z, p, q$ corresponding to that point; its equation, after all, is
\hypertarget{lie-tg-II-en-Kap-3-Eq-7}{}
\begin{equation}
\mathfrak{z} - z = p(\mathfrak{x} - x) + q(\mathfrak{y} - y).
\tag{7}
\end{equation}
The equation of the tangent plane to the transformed surface $z_1 - \varphi_1(x_1,\allowbreak{} y_1) = 0$ at the point $x_1 = X$, $y_1 = Y$, $z_1 = Z$ is
\[
\mathfrak{z} - z_1 = p_1(\mathfrak{x} - x_1) + q_1(\mathfrak{y} - y_1),
\]
where $p_1, q_1$ are to be calculated from equations \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)}. Thus this plane too is completely determined once we know the quantities $x, y, z, p, q$. It follows \textit{that all surfaces having in common with the surface $z - \varphi = 0$ the point $x, y, z$ and the tangent plane at that point go over under the transformation} \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)} \textit{into surfaces that touch the surface $z_1 - \varphi_1 = 0$ at the point $x_1 = X$, $y_1 = Y$, $z_1 = Z$. Thus the transformation} \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)} \textit{always transfers surfaces that touch at a common point to surfaces that touch at a common point.}

The system of values $x, y, z$ is represented by a point in space. As we have just seen, the system of values $x, y, z, p, q$ assigns to this point a certain plane through it, namely the following:
\begin{equation}
\mathfrak{z} - z = p(\mathfrak{x} - x) + q(\mathfrak{y} - y).
\tag{7}
\end{equation}
It is therefore natural to take the point $x, y, z$ together with this plane through it as the geometric picture of the system of values $x, y, z, p, q$. We call the figure so defined\,---\,that is, \textit{the point $x, y, z$ together with the plane through it} \hyperlink{lie-tg-II-en-Kap-3-Eq-7}{(7)}\,---\,a \textit{surface element}\deutsch{Flächenelement}, or simply an \textit{element} of the space $x, y, z$. We take the quantities $x, y, z, p, q$ to be the \textit{coordinates} of this element.

The transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)} now appears as an \textit{element} transformation, in contrast to the \Folio{48}{Chapter 3}{lie-II-contents}{\PrintNumber{48}{48}} \textit{point} transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)}. We can describe the connection between the two transformations as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{1}\textit{Every point transformation}
\begin{equation}
x_1 = X(x, y, z), \quad y_1 = Y(x, y, z), \quad z_1 = Z(x, y, z)
\tag{1}
\end{equation}
\textit{of the space $xyz$ also determines a transformation of the \emph{surface elements} $x, y, z, p, q$; the analytic expression for this element transformation is the prolonged transformation corresponding to} \hyperlink{lie-tg-II-en-Kap-3-Eq-1}{(1)}, \textit{given by}
\begin{equation}
\left\{
\begin{gathered}
x_1 = X(x, y, z), \quad y_1 = Y(x, y, z), \quad z_1 = Z(x, y, z) \\
p_1 = P(x, y, z, p, q), \quad q_1 = Q(x, y, z, p, q),
\end{gathered}
\right.
\tag{4}
\end{equation}
\textit{which is characterized by leaving the Pfaffian equation $dz - pdx - qdy = 0$ invariant.}

The transformations \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)} that come from prolonging point transformations form a special class among the element transformations of space, plainly defined by the following two properties:

\textit{First}, every transformation of this class always turns surface elements that have their point in common into surface elements that again have a point in common.

\textit{Second}, all such transformations leave the Pfaffian equation $dz - pdx - qdy = 0$ invariant.

It is plain that there are element transformations that have the first of these two properties but not the second; such transformations, however, play no part in what follows. It is not so obvious that there are element transformations that lack the first property but have the second. We will now show that there are infinitely many such transformations, and we will determine them all. Together with the transformations \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)} defined above, they form an important class of element transformations of space, namely the class of all element transformations that leave the Pfaffian equation $dz - pdx - qdy = 0$ invariant. We will call all transformations with this property \textit{contact transformations}\EDNote{fn10}{48}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1870 and 1871; Math. Ann. vols.~V and VIII; Göttinger Nachrichten 1870 and 1872.} of space, for short, and accordingly give the following definition:

\textit{The element transformation} \Folio{49}{Chapter 3}{lie-II-contents}{\PrintNumber{49}{49}}
\hypertarget{lie-tg-II-en-Kap-3-Eq-8}{}
\begin{equation}
\left\{
\begin{gathered}
x_1 = X(x, y, z, p, q), \quad y_1 = Y(x, y, z, p, q), \quad z_1 = Z(x, y, z, p, q) \\
p_1 = P(x, y, z, p, q), \quad q_1 = Q(x, y, z, p, q)
\end{gathered}
\right.
\tag{8}
\end{equation}
\textit{of the space $x, y, z$ is a \emph{contact transformation} of this space if it leaves the Pfaffian equation $dz - pdx - qdy = 0$ invariant.}

Thus the transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} \textit{is a contact transformation if and only if an identity of the form}
\hypertarget{lie-tg-II-en-Kap-3-Eq-9}{}
\begin{equation}
dZ - PdX - QdY \equiv \rho(dz - pdx - qdy)
\tag{9}
\end{equation}
\textit{holds, in which $\rho$ denotes a certain function of $x, y, z, p, q$.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{13}

Our task now is to determine all the contact transformations of the space $x, y, z$; in doing so, of course, we must recover in particular the transformations \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)}.

Let the transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} be a contact transformation, so that an identity of the form \hyperlink{lie-tg-II-en-Kap-3-Eq-9}{(9)} holds.

First of all, we note that the function $\rho$ cannot be identically zero. For if it were, the identity
\[
dZ - PdX - QdY \equiv 0
\]
would decompose into five distinct equations from which it would follow that all the $3 \times 3$ determinants of the matrix
\[
\begin{vmatrix}
\frac{\partial Z}{\partial x} & \frac{\partial Z}{\partial y} & \frac{\partial Z}{\partial z} & \frac{\partial Z}{\partial p} & \frac{\partial Z}{\partial q} \\[1ex]
\frac{\partial X}{\partial x} & \frac{\partial X}{\partial y} & \frac{\partial X}{\partial z} & \frac{\partial X}{\partial p} & \frac{\partial X}{\partial q} \\[1ex]
\frac{\partial Y}{\partial x} & \frac{\partial Y}{\partial y} & \frac{\partial Y}{\partial z} & \frac{\partial Y}{\partial p} & \frac{\partial Y}{\partial q}
\end{vmatrix}
\]
vanish identically. But that is impossible, since the system of equations \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} is supposed to represent a transformation and hence must be solvable with respect to $x, y, z, p, q$.

Next, imagine eliminating the four quantities $p_1, q_1, p, q$ from the five equations \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)}. At least one relation among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone must result; there may be two, and in some cases even three independent relations of this kind, but never more than three. Now if equations \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} yield exactly three independent relations among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone, the functions $X, Y, Z$ are necessarily independent of $p$ and $q$. The transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} is therefore nothing more than a prolonged point transformation of the space $x, y, z$, and belongs to the \Folio{50}{Chapter 3}{lie-II-contents}{\PrintNumber{50}{50}} class of transformations \hyperlink{lie-tg-II-en-Kap-3-Eq-4}{(4)} discussed above. Consequently, any contact transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} that is not merely a prolonged point transformation must yield either one or two relations among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$.

We first consider the case in which \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} implies only one relation
\[
\Omega(x, y, z, x_1, y_1, z_1) = 0
\]
among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone.

In this case the six differentials $dx,\allowbreak{} dy,\allowbreak{} dz,\allowbreak{} dx_1,\allowbreak{} dy_1,\allowbreak{} dz_1$ are plainly also linked by just one relation, namely
\hypertarget{lie-tg-II-en-Kap-3-Eq-10}{}
\begin{equation}
\frac{\partial \Omega}{\partial x}dx + \frac{\partial \Omega}{\partial y}dy + \frac{\partial \Omega}{\partial z}dz + \frac{\partial \Omega}{\partial x_1}dx_1 + \frac{\partial \Omega}{\partial y_1}dy_1 + \frac{\partial \Omega}{\partial z_1}dz_1 = 0.
\tag{10}
\end{equation}
On the other hand, we know from the identity \hyperlink{lie-tg-II-en-Kap-3-Eq-9}{(9)} that the relation
\hypertarget{lie-tg-II-en-Kap-3-Eq-11}{}
\begin{equation}
dz_1 - p_1dx_1 - q_1dy_1 - \rho(dz - pdx - qdy) = 0
\tag{11}
\end{equation}
holds among these differentials. Thus if we use \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} to express the four quantities $p, q, p_1, q_1$ in terms of $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$, which is certainly possible in this case, and substitute these values into \hyperlink{lie-tg-II-en-Kap-3-Eq-11}{(11)}, we must get precisely equation \hyperlink{lie-tg-II-en-Kap-3-Eq-10}{(10)}, up to a factor. So we see that the five equations
\hypertarget{lie-tg-II-en-Kap-3-Eq-12}{}
\begin{equation}
\frac{\frac{\partial \Omega}{\partial z_1}}{1} = \frac{\frac{\partial \Omega}{\partial x_1}}{-p_1} = \frac{\frac{\partial \Omega}{\partial y_1}}{-q_1} = \frac{\frac{\partial \Omega}{\partial z}}{-\rho} = \frac{\frac{\partial \Omega}{\partial x}}{\rho p} = \frac{\frac{\partial \Omega}{\partial y}}{\rho q}
\tag{12}
\end{equation}
hold as a consequence of \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)}. We see, moreover, that all six differential quotients of the function $\Omega$ must be nonzero.

We eliminate $\rho$ from \hyperlink{lie-tg-II-en-Kap-3-Eq-12}{(12)} and add $\Omega = 0$ to the four equations we have found. This gives us the five equations
\hypertarget{lie-tg-II-en-Kap-3-Eq-13}{}
\begin{equation}
\left\{
\Omega = 0, \qquad
\begin{aligned}
p_1 &= -\frac{\frac{\partial \Omega}{\partial x_1}}{\frac{\partial \Omega}{\partial z_1}}, & \quad q_1 &= -\frac{\frac{\partial \Omega}{\partial y_1}}{\frac{\partial \Omega}{\partial z_1}} \\[1ex]
p &= -\frac{\frac{\partial \Omega}{\partial x}}{\frac{\partial \Omega}{\partial z}}, & \quad q &= -\frac{\frac{\partial \Omega}{\partial y}}{\frac{\partial \Omega}{\partial z}}.
\end{aligned}
\right.
\tag{13}
\end{equation}
They hold as a consequence of \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)}; moreover, they are plainly independent of one another, so they can replace equations \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} entirely.

This proves that every contact transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} that yields only one relation among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ can be put in the form \hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)}.

\leavevmode \Folio{51}{Chapter 3}{lie-II-contents}{\PrintNumber{51}{51}} Conversely, let $\Omega$ now be any function of $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$, provided only that the five equations \hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)} can be solved both with respect to $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ and with respect to $x, y, z, p, q$, and hence represent an element transformation of the space $x, y, z$. Then the equation $d\Omega = 0$ can plainly be written
\[
dz_1 - p_1 dx_1 - q_1 dy_1 + \frac{\frac{\partial\Omega}{\partial z}}{\frac{\partial\Omega}{\partial z_1}} (dz - p dx - q dy) = 0.
\]
But here we can express the factor multiplying $dz - p dx - q dy$ in terms of $x, y, z, p, q$. So we see that the transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)} leaves the Pfaffian equation $dz - p dx - q dy = 0$ invariant, and thus is a contact transformation of the space $x, y, z$.

But are there functions $\Omega$ of the kind we have just assumed?

Equations~\hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)} can be solved with respect to $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ if and only if the equations
\hypertarget{lie-tg-II-en-Kap-3-Eq-14}{}
\begin{equation}
\Omega = 0, \qquad p = - \frac{\frac{\partial\Omega}{\partial x}}{\frac{\partial\Omega}{\partial z}}, \qquad q = - \frac{\frac{\partial\Omega}{\partial y}}{\frac{\partial\Omega}{\partial z}} \tag{14}
\end{equation}
can be solved with respect to $x_1, y_1, z_1$. For this it is necessary and sufficient that a certain determinant, which can be formed by the usual rules, not vanish as a consequence of $\Omega = 0$. Now this determinant is not identically zero for every $\Omega$, as one readily sees, so in general equations \hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)} can certainly be solved with respect to $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$. In the same way we see that in general they can also be solved with respect to $x, y, z, p, q$.

Later, in the corresponding investigations for an arbitrary number of variables, we will look more closely at when equations \hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)} can be solved and will show, much as in the plane (cf. \hyperlink{lie-tg-II-en-S-8}{p.~8} f.), that equations of the form \hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)} that can be solved with respect to $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ can also be solved with respect to $x, y, z, p, q$.

In any event, we have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{2}\textit{There are infinitely many contact transformations}
\[
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q
\]
\textit{of the space $x, y, z$ whose equations imply only \emph{one} relation $\Omega = 0$ among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone. All these \Folio{52}{Chapter 3}{lie-II-contents}{\PrintNumber{52}{52}} contact transformations can be put in the form} \hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)}, \textit{where $\Omega$ denotes a certain function of $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$.}

\emph{Examples}. If $\Omega = z + z_1 + xx_1 + yy_1$, then \hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)} gives us the transformation
\hypertarget{lie-tg-II-en-Kap-3-Eq-15}{}
\begin{equation}
\left\{
\begin{gathered}
x_1 = - p, \quad y_1 = - q, \quad z_1 = xp + yq - z \\
p_1 = - x, \quad q_1 = - y,
\end{gathered}
\right. \tag{15}
\end{equation}
which Legendre used to integrate the partial differential equation for minimal surfaces.

Likewise, $\Omega = (x - x_1) x_1 + (y - y_1) y_1 + (z - z_1) z_1$ gives the contact transformation
\hypertarget{lie-tg-II-en-Kap-3-Eq-16}{}
\begin{equation}
\left\{
\begin{gathered}
z_1 = \frac{z - xp - yq}{p^2 + q^2 + 1}, \quad x_1 = - pz_1, \quad y_1 = - qz_1 \\
p_1 = \frac{x + 2pz_1}{2z_1 - z}, \quad q_1 = \frac{y + 2qz_1}{2z_1 - z}.
\end{gathered}
\right. \tag{16}
\end{equation}

It is easy to see, incidentally, that not every function $\Omega$ gives equations \hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)} that can be solved. If, for example, $\Omega$ is independent of $x_1$, then $x_1$ does not appear in equations \hyperlink{lie-tg-II-en-Kap-3-Eq-13}{(13)} at all, so they certainly cannot be solved with respect to $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$.

We now turn to determining all contact transformations \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} whose equations yield exactly two independent relations
\[
\Omega_1(x, y, z, x_1, y_1, z_1) = 0, \qquad \Omega_2(x, y, z, x_1, y_1, z_1) = 0
\]
among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone.

In this case the six differentials $dx,\allowbreak{} dy,\allowbreak{} dz,\allowbreak{} dx_1,\allowbreak{} dy_1,\allowbreak{} dz_1$ are linked by exactly two independent relations, namely
\hypertarget{lie-tg-II-en-Kap-3-Eq-17}{}
\begin{equation}
\left\{
\begin{aligned}
\frac{\partial\Omega_1}{\partial x} dx + \frac{\partial\Omega_1}{\partial y} dy + \frac{\partial\Omega_1}{\partial z} dz + \frac{\partial\Omega_1}{\partial x_1} dx_1 + \frac{\partial\Omega_1}{\partial y_1} dy_1 + \frac{\partial\Omega_1}{\partial z_1} dz_1 &= 0 \\
\frac{\partial\Omega_2}{\partial x} dx + \frac{\partial\Omega_2}{\partial y} dy + \frac{\partial\Omega_2}{\partial z} dz + \frac{\partial\Omega_2}{\partial x_1} dx_1 + \frac{\partial\Omega_2}{\partial y_1} dy_1 + \frac{\partial\Omega_2}{\partial z_1} dz_1 &= 0.
\end{aligned}
\right. \tag{17}
\end{equation}
Thus it must be possible to determine three quantities $\rho$, $\lambda_1$ and $\lambda_2$ as functions of $x, y, z, p, q$ so that the coefficients of corresponding differentials in the two equations
\[
\lambda_1 \left(\frac{\partial\Omega_1}{\partial x} dx + \cdots\right) + \lambda_2 \left(\frac{\partial\Omega_2}{\partial x} dx + \cdots\right) = 0
\]
and
\[
dz_1 - p_1 dx_1 - q_1 dy_1 - \rho(dz - p dx - q dy) = 0
\]
are proportional to one another as a consequence of \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)}. This gives five equations, \Folio{53}{Chapter 3}{lie-II-contents}{\PrintNumber{53}{53}} from which we can eliminate $\rho$; if we then add the two equations $\Omega_1 = 0$ and $\Omega_2 = 0$, we get
\hypertarget{lie-tg-II-en-Kap-3-Eq-18}{}
\begin{equation}
\left\{
\begin{aligned}
\Omega_1 &= 0, & p_1 &= - \frac{\lambda_1 \frac{\partial\Omega_1}{\partial x_1} + \lambda_2 \frac{\partial\Omega_2}{\partial x_1}}{\lambda_1 \frac{\partial\Omega_1}{\partial z_1} + \lambda_2 \frac{\partial\Omega_2}{\partial z_1}}, & q_1 &= - \frac{\lambda_1 \frac{\partial\Omega_1}{\partial y_1} + \lambda_2 \frac{\partial\Omega_2}{\partial y_1}}{\lambda_1 \frac{\partial\Omega_1}{\partial z_1} + \lambda_2 \frac{\partial\Omega_2}{\partial z_1}} \\
\Omega_2 &= 0, & p &= - \frac{\lambda_1 \frac{\partial\Omega_1}{\partial x} + \lambda_2 \frac{\partial\Omega_2}{\partial x}}{\lambda_1 \frac{\partial\Omega_1}{\partial z} + \lambda_2 \frac{\partial\Omega_2}{\partial z}}, & q &= - \frac{\lambda_1 \frac{\partial\Omega_1}{\partial y} + \lambda_2 \frac{\partial\Omega_2}{\partial y}}{\lambda_1 \frac{\partial\Omega_1}{\partial z} + \lambda_2 \frac{\partial\Omega_2}{\partial z}},
\end{aligned}
\right. \tag{18}
\end{equation}
a system of equations that becomes equivalent to \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} when we eliminate the quotient $\frac{\lambda_1}{\lambda_2}$.

We see from this that every contact transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-8}{(8)} of the kind we are considering can be represented in the form \hyperlink{lie-tg-II-en-Kap-3-Eq-18}{(18)}.

Conversely, it is clear that if two independent functions $\Omega_1$ and $\Omega_2$ are such that equations \hyperlink{lie-tg-II-en-Kap-3-Eq-18}{(18)} can be solved both with respect to $\frac{\lambda_1}{\lambda_2},\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ and with respect to $\frac{\lambda_1}{\lambda_2},\allowbreak{} x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} p,\allowbreak{} q$, then the equations we get by solving them represent a contact transformation. Indeed, as a consequence of \hyperlink{lie-tg-II-en-Kap-3-Eq-18}{(18)}, the equation
\[
\lambda_1 \left(\frac{\partial\Omega_1}{\partial x} dx + \cdots\right) + \lambda_2 \left(\frac{\partial\Omega_2}{\partial x} dx + \cdots\right) = 0
\]
takes the characteristic form
\[
dz_1 - p_1 dx_1 - q_1 dy_1 - \rho(dz - p dx - q dy) = 0,
\]
where $\rho$ has the value
\[
\rho = - \frac{\lambda_1 \frac{\partial\Omega_1}{\partial z} + \lambda_2 \frac{\partial\Omega_2}{\partial z}}{\lambda_1 \frac{\partial\Omega_1}{\partial z_1} + \lambda_2 \frac{\partial\Omega_2}{\partial z_1}}.
\]

Not every pair of independent functions $\Omega_1, \Omega_2$ gives equations \hyperlink{lie-tg-II-en-Kap-3-Eq-18}{(18)} that can be solved. If, for example, $\Omega_1$ and $\Omega_2$ are both independent of $x_1$, then $x_1$ does not appear at all in the equations we get from \hyperlink{lie-tg-II-en-Kap-3-Eq-18}{(18)} by eliminating $\frac{\lambda_1}{\lambda_2}$, so they cannot be solved with respect to $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$.

On the other hand, we can give pairs of functions $\Omega_1, \Omega_2$ that actually do give contact transformations when substituted into \hyperlink{lie-tg-II-en-Kap-3-Eq-18}{(18)}. Later we will show that this can be done in infinitely many ways; one example will do here:

If we set $\Omega_1 = z + z_1 + xx_1$, $\Omega_2 = y - y_1$, then \hyperlink{lie-tg-II-en-Kap-3-Eq-18}{(18)} gives us the transformation already considered by Euler and later by Ampère:
\hypertarget{lie-tg-II-en-Kap-3-Eq-19}{}
\begin{equation}
x_1 = - p, \quad y_1 = y, \quad z_1 = xp - z, \quad p_1 = - x, \quad q_1 = - q. \tag{19}
\end{equation}

\leavevmode \Folio{54}{Chapter 3}{lie-II-contents}{\PrintNumber{54}{54}} We can therefore state the proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{3}\textit{Every contact transformation}
\[
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q
\]
\textit{of the space $x, y, z$ whose equations imply exactly \emph{two} independent relations $\Omega_1 = 0$ and $\Omega_2 = 0$ among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone can be found by eliminating the quantity $\frac{\lambda_1}{\lambda_2}$ from equations} \hyperlink{lie-tg-II-en-Kap-3-Eq-18}{(18)} \textit{and solving the resulting equations with respect to $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$.}

Finally, in view of \hyperlink{lie-tg-II-en-S-49}{p.~49}, we can add:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{4}\textit{Every contact transformation}
\[
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q
\]
\textit{of the space $x, y, z$ whose equations imply exactly \emph{three} independent relations among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone comes from a point transformation of the space $x, y, z$ by prolongation.}

Putting \hyperlink{lie-tg-II-en-Kap-3-Satz-2}{Propositions~2}, \hyperlink{lie-tg-II-en-Kap-3-Satz-3}{3}, and \hyperlink{lie-tg-II-en-Kap-3-Satz-4}{4} together gives us the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{6}\textit{There are three different kinds of contact transformations}
\[
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q
\]
\textit{of the space $x, y, z$: first, those whose equations imply three independent relations among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone, which we get by prolonging the point transformations of the space $x, y, z$; second, those that yield exactly two independent relations; and third, those that yield only one relation among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone.}\EDNote{fn11}{54}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1870 and 1871; Math. Ann. vol.~V.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{14}

In studying the contact transformations of the plane, we found it convenient to introduce the general concept of an element manifold. We used this name for any family of line elements consisting either of all the elements of a point or of all the elements of a curve. This spared us the need to distinguish in the plane between the two kinds of point manifolds, points and curves: points and curves appeared simply as the two special cases of the general concept of an element manifold.

Much the same holds in ordinary space. Here too it is \Folio{55}{Chapter 3}{lie-II-contents}{\PrintNumber{55}{55}} convenient to introduce the concept of an element manifold. The three kinds of point manifolds in space\,---\,points, curves, and surfaces\,---\,are special cases of this general concept.

\textit{A continuous family of surface elements of ordinary space is called an element manifold if the system of equations among $x, y, z, p, q$ representing the family satisfies the Pfaffian equation $dz - p dx - q dy = 0$.} If the family in question contains exactly $\infty^q$ distinct surface elements, we also call it, for short, an \textit{element-$M_q$}.\EDNote{fn12}{55}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1871 and 1874; Math. Ann. vols.~V and IX; Göttinger Nachrichten 1872.}

What different kinds of element manifolds are there, then?

A system of equations $W_1(x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} p,\allowbreak{} q) = 0$, $W_2 = 0, \dots$ that satisfies the Pfaffian equation $dz - p dx - q dy = 0$ must yield at least one relation among $x, y, z$ alone (cf. \hyperlink{lie-tg-II-en-S-42}{p.~42} f.).

Let us first consider the case in which $W_1 = 0, \dots$ implies only \textit{one} relation $\Phi(x, y, z) = 0$ among $x, y, z$ alone. Here the only relation among $dx, dy, dz$ is
\[
\frac{\partial\Phi}{\partial x} dx + \frac{\partial\Phi}{\partial y} dy + \frac{\partial\Phi}{\partial z} dz = 0.
\]
Thus for all systems of values $x, y, z, p, q$ satisfying $W_1 = 0, \dots$, this relation must be equivalent to the Pfaffian equation $dz - p dx - q dy = 0$. That is, the equations
\[
- \frac{\frac{\partial\Phi}{\partial z}}{1} = \frac{\frac{\partial\Phi}{\partial x}}{p} = \frac{\frac{\partial\Phi}{\partial y}}{q}
\]
must hold as a consequence of $W_1 = 0, \dots$; we can also write them as
\hypertarget{lie-tg-II-en-Kap-3-Eq-20}{}
\begin{equation}
p = - \frac{\frac{\partial\Phi}{\partial x}}{\frac{\partial\Phi}{\partial z}}, \qquad q = - \frac{\frac{\partial\Phi}{\partial y}}{\frac{\partial\Phi}{\partial z}}, \tag{20}
\end{equation}
for plainly $\Phi$ cannot be independent of $z$. But in our case the system $W_1 = 0, \dots$ can contain at most three independent equations, so it must be equivalent to $\Phi = 0$ and \hyperlink{lie-tg-II-en-Kap-3-Eq-20}{(20)} taken together. In fact, $\Phi = 0$ and \hyperlink{lie-tg-II-en-Kap-3-Eq-20}{(20)} together form a system of equations that fulfils the Pfaffian equation $dz - p dx - q dy = 0$, \Folio{56}{Chapter 3}{lie-II-contents}{\PrintNumber{56}{56}} and they do so whatever function of $x, y, z$ we use for $\Phi$; the only restriction is that $\Phi$ must not be independent of $z$.

The element manifold represented by $\Phi = 0$ and \hyperlink{lie-tg-II-en-Kap-3-Eq-20}{(20)} taken together consists of the $\infty^2$ elements $x, y, z, p, q$ whose points lie on the surface $\Phi = 0$ and whose planes
\[
\mathfrak{z} - z = p(\mathfrak{x} - x) + q(\mathfrak{y} - y)
\]
are the corresponding tangent planes to this surface. \textit{It consists}, to put it more briefly, \textit{of all the elements of the surface $\Phi = 0$}. This is exactly how we spoke in the plane when we referred to the line elements of a curve (cf. \hyperlink{lie-tg-II-en-S-12}{p.~12}).

Thus the following proposition holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{5}\textit{If the equations of an element manifold of the space $x, y, z$ yield only \emph{one} relation $\Phi(x, y, z) = 0$ among $x, y, z$ alone, they can be put in the form}
\hypertarget{lie-tg-II-en-Kap-3-Eq-21}{}
\begin{equation}
\Phi(x, y, z) = 0, \qquad p = -\frac{\frac{\partial\Phi}{\partial x}}{\frac{\partial\Phi}{\partial z}}, \qquad q = -\frac{\frac{\partial\Phi}{\partial y}}{\frac{\partial\Phi}{\partial z}}. \tag{21}
\end{equation}
\textit{The element manifold in question consists of the $\infty^2$ elements of the surface $\Phi = 0$.}

As we noted above, equations \hyperlink{lie-tg-II-en-Kap-3-Eq-21}{(21)} cannot be used if the function $\Phi$ is independent of $z$. Thus, among the surfaces of the space $x, y, z$, all cylinders whose generatrices\deutsch{Erzeugende} are parallel to the $z$-axis are excluded. The reason lies in the nature of the element coordinates $x, y, z, p, q$ we are using here: they cannot be used for any element whose plane is parallel to the $z$-axis. Later we will introduce element coordinates that do not have this drawback.

Now to determine all the element manifolds whose equations yield exactly \textit{two} independent relations among $x, y, z$ alone.

If the system of equations $W_1 = 0,\ W_2 = 0,\allowbreak{} \dots$ satisfies the Pfaffian equation $dz - p dx - q dy = 0$ and yields exactly two independent relations among $x, y, z$, say
\[
\Psi_1(x, y, z) = 0, \qquad \Psi_2(x, y, z) = 0,
\]
then $dx, dy, dz$ are likewise linked by exactly two independent relations, namely \Folio{57}{Chapter 3}{lie-II-contents}{\PrintNumber{57}{57}}
\begin{align*}
\frac{\partial\Psi_1}{\partial x} dx + \frac{\partial\Psi_1}{\partial y} dy + \frac{\partial\Psi_1}{\partial z} dz &= 0 \\
\frac{\partial\Psi_2}{\partial x} dx + \frac{\partial\Psi_2}{\partial y} dy + \frac{\partial\Psi_2}{\partial z} dz &= 0.
\end{align*}
These two equations, together with $W_1 = 0,\ W_2 = 0,\allowbreak{} \dots$, must imply the Pfaffian equation $dz - p dx - q dy = 0$. Thus besides $\Psi_1 = 0,\ \Psi_2 = 0$\Sic{2-K013}, the system of equations $W_1 = 0,\ W_2 = 0,\allowbreak{} \dots$ must in any case embrace the equations we get by eliminating $\lambda_1$ and $\lambda_2$ from
\hypertarget{lie-tg-II-en-Kap-3-Eq-22}{}
\begin{equation}
\left\{
\begin{gathered}
p = \lambda_1 \frac{\partial\Psi_1}{\partial x} + \lambda_2 \frac{\partial\Psi_2}{\partial x}, \qquad q = \lambda_1 \frac{\partial\Psi_1}{\partial y} + \lambda_2 \frac{\partial\Psi_2}{\partial y} \\
- 1 = \lambda_1 \frac{\partial\Psi_1}{\partial z} + \lambda_2 \frac{\partial\Psi_2}{\partial z}
\end{gathered}
\right. \tag{22}
\end{equation}
(cf. \hyperlink{lie-tg-II-en-S-41}{p.~41}).

Conversely, suppose we are now given any two independent relations
\[
\Phi_1(x, y, z) = 0, \qquad \Phi_2(x, y, z) = 0
\]
among $x, y, z$ alone. If the equations
\hypertarget{lie-tg-II-en-Kap-3-Eq-22p}{}
\begin{equation}
\left\{
\begin{gathered}
p = \lambda_1 \frac{\partial\Phi_1}{\partial x} + \lambda_2 \frac{\partial\Phi_2}{\partial x}, \qquad q = \lambda_1 \frac{\partial\Phi_1}{\partial y} + \lambda_2 \frac{\partial\Phi_2}{\partial y} \\
- 1 = \lambda_1 \frac{\partial\Phi_1}{\partial z} + \lambda_2 \frac{\partial\Phi_2}{\partial z}
\end{gathered}
\right. \tag{22$'$}
\end{equation}
are compatible with one another and with $\Phi_1 = 0,\ \Phi_2 = 0$, then eliminating the $\lambda$ from $\Phi_1 = 0,\ \Phi_2 = 0$ and \hyperlink{lie-tg-II-en-Kap-3-Eq-22p}{$(22')$} certainly gives a system of equations that satisfies the Pfaffian equation
\[
dz - pdx - qdy = 0
\]
(cf. \hyperlink{lie-tg-II-en-S-43}{p.~43}).

If the determinant
\[
\Delta_1 = \begin{vmatrix}
\frac{\partial\Phi_1}{\partial x} & \frac{\partial\Phi_1}{\partial z} \\
\frac{\partial\Phi_2}{\partial x} & \frac{\partial\Phi_2}{\partial z}
\end{vmatrix}
\]
does not vanish as a consequence of $\Phi_1 = 0,\ \Phi_2 = 0$, then the equations $\Phi_1 = 0,\ \Phi_2 = 0$ and \hyperlink{lie-tg-II-en-Kap-3-Eq-22p}{$(22')$} can plainly be solved with respect to $z,\allowbreak{} x,\allowbreak{} \lambda_1,\allowbreak{} \lambda_2$ and $q$, and are therefore certainly compatible. Much the same holds if the determinant
\[
\Delta_2 = \begin{vmatrix}
\frac{\partial\Phi_1}{\partial y} & \frac{\partial\Phi_1}{\partial z} \\
\frac{\partial\Phi_2}{\partial y} & \frac{\partial\Phi_2}{\partial z}
\end{vmatrix}
\]
does not vanish as a consequence of $\Phi_1 = 0,\ \Phi_2 = 0$. In either case, eliminating the $\lambda$ from $\Phi_1 = 0,\ \Phi_2 = 0$ and \hyperlink{lie-tg-II-en-Kap-3-Eq-22p}{$(22')$} gives a three-term system of equations, \Folio{58}{Chapter 3}{lie-II-contents}{\PrintNumber{58}{58}}
\hypertarget{lie-tg-II-en-Kap-3-Eq-22pp}{}
\begin{equation}
\left\{
\begin{gathered}
\Phi_1(x, y, z) = 0, \qquad \Phi_2(x, y, z) = 0 \\
D(x, y, z, p, q) = \begin{vmatrix}
p & q & -1 \\
\frac{\partial\Phi_1}{\partial x} & \frac{\partial\Phi_1}{\partial y} & \frac{\partial\Phi_1}{\partial z} \\
\frac{\partial\Phi_2}{\partial x} & \frac{\partial\Phi_2}{\partial y} & \frac{\partial\Phi_2}{\partial z}
\end{vmatrix} = 0,
\end{gathered}
\right. \tag{22$''$}
\end{equation}
that satisfies the Pfaffian equation $dz - pdx - qdy = 0$. Plainly this system yields only the two independent relations $\Phi_1 = 0,\ \Phi_2 = 0$ among $x, y, z$ alone.

If, on the other hand, $\Delta_1$ and $\Delta_2$ both vanish as a consequence of $\Phi_1 = 0,\ \Phi_2 = 0$, then so do $\frac{\partial\Phi_1}{\partial z}$ and $\frac{\partial\Phi_2}{\partial z}$, and the last of equations \hyperlink{lie-tg-II-en-Kap-3-Eq-22p}{$(22')$} takes the absurd form $1 = 0$. In this case, then, there is no system of equations that satisfies the Pfaffian equation $dz - pdx - qdy = 0$ and yields only the two relations $\Phi_1 = 0,\ \Phi_2 = 0$ among $x, y, z$.

What we have said leads to the following result. Every system of equations that satisfies the Pfaffian equation $dz - pdx - qdy = 0$ and yields only two independent relations among $x, y, z$ contains three independent relations of the form \hyperlink{lie-tg-II-en-Kap-3-Eq-22pp}{$(22'')$}. Here $\Phi_1$ and $\Phi_2$ denote entirely arbitrary functions of their arguments, except that the equations $\Phi_1 = 0,\ \Phi_2 = 0$ must be solvable either with respect to $z$ and $x$ or with respect to $z$ and $y$. Now if the system of equations in question contains exactly three independent relations, it can be put in the form \hyperlink{lie-tg-II-en-Kap-3-Eq-22pp}{$(22'')$}; if instead it contains four\,---\,a larger number is ruled out from the start\,---\,it can take the form
\[
\Phi_1 = 0, \qquad \Phi_2 = 0, \qquad D = 0, \qquad U(x, y, z, p, q) = 0,
\]
where the function $U$ is subject to just one restriction: the two equations $D = 0,\ U = 0$\Sic{2-K014} must be solvable with respect to $p$ and $q$.

The system of equations $\Phi_1 = 0,\ \Phi_2 = 0,\ D = 0$ represents an element-$M_2$. Each element $x, y, z, p, q$ of this manifold has its point $x, y, z$ on the curve $\Phi_1 = 0,\ \Phi_2 = 0$, while its plane passes through the corresponding tangent to the curve. For the equation $D = 0$ says that the plane
\[
\mathfrak{z} - z = p(\mathfrak{x} - x) + q(\mathfrak{y} - y)
\]
has in common with the curve $\Phi_1 = 0,\ \Phi_2 = 0$ the two infinitely close points $x, y, z$ and $x + dx,\ y + dy,\ z + dz$. What is more, our element-$M_2$ contains every element that stands in the relation to the curve $\Phi_1 = 0,\ \Phi_2 = 0$ just described. \Folio{59}{Chapter 3}{lie-II-contents}{\PrintNumber{59}{59}} We put this more briefly as follows: \textit{the element-$M_2$ $\Phi_1 = 0,\ \Phi_2 = 0,\ D = 0$ consists of the $\infty^2$ elements of the curve $\Phi_1 = 0,\ \Phi_2 = 0$.}

The system of equations $\Phi_1 = 0,\ \Phi_2 = 0,\ D = 0,\ U = 0$ represents an element-$M_1$ that contains only $\infty^1$ of the $\infty^2$ elements of the curve, with one of these $\infty^1$ elements corresponding to each point of the curve. We call such a figure an \textit{element strip}\deutsch{Elementstreifen}.

We can now state the proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{6}\textit{If the equations of an element manifold of the space $x, y, z$ yield exactly \emph{two} independent relations $\Phi_1 = 0,\ \Phi_2 = 0$ among $x, y, z$ alone, they can take either the form}
\hypertarget{lie-tg-II-en-Kap-3-Eq-23}{}
\begin{equation}
\Phi_1(x, y, z) = 0, \qquad \Phi_2(x, y, z) = 0, \qquad D = \begin{vmatrix}
p & q & -1 \\
\frac{\partial\Phi_1}{\partial x} & \frac{\partial\Phi_1}{\partial y} & \frac{\partial\Phi_1}{\partial z} \\
\frac{\partial\Phi_2}{\partial x} & \frac{\partial\Phi_2}{\partial y} & \frac{\partial\Phi_2}{\partial z}
\end{vmatrix} = 0 \tag{23}
\end{equation}
\textit{or the form}
\[
\Phi_1 = 0, \qquad \Phi_2 = 0, \qquad D = 0, \qquad U(x, y, z, p, q) = 0,
\]
\textit{where $U$ is subject to just one restriction: the two equations $D = 0,\ U = 0$ must be solvable with respect to $p$ and $q$. In the first case we have an element-$M_2$ formed by the $\infty^2$ elements of the curve $\Phi_1 = 0,\ \Phi_2 = 0$; in the second, an element-$M_1$, namely what we call an element strip. The two-term system of equations $\Phi_1 = 0,\ \Phi_2 = 0$ must contain $z$, but is otherwise subject to no restriction.}

It remains to determine all the element manifolds whose equations imply \textit{three} independent relations
\hypertarget{lie-tg-II-en-Kap-3-Eq-24}{}
\begin{equation}
x = a, \qquad y = b, \qquad z = c \tag{24}
\end{equation}
among $x, y, z$ alone.

The system of equations \hyperlink{lie-tg-II-en-Kap-3-Eq-24}{(24)} gives $dx = dy = dz = 0$, so it already satisfies the Pfaffian equation on its own. The same holds for the system of equations
\[
x = a, \qquad y = b, \qquad z = c, \qquad V(p, q) = 0,
\]
whatever function of $p$ and $q$ we take for $V$.

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{7}We express this result as follows: \textit{If the equations of an element manifold of the space $x, y, z$ imply exactly \emph{three} independent relations $x = a,\ y = b,\ z = c$ among $x, y, z$ alone, they can take either the form}
\[
x = a, \qquad y = b, \qquad z = c
\]
\textit{or the form}
\[
x = a, \qquad y = b, \qquad z = c, \qquad V(p, q) = 0,
\]
\Folio{60}{Chapter 3}{lie-II-contents}{\PrintNumber{60}{60}} \textit{where the function $V$ is entirely arbitrary. In the first case we have an element-$M_2$ formed by the $\infty^2$ elements of the point $x = a,\ y = b,\ z = c$; in the second, an element-$M_1$ consisting of $\infty^1$ of the $\infty^2$ elements of this point.}

For the most part, we will be concerned here only with the element-$M_2$'s of the space $x, y, z$, so let us now gather together once more, in a separate statement, what we have found about them:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{7}\textit{In ordinary space there are three different kinds of element-$M_2$'s: every element-$M_2$ of the first kind consists of all the elements of a surface, every one of the second of all the elements of a curve, and every one of the third of all the elements of a point.}\EDNote{fn13}{60}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1871 and 1874; Göttinger Nachrichten 1872; Math. Ann. vols.~V and IX.}

For what follows it is important to know whether, besides $dz - pdx - qdy = 0$, there is another Pfaffian equation that every element-$M_2$ of the space $x, y, z$ satisfies.

If the Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-3-Eq-25}{}
\begin{equation}
\mathfrak{a}(x, y, z, p, q)dx + \mathfrak{b}dy + \mathfrak{c}dz + \mathfrak{p}dp + \mathfrak{q}(x, y, z, p, q)dq = 0 \tag{25}
\end{equation}
is fulfilled by every element-$M_2$, then in particular it is satisfied by every system of equations of the form
\hypertarget{lie-tg-II-en-Kap-3-Eq-26}{}
\begin{equation}
z - F(x, y) = 0, \qquad p - \frac{\partial F}{\partial x} = 0, \qquad q - \frac{\partial F}{\partial y} = 0, \tag{26}
\end{equation}
whatever function of $x$ and $y$ we take for $F$. It follows that for an arbitrary choice of $F$, equation \hyperlink{lie-tg-II-en-Kap-3-Eq-25}{(25)} holds as a consequence of \hyperlink{lie-tg-II-en-Kap-3-Eq-26}{(26)} and
\hypertarget{lie-tg-II-en-Kap-3-Eq-26p}{}
\begin{equation}
\left\{
\begin{gathered}
dz - \frac{\partial F}{\partial x} dx - \frac{\partial F}{\partial y} dy = 0, \qquad dp - \frac{\partial^2 F}{\partial x^2} dx - \frac{\partial^2 F}{\partial x\partial y} dy = 0 \\
dq - \frac{\partial^2 F}{\partial x\partial y} dx - \frac{\partial^2 F}{\partial y^2} dy = 0
\end{gathered}
\right.  \tag{26$'$}
\end{equation}
taken together, or, what comes to the same thing, that the equation
\begin{gather*}
\left(\mathfrak{a} + p\mathfrak{c} + \mathfrak{p}\frac{\partial^2 F}{\partial x^2} + \mathfrak{q}\frac{\partial^2 F}{\partial x\partial y}\right) dx + \\
+ \left(\mathfrak{b} + q\mathfrak{c} + \mathfrak{p}\frac{\partial^2 F}{\partial x\partial y} + \mathfrak{q}\frac{\partial^2 F}{\partial y^2}\right) dy = 0
\end{gather*}
holds identically for all numerical values of the quantities
\[
x, y, z, p, q, \quad \frac{\partial^2 F}{\partial x^2}, \quad \frac{\partial^2 F}{\partial x\partial y}, \quad \frac{\partial^2 F}{\partial y^2}, \quad dx, dy.
\]
We thus get
\[
\mathfrak{p} \equiv 0, \qquad \mathfrak{q} \equiv 0, \qquad \mathfrak{a} + p\mathfrak{c} \equiv 0, \qquad \mathfrak{b} + q\mathfrak{c} \equiv 0
\]
\Folio{61}{Chapter 3}{lie-II-contents}{\PrintNumber{61}{61}} and see that the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-3-Eq-25}{(25)} is equivalent to the equation $dz - pdx - qdy = 0$. In words:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{8}\textit{The equation $dz - pdx - qdy = 0$ is the only Pfaffian equation fulfilled by every element-$M_2$ of the space $x, y, z$; it is even the only Pfaffian equation that every element-$M_2$ of the special form}
\[
z - F(x, y) = 0, \qquad p - \frac{\partial F}{\partial x} = 0, \qquad q - \frac{\partial F}{\partial y} = 0 
\]
\textit{satisfies.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{15}

If we apply a contact transformation to an element-$M_2$, we always get another element-$M_2$.

Indeed, suppose the equations
\hypertarget{lie-tg-II-en-Kap-3-Eq-27}{}
\begin{equation}
\Phi(x, y, z, p, q) = 0, \qquad X = 0, \qquad \Psi = 0 \tag{27}
\end{equation}
determine an element-$M_2$, so that the system of equations \hyperlink{lie-tg-II-en-Kap-3-Eq-27}{(27)} satisfies the Pfaffian equation $dz - pdx - qdy = 0$. If we apply a contact transformation to \hyperlink{lie-tg-II-en-Kap-3-Eq-27}{(27)}, we get a new system of equations
\hypertarget{lie-tg-II-en-Kap-3-Eq-27p}{}
\begin{equation}
\Phi_1(x_1, y_1, z_1, p_1, q_1) = 0, \qquad X_1 = 0, \qquad \Psi_1 = 0, \tag{27$'$}
\end{equation}
while the Pfaffian equation $dz - pdx - qdy = 0$, as we know, takes the form $dz_1 - p_1dx_1 - q_1dy_1 = 0$. Now by \hyperlink{lie-tg-II-en-S-41}{p.~41}, \hyperlink{lie-tg-II-en-Kap-3-Eq-27p}{(27')} satisfies the transformed Pfaffian equation, so \hyperlink{lie-tg-II-en-Kap-3-Eq-27p}{(27')} again represents an element-$M_2$. And that was our claim.

We see from this that under a contact transformation the $\infty^2$ elements of a surface go over either into the $\infty^2$ elements of a surface, or into the elements of a curve, or into those of a point. In other words, \textit{under a contact transformation a surface becomes either a surface again, or a curve, or a point. Correspondingly, under a contact transformation a curve or a point becomes either a surface, or a curve, or a point.}

It is plain that every element-$M_1$ likewise becomes another element-$M_1$ under a contact transformation, so it is enough to mention the fact.

Let us now suppose, conversely, that we are given an arbitrary element transformation
\hypertarget{lie-tg-II-en-Kap-3-Eq-28}{}
\begin{equation}
x_1 = \Xi(x, y, z, p, q), \quad y_1 = H, \quad z_1 = Z, \quad p_1 = \Pi, \quad q_1 = K \tag{28}
\end{equation}
of the space $x, y, z$ that transfers every element-$M_2$ to an element-$M_2$. We will show that it is a contact transformation.

\leavevmode \Folio{62}{Chapter 3}{lie-II-contents}{\PrintNumber{62}{62}} In particular, the transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-28}{(28)} turns every element-$M_2$ of the form
\begin{equation}
z - F(x, y) = 0, \qquad p - \frac{\partial F}{\partial x} = 0, \qquad q - \frac{\partial F}{\partial y} = 0 \tag{26}
\end{equation}
into an element-$M_2$. If, then, we use \hyperlink{lie-tg-II-en-Kap-3-Eq-28}{(28)} to introduce the new variables $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ into \hyperlink{lie-tg-II-en-Kap-3-Eq-26}{(26)}, we get a system of equations
\[
U_1(x_1, y_1, z_1, p_1, q_1) = 0, \qquad U_2 = 0, \qquad U_3 = 0
\]
that satisfies the Pfaffian equation $dz_1 - p_1dx_1 - q_1dy_1 = 0$; this holds no matter what the function $F(x, y)$ is. So if in $dz_1 - p_1dx_1 - q_1dy_1 = 0$ we replace the new variables again by the old ones, we get (cf. \hyperlink{lie-tg-II-en-S-41}{p.~41}) a Pfaffian equation
\[
dz_1 - p_1dx_1 - q_1dy_1 = \mathfrak{a}(x, y, z, p, q)dx + \mathfrak{b}dy + \mathfrak{c}dz + \mathfrak{p}dp + \mathfrak{q}dq = 0
\]
that \textit{all} systems of equations of the form \hyperlink{lie-tg-II-en-Kap-3-Eq-26}{(26)} satisfy. Now by \hyperlink{lie-tg-II-en-Kap-3-Satz-8}{Proposition~8}, \hyperlink{lie-tg-II-en-S-61}{p.~61}, the equation $dz - pdx - qdy = 0$ is the only Pfaffian equation of this kind, so as a consequence of \hyperlink{lie-tg-II-en-Kap-3-Eq-28}{(28)} a relation of the form
\[
dz_1 - p_1dx_1 - q_1dy_1 = \rho(x, y, z, p, q) \cdot (dz - pdx - qdy) 
\]
must hold. That is, under our assumption the equations \hyperlink{lie-tg-II-en-Kap-3-Eq-28}{(28)} really do represent a contact transformation.

All this shows that the property of turning element-$M_2$'s into element-$M_2$'s is characteristic of the contact transformations of the space $x, y, z$. Thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{8}\textit{The contact transformations of the space $x, y, z$ can also be defined as those element transformations of this space that turn every element-$M_2$ into another element-$M_2$.}\EDNote{fn14}{62}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1873; Math. Ann. vol.~VIII.}

If the equations
\hypertarget{lie-tg-II-en-Kap-3-Eq-29}{}
\begin{equation}
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q \tag{29}
\end{equation}
of a contact transformation yield only one relation
\[
\Omega(x, y, z, x_1, y_1, z_1) = 0
\]
among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone, then this contact transformation transfers the $\infty^2$ surface elements of the point $x = a$, $y = b$, $z = c$ to $\infty^2$ surface elements whose points $x_1, y_1, z_1$ fill the surface
\hypertarget{lie-tg-II-en-Kap-3-Eq-30}{}
\begin{equation}
\Omega(a, b, c, x_1, y_1, z_1) = 0. \tag{30}
\end{equation}
\Folio{63}{Chapter 3}{lie-II-contents}{\PrintNumber{63}{63}} Now since these surface elements form an element-$M_2$ by \hyperlink{lie-tg-II-en-Thm-8}{Theorem~8}, they are (\hyperlink{lie-tg-II-en-Kap-3-Satz-5}{Proposition~5}, \hyperlink{lie-tg-II-en-S-56}{p.~56}) the elements of the surface just written down. So we see that our contact transformation transfers the point $x = a$, $y = b$, $z = c$ to the surface \hyperlink{lie-tg-II-en-Kap-3-Eq-30}{(30)}. Accordingly, the elements of the surface
\[
\Omega(x, y, z, a_1, b_1, c_1) = 0
\]
go over into the elements of the point $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$.

If, on the other hand, the contact transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-29}{(29)} yields exactly two independent relations
\[
\Omega_1(x, y, z, x_1, y_1, z_1) = 0, \qquad \Omega_2(x, y, z, x_1, y_1, z_1) = 0
\]
among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone, it transfers the $\infty^2$ elements of the point $x = a$, $y = b$, $z = c$ to $\infty^2$ elements whose points fill the curve
\[
\Omega_1(a, b, c, x_1, y_1, z_1) = 0, \qquad \Omega_2(a, b, c, x_1, y_1, z_1) = 0.
\]
Since these $\infty^2$ elements form an element-$M_2$, they are therefore the $\infty^2$ elements of the curve just written down. Accordingly, under the contact transformation in question, the $\infty^2$ elements of the curve
\[
\Omega_1(x, y, z, a_1, b_1, c_1) = 0, \qquad \Omega_2(x, y, z, a_1, b_1, c_1) = 0
\]
become the $\infty^2$ elements of the point $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$.

If we now recall that in the first case the equation $\Omega = 0$ completely determines the contact transformation in question, and that in the second case the two equations $\Omega_1 = 0$, $\Omega_2 = 0$ do the same (cf. \hyperlink{lie-tg-II-en-Kap-3-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-51}{p.~51}, and \hyperlink{lie-tg-II-en-Kap-3-Satz-3}{Proposition~3}, \hyperlink{lie-tg-II-en-S-54}{p.~54}), we can say:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{9}\textit{If a contact transformation of the space $x, y, z$ is defined by the single equation}
\[
\Omega(x, y, z, x_1, y_1, z_1) = 0,
\]
\textit{then it transfers the point $x = a$, $y = b$, $z = c$ to the surface $\Omega(a,\allowbreak{} b,\allowbreak{} c,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0$ and the surface $\Omega(x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} a_1,\allowbreak{} b_1,\allowbreak{} c_1) = 0$ to the point $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$. If, on the other hand, it is defined by the two equations}
\[
\Omega_1(x, y, z, x_1, y_1, z_1) = 0, \qquad \Omega_2(x, y, z, x_1, y_1, z_1) = 0,
\]
\textit{then it turns the point $x = a$, $y = b$, $z = c$ into the curve}
\[
\Omega_1(a, b, c, x_1, y_1, z_1) = 0, \qquad \Omega_2(a, b, c, x_1, y_1, z_1) = 0
\]
\textit{and the curve}
\[
\Omega_1(x, y, z, a_1, b_1, c_1) = 0, \qquad \Omega_2(x, y, z, a_1, b_1, c_1) = 0
\]
\textit{into the point $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$.}

\emph{Examples}. The equation
\[
\Omega = z + z_1 + xx_1 + yy_1 = 0
\]
\Folio{64}{Chapter 3}{lie-II-contents}{\PrintNumber{64}{64}} defines a contact transformation, as we saw on \hyperlink{lie-tg-II-en-S-52}{p.~52}. Under this transformation the elements of the point $x = a$, $y = b$, $z = c$ become the elements of the plane
\hypertarget{lie-tg-II-en-Kap-3-Eq-31}{}
\begin{equation}
z_1 + c + ax_1 + by_1 = 0, \tag{31}
\end{equation}
or, more briefly, the point $x = a$, $y = b$, $z = c$ becomes this plane. On the other hand, the plane
\hypertarget{lie-tg-II-en-Kap-3-Eq-32}{}
\begin{equation}
z + c_1 + a_1x + b_1y = 0 \tag{32}
\end{equation}
goes over into the point $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$.

If we recall that \hyperlink{lie-tg-II-en-Kap-3-Eq-31}{(31)} is the polar plane of the point $x = a$, $y = b$, $z = c$ with respect to the surface of second degree
\[
2z + x^2 + y^2 = 0 ,
\]
and that the plane \hyperlink{lie-tg-II-en-Kap-3-Eq-32}{(32)} has the point $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$ as its pole with respect to this surface, we can simply say: \textit{under the contact transformation just discussed, each point becomes its polar plane and each plane becomes its pole with respect to the surface of second degree $2z + x^2 + y^2 = 0$.}

By \hyperlink{lie-tg-II-en-S-53}{p.~53}, the two equations
\[
z + z_1 + xx_1 = 0, \qquad y - y_1 = 0
\]
also define a contact transformation. Under it the point $x = a$, $y = b$, $z = c$ goes over into the straight line
\[
z_1 + c + ax_1 = 0, \qquad y_1 - b = 0 .
\]
This straight line is the intersection of the plane that can be drawn through the point $x = a$, $y = b$, $z = c$ parallel to the $zx$-plane with the \textit{polar plane of the point with respect to the cylinder of second degree}
\[
2z + x^2 = 0.
\]
On the other hand, the straight line
\[
z + c_1 + a_1x = 0, \qquad y - b_1 = 0 \Sic{2-K015} \]
goes over into the point $x_1 = a_1$, $y_1 = b_1$, $z_1 = c_1$, so every straight line parallel to the $zx$-plane becomes a point.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{16}

We want to round out the arguments of the last two paragraphs by giving the Pfaffian equation
\[
dz - pdx - qdy = 0
\]
a conceptual interpretation. This will at the same time give us a concrete picture of the nature of element manifolds.

\leavevmode \Folio{65}{Chapter 3}{lie-II-contents}{\PrintNumber{65}{65}} Suppose we are given a family of $\infty^1$ elements of the space $x, y, z$, say by giving $x, y, z, p, q$ as functions of an independent variable $t$.

Consider any two infinitely close values $t_0$ and $t_0 + \Delta t$ of $t$, and suppose only that the five differential quotients $\frac{dx}{dt}$, $\frac{dy}{dt}$, $\frac{dz}{dt}$, $\frac{dp}{dt}$, $\frac{dq}{dt}$ do not all vanish at $t = t_0$. The values $t_0$ and $t_0 + \Delta t$ correspond to two infinitely close elements $x_0,\allowbreak{} y_0,\allowbreak{} z_0,\allowbreak{} p_0,\allowbreak{} q_0$ and $x_0 + \Delta x,\allowbreak{} \allowbreak{}\dots, q_0 + \Delta q$ of our family. The points of these two elements differ at most by a quantity of the order of $\Delta t$\Sic{2-K016}. In general the point $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y,\allowbreak{} z_0 + \Delta z$ also departs from the plane
\[
\mathfrak{z} - z_0 = p_0(\mathfrak{x} - x_0) + q_0(\mathfrak{y} - y_0)
\]
of the element $x_0,\allowbreak{} y_0,\allowbreak{} z_0,\allowbreak{} p_0,\allowbreak{} q_0$ by a quantity of the same order, for the expression
\[
\Delta z - p_0\Delta x - q_0\Delta y,
\]
which can be taken as a measure of this departure, is in general of first order in $\Delta t$. It may happen, however, that the expression $\Delta z - p_0\Delta x - q_0\Delta y$ becomes of second order in $\Delta t$. Then the point $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y,\allowbreak{} z_0 + \Delta z$ departs from the plane of the element $x_0,\allowbreak{} y_0,\allowbreak{} z_0,\allowbreak{} p_0,\allowbreak{} q_0$ by only a quantity that is infinitely small compared with the separation of the two points $x_0, y_0, z_0$ and $x_0 + \Delta x,\allowbreak{} y_0 + \Delta y,\allowbreak{} z_0 + \Delta z$. In this case we say that \textit{the two elements $x_0,\allowbreak{} y_0,\allowbreak{} z_0,\allowbreak{} p_0,\allowbreak{} q_0$ and $x_0 + \Delta x,\allowbreak{} \dots$ of our family are in united position.}

We can give this definition the following more precise form:

\textit{In the family of $\infty^1$ elements}
\[
x = \alpha(t), \quad y = \beta(t), \quad z = \gamma(t), \quad p = \pi(t), \quad q = \kappa(t),
\]
\textit{the element $t_0$ is in united position with the infinitely close element $t_0 + \Delta t$ of the family if the expression}
\[
\frac{dz}{dt} - p\frac{dx}{dt} - q\frac{dy}{dt}
\]
\textit{vanishes at $t = t_0$ without $\frac{dx}{dt}$, $\frac{dy}{dt}$, $\frac{dz}{dt}$, $\frac{dp}{dt}$, $\frac{dq}{dt}$ all five taking the value zero at $t = t_0$.}

If the expression $\frac{dz}{dt} - p\frac{dx}{dt} - q\frac{dy}{dt}$ vanishes for all values of $t$, the family of $\infty^1$ elements in question forms an element-$M_1$; thus in an element-$M_1$ each element is in united position with the infinitely close one.

\leavevmode \Folio{66}{Chapter 3}{lie-II-contents}{\PrintNumber{66}{66}} If, on the other hand, we have an element-$M_2$, any family of $\infty^1$ elements it contains forms an element-$M_1$, and in this family each element is in united position with the infinitely close one. We can therefore put it more briefly this way: in an element-$M_2$ each element is in united position with every infinitely close one.

The reason all the elements of a surface form an element-$M_2$ is that every infinitely close point $x + dx,\allowbreak{} y + dy,\allowbreak{} z + dz$ of the surface departs from its tangent plane at the point $x, y, z$ by only a quantity infinitely small compared with the separation of the two points $x, y, z$ and $x + dx,\allowbreak{} y + dy,\allowbreak{} z + dz$. Much the same holds when the element-$M_2$ consists of all the elements of a curve or of a point.

Using the concept of the united position of two infinitely close elements, we can simply define the \textit{contact transformations} of the space $x, y, z$ as \textit{those element transformations that transfer infinitely close elements in united position to others of the same kind,} and \textit{an element manifold as a family of elements in which each element is in united position with every infinitely close element of the family.}

The proposition we derived earlier, that a contact transformation turns every element manifold into an element manifold, seems self-evident once we start from the definitions we have just given.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{17}

If two element-$M_2$'s have one and only one element in common, the corresponding point figures are either two surfaces that touch at a point, or a surface and a curve in the same relation, or a surface and a point on it, or, finally, two curves that cut each other. If, on the other hand, the two element-$M_2$'s have exactly $\infty^1$ elements in common, they correspond either to two surfaces that touch along a curve, or to a surface and a curve on it (or a surface with one of its double points), or to two curves that touch at a point, or, finally, to a curve and a point on it. In each of these cases the common $\infty^1$ elements form an element-$M_1$.

Now if we apply a contact transformation, two element-$M_2$'s that have one element or $\infty^1$ such elements in common go over into two element-$M_2$'s that stand in the same relation. Consequently, every contact transformation turns two surfaces that touch at \textit{one} point into either two surfaces with the same \Folio{67}{Chapter 3}{lie-II-contents}{\PrintNumber{67}{67}} property, or a surface and a curve that touch at a point, or a surface and a point on it, or two curves that cut each other. By contrast, it transfers two surfaces that touch along a curve to either two such surfaces again, or a surface with a curve on it, and so on.

We can now see, purely geometrically, how a given contact transformation transforms the \textit{point} manifolds of space.

Let us first assume that we can derive only one relation
\[
\Omega(x, y, z, x_1, y_1, z_1) = 0
\]
among $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone from the equations of the contact transformation.

If we give $x, y, z$ the fixed values $x^0, y^0, z^0$, so that we are considering the $\infty^2$ elements $x, y, z, p, q$ of the point $x = x^0,\allowbreak{} y = y^0,\allowbreak{} z = z^0$, then the locus of the corresponding elements $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} p_1,\allowbreak{} q_1$ is the surface
\[
\Omega(x^0, y^0, z^0, x_1, y_1, z_1) = 0.
\]
\textit{Our contact transformation therefore turns the point $x^0, y^0, z^0$ into the surface $\Omega(x^0,\allowbreak{} y^0,\allowbreak{} z^0,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0$. Conversely, it turns the surface}
\[
\Omega(x, y, z, x_1^0, y_1^0, z_1^0) = 0
\]
\textit{into the point $x_1 = x_1^0,\allowbreak{} y_1 = y_1^0,\allowbreak{} z_1 = z_1^0$.}

We already noted just this in \hyperlink{lie-tg-II-en-Kap-3-Satz-9}{Proposition~9}, \hyperlink{lie-tg-II-en-S-63}{p.~63}.

If, given an arbitrary surface $\varphi(x, y, z) = 0$, we want to find the point manifold $\varphi_1(x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0,\allowbreak{} \dots$ into which our contact transformation transfers it, there are several ways to proceed.

If $x^0, y^0, z^0$ is any point of the surface $\varphi = 0$, its image surface $\Omega(x^0,\allowbreak{} y^0,\allowbreak{} z^0,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0$ touches the point manifold $\varphi_1(x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0,\allowbreak{} \dots$ we are looking for. \textit{The latter, then, is nothing other than the enveloping figure\deutsch{Umhüllungsfigur} of the $\infty^2$ surfaces}
\[
\Omega(x^0, y^0, z^0, x_1, y_1, z_1) = 0,
\]
where the three parameters $x^0, y^0, z^0$ are subject to the condition $\varphi(x^0,\allowbreak{} y^0,\allowbreak{} z^0) = 0$. Thus we find the desired point manifold $\varphi_1 = 0,\allowbreak{} \dots$ by setting all the $2 \times 2$ determinants of the two equations
\begin{align*}
\frac{\partial \Omega(x^0, \dots, z_1)}{\partial x^0} dx^0 + \frac{\partial \Omega}{\partial y^0} dy^0 + \frac{\partial \Omega}{\partial z^0} dz^0 &= 0 \\
\frac{\partial \varphi(x^0, y^0, z^0)}{\partial x^0} dx^0 + \frac{\partial \varphi}{\partial y^0} dy^0 + \frac{\partial \varphi}{\partial z^0} dz^0 &= 0
\end{align*}
\Folio{68}{Chapter 3}{lie-II-contents}{\PrintNumber{68}{68}} equal to zero, and then eliminating the quantities $x^0, y^0, z^0$ from the resulting relations
\[
\frac{\dfrac{\partial \Omega(x^0, \dots, z_1)}{\partial x^0}}{\dfrac{\partial \varphi(x^0, y^0, z^0)}{\partial x^0}} = \frac{\dfrac{\partial \Omega}{\partial y^0}}{\dfrac{\partial \varphi}{\partial y^0}} = \frac{\dfrac{\partial \Omega}{\partial z^0}}{\dfrac{\partial \varphi}{\partial z^0}}
\]
with the help of $\varphi(x^0,\allowbreak{} y^0,\allowbreak{} z^0) = 0$ and $\Omega(x^0, \dots, z_1) = 0$.

Here is another way to proceed:

Certain of the surfaces
\[
\Omega(x, y, z, x_1^0, y_1^0, z_1^0) = 0
\]
touch the given surface $\varphi(x, y, z) = 0$, and under our contact transformation these surfaces go over into the points of the image manifold we seek for $\varphi = 0$. Consequently, the relations that must hold among $x_1^0, y_1^0, z_1^0$ for the surface $\Omega(x, \dots, z_1^0) = 0$ to touch the surface $\varphi = 0$ are just the equations of the point manifold we seek. We find these relations by eliminating $x, y, z$ from the equations
\[
\frac{\dfrac{\partial \Omega(x, \dots, z_1^0)}{\partial x}}{\dfrac{\partial \varphi(x, y, z)}{\partial x}} = \frac{\dfrac{\partial \Omega}{\partial y}}{\dfrac{\partial \varphi}{\partial y}} = \frac{\dfrac{\partial \Omega}{\partial z}}{\dfrac{\partial \varphi}{\partial z}}
\]
with the help of $\varphi(x, y, z) = 0$ and $\Omega(x, \dots, z_1^0) = 0$. The result, of course, is the same as before.

Finally, we can proceed purely analytically.

Our contact transformation is represented by the equations
\hypertarget{lie-tg-II-en-Kap-3-Eq-33}{}
\begin{equation}\tag{33}
\left\{
\begin{gathered}
\Omega(x, \dots, z_1) = 0, \quad \frac{\partial \Omega}{\partial x} + p \frac{\partial \Omega}{\partial z} = 0, \quad \frac{\partial \Omega}{\partial y} + q \frac{\partial \Omega}{\partial z} = 0 \\
\frac{\partial \Omega}{\partial x_1} + p_1 \frac{\partial \Omega}{\partial z_1} = 0, \quad \frac{\partial \Omega}{\partial y_1} + q_1 \frac{\partial \Omega}{\partial z_1} = 0.
\end{gathered}
\right.
\end{equation}
The $\infty^2$ elements of the surface $\varphi = 0$ are defined by
\hypertarget{lie-tg-II-en-Kap-3-Eq-34}{}
\begin{equation}\tag{34}
\varphi(x, y, z) = 0, \quad \frac{\partial \varphi}{\partial x} + p \frac{\partial \varphi}{\partial z} = 0, \quad \frac{\partial \varphi}{\partial y} + q \frac{\partial \varphi}{\partial z} = 0.
\end{equation}
If we now eliminate the quantities $x, y, z, p, q$ from \hyperlink{lie-tg-II-en-Kap-3-Eq-33}{(33)} and \hyperlink{lie-tg-II-en-Kap-3-Eq-34}{(34)}, we get the equations of the element-$M_2$ into which the element-$M_2$ \hyperlink{lie-tg-II-en-Kap-3-Eq-34}{(34)} goes over. If, finally, we eliminate $p_1$ and $q_1$ as well, we find the equations of the point manifold into which the surface $\varphi = 0$ is transformed. We see at once that this method leads to the same calculations as the first two.

Finally, if a curve is given, we find the point manifold it goes over into as follows:

The curve has exactly $\infty^1$ elements \Folio{69}{Chapter 3}{lie-II-contents}{\PrintNumber{69}{69}} in common with each of its $\infty^1$ points; but its $\infty^1$ points become $\infty^1$ surfaces of the family $\Omega(x^0,\allowbreak{} y^0,\allowbreak{} z^0,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1) = 0$, so the curve goes over into the enveloping figure of these $\infty^1$ surfaces.

Conversely, the enveloping figure of any $\infty^1$ surfaces of the family $\Omega(x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1^0,\allowbreak{} y_1^0,\allowbreak{} z_1^0) = 0$ always turns into a curve.

\emph{Examples}. The contact transformation defined by the equation
\[
\Omega = z + z_1 + xx_1 + yy_1 = 0
\]
turns every point $x, y, z$ into its polar plane with respect to the surface of second degree
\[
2z + x^2 + y^2 = 0,
\]
as we showed on \hyperlink{lie-tg-II-en-S-64}{p.~64}. It therefore turns any point figure into its polar figure with respect to this surface. In general, a surface goes over into a surface again; only developable surfaces turn into curves, and planes in particular into points. In general, curves go over into developable surfaces; only straight lines turn into curves, and those curves are again straight lines.

We see that this contact transformation is nothing other than Poncelet's transformation by reciprocal polars, which, incidentally, Legendre had already used before Poncelet.

The contact transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-16}{(16)} given on \hyperlink{lie-tg-II-en-S-52}{p.~52}, which was defined by the equation
\[
(x - x_1)x_1 + (y - y_1)y_1 + (z - z_1)z_1 = 0 ,
\]
is also a very familiar transformation: it turns every surface $\varphi(x, y, z) = 0$ into its \textit{pedal surface} with respect to the origin of coordinates.

Let us now examine a contact transformation whose equations yield exactly two independent relations
\[
\Omega_1(x, y, z, x_1, y_1, z_1) = 0, \qquad \Omega_2(x, y, z, x_1, y_1, z_1) = 0
\]
among $x, y, z$ and $x_1, y_1, z_1$ alone.

According to \hyperlink{lie-tg-II-en-Kap-3-Satz-9}{Proposition~9}, \hyperlink{lie-tg-II-en-S-63}{p.~63}, this contact transformation assigns to the elements through the point $x^0, y^0, z^0$ the elements of the curve
\[
\Omega_1(x^0, y^0, z^0, x_1, y_1, z_1) = 0, \qquad \Omega_2(x^0, \dots, z_1) = 0.
\]
\textit{Thus it turns the point $x^0, y^0, z^0$ into the curve just named; correspondingly, it transfers the curve}
\[
\Omega_1(x, y, z, x_1^0, y_1^0, z_1^0) = 0, \qquad \Omega_2(x, \dots, z_1^0) = 0
\]
\textit{to the point with coordinates $x_1^0, y_1^0, z_1^0$.}

\leavevmode \Folio{70}{Chapter 3}{lie-II-contents}{\PrintNumber{70}{70}} Under our contact transformation the $\infty^2$ points $x^0, y^0, z^0$ of a given surface $\varphi(x, y, z) = 0$ go over into $\infty^2$ curves expressed analytically by the two equations
\[
\Omega_1(x^0, y^0, z^0, x_1, y_1, z_1) = 0, \qquad \Omega_2(x^0, \dots, z_1) = 0,
\]
in which the three parameters $x^0, y^0, z^0$ are linked by the relation $\varphi(x^0,\allowbreak{} y^0,\allowbreak{} z^0) = 0$. Each of these $\infty^2$ curves touches the point manifold into which the surface $\varphi = 0$ turns under the contact transformation. Consequently, \textit{our $\infty^2$ curves have an enveloping figure (a surface, a curve, or a point), namely the figure into which the surface $\varphi = 0$ goes over.}

But we can also proceed like this: among the curves of the family
\[
\Omega_1(x, y, z, x_1^0, y_1^0, z_1^0) = 0, \qquad \Omega_2(x, \dots, z_1^0) = 0
\]
there are some that touch the surface $\varphi = 0$. They are defined by relations among the parameters $x_1^0, y_1^0, z_1^0$. Under the contact transformation these curves become the points of the point manifold into which the surface $\varphi = 0$ goes over, so the relations just defined among $x_1^0, y_1^0, z_1^0$\Sic{2-K017} are the equations of this point manifold.

Finally, let a curve be given. It has $\infty^1$ elements in common with each of its $\infty^1$ points, so the point manifold it goes over into is the enveloping figure of the $\infty^1$ curves into which its $\infty^1$ points turn. Or put it this way: the given curve is cut by certain of the curves
\hypertarget{lie-tg-II-en-Kap-3-Eq-A}{}
\begin{equation}\tag{A}
\Omega_1(x, y, z, x_1^0, y_1^0, z_1^0) = 0, \qquad \Omega_2(x, \dots, z_1^0) = 0 .
\end{equation}
These curves go over into the points of the image manifold, so we find the equations of this manifold by writing down the relations among $x_1^0, y_1^0, z_1^0$ that must hold for curve \hyperlink{lie-tg-II-en-Kap-3-Eq-A}{(A)} to cut the given curve.

\emph{Example}. The contact transformation defined by the two equations
\[
z + z_1 + xx_1 = 0, \qquad y - y_1 = 0
\]
(cf. \hyperlink{lie-tg-II-en-S-53}{p.~53} and \hyperlink{lie-tg-II-en-S-64}{p.~64}) transfers every point to a straight line; in general, it turns a curve into a ruled surface containing the infinitely far\deutsch{unendlich fern} straight line of the $zx$-plane. Finally, a surface goes over into the focal figure of a certain system of rays, and thus in general into a surface again. In particular, it is very easy to specify those surfaces that go over into curves.

\leavevmode \Folio{71}{Chapter 3}{lie-II-contents}{\PrintNumber{71}{71}} The contact transformation we have just discussed is noteworthy, among other reasons, because it is univalent invertible.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{18}

To prepare for the developments of the next chapter, we will add a few remarks here on the problem of integrating the partial differential equation of first order
\hypertarget{lie-tg-II-en-Kap-3-Eq-35}{}
\begin{equation}
\Phi\left(x, y, z, \frac{\partial z}{\partial x}, \frac{\partial z}{\partial y}\right) = 0 . \tag{35}
\end{equation}

If we set, as usual,
\[
\frac{\partial z}{\partial x} = p, \quad \frac{\partial z}{\partial y} = q,
\]
the partial differential equation \hyperlink{lie-tg-II-en-Kap-3-Eq-35}{(35)} takes the form
\hypertarget{lie-tg-II-en-Kap-3-Eq-35p}{}
\begin{equation}
\Phi(x, y, z, p, q) = 0, \tag{35$'$}
\end{equation}
and \textit{the problem of integrating it}, as usually understood, comes down to finding all systems of equations of the form
\hypertarget{lie-tg-II-en-Kap-3-Eq-36}{}
\begin{equation}
z - F(x, y) = 0, \quad p - \frac{\partial F}{\partial x} = 0, \quad q - \frac{\partial F}{\partial y} = 0 \tag{36}
\end{equation}
that embrace equation \hyperlink{lie-tg-II-en-Kap-3-Eq-35p}{(35')}. Once such a system of equations has been found, equation \hyperlink{lie-tg-II-en-Kap-3-Eq-35p}{(35')} is satisfied identically under the substitution
\[
z = F(x, y), \quad p = \frac{\partial F}{\partial x}, \quad q = \frac{\partial F}{\partial y} ;
\]
the same substitution, however, also satisfies the Pfaffian equation $dz - pdx - qdy = 0$ identically.

The problem of integrating an equation of the form \hyperlink{lie-tg-II-en-Kap-3-Eq-35}{(35)} can therefore be replaced by the more general problem: \textit{find all three-term systems of equations}
\[
\Phi_1(x, y, z, p, q) = 0, \quad \Phi_2(x, y, z, p, q) = 0, \quad \Phi_3(x, y, z, p, q) = 0
\]
\textit{that satisfy the Pfaffian equation $dz - pdx - qdy = 0$ and at the same time embrace equation \hyperlink{lie-tg-II-en-Kap-3-Eq-35p}{(35')};} in geometric terms: \textit{among the $\infty^5$ surface elements $x, y, z, p, q$ of the space $x, y, z$, the equation $\Phi(x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} p,\allowbreak{} q) = 0$ defines a family of $\infty^4$ elements; find all element-$M_2$'s whose elements belong to this family of $\infty^4$ elements;} more briefly: \textit{find all element-$M_2$'s of equation \hyperlink{lie-tg-II-en-Kap-3-Eq-35p}{(35')}.}

To make clear the difference between this formulation of the problem of integration and the usual one, we first outline \Folio{72}{Chapter 3}{lie-II-contents}{\PrintNumber{72}{72}} the theory of integrating a \textit{linear} partial differential equation of first order
\hypertarget{lie-tg-II-en-Kap-3-Eq-37}{}
\begin{equation}
X(x, y, z) \cdot p + Y(x, y, z) \cdot q - Z(x, y, z) = 0. \tag{37}
\end{equation}

Of the $\infty^4$ elements $x, y, z, p, q$ defined by equation \hyperlink{lie-tg-II-en-Kap-3-Eq-37}{(37)}, consider the $\infty^1$ that have one and the same point $x, y, z$. The $\infty^1$ planes
\[
p(\mathfrak{x} - x) + q(\mathfrak{y} - y) - (\mathfrak{z} - z) = 0
\]
of these $\infty^1$ elements form a pencil whose axis is the straight line
\[
\frac{\mathfrak{x} - x}{X(x, y, z)} = \frac{\mathfrak{y} - y}{Y(x, y, z)} = \frac{\mathfrak{z} - z}{Z(x, y, z)} .
\]
If we now associate to each point $x, y, z$ of space the axis of its pencil as a direction of progress\deutsch{Fortschreitungsrichtung}, we have, as an analytic definition of these directions of progress, a simultaneous system of ordinary differential equations, namely
\hypertarget{lie-tg-II-en-Kap-3-Eq-38}{}
\begin{equation}
\frac{dx}{X(x, y, z)} = \frac{dy}{Y(x, y, z)} = \frac{dz}{Z(x, y, z)}. \tag{38}
\end{equation}
It is plain that each surface element $x, y, z, p, q$ of every integral curve of this simultaneous system satisfies equation \hyperlink{lie-tg-II-en-Kap-3-Eq-37}{(37)}; consequently \textit{the $\infty^2$ integral curves of system \hyperlink{lie-tg-II-en-Kap-3-Eq-38}{(38)}, taken as element manifolds, are element-$M_2$'s of equation \hyperlink{lie-tg-II-en-Kap-3-Eq-37}{(37)}.}

If from among the $\infty^2$ integral curves of \hyperlink{lie-tg-II-en-Kap-3-Eq-38}{(38)} we select $\infty^1$ distinct ones by any analytic law, then plainly all the elements of the surface formed by these $\infty^1$ curves again satisfy equation \hyperlink{lie-tg-II-en-Kap-3-Eq-37}{(37)}; this surface is therefore an element-$M_2$ of equation \hyperlink{lie-tg-II-en-Kap-3-Eq-37}{(37)}.

This agrees with Lagrange's theorem that every surface generated by $\infty^1$ integral curves of system \hyperlink{lie-tg-II-en-Kap-3-Eq-38}{(38)} is an integral surface of the partial differential equation \hyperlink{lie-tg-II-en-Kap-3-Eq-37}{(37)}. It would now be easy to prove another theorem, also due to Lagrange, that this is how all the integral surfaces of \hyperlink{lie-tg-II-en-Kap-3-Eq-37}{(37)} are found; but we will not go into that any further.

We have seen that among the element-$M_2$'s of a linear partial differential equation of first order \hyperlink{lie-tg-II-en-Kap-3-Eq-37}{(37)} there are always $\infty^2$ that, considered as point figures, are curves; these are precisely the $\infty^2$ integral curves of the simultaneous system \hyperlink{lie-tg-II-en-Kap-3-Eq-38}{(38)}.\EDNote{fn15}{72}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1871; Göttinger Nachrichten 1872; Math. Ann. vol.~V.}

\leavevmode \Folio{73}{Chapter 3}{lie-II-contents}{\PrintNumber{73}{73}} Conversely, if a partial differential equation of first order is such that among its element-$M_2$'s there are $\infty^2$ curves that fill all of space, then, as is easy to see, this differential equation is linear. The presence of $\infty^2$ such element-$M_2$'s is thus characteristic of linear partial differential equations of first order.

In Lagrange's view, an equation of the form
\[
F(x, y, z, p, q) = 0
\]
counts as a differential equation only if it contains at least one of the two quantities $p, q$.

From the standpoint we have taken here, equations free of $p$ and $q$ are on exactly the same footing as the others, which contain at least one of the two quantities $p, q$. For every equation of the form $F(x, y, z) = 0$ also defines, among the $\infty^5$ elements of space, a family of $\infty^4$, namely the family of all elements whose points lie on the surface $F(x, y, z) = 0$. But equations of the form $F(x, y, z) = 0$ are indeed distinguished in one respect: for every such equation one can give all its element-$M_2$'s at once. An element-$M_2$ of the equation $F(x, y, z) = 0$ is, in fact, \textit{first}, the surface $F(x, y, z) = 0$, \textit{second}, any point on this surface, and \textit{third}, any curve on this surface. It is clear that this lists all the element-$M_2$'s of the equation $F(x, y, z) = 0$.

Finally, a few more remarks on systems of partial differential equations of first order in ordinary space.

If we are given a two-term system of equations of the form
\hypertarget{lie-tg-II-en-Kap-3-Eq-39}{}
\begin{equation}
F_1(x, y, z, p, q) = 0, \quad F_2(x, y, z, p, q) = 0, \tag{39}
\end{equation}
there are three possibilities: either the system can be solved with respect to $p$ and $q$; or it cannot be solved with respect to them but still contains at least one of the two quantities $p, q$; or, finally, it is altogether free of $p$ and $q$.

Let us turn first to the \textit{first} case and suppose that we have carried out the solution with respect to $p$ and $q$:
\hypertarget{lie-tg-II-en-Kap-3-Eq-40}{}
\begin{equation}
p = \Pi(x, y, z), \quad q = K(x, y, z). \tag{40}
\end{equation}
These equations define $\infty^3$ surface elements, one for each point. Now if the total differential equation
\hypertarget{lie-tg-II-en-Kap-3-Eq-41}{}
\begin{equation}
dz - \Pi dx - Kdy = 0 \tag{41}
\end{equation}
\Folio{74}{Chapter 3}{lie-II-contents}{\PrintNumber{74}{74}} is unrestrictedly integrable, there is an identity of the form
\[
dz - \Pi dx - Kdy \equiv \rho(x, y, z) \cdot d\varphi(x, y, z),
\]
and the elements of each of the $\infty^1$ surfaces $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ satisfy both equations \hyperlink{lie-tg-II-en-Kap-3-Eq-40}{(40)}; in other words, the $\infty^3$ elements determined by the system \hyperlink{lie-tg-II-en-Kap-3-Eq-40}{(40)} group themselves into $\infty^1$ element-$M_2$'s. If, on the other hand, the total differential equation \hyperlink{lie-tg-II-en-Kap-3-Eq-41}{(41)} is not unrestrictedly integrable, the $\infty^3$ elements in question cannot be grouped into $\infty^1$ element-$M_2$'s.

We come now to the \textit{second} case, in which the system \hyperlink{lie-tg-II-en-Kap-3-Eq-39}{(39)} can be put in the form
\hypertarget{lie-tg-II-en-Kap-3-Eq-42}{}
\begin{equation}
\Phi(x, y, z) = 0, \quad \Omega(x, y, z, p, q) = 0, \tag{42}
\end{equation}
where $\Omega$ certainly contains at least one of the two quantities $p, q$. Equations~\hyperlink{lie-tg-II-en-Kap-3-Eq-42}{(42)} define $\infty^3$ elements whose points fill the surface $\Phi = 0$, and through each point of the surface there pass $\infty^1$ such elements. Now if, at each point, the planes of these $\infty^1$ elements form a pencil whose axis is tangent to the surface $\Phi = 0$, there are $\infty^1$ curves on the surface $\Phi = 0$ whose tangent at each point is the axis of the pencil of elements belonging to that point. The $\infty^1$ curves so defined are then $\infty^1$ element-$M_2$'s whose elements satisfy both equations \hyperlink{lie-tg-II-en-Kap-3-Eq-42}{(42)}; at the same time, the surface $\Phi = 0$ itself is plainly an element-$M_2$ of this kind. Conversely, if the $\infty^3$ elements defined by \hyperlink{lie-tg-II-en-Kap-3-Eq-42}{(42)} group themselves into $\infty^1$ element-$M_2$'s, these element-$M_2$'s are necessarily curves lying on the surface $\Phi = 0$, and accordingly the $\infty^3$ elements in question form $\infty^2$ pencils whose axes are tangent to the surface $\Phi = 0$.

There remains the \textit{third} case, in which the system \hyperlink{lie-tg-II-en-Kap-3-Eq-39}{(39)} contains neither $p$ nor $q$ and so has the form
\hypertarget{lie-tg-II-en-Kap-3-Eq-43}{}
\begin{equation}
F_1(x, y, z) = 0, \quad F_2(x, y, z) = 0. \tag{43}
\end{equation}
The $\infty^3$ elements determined by these equations can also be defined as those $\infty^3$ elements whose points lie on the curve $F_1 = 0, F_2 = 0$. They always group themselves into $\infty^1$ element-$M_2$'s: the $\infty^1$ points of this curve are all element-$M_2$'s that satisfy equations \hyperlink{lie-tg-II-en-Kap-3-Eq-43}{(43)}; the curve $F_1 = 0, F_2 = 0$ itself, incidentally, is another such element-$M_2$.

Finally, a three-term system of equations of the form
\[
F_1(x, y, z, p, q) = 0, \quad F_2(x, y, z, p, q) = 0, \quad F_3(x, y, z, p, q) = 0
\]
determines exactly $\infty^2$ elements, which of course form an element-$M_2$ only when the functions $F_1, F_2, F_3$ are of a special \Folio{75}{Chapter 3}{lie-II-contents}{\PrintNumber{75}{75}} kind. This element-$M_2$ is then either a surface, a curve, or a point.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{19}

Let the equations
\hypertarget{lie-tg-II-en-Kap-3-Eq-44}{}
\begin{equation}
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q \tag{44}
\end{equation}
represent a contact transformation.

If $a, b, c$ are any constants, the equations
\[
X(x, y, z, p, q) = a, \quad Y = b, \quad Z = c
\]
determine those $\infty^2$ surface elements that go over under the contact transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-44}{(44)} into the $\infty^2$ elements of the point $x_1 = a,\allowbreak{} y_1 = b,\allowbreak{} z_1 = c$ (cf. \hyperlink{lie-tg-II-en-S-62}{p.~62} f.); thus they determine the $\infty^2$ elements of an element-$M_2$. We thus have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{10}\textit{If}
\[
x_1 = X(x, y, z, p, q), \quad y_1 = Y, \quad z_1 = Z, \quad p_1 = P, \quad q_1 = Q
\]
\textit{is a contact transformation of the space $x, y, z$, then the system of equations}
\[
X(x, y, z, p, q) = a, \quad Y = b, \quad Z = c
\]
\textit{always represents an element-$M_2$ of this space, whatever fixed values we give $a, b, c$. The contact transformation transfers this element-$M_2$ to the point $x_1 = a,\allowbreak{} y_1 = b,\allowbreak{} z_1 = c$.}

This gives us a remarkable analytic representation of the $\infty^3$ element-$M_2$'s that the contact transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-44}{(44)} transfers to the $\infty^3$ points $x_1, y_1, z_1$ of space. As point figures, these $\infty^3$ element-$M_2$'s are either surfaces, curves, or points, according to the number of independent relations between $x,\allowbreak{} y,\allowbreak{} z,\allowbreak{} x_1,\allowbreak{} y_1,\allowbreak{} z_1$ alone that follow from the equations $x_1 = X,\allowbreak{} y_1 = Y,\allowbreak{} z_1 = Z$ when $p$ and $q$ are eliminated.

We will show later that we always get a contact transformation by taking $\infty^3$ element-$M_2$'s of the space $x, y, z$ whose elements $x, y, z, p, q$ satisfy no relation of the form $F(x, y, z, p, q) = 0$, and associating to these $\infty^3$ element-$M_2$'s the $\infty^3$ points $x_1, y_1, z_1$ of space by any analytic law in such a way that to each element-$M_2$ there corresponds a point and to each point an element-$M_2$. There is then always one and only one contact transformation that transfers each of the chosen $\infty^3$ element-$M_2$'s to its associated point.

We will give the proof of this later, and will likewise derive \Folio{76}{Chapter 3}{lie-II-contents}{\PrintNumber{76}{76}} certain differential equations that link the functions $X, Y, Z, P, Q$ in an arbitrary contact transformation \hyperlink{lie-tg-II-en-Kap-3-Eq-44}{(44)}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{20}

\begin{kleindruck}

Here we may sketch a few interesting special theories.\EDNote{fn16}{76}{*)}{Cf. \textsc{Lie}, Over en Classe geometriske Transformationer, Verhandlungen der Ges. d. W. zu Christiania 1871 and Ueber Complexe insbesondere Linien- und Kugel-Complexe, Math. Ann. vol.~V. These papers contain a detailed, if concise, \textit{geometric} theory of the contact transformations of space; among other things, they develop the main properties of a remarkable contact transformation that turns straight lines into spheres. This transformation and Poncelet's transformation by reciprocal polars are the most important contact transformations of space.} They are, however, \textit{not used} in the following chapters.

If under a contact transformation a given surface $F$ goes over into a surface $F_1$, then to each point of $F$ there corresponds a definite point of $F_1$, and so to each curve on $F$ there corresponds a curve on $F_1$. We may therefore ask, for example, for all contact transformations under which the asymptotic curves of a surface\deutsch{Haupttangentencurven} always correspond to the asymptotic curves of the transformed surface.

Under a contact transformation of the required kind, every straight line $g$ lying on a surface $F$ goes over into a certain element-$M_2$ $g_1$ that touches the transformed surface $F_1$ along an asymptotic curve. From this we can conclude that if $g_1$ touches any surface $\Phi_1$ along any curve, that curve is an asymptotic curve of the surface $\Phi_1$. Consequently the $g_1$, as point manifolds, are either planes or straight lines; but since to the $\infty^4$ straight lines $g$ there must correspond $\infty^4$ distinct $g_1$, these can only be straight lines.

The contact transformations we seek therefore transfer straight lines to straight lines, and transfer straight lines that cut each other, that is, straight lines that have an element in common, to straight lines of the same kind. Now every plane has $\infty^1$ elements in common with each of $\infty^2$ distinct straight lines, and so does every point; but apart from planes and points there are no element-$M_2$'s with this property. Consequently the contact transformations we seek either turn points into points and planes into planes or turn points into planes and planes into points; in short, we get only the projective and the dualistic transformations\deutsch{dualistische Transformationen}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{3}{11}\textit{If a contact transformation of the space $x, y, z$ always transfers the asymptotic curves of every surface whose image is again a surface to the asymptotic curves of the transformed surface, then it is either a projective or a dualistic transformation of this space.}\EDNote{fn17}{76}{**)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1871, p.~107.}

We can go on to ask for all contact transformations under which lines of curvature go over into lines of curvature.

\end{kleindruck}

\Folio{77}{Chapter 4}{lie-II-contents}{\PrintNumber{77}{77}}

\begin{kleindruck}

To answer this question, note that on spheres every curve is a line of curvature, and that, apart from the integral surfaces of the differential equation
\[
1 + \left(\frac{\partial z}{\partial x}\right)^2 + \left(\frac{\partial z}{\partial y}\right)^2 = 0,
\]
spheres are the only surfaces with this property. Now since there is no curve that is a line of curvature on every surface through it, and since on the other hand the $\infty^4$ spheres of space do not satisfy any partial differential equation of first order, we can conclude that the contact transformations in question transfer every sphere to a sphere.

If we take the centre coordinates $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ and the radius $r$ as the determination pieces\deutsch{Bestimmungsstücke} of a sphere, and if $\alpha_1,\allowbreak{} \beta_1,\allowbreak{} \gamma_1,\allowbreak{} r_1$ are the determination pieces of the sphere into which the sphere $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} r$ goes over under one of the contact transformations we seek, then equations of the following form hold:
\begin{align*}
\alpha_1 &= A(\alpha, \beta, \gamma, r), \\
\beta_1 &= B(\alpha, \beta, \gamma, r), \\
\gamma_1 &= \Gamma(\alpha, \beta, \gamma, r), \\
r_1 &= R(\alpha, \beta, \gamma, r).
\end{align*}
Moreover, since any spheres that touch, including infinitely close ones, are to go over into spheres of the same kind, a condition-equation\deutsch{Bedingungsgleichung} of the following form must be satisfied:
\[
d\alpha_1^2 + d\beta_1^2 + d\gamma_1^2 - dr_1^2 = \rho(\alpha, \beta, \gamma, r) \cdot (d\alpha^2 + d\beta^2 + d\gamma^2 - dr^2). \Sic{2-R1.17} \]

From this the contact transformations in question can be determined without difficulty, but we will not carry the matter further.

Finally, we can look for all contact transformations that turn asymptotic curves into lines of curvature.

As for these transformations, we will only remark here that they transfer the straight lines of space to spheres. This is very easy to see.

\end{kleindruck}

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{4}{A Generalization of the Problem of Integrating a Partial Differential Equation of First Order.}{Chapter 4. A Generalization of the Problem of Integrating a Partial Differential Equation of First Order.}

When we went from the plane $x, y$ to the space $x, y, z$, we got the more general equation $dz - pdx - qdy = 0$ in place of the Pfaffian equation $dy - y'dx = 0$. We now go a step further and consider, for arbitrary $n$, the Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-4-Eq-1}{}
\begin{equation}
dz - p_1 dx_1 - \cdots - p_n dx_n = 0. \tag{1}
\end{equation}

\par\Needspace{5\baselineskip}
\Folio{78}{Chapter 4}{lie-II-contents}{\PrintNumber{78}{78}}

\LiePar{lie-tg-II-en}{21}

The first task we set ourselves is to find all systems of equations in the $2n + 1$ variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-4-Eq-1}{(1)}.

If the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ is satisfied by the system of equations
\hypertarget{lie-tg-II-en-Kap-4-Eq-A}{}
\begin{equation}
W_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0, \quad W_2 = 0, \dots, \tag{A}
\end{equation}
then it holds as a consequence of the combined equations
\hypertarget{lie-tg-II-en-Kap-4-Eq-B}{}
\begin{equation}
W_1 = 0, \; W_2 = 0, \dots, \; dW_1 = 0, \; dW_2 = 0, \dots. \tag{B}
\end{equation}
This is possible only if at least one relation between $z, x_1, \dots, x_n$ alone follows from \hyperlink{lie-tg-II-en-Kap-4-Eq-A}{(A)}, for the coefficients of the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-4-Eq-1}{(1)} cannot all vanish under \hyperlink{lie-tg-II-en-Kap-4-Eq-A}{(A)}, after all (cf. \hyperlink{lie-tg-II-en-S-42}{p.~42} f.). Let us therefore assume that exactly $q + 1$ independent relations
\hypertarget{lie-tg-II-en-Kap-4-Eq-2}{}
\begin{equation}
\Omega_1(z, x_1, \dots, x_n) = 0, \quad \dots, \quad \Omega_{q+1}(z, x_1, \dots, x_n) = 0 \tag{2}
\end{equation}
between $z, x_1, \dots, x_n$ alone follow from \hyperlink{lie-tg-II-en-Kap-4-Eq-A}{(A)}.

Under these assumptions, \hyperlink{lie-tg-II-en-Kap-4-Eq-A}{(A)} embraces, by \hyperlink{lie-tg-II-en-S-42}{p.~42}, not only equations \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} but in any case all the equations that result from eliminating $\lambda_1, \dots, \lambda_{q+1}$ from
\hypertarget{lie-tg-II-en-Kap-4-Eq-3}{}
\begin{equation}
\left\{
\begin{aligned}
\lambda_1 \frac{\partial \Omega_1}{\partial z} + \cdots + \lambda_{q+1} \frac{\partial \Omega_{q+1}}{\partial z} &= 1 \\
\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_{q+1} \frac{\partial \Omega_{q+1}}{\partial x_i} &= - p_i
\end{aligned}
\right.
\range{i = 1 \cdots n}.
\tag{3}
\end{equation}
Furthermore, it must be possible to solve the system of equations $\Omega_1(z,\allowbreak{} x) = 0,\allowbreak{} \allowbreak{}\dots, \Omega_{q+1}(z,\allowbreak{} x) = 0$ with respect to $z$ and $q$ of the $x$. For if it did not contain $z$ at all, or contained it only formally, and were thus equivalent to a system free of $z$
\[
O_1(x_1, \dots, x_n) = 0, \quad \dots, \quad O_{q+1}(x_1, \dots, x_n) = 0,
\]
then the only relations that equations \hyperlink{lie-tg-II-en-Kap-4-Eq-B}{(B)} would give between the quantities $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ and the differentials $dz, dx_1, \dots, dx_n$ would be equations \hyperlink{lie-tg-II-en-Kap-4-Eq-A}{(A)} and the differential equations $dO_1 = 0, \dots, dO_{q+1} = 0$. But these relations are free of $dz$ and are satisfied by the substitution $W_i = 0,\allowbreak{} dx_\kappa = 0$ for arbitrary $dz$, which is not the case for the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$.

Conversely, let
\hypertarget{lie-tg-II-en-Kap-4-Eq-2p}{}
\begin{equation}
\overline{\Omega}_1(z, x_1, \dots, x_n) = 0, \quad \dots, \quad \overline{\Omega}_{q+1}(z, x_1, \dots, x_n) = 0 \tag{2$'$}
\end{equation}
\Folio{79}{Chapter 4}{lie-II-contents}{\PrintNumber{79}{79}} be any $(q + 1)$-term system of equations that can be solved with respect to $z$ and $q$ of the $x$, say with respect to $z, x_1, \dots, x_q$, so that the determinant
\[
\sum \pm \frac{\partial \overline{\Omega}_1}{\partial z} \frac{\partial \overline{\Omega}_2}{\partial x_1} \cdots \frac{\partial \overline{\Omega}_{q+1}}{\partial x_q}
\]
does not vanish by virtue of \hyperlink{lie-tg-II-en-Kap-4-Eq-2p}{$(2')$}. Suppose we actually solve \hyperlink{lie-tg-II-en-Kap-4-Eq-2p}{$(2')$} with respect to $z, x_1, \dots, x_q$ and substitute the values we find into the $n + 1$ equations
\hypertarget{lie-tg-II-en-Kap-4-Eq-3p}{}
\begin{equation}
\left\{
\begin{aligned}
\lambda_1 \frac{\partial \overline{\Omega}_1}{\partial z} + \cdots + \lambda_{q+1} \frac{\partial \overline{\Omega}_{q+1}}{\partial z} &= 1 \\
\lambda_1 \frac{\partial \overline{\Omega}_1}{\partial x_i} + \cdots + \lambda_{q+1} \frac{\partial \overline{\Omega}_{q+1}}{\partial x_i} &= - p_i
\end{aligned}
\right.
\range{i = 1 \cdots n};
\tag{3$'$} \Sic{2-K018} \end{equation}
the first $q + 1$ of the resulting equations can then be solved with respect to $\lambda_1, \dots, \lambda_{q+1}$, which they determine as functions of $x_{q+1}, \dots, x_n,\allowbreak{} p_1, \dots, p_q$. Finally, we substitute the values found for $\lambda_1, \dots, \lambda_{q+1}$ into the last $n - q$ of equations \hyperlink{lie-tg-II-en-Kap-4-Eq-3p}{$(3')$} and thus also get expressions for $p_{q+1}, \dots, p_n$, so that equations \hyperlink{lie-tg-II-en-Kap-4-Eq-2p}{$(2')$} and \hyperlink{lie-tg-II-en-Kap-4-Eq-3p}{$(3')$} are now solved with respect to $z,\allowbreak{} x_1, \dots, x_q,\allowbreak{} \lambda_1, \dots, \lambda_{q+1},\allowbreak{} p_{q+1}, \dots, p_n$. It follows that equations \hyperlink{lie-tg-II-en-Kap-4-Eq-2p}{$(2')$} and \hyperlink{lie-tg-II-en-Kap-4-Eq-3p}{$(3')$} are compatible with each other; hence (cf. \hyperlink{lie-tg-II-en-S-43}{p.~43}), when we eliminate the $\lambda$, they give a system of equations that satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$; at the same time, it is clear that the system produced by eliminating the $\lambda$ must be exactly $(n + 1)$-term: after all, it can be solved with respect to $z,\allowbreak{} x_1, \dots, x_q,\allowbreak{} p_{q+1}, \dots, p_n$.

With these preparations we can give at once all the systems of equations that satisfy the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0 .
\]

For a system of equations to satisfy our Pfaffian equation, it must in any case yield some number, say exactly $q + 1$, of independent relations
\begin{equation}
\Omega_1(z, x_1, \dots, x_n) = 0, \quad \dots, \quad \Omega_{q+1}(z, x_1, \dots, x_n) = 0 \tag{2}
\end{equation}
between $z, x_1, \dots, x_n$ alone. Here the number $q$ can take any of the $n + 1$ values $0, 1, 2, \dots, n$, and the functions $\Omega_1, \dots, \Omega_{q+1}$ are subject to no restriction other than that \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} must be solvable with respect to $z$ and with respect to $q$ of the $x$. In addition to equations \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)}, \Folio{80}{Chapter 4}{lie-II-contents}{\PrintNumber{80}{80}} the system in question necessarily also embraces the $n - q$ independent equations
\hypertarget{lie-tg-II-en-Kap-4-Eq-4}{}
\begin{equation}
U_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0, \quad \dots, \quad U_{n-q}(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0 \tag{4}
\end{equation}
that come from \hyperlink{lie-tg-II-en-Kap-4-Eq-3}{(3)} by eliminating $\lambda_1, \dots, \lambda_{q+1}$.

Putting \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} and \hyperlink{lie-tg-II-en-Kap-4-Eq-4}{(4)} together gives an $(n + 1)$-term system of equations that satisfies the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0,
\]
and plainly the only $(n + 1)$-term system of equations of this kind that yields just equations \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} between $z, x_1, \dots, x_n$ alone.

It is also clear that any system of equations that embraces \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} and \hyperlink{lie-tg-II-en-Kap-4-Eq-4}{(4)} satisfies our Pfaffian equation as well. Since, on the other hand, every system of equations that has this last property and yields only the relations \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} between $z, x_1, \dots, x_n$ alone must embrace \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} and \hyperlink{lie-tg-II-en-Kap-4-Eq-4}{(4)}, we see that we get all such systems of equations by adding to \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} and \hyperlink{lie-tg-II-en-Kap-4-Eq-4}{(4)} either $0$ or $1$, or $2, \dots$ or $n - 1$ relations between $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. These relations are entirely arbitrary, except that they must be compatible with one another and with \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} and \hyperlink{lie-tg-II-en-Kap-4-Eq-4}{(4)} and, taken together with \hyperlink{lie-tg-II-en-Kap-4-Eq-4}{(4)}, must not yield any relation between $z, x_1, \dots, x_n$ alone that is independent of \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)}.

This gives us the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{1}\textit{To find all systems of equations in the $2n + 1$ variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the Pfaffian equation}
\begin{equation}
dz - p_1 dx_1 - \cdots - p_n dx_n = 0, \tag{1}
\end{equation}
\textit{proceed as follows. Let $q$ be any of the numbers $0, 1, \dots, n$, and let $\Omega_1, \dots, \Omega_{q+1}$ be any $q + 1$ functions of $z, x_1, \dots, x_n$ alone such that the equations}
\begin{equation}
\Omega_1(z, x_1, \dots, x_n) = 0, \quad \dots, \quad \Omega_{q+1}(z, x_1, \dots, x_n) = 0 \tag{2}
\end{equation}
\textit{can be solved with respect to $z$ and with respect to $q$ of the $x$. First find the most general $(n + 1)$-term system of equations of the required kind by adding to} \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} \textit{the equations that result from eliminating $\lambda_1, \dots, \lambda_{q+1}$ from}
\begin{equation}
\left\{
\begin{aligned}
\lambda_1 \frac{\partial \Omega_1}{\partial z} + \cdots + \lambda_{q+1} \frac{\partial \Omega_{q+1}}{\partial z} - 1 &= 0 \\
\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_{q+1} \frac{\partial \Omega_{q+1}}{\partial x_i} + p_i &= 0
\end{aligned}
\right.
\range{i = 1 \cdots n}.
\tag{3}
\end{equation}
\textit{All the other systems of equations we seek come from adding to the $(n + 1)$-term \Folio{81}{Chapter 4}{lie-II-contents}{\PrintNumber{81}{81}} system of equations just found, in the most general way, relations between $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that are compatible both with one another and with the $(n + 1)$-term system of equations, and that, taken together with this system, yield no relation between $z, x_1, \dots, x_n$ alone independent of \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)}.}

We can put these systems of equations in a more explicit form if we start from equations \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} in solved form.

Since $\Omega_1, \dots, \Omega_{q+1}$ are not all free of $z$, the system of equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_{q+1} = 0$ can always be put in the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-2pp}{}
\begin{equation}
\left\{
\begin{gathered}
z - f(x_{\alpha_{q+1}}, \dots, x_{\alpha_n}) = 0, \quad x_{\alpha_1} - f_1(x_{\alpha_{q+1}}, \dots, x_{\alpha_n}) = 0, \\
\dots, x_{\alpha_q} - f_q(x_{\alpha_{q+1}}, \dots, x_{\alpha_n}) = 0,
\end{gathered}
\right.
\tag{2$''$}
\end{equation}
where $\alpha_1, \dots, \alpha_n$ denotes a certain ordering of the numbers $1, \dots, n$. If we use \hyperlink{lie-tg-II-en-Kap-4-Eq-2pp}{(2'')}, equations \hyperlink{lie-tg-II-en-Kap-4-Eq-2}{(2)} and \hyperlink{lie-tg-II-en-Kap-4-Eq-4}{(4)} take the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-4p}{}
\begin{equation}
\left\{
\begin{gathered}
z - f = 0, \quad x_{\alpha_1} - f_1 = 0, \dots, x_{\alpha_q} - f_q = 0 \\
p_i - \frac{\partial f}{\partial x_i} + p_{\alpha_1} \frac{\partial f_1}{\partial x_i} + \cdots + p_{\alpha_q} \frac{\partial f_q}{\partial x_i} = 0
\end{gathered}
\right.
\range{i = \alpha_{q+1} \cdots \alpha_n}.
\tag{4$'$}
\end{equation}

We can therefore state the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{2}\textit{If a system of equations in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfies the Pfaffian equation}
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0,
\]
\textit{it yields at least one relation between $z, x_1, \dots, x_n$ alone. If it yields exactly $q + 1$ independent relations of this kind, we can always solve them with respect to $z$ and $q$ of the $x$:}
\begin{equation}
z - f(x_{\alpha_{q+1}}, \dots, x_{\alpha_n}) = 0, \quad x_{\alpha_i} - f_i(x_{\alpha_{q+1}}, \dots, x_{\alpha_n}) = 0 \range{i = 1 \cdots q}. \tag{2$''$}
\end{equation}
\textit{Either the system can then be put in the form}
\begin{equation}
\left\{
\begin{gathered}
z - f = 0, \quad x_{\alpha_1} - f_1 = 0, \dots, x_{\alpha_q} - f_q = 0 \\
p_i - \frac{\partial f}{\partial x_i} + p_{\alpha_1} \frac{\partial f_1}{\partial x_i} + \cdots + p_{\alpha_q} \frac{\partial f_q}{\partial x_i} = 0
\end{gathered}
\right.
\range{i = \alpha_{q+1} \cdots \alpha_n},
\tag{4$'$}
\end{equation}
\textit{where $f, f_1, \dots, f_q$ denote arbitrary functions of their arguments, or it contains, in addition to relations \hyperlink{lie-tg-II-en-Kap-4-Eq-4p}{(4')}, certain further relations between $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. These are entirely arbitrary except that they must be compatible with one another and with \hyperlink{lie-tg-II-en-Kap-4-Eq-4p}{(4')} and that, together with \hyperlink{lie-tg-II-en-Kap-4-Eq-4p}{(4')}, they must not yield relations between $z, x_1, \dots, x_n$ alone that are independent of \hyperlink{lie-tg-II-en-Kap-4-Eq-2pp}{(2'')}.}

\leavevmode \Folio{82}{Chapter 4}{lie-II-contents}{\PrintNumber{82}{82}} Equations~\hyperlink{lie-tg-II-en-Kap-4-Eq-4p}{(4')} can be written in an elegant form. Indeed, from \hyperlink{lie-tg-II-en-Kap-4-Eq-4p}{(4')} we have the equation
\[
z - x_{\alpha_1} p_{\alpha_1} - x_{\alpha_2} p_{\alpha_2} - \cdots - x_{\alpha_q} p_{\alpha_q} = f - p_{\alpha_1} f_1 - \cdots - p_{\alpha_q} f_q,
\]
and if we denote its right-hand side simply by $W(x_{\alpha_{q+1}}, \dots, x_{\alpha_n},\allowbreak{} p_{\alpha_1}, \dots, p_{\alpha_q})$, then \hyperlink{lie-tg-II-en-Kap-4-Eq-4p}{(4')} takes the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-5}{}
\begin{equation}
\left\{
\begin{gathered}
z - x_{\alpha_1} p_{\alpha_1} - \cdots - x_{\alpha_q} p_{\alpha_q} = W(x_{\alpha_{q+1}}, \dots, x_{\alpha_n}, p_{\alpha_1}, \dots, p_{\alpha_q}) \\
x_{\alpha_1} = - \frac{\partial W}{\partial p_{\alpha_1}}, \dots, x_{\alpha_q} = - \frac{\partial W}{\partial p_{\alpha_q}} \\
p_{\alpha_{q+1}} = \frac{\partial W}{\partial x_{\alpha_{q+1}}}, \dots, p_{\alpha_n} = \frac{\partial W}{\partial x_{\alpha_n}}.
\end{gathered}
\right.
\tag{5}
\end{equation}

The system \hyperlink{lie-tg-II-en-Kap-4-Eq-5}{(5)} therefore satisfies the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-4-Eq-1}{(1)} if $W$ is a function of $x_{\alpha_{q+1}}, \dots, x_{\alpha_n},\allowbreak{} p_{\alpha_1}, \dots, p_{\alpha_q}$ in which $p_{\alpha_1}, \dots, p_{\alpha_q}$ occur only linearly. What is remarkable is that the system \hyperlink{lie-tg-II-en-Kap-4-Eq-5}{(5)} retains this property even if $W$ denotes an entirely arbitrary function of its arguments. Indeed, differentiating \hyperlink{lie-tg-II-en-Kap-4-Eq-5}{(5)} gives
\begin{align*}
dz - p_{\alpha_1} dx_{\alpha_1} - \cdots - p_{\alpha_q} dx_{\alpha_q} &= dW + x_{\alpha_1} dp_{\alpha_1} + \cdots + x_{\alpha_q} dp_{\alpha_q} \\
&= dW - \frac{\partial W}{\partial p_{\alpha_1}} dp_{\alpha_1} - \cdots - \frac{\partial W}{\partial p_{\alpha_q}} dp_{\alpha_q}.
\end{align*}
On the other hand, we have
\[
p_{\alpha_{q+1}} dx_{\alpha_{q+1}} + \cdots + p_{\alpha_n} dx_{\alpha_n} = \frac{\partial W}{\partial x_{\alpha_{q+1}}} dx_{\alpha_{q+1}} + \cdots + \frac{\partial W}{\partial x_{\alpha_n}} dx_{\alpha_n},
\]
so, subtracting this equation from the preceding one, we get
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = dW - dW = 0,
\]
which proves our claim.

We can therefore extend \hyperlink{lie-tg-II-en-Kap-4-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-81}{p.~81}, as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{9}\textit{If in the equations}
\begin{equation}
\left\{
\begin{gathered}
z - x_{\alpha_1} p_{\alpha_1} - \cdots - x_{\alpha_q} p_{\alpha_q} = W(x_{\alpha_{q+1}}, \dots, x_{\alpha_n}, p_{\alpha_1}, \dots, p_{\alpha_q}) \\
x_{\alpha_1} = - \frac{\partial W}{\partial p_{\alpha_1}}, \dots, x_{\alpha_q} = - \frac{\partial W}{\partial p_{\alpha_q}} \\
p_{\alpha_{q+1}} = \frac{\partial W}{\partial x_{\alpha_{q+1}}}, \dots, p_{\alpha_n} = \frac{\partial W}{\partial x_{\alpha_n}}
\end{gathered}
\right.
\tag{5}
\end{equation}
\textit{we take $q$ to be any of the numbers $0, 1, 2, \dots, n$, $\alpha_1,\allowbreak{} \alpha_2, \dots, \alpha_n$ to be any ordering of the $n$ numbers $1, 2, \dots, n$, and finally $W$ to be an arbitrary function of its arguments, then the $(n + 1)$-term system of equations \hyperlink{lie-tg-II-en-Kap-4-Eq-5}{(5)} in the variables} \Folio{83}{Chapter 4}{lie-II-contents}{\PrintNumber{83}{83}} \textit{$z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ always satisfies the Pfaffian equation}
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0.
\]

\textit{Every $(n + 1)$-term system of equations satisfying this Pfaffian equation can be put in the form \hyperlink{lie-tg-II-en-Kap-4-Eq-5}{(5)}; in particular, we can arrange for $W$ to be a linear function of the $p$ that occur in it.}

\textit{The most general system of equations that satisfies the Pfaffian equation is found by adding to \hyperlink{lie-tg-II-en-Kap-4-Eq-5}{(5)} $0$, or $1$, or $2, \dots$ or $n - 1$ arbitrary independent relations between $x_{\alpha_{q+1}}, \dots, x_{\alpha_n},\allowbreak{} p_{\alpha_1}, \dots, p_{\alpha_q}$ alone\Sic{2-R2.2}.}\EDNote{fn18}{83}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania, 1874, pp.~201 and 207; cf. also Math. Ann. vol.~IX.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{22}

Among the systems of equations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, there are in particular some that embrace the equation $z = 0$. If
\[
z = 0, \quad U_1 = 0, \quad U_2 = 0, \dots
\]
is a system of this kind and the functions $U_1, U_2, \dots$ are all free of $z$, as we can always arrange, then the system of equations $U_1 = 0,\allowbreak{} U_2 = 0,\allowbreak{} \dots$ plainly satisfies the Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-4-Eq-6}{}
\begin{equation}
p_1 dx_1 + \cdots + p_n dx_n = 0. \tag{6}
\end{equation}
Conversely, if a system of equations free of $z$,
\[
V_1(x_1, \dots, x_n, p_1, \dots, p_n) = 0, \quad V_2 = 0, \dots,
\]
satisfies the Pfaffian equation $p_1 dx_1 + \cdots + p_n dx_n = 0$, then the system
\[
z = 0, \quad V_1 = 0, \quad V_2 = 0, \dots
\]
satisfies the equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$.

These remarks make it easy to give all the systems of equations in $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the Pfaffian equation $p_1 dx_1 + \cdots + p_n dx_n = 0$.

If a system of equations of this kind yields no relation between the $x$ alone, then it embraces the $n$ equations
\[
p_1 = 0, \dots, p_n = 0
\]
and no others. \textit{If, on the other hand, it yields between $x_1, \dots, x_n$ alone exactly $q$ independent relations}
\hypertarget{lie-tg-II-en-Kap-4-Eq-7}{}
\begin{equation}
\Omega_1(x_1, \dots, x_n) = 0, \dots, \Omega_q(x_1, \dots, x_n) = 0, \tag{7}
\end{equation}
\Folio{84}{Chapter 4}{lie-II-contents}{\PrintNumber{84}{84}} \textit{then in addition to \hyperlink{lie-tg-II-en-Kap-4-Eq-7}{(7)} it also embraces the $n - q$ independent equations that result from eliminating the $\lambda$ from}
\hypertarget{lie-tg-II-en-Kap-4-Eq-8}{}
\begin{equation}
\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i} = p_i \range{i = 1 \cdots n}. \tag{8}
\end{equation}
\textit{It need not embrace any further equations, but it can; these are then entirely arbitrary except that they must be compatible with one another and with the equations found so far, and, taken together with these equations, they must not yield relations between $x_1, \dots, x_n$ alone independent of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$. Finally, it is plain that there is no restriction at all on the form of the $q$-term system of equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$.}

It is convenient to start from equations \hyperlink{lie-tg-II-en-Kap-4-Eq-7}{(7)} in solved form. We will state in a proposition the representation this gives for the systems of equations in question:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{3}\textit{If a system of equations in the $2n$ variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfies the Pfaffian equation $p_1 dx_1 + \cdots + p_n dx_n = 0$ and yields between the $x$ alone exactly $q$ independent relations}
\[
x_{\alpha_1} - \varphi_1(x_{\alpha_{q+1}}, \dots, x_{\alpha_n}) = 0, \dots, x_{\alpha_q} - \varphi_q(x_{\alpha_{q+1}}, \dots, x_{\alpha_n}) = 0,
\]
\textit{then either it can be put in the form}
\hypertarget{lie-tg-II-en-Kap-4-Eq-9}{}
\begin{equation}
\left\{
\begin{gathered}
x_{\alpha_1} - \varphi_1 = 0, \dots, x_{\alpha_q} - \varphi_q = 0, \\
p_{\alpha_\nu} + p_{\alpha_1} \frac{\partial \varphi_1}{\partial x_{\alpha_\nu}} + \cdots + p_{\alpha_q} \frac{\partial \varphi_q}{\partial x_{\alpha_\nu}} = 0
\end{gathered}
\right.
\range{\nu = q + 1 \cdots n},
\tag{9}
\end{equation}
\textit{where $\varphi_1, \dots, \varphi_q$ denote arbitrary functions of their arguments, or it embraces, in addition to equations \hyperlink{lie-tg-II-en-Kap-4-Eq-9}{(9)}, certain further relations between $p_{\alpha_1}, \dots, p_{\alpha_q},x_{\alpha_{q+1}}, \dots, x_{\alpha_n}$ alone\Sic{2-K019}; these relations are entirely arbitrary except that they must not yield any equation between $x_{\alpha_{q+1}}, \dots, x_{\alpha_n}$ alone.}\EDNote{fn19}{84}{*)}{If all we wanted was to prove \hyperlink{lie-tg-II-en-Kap-4-Satz-3}{Proposition~3} in the text, it would be simpler to derive it independently of the preceding propositions of this chapter. Cf. the papers cited on \hyperlink{lie-tg-II-en-S-83}{p.~83}.}

So if, among the systems of equations that satisfy the Pfaffian equation $p_1 dx_1 + \cdots + p_n dx_n = 0$, we restrict ourselves to the $n$-term ones, we get, apart from the system $p_1 = 0,\allowbreak{} \allowbreak{}\dots, p_n = 0$, only systems in which the variables $p_1, \dots, p_n$ enter through their ratios alone.

\leavevmode \Folio{85}{Chapter 4}{lie-II-contents}{\PrintNumber{85}{85}} We started above from the $(n + 1)$-term systems of equations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ and derived from them the $n$-term systems of equations in $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the Pfaffian equation $p_1 dx_1 + \cdots + p_n dx_n = 0$.

\textit{Conversely, from the $(n + 1)$-term systems of equations in $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ that satisfy the Pfaffian equation $q_1 dy_1 + \cdots + q_{n+1} dy_{n+1} = 0$, we can construct the $(n + 1)$-term systems of equations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$.}

Indeed, if we set
\begin{gather*}
y_1 = x_1, \dots, y_n = x_n, \quad y_{n+1} = z \\
\frac{q_1}{q_{n+1}} = - p_1, \dots, \frac{q_n}{q_{n+1}} = - p_n,
\end{gather*}
the Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-4-Eq-6p}{}
\begin{equation}
q_1 dy_1 + \cdots + q_{n+1} dy_{n+1} = 0 \tag{6$'$}
\end{equation}
becomes
\begin{equation}
dz - p_1 dx_1 - \cdots - p_n dx_n = 0. \tag{1}
\end{equation}
At the same time, from every $(n + 1)$-term system of equations in $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ that satisfies \hyperlink{lie-tg-II-en-Kap-4-Eq-6p}{(6')} and does not embrace the equation $q_{n+1} = 0$, we get an $(n + 1)$-term system of equations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfies \hyperlink{lie-tg-II-en-Kap-4-Eq-1}{(1)}; moreover, it is clear, even without calculation, that we get \textit{every} $(n + 1)$-term system of equations satisfying \hyperlink{lie-tg-II-en-Kap-4-Eq-1}{(1)} in this way. To verify this analytically, we need only apply formulas \hyperlink{lie-tg-II-en-Kap-4-Eq-7}{(7)} and \hyperlink{lie-tg-II-en-Kap-4-Eq-8}{(8)} on \hyperlink{lie-tg-II-en-S-83}{pp.~83} and \hyperlink{lie-tg-II-en-S-84}{84} to the Pfaffian equation
\[
q_1 dy_1 + \cdots + q_{n+1} dy_{n+1} = 0 ,
\]
replace the $q, y$ in the resulting formulas by $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, and compare the result with the formulas of \hyperlink{lie-tg-II-en-Kap-4-Satz-1}{Proposition~1}, \hyperlink{lie-tg-II-en-S-80}{p.~80}.

It seems desirable to \textit{give the analytic developments just completed a more intuitive form by looking at the underlying ideas}; for simplicity we limit ourselves here to the case $n = 2$; we will return later to the case of arbitrary $n$.

If, as in \hyperlink{lie-tg-II-en-Kap-3}{Chap.~3}, we interpret the quantities $z, x_1, x_2$ as rectangular point coordinates in ordinary space, then $z,\allowbreak{} x_1,\allowbreak{} x_2,\allowbreak{} p_1,\allowbreak{} p_2$ are the coordinates of a surface element \Folio{86}{Chapter 4}{lie-II-contents}{\PrintNumber{86}{86}} (we previously called these coordinates $z, x, y, p, q$). The three-term systems of equations in $z,\allowbreak{} x_1,\allowbreak{} x_2,\allowbreak{} p_1,\allowbreak{} p_2$ that satisfy the Pfaffian equation $dz - p_1 dx_1 - p_2 dx_2 = 0$ then represent the element-$M_2$'s of the space $z, x_1, x_2$.

If, in particular, we restrict ourselves among the three-term systems of equations just discussed to those that embrace the equation $z = 0$, this means considering only element-$M_2$'s of space whose surface elements satisfy the equation $z = 0$. Every such element-$M_2$\Sic{2-K020} consists either of all the elements of a curve
\[
z = 0, \quad \varphi(x_1, x_2) = 0
\]
lying in the plane $z = 0$ or of all the elements of a point
\[
z = 0, \quad x_1 = a_1, \quad x_2 = a_2
\]
in this plane. In both cases the $\infty^2$ surface elements of the element-$M_2$ in question group themselves into $\infty^1$ families of $\infty^1$ each; for \textit{the curve $z = 0$, $\varphi(x_1,\allowbreak{} x_2) = 0$ has $\infty^1$ line elements, and through each of these $\infty^1$ line elements there pass $\infty^1$ surface elements of the space $z, x_1, x_2$; the same sort of thing holds for a point $z = 0$, $x_1 = a_1$, $x_2 = a_2$.}

We can put all this as follows: any curve $z = 0$, $\varphi(x_1,\allowbreak{} x_2) = 0$ and any point $z = 0$, $x_1 = a_1$, $x_2 = a_2$ can be regarded either as an element-$M_2$ of the space $z, x_1, x_2$ or as an element-$M_1$ of the plane $z = 0$. In the first case, $z,\allowbreak{} x_1,\allowbreak{} x_2,\allowbreak{} p_1,\allowbreak{} p_2$ are ordinary coordinates of surface elements of the space $z, x_1, x_2$; in the second, $x_1,\allowbreak{} x_2,\allowbreak{} \frac{p_1}{p_2}$ are coordinates of the line elements of the plane $z = 0$.

\textit{In any event, it is clear that by finding all the element-$M_2$'s of the space $z, x_1, x_2$ that satisfy the equation $z = 0$, we also find all the element-$M_1$'s of the plane $z = 0$.}

What matters especially is that this gives us an analytic representation of the element-$M_1$'s of the plane $z = 0$ in which \textit{no element-$M_1$ of this plane lying at a finite distance is excluded}; for the representation of the element-$M_1$'s of the plane $x, y$ worked out in \hyperlink{lie-tg-II-en-Kap-1}{Chap.~1} excluded all straight lines parallel to the $y$-axis, even though they can be regarded as element-$M_1$'s just as well as any other curve in the plane can.

For the corresponding developments for arbitrary $n$, see \hyperlink{lie-tg-II-en-S-108}{p.~108} f.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{23}

The problem of integrating a partial differential equation of first order
\hypertarget{lie-tg-II-en-Kap-4-Eq-10}{}
\begin{equation}\tag{10}
\Phi\left(z, x_1, \dots, x_n, \frac{\partial z}{\partial x_1}, \dots, \frac{\partial z}{\partial x_n}\right) = 0
\end{equation}
\Folio{87}{Chapter 4}{lie-II-contents}{\PrintNumber{87}{87}} is usually stated, following Lagrange, as follows: find all functions $F(x_1, \dots, x_n)$ such that \hyperlink{lie-tg-II-en-Kap-4-Eq-10}{(10)} is satisfied identically under the substitution $z = F(x_1, \dots, x_n)$.

If we set, as is customary,
\[
\frac{\partial z}{\partial x_i} = p_i \range{i = 1 \cdots n},
\]
then \hyperlink{lie-tg-II-en-Kap-4-Eq-10}{(10)} takes the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-10p}{}
\begin{equation}\tag{10$'$}
\Phi(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0,
\end{equation}
and the problem of integrating \hyperlink{lie-tg-II-en-Kap-4-Eq-10}{(10)} comes down to finding all systems of equations in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ of the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-11}{}
\begin{equation}\tag{11}
z - F(x_1, \dots, x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \dots, p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
that embrace equation \hyperlink{lie-tg-II-en-Kap-4-Eq-10p}{(10$'$)}.

This formulation of the problem of integration is simply a restatement of the usual one, but it is useful because it leads naturally to viewing the problem of integrating a partial differential equation of first order as only a special case of a more general problem.

Indeed, the systems of equations of the form \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)} satisfy the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, but by \hyperlink{lie-tg-II-en-Par-21}{\S~21} they form only a particular class among all the systems of equations with this property. It is therefore natural to replace the problem of integrating \hyperlink{lie-tg-II-en-Kap-4-Eq-10}{(10)} with the following more general problem:

\textit{Find all $(n + 1)$-term systems of equations}
\[
\Phi_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0, \dots, \Phi_{n+1}(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0
\]
\textit{that satisfy the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ and at the same time embrace the equation}\EDNote{fn20}{87}{*)}{\textsc{Lie}, Göttinger Nachrichten, October 1872; cf. also Verhandlungen der Ges. d. W. zu Christiania for 1874, and Math. Ann. vol.~IX.}
\begin{equation}\tag{10$'$}
\Phi(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0 .
\end{equation}

Once this problem has been solved, all that remains is to select from the systems we have found all those that yield only \textit{one} relation between $z, x_1, \dots, x_n$ alone and can therefore be put in the form \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)}. That also completes the integration of the differential equation \hyperlink{lie-tg-II-en-Kap-4-Eq-10}{(10)} in Lagrange's sense.

\leavevmode \Folio{88}{Chapter 4}{lie-II-contents}{\PrintNumber{88}{88}} Although in this chapter we do not yet solve the general problem we have just posed, we do prepare the way for solving it by working out a number of important characteristic properties of the $(n + 1)$-term systems of equations that satisfy the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0 .
\]

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{24}

We will start, for now, with systems of equations that can be put in the form
\begin{equation}\tag{11}
z - F(x_1, \dots, x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \dots, p_n - \frac{\partial F}{\partial x_n} = 0 .
\end{equation}

If the system \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)} embraces the equation
\[
V(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0,
\]
then we have the identity
\[
V\left(F, x_1, \dots, x_n, \frac{\partial F}{\partial x_1}, \dots, \frac{\partial F}{\partial x_n}\right) \equiv 0.
\]
Differentiating this identity with respect to $x_1, \dots, x_n$ of course gives identities again; we see, then, that in addition to the equation $V = 0$, the system \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)} embraces the $n$ equations
\[
\frac{\partial V}{\partial x_i} + \frac{\partial V}{\partial z} \frac{\partial F}{\partial x_i} + \sum_{\nu=1}^n \frac{\partial V}{\partial p_\nu} \frac{\partial^2 F}{\partial x_\nu \partial x_i} = 0 \range{i = 1 \cdots n}.
\]

As has been customary since Poisson, let us denote the expression
\[
\sum_{\nu=1}^n \left\{ \frac{\partial \varphi}{\partial p_\nu} \left( \frac{\partial \psi}{\partial x_\nu} + p_\nu \frac{\partial \psi}{\partial z} \right) - \frac{\partial \psi}{\partial p_\nu} \left( \frac{\partial \varphi}{\partial x_\nu} + p_\nu \frac{\partial \varphi}{\partial z} \right) \right\}
\]
by the symbol $[\varphi\psi]$. The left-hand sides of the last equations then take the form
\[
\left[ p_i - \frac{\partial F}{\partial x_i}, V \right] \range{i = 1 \cdots n};
\]
under our assumptions, the $n$ equations
\[
\left[ p_1 - \frac{\partial F}{\partial x_1}, V \right] = 0, \dots, \left[ p_n - \frac{\partial F}{\partial x_n}, V \right] = 0
\]
therefore hold by virtue of \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)}.

On the other hand, we have
\[
[z - F, V] = - \sum_{\nu=1}^n \frac{\partial V}{\partial p_\nu} \left( p_\nu - \frac{\partial F}{\partial x_\nu} \right),
\]
which also vanishes by virtue of \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)}; we therefore have the following proposition:

\par\Needspace{4\baselineskip}
\Folio{89}{Chapter 4}{lie-II-contents}{\PrintNumber{89}{89}} \LieSatz{lie-tg-II-en}{4}{4}\textit{If}\EDNote{fn21}{89}{*)}{The important \hyperlink{lie-tg-II-en-Kap-4-Satz-4}{Proposition~4} is due to Cauchy, though in a different form. But we should remember that Pfaff, the first to integrate partial differential equations of first order in arbitrarily many variables, had already stated an analogous, though more special, proposition.} \textit{a system of equations of the form}
\begin{equation}\tag{11}
z - F(x_1, \dots, x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \dots, p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
\textit{embraces the equation $V(z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n) = 0$, it also embraces each of the following $n + 1$ equations:}
\[
[z - F, V] = 0, \quad \left[ p_1 - \frac{\partial F}{\partial x_1}, V \right] = 0, \dots, \left[ p_n - \frac{\partial F}{\partial x_n}, V \right] = 0.
\]

It is convenient to express this result in another form.

The bracket expression\deutsch{Klammerausdruck} $[Vf]$ represents an infinitesimal transformation,\EDNote{fn22}{89}{**)}{The important idea of viewing Poisson's bracket expression as the symbol of an infinitesimal transformation was developed and put to use in the paper Theorie der Transformationsgruppen II, by Sophus Lie; Archiv for Mathematik, Christiania 1876; cf. also Math. Ann. vol.~VIII, p.~239 and p.~303.} namely the one that gives the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ the infinitesimal increments
\[
\delta z = \sum_{\nu=1}^n p_\nu \frac{\partial V}{\partial p_\nu} \delta t, \quad \delta x_i = \frac{\partial V}{\partial p_i} \delta t, \quad \delta p_i = - \left( \frac{\partial V}{\partial x_i} + p_i \frac{\partial V}{\partial z} \right) \delta t \range{i = 1 \cdots n}.
\]
That the expressions
\[
[z - F, V], \quad \left[ p_1 - \frac{\partial F}{\partial x_1}, V \right], \dots, \left[ p_n - \frac{\partial F}{\partial x_n}, V \right],
\]
or, what amounts to the same thing, the expressions
\[
[V, z - F], \quad \left[ V, p_1 - \frac{\partial F}{\partial x_1} \right], \dots, \left[ V, p_n - \frac{\partial F}{\partial x_n} \right],
\]
all vanish by virtue of \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)} therefore means, by \hyperlink{lie-tg-II-en-S-37}{p.~37} f., that the system \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)} admits the infinitesimal transformation $[V, f]$. Consequently \hyperlink{lie-tg-II-en-Kap-4-Satz-4}{Proposition~4} can also be stated as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{5}\textit{If the system of equations}
\begin{equation}\tag{11}
z - F(x_1, \dots, x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \dots, p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
\textit{embraces the equation $V(z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n) = 0$, then it admits the infinitesimal transformation $[V, f]$.}

In particular, it follows that \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)} admits the $n + 1$ infinitesimal transformations \Folio{90}{Chapter 4}{lie-II-contents}{\PrintNumber{90}{90}}
\[
[z - F, f], \quad \left[ p_1 - \frac{\partial F}{\partial x_1}, f \right], \dots, \left[ p_n - \frac{\partial F}{\partial x_n}, f \right] .
\]
Indeed, the expressions
\begin{gather*}
\left[ z - F, p_i - \frac{\partial F}{\partial x_i} \right] = - \left( p_i - \frac{\partial F}{\partial x_i} \right) \\
\left[ p_i - \frac{\partial F}{\partial x_i}, p_\kappa - \frac{\partial F}{\partial x_\kappa} \right] = - \frac{\partial^2 F}{\partial x_\kappa \partial x_i} + \frac{\partial^2 F}{\partial x_i \partial x_\kappa} \equiv 0
\end{gather*}
all vanish by virtue of \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)}.

The system \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)} can take the following remarkable form:
\hypertarget{lie-tg-II-en-Kap-4-Eq-11p}{}
\begin{equation}\tag{11$'$}
\left\{
\begin{gathered}
z - p_1 x_1 - \cdots - p_n x_n - \left( F - x_1 \frac{\partial F}{\partial x_1} - \cdots - x_n \frac{\partial F}{\partial x_n} \right) = 0 \\
p_1 - \frac{\partial F}{\partial x_1} = 0, \dots, p_n - \frac{\partial F}{\partial x_n} = 0.
\end{gathered}
\right.
\end{equation}
For if we form the bracket expression $[\;]$ from the left-hand sides of any two of equations \hyperlink{lie-tg-II-en-Kap-4-Eq-11p}{(11$'$)}, the result is always identically zero.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{25}

Let
\[
V_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0, \dots, V_{n+1}(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0
\]
be an $(n + 1)$-term system of equations that can be put in the form
\begin{equation}\tag{11}
z - F(x_1, \dots, x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \dots, p_n - \frac{\partial F}{\partial x_n} = 0 .
\end{equation}
By \hyperlink{lie-tg-II-en-Kap-4-Satz-5}{Proposition~5}, the system \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)} then admits each of the $n + 1$ infinitesimal transformations
\[
[V_1 f], \dots, [V_{n+1} f].
\]
It follows (cf. \hyperlink{lie-tg-II-en-S-38}{p.~38}) that the system $V_1 = 0,\allowbreak{} \allowbreak{}\dots, V_{n+1} = 0$ itself also admits all these infinitesimal transformations, or, in other words, that \textit{all the expressions $[V_i V_\nu]$ take the value zero by virtue of $V_1 = 0,\allowbreak{} \allowbreak{}\dots, V_{n+1} = 0$.}

This observation leads us to consider, more generally, an arbitrary system of equations
\hypertarget{lie-tg-II-en-Kap-4-Eq-12}{}
\begin{equation}\tag{12}
\Phi_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0, \dots, \Phi_m(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0
\end{equation}
with the property that all the $[\Phi_i \Phi_\kappa]$ vanish by virtue of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$.

By our assumption, the system \hyperlink{lie-tg-II-en-Kap-4-Eq-12}{(12)} admits the $m$ infinitesimal transformations
\[
[\Phi_1 f], \dots, [\Phi_m f];
\]
\Folio{91}{Chapter 4}{lie-II-contents}{\PrintNumber{91}{91}} if, then, $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_m = 0$ is any system of equations equivalent to \hyperlink{lie-tg-II-en-Kap-4-Eq-12}{(12)}, it too admits the infinitesimal transformations just written. So the expressions $[\Phi_i \Psi_\kappa]$ all vanish under $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_m = 0$, and consequently also under $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$. But now $[\Psi_\kappa \Phi_i] = - [\Phi_i \Psi_\kappa]$, so all the $[\Psi_\kappa \Phi_i]$ also vanish under $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$, or, what amounts to the same thing, the system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$ admits the $m$ infinitesimal transformations
\[
[\Psi_1 f], \dots, [\Psi_m f].
\]
The same holds, therefore, for the equivalent system $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_m = 0$. In short, all the $[\Psi_i \Psi_\kappa]$ vanish under $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_m = 0$.

This gives us the extremely important theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{10}\textit{If an $m$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$ is such that all the expressions $[\Phi_i \Phi_\kappa]$ vanish by virtue of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$, then every other form $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_m = 0$ of this system of equations also has the property that all the expressions $[\Psi_i \Psi_\kappa]$ vanish by virtue of $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_m = 0$.}\EDNote{fn23}{91}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1874; Math. Ann. vol.~IX; Abhandlungen der kgl. Sächs. Ges. d. W., vol.~XIV.}

We must not forget here that the systems of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$ and $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_m = 0$ must both meet the requirements that, according to \hyperlink{lie-tg-II-en-Kap-2}{Chap.~2}, \hyperlink{lie-tg-II-en-S-35}{p.~35}, we impose on every system of equations we study.

\begin{kleindruck}

The reasoning that led us to \hyperlink{lie-tg-II-en-Thm-10}{Theorem~10} also gives, in particular, the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{6}\textit{If an $m$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$ in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ admits the $m$ infinitesimal transformations $[\Phi_1 f], \dots, [\Phi_m f]$, then it also admits every infinitesimal transformation $[\Psi f]$ in which the function $\Psi$ vanishes by virtue of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$.}

\end{kleindruck}

Many important conclusions can be drawn from \hyperlink{lie-tg-II-en-Thm-10}{Theorem~10}. We begin with a few particularly simple ones.

If an $(n + 1)$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ is to be put in the form
\begin{equation}
z - F(x_1, \dots, x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \dots, p_n - \frac{\partial F}{\partial x_n} = 0, \tag{11}
\end{equation}
then, by an earlier observation \Folio{92}{Chapter 4}{lie-II-contents}{\PrintNumber{92}{92}} (\hyperlink{lie-tg-II-en-S-90}{p.~90}), all the $[\Phi_i \Phi_\kappa]$ must vanish by virtue of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$, and moreover it must be possible to solve the equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ with respect to $z, p_1, \dots, p_n$. The first of these two conditions can hold without the second, as the particular system $z = 0,\allowbreak{} x_1 = 0,\allowbreak{} \allowbreak{}\dots, x_n = 0$ already shows; but if not only the first condition holds but the second as well, then $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ can be put in the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-13}{}
\begin{equation}
z - F(x_1, \dots, x_n) = 0, \quad p_1 - F_1(x_1, \dots, x_n) = 0, \dots, p_n - F_n(x_1, \dots, x_n) = 0, \tag{13}
\end{equation}
and since by \hyperlink{lie-tg-II-en-Thm-10}{Theorem~10} every expression
\[
[p_i - F_i,\; z - F] = p_i - \frac{\partial F}{\partial x_i}
\]
vanishes by virtue of \hyperlink{lie-tg-II-en-Kap-4-Eq-13}{(13)}, we find that $F_i = \frac{\partial F}{\partial x_i}$. If we now also take into account that \hyperlink{lie-tg-II-en-Kap-4-Eq-11}{(11)} is the most general $(n + 1)$-term system of equations solvable with respect to $z, p_1, \dots, p_n$ that satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, we have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{7}\textit{A system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that can be solved with respect to $z, p_1, \dots, p_n$ satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ if and only if all the expressions $[\Phi_i,\allowbreak{} \Phi_\kappa]$ vanish by virtue of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$.}

At the same time we get the following two propositions:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{8}\textit{A system of equations}
\[
\Phi_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = a_1, \dots, \Phi_{n+1}(z, x_1, \dots, x_n, p_1, \dots, p_n) = a_{n+1}
\]
\textit{that can be solved with respect to $z, p_1, \dots, p_n$ satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ for all values of the parameters $a_1, \dots, a_{n+1}$ if and only if all the $[\Phi_i \Phi_\kappa]$ vanish identically.}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{9}\textit{If it is possible to add to $m < n + 1$ given equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$ in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ another $n + 1 - m$ equations $\Psi_{m+1} = a_{m+1},\allowbreak{} \allowbreak{}\dots, \Psi_{n+1} = a_{n+1}$ so as to get an $(n + 1)$-term system of equations that can be solved with respect to $z, p_1, \dots, p_n$ and satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ for all values of the parameters $a_{m+1}, \dots, a_{n+1}$, then all the expressions $[\Phi_i,\allowbreak{} \Phi_\kappa],\allowbreak{} [\Phi_i,\allowbreak{} \Psi_\kappa],\allowbreak{} [\Psi_i,\allowbreak{} \Psi_\kappa]$ vanish by virtue of the $m$ given equations.}\EDNote{fn24}{92}{*)}{In his investigations of partial differential equations of first order, Jacobi almost always restricts himself to the case in which the unknown function $z$ does not occur explicitly. Consequently, he did not state the important \hyperlink{lie-tg-II-en-Kap-4-Satz-7}{Propositions~7}, \hyperlink{lie-tg-II-en-Kap-4-Satz-8}{8}, and \hyperlink{lie-tg-II-en-Kap-4-Satz-9}{9} in the text, though they are closely related to his theorems.}

\par\Needspace{5\baselineskip}
\Folio{93}{Chapter 4}{lie-II-contents}{\PrintNumber{93}{93}}

\LiePar{lie-tg-II-en}{26}

We now turn to deriving more general propositions.

By \hyperlink{lie-tg-II-en-Thm-9}{Theorem~9}, \hyperlink{lie-tg-II-en-S-82}{p.~82}, an $(n + 1)$-term system of equations satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ if and only if it can be put in the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-14}{}
\begin{equation}
\left\{
\begin{gathered}
z - p_{\alpha_1} x_{\alpha_1} - \cdots - p_{\alpha_q} x_{\alpha_q} - W(p_{\alpha_1}, \dots, p_{\alpha_q}, x_{\alpha_{q+1}}, \dots, x_{\alpha_n}) = 0 \\
x_{\alpha_1} + \frac{\partial W}{\partial p_{\alpha_1}} = 0, \dots, x_{\alpha_q} + \frac{\partial W}{\partial p_{\alpha_q}} = 0 \\
p_{\alpha_{q+1}} - \frac{\partial W}{\partial x_{\alpha_{q+1}}} = 0, \dots, p_{\alpha_n} - \frac{\partial W}{\partial x_{\alpha_n}} = 0.
\end{gathered}
\right. \tag{14}
\end{equation}

Now if the functional determinant\deutsch{Functionaldeterminante}
\hypertarget{lie-tg-II-en-Kap-4-Eq-15}{}
\begin{equation}
\sum \pm \frac{\partial}{\partial p_{\alpha_1}} \frac{\partial W}{\partial p_{\alpha_1}} \cdots \frac{\partial}{\partial p_{\alpha_q}} \frac{\partial W}{\partial p_{\alpha_q}} \tag{15}
\end{equation}
is not identically zero, the equations
\[
x_{\alpha_1} + \frac{\partial W}{\partial p_{\alpha_1}} = 0, \dots, x_{\alpha_q} + \frac{\partial W}{\partial p_{\alpha_q}} = 0
\]
can be solved with respect to $p_{\alpha_1}, \dots, p_{\alpha_q}$, so our system \hyperlink{lie-tg-II-en-Kap-4-Eq-14}{(14)} can also be written in the form
\[
z - F(x_1, \dots, x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \dots, p_n - \frac{\partial F}{\partial x_n} = 0 .
\]
Thus if we form the bracket expression $[\;]$ from the left-hand sides of any two of equations \hyperlink{lie-tg-II-en-Kap-4-Eq-14}{(14)}, then by \hyperlink{lie-tg-II-en-Thm-10}{Theorem~10} we always get a function of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that vanishes by virtue of \hyperlink{lie-tg-II-en-Kap-4-Eq-14}{(14)}.

We have thus found a property that belongs to the system \hyperlink{lie-tg-II-en-Kap-4-Eq-14}{(14)} whenever the determinant \hyperlink{lie-tg-II-en-Kap-4-Eq-15}{(15)} does not vanish identically. But it is clear that this property cannot be lost even when \hyperlink{lie-tg-II-en-Kap-4-Eq-15}{(15)} vanishes identically: after all, the vanishing of the bracket expressions in question by virtue of \hyperlink{lie-tg-II-en-Kap-4-Eq-14}{(14)} cannot possibly be a consequence of the nonvanishing of the determinant \hyperlink{lie-tg-II-en-Kap-4-Eq-15}{(15)}. A calculation does indeed give
\begin{gather*}
\left[z - p_{\alpha_1} x_{\alpha_1} - \cdots - p_{\alpha_q} x_{\alpha_q} - W,\; x_{\alpha_i} + \frac{\partial W}{\partial p_{\alpha_i}}\right] = - \left(x_{\alpha_i} + \frac{\partial W}{\partial p_{\alpha_i}}\right) \\
\left[z - p_{\alpha_1} x_{\alpha_1} - \cdots - p_{\alpha_q} x_{\alpha_q} - W,\; p_{\alpha_\kappa} - \frac{\partial W}{\partial x_{\alpha_\kappa}}\right] = - \left(p_{\alpha_\kappa} - \frac{\partial W}{\partial x_{\alpha_\kappa}}\right) \\
\left[x_{\alpha_i} + \frac{\partial W}{\partial p_{\alpha_i}},\; x_{\alpha_{\mathfrak{i}}} + \frac{\partial W}{\partial p_{\alpha_{\mathfrak{i}}}}\right] \equiv 0 \qquad \left[p_{\alpha_\kappa} - \frac{\partial W}{\partial x_{\alpha_\kappa}},\; p_{\alpha_{\mathfrak{k}}} - \frac{\partial W}{\partial x_{\alpha_{\mathfrak{k}}}}\right] \equiv 0 \\
\left[x_{\alpha_i} + \frac{\partial W}{\partial p_{\alpha_i}},\; p_{\alpha_\kappa} - \frac{\partial W}{\partial x_{\alpha_\kappa}}\right] \equiv 0, \Sic{2-K021} \end{gather*}
\Folio{94}{Chapter 4}{lie-II-contents}{\PrintNumber{94}{94}} where $i$ and $\mathfrak{i}$ are any of the numbers $1, 2, \dots, q$, and $\kappa,\allowbreak{} \mathfrak{k}$ any of the numbers $q + 1, \dots, n$.

Taking \hyperlink{lie-tg-II-en-Thm-10}{Theorem~10} into account, we thus see that the following proposition holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{10}\textit{If an $(n + 1)$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, then all the $[\Phi_i \Phi_\kappa]$ vanish by virtue of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$.}

\begin{kleindruck}

This proposition can also be stated as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{11}\textit{If an $(n + 1)$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, then it admits each of the $n + 1$ infinitesimal transformations $[\Phi_1 f],\allowbreak{} \dots, [\Phi_{n+1} f]$.}

\end{kleindruck}

We can show that the converse of \hyperlink{lie-tg-II-en-Kap-4-Satz-10}{Proposition~10} holds. To do so, we first give a lemma that is noteworthy in its own right.

Suppose we are given, in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, an $(n + 1)$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ such that all the $[\Phi_i \Phi_\kappa]$ vanish whenever it holds.

If all $n + 1$ functions $\Phi$ were free of $z$, the system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ would yield a certain number, say $l > 0$, of independent relations
\[
W_1(x_1, \dots, x_n) = 0, \dots, W_l(x_1, \dots, x_n) = 0
\]
between $x_1, \dots, x_n$ alone, and on the other hand it could be solved with respect to exactly $n - l + 1$ of the $p$, say with respect to $p_l,\allowbreak{} p_{l+1}, \dots, p_n$:
\[
p_l - \varphi_l(p_1, \dots, p_{l-1}, x_1, \dots, x_n) = 0, \dots, p_n - \varphi_n(p_1, \dots, p_{l-1}, x_1, \dots, x_n) = 0.
\]
From the $l$ equations $W_1 = 0,\allowbreak{} \allowbreak{}\dots, W_l = 0$ we could now eliminate the $l - 1$ variables $x_1, \dots, x_{l-1}$ and so get at least one relation between $x_l, \dots, x_n$ alone. But if this relation contained, for example, $x_l$, it could be put in the form
\[
x_l - \psi(x_{l+1}, \dots, x_n) = 0,
\]
and by \hyperlink{lie-tg-II-en-Thm-10}{Theorem~10} the expression
\[
[p_l - \varphi_l,\; x_l - \psi] = 1
\]
would have to vanish by virtue of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$. This is absurd, so we see that the case in which $\Phi_1, \dots, \Phi_{n+1}$ are all free of $z$ cannot occur. That proves the lemma we promised:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{12}\textit{If $n + 1$ independent equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ are such} \Folio{95}{Chapter 4}{lie-II-contents}{\PrintNumber{95}{95}} \textit{that all the $[\Phi_i \Phi_\kappa]$ vanish by virtue of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$, then the $n + 1$ functions $\Phi_1, \dots, \Phi_{n+1}$ are not all free of $z$.}

Let us now eliminate $z$ from the $(n + 1)$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$. We then get, in $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ alone, an $n$-term system of equations
\[
\Psi_1(x_1, \dots, x_n, p_1, \dots, p_n) = 0, \dots, \Psi_n(x_1, \dots, x_n, p_1, \dots, p_n) = 0
\]
such that every $[\Psi_i \Psi_\kappa]$ vanishes by virtue of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$\,---\,indeed, already by virtue of $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_n = 0$.

If the system $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_n = 0$ yields exactly $l \geqslant 0$ independent relations
\[
\Omega_1(x_1, \dots, x_n) = 0, \dots, \Omega_l(x_1, \dots, x_n) = 0
\]
between $x_1, \dots, x_n$ alone, then it can be solved with respect to $n - l$ of the $p$, say with respect to $p_{l+1}, \dots, p_n$:
\[
p_{l+1} - \varphi_{l+1}(p_1, \dots, p_l, x_1, \dots, x_n) = 0, \dots, p_n - \varphi_n(p_1, \dots, p_l, x_1, \dots, x_n) = 0.
\]
From this we see, much as above, that no relation between $x_{l+1}, \dots, x_n$ alone follows from the equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_l = 0$, so that these equations can be solved with respect to $x_1, \dots, x_l$:
\[
x_1 - \varphi_1(x_{l+1}, \dots, x_n) = 0, \dots, x_l - \varphi_l(x_{l+1}, \dots, x_n) = 0.
\]
The system of $n$ equations
\[
x_1 - \varphi_1 = 0, \dots, x_l - \varphi_l = 0, \quad p_{l+1} - \varphi_{l+1} = 0, \dots, p_n - \varphi_n = 0
\]
is then plainly equivalent to the system of equations $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_n = 0$.

The preceding reasoning proves that the system $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ can be solved with respect to $z,\allowbreak{} x_1, \dots, x_l,\allowbreak{} p_{l+1}, \dots, p_n$ and thus can also be put in the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-16}{}
\begin{equation}
\left\{
\begin{gathered}
z - x_1 p_1 - \cdots - x_l p_l - W(p_1, \dots, p_l, x_{l+1}, \dots, x_n) = 0 \\
x_1 + W_1 = 0, \dots, x_l + W_l = 0, \quad p_{l+1} - W_{l+1} = 0, \dots, p_n - W_n = 0,
\end{gathered}
\right. \tag{16}
\end{equation}
where $W_1, \dots, W_n$, like $W$, depend only on $p_1, \dots, p_l,\allowbreak{} x_{l+1}, \dots, x_n$. But if we form the bracket expressions
\begin{gather*}
\left[z - x_1 p_1 - \cdots - x_l p_l - W,\; x_i + W_i\right] = - \left(x_i + \frac{\partial W}{\partial p_i}\right) \\
\left[z - x_1 p_1 - \cdots - x_l p_l - W,\; p_\kappa - W_\kappa\right] = - \left(p_\kappa - \frac{\partial W}{\partial x_\kappa}\right) \\
\range{i = 1 \cdots l;\; \kappa = l + 1 \cdots n},
\end{gather*}
which must all vanish by virtue of \hyperlink{lie-tg-II-en-Kap-4-Eq-16}{(16)}, we see that $W_1, \dots, W_n$ have the values
\[
W_1 = \frac{\partial W}{\partial p_1}, \dots, W_l = \frac{\partial W}{\partial p_l}, \quad W_{l+1} = \frac{\partial W}{\partial x_{l+1}}, \dots, W_n = \frac{\partial W}{\partial x_n}
\]
\Folio{96}{Chapter 4}{lie-II-contents}{\PrintNumber{96}{96}} and that \hyperlink{lie-tg-II-en-Kap-4-Eq-16}{(16)}, and hence the equivalent system $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$, satisfies the Pfaffian equation $dz - p_1dx_1 - \cdots - p_ndx_n = 0$.

This proves the converse of \hyperlink{lie-tg-II-en-Kap-4-Satz-10}{Proposition~10} and gives us the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{11}\textit{A system of $n + 1$ independent equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfies the Pfaffian equation $dz - p_1dx_1 - \cdots - p_ndx_n = 0$\Sic{2-K022} if and only if all the $[\Phi_i \Phi_\kappa]$ vanish by virtue of $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$.}\EDNote{fn25}{96}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1874; Math. Ann. vol.~IX; Abhandlungen der Kgl. Sächsischen Ges. d. W. vol.~XII.}

We should add that every $(n + 1)$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ by virtue of which all the $[\Phi_i \Phi_\kappa]$ vanish can be put in a form $X_1 = 0,\allowbreak{} \allowbreak{}\dots, X_{n+1} = 0$ in which all the $[X_i X_\kappa]$ are identically zero. Indeed, as we have just seen, we can first write the system $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$\Sic{2-K023} in the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-17}{}
\begin{equation}
\tag{17}
\left\{
\begin{gathered}
z - x_{\alpha_1} p_{\alpha_1} - \cdots - x_{\alpha_q} p_{\alpha_q} - W(p_{\alpha_1}, \dots, p_{\alpha_q}, x_{\alpha_{q+1}}, \dots, x_{\alpha_n}) = 0 \\
x_{\alpha_1} + \frac{\partial W}{\partial p_{\alpha_1}} = 0, \dots, x_{\alpha_q} + \frac{\partial W}{\partial p_{\alpha_q}} = 0 \\
p_{\alpha_{q+1}} - \frac{\partial W}{\partial x_{\alpha_{q+1}}} = 0, \dots, p_{\alpha_n} - \frac{\partial W}{\partial x_{\alpha_n}} = 0.
\end{gathered}
\right.
\end{equation}

But the system \hyperlink{lie-tg-II-en-Kap-4-Eq-17}{(17)} is equivalent to the following one:
\hypertarget{lie-tg-II-en-Kap-4-Eq-18}{}
\begin{equation}
\tag{18}
\left\{
\begin{gathered}
z - x_{\alpha_{q+1}} p_{\alpha_{q+1}} - \cdots - x_{\alpha_n} p_{\alpha_n} - W + p_{\alpha_1} \frac{\partial W}{\partial p_{\alpha_1}} + \cdots + x_{\alpha_n} \frac{\partial W}{\partial x_{\alpha_n}} = 0 \\
x_{\alpha_1} + \frac{\partial W}{\partial p_{\alpha_1}} = 0, \dots, x_{\alpha_q} + \frac{\partial W}{\partial p_{\alpha_q}} = 0 \\
p_{\alpha_{q+1}} - \frac{\partial W}{\partial x_{\alpha_{q+1}}} = 0, \dots, p_{\alpha_n} - \frac{\partial W}{\partial x_{\alpha_n}} = 0.
\end{gathered}
\right. \Sic{2-K024} \end{equation}
And if we form the bracket expression $[\ ]$ from the left-hand sides of any two of these equations, we always get identically zero.

\hyperlink{lie-tg-II-en-Thm-11}{Theorem~11} immediately gives the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{13}\textit{A system of $n + 1$ independent equations}
\[
\Phi_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = a_1, \dots, \Phi_{n+1}(z, x_1, \dots, x_n, p_1, \dots, p_n) = a_{n+1}
\]
\textit{satisfies the Pfaffian equation $dz - p_1dx_1 - \cdots - p_ndx_n = 0$ for all values of the parameters $a_1, \dots, a_{n+1}$ if and only if all the expressions $[\Phi_i \Phi_\kappa]$ vanish identically.}

If two functions $\Phi$ and $\Psi$ of the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ are such that the expression $[\Phi \Psi]$ vanishes identically, \Folio{97}{Chapter 4}{lie-II-contents}{\PrintNumber{97}{97}} we say that they are in \textit{involution}\deutsch{Involution}. A system of $l$ such independent functions $\Psi_1(z,\allowbreak{} x,\allowbreak{} p), \dots, \Psi_l(z,\allowbreak{} x,\allowbreak{} p)$ that are pairwise in involution is called an \textit{$l$-term involution system\deutsch{Involutionssystem}.}\EDNote{fn26}{97}{*)}{The \textit{general} concept and the name \textit{involution system} were introduced in Sophus Lie's paper ``Kurzes Resumé mehrerer neuen Theorien'', Gesell. d. W. zu Christiania May 1872; cf. also the same Verhandlungen for 1873, p.~19. In Jacobi's investigations we find only \textit{special} involution systems, subject to \textit{troublesome restrictions}; for Jacobi assumes that \textit{the functions in question} are free of $z$ and \textit{independent with respect to $p_1, \dots, p_n$}.}

Since an $(n + 1)$-term system of equations $\Phi_1 = a_1, \dots, \Phi_{n+1} = a_{n+1}$ that satisfies the Pfaffian equation $dz - p_1dx_1 - \cdots - p_ndx_n = 0$ cannot be free of $z$, we can conclude:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{14}\textit{If $\Phi_1, \dots, \Phi_{n+1}$ form an $(n + 1)$-term involution system, then at least one of the functions $\Phi$ must contain the quantity $z$.}

A simpler derivation of this proposition will be given later.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{27}

If an $m$-term system of equations
\[
\Phi_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = a_1, \dots, \Phi_m(z, x_1, \dots, x_n, p_1, \dots, p_n) = a_m \Sic{2-K025} \]
satisfies the Pfaffian equation $dz - p_1dx_1 - \cdots - p_ndx_n = 0$ for all values of the parameters $a_1, \dots, a_m$, then, for any choice of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, the expression $dz - p_1dx_1 - \cdots - p_ndx_n$ vanishes for every system of values $dz,\allowbreak{} dx_1, \dots, dx_n,\allowbreak{} dp_1, \dots, dp_n$ that satisfies the $m$ equations
\[
d\Phi_i = \frac{\partial \Phi_i}{\partial z} dz + \sum_{\nu=1}^n \frac{\partial \Phi_i}{\partial x_\nu} dx_\nu + \sum_{\nu=1}^n \frac{\partial \Phi_i}{\partial p_\nu} dp_\nu = 0
\range{i = 1, 2 \cdots m}.
\]
It is therefore possible to give $m$ functions $\lambda_1, \dots, \lambda_m$ of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ such that the identity
\hypertarget{lie-tg-II-en-Kap-4-Eq-19}{}
\begin{equation}
\tag{19}
dz - p_1dx_1 - \cdots - p_ndx_n \equiv \lambda_1 d\Phi_1 + \cdots + \lambda_m d\Phi_m
\end{equation}
holds. These functions $\lambda_1, \dots, \lambda_m$ are found by solving the equations
\hypertarget{lie-tg-II-en-Kap-4-Eq-20}{}
\begin{equation}
\tag{20}
\left\{
\begin{aligned}
\lambda_1 \frac{\partial \Phi_1}{\partial z} + \cdots + \lambda_m \frac{\partial \Phi_m}{\partial z} &= 1 \\
\lambda_1 \frac{\partial \Phi_1}{\partial x_i} + \cdots + \lambda_m \frac{\partial \Phi_m}{\partial x_i} &= - p_i \\
\lambda_1 \frac{\partial \Phi_1}{\partial p_i} + \cdots + \lambda_m \frac{\partial \Phi_m}{\partial p_i} &= 0
\end{aligned}
\right.
\range{i = 1 \cdots n},
\end{equation}
\Folio{98}{Chapter 4}{lie-II-contents}{\PrintNumber{98}{98}} which under our assumptions are certainly compatible with one another and, because of the independence of $\Phi_1, \dots, \Phi_m$, uniquely determine the unknowns $\lambda_1, \dots, \lambda_m$.

Conversely, suppose we are given $2m$ functions $\Phi_1, \dots, \Phi_m$, $\lambda_1, \dots, \lambda_m$ that satisfy \hyperlink{lie-tg-II-en-Kap-4-Eq-19}{(19)} identically. If the functions $\Phi_1, \dots, \Phi_m$ are not independent of one another, we can replace \hyperlink{lie-tg-II-en-Kap-4-Eq-19}{(19)} with an identity of the same form in which the number $m$ is smaller. For example, if $\Phi_1, \dots, \Phi_l$ are independent of one another, while $\Phi_{l+1}, \dots, \Phi_m$ can be expressed in terms of $\Phi_1, \dots, \Phi_l$ alone, then plainly \hyperlink{lie-tg-II-en-Kap-4-Eq-19}{(19)} can be put in the form
\[
dz - p_1dx_1 - \cdots - p_ndx_n \equiv \lambda_1' d\Phi_1 + \cdots + \lambda_l' d\Phi_l.
\]
We can therefore assume that $\Phi_1, \dots, \Phi_m$ are independent of one another. But then the identity \hyperlink{lie-tg-II-en-Kap-4-Eq-19}{(19)} implies that the system of equations
\[
\Phi_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = a_1, \dots, \Phi_m(z, x_1, \dots, x_n, p_1, \dots, p_n) = a_m
\]
satisfies the Pfaffian equation $dz - p_1dx_1 - \cdots - p_ndx_n = 0$ for all values of the parameters $a_1, \dots, a_m$. By \hyperlink{lie-tg-II-en-Kap-4-Satz-1}{Proposition~1}, \hyperlink{lie-tg-II-en-S-80}{p.~80}, however, this is possible only if $m \geqslant n + 1$, so we get first the following proposition, familiar from the theory of Pfaff's problem:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{15}\textit{If $2m$ functions $\lambda_1, \dots, \lambda_m$, $\Phi_1, \dots, \Phi_m$ of the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfy the equation}
\[
dz - p_1dx_1 - \cdots - p_ndx_n = \lambda_1 d\Phi_1 + \cdots + \lambda_m d\Phi_m
\]
\textit{identically, then at least $n + 1$ of the $m$ functions $\Phi_1, \dots, \Phi_m$ are independent of one another.}

We also get, by \hyperlink{lie-tg-II-en-Kap-4-Satz-13}{Proposition~13}, \hyperlink{lie-tg-II-en-S-96}{p.~96}, the following important proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{16}\textit{For an equation of the form}
\hypertarget{lie-tg-II-en-Kap-4-Eq-A-2}{}
\begin{equation}
\tag{A}
dz - p_1dx_1 - \cdots - p_ndx_n = \lambda_1 d\Phi_1 + \cdots + \lambda_{n+1} d\Phi_{n+1}
\end{equation}
\textit{to hold identically, it is necessary and sufficient that $\Phi_1, \dots, \Phi_{n+1}$ be independent functions of the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the relation of involution\deutsch{Involutionsbeziehung} $[\Phi_i \Phi_\kappa] \equiv 0$ in pairs. Given $n + 1$ functions $\Phi_1, \dots, \Phi_{n+1}$ of this kind, $\lambda_1, \dots, \lambda_{n+1}$ are uniquely determined and can be found by solving $n + 1$ linear equations.}\EDNote{fn27}{98}{*)}{The important \hyperlink{lie-tg-II-en-Kap-4-Satz-16}{Proposition~16} in the text was first stated and proved in \textsc{Sophus Lie}'s papers ``Kurzes Resumé mehrerer neuen Theorien'' and ``Zur analytischen Theorie der Berührungstransformationen'', Verhandlungen der Ges. d. W. zu Christiania, May 1872 and June 1873. The proof given there draws on Clebsch's theory of Pfaff's problem and, as Mr.~Mayer points out in the note ``Ueber die Lieschen Berührungstransformationen''\Sic{2-K026} (Göttinger Nachrichten June 1874), implicitly assumes that the quantity $\Phi_{n+1}$ is not free of $z$. Here, however, we should note that the $\Phi_1, \dots, \Phi_{n+1}$ are on an equal footing, and that it is clear from the outset that they cannot all be free of $z$ if they satisfy an identity \hyperlink{lie-tg-II-en-Kap-4-Eq-A-2}{(A)}, nor if they form an $(n + 1)$-term involution system (cf. Verh. d. Ges. d. W. zu Christiania for March 1873, p.~38). As it happens, it was precisely through the reasoning presented in the text that \hyperlink{lie-tg-II-en-Kap-4-Satz-16}{Proposition~16} was first found.}

\par\Needspace{5\baselineskip}
\Folio{99}{Chapter 4}{lie-II-contents}{\PrintNumber{99}{99}}

\LiePar{lie-tg-II-en}{28}

With the help of \hyperlink{lie-tg-II-en-Kap-4-Satz-16}{Proposition~16}, we can easily derive another remarkable result.

If $X_1, \dots, X_m$, $P_1, \dots, P_m$ are functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that satisfy the equation
\[
p_1dx_1 + \cdots + p_ndx_n = P_1dX_1 + \cdots + P_mdX_m
\]
identically, then the equation
\[
dz - p_1dx_1 - \cdots - p_ndx_n = dz - P_1dX_1 - \cdots - P_mdX_m
\]
also holds identically. It follows that $m \geqslant n$.

Let us restrict ourselves to the case $m = n$.

By \hyperlink{lie-tg-II-en-Kap-4-Satz-16}{Proposition~16}, for a relation of the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-21}{}
\begin{equation}
\tag{21}
dz - p_1dx_1 - \cdots - p_ndx_n = dz - P_1dX_1 - \cdots - P_ndX_n
\end{equation}
to hold, it is certainly necessary that the functions $X_1(x,\allowbreak{} p), \dots, X_n(x,\allowbreak{} p)$ be independent of one another and that they satisfy the equations
\hypertarget{lie-tg-II-en-Kap-4-Eq-22}{}
\begin{equation}
\tag{22}
[X_i X_\kappa] = 0, [z, X_i] = - \sum_{\nu=1}^n p_\nu \frac{\partial X_i}{\partial p_\nu} = 0
\range{i = 1 \cdots n} \Sic{2-K027} \end{equation}
identically. In other words, the independent functions $X_1, \dots, X_n$ must be pairwise in involution and, in addition, homogeneous of order zero in the $p$. These necessary conditions are also sufficient. Indeed, if they are satisfied, then by the proposition just cited we have an identity of the form
\[
dz - p_1dx_1 - \cdots - p_ndx_n = \lambda dz - \lambda_1 dX_1 - \cdots - \lambda_n dX_n.
\]
From this it follows at once that $\lambda = 1$ and that \Folio{100}{Chapter 4}{lie-II-contents}{\PrintNumber{100}{100}}
\hypertarget{lie-tg-II-en-Kap-4-Eq-23}{}
\begin{equation}
\tag{23}
\sum_{\nu=1}^n \lambda_\nu \frac{\partial X_\nu}{\partial x_i} = p_i, \qquad \sum_{\nu=1}^n \lambda_\nu \frac{\partial X_\nu}{\partial p_i} = 0
\range{i = 1 \cdots n};
\end{equation}
so $\lambda_1, \dots, \lambda_n$, which are uniquely determined by these equations, will be functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ alone. If, then, the conditions given above are satisfied, an identity of the form \hyperlink{lie-tg-II-en-Kap-4-Eq-21}{(21)} certainly holds. The functions $P_1, \dots, P_n$ that occur in it are identical with the $\lambda_1, \dots, \lambda_n$ defined by equations \hyperlink{lie-tg-II-en-Kap-4-Eq-23}{(23)}. If we recall also that the $X$ are homogeneous of order zero in the $p$, we see at once that the $P$ are homogeneous functions of first order in $p_1, \dots, p_n$.

Finally, when \hyperlink{lie-tg-II-en-Kap-4-Eq-21}{(21)} holds identically, the equation
\hypertarget{lie-tg-II-en-Kap-4-Eq-24}{}
\begin{equation}
\tag{24}
p_1dx_1 + \cdots + p_ndx_n = P_1dX_1 + \cdots + P_ndX_n
\end{equation}
also holds identically, and since conversely \hyperlink{lie-tg-II-en-Kap-4-Eq-21}{(21)} follows from \hyperlink{lie-tg-II-en-Kap-4-Eq-24}{(24)}, what we have just shown gives us the necessary and sufficient conditions for an identity of the form \hyperlink{lie-tg-II-en-Kap-4-Eq-24}{(24)} to hold.

Before stating what we have found as a proposition, let us make the following observation.

Since $X_1, \dots, X_n$ are free of $z$, the expression $[X_i X_\kappa]$ takes the form
\[
[X_i X_\kappa] = \sum_{\nu=1}^n \left( \frac{\partial X_i}{\partial p_\nu} \frac{\partial X_\kappa}{\partial x_\nu} - \frac{\partial X_i}{\partial x_\nu} \frac{\partial X_\kappa}{\partial p_\nu} \right).
\]

Now for the expression
\[
\sum_{\nu=1}^n \left( \frac{\partial \varphi}{\partial p_\nu} \frac{\partial \psi}{\partial x_\nu} - \frac{\partial \varphi}{\partial x_\nu} \frac{\partial \psi}{\partial p_\nu} \right),
\]
in which $\varphi$ and $\psi$ denote any two functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, it is customary to use the symbol $(\varphi\psi)$; so in our case we can also write $(X_i X_\kappa)$ in place of $[X_i X_\kappa]$.

This gives us the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{17}\textit{An identity of the form}
\[
p_1dx_1 + \cdots + p_ndx_n = P_1dX_1 + \cdots + P_mdX_m,
\]
\textit{in which the $X$ and $P$ are functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, can hold only if $m \geqslant n$. In particular, for an identity of the form}
\begin{equation}
\tag{24}
p_1dx_1 + \cdots + p_ndx_n = P_1dX_1 + \cdots + P_ndX_n
\end{equation}
\textit{to hold, it is necessary and sufficient that the functions $X_1, \dots, X_n$ be independent of one another, that they satisfy the relation $(X_i X_\kappa) \equiv 0$ in pairs,} \Folio{101}{Chapter 4}{lie-II-contents}{\PrintNumber{101}{101}} \textit{and that they be homogeneous of order zero in the $p$. Given $n$ functions $X_1, \dots, X_n$ of this kind, we find $P_1, \dots, P_n$ by solving linear equations; $P_1, \dots, P_n$ are uniquely determined by these equations and are homogeneous functions of first order in $p_1, \dots, p_n$.}

For a system of equations of the form
\[
U_1(x_1, \dots, x_n, p_1, \dots, p_n) = a_1,\ \dots,\ U_n(x_1, \dots, x_n, p_1, \dots, p_n) = a_n
\]
to satisfy the Pfaffian equation $p_1 dx_1 + \cdots + p_n dx_n = 0$ for all values of the parameters $a_1, \dots, a_n$, it is necessary and sufficient that the equation $p_1 dx_1 + \cdots + p_n dx_n = 0$ hold for all systems of values $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n,\allowbreak{} dx_1, \dots, dx_n,\allowbreak{} dp_1, \dots, dp_n$ that satisfy the $n$ equations
\[
dU_1 = 0,\ \dots,\ dU_n = 0 .
\]
But this happens if and only if we have the identity
\[
p_1 dx_1 + \cdots + p_n dx_n = \lambda_1 dU_1 + \cdots + \lambda_n dU_n,
\]
where $\lambda_1, \dots, \lambda_n$ denote certain functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. On the strength of the last proposition we can therefore state the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{18}\textit{A system of equations of the form}
\[
U_1(x_1, \dots, x_n, p_1, \dots, p_n) = a_1,\ \dots,\ U_n(x_1, \dots, x_n, p_1, \dots, p_n) = a_n
\]
\textit{satisfies the Pfaffian equation $p_1 dx_1 + \cdots + p_n dx_n = 0$ for all values of the parameters $a_1, \dots, a_n$ if and only if $U_1, \dots, U_n$ are independent functions that satisfy the relation $(U_i U_\kappa) \equiv 0$ in pairs and are homogeneous of order zero in the $p$.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{29}

If an $(n + 1)$-term system of equations of the form
\hypertarget{lie-tg-II-en-Kap-4-Eq-25}{}
\begin{equation}
\Omega_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0,\ \dots,\ \Omega_{n+1}(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0
\tag{25}
\end{equation}
embraces a given equation $\Omega(z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n) = 0$ and at the same time satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, we say that \textit{it represents a solution of the equation $\Omega = 0$.}

If a system of equations of the form \hyperlink{lie-tg-II-en-Kap-4-Eq-25}{(25)} that represents a solution of $\Omega = 0$ contains $n$ arbitrary constants $a_1, \dots, a_n$, we call the solution in question \textit{complete}\deutsch{vollständige Lösung} provided that eliminating $a_1, \dots, a_n$ from \hyperlink{lie-tg-II-en-Kap-4-Eq-25}{(25)} yields only the one equation $\Omega = 0$ between $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ alone, or, what amounts \Folio{102}{Chapter 4}{lie-II-contents}{\PrintNumber{102}{102}} to the same thing, provided that the system of equations \hyperlink{lie-tg-II-en-Kap-4-Eq-25}{(25)} can be put in the form
\[
\Omega(z, x, p) = 0,\ \Phi_1(z, x, p) = a_1,\ \dots,\ \Phi_n(z, x, p) = a_n .
\]

This notion\EDNote{fn28}{102}{*)}{The generalization given in the text of Lagrange's notion of a ``complete solution'' was first set out in \textsc{Sophus Lie}'s note ``Zur Theorie partieller Differentialgleichungen erster Ordnung, insbesondere über eine Classification derselben'', Göttinger Nachrichten, Oct. 1872.} of a complete solution is more general than Lagrange's. For Lagrange restricts himself to the case in which the system \hyperlink{lie-tg-II-en-Kap-4-Eq-25}{(25)} yields only \textit{one} relation between $z, x_1, \dots, x_n$ and the parameters $a_1, \dots, a_n$.

Later we will show that integrating $\Omega = 0$ can be reduced to finding a complete solution of $\Omega = 0$. It makes no difference here whether just one relation or several relations between $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} a_1, \dots, a_n$ can be derived from the equations of this complete solution.

If the equation to be integrated already contains an arbitrary constant and so can be written $U(z, x, p) = a$, then to find a complete solution we need only determine $n$ functions $U_1, \dots, U_n$ of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy an equation of the form
\[
\lambda dU + \lambda_1 dU_1 + \cdots + \lambda_n dU_n = dz - p_1 dx_1 - \cdots - p_n dx_n 
\]
identically. Once \textit{one} complete solution $U = a,\allowbreak{} U_1 = a_1,\allowbreak{} \allowbreak{}\dots, U_n = a_n$ of the equation $U = a$ has been found, we get its most general complete solution by satisfying the equation
\[
\lambda dU + \lambda_1 dU_1 + \cdots + \lambda_n dU_n = \mu dU + \mu_1 dV_1 + \cdots + \mu_n dV_n,
\]
or, what amounts to the same thing, the equation
\[
dU + \frac{\lambda_1}{\lambda} dU_1 + \cdots + \frac{\lambda_n}{\lambda} dU_n = \frac{\mu}{\lambda} \left( dU + \frac{\mu_1}{\mu} dV_1 + \cdots + \frac{\mu_n}{\mu} dV_n \right),
\]
in the most general way (cf. \hyperlink{lie-tg-II-en-Kap-6}{Chap.~6}).

If we start from Lagrange's old definition of a complete solution, passing from a given complete solution to other complete solutions is more involved.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{30}

In the theory of partial differential equations of first order, it is often an advantage to use the concepts and language of the theory of manifolds. The whole theory thus becomes \Folio{103}{Chapter 4}{lie-II-contents}{\PrintNumber{103}{103}} much more transparent; many of its results even seem quite self-evident.

We interpret the system of values $z, x_1, \dots, x_n$ as a \textit{point} of an $(n + 1)$-times extended space and take the quantities $z, x_1, \dots, x_n$ to be the coordinates of that point.

On this interpretation, an equation of the form
\[
\Phi(z, x_1, \dots, x_n) = 0
\]
singles out exactly $\infty^n$ distinct points from the $\infty^{n+1}$ points of the space $z, x_1, \dots, x_n$. Taken together, they form an $n$-times extended point manifold; the equation $\Phi = 0$ is therefore simply the analytic representation of that point manifold. In particular, every equation of first degree
\[
Az + B_1 x_1 + \cdots + B_n x_n + C = 0
\]
defines a \textit{plane} $n$-times extended manifold, or, in short, an $n$-times extended plane.

A $q$-term system of equations
\[
\Phi_1(z, x_1, \dots, x_n) = 0,\ \dots,\ \Phi_q(z, x_1, \dots, x_n) = 0
\]
determines an $(n + 1 - q)$-times extended point manifold of the space $z, x_1, \dots, x_n$.

Alongside the points of the space $z, x_1, \dots, x_n$ we put the elements of that space. \textit{We call every system of values $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ an element\EDNote{fn29}{103}{*)}{The important concept of an element of the space $z, x_1, \dots, x_n$ was introduced explicitly in the note ``Neue Integrationsmethode partieller Gleichungen erster Ordnung zwischen $n$ Veränderlichen'' by \textsc{Sophus Lie}, Verhandlungen der Ges. d. W. zu Christiania, May 1872; the note also gives a number of important applications of this concept. Cf. also Göttinger Nachrichten, May 1871 and October 1872.} of the space $z, x_1, \dots, x_n$, and take the quantities $z, x, p$ to be the coordinates of this element.} We must therefore say that the $(n + 1)$-times extended space contains $\infty^{n+1}$ points on the one hand and $\infty^{2n+1}$ elements on the other.

In the plane and in ordinary space we could attach a picture to the concept of an element: in the plane, each element was a point together with a straight line through it; in ordinary space, a point together with a plane through it. In just the same way we can give a concrete meaning to the concept of an ``element of an $(n + 1)$-times extended space''.

\leavevmode \Folio{104}{Chapter 4}{lie-II-contents}{\PrintNumber{104}{104}} The equation
\hypertarget{lie-tg-II-en-Kap-4-Eq-26}{}
\begin{equation}
\mathfrak{z} - z - p_1(\mathfrak{x}_1 - x_1) - \cdots - p_n(\mathfrak{x}_n - x_n) = 0
\tag{26}
\end{equation}
represents an $n$-times extended plane in our $(n + 1)$-times extended space passing through the point $z, x_1, \dots, x_n$. The point $z, x_1, \dots, x_n$ together with the plane \hyperlink{lie-tg-II-en-Kap-4-Eq-26}{(26)} through it\,---\,that is the figure we take as the picture of the system of values $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. Accordingly, we call \textit{the point $z, x_1, \dots, x_n$ together with the plane through it}
\[
\mathfrak{z} - z - p_1(\mathfrak{x}_1 - x_1) - \cdots - p_n(\mathfrak{x}_n - x_n) = 0
\]
\textit{an element of the space $z, x_1, \dots, x_n$, and take $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ to be the coordinates of this element.}

This interpretation of the concept of an element reveals a defect in the element coordinates $z, x, p$. It is clear from the outset that, to be consistent, we must call every figure that consists of a point and an $n$-times extended plane of the space $z, x_1, \dots, x_n$ through it an element of the space. But the element coordinates $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ do not represent all the elements of the space defined in this way: after all, they are of no use for any element whose $n$-times extended plane has the special form
\[
q_1(\mathfrak{x}_1 - x_1) + \cdots + q_n(\mathfrak{x}_n - x_n) = 0 .
\]

A little later we will meet \textit{homogeneous} element coordinates that have no such defect.

We will now give a few applications of our way of picturing an element.

An $n$-times extended point manifold
\[
z - F(x_1, \dots, x_n) = 0
\]
has an $n$-times extended tangent plane at each of its points $z, x_1, \dots, x_n$. Its equation is as follows:
\[
\mathfrak{z} - z - \frac{\partial F}{\partial x_1}(\mathfrak{x}_1 - x_1) - \cdots - \frac{\partial F}{\partial x_n}(\mathfrak{x}_n - x_n) = 0.
\]

We will now call any element $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ whose point $z, x_1, \dots, x_n$ lies on the manifold $z - F(x) = 0$ and whose plane
\[
\mathfrak{z} - z - p_1(\mathfrak{x}_1 - x_1) - \cdots - p_n(\mathfrak{x}_n - x_n) = 0
\]
is the corresponding tangent plane to that manifold simply an \textit{element of the manifold $z - F = 0$}. We can then say that to every $n$-times extended manifold $z - F(x_1, \dots, x_n) = 0$ of the space $z, x_1, \dots, x_n$ there belong $\infty^n$ distinct elements $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, which are represented together by the system of equations
\hypertarget{lie-tg-II-en-Kap-4-Eq-27}{}
\begin{equation}
z - F(x_1, \dots, x_n) = 0,\ p_1 - \frac{\partial F}{\partial x_1} = 0,\ \dots,\ p_n - \frac{\partial F}{\partial x_n} = 0 .
\tag{27}
\end{equation}

\leavevmode \Folio{105}{Chapter 4}{lie-II-contents}{\PrintNumber{105}{105}} Systems of equations of the form \hyperlink{lie-tg-II-en-Kap-4-Eq-27}{(27)} are nothing new to us. We saw earlier, after all, that they satisfy the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
and that, of all $(n + 1)$-term systems of equations with this property, they are the only ones that give just one relation among $z, x_1, \dots, x_n$ alone. We can therefore state the result we have just found as follows:

\textit{The family of $\infty^n$ elements $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that belong to an $n$-times extended point manifold $z - F(x_1, \dots, x_n) = 0$ of the space $z, x_1, \dots, x_n$ satisfies the Pfaffian equation}
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0.
\]

This leaves out all $n$-times extended point manifolds represented by an equation of the form $\Omega(x_1, \dots, x_n) = 0$.

On the other hand, consider a point manifold represented by $q + 1$ independent equations
\[
\Omega_1(z, x_1, \dots, x_n) = 0,\ \dots,\ \Omega_{q+1}(z, x_1, \dots, x_n) = 0.
\]
At each of its points it has $\infty^q$ $n$-times extended tangent planes, defined by the equation
\hypertarget{lie-tg-II-en-Kap-4-Eq-28}{}
\begin{equation}
\begin{split}
\left(\sum_{\kappa=1}^{q+1} \lambda_{\kappa} \frac{\partial \Omega_{\kappa}}{\partial z}\right) (\mathfrak{z} - z)
&+ \left(\sum_{\kappa=1}^{q+1} \lambda_{\kappa} \frac{\partial \Omega_{\kappa}}{\partial x_1}\right) (\mathfrak{x}_1 - x_1) + \cdots \\
&+ \left(\sum_{\kappa=1}^{q+1} \lambda_{\kappa} \frac{\partial \Omega_{\kappa}}{\partial x_n}\right) (\mathfrak{x}_n - x_n) = 0 ,
\end{split}
\tag{28}
\end{equation}
where $\lambda_1, \dots, \lambda_{q+1}$ are arbitrary parameters. Following the usage we just introduced, we will call an element $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ an element of the manifold $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_{q+1} = 0$ whenever its point $z, x_1, \dots, x_n$ lies on this manifold and its plane
\[
\mathfrak{z} - z - p_1(\mathfrak{x}_1 - x_1) - \cdots - p_n(\mathfrak{x}_n - x_n) = 0
\]
is one of the $\infty^q$ $n$-times extended tangent planes \hyperlink{lie-tg-II-en-Kap-4-Eq-28}{(28)} that the manifold $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_{q+1} = 0$ has at the point $z, x_1, \dots, x_n$.

The manifold $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_{q+1} = 0$ is $(n - q)$-times extended and so contains $\infty^{n-q}$ distinct points. By what we have just said, $\infty^q$ distinct elements belong to each of these $\infty^{n-q}$ points, so that in all $\infty^n$ elements belong to our manifold. They are defined by the equations
\hypertarget{lie-tg-II-en-Kap-4-Eq-29}{}
\begin{gather}
\left\{
\begin{aligned}
&\Omega_1(z, x_1, \dots, x_n) = 0,\ \dots,\ \Omega_{q+1}(z, x_1, \dots, x_n) = 0 \\
&\sum_{\kappa=1}^{q+1} \lambda_{\kappa} \frac{\partial \Omega_{\kappa}}{\partial z} = 1, \qquad \sum_{\kappa=1}^{q+1} \lambda_{\kappa} \frac{\partial \Omega_{\kappa}}{\partial x_i} = - p_i
\end{aligned}
\right. \tag{29} \\
\range{i = 1 \cdots n} \notag,
\end{gather}
\Folio{106}{Chapter 4}{lie-II-contents}{\PrintNumber{106}{106}} provided that we take the $\lambda$ to have been eliminated from them. But eliminating $\lambda_1, \dots, \lambda_{q+1}$ from \hyperlink{lie-tg-II-en-Kap-4-Eq-29}{(29)} gives an $(n + 1)$-term system of equations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$. Thus:

\textit{The family of $\infty^n$ elements $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that belong to an $(n - q)$-times extended point manifold of the space $z, x_1, \dots, x_n$ satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$; here $q$ can be any of the numbers $0, 1, 2, \dots, n$.}

Because of the particular nature of the element coordinates $z, x, p$, all $(n - q)$-times extended point manifolds whose equations are free of $z$ are excluded here.

The case $q = n$ deserves special mention: the $(n - q)$-times extended point manifold consists of just one point
\hypertarget{lie-tg-II-en-Kap-4-Eq-30}{}
\begin{equation}
\tag{30}
z = a, \quad x_1 = a_1, \dots, x_n = a_n .
\end{equation}
The $\infty^n$ elements belonging to the point manifold in question are then just those that have \hyperlink{lie-tg-II-en-Kap-4-Eq-30}{(30)} as their point.

If we recall how in \hyperlink{lie-tg-II-en-Par-21}{\S~21}, \hyperlink{lie-tg-II-en-S-78}{pp.~78} ff., we determined all $(n + 1)$-term systems of equations that satisfy the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, we can also conclude:

\textit{Every $(n + 1)$-term system of equations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ represents the $\infty^n$ elements belonging to a point manifold of the $(n + 1)$-times extended space $z, x_1, \dots, x_n$\Sic{2-K028}; the number of dimensions of this point manifold is one of the numbers $0, 1, 2, \dots, n$.}

If a system of equations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, then the family of elements $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ it represents is called an \textit{element manifold of the space} $z, x_1, \dots, x_n$. An element manifold represented by a system of $2n - l + 1$ independent equations\Sic{2-K029} in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, so that it consists of exactly $\infty^l$ distinct elements, we call, for short, an \textit{element}-$M_l$.\EDNote{fn30}{106}{*)}{The \textit{concept} of an element manifold was introduced in the note Zur Theorie partieller Differentialgleichungen erster Ordnung $\cdots$ by \textsc{Sophus Lie}, Göttinger Nachrichten, October 1872; the \textit{term} ``element manifold'' or ``element-$M_q$'', on the other hand, was first used in the Verhandlungen der Ges. d. W. zu Christiania for 1874. More recently, Mr.~Engel has proposed the perhaps more expressive term ``union of elements'' or ``union''. For various reasons the text keeps the term first introduced.}

Since a system of equations that satisfies the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
consists of at least $n + 1$ independent equations, \Folio{107}{Chapter 4}{lie-II-contents}{\PrintNumber{107}{107}} there is no element manifold at all that contains more than $\infty^n$ elements. An element manifold containing exactly $\infty^n$ elements, that is, an element-$M_n$, always consists, by the arguments just given, of the $\infty^n$ elements of a point manifold of the space $z, x_1, \dots, x_n$.

Using the concept of an element-$M_n$, we can state \hyperlink{lie-tg-II-en-Kap-4-Satz-13}{Proposition~13}, \hyperlink{lie-tg-II-en-S-96}{p.~96}, as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{4}{19}\textit{A system of $n + 1$ independent equations}
\[
F_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = a_1, \dots, F_{n+1}(z, x_1, \dots, x_n, p_1, \dots, p_n) = a_{n+1}
\]
\textit{represents an element-$M_n$ for all values of the parameters $a_1, \dots, a_{n+1}$ if and only if $F_1, \dots, F_{n+1}$ satisfy an identity of the form}
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = \lambda_1 dF_1 + \cdots + \lambda_{n+1} dF_{n+1},
\]
\textit{or, what comes to the same thing, if all the expressions $[F_i F_\kappa]$ vanish identically.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{31}

To make the concept of an element manifold as accessible as possible, we will show that the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ can itself be given a conceptual interpretation.

Let us consider any family of $\infty^1$ elements, not necessarily an element-$M_1$, and suppose it is represented analytically by giving $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ as functions of a parameter $t$:
\hypertarget{lie-tg-II-en-Kap-4-Eq-31}{}
\begin{gather}
\tag{31}
z = \gamma(t), \quad x_i = \alpha_i(t), \quad p_i = \beta_i(t) \\
\range{i = 1 \cdots n}. \notag
\end{gather}

From the $\infty^1$ elements of this family we pick out any one, say the one with parameter $t = t^0$, the element $z^0,\allowbreak{} x_1{}^0, \dots, x_n{}^0,\allowbreak{} p_1{}^0, \dots, p_n{}^0$, and assume only that for $t = t^0$ the\Sic{2-K030} $2n + 1$ differential quotients
\[
\frac{d\gamma}{dt}, \quad \frac{d\alpha_i}{dt}, \quad \frac{d\beta_i}{dt} \range{i = 1 \cdots n}
\]
do not all vanish. To the infinitely close value $t^0 + \Delta t$ of the parameter $t$ there then corresponds a certain infinitely close element $z^0 + \Delta z,\allowbreak{} x_1{}^0 + \Delta x_1,\allowbreak{} \allowbreak{}\dots, p_n{}^0 + \Delta p_n$ of our family.

In general, the point $z^0 + \Delta z,\allowbreak{} x_1{}^0 + \Delta x_1,\allowbreak{} \allowbreak{}\dots, x_n{}^0 + \Delta x_n$ of the element with parameter $t^0 + \Delta t$ departs from the $n$-times extended plane
\[
\mathfrak{z} - z^0 - p_1{}^0(\mathfrak{x}_1 - x_1{}^0) - \cdots - p_n{}^0(\mathfrak{x}_n - x_n{}^0) = 0
\]
of the element $z^0,\allowbreak{} x_1{}^0, \dots, p_n{}^0$ by a quantity of the same order as $\Delta t$, for the expression
\hypertarget{lie-tg-II-en-Kap-4-Eq-32}{}
\begin{equation}
\tag{32}
\Delta z - p_1{}^0 \Delta x_1 - \cdots - p_n{}^0 \Delta x_n,
\end{equation}
\Folio{108}{Chapter 4}{lie-II-contents}{\PrintNumber{108}{108}} which can serve as a measure of this departure, is in general of the same order as $\Delta t$. But for particular values of $t^0$ it may also happen that the expression \hyperlink{lie-tg-II-en-Kap-4-Eq-32}{(32)} is an infinitesimal of higher order than $\Delta t$. In this case we say that the element $z^0 + \Delta z,\allowbreak{} x_1{}^0 + \Delta x_1,\allowbreak{} \allowbreak{}\dots, p_n{}^0 + \Delta p_n$ \textit{is in united position} with the element $z^0,\allowbreak{} x_1{}^0, \dots, p_n{}^0$.

This definition can be made more precise as follows:

\textit{In a family of $\infty^1$ elements}
\begin{gather}
\tag{31}
z = \gamma(t), \quad x_i = \alpha_i(t), \quad p_i = \beta_i(t) \\
\range{i = 1 \cdots n} \notag,
\end{gather}
\textit{the element $t^0$ is in united position with the infinitely close element $t^0 + \Delta t$ if the expression}
\[
\frac{dz}{dt} - p_1 \frac{dx_1}{dt} - \cdots - p_n \frac{dx_n}{dt}
\]
\textit{vanishes for $t = t^0$ without all the $2n + 1$ differential quotients}
\[
\frac{dz}{dt}, \quad \frac{dx_1}{dt}, \dots, \frac{dx_n}{dt}, \quad \frac{dp_1}{dt}, \dots, \frac{dp_n}{dt}
\]
\textit{taking the value zero for $t = t^0$.}\EDNote{fn31}{108}{*)}{\textsc{Lie}, Göttinger Nachrichten, October 1872; Verhandlungen der Ges. d. W. zu Christiania 1874; Math. Ann. vol.~IX.}

For the family of $\infty^1$ elements \hyperlink{lie-tg-II-en-Kap-4-Eq-31}{(31)} to form an element-$M_1$, it is necessary and sufficient that the expression
\[
\frac{dz}{dt} - p_1 \frac{dx_1}{dt} - \cdots - p_n \frac{dx_n}{dt}
\]
vanish for every value of $t$. We can therefore also define an \textit{element}-$M_1$ as \textit{a family of $\infty^1$ elements} \textit{in which each element is in united position with the infinitely close one.}

Finally, if we have any element-$M_l$ and choose from it, by any rule, a family of $\infty^1$ elements $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, then any two infinitely close elements of this family are always in united position, and obviously it is just this property that characterizes the element manifold as such. We can therefore now give the following definition:

\textit{An element manifold of the space $z, x_1, \dots, x_n$ is a family of elements of that space in which each element is in united position with every infinitely close element.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{32}

We defined the element $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ as the point $z, x_1, \dots, x_n$ together with the $n$-times extended plane through it \Folio{109}{Chapter 4}{lie-II-contents}{\PrintNumber{109}{109}}
\[
\mathfrak{z} - z - p_1(\mathfrak{x}_1 - x_1) - \cdots - p_n(\mathfrak{x}_n - x_n) = 0;
\]
we already noted, however, that the element coordinates $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ have certain drawbacks. Strictly speaking, we must call any figure that consists of a point and an $n$-times extended plane through it an element; but our element coordinates by no means represent all such elements. They fail for all elements whose $n$-times extended plane has the form
\[
\bar{p}_1(\mathfrak{x}_1 - x_1) + \cdots + \bar{p}_n(\mathfrak{x}_n - x_n) = 0.
\]

This defect is easy to remedy. The quantities $p_1, \dots, p_n$ are, after all, nothing more than plane coordinates in the bundle of the $\infty^{n}$\Sic{2-K031} $n$-times extended planes that pass through an arbitrarily chosen point $z, x_1, \dots, x_n$, and these plane coordinates do not represent all the $n$-times extended planes through the point $z, x_1, \dots, x_n$. To get all these planes, we need only replace $p_1, \dots, p_n$ with a system of $n + 1$ homogeneous plane coordinates $q_1, \dots, q_{n+1}$ by making the substitution
\[
p_1 = - \frac{q_1}{q_{n+1}}, \dots, p_n = - \frac{q_n}{q_{n+1}}.
\]
The $n$-times extended plane of any element with point $z, x_1, \dots, x_n$ then has the equation
\[
q_{n+1}(\mathfrak{z} - z) + q_1(\mathfrak{x}_1 - x_1) + \cdots + q_n(\mathfrak{x}_n - x_n) = 0.
\]
Now the $n + 1$ point coordinates $z, x_1, \dots, x_n$ are on an entirely equal footing. There is therefore no longer any reason to single out one of these point coordinates, namely $z$, in the notation; so we also set
\[
x_1 = y_1, \dots, x_n = y_n, \, z = y_{n+1}
\]
and can now put it as follows:

\textit{An element of the $(n + 1)$-times extended space $y_1, \dots, y_{n+1}$ is any figure in which a point $y_1, \dots, y_{n+1}$ and an $n$-times extended plane through it}
\[
q_1(\mathfrak{y}_1 - y_1) + \cdots + q_{n+1}(\mathfrak{y}_{n+1} - y_{n+1}) = 0 
\]
\textit{are taken together.}

We call the quantities $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ \textit{homogeneous element coordinates}\deutsch{homogene Elementcoordinaten}, as opposed to the nonhomogeneous element coordinates $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$.

Incidentally, as we indicated earlier (\hyperlink{lie-tg-II-en-S-85}{p.~85} f.), there is another way to arrive at these homogeneous element coordinates.

Of the $\infty^{2n+1}$ elements of the space $z, x_1, \dots, x_n$, we consider only the $\infty^{2n}$ that satisfy the equation $z = 0$.

If $z = 0,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ is any one of these $\infty^{2n}$ elements and $\lambda$ denotes an arbitrary parameter, then the equation
\[
\mathfrak{z} - \lambda p_1(\mathfrak{x}_1 - x_1) - \cdots - \lambda p_n(\mathfrak{x}_n - x_n) = 0
\]
represents \Folio{110}{Chapter 4}{lie-II-contents}{\PrintNumber{110}{110}} the $\infty^1$ $n$-times extended planes of the $\infty^1$ elements $z = 0,\allowbreak{} x_1, \dots, x_n,\allowbreak{} \lambda p_1,\allowbreak{} \dots,\allowbreak{} \lambda p_n$. All these $\infty^1$ planes pass through the $(n - 1)$-times extended plane
\[
\mathfrak{z} = 0, \quad p_1(\mathfrak{x}_1 - x_1) + \cdots + p_n(\mathfrak{x}_n - x_n) = 0
\]
of the $n$-times extended space $z = 0$.

We thus see that \textit{the $\infty^{2n}$ elements $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the equation $z = 0$ arrange themselves in $\infty^{2n-1}$ pencils of $\infty^1$ each, in such a way that the $\infty^1$ elements of each pencil pass through one definite element among the $\infty^{2n-1}$ elements of the $n$-times extended space $z = 0$.}

Now consider any element-$M_n$ of the space $z, x_1, \dots, x_n$ that satisfies the equation $z = 0$. By the arguments of \hyperlink{lie-tg-II-en-Par-22}{\S~22}, \hyperlink{lie-tg-II-en-S-83}{p.~83} f., it is represented by $n + 1$ equations of the form
\[
z = 0, \quad F_i\!\left(x_1, \dots, x_n, \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}\right) = 0 \range{i = 1 \cdots n}.
\]
Consequently its $\infty^n$ elements $z, x, p$ likewise arrange themselves in families of $\infty^1$ elements each, with the elements of each family passing through an element of the $n$-times extended space $z = 0$. The $\infty^{n-1}$ elements of the space $z = 0$ thus defined by the element-$M_n$ $z = 0,\allowbreak{} F_1 = 0,\allowbreak{} \allowbreak{}\dots, F_n = 0$ of the space $z, x_1, \dots, x_n$ themselves form an element-$M_{n-1}$ of the $n$-times extended space.

What this means is that we can take the quantities $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ as coordinates of the elements of the $n$-times extended space $x_1, \dots, x_n$. The element coordinates so defined are plainly nothing other than the \textit{homogeneous} element coordinates discussed above.

Finally, we will state the earlier \hyperlink{lie-tg-II-en-Kap-4-Satz-19}{Proposition~19}, \hyperlink{lie-tg-II-en-S-107}{p.~107}, in the form it takes when we use homogeneous element coordinates:

\textit{If $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ are homogeneous element coordinates of the $n$-times extended space $x_1, \dots, x_n$, then a system of equations of the form}
\[
X_1(x_1, \dots, x_n, p_1, \dots, p_n) = a_1, \dots, X_n(x_1, \dots, x_n, p_1, \dots, p_n) = a_n
\]
\textit{represents an element-$M_{n-1}$ of this space for all values of the parameters $a_1, \dots, a_n$ if and only if all the $(X_i X_\kappa)$ vanish identically and $X_1, \dots, X_n$ are independent functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that are homogeneous of order zero in the $p$.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{33}

A partial differential equation of first order
\[
F(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0
\]
of the space $z, x_1, \dots, x_n$ singles out a family of $\infty^{2n}$ from the $\infty^{2n+1}$ elements of this space. We can therefore now state the problem of integrating this equation as follows:

\textit{We are to find all element-$M_n$'s whose elements satisfy the equation $F = 0$, or, more briefly, all element-$M_n$'s of the equation $F = 0$.}

\leavevmode \Folio{111}{Chapter 4}{lie-II-contents}{\PrintNumber{111}{111}} \textit{To find a complete solution of the equation $F = 0$ means nothing more than arranging the $\infty^{2n}$ elements of the equation in a family of $\infty^n$ element-$M_n$'s in any way that makes the totality\deutsch{Inbegriff} of the elements of these $\infty^n$ element-$M_n$'s coincide with the totality of the $\infty^{2n}$ elements of $F = 0$.}\EDNote{fn32}{111}{*)}{Lie, Göttinger Nachrichten, October 1872; cf. also the Verhandlungen der Ges. d. W. zu Christiania 1871.}

In general, all the element-$M_n$'s of an equation $F = 0$ can be found only by integration; by contrast, the element-$M_{n-1}$'s of any equation $F = 0$ can be given without integration. Just take any element-$M_n$ that does not satisfy the equation $F = 0$ in question and find all the elements it contains that satisfy $F = 0$; the elements so defined always form an element-$M_{n-1}$ of $F = 0$. By choosing that element-$M_n$ in all possible ways, we get \textit{all} the element-$M_{n-1}$'s of $F = 0$.

If several equations
\[
F_1(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0, \dots, F_q(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0
\]
among $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ are given, we may pose the problem of adding, in the most general way, $n + 1 - q$ equations $\Phi_{q+1}(z,\allowbreak{} x,\allowbreak{} p) = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1}(z,\allowbreak{} x,\allowbreak{} p) = 0$ such that the resulting system of equations
\[
F_1 = 0, \dots, F_q = 0, \qquad \Phi_{q+1} = 0, \dots, \Phi_{n+1} = 0
\]
satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$.

The case where only \textit{two} equations are given and one of them is $z = 0$ is especially important. Now, since we know that every $(n + 1)$-term system of equations satisfying the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ and embracing the equation $z = 0$ can be put in the form
\[
z = 0, \quad F_i\!\left(x_1, \dots, x_n, \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}\right) = 0 \range{i = 1 \cdots n},
\]
we are naturally led to pose the following problem:

\textit{Given two equations of the form}
\[
z = 0, \quad F\!\left(x_1, \dots, x_n, \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}\right) = 0,
\]
\textit{we are to add, in the most general way, $n - 1$ equations}
\[
\Phi_1\!\left(x_1, \dots, x_n, \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}\right) = 0, \dots, \Phi_{n-1}\!\left(x_1, \dots, x_n, \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}\right) = 0
\]
\textit{such that} \Folio{112}{Chapter 4}{lie-II-contents}{\PrintNumber{112}{112}}
\[
z = 0, \quad F = 0, \quad \Phi_1 = 0, \dots, \Phi_{n-1} = 0
\]
\textit{is an $(n + 1)$-term system of equations that satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$.}

This problem can obviously be put more simply as follows:

\textit{We are given \emph{one} equation of the form}
\hypertarget{lie-tg-II-en-Kap-4-Eq-32-2}{}
\begin{equation}\tag{32}
F\!\left(y_1, \dots, y_n, \frac{q_1}{q_n}, \dots, \frac{q_{n-1}}{q_n}\right) = 0
\end{equation}
\textit{in the $2n$ variables $y_1, \dots, y_n,\allowbreak{} q_1, \dots, q_n$, and are to add, in the most general way, $n - 1$ equations}
\[
\Phi_1\!\left(y_1, \dots, y_n, \frac{q_1}{q_n}, \dots, \frac{q_{n-1}}{q_n}\right) = 0, \dots, \Phi_{n-1}\!\left(y_1, \dots, y_n, \frac{q_1}{q_n}, \dots, \frac{q_{n-1}}{q_n}\right) = 0
\]
\textit{so as to form an $n$-term system of equations that satisfies the Pfaffian equation $q_1 dy_1 + \cdots + q_n dy_n = 0$.}

It is of the greatest importance that this last problem is essentially just another way of stating the problem of integrating a certain partial differential equation of first order in $n$ variables $z,\allowbreak{} x_1, \dots, x_{n-1}$.

Indeed, let
\hypertarget{lie-tg-II-en-Kap-4-Eq-33}{}
\begin{gather}
F\!\left(y_1, \dots, y_n, \frac{q_1}{q_n}, \dots, \frac{q_{n-1}}{q_n}\right) = 0, \quad \Phi_i\!\left(y_1, \dots, y_n, \frac{q_1}{q_n}, \dots, \frac{q_{n-1}}{q_n}\right) = 0 \tag{33} \\
\range{i = 1 \cdots n - 1} \notag
\end{gather}
be an $n$-term system of equations that satisfies the Pfaffian equation $q_1 dy_1 + \cdots + q_n dy_n = 0$, or, to speak by analogy with the usage introduced on \hyperlink{lie-tg-II-en-S-101}{p.~101}, let \hyperlink{lie-tg-II-en-Kap-4-Eq-33}{(33)} be a \textit{solution} of equation \hyperlink{lie-tg-II-en-Kap-4-Eq-32-2}{(32)}.

If we now set
\[
y_n = z, \quad y_1 = x_1, \dots, y_{n-1} = x_{n-1}, \quad \frac{q_1}{q_n} = - p_1, \dots, \frac{q_{n-1}}{q_n} = - p_{n-1},
\]
then from \hyperlink{lie-tg-II-en-Kap-4-Eq-32-2}{(32)} we get the equation
\hypertarget{lie-tg-II-en-Kap-4-Eq-32p}{}
\begin{equation}\tag{$32'$}
F(x_1, \dots, x_{n-1}, z, - p_1, \dots, - p_{n-1}) = 0
\end{equation}
and from \hyperlink{lie-tg-II-en-Kap-4-Eq-33}{(33)} the system of equations
\hypertarget{lie-tg-II-en-Kap-4-Eq-33p}{}
\begin{equation}\tag{$33'$}
\left\{\begin{gathered}
F(x_1, \dots, x_{n-1}, z, - p_1, \dots, - p_{n-1}) = 0, \\
\Phi_i(x_1, \dots, x_{n-1}, z, - p_1, \dots, - p_{n-1}) = 0 \\
\range{i = 1 \cdots n - 1}.
\end{gathered}\right.
\end{equation}
The latter satisfies the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_{n-1} dx_{n-1} = 0
\]
and embraces equation \hyperlink{lie-tg-II-en-Kap-4-Eq-32p}{$(32')$}, so by \hyperlink{lie-tg-II-en-S-101}{p.~101} it represents a solution of \hyperlink{lie-tg-II-en-Kap-4-Eq-32p}{$(32')$}.

\leavevmode \Folio{113}{Chapter 4}{lie-II-contents}{\PrintNumber{113}{113}} Conversely, if in an $n$-term system of equations representing a solution of \hyperlink{lie-tg-II-en-Kap-4-Eq-32p}{$(32')$} we make the substitution
\[
z = y_n, \quad x_1 = y_1, \dots, x_{n-1} = y_{n-1}, \quad p_1 = - \frac{q_1}{q_n}, \dots, p_{n-1} = - \frac{q_{n-1}}{q_n},
\]
we obviously get a system of equations representing a solution of \hyperlink{lie-tg-II-en-Kap-4-Eq-32-2}{(32)}.

\begin{kleindruck}

All this is clear from the concepts as well.\EDNote{fn33}{113}{*)}{The arguments in the text explain and complete a reformulation, due to Jacobi, of the problem of integrating the general equation
\[
F(x_1, \dots, x_n, z, p_1, \dots, p_n) = 0.
\]
Cf. the Verhandlungen der Ges. d. W. zu Christiania 1873 and 1874.}

The equation
\[
F\!\left(y_1, \dots, y_n, \frac{q_1}{q_n}, \dots, \frac{q_{n-1}}{q_n}\right) = 0
\]
determines a family of $\infty^{2n-2}$ elements of the $n$-times extended space. The problem now is to find all the element-$M_{n-1}$'s contained in this family of $\infty^{2n-2}$ elements. We can state the problem analytically either in homogeneous element coordinates $y_1, \dots, y_n,\allowbreak{} q_1, \dots, q_n$ or in nonhomogeneous element coordinates $z,\allowbreak{} x_1, \dots, x_{n-1},\allowbreak{} p_1, \dots, p_{n-1}$. Naturally, these two analytic formulations are essentially equivalent; there is only one small difference, which comes from the difference between homogeneous and nonhomogeneous element coordinates. If we solve the problem in homogeneous element coordinates, we can very well find element-$M_{n-1}$'s that satisfy the equation $q_n = 0$ too; but if we solve it in nonhomogeneous element coordinates, all such element-$M_{n-1}$'s are lost, because the nonhomogeneous element coordinates cannot be used for them.

\end{kleindruck}

Let us illustrate the preceding considerations with an example as well.

An equation of the form
\[
F\!\left(x, y, \frac{p}{q}\right) = 0
\]
determines a family of $\infty^4$ elements of the space $z, x, y$. Among these $\infty^4$ elements there are $\infty^3$ that satisfy the equation $z = 0$. We see at once that the $\infty^3$ elements of the space $z, x, y$ defined in this way fall into $\infty^2$ families of $\infty^1$ each, with all $\infty^1$ elements of any such family passing through one line element of the plane $z = 0$. Thus the equation
\[
F\!\left(x, y, \frac{p}{q}\right) = 0
\]
singles out \Folio{114}{Chapter 5}{lie-II-contents}{\PrintNumber{114}{114}} $\infty^2$ line elements of the plane $z = 0$. In the nonhomogeneous line element coordinates $x, y, y'$, these $\infty^2$ line elements are represented by the equation
\hypertarget{lie-tg-II-en-Kap-4-Eq-34}{}
\begin{equation}\tag{34}
F(x, y, - y') = 0,
\end{equation}
which can be viewed as an ordinary differential equation of first order in the plane $x, y$.

The problem of finding all element-$M_1$'s of equation \hyperlink{lie-tg-II-en-Kap-4-Eq-34}{(34)} is obviously equivalent to the problem of finding all element-$M_2$'s of the space $z, x, y$ that satisfy the two equations
\[
z = 0, \quad F\!\left(x, y, \frac{p}{q}\right) = 0.
\]

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{5}{Contact Transformations in Any Number of Variables.}{Chapter 5. Contact Transformations in Any Number of Variables.}

If a transformation
\hypertarget{lie-tg-II-en-Kap-5-Eq-1}{}
\begin{equation}\tag{1}
\left\{\begin{gathered}
z' = Z(z, x_1, \dots, x_n, p_1, \dots, p_n), \quad x_i' = X_i(z, x_1, \dots, x_n, p_1, \dots, p_n) \\
p_i' = P_i(z, x_1, \dots, x_n, p_1, \dots, p_n) \\
\range{i = 1 \cdots n}
\end{gathered}\right.
\end{equation}
in the $2n + 1$ variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ leaves the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
invariant, it is called a \textit{contact transformation of the $(n + 1)$-times extended space $z, x_1, \dots, x_n$.}\EDNote{fn34}{114}{*)}{The definition of the concept of a \textit{contact transformation} given in the text was set out in the paper ``Zur analytischen Theorie der Berührungstransformationen'' by \textsc{Sophus Lie}, Verhandlungen der Ges. d. W. zu Christiania, June 1873; cf. the same Verhandlungen for 1871 and 1872, and Göttinger Nachrichten, October 1872. The propositions on contact transformations developed in the present chapter are also found in the first paper mentioned. To be sure, as the text mentions, several mathematicians, especially Euler, Ampère, and Jacobi, had used such transformations before then; \textit{but none of them gave an actual definition, let alone a systematic theory of contact transformations.}}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{34}

The transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-1}{(1)} is a contact transformation if and only if the $2n + 1$ functions $Z,\allowbreak{} X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ identically satisfy a relation of the form
\hypertarget{lie-tg-II-en-Kap-5-Eq-2}{}
\begin{equation}\tag{2}
dZ - P_1 dX_1 - \cdots - P_n dX_n = \rho (dz - p_1 dx_1 - \cdots - p_n dx_n),
\end{equation}
\Folio{115}{Chapter 5}{lie-II-contents}{\PrintNumber{115}{115}} where $\rho$ denotes a certain function of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$.

It is easy to see that the function $\rho$ can never vanish identically here. For if $\rho \equiv 0$, identity \hyperlink{lie-tg-II-en-Kap-5-Eq-2}{(2)} would split into the following $2n + 1$ identities:
\hypertarget{lie-tg-II-en-Kap-5-Eq-2p}{}
\begin{gather}
\left\{\begin{aligned}
\frac{\partial Z}{\partial z} - P_1 \frac{\partial X_1}{\partial z} - \cdots - P_n \frac{\partial X_n}{\partial z} &= 0 \\
\frac{\partial Z}{\partial x_i} - P_1 \frac{\partial X_1}{\partial x_i} - \cdots - P_n \frac{\partial X_n}{\partial x_i} &= 0 \\
\frac{\partial Z}{\partial p_i} - P_1 \frac{\partial X_1}{\partial p_i} - \cdots - P_n \frac{\partial X_n}{\partial p_i} &= 0
\end{aligned}\right. \tag{$2'$} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
so that all the $(n + 1) \times (n + 1)$ determinants of the matrix
\[
\begin{vmatrix}
\frac{\partial Z}{\partial z} & \frac{\partial Z}{\partial x_1} & \cdot & \cdot & \frac{\partial Z}{\partial x_n} & \frac{\partial Z}{\partial p_1} & \cdot & \cdot & \frac{\partial Z}{\partial p_n} \\[6pt]
\frac{\partial X_1}{\partial z} & \frac{\partial X_1}{\partial x_1} & \cdot & \cdot & \frac{\partial X_1}{\partial x_n} & \frac{\partial X_1}{\partial p_1} & \cdot & \cdot & \frac{\partial X_1}{\partial p_n} \\[4pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\frac{\partial X_n}{\partial z} & \frac{\partial X_n}{\partial x_1} & \cdot & \cdot & \frac{\partial X_n}{\partial x_n} & \frac{\partial X_n}{\partial p_1} & \cdot & \cdot & \frac{\partial X_n}{\partial p_n}
\end{vmatrix}
\]
would vanish identically, and the functions $Z, X_1, \dots, X_n$ would therefore not be independent at all. But that is ruled out, since \hyperlink{lie-tg-II-en-Kap-5-Eq-1}{(1)} is supposed to be a transformation.

A very simple and especially important contact transformation is
\hypertarget{lie-tg-II-en-Kap-5-Eq-3}{}
\begin{equation}\tag{3}
\left\{\begin{gathered}
z' = z - x_1 p_1 - \cdots - x_q p_q \\
x_1' = p_1, \dots, x_q' = p_q, \quad x_{q+1}' = x_{q+1}, \dots, x_n' = x_n \\
p_1' = - x_1, \dots, p_q' = - x_q, \quad p_{q+1}' = p_{q+1}, \dots, p_n' = p_n,
\end{gathered}\right.
\end{equation}
where $q$ is any one of the numbers $1, 2, \dots, n$. In checking that this transformation satisfies the general defining equation \hyperlink{lie-tg-II-en-Kap-5-Eq-2}{(2)} of a contact transformation, we see at the same time that the quantity $\rho$ has the value $1$. Transformations of this form for the case $q = 1$ occur as early as Euler; the case $n = 2$, $q = 2$\Sic{2-R2.12} is known as the ``Legendre transformation''; the case $n = 2$, $q = 1$ is found in Ampère.

If $\alpha_1, \dots, \alpha_n$ denotes any ordering of the numbers $1, 2, \dots, n$, then obviously the equations \Folio{116}{Chapter 5}{lie-II-contents}{\PrintNumber{116}{116}}
\hypertarget{lie-tg-II-en-Kap-5-Eq-3p}{}
\begin{equation}
\tag{3$'$}
\left\{\begin{gathered}
z' = z - x_{\alpha_1} p_{\alpha_1} - \cdots - x_{\alpha_q} p_{\alpha_q} \\
x'_{\alpha_1} = p_{\alpha_1}, \dots, x'_{\alpha_q} = p_{\alpha_q},\ x'_{\alpha_{q+1}} = x_{\alpha_{q+1}}, \dots, x'_{\alpha_n} = x_{\alpha_n} \\
p'_{\alpha_1} = - x_{\alpha_1}, \dots, p'_{\alpha_q} = - x_{\alpha_q},\ p'_{\alpha_{q+1}} = p_{\alpha_{q+1}}, \dots, p'_{\alpha_n} = p_{\alpha_n}
\end{gathered}\right.
\end{equation}
also always represent a contact transformation. This contact transformation is somewhat more general than \hyperlink{lie-tg-II-en-Kap-5-Eq-3}{(3)} in form, though not in substance; we will give a noteworthy application of it here.

By \hyperlink{lie-tg-II-en-Thm-9}{Theorem~9}, \hyperlink{lie-tg-II-en-S-82}{p.~82}, every $(n + 1)$-term system of equations that satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ can be put in the form
\hypertarget{lie-tg-II-en-Kap-5-Eq-4}{}
\begin{equation}
\tag{4}
\left\{\begin{gathered}
z - x_{\alpha_1} p_{\alpha_1} - \cdots - x_{\alpha_q} p_{\alpha_q} = W(p_{\alpha_1}, \dots, p_{\alpha_q},\ x_{\alpha_{q+1}}, \dots, x_{\alpha_n}) \\
x_{\alpha_1} = - \frac{\partial W}{\partial p_{\alpha_1}}, \dots, x_{\alpha_q} = - \frac{\partial W}{\partial p_{\alpha_q}} \\
p_{\alpha_{q+1}} = \frac{\partial W}{\partial x_{\alpha_{q+1}}}, \dots, p_{\alpha_n} = \frac{\partial W}{\partial x_{\alpha_n}}
\end{gathered}\right.
\end{equation}
by solving its equations. Now if we apply the contact transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-3p}{(3$'$)} to \hyperlink{lie-tg-II-en-Kap-5-Eq-4}{(4)}, we get the system of equations
\[
z' = W(x'_{\alpha_1}, \dots, x'_{\alpha_n}), \quad p'_1 = \frac{\partial W}{\partial x'_1}, \dots, p'_n = \frac{\partial W}{\partial x'_n}
\]
in $z'$, $x'$, and $p'$, which in turn satisfies the Pfaffian equation $dz' - p'_1 dx'_1 - \cdots - p'_n dx'_n = 0$. This proves that by a suitable contact transformation of the form \hyperlink{lie-tg-II-en-Kap-5-Eq-3p}{(3$'$)} we can transfer any $(n + 1)$-term system of equations that satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ to a system that reads as follows in solved form:\PrintNote{fn35}{116\,*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, November 1874.}
\[
z' - F(x'_1, \dots, x'_n) = 0, \quad p'_1 - \frac{\partial F}{\partial x'_1} = 0, \dots, p'_n - \frac{\partial F}{\partial x'_n} = 0.\text{\EDMark{fn35}{*)}}.
\]

We can also check by a short calculation that every bracket expression $[F\Phi]_{zxp}$ takes the form
\[
[F\Phi]_{zxp} = [F\Phi]_{z'x'p'}
\]
under the transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-3p}{(3$'$)}. This observation could be used to shorten the arguments of \hyperlink{lie-tg-II-en-Par-25}{\S\S~25} and 26 of the preceding chapter.

As a second example of a contact transformation we give
\hypertarget{lie-tg-II-en-Kap-5-Eq-5}{}
\begin{equation}
\tag{5}
\begin{gathered}
\left\{\begin{gathered}
z' = z - \frac{a}{\sqrt{1 + p_1^2 + \cdots + p_n^2}} \\
x'_i = x_i + \frac{a p_i}{\sqrt{1 + p_1^2 + \cdots + p_n^2}}, \quad p'_i = p_i
\end{gathered}\right. \\
\range{i = 1 \cdots n};
\end{gathered}
\end{equation}
here too $\rho$ has the value 1.

\leavevmode \Folio{117}{Chapter 5}{lie-II-contents}{\PrintNumber{117}{117}} If
\begin{equation}
\tag{1}
\begin{gathered}
z' = Z(z,\, x,\, p), \quad x'_i = X_i(z,\, x,\, p), \quad p'_i = P_i(z,\, x,\, p) \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
is any contact transformation, then by \hyperlink{lie-tg-II-en-Kap-5-Eq-1}{(1)}, as we know, a relation of the form
\hypertarget{lie-tg-II-en-Kap-5-Eq-6}{}
\begin{equation}
\tag{6}
dz' - p'_1 dx'_1 - \cdots - p'_n dx'_n = \rho(z,\, x,\, p) \cdot (dz - p_1 dx_1 - \cdots - p_n dx_n)
\end{equation}
holds, where the function $\rho$ does not vanish identically. It follows at once that the inverse transformation
\[
\begin{gathered}
z = \overline{Z}(z',\, x',\, p'), \quad x_i = \overline{X}_i(z',\, x',\, p'), \quad p_i = \overline{P}_i(z',\, x',\, p') \\
\range{i = 1 \cdots n}
\end{gathered}
\]
of \hyperlink{lie-tg-II-en-Kap-5-Eq-1}{(1)}, which we get by solving \hyperlink{lie-tg-II-en-Kap-5-Eq-1}{(1)} with respect to $z$, $x$, and $p$, is also a contact transformation.

If, on the other hand, we first execute the contact transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-1}{(1)} and then any second contact transformation
\hypertarget{lie-tg-II-en-Kap-5-Eq-1p}{}
\begin{equation}
\tag{1$'$}
\begin{gathered}
z'' = \mathsf{Z}(z',\, x',\, p'), \quad x''_i = \Xi_i(z',\, x',\, p'), \quad p''_i = \Pi_i(z',\, x',\, p') \\
\range{i = 1 \cdots n},
\end{gathered}
\end{equation}
the resulting transformation
\hypertarget{lie-tg-II-en-Kap-5-Eq-1pp}{}
\begin{equation}
\tag{1$''$}
\begin{gathered}
z'' = \mathsf{Z}(Z,\, X,\, P), \quad x''_i = \Xi_i(Z,\, X,\, P), \quad p''_i = \Pi_i(Z,\, X,\, P) \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
is always a contact transformation again.

Indeed, by \hyperlink{lie-tg-II-en-Kap-5-Eq-1}{(1)} a relation of the form \hyperlink{lie-tg-II-en-Kap-5-Eq-6}{(6)} holds, and by \hyperlink{lie-tg-II-en-Kap-5-Eq-1p}{(1$'$)} a relation of the similar form
\hypertarget{lie-tg-II-en-Kap-5-Eq-6p}{}
\begin{equation}
\tag{6$'$}
\left\{\begin{gathered}
dz'' - p''_1 dx''_1 - \cdots - p''_n dx''_n = \\
= \sigma(z',\, x',\, p') \cdot (dz' - p'_1 dx'_1 - \cdots - p'_n dx'_n)
\end{gathered}\right.
\end{equation}
holds. Hence, by equations \hyperlink{lie-tg-II-en-Kap-5-Eq-1pp}{(1$''$)}, which follow from \hyperlink{lie-tg-II-en-Kap-5-Eq-1}{(1)} and \hyperlink{lie-tg-II-en-Kap-5-Eq-1p}{(1$'$)} by eliminating $z'$, $x'$, and $p'$, a relation of the form
\[
\left\{\begin{gathered}
dz'' - p''_1 dx''_1 - \cdots - p''_n dx''_n = \\
= \rho(z,\, x,\, p) \cdot \sigma(Z,\, X,\, P)\,(dz - p_1 dx_1 - \cdots - p_n dx_n)
\end{gathered}\right.
\]
holds. So \hyperlink{lie-tg-II-en-Kap-5-Eq-1pp}{(1$''$)} really is a contact transformation.

We thus have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{1}\textit{The contact transformations of the $(n + 1)$-times extended space $z,\, x_1, \dots, x_n$ pair off as inverses; on the other hand, if we execute any two contact transformations of this space one after the other, we always get another contact transformation.}

If we take the concept ``infinite continuous group'', introduced in the introduction to the first volume, as known, we can \Folio{118}{Chapter 5}{lie-II-contents}{\PrintNumber{118}{118}} say that \textit{all contact transformations in the variables $z,\, x_1, \dots, x_n$, $p_1, \dots, p_n$ form an infinite continuous transformation group.}

If the equations
\[
z' = Z(z,\, x,\, p), \quad x'_{\kappa} = X_{\kappa}(z,\, x,\, p), \quad p'_{\kappa} = P_{\kappa}(z,\, x,\, p)
\]
determine one contact transformation and the equations
\[
z' = A(\mathfrak{z},\, \mathfrak{x},\, \mathfrak{p}), \quad x'_{\kappa} = B_{\kappa}(\mathfrak{z},\, \mathfrak{x},\, \mathfrak{p}), \quad p'_{\kappa} = C_{\kappa}(\mathfrak{z},\, \mathfrak{x},\, \mathfrak{p})
\]
a second, then the equations
\[
Z(z,\, x,\, p) = A(\mathfrak{z},\, \mathfrak{x},\, \mathfrak{p}), \quad X_{\kappa} = B_{\kappa}, \quad P_{\kappa} = C_{\kappa}
\]
determine a contact transformation between the variables $z$, $x$, $p$ and $\mathfrak{z}$, $\mathfrak{x}$, $\mathfrak{p}$. For under our assumptions identities of the form
\begin{align*}
dz' - p'_1 dx'_1 - \cdots - p'_n dx'_n &= \rho (dz - p_1 dx_1 - \cdots - p_n dx_n) \\
dz' - p'_1 dx'_1 - \cdots - p'_n dx'_n &= \sigma (d\mathfrak{z} - \mathfrak{p}_1 d\mathfrak{x}_1 - \cdots - \mathfrak{p}_n d\mathfrak{x}_n)
\end{align*}
hold, and so does one of the form
\[
d\mathfrak{z} - \mathfrak{p}_1 d\mathfrak{x}_1 - \cdots - \mathfrak{p}_n d\mathfrak{x}_n = w(z,\, x,\, p) \cdot (dz - p_1 dx_1 - \cdots - p_n dx_n).
\]

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{35}

Let us now be given any functions $Z,\,\allowbreak{} X_1, \dots, X_n,\,\allowbreak{} P_1, \dots, P_n$ satisfying an identity of the form
\begin{equation}
\tag{2}
dZ - P_1 dX_1 - \cdots - P_n dX_n = \rho (dz - p_1 dx_1 - \cdots - p_n dx_n)
\end{equation}
with nonvanishing $\rho$. We will derive certain differential relations characteristic of all such systems of functions $Z,\, X_i,\, P_i$.

We can also write identity \hyperlink{lie-tg-II-en-Kap-5-Eq-2}{(2)} as
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = \frac{1}{\rho}\, dZ - \frac{P_1}{\rho}\, dX_1 - \cdots - \frac{P_n}{\rho}\, dX_n,
\]
so by \hyperlink{lie-tg-II-en-Kap-4-Satz-16}{Proposition~16}, \hyperlink{lie-tg-II-en-S-98}{p.~98}, the $n + 1$ functions $Z,\, X_1, \dots, X_n$ must be pairwise in involution. We must have
\hypertarget{lie-tg-II-en-Kap-5-Eq-7}{}
\begin{equation}
\tag{7}
[ZX_i] \equiv 0, \quad [X_i X_{\kappa}] \equiv 0 \qquad \range{i,\, \kappa = 1 \cdots n}.
\end{equation}

On the other hand, we have the identity
\begin{gather*}
dZ - P_1 dX_1 - \cdots - P_n dX_n = d(Z - X_{\alpha_1} P_{\alpha_1} - \cdots - X_{\alpha_q} P_{\alpha_q}) + \\
+ X_{\alpha_1} dP_{\alpha_1} + \cdots + X_{\alpha_q} dP_{\alpha_q} - P_{\alpha_{q+1}} dX_{\alpha_{q+1}} - \cdots - P_{\alpha_n} dX_{\alpha_n},
\end{gather*}
where $\alpha_1, \dots, \alpha_n$, as so often before, denotes any ordering of the numbers $1,\, 2, \dots, n$, and $q$ is any one of these numbers. Substituting this value of $dZ - P_1 dX_1 - \cdots - P_n dX_n$ into identity \hyperlink{lie-tg-II-en-Kap-5-Eq-2}{(2)} \Folio{119}{Chapter 5}{lie-II-contents}{\PrintNumber{119}{119}} and using that same \hyperlink{lie-tg-II-en-Kap-5-Satz-16}{Proposition~16} again, we see that the $n + 1$ functions
\[
Z - X_{\alpha_1} P_{\alpha_1} - \cdots - X_{\alpha_q} P_{\alpha_q}, \quad P_{\alpha_1}, \dots, P_{\alpha_q}, \quad X_{\alpha_{q+1}}, \dots, X_{\alpha_n} \Sic{2-K037} \]
are pairwise in involution. Consequently we have
\hypertarget{lie-tg-II-en-Kap-5-Eq-7p}{}
\begin{equation}
\tag{7$'$}
\begin{gathered}
\left\{\begin{gathered}
\relax [P_i,\, P_{\kappa}] \equiv 0, \quad [P_i,\, X_{\kappa}] \equiv 0 \quad \range{i \neq \kappa} \\
[P_i,\, Z] \equiv P_i [P_i,\, X_i]
\end{gathered}\right. \\
\range{i,\, \kappa = 1 \cdots n}.
\end{gathered}
\end{equation}

Further, the contact transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-5}{(5)} gives the identity
\[
d\left(Z - \frac{a}{\sqrt{S}}\right) - \sum_{i=1}^n\, P_i \cdot d\left(X_i + \frac{a P_i}{\sqrt{S}}\right) = dZ - \sum_{i=1}^n\, P_i dX_i,
\]
where $S$ stands for $1 + P_1^2 + \cdots + P_n^2$. The functions
\[
Z - \frac{a}{\sqrt{S}}, \quad X_1 + \frac{a P_1}{\sqrt{S}}, \dots, X_n + \frac{a P_n}{\sqrt{S}}
\]
must therefore be pairwise in involution. Accordingly, we have
\[
\left[X_i + \frac{a P_i}{\sqrt{S}},\ X_{\kappa} + \frac{a P_{\kappa}}{\sqrt{S}}\right] \equiv 0,
\]
from which it follows that
\[
[P_1,\, X_1] \equiv [P_2,\, X_2] \equiv \cdots \equiv [P_n,\, X_n].
\]

Finally, to find the value of the expression $[P_i,\, X_i]$, we use the fact that the $2n + 3$ functions
\begin{gather*}
z' = Z, \quad x'_1 = X_1, \dots, x'_n = X_n, \quad x'_{n+1} = x_{n+1} \\
p'_1 = P_1, \dots, p'_n = P_n, \quad p'_{n+1} = \rho p_{n+1}
\end{gather*}
of the $2n + 3$ variables $z,\,\allowbreak{} x_1, \dots, x_{n+1},\,\allowbreak{} p_1, \dots, p_{n+1}$ identically satisfy the equation
\[
dz' - \sum_{\nu=1}^{n+1}\, p'_{\nu} dx'_{\nu} = \rho \left(dz - \sum_{\nu=1}^{n+1}\, p_{\nu} dx_{\nu}\right).
\]
For the moment let us set
\[
\sum_{\nu=1}^{n+1} \left\{\frac{\partial \Phi}{\partial p_{\nu}}\left(\frac{\partial \Psi}{\partial x_{\nu}} + p_{\nu}\frac{\partial \Psi}{\partial z}\right) - \frac{\partial \Psi}{\partial p_{\nu}}\left(\frac{\partial \Phi}{\partial x_{\nu}} + p_{\nu}\frac{\partial \Phi}{\partial z}\right)\right\} = [\Phi,\, \Psi]_{n+1}.
\]
Then by what precedes we must have
\[
[P_1,\, X_1]_{n+1} \equiv \cdots \equiv [P_n,\, X_n]_{n+1} \equiv [\rho p_{n+1},\, x_{n+1}]_{n+1}.
\]
Here the rightmost expression simply has the value $\rho$, while $[P_i,\, X_i]_{n+1}$ equals $[P_i,\, X_i]$. So we get
\hypertarget{lie-tg-II-en-Kap-5-Eq-7pp}{}
\begin{equation}
\tag{7$''$}
[P_1,\, X_1] \equiv \cdots \equiv [P_n,\, X_n] \equiv \rho.
\end{equation}

\leavevmode \Folio{120}{Chapter 5}{lie-II-contents}{\PrintNumber{120}{120}} This proves the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{2}\textit{If $Z,\,\allowbreak{} X_1, \dots, X_n,\,\allowbreak{} P_1, \dots, P_n$ are functions of the variables $z,\,\allowbreak{} x_1, \dots, x_n,\,\allowbreak{} p_1, \dots, p_n$ that satisfy an identity of the form}
\begin{equation}
\tag{2}
dZ - P_1 dX_1 - \cdots - P_n dX_n \equiv \rho (dz - p_1 dx_1 - \cdots - p_n dx_n),
\end{equation}
\textit{where $\rho$ denotes a function of $z,\,\allowbreak{} x_1, \dots, x_n,\,\allowbreak{} p_1, \dots, p_n$ that does not vanish identically, then the differential relations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-8}{}
\begin{equation}
\tag{8}
\begin{gathered}
\left\{\begin{gathered}
\relax [Z,\, X_i] = [X_i,\, X_{\kappa}] = [P_i,\, X_{\kappa}] = 0 \qquad \range{i \neq \kappa} \\
[P_i,\, X_i] = \rho, \quad [P_i,\, Z] = \rho P_i
\end{gathered}\right. \\
\range{i,\, \kappa = 1 \cdots n}
\end{gathered} \Sic{2-R2.21} \end{equation}
\textit{all hold identically as well.}

It is easy to supplement this proposition.

From the existence of an identity of the form \hyperlink{lie-tg-II-en-Kap-5-Eq-2}{(2)} with nonvanishing $\rho$, it follows by \hyperlink{lie-tg-II-en-Kap-4-Satz-15}{Proposition~15}, \hyperlink{lie-tg-II-en-S-98}{p.~98}, that the functions $Z,\, X_1, \dots, X_n$ are independent of one another. Now if the functions $P_1, \dots, P_n$ were not independent of one another and of $Z,\, X_1, \dots, X_n$, we could certainly express one of them, say $P_q$, in terms of the others and of $Z,\, X_1, \dots, X_n$:
\[
P_q \equiv \mathsf{X}(P_1, \dots, P_{q-1},\, P_{q+1}, \dots, P_n,\, Z,\, X_1, \dots, X_n).
\]
We would therefore have to have
\[
[P_q X_q] \equiv [\mathsf{X} X_q] \equiv 0,
\]
which is not the case. So the $2n + 1$ functions $Z,\,\allowbreak{} X_1, \dots, X_n,\,\allowbreak{} P_1, \dots, P_n$ are independent of one another.

This gives us the promised supplement to \hyperlink{lie-tg-II-en-Kap-5-Satz-2}{Proposition~2}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{3}\textit{If the $2n + 1$ functions $Z,\,\allowbreak{} X_1, \dots, X_n,\,\allowbreak{} P_1, \dots, P_n$ of the variables $z,\,\allowbreak{} x_1, \dots, x_n,\,\allowbreak{} p_1, \dots, p_n$ satisfy an identity of the form}
\begin{equation}
\tag{2}
dZ - P_1 dX_1 - \cdots - P_n dX_n = \rho (dz - p_1 dx_1 - \cdots - p_n dx_n)
\end{equation}
\textit{in which $\rho$ does not vanish, they are independent of one another}\EDNote{fn36}{120}{*)}{It has long been known from the theory of Pfaff's problem that $2n + 1$ quantities $Z,\,\allowbreak{} X_1, \dots, X_n,\,\allowbreak{} P_1, \dots, P_n$ satisfying identity \hyperlink{lie-tg-II-en-Kap-5-Eq-2}{(2)} of the text are independent of one another.} \textit{and the equations}
\[
z' = Z, \quad x'_i = X_i, \quad p'_i = P_i \qquad \range{i = 1 \cdots n}
\]
\textit{therefore represent a contact transformation.}

But \hyperlink{lie-tg-II-en-Kap-5-Satz-2}{Proposition~2} has a converse as well.

Indeed, suppose we are given $2n + 1$ functions $Z,\,\allowbreak{} X_1, \dots, X_n,\,\allowbreak{} P_1, \dots, P_n$ that satisfy equations \hyperlink{lie-tg-II-en-Kap-5-Eq-8}{(8)} identically, with \Folio{121}{Chapter 5}{lie-II-contents}{\PrintNumber{121}{121}} $\rho$ nonvanishing. We will show that identity \hyperlink{lie-tg-II-en-Kap-5-Eq-2}{(2)} holds under these assumptions.

First, just as before, we see that the functions $P_1, \dots, P_n$ are independent of one another and of $Z, X_1, \dots, X_n$. If, on the other hand, $Z, X_1, \dots, X_n$ were not independent of one another, then either $Z$ would have to be expressible in terms of $X_1, \dots, X_n$ alone,
\[
Z \equiv U(X_1, \dots, X_n),
\]
or one of the $X$, say $X_q$, in terms of the others alone,
\[
X_q \equiv V(X_1, \dots, X_{q-1},\, X_{q+1}, \dots, X_n).
\]
In the first case, the equation
\[
[P_i Z] \equiv [P_i U]
\]
would give an identity of the form
\[
P_i \equiv \frac{\partial U(X_1, \dots, X_n)}{\partial X_i},
\]
which cannot hold in view of the observation just made about $P_1, \dots, P_n$; in the second case, the identity
\[
[P_q,\, X_q] \equiv [P_q,\, V] \equiv 0
\]
would lead to a contradiction. Thus we see that under our assumptions the functions $Z,\allowbreak{} X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ are independent of one another.

Since the independent functions $Z, X_1, \dots, X_n$ are pairwise in involution, by \hyperlink{lie-tg-II-en-Kap-4-Satz-16}{Proposition~16}, \hyperlink{lie-tg-II-en-S-98}{p.~98}, there certainly are $n + 1$ functions $\sigma,\allowbreak{} \Pi_1, \dots, \Pi_n$ that satisfy the equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = \frac{1}{\sigma}(dZ - \Pi_1 dX_1 - \cdots - \Pi_n dX_n)
\]
identically. Here, by \hyperlink{lie-tg-II-en-Kap-5-Satz-2}{Proposition~2}, we have
\[
[X_\kappa,\, \Pi_i] \equiv 0 \range{i, \kappa = 1 \cdots n;\; i \neq \kappa},
\]
so that, for example, $\Pi_i$ is a joint solution of the $n - 1$ linear partial differential equations
\[
[X_1,\, f] = 0,\; \dots, \; [X_{i-1},\, f] = 0,\; [X_{i+1},\, f] = 0,\; \dots, \; [X_n,\, f] = 0.
\]
These equations have $n + 2$ independent solutions in common, namely $Z,\allowbreak{} X_1,\allowbreak{} X_2, \dots, X_n,\allowbreak{} P_i$. On the other hand, they are independent of one another, as we see at once by substituting the functions $P_1, \dots, P_{i-1},\allowbreak{} P_{i+1}, \dots, P_n$ in turn for $f$ in them and taking \hyperlink{lie-tg-II-en-Kap-5-Eq-8}{(8)} into account. Thus they certainly have no more than $n + 2$ independent solutions in common, and every such joint solution, including $\Pi_i$, is a function of $Z,\allowbreak{} X_1, \dots, X_n,\allowbreak{} P_i$ alone:
\[
\Pi_i = U(Z,\, X_1, \dots, X_n,\, P_i).
\]
\Folio{122}{Chapter 5}{lie-II-contents}{\PrintNumber{122}{122}} Substituting this value of $\Pi_i$ into the equation
\[
[Z,\, \Pi_i] - \Pi_i [X_i,\, \Pi_i] = 0,
\]
which by \hyperlink{lie-tg-II-en-Kap-5-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-120}{p.~120}, must also be satisfied identically, we get
\[
\frac{\partial U}{\partial P_i} \bigl\{[Z,\, P_i] - U[X_i P_i]\bigr\} \equiv 0,
\]
or, since by $[\Pi_i,\,\allowbreak{} X_i] = \sigma$ the function $U$ cannot be free of $P_i$,
\[
[Z,\, P_i] - U[X_i,\, P_i] \equiv 0.
\]
But on the other hand we have
\[
[Z,\, P_i] - P_i[X_i,\, P_i] \equiv 0,
\]
so it follows that $P_i \equiv U_i \equiv \Pi_i$ and, in addition, $\sigma \equiv \rho$.

This proves the converse of \hyperlink{lie-tg-II-en-Kap-5-Satz-2}{Proposition~2}. Putting everything together, we can therefore say:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{4}\textit{For $2n + 1$ functions $Z,\allowbreak{} X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ of the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ to satisfy an identity of the form}
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = \rho(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
\textit{with nonvanishing $\rho$, it is necessary and sufficient that they satisfy the relations}
\begin{equation}
\tag{8}
\left\{
\begin{gathered}
\relax [Z,\, X_i] = [X_i,\, X_\kappa] = [P_i,\, X_\kappa] = 0 \range{i \neq \kappa} \\
[P_i,\, X_i] = \rho,\quad [P_i,\, Z] = \rho P_i \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}
\right. \Sic{2-K038} \end{equation}
\textit{identically. If these conditions are met, then $Z,\allowbreak{} X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ are independent functions of their arguments and the equations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-9}{}
\begin{equation}
\tag{9}
z' = Z,\; x'_i = X_i,\; p'_i = P_i \range{i = 1 \cdots n}
\end{equation}
\textit{therefore determine a contact transformation. If $Z,\allowbreak{} X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ is the most general system of functions having the stated property, then} \hyperlink{lie-tg-II-en-Kap-5-Eq-9}{(9)} \textit{is the most general contact transformation.}\EDNote{fn37}{122}{*)}{Lie, Zur analytischen Theorie der Berührungstransformationen, Verhandlungen der Ges. d. W. zu Christiania, June 1873; A. Mayer, Ueber die Lieschen Berührungstransformationen, Göttinger Nachrichten, 1874.}

The relations \hyperlink{lie-tg-II-en-Kap-5-Eq-8}{(8)}, whose validity characterizes a transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-9}{(9)} as a contact transformation, give an important property of the bracket symbol.

Let $\Phi$ and $\Psi$ be any two functions of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. If we form the bracket expression $[\Phi,\, \Psi]$, taking into account that $\Phi$ and $\Psi$ can also be expressed as functions of $Z,\allowbreak{} X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$, we get \Folio{123}{Chapter 5}{lie-II-contents}{\PrintNumber{123}{123}}
\begin{align*}
[\Phi,\, \Psi] &\equiv \sum_{i,\,\kappa}^{1 \cdots n} \left\{ \frac{\partial \Phi}{\partial X_i} \frac{\partial \Psi}{\partial X_\kappa} [X_i X_\kappa] + \frac{\partial \Phi}{\partial P_i} \frac{\partial \Psi}{\partial P_\kappa} [P_i P_\kappa] \right\} + \\
&\quad + \sum_{i,\,\kappa}^{1 \cdots n} \left\{ \frac{\partial \Phi}{\partial X_i} \frac{\partial \Psi}{\partial P_\kappa} [X_i P_\kappa] + \frac{\partial \Phi}{\partial P_i} \frac{\partial \Psi}{\partial X_\kappa} [P_i X_\kappa] \right\} + \\
&\quad + \sum_{i=1}^n \left\{ \frac{\partial \Phi}{\partial Z} \frac{\partial \Psi}{\partial X_i} [Z X_i] + \frac{\partial \Phi}{\partial X_i} \frac{\partial \Psi}{\partial Z} [X_i Z] + \frac{\partial \Phi}{\partial Z} \frac{\partial \Psi}{\partial P_i} [Z P_i] + \frac{\partial \Phi}{\partial P_i} \frac{\partial \Psi}{\partial Z} [P_i Z] \right\},
\end{align*}
and hence, by \hyperlink{lie-tg-II-en-Kap-5-Eq-8}{(8)},
\[
[\Phi,\, \Psi] \equiv \rho \sum_{i=1}^n \left\{ \frac{\partial \Phi}{\partial P_i} \left( \frac{\partial \Psi}{\partial X_i} + P_i \frac{\partial \Psi}{\partial Z} \right) - \frac{\partial \Psi}{\partial P_i} \left( \frac{\partial \Phi}{\partial X_i} + P_i \frac{\partial \Phi}{\partial Z} \right) \right\},
\]
which we can write more briefly, in a notation that explains itself, as
\hypertarget{lie-tg-II-en-Kap-5-Eq-10}{}
\begin{equation}
\tag{10}
[\Phi,\, \Psi]_{z,\, x,\, p} \equiv \rho [\Phi,\, \Psi]_{Z,\, X,\, P}.
\end{equation}
This identity tells us how the bracket expression $[\Phi,\,\allowbreak{} \Psi]_{z,\,\allowbreak{} x,\,\allowbreak{} p}$ behaves under the contact transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-9}{(9)}. The following obviously holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{5}\textit{If we replace $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ by the new variables $z',\allowbreak{} x'_1, \dots, x'_n; p'_1, \dots, p'_n$ by means of a contact transformation}
\begin{gather*}
z' = Z(z,\, x,\, p),\quad x'_i = X_i(z,\, x,\, p),\quad p'_i = P_i(z,\, x,\, p) \\
\range{i = 1 \cdots n},
\end{gather*}
\textit{the expression $[\Phi,\,\allowbreak{} \Psi]_{z,\,\allowbreak{} x,\,\allowbreak{} p}$, in which $\Phi$ and $\Psi$ denote arbitrary functions of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, takes the form}
\begin{equation}
\tag{10}
[\Phi,\, \Psi]_{z,\, x,\, p} = \rho [\Phi,\, \Psi]_{z',\, x',\, p'}.
\end{equation}
\textit{Here $\rho$ denotes a function whose value is given by the identity}
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = \rho(dz - p_1 dx_1 - \cdots - p_n dx_n).
\]

If we know $n + 1$ independent functions $Z, X_1, \dots, X_n$ that are pairwise in involution, then by \hyperlink{lie-tg-II-en-Kap-4-Satz-16}{Proposition~16}, \hyperlink{lie-tg-II-en-S-98}{p.~98}, there are $n + 1$ uniquely determined functions $\Pi_0,\allowbreak{} \Pi_1, \dots, \Pi_n$ that satisfy the identity
\[
dz - p_1 dx_1 - \cdots - p_n dx_n \equiv \Pi_0 dZ + \Pi_1 dX_1 + \cdots + \Pi_n dX_n.
\]
None of these functions is identically zero, so we can set
\[
P_1 = - \frac{\Pi_1}{\Pi_0},\; \dots, \; P_n = - \frac{\Pi_n}{\Pi_0},\; \rho = \frac{1}{\Pi_0}
\]
and see at once (\hyperlink{lie-tg-II-en-Kap-5-Satz-3}{Proposition~3}, \hyperlink{lie-tg-II-en-S-120}{p.~120}) that the equations \Folio{124}{Chapter 5}{lie-II-contents}{\PrintNumber{124}{124}}
\[
z' = Z,\; x'_i = X_i,\; p'_i = P_i \range{i = 1 \cdots n}
\]
represent a contact transformation. This gives us the following important theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{12}\textit{If $Z, X_1, \dots, X_n$ are independent functions of $z,\allowbreak{} x_1 \cdot\cdot x_n,\allowbreak{} p_1, \dots, p_n$ that are pairwise in involution, then there is \gesperrt{one and only one} contact transformation of the form}
\[
z' = Z,\; x'_i = X_i,\; p'_i = P_i \range{i = 1 \cdots n};
\]
\textit{the corresponding functions $P_1, \dots, P_n$ are found from the equations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-11}{}
\begin{equation}
\tag{11}
\left\{
\begin{gathered}
\begin{aligned}
\frac{\partial Z}{\partial z} - P_1 \frac{\partial X_1}{\partial z} - \cdots - P_n \frac{\partial X_n}{\partial z} &= \rho \\
\frac{\partial Z}{\partial x_i} - P_1 \frac{\partial X_1}{\partial x_i} - \cdots - P_n \frac{\partial X_n}{\partial x_i} &= -\rho p_i \\
\frac{\partial Z}{\partial p_i} - P_1 \frac{\partial X_1}{\partial p_i} - \cdots - P_n \frac{\partial X_n}{\partial p_i} &= 0
\end{aligned}
\\
\range{i = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
\textit{which are consistent under the stated assumptions and uniquely determine the functions $\rho,\allowbreak{} P_1, \dots, P_n$.}\EDNote{fn38}{124}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1872 and 1873. Note that the proof of \hyperlink{lie-tg-II-en-Thm-12}{Theorem~12} given in the text does not use the preceding \hyperlink{lie-tg-II-en-Kap-5-Satz-4}{Proposition~4}.}

Finally, we prove a simple proposition that we will use later:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{6}\textit{If the equations}
\[
z' = Z(z,\, x_1, \dots, x_n,\, p_1, \dots, p_n),\; x'_i = X_i,\; p'_i = P_i \range{i = 1 \cdots n}
\]
\textit{represent a contact transformation, then the equations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-12}{}
\begin{equation}
\tag{12}
[X_1,\, f] = 0,\; \dots, \; [X_q,\, f] = 0
\end{equation}
\textit{form a $q$-term complete system\deutsch{vollständiges System} whose solutions can all be expressed as functions of the $2n + 1 - q$ independent solutions}
\[
X_1, \dots, X_n,\; Z,\; P_{q+1}, \dots, P_n.
\]

To prove this, we note that equations \hyperlink{lie-tg-II-en-Kap-5-Eq-12}{(12)} are independent of one another: to see this, we need only put the functions $P_1, P_2, \dots, P_q$ in turn in place of $f$. On the other hand, they obviously have the $2n + 1 - q$ independent solutions $X_1, \dots, X_n,\allowbreak{} Z,\allowbreak{} P_{q+1}, \dots, P_n$ in common. By the theory of linear partial differential equations, they therefore really do form a $q$-term complete system.

\par\Needspace{5\baselineskip}
\Folio{125}{Chapter 5}{lie-II-contents}{\PrintNumber{125}{125}}

\LiePar{lie-tg-II-en}{36}

Among the contact transformations
\hypertarget{lie-tg-II-en-Kap-5-Eq-13}{}
\begin{equation}
\tag{13}
\begin{gathered}
z' = Z(z,\, x_1, \dots, x_n,\, p_1, \dots, p_n),\; x'_i = X_i,\; p'_i = P_i \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
there are in particular some in which \textit{the $2n$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ are transformed on their own}, so that the functions $X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ are free of $z$ and depend only on $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. For short, we call such transformations \textit{contact transformations in $x, p$}. The special contact transformations \hyperlink{lie-tg-II-en-Kap-5-Eq-3}{(3)}, \hyperlink{lie-tg-II-en-Kap-5-Eq-3p}{(3$'$)}, and \hyperlink{lie-tg-II-en-Kap-5-Eq-5}{(5)} given at the start of the chapter are examples.

If \hyperlink{lie-tg-II-en-Kap-5-Eq-13}{(13)} is a contact transformation in $x$ and $p$, then from the identity
\begin{equation}
\tag{2}
dZ - P_1 dX_1 - \cdots - P_n dX_n \equiv \rho(dz - p_1 dx_1 - \cdots - p_n dx_n)
\end{equation}
it is clear that
\begin{align*}
\frac{\partial Z}{\partial z} - P_1 \frac{\partial X_1}{\partial z} - \cdots - P_n \frac{\partial X_n}{\partial z} &\equiv \rho \equiv \frac{\partial Z}{\partial z} \\
\frac{\partial Z}{\partial x_i} - P_1 \frac{\partial X_1}{\partial x_i} - \cdots - P_n \frac{\partial X_n}{\partial x_i} &\equiv -\rho p_i \\
\frac{\partial Z}{\partial p_i} - P_1 \frac{\partial X_1}{\partial p_i} - \cdots - P_n \frac{\partial X_n}{\partial p_i} &\equiv 0.
\end{align*}
If we use the first of these equations to eliminate $Z$ first from the third and then from the second, we find
\[
\frac{\partial \rho}{\partial p_i} \equiv 0,\quad \frac{\partial \rho}{\partial x_i} + p_i \frac{\partial \rho}{\partial z} \equiv 0.
\]
This shows first that $\rho$ is free of the $p$. Consequently $\frac{\partial \rho}{\partial x_i}$ and $\frac{\partial \rho}{\partial z}$ must vanish identically, so that $\rho$ is a constant, of course different from zero: $\rho = A$. At the same time we see that $Z$ has the form
\[
Z = Az + \Omega(x_1, \dots, x_n,\, p_1, \dots, p_n).
\]

The functions $Z, X_i, P_i$ must also satisfy relations \hyperlink{lie-tg-II-en-Kap-5-Eq-8}{(8)} identically. In almost all of them, however, we can replace the symbol $[\,]$ by $(\,)$, since for the most part we are dealing with functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ alone. The following therefore holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{7}\textit{If, in a contact transformation in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ are transformed on their own, then the transformation has the form} \Folio{126}{Chapter 5}{lie-II-contents}{\PrintNumber{126}{126}}
\hypertarget{lie-tg-II-en-Kap-5-Eq-14}{}
\begin{gather}
z' = Az + \Omega(x_1, \dots, x_n, p_1, \dots, p_n),\; x'_i = X_i(x, p),\; p'_i = P_i(x, p) \tag{14} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
\textit{where $A$ denotes a nonzero constant and the functions involved identically satisfy the characteristic relations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-15}{}
\begin{gather}
\left\{
\begin{gathered}
\relax [Az + \Omega, X_i] = 0, \quad [P_i, Az + \Omega] = AP_i \\
(X_i X_\kappa) = (P_i P_\kappa) = (P_i X_\kappa) = 0 \quad \range{i \neq \kappa} \quad (P_i X_i) = A
\end{gathered}
\right. \tag{15} \\
\range{i, \kappa = 1 \cdots n} \notag.
\end{gather}

Corresponding to \hyperlink{lie-tg-II-en-Kap-5-Satz-5}{Proposition~5}, \hyperlink{lie-tg-II-en-S-123}{p.~123}, we now have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{8}\textit{If we replace $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ with the new variables $z',\allowbreak{} x'_1, \dots, x'_n,\allowbreak{} p'_1, \dots, p'_n$ by means of a contact transformation of the form}
\begin{gather*}
z' = Z(z, x, p),\; x'_i = X_i(x, p),\; p'_i = P_i(x, p) \\
\range{i = 1 \cdots n},
\end{gather*}
\textit{then the expression $(u, v)_{x, p}$, in which $u$ and $v$ denote arbitrary functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, takes the form}
\hypertarget{lie-tg-II-en-Kap-5-Eq-16}{}
\begin{equation}
(u, v)_{x, p} = A \cdot (u, v)_{x', p'}. \tag{16}
\end{equation}
\textit{Here $A$ denotes a nonzero constant whose value is given by the identity}
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = A(dz - p_1 dx_1 - \cdots - p_n dx_n).
\]

We will show that the contact transformations of the form \hyperlink{lie-tg-II-en-Kap-5-Eq-14}{(14)} are essentially characterized already by those relations in \hyperlink{lie-tg-II-en-Kap-5-Eq-15}{(15)} that involve only $X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$.

To begin with, we have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{9}\textit{If $2n$ functions $X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfy the relations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-17}{}
\begin{gather}
(X_i X_\kappa) = (P_i X_\kappa) = (P_i P_\kappa) = 0 \quad \range{i \neq \kappa}, \quad (P_i X_i) = A \tag{17} \\
\range{i, \kappa = 1 \cdots n}, \notag
\end{gather}
\textit{where the constant $A$ does not vanish, then they are independent of one another.}

Indeed, if, say, $P_q$ could be expressed in terms of the other $P$ and of $X_1, \dots, X_n$,
\[
P_q \equiv \mathsf{X}(P_1, \dots, P_{q-1}, P_{q+1}, \dots, P_n, X_1, \dots, X_n),
\]
then we would get
\[
(P_q X_q) \equiv (\mathsf{X} X_q) \equiv 0,
\]
which is impossible. In just the same way we see that none of the functions $X_1, \dots, X_n$ can be expressed in terms of the others.

\leavevmode \Folio{127}{Chapter 5}{lie-II-contents}{\PrintNumber{127}{127}} If the constant $A$ in relations \hyperlink{lie-tg-II-en-Kap-5-Eq-17}{(17)} has the value $1$, we call these relations \textit{canonical} and say that the functions $X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ \textit{stand in canonical relations\deutsch{kanonische Beziehungen}.}

If $X_1, \dots, X_n$ are independent functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that are pairwise in involution, then by the considerations on \hyperlink{lie-tg-II-en-S-95}{p.~95} f. it is possible to solve the system of equations
\hypertarget{lie-tg-II-en-Kap-5-Eq-18}{}
\begin{equation}
X_1(x_1, \dots, x_n, p_1, \dots, p_n) = a_1,\; \dots,\; X_n(x_1, \dots, x_n, p_1, \dots, p_n) = a_n \tag{18}
\end{equation}
with respect to $x_{\alpha_1}, \dots, x_{\alpha_q},\allowbreak{} p_{\alpha_{q+1}}, \dots, p_{\alpha_n}$, giving
\hypertarget{lie-tg-II-en-Kap-5-Eq-18p}{}
\begin{gather}
\left\{
\begin{aligned}
&x_{\alpha_\kappa} - W_{\alpha_\kappa}(p_{\alpha_1}, \dots, p_{\alpha_q}, x_{\alpha_{q+1}}, \dots, x_{\alpha_n}, a_1, \dots, a_n) = 0 \\
&p_{\alpha_{q+j}} - W_{\alpha_{q+j}}(p_{\alpha_1}, \dots, p_{\alpha_q}, x_{\alpha_{q+1}}, \dots, x_{\alpha_n}, a_1, \dots, a_n) = 0
\end{aligned}
\right. \tag{18$'$} \\
\range{\kappa = 1 \cdots q;\; j = 1 \cdots n - q}, \notag
\end{gather}
where $\alpha_1, \dots, \alpha_n$ denotes a certain ordering of the numbers $1, \dots, n$.

By assumption all the $(X_i X_\kappa)$ vanish identically. So by \hyperlink{lie-tg-II-en-Thm-10}{Theorem~10}, \hyperlink{lie-tg-II-en-S-91}{p.~91}\Sic{2-R2.14}, the system of equations \hyperlink{lie-tg-II-en-Kap-5-Eq-18p}{(18$'$)} must be such that every bracket expression formed from the left-hand sides of two of its equations vanishes by virtue of \hyperlink{lie-tg-II-en-Kap-5-Eq-18p}{(18$'$)}. That is, the expressions
\begin{gather*}
\begin{aligned}
(x_{\alpha_\kappa} - W_{\alpha_\kappa}, x_{\alpha_{\mathfrak{k}}} - W_{\alpha_{\mathfrak{k}}}) &= \frac{\partial W_{\alpha_{\mathfrak{k}}}}{\partial p_{\alpha_\kappa}} - \frac{\partial W_{\alpha_\kappa}}{\partial p_{\alpha_{\mathfrak{k}}}} \\
(x_{\alpha_\kappa} - W_{\alpha_\kappa}, p_{\alpha_{q+j}} - W_{\alpha_{q+j}}) &= \frac{\partial W_{\alpha_{q+j}}}{\partial p_{\alpha_\kappa}} + \frac{\partial W_{\alpha_\kappa}}{\partial x_{\alpha_{q+j}}} \\
(p_{\alpha_{q+j}} - W_{\alpha_{q+j}}, p_{\alpha_{q+\mathfrak{j}}} - W_{\alpha_{q+\mathfrak{j}}}) &= \frac{\partial W_{\alpha_{q+j}}}{\partial x_{\alpha_{q+\mathfrak{j}}}} - \frac{\partial W_{\alpha_{q+\mathfrak{j}}}}{\partial x_{\alpha_{q+j}}}
\end{aligned} \\
\range{\kappa, \mathfrak{k} = 1 \cdots q;\; j, \mathfrak{j} = 1 \cdots n - q}
\end{gather*}
must all vanish by virtue of \hyperlink{lie-tg-II-en-Kap-5-Eq-18p}{(18$'$)}. But these expressions are all free of $x_{\alpha_1}, \dots, x_{\alpha_q},\allowbreak{} p_{\alpha_{q+1}}, \dots, p_{\alpha_n}$, so they are identically zero in their own right. We conclude that $W_{\alpha_1}, \dots, W_{\alpha_n}$ can be expressed in terms of the partial differential quotients of a certain function $W$ of $p_{\alpha_1}, \dots, p_{\alpha_q},\allowbreak{} x_{\alpha_{q+1}}, \dots, x_{\alpha_n},\allowbreak{} a_1, \dots, a_n$ as follows:
\begin{gather*}
W_{\alpha_\kappa} = - \frac{\partial W}{\partial p_{\alpha_\kappa}}, \qquad W_{\alpha_{q+j}} = \frac{\partial W}{\partial x_{\alpha_{q+j}}} \\
\range{\kappa = 1 \cdots q;\; j = 1 \cdots n - q},
\end{gather*}
and that the system of equations \hyperlink{lie-tg-II-en-Kap-5-Eq-18p}{(18$'$)} can therefore be written as
\begin{gather*}
x_{\alpha_\kappa} = - \frac{\partial W}{\partial p_{\alpha_\kappa}}, \qquad p_{\alpha_{q+j}} = \frac{\partial W}{\partial x_{\alpha_{q+j}}} \\
\range{\kappa = 1 \cdots q;\; j = 1 \cdots n - q}.
\end{gather*}
\Folio{128}{Chapter 5}{lie-II-contents}{\PrintNumber{128}{128}} The function $W$ in question is found by a quadrature; the integration constant that occurs is to be taken as an arbitrary function of $a_1, \dots, a_n$.

Now if we set
\[
W(p_{\alpha_1}, \dots, p_{\alpha_q}, x_{\alpha_{q+1}}, \dots, x_{\alpha_n}, X_1, \dots, X_n) = \mathfrak{W}(x_1, \dots, x_n, p_1, \dots, p_n),
\]
we plainly have
\begin{gather*}
\begin{aligned}
x_{\alpha_\kappa} &\equiv - \frac{\partial \mathfrak{W}}{\partial p_{\alpha_\kappa}} + \sum_{i=1}^n \left[\frac{\partial W}{\partial a_i}\right]_{a=X} \cdot \frac{\partial X_i}{\partial p_{\alpha_\kappa}} \\
p_{\alpha_{q+j}} &\equiv \hphantom{-}\frac{\partial \mathfrak{W}}{\partial x_{\alpha_{q+j}}} - \sum_{i=1}^n \left[\frac{\partial W}{\partial a_i}\right]_{a=X} \cdot \frac{\partial X_i}{\partial x_{\alpha_{q+j}}}
\end{aligned} \\
\range{\kappa = 1 \cdots q;\; j = 1 \cdots n - q},
\end{gather*}
so the identity
\begin{align*}
p_1 dx_1 + \cdots + p_n dx_n ={} &d \sum_{\kappa=1}^q x_{\alpha_\kappa} p_{\alpha_\kappa} - \sum_{\kappa=1}^q x_{\alpha_\kappa} dp_{\alpha_\kappa} +{} \\
&+ \sum_{j=1}^{n-q} p_{\alpha_{q+j}} dx_{\alpha_{q+j}}
\end{align*}
can be written as follows:
\begin{align*}
p_1 dx_1 + \cdots + p_n dx_n &\equiv d(\mathfrak{W} + x_{\alpha_1} p_{\alpha_1} + \cdots + x_{\alpha_q} p_{\alpha_q}) -{} \\
&{}- \left[\frac{\partial W}{\partial a_1}\right]_{a=X} \cdot dX_1 - \cdots - \left[\frac{\partial W}{\partial a_n}\right]_{a=X} \cdot dX_n.
\end{align*}

We can put this result as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{10}\textit{Given $n$ independent functions $X_1, \dots, X_n$ of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ for which all the $(X_i X_\kappa)$ vanish identically, we can always find $n + 1$ functions $\Omega,\allowbreak{} P_1, \dots, P_n$ of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ such that}
\hypertarget{lie-tg-II-en-Kap-5-Eq-19}{}
\begin{equation}
p_1 dx_1 + \cdots + p_n dx_n \equiv d\Omega + P_1 dX_1 + \cdots + P_n dX_n \tag{19}
\end{equation}
\textit{holds identically.}

As we see, the functions $\Omega,\allowbreak{} P_1, \dots, P_n$ are by no means completely determined by $X_1, \dots, X_n$; on the other hand, $P_1, \dots, P_n$ are uniquely determined once we have chosen $\Omega$.

The identity \hyperlink{lie-tg-II-en-Kap-5-Eq-19}{(19)}, which we can always satisfy under our assumptions, can also be written
\[
d(z - \Omega) - P_1 dX_1 - \cdots - P_n dX_n = dz - p_1 dx_1 - \cdots - p_n dx_n,
\]
which shows that the equations
\[
z' = z - \Omega(x, p),\; x'_i = X_i(x, p),\; p'_i = P_i(x, p)
\]
represent a contact transformation and that the function $\Omega$ identically satisfies the $n$ equations \Folio{129}{Chapter 5}{lie-II-contents}{\PrintNumber{129}{129}}
\[
[z - \Omega, X_i] = 0 \qquad \range{i = 1 \cdots n}.
\]
This gives us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{11}\textit{If the $n$ mutually independent functions $X_1, \dots, X_n$ of the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfy in pairs the relations $(X_i,\allowbreak{} X_\kappa) \equiv 0$, we can always find by quadrature a function $\Omega$ of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that identically satisfies the $n$ equations}
\[
[z - \Omega, X_1] = 0,\; \dots,\; [z - \Omega, X_n] = 0.
\]
\textit{If we know such a function $\Omega$, it uniquely determines $n$ functions $P_1, \dots, P_n$ of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ such that we have}
\[
d(z - \Omega) - P_1 dX_1 - \cdots - P_n dX_n = dz - p_1 dx_1 - \cdots - p_n dx_n.
\]
\textit{The functions $X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ then stand in the canonical relations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-20}{}
\begin{gather}
(X_i X_\kappa) = (P_i X_\kappa) = (P_i P_\kappa) = 0 \quad \range{i \neq \kappa}, \quad (P_i X_i) = 1 \tag{20} \\
\range{i, \kappa = 1 \cdots n} \notag
\end{gather}
\textit{and the equations}
\begin{gather*}
z' = z - \Omega(x, p), \quad x'_i = X_i(x, p), \quad p'_i = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{represent a contact transformation.}

Now let $2n$ functions $X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ be given that stand in the relations\EDNote{fn39}{129}{*)}{In perturbation theory, ever since Poisson and Lagrange, Jacobi and Bour, one has continually considered systems of $2n$ functions $X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ of the $2n$ independent variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy equations \hyperlink{lie-tg-II-en-Kap-5-Eq-20}{(20)} of the text. But as we indicated earlier, the theories developed in this paragraph were first established in the paper ``Zur analytischen Theorie der Berührungstransformationen'' by \textsc{Sophus Lie}, June 1873.}
\begin{gather*}
(X_i X_\kappa) = (P_i X_\kappa) = (P_i P_\kappa) = 0 \quad \range{i \neq \kappa}, \quad (P_i X_i) = A \quad \range{A \neq 0} \\
\range{i, \kappa = 1 \cdots n}.
\end{gather*}
Then by the proposition just proved there are $n$ functions $\Pi_1, \dots, \Pi_n$ of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that stand in the canonical relations
\begin{gather*}
(X_i X_\kappa) = (\Pi_i X_\kappa) = (\Pi_i \Pi_\kappa) = 0 \quad \range{i \neq \kappa}, \quad (\Pi_i X_i) = 1 \\
\range{i, \kappa = 1 \cdots n}
\end{gather*}
to $X_1, \dots, X_n$ and satisfy an identity of the form
\[
\sum_{i=1}^n p_i dx_i \equiv \sum_{i=1}^n \Pi_i dX_i + d\Phi.
\]
It follows that \Folio{130}{Chapter 5}{lie-II-contents}{\PrintNumber{130}{130}}
\[
(X_i, P_\kappa - A\Pi_\kappa) \equiv 0 \qquad \range{i, \kappa = 1 \cdots n},
\]
so $P_\kappa - A\Pi_\kappa$ is a joint solution of the $n$ linear partial differential equations
\[
(X_1 f) = 0,\; \dots,\; (X_n f) = 0.
\]
These equations are independent of one another, as we see by substituting the functions $P_1, \dots, P_n$ in turn for $f$; they therefore have at most $n$ independent solutions in common. Now $X_1, \dots, X_n$ are such solutions, so we get
\[
P_\kappa = A\Pi_\kappa + W_\kappa(X_1, \dots, X_n) \qquad \range{\kappa = 1 \cdots n}.
\]
Here the expressions
\[
(P_i, P_\kappa) = (A\Pi_i + W_i,\; A\Pi_\kappa + W_\kappa) = A\left(\frac{\partial W_\kappa}{\partial X_i} - \frac{\partial W_i}{\partial X_\kappa}\right)
\]
must still vanish identically, so $W_1, \dots, W_n$ are the partial differential quotients of a function $W(X_1, \dots, X_n)$ with respect to $X_1, \dots, X_n$.

Now we have
\[
P_\kappa = A\Pi_\kappa + \frac{\partial W(X_1, \dots, X_n)}{\partial X_\kappa} \qquad \range{\kappa = 1 \cdots n},
\]
hence
\begin{align*}
\sum_{i=1}^n P_i dX_i &\equiv A \sum_{i=1}^n \Pi_i dX_i + dW \\
&\equiv A \sum_{i=1}^n p_i dx_i + d(W - A\Phi).
\end{align*}
So the expression
\[
\sum_{i=1}^n P_i dX_i - A \sum_{i=1}^n p_i dx_i
\]
is an exact differential. Integrating it gives the function $W - A\Phi$, which is determined up to an arbitrary additive constant.

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{13}\textit{The equations}
\begin{gather*}
z' = Z(z, x, p), \quad x'_i = X_i(x, p), \quad p'_i = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{represent a contact transformation if and only if $Z$ has the form $Z = Az + \Omega(x,\allowbreak{} p)$, where $A$ denotes a nonzero constant, and if, in addition, the equations}
\begin{gather*}
[Az + \Omega, X_i] = 0, \quad [P_i, Az + \Omega] = AP_i \\
(X_i X_\kappa) = (P_i X_\kappa) = (P_i P_\kappa) = 0 \quad \range{i \neq \kappa}, \quad (P_i X_i) = A \\
\range{i, \kappa = 1 \cdots n}
\end{gather*}
\Folio{131}{Chapter 5}{lie-II-contents}{\PrintNumber{131}{131}} \textit{are satisfied identically. If, on the other hand, $X_1, \dots, X_n$, $P_1, \dots, P_n$ are functions that satisfy the equations}
\[
(X_i X_\kappa) = (P_i X_\kappa) = (P_i P_\kappa) = 0 \; {\scriptstyle (i \neq \kappa)}, \quad (P_i X_i) = A \range{i, \kappa = 1 \cdots n},
\]
\textit{then the expression}
\[
\sum_{i=1}^n P_i dX_i - A \sum_{i=1}^n p_i dx_i
\]
\textit{is an exact differential. There is therefore a function $\Omega(x, p)$ that identically satisfies the equation}
\[
\sum_{i=1}^n P_i dX_i - d\Omega = A \sum_{i=1}^n p_i dx_i,
\]
\textit{and this function is determined up to an additive constant. At the same time, the equations}
\begin{equation}
\tag{14}
z' = Az + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
\textit{represent a contact transformation in $x, p$.}\EDNote{fn40}{131}{*)}{\hyperlink{lie-tg-II-en-Thm-13}{Theorem~13} of the text is far more important than the apparently more general \hyperlink{lie-tg-II-en-Kap-5-Satz-4}{Proposition~4}, \hyperlink{lie-tg-II-en-S-122}{p.~122}, which has no important application in what follows.}

Among the contact transformations of the form \hyperlink{lie-tg-II-en-Kap-5-Eq-14}{(14)}, those for which the constant $A$ has the value $1$ deserve particular attention.

It is clear from \hyperlink{lie-tg-II-en-Kap-5-Satz-8}{Proposition~8}, \hyperlink{lie-tg-II-en-S-126}{p.~126}, that the bracket expression $(u, v)_{x, p}$ is invariant under every such contact transformation, that is, that $(u,\allowbreak{} v)_{x,\allowbreak{} p} = (u,\allowbreak{} v)_{x',\allowbreak{} p'}$.

Conversely, if a transformation
\hypertarget{lie-tg-II-en-Kap-5-Eq-21}{}
\begin{equation}
\tag{21}
x_i' = \Xi_i(x_1, \dots, x_n, p_1, \dots, p_n), \quad p_i' = \Pi_i(x_1, \dots, x_n, p_1, \dots, p_n) \range{i = 1 \cdots n}
\end{equation}
leaves the bracket expression $(u, v)_{x, p}$ invariant, whatever functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$ the functions $u$ and $v$ may be, then the functions $\Xi, \Pi$ stand in the canonical relations
\[
(\Xi_i \Xi_\kappa) = (\Pi_i \Xi_\kappa) = (\Pi_i \Pi_\kappa) = 0 \; {\scriptstyle (i \neq \kappa)}, \quad (\Pi_i \Xi_i) = 1 \range{i, \kappa = 1 \cdots n},
\]
for we must have
\[
(\Xi_i \Xi_\kappa)_{x, p} = (\Xi_i \Xi_\kappa)_{x', p'} = (x_i' x_\kappa')_{x', p'} = 0
\]
and so on. So by the last theorem it is always possible \Folio{132}{Chapter 5}{lie-II-contents}{\PrintNumber{132}{132}} to determine a function $\Omega(x, p)$ such that equations \hyperlink{lie-tg-II-en-Kap-5-Eq-21}{(21)}, together with
\[
z' = z + \Omega(x, p),
\]
represent a contact transformation in $x, p$.

If we first execute a contact transformation of the form
\[
z' = Az + \Omega(x, p), \quad x_\kappa' = X_\kappa(x, p), \quad p_\kappa' = P_\kappa(x, p)
\]
and then any other contact transformation of the corresponding form
\[
z'' = A_1 z' + \Omega_1(x', p'), \quad x_\kappa'' = X_\kappa'(x', p'), \quad p_\kappa'' = P_\kappa'(x', p'),
\]
the contact transformation that results obviously also transforms the variables $x, p$ among themselves.

We can therefore say that all contact transformations in $x, p$ form an infinite group. The transformations of this infinite group plainly pair off as inverses. On the other hand, it is clear that all contact transformations of the special form
\[
z' = z + \Omega(x, p), \quad x_\kappa' = X_\kappa(x, p), \quad p_i' = P_i(x, p)
\]
themselves form an infinite group with transformations inverse by pairs.

If, on the other hand, two contact transformations of the forms
\[
z' = Az + \Omega(x, p), \quad x_\kappa' = X_\kappa(x, p), \quad p_i' = P_i(x, p)
\]
and
\[
z' = A_1 \mathfrak{z} + \Omega_1(\mathfrak{x}, \mathfrak{p}), \quad x_\kappa' = Y_\kappa(\mathfrak{x}, \mathfrak{p}), \quad p_i' = Q_i(\mathfrak{x}, \mathfrak{p})
\]
are given, then the transformation that results from eliminating $z', x', p'$ is obviously again a contact transformation in $x, p$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{37}

Among the contact transformations of the form
\begin{equation}
\tag{14}
z' = Az + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
we now want to consider in particular those in which the function $\Omega$ is just a constant. The class of contact transformations so defined is of exceptional importance.

If $\Omega$ is a constant, the two equations
\[
[Az + \Omega, \, X_i] = 0, \quad [P_i, \, Az + \Omega] = AP_i
\]
take, in order, the forms \Folio{133}{Chapter 5}{lie-II-contents}{\PrintNumber{133}{133}}
\[
\sum_{\nu=1}^n p_\nu \frac{\partial X_i}{\partial p_\nu} = 0, \quad \sum_{\nu=1}^n p_\nu \frac{\partial P_i}{\partial p_\nu} = P_i \range{i = 1 \cdots n}.
\]
Thus we see \textit{that the $X$ are homogeneous of order zero in the variables $p_1, \dots, p_n$, whereas the $P$ are homogeneous of first order in $p_1, \dots, p_n$.}

It is clear that all transformations \hyperlink{lie-tg-II-en-Kap-5-Eq-14}{(14)} in which the functions $X$ and $P$ have these homogeneity properties transfer every function of $x_1, \dots, x_n$, $p_1, \dots, p_n$ homogeneous in the $p$ to a function of $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ homogeneous in the $p'$.

Conversely, if a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-5-Eq-14}{(14)} has the property that it transfers every function of the $x, p$ homogeneous in the $p$ to a function of the $x', p'$ homogeneous in the $p'$, then its $X_1, \dots, X_n$ are homogeneous of order zero in the $p$, its $P_1, \dots, P_n$ are homogeneous of first order, and the function $\Omega$ is a constant.

Indeed, under our assumption the $X$ and the $P$ are certainly homogeneous in the $p$. Moreover, $x_i' + x_i^{\prime 2}$ is homogeneous of order zero in the $p'$; so $X_i + X_i^2$ is homogeneous in the $p$, and hence the $X$ are homogeneous of degree \textit{zero} in the $p$. Now if $P_i$ is homogeneous of degree $s$, then $(P_i X_i)$ is homogeneous of degree $(s - 1)$, and here $s - 1$ has the value zero because $(P_i X_i) = A$. Hence the $P$ are homogeneous of first order in the $p$. But we have
\begin{gather*}
[X_i, \, Az + \Omega] = A \sum_{\nu=1}^n p_\nu \frac{\partial X_i}{\partial p_\nu} + (X_i \Omega) = 0 \\
[P_i, \, Az + \Omega] - AP_i = A \left( \sum_{\nu=1}^n p_\nu \frac{\partial P_i}{\partial p_\nu} - P_i \right) + (P_i \Omega) = 0,
\end{gather*}
and so, by the homogeneity of the $X$ and the $P$,
\hypertarget{lie-tg-II-en-Kap-5-Eq-22}{}
\begin{equation}
\tag{22}
(X_i \Omega) = 0, \quad (P_i \Omega) = 0 \range{i = 1 \cdots n}.
\end{equation}
Thus $\Omega$ is a joint solution of the $2n$ linear partial differential equations \hyperlink{lie-tg-II-en-Kap-5-Eq-22}{(22)} in the $2n$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$. But $X_1, \dots, X_n$, $P_1, \dots, P_n$ stand in the familiar relations, so by substituting $P_1, \dots, P_n$, $X_1, \dots, X_n$ in turn for $\Omega$ we see that equations \hyperlink{lie-tg-II-en-Kap-5-Eq-22}{(22)} are independent of one another and consequently have no other joint solution than $\Omega = \mathrm{const.}$

So the following holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{12}\textit{A contact transformation of the form} \Folio{134}{Chapter 5}{lie-II-contents}{\PrintNumber{134}{134}}
\[
z' = Az + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{transfers every function of $x_1, \dots, x_n$, $p_1, \dots, p_n$ homogeneous in the $p$ to a function of $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ homogeneous in the $p'$ if and only if the function $\Omega(x, p)$ reduces to a mere constant. In that case the $X$ are homogeneous functions of order zero in the $p$ and the $P$ are homogeneous functions of first order.}

A contact transformation of the form
\hypertarget{lie-tg-II-en-Kap-5-Eq-23}{}
\begin{equation}
\tag{23}
z' = Az + B, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n},
\end{equation}
in which $A$ and $B$ denote constants, transforms the quantities
\[
x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}
\]
on their own, as we see at once from the homogeneity properties that the $X$ and the $P$ have by \hyperlink{lie-tg-II-en-Kap-5-Satz-12}{Proposition~12}, just stated. But along with \hyperlink{lie-tg-II-en-Kap-5-Eq-23}{(23)},
\hypertarget{lie-tg-II-en-Kap-5-Eq-23p}{}
\begin{equation}
\tag{23$'$}
z' = z, \quad x_i' = X_i(x, p), \quad p_i' = \frac{1}{A} P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
is obviously a contact transformation as well, and it is clear \textit{that the contact transformations} \hyperlink{lie-tg-II-en-Kap-5-Eq-23}{(23)} \textit{and} \hyperlink{lie-tg-II-en-Kap-5-Eq-23p}{(23$'$)} \textit{transform the quantities}
\[
x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}
\]
\textit{both in one and the same way.}

For this reason we can restrict ourselves to contact transformations of the form
\hypertarget{lie-tg-II-en-Kap-5-Eq-24}{}
\begin{equation}
\tag{24}
z' = z, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
and leave the contact transformations of the more general form \hyperlink{lie-tg-II-en-Kap-5-Eq-23}{(23)} entirely aside. That is what we will do in what follows.

For every contact transformation of the form \hyperlink{lie-tg-II-en-Kap-5-Eq-24}{(24)}, the identity
\[
dz - P_1 dX_1 - \cdots - P_n dX_n \equiv dz - p_1 dx_1 - \cdots - p_n dx_n
\]
holds, or, what comes to the same thing, the identity
\hypertarget{lie-tg-II-en-Kap-5-Eq-25}{}
\begin{equation}
\tag{25}
P_1 dX_1 + \cdots + P_n dX_n \equiv p_1 dx_1 + \cdots + p_n dx_n.
\end{equation}

If we omit the equation $z' = z$ from the equations of the contact transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-24}{(24)}, \Folio{135}{Chapter 5}{lie-II-contents}{\PrintNumber{135}{135}} we plainly get, in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ alone, a transformation
\hypertarget{lie-tg-II-en-Kap-5-Eq-26}{}
\begin{equation}
\tag{26}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
for which identity \hyperlink{lie-tg-II-en-Kap-5-Eq-25}{(25)} also holds.

Transformations of the form \hyperlink{lie-tg-II-en-Kap-5-Eq-26}{(26)} for which identity \hyperlink{lie-tg-II-en-Kap-5-Eq-25}{(25)} holds are of exceptional importance; we call them \textit{homogeneous contact transformations\deutsch{homogene Berührungstransformationen}.}\EDNote{fn41}{135}{*)}{Partielle Differentialgleichungen erster Ordnung, in denen die unbekannte Function explicite vorkommt, by Sophus Lie, Verhandl. d. Ges. d. W. zu Christiania, March 1873; cf. also Math. Ann. vol.~VIII.} Thus:

\textit{A transformation}
\begin{equation}
\tag{26}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
\textit{in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ is called a homogeneous contact transformation if the identity}
\begin{equation}
\tag{25}
P_1 dX_1 + \cdots + P_n dX_n \equiv p_1 dx_1 + \cdots + p_n dx_n
\end{equation}
\textit{holds.}

This definition can be put a little differently.

If $X_1, \dots, X_n$, $P_1, \dots, P_n$ are functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that satisfy the identity
\begin{equation}
\tag{25}
P_1 dX_1 + \cdots + P_n dX_n \equiv p_1 dx_1 + \cdots + p_n dx_n,
\end{equation}
then we also have the identity
\[
dz - P_1 dX_1 - \cdots - P_n dX_n \equiv dz - p_1 dx_1 - \cdots - p_n dx_n.
\]
Hence (cf. \hyperlink{lie-tg-II-en-Kap-5-Satz-3}{Proposition~3}, \hyperlink{lie-tg-II-en-S-120}{p.~120}) $z$, $X_1, \dots, X_n$, $P_1, \dots, P_n$ are independent functions of $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$, and consequently the $X, P$ are themselves independent functions of the $x, p$. This first gives us the following result, familiar from the theory of Pfaff's problem:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{13}\textit{If the functions $X_1, \dots, X_n$, $P_1, \dots, P_n$ of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ are such that the equation}
\[
P_1 dX_1 + \cdots + P_n dX_n = p_1 dx_1 + \cdots + p_n dx_n
\]
\textit{is satisfied identically, then they are independent of one another.}

The definition of homogeneous contact transformations above can now be replaced by the following:

\textit{The equations}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{represent a homogeneous contact transformation if and only if the $2n$ functions $X, P$ satisfy the identity}
\[
P_1 dX_1 + \cdots + P_n dX_n \equiv p_1 dx_1 + \cdots + p_n dx_n.
\]

\leavevmode \Folio{136}{Chapter 5}{lie-II-contents}{\PrintNumber{136}{136}} If the transformation
\begin{equation}\tag{26}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
is a homogeneous contact transformation, then the identity
\[
dz - P_1 dX_1 - \cdots - P_n dX_n \equiv dz - p_1 dx_1 - \cdots - p_n dx_n
\]
holds, so the equations
\begin{gather*}
z' = z, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
represent a contact transformation in $x, p$. It follows, first, that the $X$ and $P$ stand in the canonical relations
\begin{gather*}
(X_i X_\kappa) = (P_i X_\kappa) = (P_i P_\kappa) = 0 \,{\scriptstyle(i \neq \kappa)}, \quad (P_i X_i) = 1 \\
\range{i, \kappa = 1 \cdots n}.
\end{gather*}
Moreover (cf. \hyperlink{lie-tg-II-en-S-132}{p.~132} f.), the functions $X$ are homogeneous of order zero in the $p$, and the $P$ are homogeneous of first order.

Conversely, suppose we are given $2n$ functions $X_1, \dots, X_n$, $P_1, \dots, P_n$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that stand in the canonical relations, with the $X$ homogeneous functions of order zero in the $p$ and the $P$ homogeneous functions of first order. Then the equations
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
always represent a homogeneous contact transformation.

Indeed, under our assumptions the equations
\[
[z, X_i] = 0, \quad [P_i, z] = P_i \range{i = 1 \cdots n}
\]
are also satisfied identically. By \hyperlink{lie-tg-II-en-Thm-13}{Theorem~13}, \hyperlink{lie-tg-II-en-S-130}{p.~130}, the equations
\begin{gather*}
z' = z, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
therefore represent a contact transformation in $x, p$ for which $A$ has the value $1$ and $\Omega = 0$. It follows first that the identity
\[
dz - P_1 dX_1 - \cdots - P_n dX_n \equiv dz - p_1 dx_1 - \cdots - p_n dx_n
\]
holds, and hence that the characteristic identity \hyperlink{lie-tg-II-en-Kap-5-Eq-25}{(25)} holds.

What we have said shows that the following proposition holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{14}\textit{If $X_1, \dots, X_n$, $P_1, \dots, P_n$ denote functions of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, then for an identity of the form}
\[
P_1 dX_1 + \cdots + P_n dX_n \equiv p_1 dx_1 + \cdots + p_n dx_n
\]
\textit{to hold, it is necessary and sufficient that the equations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-27}{}
\begin{gather}
\left\{
\begin{gathered}
(X_i X_\kappa) = (P_i X_\kappa) = (P_i P_\kappa) = 0 \,{\scriptstyle(i \neq \kappa)}, \quad (P_i X_i) = 1 \\
p_1 \frac{\partial X_i}{\partial p_1} + \cdots + p_n \frac{\partial X_i}{\partial p_n} = 0, \quad p_1 \frac{\partial P_i}{\partial p_1} + \cdots + p_n \frac{\partial P_i}{\partial p_n} = P_i
\end{gathered}
\right. \tag{27} \\
\range{i, \kappa = 1 \cdots n} \notag
\end{gather}
\textit{be satisfied identically.}

\leavevmode \Folio{137}{Chapter 5}{lie-II-contents}{\PrintNumber{137}{137}} If we now also recall the definition of homogeneous contact transformations given on \hyperlink{lie-tg-II-en-S-135}{p.~135}, we get the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{14}\textit{The $2n$ equations}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{represent a homogeneous contact transformation if and only if the $X$ and $P$ stand in the canonical relations}
\begin{gather*}
(X_i X_\kappa) = (P_i X_\kappa) = (P_i P_\kappa) \equiv 0 \,{\scriptstyle(i \neq \kappa)}, \quad (P_i X_i) \equiv 1 \\
\range{i, \kappa = 1 \cdots n}
\end{gather*}
\textit{and if, in addition, the $X$ are homogeneous functions of order zero and the $P$ homogeneous functions of first order in $p_1, \dots, p_n$.}\EDNote{fn42}{137}{*)}{Verhandlungen der Ges. d. W. zu Christiania, March and June 1873.}

Combining these results with \hyperlink{lie-tg-II-en-Kap-5-Satz-11}{Proposition~11}, \hyperlink{lie-tg-II-en-S-129}{p.~129}, we get (cf. \hyperlink{lie-tg-II-en-Kap-4-Satz-17}{Proposition~17}, \hyperlink{lie-tg-II-en-S-100}{p.~100}) the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{15}\textit{If $X_1, \dots, X_n$ are independent functions of $x_1, \dots, x_n$, $\frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}$ that stand in the pairwise relation $(X_i X_\kappa) \equiv 0$, then there are $n$ uniquely determined functions $P_1, \dots, P_n$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that satisfy the relations}
\begin{gather*}
(X_i X_\kappa) = (P_i X_\kappa) = (P_i P_\kappa) = 0 \range{i \neq \kappa} \\
(P_i X_i) = 1, \quad p_1 \frac{\partial P_i}{\partial p_1} + \cdots + p_n \frac{\partial P_i}{\partial p_n} = P_i \\
\range{i, \kappa = 1 \cdots n}
\end{gather*}
\textit{identically. The equations}
\begin{gather*}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{then represent a homogeneous contact transformation.}

Let a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-26}{(26)} be given in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$. If now
\[
U(x_1, \dots, x_n, \, p_1, \dots, p_n) = \mathfrak{U}(x_1', \dots, x_n', \, p_1', \dots, p_n')
\]
holds under this transformation, we have
\begin{align*}
\sum_{i=1}^n p_i \frac{\partial U}{\partial p_i} &= \sum_{\nu=1}^n \frac{\partial \mathfrak{U}}{\partial x_\nu'} \sum_{i=1}^n p_i \frac{\partial x_\nu'}{\partial p_i} + \sum_{\nu=1}^n \frac{\partial \mathfrak{U}}{\partial p_\nu'} \sum_{i=1}^n p_i \frac{\partial p_\nu'}{\partial p_i} \\
&= \sum_{\nu=1}^n p_\nu' \frac{\partial \mathfrak{U}}{\partial p_\nu'} \,.
\end{align*}
\Folio{138}{Chapter 5}{lie-II-contents}{\PrintNumber{138}{138}} Thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{16}\textit{If the homogeneous contact transformation}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{transfers the function $U(x_1, \dots, x_n,\allowbreak{} \,\allowbreak{} p_1, \dots, p_n)$ to $\mathfrak{U}(x_1', \dots, x_n',\allowbreak{} \,\allowbreak{} p_1', \dots, p_n')$, then at the same time it transfers}
\[
p_1 \frac{\partial U}{\partial p_1} + \cdots + p_n \frac{\partial U}{\partial p_n}
\]
\textit{to}
\[
p_1' \frac{\partial \mathfrak{U}}{\partial p_1'} + \cdots + p_n' \frac{\partial \mathfrak{U}}{\partial p_n'} \,.
\]

If $2n - 1$ functions $P_2, \dots, P_n$, $X_1, \dots, X_n$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ satisfy the condition-equation
\[
p_1 dX_1 + P_2 dX_2 + \cdots + P_n dX_n = p_1 dx_1 + \cdots + p_n dx_n,
\]
the relations
\[
(p_1 P_\kappa) = 0, \quad (p_1 X_1) = 1, \quad (p_1 X_\kappa) = 0, \range{\kappa = 2 \cdots n}
\]
show that $P_2, \dots, P_n$, $X_2, \dots, X_n$ are free of $x_1$, whereas $X_1$ has the form
\[
X_1 = x_1 + W\!\left(x_2, \dots, x_n, \, \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}\right).
\]
We will come back to this observation later.

If we solve a homogeneous contact transformation
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
with respect to $x_1, \dots, x_n$, $p_1, \dots, p_n$, the resulting equations
\[
x_i = \overline{X}_i(x', p'), \quad p_i = \overline{P}_i(x', p') \range{i = 1 \cdots n}
\]
plainly represent a homogeneous contact transformation as well.

If we execute the homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-5-Eq-28}{}
\begin{equation}\tag{28}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
first and then any other homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-5-Eq-28p}{}
\begin{equation}\tag{28$'$}
x_i'' = \Xi_i(x', p'), \quad p_i'' = \Pi_i(x', p') \range{i = 1 \cdots n},
\end{equation}
we get, by eliminating $x', p'$, the new transformation
\hypertarget{lie-tg-II-en-Kap-5-Eq-28pp}{}
\begin{equation}\tag{28$''$}
x_i'' = \Xi_i(X, P), \quad p_i'' = \Pi_i(X, P) \range{i = 1 \cdots n}.
\end{equation}
\textit{This is again a homogeneous contact transformation.}

Indeed, under our assumptions we have
\begin{gather*}
\sum_{i=1}^n P_i(x, p) \cdot dX_i(x, p) \equiv \sum_{i=1}^n p_i dx_i \\
\sum_{i=1}^n \Pi_i(x', p') \cdot d\Xi_i(x', p') \equiv \sum_{i=1}^n p_i' dx_i' \,. \Sic{2-K039} \end{gather*}
\Folio{139}{Chapter 5}{lie-II-contents}{\PrintNumber{139}{139}} If in the second of these two identities we make the substitution $x_i' = X_i$, $p_i' = P_i$, then taking the first into account we get
\[
\sum_{i=1}^n \Pi_i(X, P) \cdot d\Xi_i(X, P) \equiv \sum_{i=1}^n p_i dx_i,
\]
so equations \hyperlink{lie-tg-II-en-Kap-5-Eq-28pp}{(28$''$)} really do determine a homogeneous contact transformation.

What we have said shows \textit{that the totality of all homogeneous contact transformations in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ forms an infinite group, and indeed a group with transformations inverse by pairs.}

Finally, we add the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{17}\textit{If the equations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-29}{}
\begin{equation}\tag{29}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
\textit{determine a homogeneous contact transformation and the equations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-29p}{}
\begin{equation}\tag{29$'$}
x_i' = Y_i(y, q), \quad p_i' = Q_i(y, q) \range{i = 1 \cdots n}
\end{equation}
\textit{a second, then from the equations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-29pp}{}
\begin{gather}
X_i(x, p) = Y_i(y, q), \quad P_i(x, p) = Q_i(y, q) \tag{29$''$} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{we always get a homogeneous contact transformation, whether we solve them with respect to the $y, q$ or with respect to the $x, p$.}

The proof is contained in the preceding arguments, but it is also easy to give it directly. In fact, we have
\[
\sum_{i=1}^n P_i dX_i \equiv \sum_{i=1}^n p_i dx_i, \qquad \sum_{i=1}^n Q_i dY_i \equiv \sum_{i=1}^n q_i dy_i,
\]
so by virtue of equations \hyperlink{lie-tg-II-en-Kap-5-Eq-29pp}{(29$''$)} the equation
\[
\sum_{i=1}^n q_i dy_i = \sum_{i=1}^n p_i dx_i
\]
becomes an identity.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{38}

Starting from the general contact transformations in $2n + 1$ variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$, we have passed through two successive specializations to the homogeneous contact transformations in $2n$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$.

It is easy to foresee, but nevertheless very important, that we can also go the other way. We will show, in fact, that it is possible to derive from the homogeneous \Folio{140}{Chapter 5}{lie-II-contents}{\PrintNumber{140}{140}} contact transformations in $2n + 2$ variables $y_1, \dots, y_{n+1}$, $q_1, \dots, q_{n+1}$ the general contact transformations in $2n + 1$ variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$. We will then follow this with several further developments that deserve attention.

Suppose we are given any homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-5-Eq-30}{}
\begin{equation}\tag{30}
\left\{
\begin{gathered}
\begin{aligned}
y_\kappa' &= Y_\kappa(y_1, \dots, y_{n+1}, \, q_1, \dots, q_{n+1}) \\
q_\kappa' &= Q_\kappa(y_1, \dots, y_{n+1}, \, q_1, \dots, q_{n+1})
\end{aligned} \\
\range{\kappa = 1 \cdots n + 1}
\end{gathered}
\right.
\end{equation}
in $y_1, \dots, y_{n+1}$, $q_1, \dots, q_{n+1}$. Then, as we know, the equation
\hypertarget{lie-tg-II-en-Kap-5-Eq-31}{}
\begin{equation}\tag{31}
q_1' dy_1' + \cdots + q_{n+1}' dy_{n+1}' = q_1 dy_1 + \cdots + q_{n+1} dy_{n+1}
\end{equation}
holds identically by virtue of \hyperlink{lie-tg-II-en-Kap-5-Eq-30}{(30)}. Moreover, the $Y$ are homogeneous functions of order zero in the $q$, and the $Q$ are homogeneous functions of first order, so that the $Y$ and the ratios of the $Q$ depend on the $q$ only through their ratios.

We now set
\hypertarget{lie-tg-II-en-Kap-5-Eq-32}{}
\begin{equation}\tag{32}
\left\{
\begin{aligned}
&y_{n+1} = z, \quad y_1 = x_1, \ \dots, \ y_n = x_n \\
&\frac{q_1}{q_{n+1}} = -p_1, \ \dots, \ \frac{q_n}{q_{n+1}} = -p_n,
\end{aligned}
\right.
\end{equation}
and correspondingly
\hypertarget{lie-tg-II-en-Kap-5-Eq-32p}{}
\begin{equation}\tag{32$'$}
\left\{
\begin{aligned}
&y_{n+1}' = z', \quad y_1' = x_1', \ \dots, \ y_n' = x_n' \\
&\frac{q_1'}{q_{n+1}'} = -p_1', \ \dots, \ \frac{q_n'}{q_{n+1}'} = -p_n';
\end{aligned}
\right.
\end{equation}
we also introduce the notation
\begin{gather*}
Y_{n+1}(y_1, \dots, y_{n+1}, \, q_1, \dots, q_{n+1}) = Z\!\left(y_{n+1}, \, y_1, \dots, y_n, \, \frac{-q_1}{q_{n+1}}, \ \dots, \ \frac{-q_n}{q_{n+1}}\right) \\
Y_i(y_1, \dots, y_{n+1}, \, q_1, \dots, q_{n+1}) = X_i\!\left(y_{n+1}, \, y_1, \dots, y_n, \, \frac{-q_1}{q_{n+1}}, \ \dots, \ \frac{-q_n}{q_{n+1}}\right) \\
\frac{Q_i(y_1, \dots, y_{n+1}, \, q_1, \dots, q_{n+1})}{Q_{n+1}(y_1, \dots, y_{n+1}, \, q_1, \dots, q_{n+1})} = -P_i\!\left(y_{n+1}, \, y_1, \dots, y_n, \, \frac{-q_1}{q_{n+1}}, \ \dots, \ \frac{-q_n}{q_{n+1}}\right) \\
\range{i = 1 \cdots n}.
\end{gather*}
With these preparations, we can use equations \hyperlink{lie-tg-II-en-Kap-5-Eq-30}{(30)} to express $z'$, $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ as functions of $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ as follows:
\hypertarget{lie-tg-II-en-Kap-5-Eq-33}{}
\begin{equation}\tag{33}
\left\{
\begin{gathered}
\begin{aligned}
z' &= Z(z, \, x_1, \dots, x_n, \, p_1, \dots, p_n) \\
x_i' &= X_i(z, \, x_1, \dots, x_n, \, p_1, \dots, p_n) \\
p_i' &= P_i(z, \, x_1, \dots, x_n, \, p_1, \dots, p_n)
\end{aligned} \\
\range{i = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}

\leavevmode \Folio{141}{Chapter 5}{lie-II-contents}{\PrintNumber{141}{141}} It is clear from the outset that equations \hyperlink{lie-tg-II-en-Kap-5-Eq-33}{(33)} represent a transformation in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, but it is also easy to show that they represent a contact transformation. For if we divide the condition-equation \hyperlink{lie-tg-II-en-Kap-5-Eq-31}{(31)} by $q'_{n+1}$, or, what amounts to the same thing, by $Q_{n+1}$, then with the aid of equations \hyperlink{lie-tg-II-en-Kap-5-Eq-32}{(32)}, \hyperlink{lie-tg-II-en-Kap-5-Eq-32p}{(32$'$)} it takes the form
\[
dz' - p_1' dx_1' - \cdots - p_n' dx_n' = \frac{q_{n+1}}{Q_{n+1}} (dz - p_1 dx_1 - \cdots - p_n dx_n).
\]
Here the factor multiplying $dz - p_1 dx_1 - \cdots - p_n dx_n$ depends on the $q$ only through their ratios and is therefore a function $\rho$ of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. We thus have the condition-equation
\hypertarget{lie-tg-II-en-Kap-5-Eq-34}{}
\begin{equation}
dz' - p_1' dx_1' - \cdots - p_n' dx_n' = \rho(z, x, p) \cdot (dz - p_1 dx_1 - \cdots - p_n dx_n) \tag{34}
\end{equation}
relating the $z', x', p', z, x, p$. It of course holds by virtue of the transformation equations \hyperlink{lie-tg-II-en-Kap-5-Eq-33}{(33)}, just as the condition-equation \hyperlink{lie-tg-II-en-Kap-5-Eq-31}{(31)} holds by virtue of the transformation equations \hyperlink{lie-tg-II-en-Kap-5-Eq-30}{(30)}. This proves that \hyperlink{lie-tg-II-en-Kap-5-Eq-33}{(33)} really is a contact transformation in the $z, x, p$.

Conversely, suppose now that we are given any contact transformation in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, that is, a transformation
\hypertarget{lie-tg-II-en-Kap-5-Eq-35}{}
\begin{gather}
z' = \mathsf{Z}(z, x, p), \quad x_i' = \Xi_i(z, x, p), \quad p_i' = \Pi_i(z, x, p) \tag{35} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
by virtue of which the equation
\hypertarget{lie-tg-II-en-Kap-5-Eq-36}{}
\begin{equation}
dz' - p_1' dx_1' - \cdots - p_n' dx_n' = \sigma(z, x, p) \cdot (dz - p_1 dx_1 - \cdots - p_n dx_n) \tag{36}
\end{equation}
holds. If we set
\hypertarget{lie-tg-II-en-Kap-5-Eq-37}{}
\begin{equation}
\left\{
\begin{gathered}
z = y_{n+1}, \; z' = y'_{n+1}, \; x_i = y_i, \; x'_i = y'_i \\
p_i = \frac{-q_i}{q_{n+1}}, \; p'_i = \frac{-q'_i}{q'_{n+1}}, \; \sigma = \frac{q_{n+1}}{q'_{n+1}}
\end{gathered}
\right. \tag{37} \Sic{2-K040} \end{equation}
here, the condition-equation \hyperlink{lie-tg-II-en-Kap-5-Eq-36}{(36)} takes the form
\[
q'_1 dy'_1 + \cdots + q'_{n+1} dy'_{n+1} = q_1 dy_1 + \cdots + q_{n+1} dy_{n+1},
\]
and the system of equations
\hypertarget{lie-tg-II-en-Kap-5-Eq-38}{}
\begin{equation}
\left\{
\begin{alignedat}{2}
&y'_{n+1} &&= \mathsf{Z}\left(y_{n+1}, \, y_1, \dots, y_n, \, \frac{-q_1}{q_{n+1}}, \, \dots, \frac{-q_n}{q_{n+1}}\right) \\
&y'_i &&= \Xi_i\left(y_{n+1}, \, y_1, \dots, y_n, \, \frac{-q_1}{q_{n+1}}, \, \dots, \frac{-q_n}{q_{n+1}}\right) \\
&q'_{n+1} &&= \frac{q_{n+1}}{\sigma\left(y_{n+1}, \, y_1, \dots, y_n, \, \frac{-q_1}{q_{n+1}}, \, \dots, \frac{-q_n}{q_{n+1}}\right)} \\
&q'_i &&= - \frac{q_{n+1}}{\sigma} \cdot \Pi_i\left(y_{n+1}, \, y_1, \dots, y_n, \, \frac{-q_1}{q_{n+1}}, \, \dots, \frac{-q_n}{q_{n+1}}\right)
\end{alignedat}
\right. \tag{38} \Sic{2-K041} \end{equation}
\Folio{142}{Chapter 5}{lie-II-contents}{\PrintNumber{142}{142}} clearly satisfies this condition-equation and so represents a homogeneous contact transformation. One more thing is clear: if the transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-35}{(35)} coincides with \hyperlink{lie-tg-II-en-Kap-5-Eq-33}{(33)}, so that the identities
\[
\mathsf{Z} = Z, \quad \Xi_i = X_i, \quad \Pi_i = P_i, \quad \sigma = \rho
\]
hold, then the transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-38}{(38)} coincides with the transformation \hyperlink{lie-tg-II-en-Kap-5-Eq-30}{(30)}.

The preceding argument shows that from every homogeneous contact transformation in $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ we can find a uniquely determined contact transformation in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, and conversely. It follows first that we can give all the contact transformations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ at once if we know all the homogeneous contact transformations in $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$, and that the converse holds as well. \textit{At the same time, however, we have established a univalent invertible\deutsch{eindeutig umkehrbar} correspondence between these two kinds of contact transformation: to each transformation of the first kind there corresponds one definite transformation of the second kind, and conversely}; if we start with a transformation of either kind, find the corresponding transformation of the other kind, and then find the transformation of the first kind that corresponds to that one, we always get back the original transformation.

The idea behind the connection just described between the two kinds of contact transformation becomes clear once we notice that we may use either $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ or $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ as element coordinates in $(n + 1)$-times extended point space, and that every contact transformation of this space is a transformation of its elements. For it follows that we can write every contact transformation of $(n + 1)$-times extended space both in the variables $z, x, p$ and in the variables $y, q$; when we do so, we get exactly the correspondence described above between contact transformations in the $z, x, p$ and homogeneous contact transformations in the $y, q$.

As we saw on \hyperlink{lie-tg-II-en-S-118}{p.~118}, the totality of all contact transformations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ forms an infinite group. So if $S$ and $T$ are any two contact transformations in the $z, x, p$ and we execute first $S$ and then $T$, the resulting transformation $ST$ is of the same kind. Now let $\mathfrak{S}$ and $\mathfrak{T}$ be the two homogeneous contact transformations in $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ corresponding to $S$ and $T$ in that order. Then by \hyperlink{lie-tg-II-en-S-138}{p.~138} f. $\mathfrak{ST}$ is also a homogeneous contact transformation, and it is plainly the one that corresponds to the transformation $ST$. \textit{The infinite group of all contact transformations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ and the infinite group of all homogeneous contact transformations in $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ are therefore \emph{holoedrically isomorphic}\deutsch{holoedrisch isomorph} under the univalent invertible correspondence between their transformations described above.}

\leavevmode \Folio{143}{Chapter 5}{lie-II-contents}{\PrintNumber{143}{143}} The connection developed here between the two kinds of contact transformation we have been discussing lets us turn any proposition about contact transformations of one kind into a proposition about contact transformations of the other. We will first apply this \textit{general principle}\EDNote{fn43}{143}{*)}{The general principle stated in the text was formulated and put to use in the Verhandlungen der Ges. d. W. zu Christiania, March 1873.} to the following proposition (see \hyperlink{lie-tg-II-en-S-136}{p.~136}, \hyperlink{lie-tg-II-en-Kap-5-Satz-14}{Proposition~14}):

For the functions $Y_1, \dots, Y_{n+1},\allowbreak{} Q_1, \dots, Q_{n+1}$ of the variables $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ to satisfy the equation
\[
Q_1 dY_1 + \cdots + Q_{n+1} dY_{n+1} = q_1 dy_1 + \cdots + q_{n+1} dy_{n+1}
\]
identically, it is necessary and sufficient that the equations
\hypertarget{lie-tg-II-en-Kap-5-Eq-39}{}
\begin{equation}
\left\{
\begin{gathered}
(Q_i Q_\kappa) = (Q_i Y_\kappa) = (Y_i Y_\kappa) = 0 \; {\scriptstyle (i \neq \kappa)}, \quad (Q_i Y_i) = 1 \\
\sum_{\nu=1}^{n+1} q_\nu \frac{\partial Y_i}{\partial q_\nu} = 0, \quad \sum_{\nu=1}^{n+1} q_\nu \frac{\partial Q_i}{\partial q_\nu} = Q_i \\
\range{i, \kappa = 1 \cdots n + 1}
\end{gathered}
\right. \tag{39}
\end{equation}
be satisfied identically.

To turn this proposition into one about contact transformations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, we must, as explained above, take as variables in place of the $y, q$ the quantities
\begin{gather*}
z = y_{n+1}, \quad x_1 = y_1, \dots, x_n = y_n \\
p_1 = -\frac{q_1}{q_{n+1}}, \dots, p_n = -\frac{q_n}{q_{n+1}},
\end{gather*}
form the functions
\hypertarget{lie-tg-II-en-Kap-5-Eq-40}{}
\begin{equation}
\left\{
\begin{gathered}
Y_{n+1}(y, q) = Z(z, x, p), \quad Y_i(y, q) = X_i(z, x, p) \\
\frac{-Q_i(y, q)}{Q_{n+1}(y, q)} = P_i(z, x, p), \quad \frac{q_{n+1}}{Q_{n+1}(y, q)} = \rho(z, x, p),
\end{gathered}
\right. \tag{40}
\end{equation}
and then derive from each of the relations \hyperlink{lie-tg-II-en-Kap-5-Eq-39}{(39)} the equivalent relation it gives between the functions $Z,\allowbreak{} X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n,\allowbreak{} \rho$.

Before carrying out the calculation just indicated, we give a formula that will be useful both here and later:

\textit{If $F$ and $\Phi$ are functions of the quantities}
\[
y_1, \dots, y_{n+1}, \quad \frac{q_1}{q_{n+1}}, \dots, \frac{q_n}{q_{n+1}}
\]
\textit{and we set} \Folio{144}{Chapter 5}{lie-II-contents}{\PrintNumber{144}{144}}
\begin{gather*}
y_{n+1} = z, \quad y_1 = x_1, \dots, y_n = x_n \\
\frac{q_1}{q_{n+1}} = -p_1, \dots, \frac{q_n}{q_{n+1}} = -p_n,
\end{gather*}
\textit{then we have the formula}
\hypertarget{lie-tg-II-en-Kap-5-Eq-41}{}
\begin{equation}
(F\Phi)_{yq} = -\frac{1}{q_{n+1}} [F\Phi]_{zxp}. \tag{41}
\end{equation}

The proof is very simple. For we have
\begin{gather*}
\frac{\partial F}{\partial y_{n+1}} = \frac{\partial F}{\partial z}, \quad \frac{\partial F}{\partial y_i} = \frac{\partial F}{\partial x_i}, \quad \frac{\partial F}{\partial q_i} = -\frac{1}{q_{n+1}} \frac{\partial F}{\partial p_i} \\
\frac{\partial F}{\partial q_{n+1}} = \sum_{\nu=1}^n \frac{q_\nu}{q_{n+1}^2} \frac{\partial F}{\partial p_\nu} = -\frac{1}{q_{n+1}} \sum_{\nu=1}^n p_\nu \frac{\partial F}{\partial p_\nu} \\
\range{i = 1 \cdots n},
\end{gather*}
and the corresponding formulas hold for $\Phi$. Equation~\hyperlink{lie-tg-II-en-Kap-5-Eq-41}{(41)} follows at once.

We now turn to deriving the relations between $Z,\allowbreak{} X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n,\allowbreak{} \rho$ that follow from equations \hyperlink{lie-tg-II-en-Kap-5-Eq-39}{(39)}.

By \hyperlink{lie-tg-II-en-Kap-5-Eq-41}{(41)}, the equations
\[
(Y_i Y_\kappa)_{yq} = 0 \range{i, \kappa = 1 \cdots n + 1}
\]
take the form
\hypertarget{lie-tg-II-en-Kap-5-Eq-A}{}
\begin{equation}
[X_i X_\kappa] = 0, \quad [X_i Z] = 0 \range{i, \kappa = 1 \cdots n}. \tag{A}
\end{equation}
Further, we have
\[
(q_{n+1} F)_{yq} = \frac{\partial F}{\partial y_{n+1}} = \frac{\partial F}{\partial z},
\]
so that
\begin{align*}
(Q_{n+1} Y_{n+1})_{yq} &= \left(\frac{q_{n+1}}{\rho}, \, Z\right)_{yq} \\
&= \frac{1}{\rho} \frac{\partial Z}{\partial z} + \frac{1}{\rho^2} [\rho Z]_{zxp}.
\end{align*}
In other words, the equation $(Q_{n+1} Y_{n+1}) = 1$ is equivalent to the following:
\hypertarget{lie-tg-II-en-Kap-5-Eq-B}{}
\begin{equation}
[\rho Z] + \rho \frac{\partial Z}{\partial z} - \rho^2 = 0. \tag{B}
\end{equation}
A very similar calculation shows that from the equations
\[
(Q_{n+1} Y_i) = 0, \quad (Q_{n+1} Q_i) = 0 \range{i = 1 \cdots n}
\]
we get the following:\PrintNote{fn44}{144\,*)}{Formulas \hyperlink{lie-tg-II-en-Kap-5-Eq-B}{(B)} and \hyperlink{lie-tg-II-en-Kap-5-Eq-C}{(C)} in the text were first stated by Mr.~Darboux, Bulletin des sciences mathématiques, 1882.}
\hypertarget{lie-tg-II-en-Kap-5-Eq-C}{}
\begin{gather}
[\rho X_i] + \rho \frac{\partial X_i}{\partial z} = 0, \quad [\rho P_i] + \rho \frac{\partial P_i}{\partial z} = 0.\text{\EDMark{fn44}{*)}} \tag{C} \\
\range{i = 1 \cdots n}. \notag
\end{gather}
\Folio{145}{Chapter 5}{lie-II-contents}{\PrintNumber{145}{145}} Next, for $i = 1 \cdots n$ we have
\begin{align*}
(Q_i Y_i) &= -(Q_{n+1} P_i, \, Y_i) = -P_i (Q_{n+1} Y_i) - Q_{n+1} (P_i Y_i) \\
&= \frac{Q_{n+1}}{q_{n+1}} [P_i X_i] = \frac{1}{\rho} [P_i X_i],
\end{align*}
so, since $(Q_i Y_i)$ has the value $1$,
\hypertarget{lie-tg-II-en-Kap-5-Eq-D}{}
\begin{equation}
[P_i X_i] = \rho \range{i = 1 \cdots n}. \tag{D}
\end{equation}
In the same way, from
\begin{gather*}
(Q_i Y_\kappa) = 0, \quad (Q_i Y_{n+1}) = 0 \\
\range{i, \kappa = 1 \cdots n; \; i \neq \kappa}
\end{gather*}
we get the relations
\hypertarget{lie-tg-II-en-Kap-5-Eq-E}{}
\begin{gather}
[P_i X_\kappa] = 0, \quad [P_i Z] = \rho P_i \tag{E} \\
\range{i, \kappa = 1 \cdots n; \; i \neq \kappa} \notag,
\end{gather}
and from
\[
(Q_i Q_\kappa) = 0 \range{i, \kappa = 1 \cdots n}
\]
the relations
\hypertarget{lie-tg-II-en-Kap-5-Eq-F}{}
\begin{equation}
[P_i P_\kappa] = 0 \range{i, \kappa = 1 \cdots n}. \tag{F}
\end{equation}
The homogeneity conditions
\begin{gather*}
\sum_{\nu=1}^{n+1} q_\nu \frac{\partial Y_i}{\partial q_\nu} = 0, \quad \sum_{\nu=1}^{n+1} q_\nu \frac{\partial Q_i}{\partial q_\nu} = Q_i \\
\range{i = 1 \cdots n + 1}
\end{gather*}
are all that remain, but they give no relations between the functions $Z, X, P, \rho$.

Thus equations \hyperlink{lie-tg-II-en-Kap-5-Eq-39}{(39)} give the relations \hyperlink{lie-tg-II-en-Kap-5-Eq-A}{(A)} $\cdots$ \hyperlink{lie-tg-II-en-Kap-5-Eq-F}{(F)} between the $Z, X, P, \rho$, so we can state the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{18}\textit{For $2n + 2$ functions $Z,\allowbreak{} X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n,\allowbreak{} \rho$ of the $2n + 1$ variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ to satisfy the equation}
\hypertarget{lie-tg-II-en-Kap-5-Eq-42}{}
\begin{equation}
dZ - P_1 dX_1 - \cdots - P_n dX_n = \rho (dz - p_1 dx_1 - \cdots - p_n dx_n) \tag{42}
\end{equation}
\textit{identically, it is necessary and sufficient that the equations}
\hypertarget{lie-tg-II-en-Kap-5-Eq-43}{}
\begin{equation}
\left\{
\begin{array}{l@{\;\;}c}
\text{(43\,a)} & \displaystyle [P_i P_\kappa] = [P_i X_\kappa] = [X_i X_\kappa] = 0 \; {\scriptstyle (i \neq \kappa)}, \; [P_i X_i] = \rho, \\[6pt]
\text{(43\,b)} & \displaystyle [X_i Z] = 0, \; [P_i Z] = \rho P_i, \; \rho \neq 0 \\[6pt]
\text{(43\,c)} & \displaystyle [\rho X_i] + \rho \frac{\partial X_i}{\partial z} = [\rho P_i] + \rho \frac{\partial P_i}{\partial z} = [\rho Z] + \rho \frac{\partial Z}{\partial z} - \rho^2 = 0 \\[8pt]
& \range{i, \kappa = 1 \cdots n}
\end{array}
\right. \tag{43}
\end{equation}
\textit{be satisfied identically.}

This proposition is really only another form of the general \hyperlink{lie-tg-II-en-Thm-14}{Theorem~14} on homogeneous contact transformations stated on \hyperlink{lie-tg-II-en-S-137}{p.~137}. It differs from the earlier \hyperlink{lie-tg-II-en-Kap-5-Satz-4}{Proposition~4}, \hyperlink{lie-tg-II-en-S-122}{p.~122}, only in that equations (43 c) have been added to equations \hyperlink{lie-tg-II-en-Kap-5-Eq-8}{(8)} from that proposition. \hyperlink{lie-tg-II-en-Kap-5-Satz-18}{Proposition~18} in the text says \Folio{146}{Chapter 6}{lie-II-contents}{\PrintNumber{146}{146}} a little more in one respect than \hyperlink{lie-tg-II-en-Kap-5-Satz-4}{Proposition~4} just cited: it shows that equations (43 c) also follow from the fact that equation \hyperlink{lie-tg-II-en-Kap-5-Eq-42}{(42)} holds. On the other hand, the earlier \hyperlink{lie-tg-II-en-Kap-5-Satz-4}{Proposition~4} says more in that it shows that equations (43 a) and (43 b) alone are already necessary and sufficient for \hyperlink{lie-tg-II-en-Kap-5-Eq-42}{(42)} to hold. Taken together, the two propositions show that equations (43 c) follow from equations (43 a) and (43 b) jointly.

If in formulas (43 c) we give $\rho$ the value $\rho = 1$, we find the equations
\[
\frac{\partial X_i}{\partial z} = 0, \quad \frac{\partial P_i}{\partial z} = 0, \quad \frac{\partial Z}{\partial z} = 1,
\]
which give us the following proposition, familiar from the theory of Pfaff's problem:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{5}{19}\textit{If $2n + 1$ quantities $Z$, $X_1, \dots, X_n$, $P_1, \dots, P_n$ satisfy the identity}
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = dz - p_1 dx_1 - \cdots - p_n dx_n,
\]
\textit{then they have the form}
\[
Z = z + \Omega(x, p), \quad X_\kappa = A_\kappa(x, p), \quad P_\kappa = B_\kappa(x, p).
\]

We can also get this proposition, incidentally, by applying the general principle on \hyperlink{lie-tg-II-en-S-142}{p.~142} f. to the note in the text on \hyperlink{lie-tg-II-en-S-138}{p.~138}.

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{6}{Determination of All Contact Transformations without Integration. Their Characteristic Properties.}{Chapter 6. Determination of All Contact Transformations without Integration. Their Characteristic Properties.}

In what precedes we considered three different kinds of contact transformation, and in each kind we completely characterized the functions that occur by certain differential relations, so that finding all the contact transformations in any one of these three categories has been reduced to integrating certain differential equations. But this tells us nothing yet about how extensive the three categories are or how general the contact transformations they contain are; it is only by examples that we have satisfied ourselves that each of the three categories is in fact represented by contact transformations.

Later we will develop general methods for integrating the differential equations just mentioned and so gain a complete understanding of the nature of the arbitrary elements \Folio{147}{Chapter 6}{lie-II-contents}{\PrintNumber{147}{147}} on which a contact transformation depends. For now we will take another route to find all contact transformations, a route that requires no integrations, only differentiations and eliminations. Even this will give us an overview of the extent of the three categories.

In the second part of the chapter we develop a series of characteristic properties of the contact transformations of an $(n+1)$-times extended space; in particular, we examine what a contact transformation does to the point manifolds of that space.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{39}

First we seek all \textit{homogeneous} contact transformations, that is, all transformations
\hypertarget{lie-tg-II-en-Kap-6-Eq-1}{}
\begin{gather}
x_i' = X_i(x_1, \dots, x_n, p_1, \dots, p_n), \quad p_i' = P_i(x_1, \dots, x_n, p_1, \dots, p_n) \tag{1} \\
\range{i = 1 \cdots n} \notag
\end{gather}
by virtue of which the equation
\hypertarget{lie-tg-II-en-Kap-6-Eq-2}{}
\begin{equation}
p_1 dx_1 + \cdots + p_n dx_n - p_1' dx_1' - \cdots - p_n' dx_n' = 0 \tag{2}
\end{equation}
becomes an identity.

\textit{Equation} \hyperlink{lie-tg-II-en-Kap-6-Eq-2}{(2)} \textit{can be viewed as a Pfaffian equation in the $4n$ variables $x_i, p_i, x_i', p_i'$.} From this point of view, we can say that a transformation of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-1}{(1)} is a homogeneous contact transformation if and only if the $2n$-term system of equations \hyperlink{lie-tg-II-en-Kap-6-Eq-1}{(1)} in the $4n$ variables $x_i, p_i, x_i', p_i'$ satisfies the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-6-Eq-2}{(2)}. Thus we find all homogeneous contact transformations \hyperlink{lie-tg-II-en-Kap-6-Eq-1}{(1)} if we determine, in the $4n$ variables $x_i, p_i, x_i', p_i'$, all $2n$-term systems of equations that satisfy the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-6-Eq-2}{(2)} and can be solved both with respect to $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ and with respect to $x_1, \dots, x_n$, $p_1, \dots, p_n$.

We can very easily write down all $2n$-term systems of equations that satisfy the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-6-Eq-2}{(2)}, since on \hyperlink{lie-tg-II-en-S-83}{p.~83} f. we already learned how to give all $m$-term systems of equations in $x_1, \dots, x_m$, $p_1, \dots, p_m$ that satisfy the Pfaffian equation
\[
p_1 dx_1 + \cdots + p_m dx_m = 0.
\]
In those formulas we need only set $m = 2n$ and then replace $x_{n+1}, \dots, x_{2n}$, $p_{n+1}, \dots, p_{2n}$ by $x_1', \dots, x_n'$, $-p_1', \dots, -p_n'$, in that order. This gives us the following:

If we set aside the system of equations $p_i = 0,\allowbreak{} \,\allowbreak{} p_i' = 0 \range{i = 1 \allowbreak{}\cdots n}$, \Folio{148}{Chapter 6}{lie-II-contents}{\PrintNumber{148}{148}} which is altogether irrelevant here, we get the most general $2n$-term system of equations satisfying the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-6-Eq-2}{(2)} by eliminating the $q$ quantities $\lambda_1, \dots, \lambda_q$ from the $2n + q$ equations
\hypertarget{lie-tg-II-en-Kap-6-Eq-3}{}
\begin{equation}
\left\{
\begin{array}{@{}l@{\quad}c@{}}
\text{(3\,a)} & \Omega_1(x_1, \dots, x_n, x_1', \dots, x_n') = 0, \dots, \Omega_q(x_1, \dots, x_n, x_1', \dots, x_n') = 0 \\[6pt]
\text{(3\,b)} & \displaystyle - p_i + \lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i} = 0 \qquad \range{i = 1 \cdots n} \\[10pt]
\text{(3\,c)} & \displaystyle \phantom{-} p_i' + \lambda_1 \frac{\partial \Omega_1}{\partial x_i'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i'} = 0 \qquad \range{i = 1 \cdots n}
\end{array}
\right. \tag{3}
\end{equation}
(cf. \hyperlink{lie-tg-II-en-S-83}{p.~83} f.).

Here $q$ may be any of the numbers $1, 2, \dots, 2n$\Sic{2-K043}, and $\Omega_1, \dots, \Omega_q$ are arbitrary functions of their arguments, except that (cf. \hyperlink{lie-tg-II-en-S-35}{p.~35}) not all the $q \times q$ determinants of the matrix
\hypertarget{lie-tg-II-en-Kap-6-Eq-M}{}
\begin{equation}
\begin{vmatrix}
\dfrac{\partial \Omega_1}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n} & \dfrac{\partial \Omega_1}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n'} \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial \Omega_q}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n} & \dfrac{\partial \Omega_q}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n'}
\end{vmatrix} \tag{M} \Sic{2-K044} \end{equation}
may vanish by virtue of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$. In that case, the $(2n + q)$-term system of equations \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, $x_1', \dots, x_n'$, $p_1', \dots, p_n'$, $\lambda_1, \dots, \lambda_q$ is clearly such that not all the $(2n + q) \times (2n + q)$ determinants of the corresponding matrix vanish by virtue of \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)}. On the other hand, eliminating $\lambda_1, \dots, \lambda_q$ from \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} certainly does give a $2n$-term system of equations.

From the $2n$-term systems of equations that come from systems of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} when we eliminate the $\lambda$, we still have to select\EDNote{fn45}{148}{*)}{Pfaff, Jacobi, and Clebsch showed long ago that \textit{transformations} between the $x', p'$ and the $x, p$ that arise by eliminating $\lambda_1, \dots, \lambda_q$ from $2n + q$ equations of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} give the most general transition from one $2n$-term canonical form of a Pfaffian expression to another canonical form of the same expression. But these earlier works do not discuss the connection between this problem of transforming a Pfaffian expression and the general problem of finding all analytic transformations. On the other hand, it had remained an open question under what conditions $2n + q$ equations of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)}, after elimination of the parameters $\lambda$, give a \textit{transformation} between the $x', p'$ and the $x, p$.} those that \Folio{149}{Chapter 6}{lie-II-contents}{\PrintNumber{149}{149}} can be solved both with respect to the $x', p'$ and with respect to the $x, p$. For the totality of homogeneous contact transformations in the $x, p$ consists precisely of all systems of equations with this particular property.

For $2n + q$ equations of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} to give, after elimination of the $\lambda$, a $2n$-term system of equations solvable with respect to $x_1', \dots, x_n'$, $p_1', \dots, p_n'$, it is necessary and sufficient that the equations themselves be solvable with respect to $x_1', \dots, x_n'$, $\lambda_1, \dots, \lambda_q$, $p_1', \dots, p_n'$. To express this condition conveniently, we set
\[
\lambda_1 \Omega_1 + \cdots + \lambda_q \Omega_q = W,
\]
so that equations (3 b) and (3 c) take the form
\hypertarget{lie-tg-II-en-Kap-6-Eq-3bp}{}
\begin{align}
- p_i + \frac{\partial W}{\partial x_i} &= 0 \qquad \range{i = 1 \cdots n} \tag{3\,b$'$} \\
 p_i' + \frac{\partial W}{\partial x_i'} &= 0 \qquad \range{i = 1 \cdots n}. \tag{3\,c$'$}
\end{align}
Now solvability of \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} with respect to the $x', \lambda, p'$ comes down to the functional determinant of
\[
\Omega_1, \dots, \Omega_q, \quad - p_1 + \frac{\partial W}{\partial x_1}, \dots, - p_n + \frac{\partial W}{\partial x_n}, \quad p_1' + \frac{\partial W}{\partial x_1'}, \dots, p_n' + \frac{\partial W}{\partial x_n'}
\]
with respect to $x_1', \dots, x_n'$, $\lambda_1, \dots, \lambda_q$, $p_1', \dots, p_n'$ not vanishing by virtue of \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)}. But this $(2n + q) \times (2n + q)$ functional determinant reduces at once to the $(n + q) \times (n + q)$ functional determinant of
\[
\Omega_1, \dots, \Omega_q, \quad - p_1 + \frac{\partial W}{\partial x_1}, \dots, - p_n + \frac{\partial W}{\partial x_n}
\]
with respect to $x_1', \dots, x_n'$, $\lambda_1, \dots, \lambda_q$; so it has the form
\hypertarget{lie-tg-II-en-Kap-6-Eq-4}{}
\begin{equation}
\Delta = \begin{vmatrix}
\dfrac{\partial \Omega_1}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n'} & 0 & \cdot & \cdot & \cdot & 0 \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial \Omega_q}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n'} & 0 & \cdot & \cdot & \cdot & 0 \\[8pt]
\dfrac{\partial^2 W}{\partial x_1 \partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial^2 W}{\partial x_1 \partial x_n'} & \dfrac{\partial \Omega_1}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_1} \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial^2 W}{\partial x_n \partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial^2 W}{\partial x_n \partial x_n'} & \dfrac{\partial \Omega_1}{\partial x_n} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n}
\end{vmatrix}. \tag{4}
\end{equation}
Equations~\hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} can thus be solved with respect to the $x', \lambda, p'$ if and only if $\Delta$ does not vanish by virtue of \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)}. But $\Delta$ is free of $p_1, \dots, p_n$, $p_1', \dots, p_n'$ and can therefore \Folio{150}{Chapter 6}{lie-II-contents}{\PrintNumber{150}{150}} vanish by virtue of \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} only if it already vanishes by virtue of (3 a) for every system of values $\lambda_1, \dots, \lambda_q$. Hence:

Equations of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} give, on elimination of the $\lambda$, a $2n$-term system of equations solvable with respect to $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ if and only if $\Delta$ does not vanish by virtue of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$.

The determinant $\Delta$ does not change when we exchange $x_1, \dots, x_n$, $p_1, \dots, p_n$ with $x_1', \dots, x_n'$, $- p_1',\allowbreak{} \dots, - p_n'$, respectively. So we see at once that the system of equations that comes from \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} when we eliminate the $\lambda$ can likewise be solved with respect to $x_1, \dots, x_n$, $p_1, \dots, p_n$ if and only if $\Delta$ does not vanish by virtue of \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)}.

If all the $q \times q$ determinants of the matrix \hyperlink{lie-tg-II-en-Kap-6-Eq-M}{(M)} vanished by virtue of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$, then $\Delta$ would clearly do the same. We can even see that $\Delta$ would vanish by virtue of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ if all the $q \times q$ determinants of either of the two matrices
\[
\begin{vmatrix}
\dfrac{\partial \Omega_1}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n'} \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial \Omega_q}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n'}
\end{vmatrix}
\quad
\begin{vmatrix}
\dfrac{\partial \Omega_1}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n} \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial \Omega_q}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n}
\end{vmatrix} \Sic{2-K045} \]
were zero by virtue of (3 a). Thus requiring that $\Delta$ not vanish by virtue of (3 a) does more than rule out all the $q \times q$ determinants of \hyperlink{lie-tg-II-en-Kap-6-Eq-M}{(M)} vanishing by virtue of (3 a); it actually requires \textit{that the equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ can be solved both with respect to $q$ of the $x'$ and with respect to $q$ of the $x$.}

We can now state the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{15}\textit{If the functions $\Omega_1, \dots, \Omega_q$ of the variables $x_1, \dots, x_n$, $x_1', \dots, x_n'$ are such that the determinant}
\begin{equation}
\Delta = \begin{vmatrix}
\dfrac{\partial \Omega_1}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_1}{\partial x_n'} & 0 & \cdot & \cdot & \cdot & 0 \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial \Omega_q}{\partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n'} & 0 & \cdot & \cdot & \cdot & 0 \\[8pt]
\dfrac{\partial^2 W}{\partial x_1 \partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial^2 W}{\partial x_1 \partial x_n'} & \dfrac{\partial \Omega_1}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_1} \\[8pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[4pt]
\dfrac{\partial^2 W}{\partial x_n \partial x_1'} & \cdot & \cdot & \cdot & \dfrac{\partial^2 W}{\partial x_n \partial x_n'} & \dfrac{\partial \Omega_1}{\partial x_n} & \cdot & \cdot & \cdot & \dfrac{\partial \Omega_q}{\partial x_n}
\end{vmatrix}, \tag{4}
\end{equation}
\Folio{151}{Chapter 6}{lie-II-contents}{\PrintNumber{151}{151}} \textit{in which $W = \lambda_1 \Omega_1 + \cdots + \lambda_q \Omega_q$, does not vanish by virtue of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ for all values of the $\lambda$, then eliminating the $\lambda$ from the equations}
\hypertarget{lie-tg-II-en-Kap-6-Eq-3p}{}
\begin{equation}\tag{$3'$}
\left\{\begin{gathered}
\Omega_1(x_1, \dots, x_n,\; x_1', \dots, x_n') = 0,\; \dots,\; \Omega_q(x_1, \dots, x_n,\; x_1', \dots, x_n') = 0 \\
- p_i + \frac{\partial W}{\partial x_i} = 0,\; p_i' + \frac{\partial W}{\partial x_i'} = 0
\end{gathered}\right.
\range{i = 1 \cdots n}
\end{equation}
\textit{gives a $2n$-term system of equations that can be solved both with respect to $x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n'$ and with respect to $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ and that determines a homogeneous contact transformation. If we choose $\Omega_1, \dots, \Omega_q$ as generally as possible subject to $\Delta$ not vanishing by virtue of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$, and give the integer $q$ in turn the values $1, 2, \dots, n$, we get all homogeneous contact transformations in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. The system of equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ can always be solved both with respect to $q$ of the $x'$ and with respect to $q$ of the $x$.}\EDNote{fn46}{151}{*)}{Lie, Math. Ann. vols.~V, VIII, and XI, p.~547; Archiv for Math., vol.~I, Christiania 1876.}

We should also mention that $\Delta$ is an entire homogeneous function of degree $(n - q)$ in $\lambda_1, \dots, \lambda_q$, and that we can express the requirement that $\Delta$ not vanish by virtue of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ for all values of the $\lambda$ in another way: not all the coefficients of this entire homogeneous function in the $\lambda$ are to vanish by virtue of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$.

If we think of equations \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} as solved with respect to $x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n',\allowbreak{} \lambda_1, \dots, \lambda_q$, the $x'$ are homogeneous functions of order zero in the $p$ and the $p'$ homogeneous functions of first order, as they must be in a homogeneous contact transformation.

For if we want to express $x_1', \dots, x_n'$ in terms of the $x, p$, we first eliminate the $\lambda$ from equations (3 b). We can do this by forming the $n - 1$ equations
\[
\frac{p_\kappa}{p_n} = \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_\kappa} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_\kappa}}{\lambda_1 \frac{\partial \Omega_1}{\partial x_n} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_n}}
\range{\kappa = 1 \cdots n - 1}
\]
and then eliminating the ratios of the $\lambda$ from them. In this way we get $n - q$ equations between $x_1', \dots, x_n',\allowbreak{} x_1, \dots, x_n$, \Folio{152}{Chapter 6}{lie-II-contents}{\PrintNumber{152}{152}} $p_1, \dots, p_n$ in which only the ratios of the $p$ occur. If we add equations \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3a)}, we therefore get $x_1', \dots, x_n'$ expressed as functions of
\[
x_1, \dots, x_n,\; \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}.
\]
If we substitute the values found for $x_1', \dots, x_n'$ in \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3b)} and solve the resulting equations with respect to $\lambda_1, \dots, \lambda_q$, then $\lambda_1, \dots, \lambda_q$ are functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that are homogeneous of first order in the $p$. Finally, equations \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3c)} show that the $p'$ are functions of the $x$ and $p$ of the same kind as the $\lambda$.

If the system of equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ is such that the determinant $\Delta$ vanishes by virtue of it, then the system that comes from \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} when we eliminate the $\lambda$ can be solved neither with respect to the $x', p'$ nor with respect to the $x, p$. Hence from equations \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)} we can derive certain relations among the $x, p$ alone and likewise certain relations among the $x', p'$ alone.

For exactly $m$ independent relations among the $x, p$ alone to follow from \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)}, or equivalently from (3 a) and (3 b), it is necessary and sufficient that, along with the determinant $\Delta$, all its minors of orders $(n + q - 1)$, $\cdots$, $(n + q - m + 1)$ vanish by virtue of $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$, without all the minors of order $(n + q - m)$ vanishing as well. But if this condition is met, (3 a) and (3 c) clearly also give exactly $m$ independent relations among the $x', p'$ alone, and precisely as many relations of this kind follow from the whole system \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3)}.

Notice also that any relations that may arise among the $x, p$ alone are homogeneous in the $p$, and any relations among the $x', p'$ alone are likewise homogeneous in the $p'$.

Indeed, to find a relation among the $x, p$ alone, we must in any case eliminate the $\lambda$ from \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3a)} and \hyperlink{lie-tg-II-en-Kap-6-Eq-3}{(3b)}, and we can do so as before by first forming the equations
\[
\frac{p_i}{p_n} = \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i}}{\lambda_1 \frac{\partial \Omega_1}{\partial x_n} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_n}}
\range{i = 1, 2 \cdots n - 1}
\]
\Folio{153}{Chapter 6}{lie-II-contents}{\PrintNumber{153}{153}} and then eliminating the ratios of the $\lambda$ from them. All relations we get in this way are homogeneous in the $p$.

This gives us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{6}{1}\textit{If the $2n + q$ independent equations}
\begin{equation}\tag{3}
\left\{\begin{aligned}
&\Omega_1(x_1, \dots, x_n,\; x_1', \dots, x_n') = 0,\; \dots,\; \Omega_q = 0 \\
&- p_i + \lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i} = 0 \\
&\phantom{-{}} p_i' + \lambda_1 \frac{\partial \Omega_1}{\partial x_i'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i'} = 0
\end{aligned}\right.
\range{i = 1 \cdots n}
\end{equation}
\textit{give exactly $m \geqslant 0$ independent relations free of $\lambda_1, \dots, \lambda_q$ among the $x, p$ alone, then they also give exactly $m$ independent relations free of the $\lambda$ among the $x', p'$ alone. All such relations among the $x, p$ are homogeneous in the $p$, and those among the $x', p'$ are homogeneous in the $p'$.}\EDNote{fn47}{153}{*)}{Archiv for Math. vol.~I, Christiania 1876; Math. Ann. vol.~XI. The latter contains further investigations of the \textit{incomplete} contact transformations considered in the text.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{40}

We turn to finding the general contact transformations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, that is, the transformations
\hypertarget{lie-tg-II-en-Kap-6-Eq-5}{}
\begin{equation}\tag{5}
z' = Z(z, x, p),\; x_i' = X_i(z, x, p),\; p_i' = P_i(z, x, p)
\range{i = 1 \cdots n}
\end{equation}
that satisfy identically an equation of the form
\[
dz' - p_1' dx_1' - \cdots - p_n' dx_n' = \rho(dz - p_1 dx_1 - \cdots - p_n dx_n).
\]

To solve this problem, we set, as in \hyperlink{lie-tg-II-en-Kap-5}{Chap.~5},
\hypertarget{lie-tg-II-en-Kap-6-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{aligned}
&z = y_{n+1},\; z' = y_{n+1}',\; x_i = y_i,\; x_i' = y_i' \\
&\rho = \frac{q_{n+1}}{q_{n+1}'},\; p_i = \frac{- q_i}{q_{n+1}},\; p_i' = \frac{- q_i'}{q_{n+1}'}
\end{aligned}\right.
\range{i = 1 \cdots n},
\end{equation}
so that the equation after \hyperlink{lie-tg-II-en-Kap-6-Eq-5}{(5)}\Sic{2-K046} takes the form
\[
q_1' dy_1' + \cdots + q_{n+1}' dy_{n+1}' = q_1 dy_1 + \cdots + q_{n+1} dy_{n+1}.
\]
Then, as we know, the equations \Folio{154}{Chapter 6}{lie-II-contents}{\PrintNumber{154}{154}}
\hypertarget{lie-tg-II-en-Kap-6-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{aligned}
y_{n+1}' &= Z\left(y_{n+1},\; y_1, \dots, y_n,\; \frac{- q_1}{q_{n+1}},\; \dots, \frac{- q_n}{q_{n+1}}\right) \\
y_i' &= X_i\left(y_{n+1},\; y_1, \dots, y_n,\; \frac{- q_1}{q_{n+1}},\; \dots, \frac{- q_n}{q_{n+1}}\right) \\
q_{n+1}' &= \frac{q_{n+1}}{\rho\left(y_{n+1},\; y_1, \dots, y_n,\; \frac{- q_1}{q_{n+1}},\; \dots, \frac{- q_n}{q_{n+1}}\right)} \\
q_i' &= - \frac{q_{n+1}}{\rho\left(y_{n+1}, \dots, \frac{- q_n}{q_{n+1}}\right)} \cdot P_i\left(y_{n+1}, \dots, \frac{- q_n}{q_{n+1}}\right)
\end{aligned}\right.
\range{i = 1 \cdots n} \Sic{2-K047} \end{equation}
represent a homogeneous contact transformation in the variables $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$. Conversely, every homogeneous contact transformation in the $y, q$ gives a contact transformation in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ once we eliminate the variables $y', q', y, q$ from its equations with the aid of \hyperlink{lie-tg-II-en-Kap-6-Eq-6}{(6)} and then solve the resulting equations with respect to $z',\allowbreak{} x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n'$.

By \hyperlink{lie-tg-II-en-Thm-15}{Theorem~15} (\hyperlink{lie-tg-II-en-S-150}{p.~150}), we get the most general homogeneous contact transformation in $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ from the equations
\hypertarget{lie-tg-II-en-Kap-6-Eq-8}{}
\begin{equation}\tag{8}
\left\{\begin{gathered}
\Omega_1(y_{n+1},\; y_1, \dots, y_n,\; y_{n+1}',\; y_1', \dots, y_n') = 0,\; \dots,\; \Omega_q = 0 \\
\begin{aligned}
q_i &= \lambda_1 \frac{\partial \Omega_1}{\partial y_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial y_i} \\
- q_i' &= \lambda_1 \frac{\partial \Omega_1}{\partial y_i'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial y_i'}
\end{aligned}
\end{gathered}\right.
\range{i = 1 \cdots n + 1}
\end{equation}
by eliminating the $\lambda$. Here $q$ may be any of the numbers $1, 2, \dots, n + 1$, and the functions $\Omega_1, \dots, \Omega_q$ are to be chosen as generally as possible subject to the equations we get by eliminating the $\lambda$ being solvable with respect to $y_1', \dots, y_{n+1}',\allowbreak{} q_1', \dots, q_{n+1}'$; solvability with respect to the $y, q$ then follows of itself. Thus, to find the most general contact transformation in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, we need only eliminate the quantities $y, q, y', q'$ from \hyperlink{lie-tg-II-en-Kap-6-Eq-8}{(8)} with the aid of \hyperlink{lie-tg-II-en-Kap-6-Eq-6}{(6)}, which gives
\hypertarget{lie-tg-II-en-Kap-6-Eq-9}{}
\begin{equation}\tag{9}
\left\{\begin{gathered}
\Omega_1(z,\; x_1, \dots, x_n,\; z',\; x_1', \dots, x_n') = 0,\; \dots,\; \Omega_q = 0 \\
\begin{aligned}
p_i &= - \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i}}{\lambda_1 \frac{\partial \Omega_1}{\partial z} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial z}} \\
p_i' &= - \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_i'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i'}}{\lambda_1 \frac{\partial \Omega_1}{\partial z'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial z'}}
\end{aligned}
\end{gathered}\right.
\range{i = 1 \cdots n},
\end{equation}
\Folio{155}{Chapter 6}{lie-II-contents}{\PrintNumber{155}{155}} and we must now choose the system of equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ as generally as possible subject to the equations we get from \hyperlink{lie-tg-II-en-Kap-6-Eq-9}{(9)} by eliminating the $\lambda$ being solvable with respect to $z',\allowbreak{} x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n'$; they can then of course also be solved with respect to the $z, x, p$.

We thus have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{6}{2}\textit{The most general contact transformation in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ comes from the equations}
\begin{equation}\tag{9}
\left\{\begin{gathered}
\Omega_1(z,\; x_1, \dots, x_n,\; z',\; x_1', \dots, x_n') = 0,\; \dots,\; \Omega_q = 0 \\
\begin{aligned}
p_i &= - \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i}}{\lambda_1 \frac{\partial \Omega_1}{\partial z} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial z}} \\
p_i' &= - \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_i'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i'}}{\lambda_1 \frac{\partial \Omega_1}{\partial z'} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial z'}}
\end{aligned}
\end{gathered}\right.
\range{i = 1 \cdots n}
\end{equation}
\textit{by eliminating $\lambda_1, \dots, \lambda_q$. Here $q$ may be any of the numbers $1, 2, \dots, n + 1$; the $q$-term system of equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ is subject only to the restriction that the equations we get from} \hyperlink{lie-tg-II-en-Kap-6-Eq-9}{(9)} \textit{by eliminating the $\lambda$ must be solvable with respect to $z',\allowbreak{} x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n'$; solvability with respect to $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ then follows of itself.}

In addition, \hyperlink{lie-tg-II-en-Kap-6-Satz-1}{Proposition~1}, \hyperlink{lie-tg-II-en-S-153}{p.~153} gives us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{6}{3}\textit{If equations} \hyperlink{lie-tg-II-en-Kap-6-Eq-9}{(9)} \textit{give exactly $m \geqslant 0$ independent relations free of the $\lambda$ among $z',\allowbreak{} x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n'$ alone, then they also give exactly $m$ independent relations among the $z, x, p$ alone.}

Finally, by specializing \hyperlink{lie-tg-II-en-Kap-6-Satz-2}{Proposition~2} we find all contact transformations of the form
\hypertarget{lie-tg-II-en-Kap-6-Eq-10}{}
\begin{equation}\tag{10}
z' = Az + \Omega(x, p),\; x_i' = X_i(x, p),\; p_i' = P_i(x, p)
\range{i = 1 \cdots n}.
\end{equation}
Suppose we write down the relations between $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} z',\allowbreak{} x_1', \dots, x_n'$ that follow from \hyperlink{lie-tg-II-en-Kap-6-Eq-10}{(10)}, which we would do by eliminating $p_1, \dots, p_n$ from the first $n + 1$ equations \hyperlink{lie-tg-II-en-Kap-6-Eq-10}{(10)}. We see at once that these relations contain $z$ and $z'$ only in the combination $z' - Az$, so that they can be put in the form
\hypertarget{lie-tg-II-en-Kap-6-Eq-11}{}
\begin{equation}\tag{11}
\left\{\begin{aligned}
&z' - Az - V(x_1, \dots, x_n,\; x_1', \dots, x_n') = 0, \\
&U_1(x, x') = 0,\; \dots,\; U_{q-1}(x, x') = 0.
\end{aligned}\right.
\end{equation}

\leavevmode \Folio{156}{Chapter 6}{lie-II-contents}{\PrintNumber{156}{156}} Thus if the system of equations \hyperlink{lie-tg-II-en-Kap-6-Eq-9}{(9)} is to give a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-10}{(10)}, it must be possible to put the equations $\Omega_1 = 0, \dots, \Omega_q = 0$\Sic{2-K048} in the form \hyperlink{lie-tg-II-en-Kap-6-Eq-11}{(11)}. Conversely, if in \hyperlink{lie-tg-II-en-Kap-6-Eq-9}{(9)} we replace the equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$ by \hyperlink{lie-tg-II-en-Kap-6-Eq-11}{(11)}, we clearly get a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-10}{(10)}. Thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{16}\textit{The most general contact transformation in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ in which the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ are transformed among themselves comes from the $2n + q + 1$ independent equations}
\hypertarget{lie-tg-II-en-Kap-6-Eq-12}{}
\begin{gather}
\tag{12}
\left\{
\begin{gathered}
z' - Az - W(x_1, \dots, x_n, x_1', \dots, x_n') = 0,\ \Omega_1(x, x') = 0, \dots, \Omega_q(x, x') = 0 \\
\begin{aligned}
p_i &= \frac{-\lambda \frac{\partial W}{\partial x_i} + \lambda_1 \frac{\partial \Omega_1}{\partial x_i} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_i}}{\lambda A} \\
p_i' &= \frac{\lambda \frac{\partial W}{\partial x_i'} - \lambda_1 \frac{\partial \Omega_1}{\partial x_i'} - \cdots - \lambda_q \frac{\partial \Omega_q}{\partial x_i'}}{\lambda}
\end{aligned}
\end{gathered}
\right. \\
\notag
\range{i = 1 \cdots n}
\end{gather}
\textit{by eliminating $\lambda,\allowbreak{} \lambda_1, \dots, \lambda_q$. Here $A$ is an arbitrary nonzero constant, $q$ may be any of the numbers $0, 1, 2, \dots, n$, and finally $W,\allowbreak{} \Omega_1, \dots, \Omega_q$ are arbitrary functions of their arguments, subject only to the restriction that the equations we get from} \hyperlink{lie-tg-II-en-Kap-6-Eq-12}{(12)} \textit{by eliminating the $\lambda$ must be solvable with respect to the $z', x', p'$; solvability with respect to the $z, x, p$ then follows of itself.}\EDNote{fn48}{156}{*)}{Lie, Zur analytischen Theorie der Berührungstransformationen, Verhandlungen der Ges. d. W. zu Christiania, June 1873; Math. Ann. vol.~VIII.}

If in equations \hyperlink{lie-tg-II-en-Kap-6-Eq-12}{(12)} we set the constant $A = 1$ and the function $W = 0$ and then drop the equation $z' - z = 0$, we return, as we must, to the formulas in \hyperlink{lie-tg-II-en-Thm-15}{Theorem~15}, \hyperlink{lie-tg-II-en-S-150}{p.~150} for the most general homogeneous contact transformation in $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{41}

Suppose we are given, in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, any system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$ that satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$. If we now apply to this system of equations any contact transformation
\begin{gather*}
z' = Z(z, x_1, \dots, x_n, p_1, \dots, p_n),\ x_i' = X_i,\ p_i' = P_i \\
\range{i = 1 \cdots n},
\end{gather*}
\Folio{157}{Chapter 6}{lie-II-contents}{\PrintNumber{157}{157}} we get a new system of equations $\Phi_1' = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m' = 0$ in $z',\allowbreak{} x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n'$ which, by \hyperlink{lie-tg-II-en-S-41}{p.~41}, satisfies the Pfaffian equation into which $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ goes over under the transformation. Under our assumption, however, the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
becomes $dz' - p_1' dx_1' - \cdots - p_n' dx_n' = 0$\Sic{2-K049}; so we see:

\textit{Under a contact transformation in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, every system of equations satisfying the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ goes over into a system of equations of the same kind.}

To show that the converse holds as well, we first give a lemma:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{6}{4}\textit{The equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ is the only Pfaffian equation satisfied by all systems of equations of the form}
\hypertarget{lie-tg-II-en-Kap-6-Eq-13}{}
\begin{equation}
\tag{13}
z - F(x_1, \dots, x_n) = 0,\ p_1 - \frac{\partial F}{\partial x_1} = 0,\ \dots, p_n - \frac{\partial F}{\partial x_n} = 0.
\end{equation}

The proof of this proposition is very simple. Let
\hypertarget{lie-tg-II-en-Kap-6-Eq-14}{}
\begin{equation}
\tag{14}
A(z, x, p)dz + \sum_{i=1}^n B_i(z, x, p)dx_i + \sum_{i=1}^n C_i(z, x, p)dp_i = 0
\end{equation}
be any Pfaffian equation satisfied by all systems of equations of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-13}{(13)}. Then the equation
\[
\sum_{i=1}^n \left( A \frac{\partial F}{\partial x_i} + B_i + \sum_{\nu=1}^n C_\nu \frac{\partial^2 F}{\partial x_\nu \partial x_i} \right) dx_i = 0
\]
must become an identity under the substitution
\[
z = F,\ p_1 = \frac{\partial F}{\partial x_1},\ \dots, p_n = \frac{\partial F}{\partial x_n},
\]
whatever function of $x_1, \dots, x_n$ the function $F$ may be. Consequently the $n$ equations
\[
Ap_i + B_i + \sum_{\nu=1}^n C_\nu \frac{\partial^2 F}{\partial x_\nu \partial x_i} = 0 \range{i = 1 \cdots n}
\]
must be satisfied identically for all numerical values of the quantities
\[
z,\ x_1, \dots, x_n,\ p_1, \dots, p_n,\ \frac{\partial^2 F}{\partial x_\nu \partial x_i} \range{\nu, i = 1 \cdots n},
\]
and that can happen only if
\[
C_i \equiv 0,\ B_i \equiv - Ap_i \range{i = 1 \cdots n},
\]
\Folio{158}{Chapter 6}{lie-II-contents}{\PrintNumber{158}{158}} that is, if the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-6-Eq-14}{(14)} has the form
\[
A(dz - p_1 dx_1 - \cdots - p_n dx_n) = 0.
\]
This proves the proposition.

Now suppose we are given any transformation
\hypertarget{lie-tg-II-en-Kap-6-Eq-15}{}
\begin{gather}
\tag{15}
z' = Z(z, x, p),\ x_i' = \Xi_i(z, x, p),\ p_i' = \Pi_i(z, x, p) \\
\notag
\range{i = 1 \cdots n}
\end{gather}
that transfers every system of equations satisfying the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ to another of the same kind. We will show that this transformation is a contact transformation.

We apply the transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-15}{(15)} to an arbitrary system of equations of the form
\begin{equation}
\tag{13}
z - F(x_1, \dots, x_n) = 0,\ p_1 - \frac{\partial F}{\partial x_1} = 0,\ \dots, p_n - \frac{\partial F}{\partial x_n} = 0.
\end{equation}
Since \hyperlink{lie-tg-II-en-Kap-6-Eq-13}{(13)} satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, we must always get in this way a system of equations $\Psi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Psi_{n+1} = 0$ in the $z', x', p'$ that satisfies the Pfaffian equation $dz' - p_1' dx_1' - \cdots - p_n' dx_n' = 0$. Thus if, using \hyperlink{lie-tg-II-en-Kap-6-Eq-15}{(15)}, we reintroduce the original variables $z, x, p$ into $dz' - p_1' dx_1' - \cdots - p_n' dx_n' = 0$, we must get a Pfaffian equation
\begin{align*}
& dz' - p_1' dx_1' - \cdots - p_n' dx_n' = \\
={} & A(z, x, p)\,dz + \sum_{i=1}^n B_i(z, x, p)dx_i + \sum_{i=1}^n C_i(z, x, p)dp_i = 0
\end{align*}
that is satisfied by \textit{all} systems of equations of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-13}{(13)}. By what we have just shown, this is the case only if $C_i \equiv 0$ and $B_i \equiv - Ap_i$. Consequently, by virtue of the transformation equations \hyperlink{lie-tg-II-en-Kap-6-Eq-15}{(15)}, a relation of the form
\[
dz' - p_1' dx_1' - \cdots - p_n' dx_n' = A(z, x, p)(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
holds; that is, \hyperlink{lie-tg-II-en-Kap-6-Eq-15}{(15)} really is a contact transformation.

Combining this result with the one derived above, we can say:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{17}\textit{Contact transformations in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ can also be defined as those transformations in the $z, x, p$ that transfer every $(n + 1)$-term system of equations satisfying the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ to a system of equations of the same kind.}\EDNote{fn49}{158}{*)}{Cf. Lie, Math. Ann. vols.~V and VIII.}

\par\Needspace{5\baselineskip}
\Folio{159}{Chapter 6}{lie-II-contents}{\PrintNumber{159}{159}}

\LiePar{lie-tg-II-en}{42}

In \hyperlink{lie-tg-II-en-Kap-4}{Chapter~4} we saw that the $(n + 1)$-term systems of equations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ fall into a finite number of distinct classes, namely $n + 1$. One of these $n + 1$ classes consists of all systems of equations of the form
\begin{equation}
\tag{13}
z - F(x_1, \dots, x_n) = 0,\ p_1 - \frac{\partial F}{\partial x_1} = 0,\ \dots, p_n - \frac{\partial F}{\partial x_n} = 0,
\end{equation}
so the totality of the systems belonging to it depends on \textit{one arbitrary function of $n$ arguments}. The totality of all the other systems of equations satisfying the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ does indeed depend on several arbitrary functions, but these functions have not $n$ arguments, but only \textit{a smaller number of arguments.}

When we execute a contact transformation
\hypertarget{lie-tg-II-en-Kap-6-Eq-16}{}
\begin{gather}
\tag{16}
z' = Z(z, x, p),\ x_i' = X_i(z, x, p),\ p_i' = P_i(z, x, p) \\
\notag
\range{i = 1 \cdots n},
\end{gather}
every $(n + 1)$-term system of equations satisfying the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ becomes a system of equations of the same kind. From what we have just said, we may expect systems of equations of the particular form \hyperlink{lie-tg-II-en-Kap-6-Eq-13}{(13)}, under the contact transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-16}{(16)}, to go over in general into systems of equations of the analogous form
\hypertarget{lie-tg-II-en-Kap-6-Eq-13p}{}
\begin{equation}
\tag{13$'$}
z' - \Phi(x_1', \dots, x_n') = 0,\ p_1' - \frac{\partial \Phi}{\partial x_1'} = 0,\ \dots, p_n' - \frac{\partial \Phi}{\partial x_n'} = 0.
\end{equation}
We will now show that this is indeed so, and that under the contact transformation a system of equations of the form \hyperlink{lie-tg-II-en-Kap-6-Eq-13}{(13)} fails to go over into a system of the analogous form \hyperlink{lie-tg-II-en-Kap-6-Eq-13p}{(13$'$)} if and only if $F(x_1, \dots, x_n)$ satisfies a certain partial differential equation, which we will write down.

To find the system of equations into which \hyperlink{lie-tg-II-en-Kap-6-Eq-13}{(13)} goes over under the contact transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-16}{(16)}, we need only make the substitution
\[
z = F(x_1, \dots, x_n),\ p_i = \frac{\partial F}{\partial x_i} \range{i = 1 \cdots n}
\]
in \hyperlink{lie-tg-II-en-Kap-6-Eq-16}{(16)} and eliminate the variables $x_1, \dots, x_n$ from the resulting equations \Folio{160}{Chapter 6}{lie-II-contents}{\PrintNumber{160}{160}}
\hypertarget{lie-tg-II-en-Kap-6-Eq-17}{}
\begin{gather}
\tag{17}
\left\{
\begin{aligned}
z' &= Z\left(F,\ x_1, \dots, x_n,\ \frac{\partial F}{\partial x_1}, \dots, \frac{\partial F}{\partial x_n}\right) \\
x_i' &= X_i\left(F,\ x_1, \dots, x_n,\ \frac{\partial F}{\partial x_1}, \dots, \frac{\partial F}{\partial x_n}\right) \\
p_i' &= P_i\left(F,\ x_1, \dots, x_n,\ \frac{\partial F}{\partial x_1}, \dots, \frac{\partial F}{\partial x_n}\right)
\end{aligned}
\right. \\
\notag
\range{i = 1 \cdots n}.
\end{gather}

Now the transformed system of equations clearly fails to be expressible in the form \hyperlink{lie-tg-II-en-Kap-6-Eq-13p}{(13$'$)} if and only if at least one relation among $x_1', \dots, x_n'$ alone follows from \hyperlink{lie-tg-II-en-Kap-6-Eq-17}{(17)}. This happens when the functional determinant of the $n$ functions
\[
X_i\left(F,\ x_1, \dots, x_n,\ \frac{\partial F}{\partial x_1}, \dots, \frac{\partial F}{\partial x_n}\right) \range{i = 1 \cdots n}
\]
with respect to $x_1, \dots, x_n$ vanishes identically, in other words, when $z = F(x_1, \dots, x_n)$ satisfies identically a certain partial differential equation, which, using the abbreviations
\begin{gather*}
\frac{dU(z, x_1, \dots, x_n, p_1, \dots, p_n)}{dx_i} = \frac{\partial U}{\partial x_i} + p_i \frac{\partial U}{\partial z} + \sum_{\nu=1}^n p_{\nu i} \frac{\partial U}{\partial p_\nu} \\
p_i = \frac{\partial z}{\partial x_i},\ p_{\nu i} = \frac{\partial^2 z}{\partial x_\nu \partial x_i},
\end{gather*}
we can write as follows:
\hypertarget{lie-tg-II-en-Kap-6-Eq-18}{}
\begin{equation}
\tag{18}
D = \sum \pm \frac{dX_1}{dx_1} \cdots \frac{dX_n}{dx_n} = 0.
\end{equation}

The determinant $D$ cannot vanish identically. For if it did, it would certainly have to be identically zero when we set all the $p_{i\kappa}\,(i \neq \kappa)$ in it equal to zero. Under this substitution, however, $D$ takes the form
\[
D^0 = \begin{vmatrix}
\frac{\partial X_1}{\partial x_1} + p_1 \frac{\partial X_1}{\partial z} + p_{11} \frac{\partial X_1}{\partial p_1} & \cdot & \frac{\partial X_1}{\partial x_n} + p_n \frac{\partial X_1}{\partial z} + p_{nn} \frac{\partial X_1}{\partial p_n} \\
\cdot & \cdot & \cdot \\
\frac{\partial X_n}{\partial x_1} + p_1 \frac{\partial X_n}{\partial z} + p_{11} \frac{\partial X_n}{\partial p_1} & \cdot & \frac{\partial X_n}{\partial x_n} + p_n \frac{\partial X_n}{\partial z} + p_{nn} \frac{\partial X_n}{\partial p_n}
\end{vmatrix},
\]
and $D^0$ can clearly vanish identically\Sic{2-K050} for all values of $p_{11}, \dots, p_{nn}$ only if all the $n \times n$ determinants of the matrix
\[
\begin{vmatrix}
\frac{\partial X_1}{\partial x_1} + p_1 \frac{\partial X_1}{\partial z} & \cdot & \frac{\partial X_1}{\partial x_n} + p_n \frac{\partial X_1}{\partial z} & \frac{\partial X_1}{\partial p_1} & \cdot & \frac{\partial X_1}{\partial p_n} \\
\cdot & \cdot & \cdot & & \cdot & \\
\frac{\partial X_n}{\partial x_1} + p_1 \frac{\partial X_n}{\partial z} & \cdot & \frac{\partial X_n}{\partial x_n} + p_n \frac{\partial X_n}{\partial z} & \frac{\partial X_n}{\partial p_1} & \cdot & \frac{\partial X_n}{\partial p_n}
\end{vmatrix}
\]
\Folio{161}{Chapter 6}{lie-II-contents}{\PrintNumber{161}{161}} are identically zero. But that is impossible, for then all the $n \times n$ determinants of the enlarged matrix
\[
\begin{vmatrix}
\dfrac{\partial X_1}{\partial x_1} + p_1 \dfrac{\partial X_1}{\partial z} & \cdots & \dfrac{\partial X_1}{\partial p_n} & \sum\limits_{i=1}^n p_i \dfrac{\partial X_1}{\partial p_i} \\[1.2ex]
\cdot & \cdots & \cdot & \cdot \\[0.8ex]
\dfrac{\partial X_n}{\partial x_1} + p_1 \dfrac{\partial X_n}{\partial z} & \cdots & \dfrac{\partial X_n}{\partial p_n} & \sum\limits_{i=1}^n p_i \dfrac{\partial X_n}{\partial p_i}
\end{vmatrix}
\]
would also vanish identically, and consequently the $n$ equations
\[
[X_1 f] = 0,\; \dots, [X_n f] = 0
\]
would not be independent of one another, although (cf. \hyperlink{lie-tg-II-en-Kap-5-Satz-6}{Proposition~6}, \hyperlink{lie-tg-II-en-S-124}{p.~124}) they certainly are.

This gives us the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{18}\textit{Under a contact transformation}
\begin{equation}
z' = Z(z, x, p),\quad x_i' = X_i(z, x, p),\quad p_i' = P_i(z, x, p)
\range{i = 1 \cdots n}
\tag{16}
\end{equation}
\textit{a system of equations of the particular form}
\begin{equation}
z - F(x_1, \dots, x_n) = 0,\quad p_1 - \frac{\partial F}{\partial x_1} = 0,\; \dots, p_n - \frac{\partial F}{\partial x_n} = 0
\tag{13}
\end{equation}
\textit{in general goes over into a system of equations of the analogous form}
\begin{equation}
z' - \Phi(x_1', \dots, x_n') = 0,\quad p_1' - \frac{\partial \Phi}{\partial x_1'} = 0,\; \dots, p_n' - \frac{\partial \Phi}{\partial x_n'} = 0;
\tag{13$'$}
\end{equation}
\textit{the only exception is when the function $F(x_1, \dots, x_n)$ satisfies a certain partial differential equation} \hyperlink{lie-tg-II-en-Kap-6-Eq-18}{(18)}\textit{, for then the transformed system of equations that comes from} \hyperlink{lie-tg-II-en-Kap-6-Eq-13}{(13)} \textit{gives at least one relation among $x_1', \dots, x_n'$ alone.}\EDNote{fn50}{161}{*)}{Lie, Zur Theorie der Berührungstransformationen, Abhandlungen der Kgl. Sächsischen Ges. d. W., vol.~XIV, no.~XII; cf. also the Verhandlungen der Ges. d. Wissenschaften zu Christiania 1872 and 1873, and Archiv for Math., vol.~2, Christiania 1877.}

We want to carry the preceding argument a little further, and we first assume that the contact transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-16}{(16)} \textit{arises by prolonging a point transformation of the space $z, x_1, \dots, x_n$}, so that it has the form
\hypertarget{lie-tg-II-en-Kap-6-Eq-19}{}
\begin{equation}
z' = Z(z, x),\quad x_i' = X_i(z, x),\quad p_i' = P_i(z, x, p)
\range{i = 1 \cdots n}.
\tag{19}
\end{equation}
Here $Z, X_1, \dots, X_n$ are arbitrary independent functions of $z, x_1, \dots, x_n$; \Folio{162}{Chapter 6}{lie-II-contents}{\PrintNumber{162}{162}} in that case, as we know, there are always $n$ uniquely determined functions $P_1, \dots, P_n$ of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy identically an equation of the form
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = \rho(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
(cf. \hyperlink{lie-tg-II-en-Thm-12}{Theorem~12}, \hyperlink{lie-tg-II-en-S-124}{p.~124}).

The point transformation whose prolongation gives \hyperlink{lie-tg-II-en-Kap-6-Eq-19}{(19)} is
\hypertarget{lie-tg-II-en-Kap-6-Eq-20}{}
\begin{equation}
z' = Z(z, x),\quad x_1' = X_1(z, x),\; \dots, x_n' = X_n(z, x).
\tag{20}
\end{equation}
Under this point transformation the equation $z - F(x_1, \dots, x_n) = 0$ goes over into an equation $\Psi(z',\allowbreak{} x_1', \dots, x_n') = 0$, which is clearly free of $z'$ only if the equation $z - F = 0$ can be put in the form $\Omega(X_1, \dots, X_n) = 0$. Thus we see that a contact transformation of the particular form \hyperlink{lie-tg-II-en-Kap-6-Eq-19}{(19)} fails to put the system of equations \hyperlink{lie-tg-II-en-Kap-6-Eq-13}{(13)} in the analogous form \hyperlink{lie-tg-II-en-Kap-6-Eq-13p}{(13')} if and only if the equation $z - F = 0$ can be written in the form $\Omega(X_1, \dots, X_n) = 0$; this can of course happen only if $X_1, \dots, X_n$ are not all free of $z$.

We could also derive this result by considering the equation $D = 0$. For if in the contact transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-19}{(19)} the functions $X_1, \dots, X_n$ of $z, x_1, \dots, x_n$ are not all free of $z$, then $D = 0$ becomes a linear partial differential equation of the \textit{first} order for $z$, whose most general solution is given by an arbitrary relation $\Omega(X_1, \dots, X_n) = 0$ between $X_1, \dots, X_n$. If, on the other hand, $X_1, \dots, X_n$ are all free of $z$, then $D$ is a function of $x_1, \dots, x_n$ alone that does not vanish identically, and so it is impossible to choose $F(x_1, \dots, x_n)$ so that $D$ vanishes identically under the substitution $z = F$.

Let us now consider a \textit{proper} contact transformation
\begin{equation}
z' = Z(z, x, p),\quad x_i' = X_i(z, x, p),\quad p_i' = P_i(z, x, p)
\range{i = 1 \cdots n},
\tag{16}
\end{equation}
that is, one that does not arise by prolonging a point transformation, so that $X_1, \dots, X_n, Z$ are not all free of $p_1, \dots, p_n$.

It is easy to show that in this case even $X_1, \dots, X_n$ alone are not all free of $p_1, \dots, p_n$. Indeed, if $X_1, \dots, X_n$ are free of $p_1, \dots, p_n$, then
\hypertarget{lie-tg-II-en-Kap-6-Eq-21}{}
\begin{equation}
[Z X_i] \equiv 0 = \frac{\partial Z}{\partial p_1}\left(\frac{\partial X_i}{\partial x_1} + p_1 \frac{\partial X_i}{\partial z}\right) + \cdots + \frac{\partial Z}{\partial p_n}\left(\frac{\partial X_i}{\partial x_n} + p_n \frac{\partial X_i}{\partial z}\right)
\range{i = 1 \cdots n}
\tag{21}
\end{equation}
holds. Now if the determinant
\hypertarget{lie-tg-II-en-Kap-6-Eq-22}{}
\begin{equation}
\sum \pm \left(\frac{\partial X_1}{\partial x_1} + p_1 \frac{\partial X_1}{\partial z}\right) \cdots \left(\frac{\partial X_n}{\partial x_n} + p_n \frac{\partial X_n}{\partial z}\right)
\tag{22}
\end{equation}
\Folio{163}{Chapter 6}{lie-II-contents}{\PrintNumber{163}{163}} vanished identically, then because of the nature of the $X$ all the $n \times n$ determinants of the matrix
\[
\begin{vmatrix}
\dfrac{\partial X_1}{\partial x_1} & \cdot & \dfrac{\partial X_1}{\partial x_n} & \dfrac{\partial X_1}{\partial z} \\[1.2ex]
\cdot & \cdot & \cdot & \cdot \\[0.8ex]
\dfrac{\partial X_n}{\partial x_1} & \cdot & \dfrac{\partial X_n}{\partial x_n} & \dfrac{\partial X_n}{\partial z}
\end{vmatrix}
\]
would also be identically zero, and $X_1, \dots, X_n$ would not be independent of one another. So the determinant \hyperlink{lie-tg-II-en-Kap-6-Eq-22}{(22)} is nonzero, and from \hyperlink{lie-tg-II-en-Kap-6-Eq-21}{(21)} it follows that $\frac{\partial Z}{\partial p_1}, \dots, \frac{\partial Z}{\partial p_n}$ vanish identically: as soon as $X_1, \dots, X_n$ are free of the $p$, the same is true of $Z$. Thus:

\textit{In a proper contact transformation} \hyperlink{lie-tg-II-en-Kap-6-Eq-16}{(16)}\textit{, that is, one that does not arise by prolonging a point transformation of the space $z, x_1, \dots, x_n$, the functions $X_1, \dots, X_n$ are never all free of $p_1, \dots, p_n$.}

Since the quantities $Z, X_1, \dots, X_n$ can be treated on an equal footing, it follows at once that \textit{in a proper contact transformation at most $n - 1$ of the quantities $Z, X_1, \dots, X_n$ can be free of $p_1, \dots, p_n$.}

If we apply such a proper contact transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-16}{(16)} to the system of equations
\begin{equation}
z - F(x_1, \dots, x_n) = 0,\quad p_1 - \frac{\partial F}{\partial x_1} = 0,\; \dots, p_n - \frac{\partial F}{\partial x_n} = 0,
\tag{13} \Sic{2-K051} \end{equation}
we know from what precedes that we fail to get a system of the analogous form
\begin{equation}
z' - \Phi(x_1', \dots, x_n') = 0,\quad p_1' - \frac{\partial \Phi}{\partial x_1'} = 0,\; \dots, p_n' - \frac{\partial \Phi}{\partial x_n'} = 0
\tag{13$'$} \Sic{2-K052} \end{equation}
if and only if $z = F(x_1, \dots, x_n)$ satisfies the partial differential equation
\begin{equation}
D = \sum \pm \frac{dX_1}{dx_1} \cdots \frac{dX_n}{dx_n} = 0.
\tag{18}
\end{equation}

We will show that the equation $D = 0$ is now a differential equation of the \textit{second} order.

To this end, we consider the linear partial differential equations $[X_1 f] = 0,\; \dots, [X_n f] = 0$, or, written out in full,
\[
\sum_{i=1}^n \frac{\partial X_\kappa}{\partial p_i} \frac{\partial f}{\partial x_i}
+ \left( \sum_{i=1}^n p_i \frac{\partial X_\kappa}{\partial p_i} \right) \frac{\partial f}{\partial z}
- \sum_{i=1}^n \left( \frac{\partial X_\kappa}{\partial x_i} + p_i \frac{\partial X_\kappa}{\partial z} \right) \frac{\partial f}{\partial p_i} = 0
\range{\kappa = 1, 2 \cdots n},
\]
\Folio{164}{Chapter 6}{lie-II-contents}{\PrintNumber{164}{164}} which (\hyperlink{lie-tg-II-en-Kap-5-Satz-6}{Proposition~6}, \hyperlink{lie-tg-II-en-S-124}{p.~124}) form an $n$-term complete system with $n + 1$ independent solutions $Z, X_1, \dots, X_n$. If we set these solutions equal to arbitrary constants $a, a_1, \dots, a_n$, the resulting system of equations
\[
Z = a,\quad X_1 = a_1,\; \dots, X_n = a_n
\]
always satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$. It is therefore possible (\hyperlink{lie-tg-II-en-S-94}{p.~94} f.) to choose an ordering $\alpha_1, \dots, \alpha_n$ of the numbers $1, \dots, n$ such that the equations $Z = a,\; X_1 = a_1,\; \allowbreak{}\dots, X_n = a_n$ can be solved with respect to
\[
z,\; p_{\alpha_1}, \dots, p_{\alpha_q},\quad x_{\alpha_{q+1}}, \dots, x_{\alpha_n};
\]
and since the quantities $Z, X_1, \dots, X_n$ are not all free of the $p$, we can always (\hyperlink{lie-tg-II-en-Kap-4-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-81}{p.~81}) make the number $q$ greater than zero. Without loss of generality, we can assume that our equations can be solved with respect to
\[
z,\; p_1, \dots, p_q,\quad x_{q+1}, \dots, x_n
\range{q > 0},
\]
so that the $2n + 1$ quantities
\[
Z,\quad X_1, \dots, X_n,\quad p_{q+1}, \dots, p_n,\quad x_1, \dots, x_q
\]
are independent of one another. Then the linear partial differential equations $[X_1 f] = 0,\; \dots, [X_n f] = 0$ can be solved with respect to the differential quotients
\[
\frac{\partial f}{\partial x_1}, \dots, \frac{\partial f}{\partial x_q},\quad \frac{\partial f}{\partial p_{q+1}}, \dots, \frac{\partial f}{\partial p_n},
\]
and accordingly the determinant
\[
E_{1 \cdots q} = \sum \pm \frac{\partial X_1}{\partial p_1} \cdots \frac{\partial X_q}{\partial p_q} \left(\frac{\partial X_{q+1}}{\partial x_{q+1}} + p_{q+1} \frac{\partial X_{q+1}}{\partial z}\right) \cdots \left(\frac{\partial X_n}{\partial x_n} + p_n \frac{\partial X_n}{\partial z}\right) \Sic{2-K053} \]
is nonzero.

Thus the partial differential equation $D = 0$, when arranged in powers of the differential quotients of second order $p_{i\kappa}$, contains at least one term of second order, namely
\[
E_{1 \cdots q} p_{11} \cdots p_{qq},
\]
which does not vanish identically.

\textit{We have now proved that the partial differential equation $D = 0$ belonging to a proper contact transformation is always of second order.}

Now let $z = \overline{F}(x_1, \dots, x_n)$ be any solution of the partial differential equation of second order $D = 0$.

Since \hyperlink{lie-tg-II-en-Kap-6-Eq-16}{(16)} is a contact transformation, we have identically \Folio{165}{Chapter 6}{lie-II-contents}{\PrintNumber{165}{165}}
\[
\begin{aligned}
\frac{\partial Z}{\partial z} - P_1 \frac{\partial X_1}{\partial z} - \cdots - P_n \frac{\partial X_n}{\partial z} &= \rho \\
\frac{\partial Z}{\partial x_i} - P_1 \frac{\partial X_1}{\partial x_i} - \cdots - P_n \frac{\partial X_n}{\partial x_i} &= -\rho p_i \\
\frac{\partial Z}{\partial p_i} - P_1 \frac{\partial X_1}{\partial p_i} - \cdots - P_n \frac{\partial X_n}{\partial p_i} &= 0
\end{aligned}
\range{i = 1 \cdots n},
\]
and so to determine $P_1, \dots, P_n$ we get the equations
\hypertarget{lie-tg-II-en-Kap-6-Eq-23}{}
\begin{equation}
\left\{
\begin{gathered}
\frac{\partial Z}{\partial x_i} + p_i \frac{\partial Z}{\partial z} = P_1\left(\frac{\partial X_1}{\partial x_i} + p_i \frac{\partial X_1}{\partial z}\right) + \cdots + P_n\left(\frac{\partial X_n}{\partial x_i} + p_i \frac{\partial X_n}{\partial z}\right) \\
\frac{\partial Z}{\partial p_i} = P_1 \frac{\partial X_1}{\partial p_i} + \cdots + P_n \frac{\partial X_n}{\partial p_i}
\end{gathered}
\right.
\range{i = 1 \cdots n}.
\tag{23}
\end{equation}
As we know, these equations are compatible with one another and can be solved with respect to $P_1, \dots, P_n$. In general they remain so when we make the substitution
\hypertarget{lie-tg-II-en-Kap-6-Eq-24}{}
\begin{equation}
z = \overline{F}(x_1, \dots, x_n),\quad p_1 = \frac{\partial \overline{F}}{\partial x_1},\; \dots, p_n = \frac{\partial \overline{F}}{\partial x_n}
\tag{24}
\end{equation}
in them, for $z = \overline{F}$ is an arbitrary solution of the partial differential equation $D = 0$ of the \textit{second} order. In general, then, it is not a solution of the partial differential equations of first order that express the failure of equations \hyperlink{lie-tg-II-en-Kap-6-Eq-23}{(23)} to be solvable with respect to $P_1, \dots, P_n$. This proves that in general $P_1, \dots, P_n$ neither become indeterminate nor become infinite under the substitution \hyperlink{lie-tg-II-en-Kap-6-Eq-24}{(24)}.

From equations \hyperlink{lie-tg-II-en-Kap-6-Eq-23}{(23)} we derive the following:
\[
\frac{\partial Z}{\partial x_i} + p_i \frac{\partial Z}{\partial z} + \sum_{\nu=1}^n p_{\nu i} \frac{\partial Z}{\partial p_\nu} = \frac{dZ}{dx_i} = P_1 \frac{dX_1}{dx_i} + \cdots + P_n \frac{dX_n}{dx_i}
\range{i = 1 \cdots n}.
\]
These equations show that, besides the equation $D = 0$, $z = \overline{F}(x_1, \dots, x_n)$ also satisfies all the other partial differential equations we get by setting the $n \times n$ determinants of the matrix
\[
\begin{vmatrix}
\dfrac{dZ}{dx_1} & \dfrac{dX_1}{dx_1} & \cdot & \dfrac{dX_n}{dx_1} \\[1.2ex]
\cdot & \cdot & \cdot & \cdot \\[0.8ex]
\dfrac{dZ}{dx_n} & \dfrac{dX_1}{dx_n} & \cdot & \dfrac{dX_n}{dx_n}
\end{vmatrix}
\]
\Folio{166}{Chapter 6}{lie-II-contents}{\PrintNumber{166}{166}} equal to zero. This means that we can eliminate $x_1, \dots, x_n$ from any $n$ of the $n + 1$ equations
\begin{gather*}
z' = Z\!\left(\overline{F},\, x_1, \dots, x_n,\, \frac{\partial \overline{F}}{\partial x_1}, \dots, \frac{\partial \overline{F}}{\partial x_n}\right) \\
x_i' = X_i\!\left(\overline{F},\, x_1, \dots, x_n,\, \frac{\partial \overline{F}}{\partial x_1}, \dots, \frac{\partial \overline{F}}{\partial x_n}\right) \\
\range{i = 1 \cdots n}.
\end{gather*}
We can therefore say:

\textit{If the contact transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-16}{(16)} does not arise by prolonging a point transformation, and if $z = \overline{F}(x_1, \dots, x_n)$ is a solution of the partial differential equation of second order $D = 0$, then under the contact transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-16}{(16)} the system of equations}
\[
z - \overline{F}(x_1, \dots, x_n) = 0, \quad p_1 - \frac{\partial \overline{F}}{\partial x_1} = 0,\; \dots, \; p_n - \frac{\partial \overline{F}}{\partial x_n} = 0
\]
\textit{in general goes over into a system of equations that gives a relation of the form $z' - \Phi(x_1', \dots, x_n') = 0$ and, in addition, at least one relation among $x_1', \dots, x_n'$ alone.}

We can now ask: What must the system of equations
\begin{equation}\tag{13}
z - F(x_1, \dots, x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0,\; \dots, \; p_n - \frac{\partial F}{\partial x_n} = 0
\end{equation}
be like if it is to go over, under a given contact transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-16}{(16)}, into a system of equations that gives exactly $m > 0$ independent relations among $x_1', \dots, x_n'$ alone?

The question is easy to answer. For $z = F(x_1, \dots, x_n)$, not only the determinant $D$ but also all its minors of orders $(n - 1)$, $\cdots$, $(n - m + 1)$ must vanish identically, without all the minors of order $(n - m)$ being identically zero. Thus all systems of equations \hyperlink{lie-tg-II-en-Kap-6-Eq-13}{(13)} with the required property are defined by requiring $F$ to be a joint solution of a number of partial differential equations; we get these differential equations by setting all the $(n - m + 1) \times (n - m + 1)$ minors of $D$ equal to zero.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{43}

We know that the $q$ equations
\hypertarget{lie-tg-II-en-Kap-6-Eq-25}{}
\begin{equation}\tag{25}
\Omega_1(z,\, x_1, \dots, x_n,\, z',\, x_1', \dots, x_n') = 0,\; \dots, \; \Omega_q(z,\, x_1, \dots, x_n,\, z',\, x_1', \dots, x_n') = 0
\end{equation}
determine a contact transformation if and only if they satisfy \Folio{167}{Chapter 6}{lie-II-contents}{\PrintNumber{167}{167}} a certain condition stated on \hyperlink{lie-tg-II-en-S-155}{p.~155} in \hyperlink{lie-tg-II-en-Kap-6-Satz-2}{Proposition~2}. We will now show that this condition has a very simple meaning.

The condition in question comes down to this: equations
\hypertarget{lie-tg-II-en-Kap-6-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
\Omega_1(z,\, x,\, z',\, x') = 0,\; \dots, \; \Omega_q(z,\, x,\, z',\, x') = 0 \\[4pt]
p_{\kappa} = - \frac{\lambda_1 \frac{\partial \Omega_1}{\partial x_{\kappa}} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial x_{\kappa}}}{\lambda_1 \frac{\partial \Omega_1}{\partial z} + \cdots + \lambda_q \frac{\partial \Omega_q}{\partial z}} \\
\range{\kappa = 1 \cdots n}
\end{gathered}\right. \Sic{2-K054} \end{equation}
must give no relation among $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ alone that is free of $z', x_1', \dots, x_n'$ and $\lambda_1, \dots, \lambda_q$. But if we give $z', x_1', \dots, x_n'$ arbitrary fixed values $c, a_1, \dots, a_n$ in \hyperlink{lie-tg-II-en-Kap-6-Eq-26}{(26)} and imagine eliminating $\lambda_1, \dots, \lambda_q$ from \hyperlink{lie-tg-II-en-Kap-6-Eq-26}{(26)}, the equations we get represent an element-$M_n$ of the space $z, x_1, \dots, x_n$, namely the element-$M_n$ consisting of all the $\infty^n$ elements of the $(n + 1 - q)$-times extended\Sic{2-K055} point manifold
\hypertarget{lie-tg-II-en-Kap-6-Eq-25p}{}
\begin{equation}\tag{25$'$}
\Omega_1(z,\, x_1, \dots, x_n,\, c,\, a_1, \dots, a_n) = 0,\; \dots, \; \Omega_q(z,\, x_1, \dots, x_n,\, c,\, a_1, \dots, a_n) = 0.
\end{equation}
Thus, for equations \hyperlink{lie-tg-II-en-Kap-6-Eq-26}{(26)} to give no relation among the $z, x, p$ alone that is free of the $z', x', p'$ and the $\lambda$, it is necessary and sufficient that the totality of all elements $z, x, p$ of the manifolds represented by equations \hyperlink{lie-tg-II-en-Kap-6-Eq-25p}{(25$'$)} with the parameters $c, a_1, \dots, a_n$ satisfy no relation of the form
\[
\Phi(z,\, x_1, \dots, x_n,\, p_1, \dots, p_n) = 0.
\]
Since there are $\infty^{2n+1}$ distinct elements in the space $z, x_1, \dots, x_n$, and each manifold of the family \hyperlink{lie-tg-II-en-Kap-6-Eq-25p}{(25$'$)} contains exactly $\infty^n$ elements, it follows in particular that the family \hyperlink{lie-tg-II-en-Kap-6-Eq-25p}{(25$'$)} must consist of exactly $\infty^{n+1}$ distinct manifolds.

We therefore have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{6}{5}\textit{The $q$ equations}
\begin{equation}\tag{25}
\Omega_1(z,\, x_1, \dots, x_n,\, z',\, x_1', \dots, x_n') = 0,\; \dots, \; \Omega_q(z,\, x_1, \dots, x_n,\, z',\, x_1', \dots, x_n') = 0
\end{equation}
\textit{determine a contact transformation if and only if, when $z', x_1', \dots, x_n'$ are treated as arbitrary parameters, they represent $\infty^{n+1}$ distinct manifolds of the space $z, x_1, \dots, x_n$ whose elements $z, x, p$ satisfy no equation of the form $\Phi(z,\,\allowbreak{} x_1, \dots, x_n,\,\allowbreak{} p_1, \dots, p_n) = 0$.}

If equations \hyperlink{lie-tg-II-en-Kap-6-Eq-25}{(25)} determine a contact transformation and we treat $z, x_1, \dots, x_n$ in them as parameters, then of course they represent $\infty^{n+1}$ manifolds of the space $z', x_1', \dots, x_n'$ whose elements $z', x', p'$ satisfy no relation of the form $\Psi(z',\, x',\, p') = 0$\Sic{2-K056}. So we can state the proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{6}{6}\textit{If the $q$ equations}
\[
\Omega_1(z,\, x_1, \dots, x_n,\, c',\, a_1', \dots, a_n') = 0,\; \dots, \; \Omega_q(z,\, x_1, \dots, x_n,\, c',\, a_1', \dots, a_n') = 0
\]
\textit{with the parameters $c', a_1', \dots, a_n'$ represent $\infty^{n+1}$ distinct manifolds of the} \Folio{168}{Chapter 6}{lie-II-contents}{\PrintNumber{168}{168}} \textit{space $z, x_1, \dots, x_n$ whose elements $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfy no relation of the form $\Phi(z,\,\allowbreak{} x,\,\allowbreak{} p) = 0$, then the $q$ equations}
\[
\Omega_1(c,\, a_1, \dots, a_n,\, z',\, x_1', \dots, x_n') = 0,\; \dots, \; \Omega_q(c,\, a_1, \dots, a_n,\, z',\, x_1', \dots, x_n') = 0
\]
\textit{in turn represent $\infty^{n+1}$ manifolds of the space $z', x_1', \dots, x_n'$ whose elements $z',\allowbreak{} x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n'$ satisfy no relation of the form $\Psi(z',\,\allowbreak{} x',\,\allowbreak{} p') = 0$.}

Let us now look a little more closely at the contact transformation determined by $q$ given equations
\begin{equation}\tag{25}
\Omega_1(z,\, x_1, \dots, x_n,\, z',\, x_1', \dots, x_n') = 0,\; \dots, \; \Omega_q(z,\, x_1, \dots, x_n,\, z',\, x_1', \dots, x_n') = 0.
\end{equation}

Under our contact transformation every element-$M_n$ goes over into an element-$M_n$, and in particular so does the element-$M_n$ consisting of the $\infty^n$ elements of the point
\[
z = c, \quad x_1 = a_1,\; \dots, \; x_n = a_n.
\]
If we imagine applying our contact transformation to these $\infty^n$ elements, we get $\infty^n$ elements $z',\allowbreak{} x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n'$ that satisfy the $q$ equations
\[
\Omega_{\kappa}(c,\, a_1, \dots, a_n,\, z',\, x_1', \dots, x_n') = 0 \range{\kappa = 1 \cdots q},
\]
but otherwise satisfy no equation free of $p_1', \dots, p_n'$. The equations just written therefore determine the point manifold whose elements are the $\infty^n$ transformed elements $z', x', p'$.

A very similar argument shows that under our contact transformation the element-$M_n$ consisting of the elements of the point manifold
\[
\Omega_{\kappa}(z,\, x_1, \dots, x_n,\, c',\, a_1', \dots, a_n') = 0 \range{\kappa = 1 \cdots q}
\]
goes over into the element-$M_n$ formed by all the elements of the point
\[
z' = c', \quad x_1' = a_1',\; \dots, \; x_n' = a_n'.
\]

We can state these results briefly as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{6}{7}\textit{If a contact transformation of the space $z, x_1, \dots, x_n$ is defined by the $q$ independent equations}
\[
\Omega_{\kappa}(z,\, x_1, \dots, x_n,\, z',\, x_1', \dots, x_n') = 0 \range{\kappa = 1 \cdots q},
\]
\textit{then it transfers the point $z = c$, $x_1 = a_1$, $\cdots$ $x_n = a_n$ to the $(n + 1 - q)$-times extended\Sic{2-K057} point manifold}
\[
\Omega_{\kappa}(c,\, a_1, \dots, a_n,\, z',\, x_1', \dots, x_n') = 0 \range{\kappa = 1 \cdots q}
\]
\textit{and the $(n + 1 - q)$-times extended point manifold}
\[
\Omega_{\kappa}(z,\, x_1, \dots, x_n,\, c',\, a_1', \dots, a_n') = 0 \range{\kappa = 1 \cdots q}
\]
\textit{to the point $z' = c'$, $x_1' = a_1'$, $\cdots$ $x_n' = a_n'$.}

Suppose that in the space $z, x_1, \dots, x_n$ we are given $\infty^{n+1}$ element-$M_n$'s whose \Folio{169}{Chapter 6}{lie-II-contents}{\PrintNumber{169}{169}} elements satisfy no relation of the form $\Phi(z,\,\allowbreak{} x,\,\allowbreak{} p) = 0$; let the corresponding $\infty^{n+1}$ point manifolds be represented by the equations
\hypertarget{lie-tg-II-en-Kap-6-Eq-27}{}
\begin{equation}\tag{27}
W_1(z,\, x_1, \dots, x_n,\, c',\, a_1', \dots, a_n') = 0,\; \dots, \; W_q(z,\, x_1, \dots, x_n,\, c',\, a_1', \dots, a_n') = 0.
\end{equation}

We now want to associate to each of these $\infty^{n+1}$ manifolds a point $z', x_1', \dots, x_n'$ in any way we please, so long as any two distinct ones of our $\infty^{n+1}$ manifolds are always associated distinct points. That is, we set
\hypertarget{lie-tg-II-en-Kap-6-Eq-28}{}
\begin{gather}
z' = \gamma(c',\, a_1', \dots, a_n'), \quad x_i' = \alpha_i(c',\, a_1', \dots, a_n') \tag{28}\\
\range{i = 1 \cdots n},\notag
\end{gather}
where the functions $\gamma,\allowbreak{} \alpha_1, \dots, \alpha_n$ are entirely arbitrary, subject only to the restriction that equations \hyperlink{lie-tg-II-en-Kap-6-Eq-28}{(28)} must be solvable with respect to $c', a_1', \dots, a_n'$:
\hypertarget{lie-tg-II-en-Kap-6-Eq-29}{}
\begin{gather}
c' = C(z',\, x_1', \dots, x_n'), \quad a_i' = A_i(z',\, x_1', \dots, x_n') \tag{29}\\
\range{i = 1 \cdots n}.\notag
\end{gather}
Under these assumptions let
\[
W_{\kappa}(z,\, x_1, \dots, x_n,\, C,\, A_1, \dots, A_n) \equiv \Omega_{\kappa}(z,\, x_1, \dots, x_n,\, z',\, x_1', \dots, x_n') \range{\kappa = 1 \cdots q}.
\]
Then the equations
\hypertarget{lie-tg-II-en-Kap-6-Eq-30}{}
\begin{equation}\tag{30}
\Omega_{\kappa}(z,\, x_1, \dots, x_n,\, z',\, x_1', \dots, x_n') = 0 \range{\kappa = 1 \cdots q},
\end{equation}
when we treat $z', x_1', \dots, x_n'$ in them as parameters, represent exactly the same family of manifolds of the space $z, x_1, \dots, x_n$ as equations \hyperlink{lie-tg-II-en-Kap-6-Eq-27}{(27)}, hence also $\infty^{n+1}$ manifolds whose elements satisfy no relation of the form $\Phi(z,\,\allowbreak{} x,\,\allowbreak{} p) = 0$. Consequently, by \hyperlink{lie-tg-II-en-Kap-6-Satz-5}{Proposition~5}, \hyperlink{lie-tg-II-en-S-167}{p.~167}, equations \hyperlink{lie-tg-II-en-Kap-6-Eq-30}{(30)} define a contact transformation of the space $z, x_1, \dots, x_n$, and by \hyperlink{lie-tg-II-en-Kap-6-Satz-7}{Proposition~7}, \hyperlink{lie-tg-II-en-S-168}{p.~168}, this contact transformation transfers the manifold
\[
\Omega_{\kappa}(z,\, x_1, \dots, x_n,\, \gamma,\, \alpha_1, \dots, \alpha_n) = 0 \range{\kappa = 1 \cdots q}
\]
to the point $z' = \gamma$, $x_1' = \alpha_1$, $\cdots$ $x_n' = \alpha_n$, or, what amounts to the same thing, it transforms each manifold
\begin{equation}\tag{27}
W_{\kappa}(z,\, x_1, \dots, x_n,\, c',\, a_1', \dots, a_n') = 0 \range{\kappa = 1 \cdots q}
\end{equation}
into its associated point
\begin{gather}
z' = \gamma(c',\, a_1', \dots, a_n'), \quad x_i' = \alpha_i(c',\, a_1', \dots, a_n') \tag{28}\\
\range{i = 1 \cdots n}.\notag
\end{gather}

It can be shown that the contact transformation we have just found is the only one that transfers each manifold \hyperlink{lie-tg-II-en-Kap-6-Eq-27}{(27)} to its associated point \hyperlink{lie-tg-II-en-Kap-6-Eq-28}{(28)}. Indeed, every contact transformation that does this also transfers the manifold
\[
\Omega_{\kappa}(z,\, x_1, \dots, x_n,\, \gamma,\, \alpha_1, \dots, \alpha_n) = 0 \range{\kappa = 1 \cdots q}
\]
to the point $z' = \gamma$, $x_1' = \alpha_1$, $\cdots$ $x_n' = \alpha_n$. It follows \Folio{170}{Chapter 6}{lie-II-contents}{\PrintNumber{170}{170}} that among $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} z',\allowbreak{} x_1', \dots, x_n'$ alone the equations of the contact transformation in question give only the relations
\begin{equation}\tag{30}
\Omega_{\kappa}(z,\, x_1, \dots, x_n,\, z',\, x_1', \dots, x_n') = 0 \range{\kappa = 1 \cdots q}
\end{equation}
and no others. But we know that there is only \textit{one} contact transformation in which $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} z',\allowbreak{} x_1', \dots, x_n'$ are linked solely by relations \hyperlink{lie-tg-II-en-Kap-6-Eq-30}{(30)}, namely the contact transformation defined by equations \hyperlink{lie-tg-II-en-Kap-6-Eq-30}{(30)}.

This gives us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{6}{8}\textit{If we choose any $\infty^{n+1}$ point manifolds of the space $z, x_1, \dots, x_n$ whose elements $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfy no relation of the form $\Phi(z,\,\allowbreak{} x,\,\allowbreak{} p) = 0$, and associate to these $\infty^{n+1}$ manifolds, by any rule, the $\infty^{n+1}$ points of the space $z, x_1, \dots, x_n$ so that each manifold corresponds to \emph{one} point and distinct manifolds correspond to distinct points, then there is always \emph{one}, and only \emph{one}, contact transformation that transfers those $\infty^{n+1}$ manifolds to the points of the space so that each manifold goes over into the point associated to it.}

If we apply a contact transformation of the space $z, x_1, \dots, x_n$ to two of its element-$M_n$'s that have, say, $\infty^m$ elements in common, we always get two element-$M_n$'s that again have $\infty^m$ elements in common. We will make a simple but important use of this observation.

Let us consider any $(n - m)$-times extended point manifold $\mathsf{M}_{n-m}$ and a point $P$ on it. Taken as element-$M_n$'s, $\mathsf{M}_{n-m}$ and the point $P$ have exactly $\infty^m$ distinct elements in common, as one easily sees. So if we apply a contact transformation to $\mathsf{M}_{n-m}$ and the point $P$, we get two element-$M_n$'s that also have $\infty^m$ elements in common. This holds for every point of $\mathsf{M}_{n-m}$. Thus:

\textit{If we apply a contact transformation of the space $z, x_1, \dots, x_n$ to the $\infty^{n-m}$ points of an $(n - m)$-times extended point manifold $\mathsf{M}_{n-m}$ of this space, we get $\infty^{n-m}$ element-$M_n$'s that envelop the element-$M_n$ into which $\mathsf{M}_{n-m}$ goes over.}

Conversely, we can find all element-$M_n$'s that under a given contact transformation go over into element-$M_n$'s that are exactly $(n - m)$-times extended as point figures. For, as we know, under the contact transformation in question $\infty^{n+1}$ distinct element-$M_n$'s go over into the points of the space. If by any rule we select from these $\infty^{n+1}$ element-$M_n$'s a set of $\infty^{n-m}$ distinct ones, then they must envelop an element-$M_n$ that goes over under the contact transformation into an element-$M_n$ that is $(n - m)$-times extended as a point figure. In this way we find all such element-$M_n$'s.

The preceding considerations correspond exactly to the analytic developments of \hyperlink{lie-tg-II-en-Par-42}{\S~42}. They show, moreover, that we can find all solutions of the partial differential equations that arose there without integration. For given any contact transformation \Folio{171}{Chapter 7}{lie-II-contents}{\PrintNumber{171}{171}}
\hypertarget{lie-tg-II-en-Kap-6-Eq-31}{}
\begin{equation}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \range{i = 1 \cdots n}, \tag{31}
\end{equation}
we can always find from it, by elimination alone, the equations
\[
\Omega_{\kappa}(z, x_1, \dots, x_n, z', x_1', \dots, x_n') = 0 \range{\kappa = 1 \cdots q}
\]
that it gives between $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} z',\allowbreak{} x_1', \dots, x_n'$ alone. Once we have found the equations $\Omega_1 = 0,\allowbreak{} \allowbreak{}\dots, \Omega_q = 0$, \hyperlink{lie-tg-II-en-Kap-6-Satz-7}{Proposition~7}, \hyperlink{lie-tg-II-en-S-168}{p.~168} at once tells us which manifolds go over into the points of the space under the contact transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-31}{(31)}. But as we have just seen, we need only know these manifolds to be able to give all manifolds that go over under the contact transformation \hyperlink{lie-tg-II-en-Kap-6-Eq-31}{(31)} into point manifolds of a given dimension.

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{7}{Poisson's Theorem, the Jacobi Identity and Jacobi's Method of Integration.}{Chapter 7. Poisson's Theorem, the Jacobi Identity and Jacobi's Method of Integration.}

In this chapter we bring together some important theories due to Poisson and Jacobi that we will often use in what follows.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{44}

For the bracket symbol
\[
(\varphi, \psi) = \sum_{\nu=1}^n\left(\frac{\partial \varphi}{\partial p_{\nu}} \frac{\partial \psi}{\partial x_{\nu}} - \frac{\partial \varphi}{\partial x_{\nu}} \frac{\partial \psi}{\partial p_{\nu}}\right)
\]
we have the following important result:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{7}{1}\textit{If $u, v, w$ are three entirely arbitrary functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$, then the identity}
\hypertarget{lie-tg-II-en-Kap-7-Eq-1}{}
\begin{equation}
\bigl((u, v)\,w\bigr) + \bigl((v, w)\,u\bigr) + \bigl((w, u)\,v\bigr) \equiv 0 \tag{1}
\end{equation}
\textit{holds.}

We first prove that this identity holds in the special case where the function $w$ reduces to one of the quantities $x_i$ or $p_i$.

From
\[
(u, v) \equiv \sum_{\nu=1}^n\left(\frac{\partial u}{\partial p_{\nu}} \frac{\partial v}{\partial x_{\nu}} - \frac{\partial u}{\partial x_{\nu}} \frac{\partial v}{\partial p_{\nu}}\right)
\]
we get
\begin{align*}
\bigl((u, v)\,x_i\bigr) \equiv \frac{\partial(u, v)}{\partial p_i} \equiv{} & \sum_{\nu=1}^n\left(\frac{\partial^2 u}{\partial p_{\nu}\,\partial p_i} \frac{\partial v}{\partial x_{\nu}} - \frac{\partial^2 u}{\partial x_{\nu}\,\partial p_i} \frac{\partial v}{\partial p_{\nu}}\right) + \\
{}+{} & \sum_{\nu=1}^n\left(\frac{\partial u}{\partial p_{\nu}} \frac{\partial^2 v}{\partial x_{\nu}\,\partial p_i} - \frac{\partial u}{\partial x_{\nu}} \frac{\partial^2 v}{\partial p_{\nu}\,\partial p_i}\right),
\end{align*}
\Folio{172}{Chapter 7}{lie-II-contents}{\PrintNumber{172}{172}} hence
\begin{align*}
\bigl((u, v)\,x_i\bigr) &\equiv \left(\frac{\partial u}{\partial p_i}, v\right) + \left(u, \frac{\partial v}{\partial p_i}\right) \\
&\equiv \bigl((u, x_i)\,v\bigr) + \bigl(u\,(v, x_i)\bigr),
\end{align*}
which is just the identity \hyperlink{lie-tg-II-en-Kap-7-Eq-1}{(1)} for the special case $w = x_i$.

In exactly the same way, we see that the identity \hyperlink{lie-tg-II-en-Kap-7-Eq-1}{(1)} also holds for $w = p_i$.

To prove now that \hyperlink{lie-tg-II-en-Kap-7-Eq-1}{(1)} holds in general, we proceed as follows:

If
\begin{align*}
A(f) &= \sum_{\mu=1}^m \eta_{\mu}(y_1, \dots, y_m)\frac{\partial f}{\partial y_{\mu}} \\
B(f) &= \sum_{\mu=1}^m \xi_{\mu}(y_1, \dots, y_m)\frac{\partial f}{\partial y_{\mu}},
\end{align*}
then the familiar equation
\[
A\bigl(B(f)\bigr) - B\bigl(A(f)\bigr) = \sum_{\mu=1}^m \bigl(A(\xi_{\mu}) - B(\eta_{\mu})\bigr)\frac{\partial f}{\partial y_{\mu}}
\]
holds. Thus, if we set
\begin{align*}
(u, w) &= \sum_{\nu=1}^n\left(\frac{\partial u}{\partial p_{\nu}} \frac{\partial w}{\partial x_{\nu}} - \frac{\partial u}{\partial x_{\nu}} \frac{\partial w}{\partial p_{\nu}}\right) = A(w) \\
(v, w) &= \sum_{\nu=1}^n\left(\frac{\partial v}{\partial p_{\nu}} \frac{\partial w}{\partial x_{\nu}} - \frac{\partial v}{\partial x_{\nu}} \frac{\partial w}{\partial p_{\nu}}\right) = B(w),
\end{align*}
we get
\begin{align*}
\bigl(u(v, w)\bigr) - \bigl(v(u, w)\bigr) &= A\bigl(B(w)\bigr) - B\bigl(A(w)\bigr) \\
&\equiv \sum_{\nu=1}^n\left\{\left(u, \frac{\partial v}{\partial p_{\nu}}\right) - \left(v, \frac{\partial u}{\partial p_{\nu}}\right)\right\}\frac{\partial w}{\partial x_{\nu}} - \\
&- \sum_{\nu=1}^n\left\{\left(u, \frac{\partial v}{\partial x_{\nu}}\right) - \left(v, \frac{\partial u}{\partial x_{\nu}}\right)\right\}\frac{\partial w}{\partial p_{\nu}}.
\end{align*}
But, as we have seen above,
\[
\left(u, \frac{\partial v}{\partial p_{\nu}}\right) - \left(v, \frac{\partial u}{\partial p_{\nu}}\right) \equiv \frac{\partial(u, v)}{\partial p_{\nu}},
\]
and of course also
\[
\left(u, \frac{\partial v}{\partial x_{\nu}}\right) - \left(v, \frac{\partial u}{\partial x_{\nu}}\right) \equiv \frac{\partial(u, v)}{\partial x_{\nu}}.
\]
This gives
\[
\bigl(u(v, w)\bigr) - \bigl(v(u, w)\bigr) \equiv \sum_{\nu=1}^n\left\{\frac{\partial(u, v)}{\partial p_{\nu}} \frac{\partial w}{\partial x_{\nu}} - \frac{\partial(u, v)}{\partial x_{\nu}} \frac{\partial w}{\partial p_{\nu}}\right\}
\]
\Folio{173}{Chapter 7}{lie-II-contents}{\PrintNumber{173}{173}} or
\hypertarget{lie-tg-II-en-Kap-7-Eq-1p}{}
\begin{equation}
\bigl(u(v, w)\bigr) - \bigl(v(u, w)\bigr) \equiv \bigl((u, v)\,w\bigr), \tag{1$'$}
\end{equation}
and the identity
\begin{equation}
\bigl((u, v)\,w\bigr) + \bigl((v, w)\,u\bigr) + \bigl((w, u)\,v\bigr) \equiv 0 \tag{1}
\end{equation}
is just another way of writing it.

The important identity \hyperlink{lie-tg-II-en-Kap-7-Eq-1}{(1)} was first proved by Jacobi, in precisely the way we have just set out. We therefore call it simply the \textit{Jacobi identity}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{45}

The Jacobi identity immediately yields the famous theorem named for its discoverer Poisson, which reads as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{7}{2}\textit{If $v$ and $w$ are any two solutions of the linear partial differential equation}
\[
(u, f) = \sum_{\nu=1}^n\left(\frac{\partial u}{\partial p_{\nu}} \frac{\partial f}{\partial x_{\nu}} - \frac{\partial u}{\partial x_{\nu}} \frac{\partial f}{\partial p_{\nu}}\right) = 0,
\]
\textit{then $(v, w)$ is always a solution of this differential equation as well.}

Indeed, under the assumptions of the theorem we have
\[
(u, v) \equiv 0, \quad (u, w) \equiv 0,
\]
so it follows from the identity \hyperlink{lie-tg-II-en-Kap-7-Eq-1}{(1)} that the expression $\bigl((v,\allowbreak{} w)\,u\bigr) \equiv -\bigl(u(v,\allowbreak{} w)\bigr)$ vanishes identically, which proves the theorem.

Poisson published his theorem as early as the beginning of this century; it is therefore older than the Jacobi identity, which was published only posthumously, from Jacobi's papers.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{46}

Let $u_1, \dots, u_r$ be any $r$ independent functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that satisfy the relation $(u_i,\allowbreak{} u_{\kappa}) \equiv 0$ in pairs.

If we look at the $r$ linear partial differential equations
\hypertarget{lie-tg-II-en-Kap-7-Eq-2}{}
\begin{equation}
A_1(f) = (u_1, f) = 0, \dots, A_r(f) = (u_r, f) = 0, \tag{2}
\end{equation}
we see first that they are independent of one another. For the independence of the functions $u_1, \dots, u_r$ from one another clearly implies that not all the $r \times r$ determinants of the matrix \Folio{174}{Chapter 7}{lie-II-contents}{\PrintNumber{174}{174}}
\[
\left|\begin{array}{cccccccccc}
\dfrac{\partial u_1}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial u_1}{\partial x_n} & \dfrac{\partial u_1}{\partial p_1} & \cdot & \cdot & \cdot & \dfrac{\partial u_1}{\partial p_n} \\[10pt]
\cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot & \cdot \\[6pt]
\dfrac{\partial u_r}{\partial x_1} & \cdot & \cdot & \cdot & \dfrac{\partial u_r}{\partial x_n} & \dfrac{\partial u_r}{\partial p_1} & \cdot & \cdot & \cdot & \dfrac{\partial u_r}{\partial p_n}
\end{array}\right|
\]
vanish identically, and that is just what the independence of equations \hyperlink{lie-tg-II-en-Kap-7-Eq-2}{(2)} means.

We also find
\[
A_{\kappa}\bigl(A_j(f)\bigr) - A_j\bigl(A_{\kappa}(f)\bigr) \equiv \bigl(u_{\kappa}(u_j, f)\bigr) - \bigl(u_j(u_{\kappa}, f)\bigr).
\]
But by the identity \hyperlink{lie-tg-II-en-Kap-7-Eq-1}{(1)} or \hyperlink{lie-tg-II-en-Kap-7-Eq-1p}{(1$'$)} the right-hand side takes the form $\bigl((u_{\kappa},\allowbreak{} u_j)\,f\bigr)$; it therefore vanishes identically, and we get
\[
A_{\kappa}\bigl(A_j(f)\bigr) - A_j\bigl(A_{\kappa}(f)\bigr) \equiv 0 \range{\kappa, j = 1 \cdots r}.
\]
Equations~\hyperlink{lie-tg-II-en-Kap-7-Eq-2}{(2)} thus form an $r$-term complete system. So the following holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{7}{3}\textit{If the $r$ independent functions $u_1, \dots, u_r$ of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ satisfy the relations $(u_i,\allowbreak{} u_{\kappa}) \equiv 0$ in pairs, then the $r$ linear partial differential equations}
\begin{equation}
(u_1, f) = 0, \dots, (u_r, f) = 0 \tag{2}
\end{equation}
\textit{form an $r$-term complete system.}

By the theory of linear partial differential equations, the complete system \hyperlink{lie-tg-II-en-Kap-7-Eq-2}{(2)} has exactly $2n - r$ independent solutions; in particular, among these are the $r$ independent solutions $u_1, \dots, u_r$ themselves.

Now let $u_{r+1}$ be any solution of system \hyperlink{lie-tg-II-en-Kap-7-Eq-2}{(2)} independent of $u_1, \dots, u_r$. By the proposition just proved, the equations
\hypertarget{lie-tg-II-en-Kap-7-Eq-3}{}
\begin{equation}
(u_1, f) = 0, \dots, (u_r, f) = 0, \quad (u_{r+1}, f) = 0 \tag{3}
\end{equation}
then form an $(r + 1)$-term complete system with $2n - r - 1$ independent solutions, of which we know $r + 1$ independent ones, namely $u_1, \dots, u_{r+1}$. If $u_{r+2}$ is a solution of system \hyperlink{lie-tg-II-en-Kap-7-Eq-3}{(3)} independent of $u_1, \dots, u_{r+1}$, then the equations
\[
(u_1, f) = 0, \dots, (u_{r+2}, f) = 0
\]
once again form an $(r + 2)$-term complete system, and so on.

Thus by finding one solution apiece of an $r$-term, an $(r + 1)$-term, $\cdots$, an $(n - 1)$-term complete system, we can find $n - r$ functions $u_{r+1}, \dots, u_n$ that are independent of one another and of $u_1, \dots, u_r$, and for which all the expressions $(u_i,\allowbreak{} u_{\kappa})\ {\scriptstyle(i,\allowbreak{} \kappa = 1 \allowbreak{}\cdots n)}$ vanish identically. The $n$ equations \Folio{175}{Chapter 7}{lie-II-contents}{\PrintNumber{175}{175}}
\[
(u_1, f) = 0, \dots, (u_n, f) = 0
\]
then of course form an $n$-term complete system with $n$ independent solutions, namely $u_1, \dots, u_n$.

Once $u_{r+1}, \dots, u_n$ have been found, we can use \hyperlink{lie-tg-II-en-Kap-5-Satz-11}{Proposition~11}, \hyperlink{lie-tg-II-en-S-129}{p.~129} to determine by a quadrature a function $\Omega(x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n)$ that satisfies the $n$ equations
\[
[z + \Omega(x, p), u_i] = 0 \range{i = 1 \cdots n}
\]
identically. Then, as explained in \hyperlink{lie-tg-II-en-Kap-4}{Chap.~4}, \hyperlink{lie-tg-II-en-S-101}{p.~101} f., the equations
\begin{gather*}
u_1(x, p) = a_1, \dots, u_r(x, p) = a_r, \quad u_{r+1}(x, p) = C_1, \dots, u_n(x, p) = C_{n-r} \\
z + \Omega(x, p) = C,
\end{gather*}
with the $n + 1$ arbitrary constants $a_1, \dots, a_r$, $C_1, \dots, C_{n-r}$, $C$, give a complete solution for each of the $r$ partial differential equations
\[
u_1(x_1, \dots, x_n, p_1, \dots, p_n) = a_1, \dots, u_r(x_1, \dots, x_n, p_1, \dots, p_n) = a_r;
\]
this holds for all values of the constants $a_1, \dots, a_r$.

Let us state this result for the especially important case $r = 1$, that is, for a single partial differential equation of the form
\[
u(x_1, \dots, x_n, p_1, \dots, p_n) = a.
\]

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{7}{4}\textit{Every partial differential equation of first order of the form}
\[
u(x_1, \dots, x_n, p_1, \dots, p_n) = a
\]
\textit{has complete solutions. We arrive at such a complete solution by integrating several complete systems.}

The theory of integration developed in this paragraph is a \textit{generalization} of Jacobi's method of integrating partial differential equations of first order. Jacobi imposes the \textit{unnecessary restriction} that the $n$ functions $u_1, \dots, u_r, \dots, u_n$ be independent with respect to $p_1, \dots, p_n$.\EDNote{fn51}{175}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, March 1873.}

The arguments above give a new and simpler proof of a proposition stated on \hyperlink{lie-tg-II-en-S-97}{p.~97}. For if $u_1, \dots, u_n$ are independent functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that satisfy $(u_i,\allowbreak{} u_\kappa) = 0$ in pairs, then the equations
\[
(u_1, f) = 0, \dots, (u_n, f) = 0
\]
\Folio{176}{Chapter 7}{lie-II-contents}{\PrintNumber{176}{176}} form an $n$-term complete system with exactly $n$ independent solutions, namely $u_1, \dots, u_n$. This gives us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{7}{5}\textit{If $m$ independent functions $u_1, \dots, u_m$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ satisfy the relations $(u_i,\allowbreak{} u_\kappa) = 0$ in pairs, then $m$ is no greater than $n$.}

\par\Needspace{14\baselineskip}

\LieAbtheilung{lie-tg-II-en}{II}{The Invariant Theory of Contact Transformations.}{Part II. The Invariant Theory of Contact Transformations.}

When we apply to given functions $F_1, \dots, F_m$ of the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ a contact transformation
\hypertarget{lie-tg-II-en-Kap-7-Eq-A}{}
\begin{equation}
\tag{A}
z' = Z(z, x, p),\; x'_i = X_i(z, x, p),\; p'_i = P_i(z, x, p) \range{i = 1 \cdots n}
\end{equation}
in these variables, we get certain new functions $\Phi_1, \dots, \Phi_m$ of the new variables $z'$, $x'_1, \dots, x'_n$, $p'_1, \dots, p'_n$.

We may now ask which properties of the given system of functions $F_1, \dots, F_m$ remain invariant under all contact transformations of the form \hyperlink{lie-tg-II-en-Kap-7-Eq-A}{(A)}, or, what comes to the same thing, what criteria let us decide whether there is a contact transformation \hyperlink{lie-tg-II-en-Kap-7-Eq-A}{(A)} that transfers the $m$ given functions $F_1, \dots, F_m$ of the $z$, $x$, $p$ to the corresponding $m$ given functions $\Psi_1, \dots, \Psi_m$ of the $z'$, $x'$, $p'$.

Solving this important problem is one of the main results of this Part. We proceed in the following way, which is the most convenient:

We first restrict ourselves to the case in which the $m$ given functions $F_1, \dots, F_m$ depend only on $x_1, \dots, x_n$, $p_1, \dots, p_n$, and look for the properties of this system of functions that are invariant under all contact transformations of the particular form
\hypertarget{lie-tg-II-en-Kap-7-Eq-B}{}
\begin{equation}
\tag{B}
z' = z + \Omega(x, p),\; x'_i = X_i(x, p),\; p'_i = P_i(x, p) \range{i = 1 \cdots n}.
\end{equation}
That is, we seek criteria for deciding whether $m$ given functions $F_1, \dots, F_m$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ can be transferred by a contact transformation \hyperlink{lie-tg-II-en-Kap-7-Eq-B}{(B)} to $m$ given functions $\Psi_1, \dots, \Psi_m$ of $x'_1, \dots, x'_n$, $p'_1, \dots, p'_n$.

We then restrict ourselves still further by carrying out the corresponding investigation for functions of $x_1, \dots, x_n$, \Folio{177}{Chapter 7}{lie-II-contents}{\PrintNumber{177}{177}} $p_1, \dots, p_n$ that are \textit{homogeneous} in the $p$, and for \textit{homogeneous} contact transformations. Thus we suppose we are given $m$ functions $F_1, \dots, F_m$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that are homogeneous in the $p$, and seek criteria for deciding whether $F_1, \dots, F_m$ can be transferred by a homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-7-Eq-C}{}
\begin{equation}
\tag{C}
x'_i = X_i(x, p),\; p'_i = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
to $m$ given functions $\Psi_1, \dots, \Psi_m$ of $x'_1, \dots, x'_n$\Sic{2-K058}, $p'_1, \dots, p'_n$ that are homogeneous in the $p'$.

Once this last problem is solved, the general problem posed at the outset is settled as well, without anything further.

What we have just said outlines the course we follow in this Part. But solving the problem just mentioned is by no means all that is accomplished in this Part. On the contrary, the auxiliary theories we develop to reach this one goal are of great importance in their own right. We should single out as especially important the concept ``\textit{function group},'' whose connection with the general concept ``\textit{transformation group}'' will be discussed later (in \hyperlink{lie-tg-II-en-Abth-III}{Part~3}).\EDNote{fn52}{177}{*)}{The invariant theory of contact transformations presented in this Part was founded by \textsc{Sophus Lie} in the Verhandlungen der Gesellschaft der Wissenschaften zu Christiania in 1872 and 1873, in the papers ``Zur Invariantentheorie der Berührungstransformationen'', ``Ueber partielle Differentialgleichungen erster Ordnung'' and ``Partielle Differentialgleichungen erster Ordnung, in denen die unbekannte Function explicite vorkommt''. The contents of these papers are reproduced without substantial change in the Mathematische Annalen, vol.~VIII, 1874, in the paper ``Begründung einer Invariantentheorie der Berührungstransformationen''.}

We should also mention that the general problem solved in this Part for arbitrary functions of $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ admits a further generalization. We reach it by interpreting the quantities $p_1, \dots, p_n$ as the differential quotients
\[
p_1 = \frac{\partial z}{\partial x_1},\; \dots,\; p_n = \frac{\partial z}{\partial x_n}
\]
of $z$ with respect to $x_1, \dots, x_n$. For it is natural to suppose we are given $m$ functions $F_1, \dots, F_m$ of $z$, $x_1, \dots, x_n$ and of the differential quotients of $z$ of the first, second, $\cdots$, $s$-th orders, and to ask under what conditions there is a contact transformation in $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ that \Folio{178}{Chapter 8}{lie-II-contents}{\PrintNumber{178}{178}} transfers $F_1, \dots, F_m$ to $m$ given functions $\Psi_1, \dots, \Psi_m$ of $z'$, $x'_1, \dots, x'_n$ and of the differential quotients of $z'$ with respect to $x'_1, \dots, x'_n$. We can go further still and, instead of the two systems of \textit{functions} $F_1, \dots, F_m$ and $\Psi_1, \dots, \Psi_m$, suppose we are given two systems of \textit{equations}, and then ask whether and when one system of equations can be transferred to the other by a contact transformation.\EDNote{fn53}{178}{*)}{Lie, Kurzes Resumé mehrerer neuer Theorien, Verh.~d.~Ges.~d.~W.~zu Christiania, May~3, 1872; cf. also Math.~Ann. vol.~VIII, p.~217; vol.~XVI, p.~526; vol.~XXIV.}

Solving more general problems of this kind does not fall within the plan of this work; we will therefore not deal with them here.

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{8}{Function Groups and Their Excellent Functions.}{Chapter 8. Function Groups and Their Excellent Functions.}

In keeping with what we said in the introduction to this Part, we begin by asking for all the properties of a system of $m$ functions $F_1, \dots, F_m$ of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ that are invariant under all contact transformations of the form
\hypertarget{lie-tg-II-en-Kap-8-Eq-1}{}
\begin{equation}
\tag{1}
z' = z + \Omega(x, p),\; x'_i = X_i(x, p),\; p'_i = P_i(x, p) \range{i = 1 \cdots n}.
\end{equation}
Taking up this question immediately leads us to the important concept of a \textit{function group}, whose theory we will develop in this chapter and the next. With that theory in hand, we will then be able in \hyperlink{lie-tg-II-en-Kap-10}{Chapter~10} to give without difficulty the invariant properties of any system of functions $F_1(x,\allowbreak{} p), \dots, F_m(x,\allowbreak{} p)$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{47}

Let $F_1, \dots, F_m$ be any functions of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$. If we apply a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-8-Eq-1}{(1)} to $F_1, \dots, F_m$, we get certain new functions $\Phi_1, \dots, \Phi_m$ of the new variables $x'_1, \dots, x'_n$, $p'_1, \dots, p'_n$. By the properties of the bracket symbol, we have at the same time (see \hyperlink{lie-tg-II-en-S-131}{p.~131})
\[
(F_\mu F_\nu)_{xp} = (\Phi_\mu \Phi_\nu)_{x'p'} \range{\mu, \nu = 1 \cdots m}.
\]
This means that each of the expressions $(F_\mu F_\nu)_{xp}$ is an \textit{invariant of the system of functions} $F_1, \dots, F_m$ under all contact transformations of the form \hyperlink{lie-tg-II-en-Kap-8-Eq-1}{(1)}.

\leavevmode \Folio{179}{Chapter 8}{lie-II-contents}{\PrintNumber{179}{179}} As for the nature of the expressions $(F_\mu F_\nu)_{xp}$, there are two possibilities: either all $(F_\mu F_\nu)_{xp}$ can be expressed as functions of $F_1, \dots, F_m$ alone, or no such representation is possible. In the second case, we add the functions $(F_\mu F_\nu)_{xp}$ to the functions $F_1, \dots, F_m$ and thus get a new system of functions $F_1, \dots, F_m$, $F_{m+1}, \dots, F_q$. If it is still impossible to express all $(F_i F_\kappa)$ {\footnotesize $(i,\allowbreak{} \kappa = 1 \allowbreak{}\cdots q)$} in terms of $F_1, \dots, F_q$ alone, we add all the functions $(F_\pi F_\rho)$ {\footnotesize $(\pi = 1 \allowbreak{}\cdots q;\; \rho = m + 1 \allowbreak{}\cdots q)$} to $F_1, \dots, F_q$ and get another new system of functions. We proceed in this way. Now there are only $2n$ independent functions of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, so after a finite number of operations this procedure must lead us to a system of functions $F_1, \dots, F_r$ {\footnotesize $(r \geqslant m)$} such that all $(F_i F_\kappa)$ {\footnotesize $(i,\allowbreak{} \kappa = 1 \allowbreak{}\cdots r)$} can be expressed as functions of $F_1, \dots, F_r$ alone.

It is natural, then, to begin by considering only those systems of functions $F_1, \dots, F_r$ for which all $(F_\mu F_\nu)$ {\footnotesize $(\mu,\allowbreak{} \nu = 1 \allowbreak{}\cdots r)$} can already be expressed in terms of $F_1, \dots, F_r$ alone. It is convenient to add the assumption that $F_1, \dots, F_r$ are independent of one another; for if, for example, only $F_1, \dots, F_l$ were independent of one another and $F_{l+1}, \dots, F_r$ were functions of $F_1, \dots, F_l$ alone, then all $(F_i F_\kappa)$ {\footnotesize $(i,\allowbreak{} \kappa = 1 \allowbreak{}\cdots r)$\Sic{2-K059}} could be expressed in terms of $F_1, \dots, F_l$ alone, so that in any case we could leave $F_{l+1}, \dots, F_r$ entirely out of consideration at first.

Accordingly, suppose we are given $r$ independent functions $F_1, \dots, F_r$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ such that all $(F_\mu F_\nu)_{xp}$ can be expressed as functions of $F_1, \dots, F_r$ alone:
\[
(F_\mu F_\nu)_{xp} = w_{\mu\nu}(F_1, \dots, F_r) \range{\mu, \nu = 1 \cdots r}.
\]

If $U(F_1, \dots, F_r)$ and $V(F_1, \dots, F_r)$ are any two functions of $F_1, \dots, F_r$ alone, we get
\begin{align*}
(UV)_{xp} &= \sum_{\mu,\,\nu}^{1 \cdots r} \frac{\partial U}{\partial F_\mu} \frac{\partial V}{\partial F_\nu} (F_\mu F_\nu)_{xp} \\
 &= \sum_{\mu,\,\nu}^{1 \cdots r} \frac{\partial U}{\partial F_\mu} \frac{\partial V}{\partial F_\nu} w_{\mu\nu}(F_1, \dots, F_r);
\end{align*}
thus $(UV)_{xp}$ is always again a function of $F_1, \dots, F_r$ alone. We see that, under the assumptions we have made, the totality of all functions of $F_1, \dots, F_r$ has the following characteristic \Folio{180}{Chapter 8}{lie-II-contents}{\PrintNumber{180}{180}} property: if any two functions belonging to the totality are combined by the bracket operation, the result is always another function belonging to it.

Rather than study the system of functions $F_1, \dots, F_r$ by itself, we will first concern ourselves with the totality of all functions of $F_1, \dots, F_r$. We call this totality of functions a \textit{function group}\deutsch{Functionengruppe}, and we say that this function group is \textit{$r$-term}, because it is determined by the $r$ independent functions $F_1, \dots, F_r$. Thus:

\textit{If $r$ independent functions $F_1, \dots, F_r$ of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ are such that each $(F_\mu F_\nu)_{xp}$ {\footnotesize $(\mu,\allowbreak{} \nu = 1 \allowbreak{}\cdots r)$} can be expressed as a function of $F_1, \dots, F_r$ alone, they determine an $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$. This function group itself consists of the totality of all functions of $F_1, \dots, F_r$.}\EDNote{fn54}{180}{*)}{Lie, Verhandlungen der Ges.~d.~W.~zu Christiania, Dec.~1872 and March 1873.}

If the independent functions $F_1, \dots, F_r$ determine an $r$-term function group, we sometimes say for short \textit{the function group} $F_1, \dots, F_r$. On the other hand, we sometimes drop the word ``function'' and speak simply of ``groups'' instead of ``function groups'', but we do this only as long as transformation groups are not under discussion.

We first collect a few immediate observations about function groups.

If $F_1, \dots, F_r$ determine an $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, and $\Phi_1, \dots, \Phi_r$ are any independent functions of $F_1, \dots, F_r$, then all $(\Phi_i \Phi_\kappa)_{xp}$ can be expressed first in terms of $F_1, \dots, F_r$ and hence in terms of $\Phi_1, \dots, \Phi_r$ alone as well. Consequently, $\Phi_1, \dots, \Phi_r$ in turn determine an $r$-term function group, but obviously the very same function group that $F_1, \dots, F_r$ determine. The two systems of functions $F_1, \dots, F_r$ and $\Phi_1, \dots, \Phi_r$ must therefore be understood as two different ways of representing one and the same function group.

For this reason \textit{we call any system of $r$ independent functions of an $r$-term function group a form of the group in question.} The group can of course have an unlimited number of such forms.

If the $r$ independent functions $F_1, \dots, F_r$ form an \Folio{181}{Chapter 8}{lie-II-contents}{\PrintNumber{181}{181}} $r$-term involution system, then $(F_i F_\kappa) \equiv 0$ for every pair, and $F_1, \dots, F_r$ therefore determine an $r$-term function group. It is clear that all functions of this group are pairwise in involution and that every form of the group is an $r$-term involution system.

Suppose we have $s$ functions $F_1, \dots, F_s$ of the $x, p$ such that each $(F_i F_\kappa)$ {\scriptsize$(i,\allowbreak{} \kappa = 1 \allowbreak{}\cdots s)$} can be expressed in terms of $F_1, \dots, F_s$ alone, but only $r$ of these $s$ functions are independent of one another, say $F_1, \dots, F_r$, while $F_{r+1}, \dots, F_s$ are functions of $F_1, \dots, F_r$ alone. Then it is clear that $F_1, \dots, F_r$ determine an $r$-term function group to which $F_{r+1}, \dots, F_s$ also belong.

If $F_1, \dots, F_r$ determine an $r$-term function group, and $l$ independent functions of the $F$, say
\[
\varphi_1 = \mathfrak{F}_1(F_1, \dots, F_r), \ \dots, \ \varphi_l = \mathfrak{F}_l(F_1, \dots, F_r),
\]
determine an $l$-term one, we call the $l$-term function group a \textit{subgroup}\deutsch{Untergruppe} of the $r$-term one.

Given two function groups $F_1, \dots, F_r$ and $\Psi_1, \dots, \Psi_l$ in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, there may be functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that belong to both groups at once. Let us assume there are exactly $h$ independent functions $\chi_1, \dots, \chi_h$ of this kind, so that every function that belongs both to the group $F_1, \dots, F_r$ and to the group $\Psi_1, \dots, \Psi_l$ can be expressed as a function of $\chi_1, \dots, \chi_h$ alone. Then each function $(\chi_\kappa \chi_j)$ also belongs to both of the given function groups and can therefore be expressed in terms of $\chi_1, \dots, \chi_h$ alone; that is, $\chi_1, \dots, \chi_h$ in turn determine an $h$-term function group. We express this result as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{8}{1}\textit{The functions common to two function groups in turn form a function group.}

Let $F_1, \dots, F_r$ be independent functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that determine an $r$-term function group and thus satisfy relations of the form
\[
(F_\mu F_\nu)_{xp} = w_{\mu\nu}(F_1, \dots, F_r) \range{\mu, \nu = 1 \cdots r}.
\]
If we now apply to $F_1, \dots, F_r$ a contact transformation of the form
\begin{gather}
z' = z + \Omega(x, p),\ x'_i = X_i(x, p),\ p'_i = P_i(x, p) \tag{1}\\
\range{i = 1 \cdots n} \notag,
\end{gather}
\Folio{182}{Chapter 8}{lie-II-contents}{\PrintNumber{182}{182}} we get $r$ independent functions $\Psi_1, \dots, \Psi_r$ of the $x', p'$ which, by the behaviour of the bracket symbol, satisfy the relations
\begin{gather*}
(F_\mu F_\nu)_{xp} = (\Psi_\mu \Psi_\nu)_{x'p'} = w_{\mu\nu}(\Psi_1, \dots, \Psi_r)\\
\range{\mu, \nu = 1 \cdots r};
\end{gather*}
at the same time, each function of $F_1, \dots, F_r$ goes over into the same function of $\Psi_1, \dots, \Psi_r$. This gives the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{8}{2}\textit{Every $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, when a contact transformation of the form}
\begin{gather}
z' = z + \Omega(x, p),\ x'_i = X_i(x, p),\ p'_i = P_i(x, p) \tag{1}\\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{is applied, always goes over into another $r$-term function group. If $F_1(x,\allowbreak{} p), \dots, F_r(x,\allowbreak{} p)$ are independent functions that determine the original function group, then under the contact transformation} \hyperlink{lie-tg-II-en-Kap-8-Eq-1}{(1)} \textit{they go over into $r$ independent functions $\Psi_1, \dots, \Psi_r$ of $x'_1, \dots, x'_n$, $p'_1, \dots, p'_n$ that determine the transformed function group; each $(\Psi_\mu \Psi_\nu)_{x'p'}$ is then expressed in terms of $\Psi_1, \dots, \Psi_r$ in exactly the same way as the corresponding $(F_\mu F_\nu)_{xp}$ is in terms of $F_1, \dots, F_r$.}

If the $r$ independent functions $F_1(x,\allowbreak{} p), \dots, F_r(x,\allowbreak{} p)$ form an involution system, so that $(F_\mu F_\nu)_{xp} \equiv 0$ for every pair, they determine an $r$-term function group, as we noted above. Applying the proposition just stated to this function group, we see that under every contact transformation of the form \hyperlink{lie-tg-II-en-Kap-8-Eq-1}{(1)}, an $r$-term involution system in the $x, p$ again goes over into an $r$-term involution system.

Since every contact transformation of the form \hyperlink{lie-tg-II-en-Kap-8-Eq-1}{(1)} transfers an $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ to an $r$-term function group in the variables $x'_1, \dots, x'_n$, $p'_1, \dots, p'_n$, it is quite natural, and in keeping with what was said in the introduction, to ask: \textit{Which properties of an arbitrary $r$-term function group remain invariant under all contact transformations of the form} \hyperlink{lie-tg-II-en-Kap-8-Eq-1}{(1)} \textit{?}

The question can also be put as follows: \textit{Given any two $r$-term function groups, one determined by $r$ independent functions $F_1, \dots, F_r$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$, the other by $r$ independent functions $\Phi_1, \dots, \Phi_r$ of $x'_1, \dots, x'_n$, $p'_1, \dots, p'_n$, find criteria for deciding whether or not the first function group can be transferred to the second by a contact transformation of the form} \hyperlink{lie-tg-II-en-Kap-8-Eq-1}{(1)}\textit{.} Here ``transferred to'' \Folio{183}{Chapter 8}{lie-II-contents}{\PrintNumber{183}{183}} is of course to be understood as meaning that, under the contact transformation in question, the totality of all functions of $F_1, \dots, F_r$ is to go over into the totality of all functions of $\Phi_1, \dots, \Phi_r$, or, what amounts to the same thing, \textit{the contact transformation must transfer each of the $r$ functions $F_1, \dots, F_r$ to a function of $\Phi_1, \dots, \Phi_r$.}

The problem we have just posed is of the utmost importance. In the rest of this chapter we will lay the groundwork for solving it, but the solution itself will not be given until the next chapter. Afterward we will return to the problem we started from, that of investigating the properties of an arbitrary system of functions $F_1(x,\allowbreak{} p), \dots, F_m(x,\allowbreak{} p)$ that are invariant under all contact transformations of the form \hyperlink{lie-tg-II-en-Kap-8-Eq-1}{(1)}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{48}

The theory of function groups rests on the following important theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{19}\textit{If $r$ independent functions $u_1, \dots, u_r$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ determine an $r$-term function group, then the $r$ linear partial differential equations}
\[
(u_1 f) = 0, \ \dots, \ (u_r f) = 0
\]
\textit{in the independent variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ form an $r$-term complete system.}\EDNote{fn55}{183}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, Dec. 1872 and March 1873.}

To prove the theorem, we first observe that the $r$ differential equations just written are independent of one another. For if they were not, all determinants of the form
\[
\sum \pm \frac{\partial u_1}{\partial \pi_1} \cdots \frac{\partial u_r}{\partial \pi_r}
\]
would vanish identically, where $\pi_1, \dots, \pi_r$ are any $r$ of the $2n$ variables $x, p$, so that $u_1, \dots, u_r$ would not be independent of one another, contrary to the hypothesis of the theorem. Further, we set
\[
(u_\mu f) = A_\mu(f) \range{\mu = 1 \cdots r},
\]
and then we have \Folio{184}{Chapter 8}{lie-II-contents}{\PrintNumber{184}{184}}
\[
A_\mu(A_\nu(f)) - A_\nu(A_\mu(f)) = (u_\mu(u_\nu f)) - (u_\nu(u_\mu f)),
\]
or, by the Jacobi identity,
\[
A_\mu(A_\nu(f)) - A_\nu(A_\mu(f)) = ((u_\mu u_\nu) f).
\]
But there are equations of the form
\hypertarget{lie-tg-II-en-Kap-8-Eq-2}{}
\begin{equation}\tag{2}
(u_\mu u_\nu) = w_{\mu\nu}(u_1, \dots, u_r) \range{\mu, \nu = 1 \cdots r},
\end{equation}
so we get
\begin{align*}
A_\mu(A_\nu(f)) - A_\nu(A_\mu(f)) &= (w_{\mu\nu} f)\\
&= \sum_{j=1}^r \frac{\partial w_{\mu\nu}}{\partial u_j} A_j(f).
\end{align*}
This proves the theorem.

Now suppose we are given any $r$ independent functions $u_1, \dots, u_r$ in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ that determine an $r$-term function group. The $r$-term complete system
\[
(u_1 f) = 0, \ \dots, \ (u_r f) = 0
\]
then has $2n - r$ independent solutions. If $v_1, \dots, v_{2n-r}$ are such solutions, any other solution can be expressed as a function of $v_1, \dots, v_{2n-r}$ alone. It follows further from Poisson's theorem (see \hyperlink{lie-tg-II-en-S-173}{p.~173}) that along with $v_1, \dots, v_{2n-r}$ every $(v_\kappa v_j)$ is also a solution of the complete system. Thus all $(v_\kappa v_j)$ are functions of $v_1, \dots, v_{2n-r}$ alone, and $v_1, \dots, v_{2n-r}$ in turn determine a $(2n - r)$-term function group.

If we apply to the function group $v_1, \dots, v_{2n-r}$ the same reasoning we just applied to the group $u_1, \dots, u_r$, we come back to the group $u_1, \dots, u_r$. For the $(2n - r)$-term complete system
\[
(v_1 f) = 0, \ \dots, \ (v_{2n-r} f) = 0
\]
has $2n - (2n - r) = r$ independent solutions, and $u_1, \dots, u_r$ are obviously such solutions, with every other solution a function of $u_1, \dots, u_r$ alone.

We can sum up these results as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{20}\textit{For every $r$-term function group $u_1, \dots, u_r$ in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, there is a uniquely determined $(2n - r)$-term function group that stands in a relationship of complete reciprocity to the $r$-term one. Each of these two groups consists of all} \Folio{185}{Chapter 8}{lie-II-contents}{\PrintNumber{185}{185}} \textit{functions that are in involution with every function of the other group.}\EDNote{fn56}{185}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, 1872 and 1873.}

From now on we call two such function groups \textit{reciprocal function groups}\deutsch{reciproke Functionengruppen}; sometimes we also call either one the \textit{polar group}\deutsch{Polargruppe} of the other.

It is clear that under any contact transformation of the form
\begin{gather*}
z' = Az + \Omega(x, p),\ x'_i = X_i(x, p),\ p'_i = P_i(x, p)\\
\range{i = 1 \cdots n},
\end{gather*}
two reciprocal function groups again go over into two reciprocal function groups.

If, in particular, the $r$-term function group $u_1, \dots, u_r$ is an involution system, so that all $(u_i u_\kappa)$ vanish identically, then the $r$-term complete system
\[
(u_1 f) = 0, \ \dots, \ (u_r f) = 0
\]
has at least $r$ independent solutions, for in this case $u_1, \dots, u_r$ are solutions of the system. It follows that $2n - r \geqslant r$, so for the number of terms\deutsch{Gliederzahl} $r$ of the involution system we get the condition $r \leqslant n$; that is, we have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{8}{3}\textit{An involution system in the $2n$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ never contains more than $n$ independent functions.}

We have already found this proposition in \hyperlink{lie-tg-II-en-Kap-4}{Chapter~4}, \hyperlink{lie-tg-II-en-S-97}{p.~97} (cf. also \hyperlink{lie-tg-II-en-Kap-7}{Chap.~7}, \hyperlink{lie-tg-II-en-S-176}{p.~176}).

We should also point out that \hyperlink{lie-tg-II-en-Thm-19}{Theorem~19} can be supplemented.

Indeed, one can ask under what conditions $r$ equations of the form
\[
B_1(f) = (\varphi_1 f)_{xp} = 0, \ \dots, \ B_r(f) = (\varphi_r f)_{xp} = 0
\]
constitute an $r$-term complete system in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$.

First, it is clear that the $r$ functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ must be independent of one another; for if they were not, we would see, as above, that the equations $B_1(f) = 0,\allowbreak{} \allowbreak{}\dots, B_r(f) = 0$ were not independent of one another either. Now suppose $\varphi_1, \dots, \varphi_r$ are independent functions but do not determine an $r$-term function group. Then at least one of the \Folio{186}{Chapter 8}{lie-II-contents}{\PrintNumber{186}{186}} functions $(\varphi_i \varphi_\kappa)_{xp}$ is independent of $\varphi_1, \dots, \varphi_r$; hence at least one of the equations
\begin{gather*}
B_i(B_\kappa(f)) - B_\kappa(B_i(f)) = ((\varphi_i \varphi_\kappa) f) = 0 \\
\range{i, \kappa = 1 \cdots r}
\end{gather*}
is independent of $B_1 f = 0,\allowbreak{} \allowbreak{}\dots, B_r f = 0$. But this means that under the assumption we have made, the equations $B_1 f = 0,\allowbreak{} \allowbreak{}\dots, B_r f = 0$ do not form an $r$-term complete system. Thus, taking \hyperlink{lie-tg-II-en-Thm-19}{Theorem~19} into account, we get the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{8}{4}\textit{The $r$ equations}
\[
(\varphi_1 f)_{xp} = 0, \dots, (\varphi_r f)_{xp} = 0
\]
\textit{form an $r$-term complete system only if the $r$ functions $\varphi_1, \dots, \varphi_r$ of the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ are independent of one another and determine an $r$-term function group.}

If $\varphi_1, \dots, \varphi_r$ are independent functions of an $r$-term function group, then the linear partial differential equations
\[
(\varphi_1 f) = 0, \dots, (\varphi_r f) = 0
\]
form a complete system with the property that whenever $\psi$ and $\chi$ are solutions, $(\psi\chi)$ is a solution too.

We can now set ourselves the problem of finding \textit{all} complete systems
\[
A_1 f = 0, \dots, A_r f = 0
\]
in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that have this property.

If $u_1, \dots, u_{2n-r}$ are a system of solutions of such a complete system, then relations of the form
\[
(u_i u_\kappa) = w_{i\kappa}(u_1, \dots, u_{2n-r})
\]
hold; the $u$ therefore determine a $(2n - r)$-term function group. If $v_1, \dots, v_r$ are independent functions of the corresponding polar group, then by \hyperlink{lie-tg-II-en-S-184}{p.~184} the $u$ can be defined as the solutions of the complete system
\[
(v_1 f) = 0, \dots, (v_r f) = 0,
\]
which is therefore equivalent to the system $A_1 f = 0,\allowbreak{} \allowbreak{}\dots, A_r f = 0$. This gives us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{8}{5}\textit{If an $r$-term complete system in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ has the property that the bracket expression $(\psi\chi)$ formed from two solutions $\psi$ and $\chi$ of the system is always another solution, then it can be put in the form}\EDNote{fn57}{187}{*)}{Lie, Archiv for Mathematik og Naturvidenskab, vol.~9, Christiania 1884. For $r = 1$, the first part of \hyperlink{lie-tg-II-en-Kap-8-Satz-5}{Proposition~5} had already been stated by Mr.~Korkine.} \Folio{187}{Chapter 8}{lie-II-contents}{\PrintNumber{187}{187}}
\[
(v_1 f) = 0, \dots, (v_r f) = 0
\]
\textit{; here $v_1, \dots, v_r$ determine an $r$-term function group.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{49}

A function group may contain functions that also belong to its reciprocal group and are therefore common to both groups. We call such functions \textit{excellent functions}\deutsch{ausgezeichnete Functionen}\EDNote{fn58}{187}{**)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, 1872 and 1873. Later we will show that it is natural to call the excellent functions of a function group its \textit{invariant} functions.} of the first group. The definition means that the excellent functions of a function group are also the excellent functions of its reciprocal group; at the same time, it follows from \hyperlink{lie-tg-II-en-Kap-8-Satz-1}{Proposition~1}, \hyperlink{lie-tg-II-en-S-181}{p.~181}, that the excellent functions of a function group in turn form a function group.

Viewed analytically, the excellent functions of an $r$-term function group $u_1, \dots, u_r$ are those functions $U$ of $u_1, \dots, u_r$ alone that satisfy the $r$-term complete system
\[
(u_1 U) = 0, \dots, (u_r U) = 0
\]
in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. We can therefore say:

\textit{The excellent functions of a function group are those functions of the group that are in involution with every function of the group.}

It follows that the excellent functions of a function group are pairwise in involution, so that $h$ independent excellent functions always form an $h$-term involution system.

If a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-8-Eq-1}{(1)} transfers a function group in the variables $x, p$ to a function group in the $x', p'$, then obviously every excellent function of the original function group becomes an excellent function of the new group at the same time. \textit{Thus the number of independent excellent functions of a function group in the $x, p$ is invariant under all contact transformations of the form} \hyperlink{lie-tg-II-en-Kap-8-Eq-1}{(1)}\textit{.}

\leavevmode \Folio{188}{Chapter 8}{lie-II-contents}{\PrintNumber{188}{188}} If $F(x, p)$ is an excellent function of the $r$-term function group $u_1, \dots, u_r$, it belongs not only to the group $u_1, \dots, u_r$ but also to its reciprocal group $v_1, \dots, v_{2n-r}$; it can therefore be expressed both in terms of $u_1, \dots, u_r$ and in terms of $v_1, \dots, v_{2n-r}$:
\hypertarget{lie-tg-II-en-Kap-8-Eq-3}{}
\begin{equation}\tag{3}
F(x, p) = U(u_1, \dots, u_r) = V(v_1, \dots, v_{2n-r}).
\end{equation}
In other words, every excellent function of the group $u_1, \dots, u_r$ corresponds to a relation between the functions of the two reciprocal groups $u_1, \dots, u_r$ and $v_1, \dots, v_{2n-r}$, and specifically to a relation of the special form \hyperlink{lie-tg-II-en-Kap-8-Eq-3}{(3)}. If $F_1(x,\allowbreak{} p), \dots, F_m(x,\allowbreak{} p)$ are independent excellent functions of the group $u_1, \dots, u_r$, then of course the $m$ corresponding relations
\begin{gather*}
F_\kappa(x, p) = U_\kappa(u_1, \dots, u_r) = V_\kappa(v_1, \dots, v_{2n-r}) \\
\range{\kappa = 1 \cdots m}
\end{gather*}
are also independent of one another.

Conversely, let us now assume that the $r$ independent functions $u_1, \dots, u_r$ of an $r$-term function group are connected with the $2n - r$ independent functions $v_1, \dots, v_{2n-r}$ of its polar group by exactly $m$ independent relations
\hypertarget{lie-tg-II-en-Kap-8-Eq-4}{}
\begin{equation}\tag{4}
\Psi_\kappa(u_1, \dots, u_r, v_1, \dots, v_{2n-r}) = 0 \range{\kappa = 1 \cdots m}.
\end{equation}
We will show that in this case the two reciprocal groups have exactly $m$ independent functions in common, so that each contains exactly $m$ independent excellent functions.

The $2n$ functions $u_1, \dots, u_r,\allowbreak{} v_1, \dots, v_{2n-r}$, of which by assumption exactly $2n - m$ are independent of one another, are obviously such that each $(u_i, u_\kappa)$, $(u_i, v_\kappa)$, $(v_i, v_\kappa)$ can be expressed in terms of these functions alone. By a remark on \hyperlink{lie-tg-II-en-S-181}{p.~181}, then, they all belong to a certain $(2n - m)$-term function group. Now it must be possible to solve the $m$ equations \hyperlink{lie-tg-II-en-Kap-8-Eq-4}{(4)} both with respect to $m$ of the $u$ and with respect to $m$ of the $v$, for otherwise either the $v$ or the $u$ would not be independent of one another. We may therefore assume that they can be solved both with respect to $u_1, \dots, u_m$ and with respect to $v_1, \dots, v_m$. Then the $(2n - m)$-term function group to which all $2n$ functions $u, v$ belong is determined both by the $2n - m$ independent functions $u_1, \dots, u_r,\allowbreak{} v_{m+1}, \dots, v_{2n-r}$ and by the $2n - m$ independent functions $u_{m+1}, \dots, u_r,\allowbreak{} v_1, \dots, v_{2n-r}$.

The $(2n - m)$-term function group we have just discussed has an $m$-term polar group. Every function of this polar group satisfies the equations \Folio{189}{Chapter 8}{lie-II-contents}{\PrintNumber{189}{189}}
\[
(u_1, f) = 0, \dots, (u_r, f) = 0
\]
and so belongs to the group $v_1, \dots, v_{2n-r}$; but at the same time it satisfies the equations
\[
(v_1, f) = 0, \dots, (v_{2n-r}, f) = 0
\]
and hence also belongs to the group $u_1, \dots, u_r$. This proves that all functions of the $m$-term polar group in question are common to the two groups $u_1, \dots, u_r$ and $v_1, \dots, v_{2n-r}$, so that under our assumptions each of the two groups contains $m$ independent excellent functions. This is just what we wanted to prove.

We now know the following. If the $r$-term function group $u_1, \dots, u_r$ contains exactly $m$ independent excellent functions, then $u_1, \dots, u_r,\allowbreak{} v_1, \dots, v_{2n-r}$ are in any case connected by $m$ independent relations of the special form
\begin{gather*}
U_\kappa(u_1, \dots, u_r) = V_\kappa(v_1, \dots, v_{2n-r}) \\
\range{\kappa = 1 \cdots m}.
\end{gather*}
If, on the other hand, $u_1, \dots, u_r,\allowbreak{} v_1, \dots, v_{2n-r}$ are connected by exactly $m$ independent relations, then the group $u_1, \dots, u_r$ certainly contains $m$ independent excellent functions. We see at once, then, that the following theorem holds:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{21}\textit{An $r$-term function group $u_1, \dots, u_r$ with $(2n - r)$-term polar group $v_1, \dots, v_{2n-r}$ always contains exactly as many independent excellent functions as there are independent relations among the $2n$ functions $u_1, \dots, u_r,\allowbreak{} v_1, \dots, v_{2n-r}$. The relations in question can always be put in the form}
\begin{gather*}
U_\kappa(u_1, \dots, u_r) = V_\kappa(v_1, \dots, v_{2n-r}) \\
\range{\kappa = 1, 2 \cdots };
\end{gather*}
\textit{they simply say that the excellent functions of a function group are also the excellent functions of its reciprocal group.}\EDNote{fn59}{189}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, March 1873.}

How many independent excellent functions does a given $r$-term function group $u_1, \dots, u_r$ in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ contain?

For $F(x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n)$ to be an excellent function of the function group $u_1, \dots, u_r$, it is necessary and sufficient that it satisfy the $r$ equations \Folio{190}{Chapter 8}{lie-II-contents}{\PrintNumber{190}{190}}
\[
A_1(F) = (u_1, F) = 0, \dots, A_r(F) = (u_r, F) = 0
\]
identically and, in addition, be a function of $u_1, \dots, u_r$ alone. Thus the excellent functions of the group $u_1, \dots, u_r$ are those functions $U$ of $u_1, \dots, u_r$ that identically satisfy the $r$ linear partial differential equations
\hypertarget{lie-tg-II-en-Kap-8-Eq-5}{}
\begin{gather}
A_\kappa(U) = \sum_{j=1}^r (u_\kappa u_j) \frac{\partial U}{\partial u_j} = \sum_{j=1}^r w_{\kappa j}(u_1, \dots, u_r) \frac{\partial U}{\partial u_j} = 0 \tag{5} \\
\range{\kappa = 1 \cdots r} \notag
\end{gather}
in the independent variables $u_1, \dots, u_r$.

As for equations \hyperlink{lie-tg-II-en-Kap-8-Eq-5}{(5)}, everything depends on the determinant
\hypertarget{lie-tg-II-en-Kap-8-Eq-6}{}
\begin{equation}\tag{6}
\mathrm{D} = \begin{vmatrix}
(u_1 u_1) & \cdot & \cdot & (u_1 u_r) \\
\cdot & \cdot & \cdot & \cdot \\
\cdot & \cdot & \cdot & \cdot \\
(u_r u_1) & \cdot & \cdot & (u_r u_r)
\end{vmatrix}.
\end{equation}
Let us assume that this determinant and all its minors of the $(r - 1)$-th, $\cdots (r - m + 1)$-th orders vanish, while of the $(r - m) \times (r - m)$ minors at least one, say
\[
\sum \pm (u_1 u_1) \cdots (u_{r-m} u_{r-m}),
\]
does not vanish identically.

Under these assumptions the $r - m$ equations $A_1(U) = 0,\allowbreak{} \allowbreak{}\dots, A_{r-m}(U) = 0$ are independent of one another, while $A_{r-m+1}(U), \dots, A_r(U)$ can be written in the form
\begin{gather*}
A_{r-m+\mu}(U) \equiv \chi_{\mu 1}(u_1, \dots, u_r) \cdot A_1(U) + \cdots + \chi_{\mu, r-m}(u_1, \dots, u_r) \cdot A_{r-m}(U) \\
\range{\mu = 1 \cdots m}.
\end{gather*}
Now by \hyperlink{lie-tg-II-en-S-184}{p.~184} the left-hand sides of equations \hyperlink{lie-tg-II-en-Kap-8-Eq-5}{(5)} satisfy the relations
\begin{gather*}
A_\mu(A_\nu(U)) - A_\nu(A_\mu(U)) = \sum_{j=1}^r \frac{\partial w_{\mu\nu}(u_1, \dots, u_r)}{\partial u_j} \cdot A_j(U) \\
\range{\mu, \nu = 1 \cdots r}
\end{gather*}
in pairs. If on the right we express $A_{r-m+1}(U), \dots, A_r(U)$ everywhere in terms of $A_1(U), \dots, A_{r-m}(U)$, we see at once that the $r - m$ equations $A_1(U) = 0,\allowbreak{} \allowbreak{}\dots, A_{r-m}(U) = 0$ form an $(r - m)$-term complete system. This complete system has exactly $m$ independent solutions, so under our assumptions the $r$ equations \hyperlink{lie-tg-II-en-Kap-8-Eq-5}{(5)} have exactly $m$ independent solutions in common, and the given \Folio{191}{Chapter 8}{lie-II-contents}{\PrintNumber{191}{191}} function group $u_{1}, \dots, u_{r}$ contains exactly $m$ independent excellent functions.

We thus have the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{22}\textit{The $r$-term function group $u_{1}, \dots, u_{r}$ in the variables $x_{1}, \dots, x_{n},\allowbreak{} p_{1}, \dots, p_{n}$ contains exactly $m$ independent excellent functions, and no more, if and only if the determinant $\sum \pm (u_{1} u_{1}) \cdots (u_{r} u_{r})$ and all its minors of the $(r - 1)$-th, $\cdots (r - m + 1)$-th orders vanish identically, while not all the minors of $(r - m)$-th order are identically zero. In this case the $r$ linear partial differential equations}
\begin{equation}
\tag{5}
A_{\kappa}(U) = \sum_{j=1}^r (u_{\kappa} u_{j}) \frac{\partial U}{\partial u_{j}} = \sum_{j=1}^r w_{\kappa j}(u_{1}, \dots, u_{r}) \frac{\partial U}{\partial u_{j}} = 0
\range{\kappa = 1 \cdots r}
\end{equation}
\textit{in the variables $u_{1}, \dots, u_{r}$ reduce to an $(r - m)$-term complete system whose solutions are the excellent functions of the group $u_{1}, \dots, u_{r}$.}\EDNote{fn60}{191}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, March 1873.}

Thus we can always decide, by executable operations\deutsch{ausführbare Operationen}, how many independent excellent functions a given function group contains, but finding these excellent functions themselves in general requires integration.

Notice that a function group with an odd number of terms $r$ always contains at least one excellent function. For the determinant $D$ is skew-symmetric, so if $r$ is odd it always vanishes identically, and equations \hyperlink{lie-tg-II-en-Kap-8-Eq-5}{(5)} have at least one solution in common.

We add the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{8}{6}\textit{If an $r$-term function group in the variables $x_{1}, \dots, x_{n},\allowbreak{} p_{1}, \dots, p_{n}$ contains $r - 1$ independent excellent functions, all its functions are pairwise in involution and the group contains only excellent functions.}

The proof is very simple. For if $U_{1}, \dots, U_{r-1}$ are the excellent functions in question and $V$ is any function of the group independent of $U_{1}, \dots, U_{r-1}$, then by the hypothesis of the proposition we have
\[
(U_{i} U_{\kappa}) = 0, \quad (U_{i} V) = 0
\range{i, \kappa = 1 \cdots r - 1}, \Sic{2-K061} \]
so that $U_{1}, \dots, U_{r-1},\allowbreak{} V$ form an $r$-term involution system, and all the functions of the group really are pairwise in involution.

\par\Needspace{5\baselineskip}
\Folio{192}{Chapter 8}{lie-II-contents}{\PrintNumber{192}{192}}

\LiePar{lie-tg-II-en}{50}

As before, let $u_{1}, \dots, u_{r}$ be an $r$-term function group in the variables $x_{1}, \dots, x_{n},\allowbreak{} p_{1}, \dots, p_{n}$. This time, however, we will not assume that the functions $u_{1}, \dots, u_{r}$ themselves are known, but only that we are given a $(2n - r)$-term complete system
\hypertarget{lie-tg-II-en-Kap-8-Eq-7}{}
\begin{equation}
\tag{7}
A_{\kappa}(u) = \sum_{i=1}^n \left\{ \alpha_{\kappa i}(x, p) \frac{\partial u}{\partial x_{i}} + \mathfrak{a}_{\kappa i}(x, p) \frac{\partial u}{\partial p_{i}} \right\} = 0
\range{\kappa = 1 \cdots 2n - r}
\end{equation}
with $u_{1}, \dots, u_{r}$ as independent solutions, so that the function group $u_{1}, \dots, u_{r}$ consists of all the solutions of the complete system \hyperlink{lie-tg-II-en-Kap-8-Eq-7}{(7)}.

As we know, the $r$-term function group $u_{1}, \dots, u_{r}$ has a uniquely determined $(2n - r)$-term polar group $v_{1}, \dots, v_{2n-r}$, which consists of all the solutions of the $r$-term complete system
\hypertarget{lie-tg-II-en-Kap-8-Eq-8}{}
\begin{equation}
\tag{8}
(u_{1} v) = 0, \dots, (u_{r} v) = 0.
\end{equation}
Under the assumptions we have made, $u_{1}, \dots, u_{r}$ are of course unknown; nevertheless, we will show that we can always write down, without integration, an $r$-term complete system with exactly the same solutions as the unknown system \hyperlink{lie-tg-II-en-Kap-8-Eq-8}{(8)}.

Let $\pi_{1}, \dots, \pi_{2n}$ denote an ordering of the variables $x_{1}, \dots, x_{n},\allowbreak{} p_{1}, \dots, p_{n}$ such that the $2n - r$ equations \hyperlink{lie-tg-II-en-Kap-8-Eq-7}{(7)} can be solved with respect to $\frac{\partial u}{\partial \pi_{r+1}}, \dots, \frac{\partial u}{\partial \pi_{2n}}$. If we carry out this solution and substitute the values found for those differential quotients of $u$ into $(u v)$, we get an expression of the form
\hypertarget{lie-tg-II-en-Kap-8-Eq-9}{}
\begin{equation}
\tag{9}
(u v) = B_{1}(v) \cdot \frac{\partial u}{\partial \pi_{1}} + \cdots + B_{r}(v) \cdot \frac{\partial u}{\partial \pi_{r}},
\end{equation}
where $B_{1}(v), \dots, B_{r}(v)$ are known linear homogeneous functions of the differential quotients of $v$.

Equation~\hyperlink{lie-tg-II-en-Kap-8-Eq-9}{(9)} holds for arbitrary $v$ by virtue of equations \hyperlink{lie-tg-II-en-Kap-8-Eq-7}{(7)}. It thus becomes an identity if we substitute a solution of the complete system \hyperlink{lie-tg-II-en-Kap-8-Eq-7}{(7)} for $u$ in it. We see, then, that the following $r$ identities hold:
\hypertarget{lie-tg-II-en-Kap-8-Eq-10}{}
\begin{equation}
\tag{10}
\left\{
\begin{array}{@{}r@{\;}c@{\;}l@{}}
(u_{1} v) &\equiv& B_{1}(v) \cdot \dfrac{\partial u_{1}}{\partial \pi_{1}} + \cdots + B_{r}(v) \cdot \dfrac{\partial u_{1}}{\partial \pi_{r}} \\[2ex]
\multicolumn{3}{c}{.\qquad .\qquad .\qquad .\qquad .\qquad .\qquad .} \\[1.5ex]
(u_{r} v) &\equiv& B_{1}(v) \cdot \dfrac{\partial u_{r}}{\partial \pi_{1}} + \cdots + B_{r}(v) \cdot \dfrac{\partial u_{r}}{\partial \pi_{r}}.
\end{array}
\right.
\end{equation}

Now equations \hyperlink{lie-tg-II-en-Kap-8-Eq-7}{(7)} could be solved with respect to $\frac{\partial u}{\partial \pi_{r+1}}, \dots, \frac{\partial u}{\partial \pi_{2n}}$, so by Vol.~I, Theorem~12, p.~91, $u_{1}, \dots, u_{r}$ are independent of one another with respect to the variables $\pi_{1}, \dots, \pi_{r}$, and the determinant \Folio{193}{Chapter 9}{lie-II-contents}{\PrintNumber{193}{193}}
\[
\sum \pm \frac{\partial u_{1}}{\partial \pi_{1}} \cdots \frac{\partial u_{r}}{\partial \pi_{r}}
\]
does not vanish identically. Consequently, identities \hyperlink{lie-tg-II-en-Kap-8-Eq-10}{(10)} can be solved with respect to $B_{1}(v), \dots, B_{r}(v)$, or, what amounts to the same thing, the system of $r$ unknown equations \hyperlink{lie-tg-II-en-Kap-8-Eq-8}{(8)} is equivalent to the system of $r$ known equations
\hypertarget{lie-tg-II-en-Kap-8-Eq-11}{}
\begin{equation}
\tag{11}
B_{1}(v) = 0, \dots, B_{r}(v) = 0.
\end{equation}
It is clear that equations \hyperlink{lie-tg-II-en-Kap-8-Eq-11}{(11)} form an $r$-term complete system of the required kind, so that the polar group $v_{1}, \dots, v_{2n-r}$ of the function group $u_{1}, \dots, u_{r}$ consists of all the solutions of the complete system \hyperlink{lie-tg-II-en-Kap-8-Eq-11}{(11)}.

We can generalize the preceding argument further by dropping the assumption that $r$ independent solutions $u_{1}, \dots, u_{r}$ of the $(2n - r)$-term complete system \hyperlink{lie-tg-II-en-Kap-8-Eq-7}{(7)} are to determine an $r$-term function group. In exactly the way just explained, we then get an $r$-term system of equations \hyperlink{lie-tg-II-en-Kap-8-Eq-11}{(11)} equivalent to the system of $r$ unknown equations \hyperlink{lie-tg-II-en-Kap-8-Eq-8}{(8)}; the only difference is that now the $r$ equations \hyperlink{lie-tg-II-en-Kap-8-Eq-8}{(8)}, and likewise equations \hyperlink{lie-tg-II-en-Kap-8-Eq-11}{(11)}, in general do not form an $r$-term complete system, and may even have no solutions in common at all.

We can therefore state the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{8}{7}\textit{If we are given in the variables $x_{1}, \dots, x_{n},\allowbreak{} p_{1}, \dots, p_{n}$ a $(2n - m)$-term complete system}
\[
L_{1}(f) = 0, \dots, L_{2n-m}(f) = 0
\]
\textit{whose solutions are unknown, and if we take $u_{1}, \dots, u_{m}$ to be any $m$ independent solutions of this complete system, then we can always write down, without integration, a system of linear partial differential equations of first order with exactly the same solutions as the system of unknown equations}\PrintNote{fn61}{193\,*)}{Lie, Archiv for Mathematik og Naturvidenskab, vol.~2, 1877.}
\[
(u_{1} f)_{xp} = 0, \dots, (u_{m} f)_{xp} = 0.\text{\EDMark{fn61}{*)}}.
\]

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{9}{The Canonical Forms and the Invariant Properties of Function Groups.}{Chapter 9. The Canonical Forms and the Invariant Properties of Function Groups.}

If the $r$ independent functions $u_{1}, \dots, u_{r}$ of the variables $x_{1}, \dots, x_{n},\allowbreak{} p_{1}, \dots, p_{n}$ determine an $r$-term function group, then relations of the form \Folio{194}{Chapter 9}{lie-II-contents}{\PrintNumber{194}{194}}
\hypertarget{lie-tg-II-en-Kap-9-Eq-1}{}
\begin{equation}
\tag{1}
(u_{i} u_{\kappa})_{xp} = w_{i\kappa}(u_{1}, \dots, u_{r})
\range{i, \kappa = 1 \cdots r}
\end{equation}
hold. If we replace $u_{1}, \dots, u_{r}$ by any $r$ independent functions $\mathfrak{u}_{1}, \dots, \mathfrak{u}_{r}$ of $u_{1}, \dots, u_{r}$, thus putting the function group $u_{1}, \dots, u_{r}$ in the new form $\mathfrak{u}_{1}, \dots, \mathfrak{u}_{r}$ (cf. \hyperlink{lie-tg-II-en-S-180}{p.~180}), we get similar relations among the $\mathfrak{u}$:
\hypertarget{lie-tg-II-en-Kap-9-Eq-1p}{}
\begin{equation}
\tag{1$'$}
(\mathfrak{u}_{i} \mathfrak{u}_{\kappa})_{xp} = \mathfrak{w}_{i\kappa}(\mathfrak{u}_{1}, \dots, \mathfrak{u}_{r})
\range{i, \kappa = 1 \cdots r}.
\end{equation}
The functions on the right are of course in general different from those in relations \hyperlink{lie-tg-II-en-Kap-9-Eq-1}{(1)}.

In this chapter we will first simplify relations \hyperlink{lie-tg-II-en-Kap-9-Eq-1p}{(1$'$)} by a suitable choice of the functions $\mathfrak{u}_{1}, \dots, \mathfrak{u}_{r}$ and show that the $r$-term function group $u_{1}, \dots, u_{r}$ can be put in a certain \textit{canonical} form $\mathfrak{u}_{1}, \dots, \mathfrak{u}_{r}$ for which each of the functions $\mathfrak{w}_{i\kappa}$ in equations \hyperlink{lie-tg-II-en-Kap-9-Eq-1p}{(1$'$)} has one of the values $0$, $1$, or $-1$\Sic{2-K063}. Starting from the canonical form, we can easily give the conditions under which two given $r$-term function groups can be transferred to each other by contact transformations of the form
\hypertarget{lie-tg-II-en-Kap-9-Eq-2}{}
\begin{equation}
\tag{2}
z' = z + \Omega(x, p), \quad x'_{i} = X_{i}(x, p), \quad p'_{i} = P_{i}(x, p)
\range{i = 1 \cdots n}.
\end{equation}
This will at the same time tell us which properties of a function group remain invariant under all contact transformations of the form \hyperlink{lie-tg-II-en-Kap-9-Eq-2}{(2)}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{51}

Suppose, then, that we are given an $r$-term function group $u_{1}, \dots, u_{r}$ in the variables $x_{1}, \dots, x_{n},\allowbreak{} p_{1}, \dots, p_{n}$ for which the relations
\begin{equation}
\tag{1}
(u_{i} u_{\kappa})_{xp} = w_{i\kappa}(u_{1}, \dots, u_{r})
\range{i, \kappa = 1 \cdots r}
\end{equation}
hold.

If all $w_{i\kappa}$ were identically zero, we could not simplify relations \hyperlink{lie-tg-II-en-Kap-9-Eq-1}{(1)} by introducing new functions of $u_{1}, \dots, u_{r}$. We can therefore restrict ourselves to the case where not all $w_{i\kappa}$ vanish identically, so that $u_{1}, \dots, u_{r}$ are not all excellent functions of our function group.

Suppose, then, that $u_{1}$ is not an excellent function of the function group $u_{1}, \dots, u_{r}$. The expression \Folio{195}{Chapter 9}{lie-II-contents}{\PrintNumber{195}{195}}
\[
\sum_{\kappa=1}^r (u_{1} u_{\kappa}) \frac{\partial F(u_{1}, \dots, u_{r})}{\partial u_{\kappa}} = \sum_{\kappa=1}^r w_{1\kappa}(u_{1}, \dots, u_{r}) \frac{\partial F}{\partial u_{\kappa}}
\]
then fails to vanish identically for some $F$, so
\[
\sum_{\kappa=1}^r w_{1\kappa}(u_{1}, \dots, u_{r}) \frac{\partial F}{\partial u_{\kappa}} = 1
\]
is a linear partial differential equation in the variables $u_{1}, \dots, u_{r}$ with the property that for its solutions $F(u_{1}, \dots, u_{r})$ the expression $(u_{1} F)$ is identically equal to $1$. Thus we have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{9}{1}\textit{If $u_{1}$ is not an excellent function of the $r$-term function group $u_{1}, \dots, u_{r}$ in the variables $x_{1}, \dots, x_{n},\allowbreak{} p_{1}, \dots, p_{n}$, there are always functions $F(u_{1}, \dots, u_{r})$ in this group that satisfy the equation $(u_{1} F) = 1$ identically.}

Suppose we have found one such function $F$. It is obviously independent of $u_{1}$ and can therefore be taken as $u_{2}$, so from now on we can assume that the identity
\[
(u_{1} u_{2})_{xp} \equiv 1
\]
holds.

Now we look for all functions of the group $u_{1}, \dots, u_{r}$ that are in involution with both $u_{1}$ and $u_{2}$, that is, all functions $f(u_{1}, \dots, u_{r})$ that identically satisfy the two linear partial differential equations
\hypertarget{lie-tg-II-en-Kap-9-Eq-3}{}
\begin{equation}
\tag{3}
\left\{
\begin{aligned}
(u_{1} f)_{xp} = \frac{\partial f}{\partial u_{2}} &+ w_{13}(u) \frac{\partial f}{\partial u_{3}} + \cdots + w_{1r}(u) \frac{\partial f}{\partial u_{r}} = A_{1}(f) = 0 \\
(u_{2} f)_{xp} = -\frac{\partial f}{\partial u_{1}} &+ w_{23}(u) \frac{\partial f}{\partial u_{3}} + \cdots + w_{2r}(u) \frac{\partial f}{\partial u_{r}} = A_{2}(f) = 0
\end{aligned}
\right.
\end{equation}
in the variables $u_{1}, \dots, u_{r}$.

The two equations \hyperlink{lie-tg-II-en-Kap-9-Eq-3}{(3)} are obviously independent of one another. Moreover, the Jacobi identity gives
\begin{align*}
A_{1}(A_{2}(f)) - A_{2}(A_{1}(f)) &\equiv (u_{1}(u_{2} f)) - (u_{2}(u_{1} f)) \\
&\equiv ((u_{1} u_{2}) f) \equiv (1, f) \\
&\equiv 0.
\end{align*}
Consequently, they form a two-term complete system in the $r$ variables $u_{1}, \dots, u_{r}$ and have exactly $r - 2$ independent solutions $u'_{1}, \dots, u'_{r-2}$ in common.

These $r - 2$ solutions $u'_{1}, \dots, u'_{r-2}$, considered as functions of \Folio{196}{Chapter 9}{lie-II-contents}{\PrintNumber{196}{196}} $x_1, \dots, x_n$, $p_1, \dots, p_n$, determine an $(r - 2)$-term function group contained as a subgroup in the function group $u_1, \dots, u_r$. Indeed, it follows from Poisson's theorem (see \hyperlink{lie-tg-II-en-S-173}{p.~173}) that not only $u_1', \dots, u_{r-2}'$ but also all $(u_i' u_\kappa')_{xp}$ are in involution with both $u_1$ and $u_2$. Now each $(u_i' u_\kappa')_{xp}$ depends from the outset only on $u_1, \dots, u_r$, so it must satisfy the two differential equations \hyperlink{lie-tg-II-en-Kap-9-Eq-3}{(3)} in the variables $u_1, \dots, u_r$ and therefore be a function of $u_1', \dots, u_{r-2}'$ alone.

Finally, it is also easy to see that the $r$ functions $u_1$, $u_2$, $u_1', \dots, u_{r-2}'$ cannot be connected by a relation. For if they were, the relation would have to contain $u_1$ or $u_2$ and could therefore be put in either the form
\[
u_1 - \varphi(u_2, \, u_1', \dots, u_{r-2}') = 0
\]
or the form
\[
u_2 - \psi(u_1, \, u_1', \dots, u_{r-2}') = 0.
\]
But in both cases we reach a contradiction: in the first we would get
\[
(u_1 u_2)_{xp} = 1 \equiv (\varphi u_2)_{xp} \equiv 0,
\]
and similarly in the second.

We can therefore state the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{9}{2}\textit{If $u_1, \dots, u_r$ is an $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ and the relation $(u_1 u_2) = 1$ holds, then the equations}
\begin{align*}
(u_1 f) = \frac{\partial f}{\partial u_2} &+ (u_1 u_3) \frac{\partial f}{\partial u_3} + \cdots + (u_1 u_r) \frac{\partial f}{\partial u_r} = 0 \\
(u_2 f) = - \frac{\partial f}{\partial u_1} &+ (u_2 u_3) \frac{\partial f}{\partial u_3} + \cdots + (u_2 u_r) \frac{\partial f}{\partial u_r} = 0
\end{align*}
\textit{in the variables $u_1, \dots, u_r$ form a two-term complete system with $r - 2$ independent solutions $u_1', \dots, u_{r-2}'$. These solutions, considered as functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$, determine an $(r - 2)$-term subgroup of the function group $u_1, \dots, u_r$; moreover, they are independent of $u_1$, $u_2$, so that $u_1$, $u_2$, $u_1', \dots, u_{r-2}'$ is a form of the $r$-term group $u_1, \dots, u_r$.}

We can also arrive at a proof of this proposition as follows.

Let $u_1, \dots, u_r$ be an $r$-term function group for which the relation $(u_1 u_2) = 1$ holds, and let $v_1, \dots, v_{2n-r}$ be independent functions of the corresponding $(2n - r)$-term polar group. Then $u_1$, $u_2$, $v_1, \dots, v_{2n-r}$ are not connected by a relation. For if there were a \Folio{197}{Chapter 9}{lie-II-contents}{\PrintNumber{197}{197}} relation of the form $u_1 = \chi(u_2,\allowbreak{} \,\allowbreak{} v_1, \dots, v_{2n-r})$, we would get the impossible equation $(u_1 u_2) = 1 = (\chi u_2) = 0$. Consequently, the functions $u_1$, $u_2$, $v_1, \dots, v_{2n-r}$ determine a $(2n - r + 2)$-term function group, whose polar group is $(r - 2)$-term and is obviously contained in the function group $u_1, \dots, u_r$. If $u_1', \dots, u_{r-2}'$ are independent functions of this polar group, we see exactly as above that $u_1$, $u_2$, $u_1', \dots, u_{r-2}'$ are independent of one another and so are a form of the $r$-term function group $u_1, \dots, u_r$.

By applying \hyperlink{lie-tg-II-en-Kap-9-Satz-2}{Proposition~2} several times one after the other, we readily arrive at the canonical form of the $r$-term group $u_1, \dots, u_r$ announced on \hyperlink{lie-tg-II-en-S-194}{p.~194}.

If $u_1', \dots, u_{r-2}'$ have the meaning explained in \hyperlink{lie-tg-II-en-Kap-9-Satz-2}{Proposition~2}, then
\[
u_1, \; u_2, \; u_1', \dots, u_{r-2}'
\]
is a new form of the $r$-term function group $u_1, \dots, u_r$; the relations
\begin{gather*}
(u_1 u_2) = 1, \quad (u_1 u_\kappa') = (u_2 u_\kappa') = 0 \\
\range{\kappa = 1 \cdots r - 2}
\end{gather*}
hold, while $u_1', \dots, u_{r-2}'$ in turn determine an $(r - 2)$-term function group.

We now treat the function group $u_1', \dots, u_{r-2}'$ just as we treated the original group $u_1, \dots, u_r$ above. Thus if $u_1', \dots, u_{r-2}'$ do not form an $(r - 2)$-term involution system, we choose any function of the group $u_1', \dots, u_{r-2}'$ that is not excellent (let us call it $u_3$), we find any function $u_4$ of $u_1', \dots, u_{r-2}'$ related to $u_3$ by $(u_3 u_4) = 1$, and finally we look for $r - 4$ independent functions $u_1'', \dots, u_{r-4}''$ of the $u'$ that are in involution with both $u_3$ and $u_4$. Then $u_1'', \dots, u_{r-4}''$ in turn determine an $(r - 4)$-term function group; at the same time, $u_3$, $u_4$, $u_1'', \dots, u_{r-4}''$ is a new form of the $(r - 2)$-term group $u_1', \dots, u_{r-2}'$, and finally
\[
u_1, \; u_2, \; u_3, \; u_4, \; u_1'', \dots, u_{r-4}''
\]
is a new form of the $r$-term group $u_1, \dots, u_r$.

If $u_1'', \dots, u_{r-4}''$ do not form an involution system, we can treat the group they determine just as we have treated the group $u_1', \dots, u_{r-2}'$, and so on. We continue in this way and finally arrive at an $(r - 2m)$-term involution system $u_1^{(m)}, \dots, u_{r-2m}^{(m)}$, which, by \hyperlink{lie-tg-II-en-Kap-8-Satz-3}{Proposition~3}, \hyperlink{lie-tg-II-en-S-185}{p.~185}, cannot happen before $r - 2m \leqslant n$.

\leavevmode \Folio{198}{Chapter 9}{lie-II-contents}{\PrintNumber{198}{198}} We state these results as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{9}{3}\textit{An $r$-term function group $u_1, \dots, u_r$ in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ can always be put in a form}
\begin{gather*}
P_1, \; X_1, \; P_2, \; X_2, \dots, P_m, \; X_m, \; X_{m+1}, \dots, X_{m+q} \\
\range{n \geqslant q = r - 2m; \; m + q \leqslant r; \; m \geqslant 0}
\end{gather*}
\textit{such that each $(P_i X_i)$ has the value $1$, while all the other expressions $(P_i P_\kappa)$, $(P_i X_\kappa)$, $(X_i X_\kappa)$ vanish identically.}

It is the form given in this proposition that we call a \textit{canonical form}\deutsch{kanonische Form} of the function group in question. For short, we sometimes call groups given in canonical form \textit{canonical groups}.

The argument that led to the canonical form shows that the individual functions $P$ and $X$ in the canonical form of a given function group are by no means completely determined, so that every function group can be put in canonical form in infinitely many ways. We will soon see, however, that the numbers $q$ and $m$ have the same values for all the canonical forms a function group can take.

When a function group is given in canonical form
\[
P_1, \dots, P_m, \; X_1, \dots, X_{m+q},
\]
its excellent functions can be given at once.

For if $\Pi(P_1, \dots, P_m,\allowbreak{} \; X_1, \dots, X_{m+q})$ is any function of the group, then the relations
\begin{gather*}
(P_i \Pi) = \frac{\partial \Pi}{\partial X_i}, \quad (X_i \Pi) = - \frac{\partial \Pi}{\partial P_i} \range{i = 1 \cdots m} \\
(X_{m+1} \Pi) = \cdots = (X_{m+q} \Pi) = 0
\end{gather*}
hold. Thus, for $\Pi$ to be an \textit{excellent} function, it cannot contain $X_1, \dots, X_m$, $P_1, \dots, P_m$, but can depend only on $X_{m+1}, \dots, X_{m+q}$. On the other hand, every function of $X_{m+1}, \dots, X_{m+q}$ is an excellent function of the group, which thus \textit{contains exactly $q$ independent excellent functions}.

It follows first of all that \textit{the numbers $q$ and $m$ have the same values for all canonical forms $P_1, \dots, P_m$, $X_1, \dots, X_m, \dots, X_{m+q}$ of a given function group}.

Our group is $(2m + q)$-term and, as we have just seen, contains exactly $q$ independent excellent functions. We can therefore conclude that the difference between the number of terms of a \Folio{199}{Chapter 9}{lie-II-contents}{\PrintNumber{199}{199}} function group and the number of its independent excellent functions is always even.

A $(2s + 1)$-term function group therefore always contains an odd number, and a $2s$-term one an even number, of independent excellent functions.

If an $r$-term function group is given in the noncanonical form $u_1, \dots, u_r$, then by \hyperlink{lie-tg-II-en-S-191}{p.~191} we can find the number $q$ of its independent excellent functions without integration. The number $r - q$ is then even by what we have just shown, say equal to $2m$. So we can say in advance that every canonical form of the group must have the following form:
\begin{gather*}
P_1, \; X_1, \; P_2, \; X_2, \dots, P_m, \; X_m, \; X_{m+1}, \dots, X_{m+q} \\
(P_i P_\kappa) = (P_i X_\kappa) = (X_i X_\kappa) \equiv 0 \range{i \neq \kappa}, \quad (P_i X_i) \equiv 1.
\end{gather*}
But actually finding such a canonical form, that is, finding such a system of functions $P_1, \dots, P_m$, $X_1, \dots, X_{m+q}$, in general requires integration.

Now suppose we are simply given $2m + q$ functions
\[
P_1, \dots, P_m, \; X_1, \dots, X_{m+q}
\]
of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ that satisfy the canonical relations
\[
(P_i P_\kappa) = (P_i X_\kappa) = (X_i X_\kappa) = 0 \range{i \neq \kappa}, \quad (P_i X_i) = 1.
\]

If these $2m + q$ functions were connected by a relation involving one of the $2m$ functions $P_1, \dots, P_m$, $X_1, \dots, X_m$, say $P_1$, then we would have
\[
P_1 \equiv \Phi(P_2, \dots, P_m, \; X_1, \dots, X_{m+q}),
\]
and it would follow that
\[
(P_1 X_1) \equiv 1 \equiv (\Phi X_1) \equiv 0.
\]
This is a contradiction, so a relation among the functions $P_1, \dots, X_{m+q}$ can at most involve the functions $X_{m+1}, \dots, X_{m+q}$. This gives us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{9}{4}\textit{If the $2m + q$ functions $P_1, \dots, P_m$, $X_1, \dots, X_{m+q}$ of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ satisfy the canonical relations}
\[
(P_i P_\kappa) = (P_i X_\kappa) = (X_i X_\kappa) = 0 \range{i \neq \kappa}, \quad (P_i X_i) = 1,
\]
\textit{then they are independent of one another if and only if the $q$ functions $X_{m+1}, \dots, X_{m+q}$ are; if this condition is met, $P_1, \dots, P_m$, $X_1, \dots, X_{m+q}$ determine a $(2m + q)$-term function group that is already in canonical form.}

\leavevmode \Folio{200}{Chapter 9}{lie-II-contents}{\PrintNumber{200}{200}} Let us now sum up once more, briefly, what we have found so far in this paragraph:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{23}\textit{Every function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ can be put in the canonical form}
\[
P_1, \dots, P_m, \; X_1, \dots, X_{m+q},
\]
\textit{where the $P$ and $X$ are connected by the relations}
\[
(P_i X_i) = 1, \quad (P_i P_\kappa) = (P_i X_\kappa) = (X_i X_\kappa) = 0. \Sic{2-K064} \]
\textit{Here $2m + q$ is the number of terms of the function group and $q$ the number of independent excellent functions, so the difference between these two numbers is always even. Finally, $X_{m+1}, \dots, X_{m+q}$ are independent excellent functions of the group, and the most general excellent function is an arbitrary function of $X_{m+1}, \dots, X_{m+q}$.}\EDNote{fn62}{200}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, March 1873.}

\begin{kleindruck}

We add here a generalization of \hyperlink{lie-tg-II-en-Kap-9-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-196}{p.~196}.

Let
\[
u_1, \dots, u_m, \; u_{m+1}, \dots, u_r
\]
be an $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, and further let $u_1, \dots, u_m$ be an $m$-term subgroup, but one containing no excellent function, so that the determinant
\[
\Delta = \sum \pm (u_1 u_1) \cdots (u_m u_m)
\]
does not vanish identically. Now take $U$ to be a function of $u_1, \dots, u_r$ and form the $m$ linear partial differential equations
\begin{gather*}
(u_1 U) = (u_1 u_1) \frac{\partial U}{\partial u_1} + \cdots + (u_1 u_r) \frac{\partial U}{\partial u_r} = 0 \\
. \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \quad . \\
(u_m U) = (u_m u_1) \frac{\partial U}{\partial u_1} + \cdots + (u_m u_r) \frac{\partial U}{\partial u_r} = 0
\end{gather*}
in the variables $u_1, \dots, u_r$. It is easy to see that these equations are independent of one another and form an $m$-term complete system with exactly $r - m$ independent solutions $\mathfrak{u}_1, \dots, \mathfrak{u}_{r-m}$. These solutions $\mathfrak{u}_1, \dots, \mathfrak{u}_{r-m}$ obviously determine an $(r - m)$-term function group, also contained as a subgroup in the $r$-term group $u_1, \dots, u_r$. On the other hand, they are independent of $u_1, \dots, u_m$, for if there were a relation between $u_1, \dots, u_m$, $\mathfrak{u}_1, \dots, \mathfrak{u}_{r-m}$, it would have to be solvable with respect to one of the functions $u_1, \dots, u_m$, say $u_1$. We would therefore have

\end{kleindruck}

\leavevmode \Folio{201}{Chapter 9}{lie-II-contents}{\PrintNumber{201}{201}}
\[
u_1 - \Psi(u_2, \dots, u_m, \, \mathfrak{u}_1, \dots, \mathfrak{u}_{r-m}) \equiv 0 \,;
\]
but from this we would get $m$ identities of the form
\begin{gather*}
(u_1 u_\mu) - \frac{\partial \Psi}{\partial u_2} (u_2 u_\mu) - \cdots - \frac{\partial \Psi}{\partial u_m} (u_m u_\mu) = 0 \\
\range{\mu = 1 \cdots m},
\end{gather*}
which cannot hold because the determinant $\Delta$ is nonzero.

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{9}{5}\textit{If the $r$-term function group $u_1, \dots, u_r$ in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ contains an $m$-term subgroup $u_1, \dots, u_m$ that has no excellent function, then it contains exactly $r - m$ independent functions $\mathfrak{u}_1, \dots, \mathfrak{u}_{r-m}$ that are in involution with all $m$ functions $u_1, \dots, u_m$. These functions $\mathfrak{u}_1, \dots, \mathfrak{u}_{r-m}$ in turn determine an $(r - m)$-term subgroup of the $r$-term group, and are moreover independent of $u_1, \dots, u_m$, so that $u_1, \dots, u_m$, $\mathfrak{u}_1, \dots, \mathfrak{u}_{r-m}$ is a form of the group $u_1, \dots, u_r$.}

\hyperlink{lie-tg-II-en-Kap-9-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-196}{p.~196}, is a special case of this proposition; we get it by adding the two assumptions $m = 2$ and $(u_1 u_2) = 1$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{52}

Given a canonical function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ whose number of terms is less than $2n$, we can always give larger canonical groups that embrace it. In particular, we can always find such a $2n$-term group.

First, let
\hypertarget{lie-tg-II-en-Kap-9-Eq-A}{}
\begin{equation}
\tag{A}
P_1, \dots, P_m, \; X_1, \dots, X_{m+q}
\end{equation}
be a canonical $(2m + q)$-term group with $q > 0$ independent excellent functions. We drop one of the $q$ excellent functions $X_{m+1}, \dots, X_{m+q}$, say $X_{m+1}$, and thus get the group
\hypertarget{lie-tg-II-en-Kap-9-Eq-B}{}
\begin{equation}
\tag{B}
P_1, \dots, P_m, \; X_1, \dots, X_m, \; X_{m+2}, \dots, X_{m+q}.
\end{equation}
The polar group of this last group contains $X_{m+1}$ and can therefore be put in the form
\hypertarget{lie-tg-II-en-Kap-9-Eq-C}{}
\begin{equation}
\tag{C}
X_{m+1}, \; U_1, \; U_2, \dots.
\end{equation}
Now since $X_{m+1}$ does not belong to group \hyperlink{lie-tg-II-en-Kap-9-Eq-B}{(B)}, it is not an excellent function of group \hyperlink{lie-tg-II-en-Kap-9-Eq-C}{(C)}, so (cf. \hyperlink{lie-tg-II-en-Kap-9-Satz-1}{Proposition~1}, \hyperlink{lie-tg-II-en-S-195}{p.~195}) there is certainly a function $P_{m+1}$ in group \hyperlink{lie-tg-II-en-Kap-9-Eq-C}{(C)} that satisfies the equation $(P_{m+1} X_{m+1}) = 1$. Since this $P_{m+1}$ is in involution with every function of group \hyperlink{lie-tg-II-en-Kap-9-Eq-B}{(B)}, the $2m + q + 1$ functions
\hypertarget{lie-tg-II-en-Kap-9-Eq-D}{}
\begin{equation}
\tag{D}
P_1, \dots, P_{m+1}, \; X_1, \dots, X_{m+q}
\end{equation}
\Folio{202}{Chapter 9}{lie-II-contents}{\PrintNumber{202}{202}} satisfy the canonical relations and are independent of one another by \hyperlink{lie-tg-II-en-Kap-9-Satz-4}{Proposition~4}, \hyperlink{lie-tg-II-en-S-199}{p.~199}, because $X_{m+2}, \dots, X_{m+q}$ are independent of one another. Consequently, functions \hyperlink{lie-tg-II-en-Kap-9-Eq-D}{(D)} determine a $(2m + q + 1)$-term group that embraces the original group \hyperlink{lie-tg-II-en-Kap-9-Eq-A}{(A)} and is likewise already in canonical form.

By repeating the argument we have just made, we finally arrive at a canonical group of the form
\[
P_1, \dots, P_{m+q}, \; X_1, \dots, X_{m+q},
\]
that is, a group with no excellent functions. Thus, given a canonical group with excellent functions in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, we can always give a canonical group without excellent functions in which the given group is contained as a subgroup.

We can now restrict ourselves, then, to the case where we are given a canonical group with no excellent functions, say the $2m$-term group
\hypertarget{lie-tg-II-en-Kap-9-Eq-E}{}
\begin{equation}
\tag{E}
P_1, \dots, P_m, \; X_1, \dots, X_m,
\end{equation}
and look for larger canonical groups that embrace this $2m$-term group.

We get a $(2m + 1)$-term group of this kind, and specifically one with \textit{one} excellent function, if we add to the given group an arbitrary function $X_{m+1}$ of its polar group. By adding a function $P_{m+1}$ in the way explained above, we can make from this $(2m + 1)$-term group
\[
P_1, \dots, P_m, \; X_1, \dots, X_{m+1}
\]
a canonical $(2m + 2)$-term group
\[
P_1, \dots, P_{m+1}, \; X_1, \dots, X_{m+1}
\]
with no excellent functions. Repeating this procedure several times, we finally get a canonical $2n$-term group of the required kind. The quickest way to such a group, though, is to add to the given group \hyperlink{lie-tg-II-en-Kap-9-Eq-E}{(E)} its entire $2(n - m)$-term polar group at once in canonical form
\[
P_{m+1}, \dots, P_n, \; X_{m+1}, \dots, X_n.
\]
The canonical $2n$-term group then reads
\[
P_1, \dots, P_n, \; X_1, \dots, X_n .
\]

Thus we have the following proposition:

\par\Needspace{4\baselineskip}
\Folio{203}{Chapter 9}{lie-II-contents}{\PrintNumber{203}{203}} \LieSatz{lie-tg-II-en}{9}{6}\textit{If $P_1, \dots, P_m$, $X_1, \dots, X_{m+q}$ is a canonical $(2m + q)$-term function group in the $2n$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, then there are always further functions $P_{m+1}, \dots, P_n$, $X_{m+q+1}, \dots, X_n$ such that}
\[
P_1, \dots, P_n, \; X_1, \dots, X_n
\]
\textit{determine a canonical $2n$-term function group.}

The functions $P_1, \dots, P_n$, $X_1, \dots, X_n$ defined in this proposition satisfy the canonical relations
\begin{gather*}
(P_i X_i) = 1, \; (P_i P_\kappa) = (P_i X_\kappa) = (X_i X_\kappa) = 0 \\
\range{i, \kappa = 1 \cdots n}.
\end{gather*}
By \hyperlink{lie-tg-II-en-Thm-13}{Theorem~13}, \hyperlink{lie-tg-II-en-S-130}{p.~130}, there is therefore a function $\Omega$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ such that the equations
\begin{gather*}
z' = z + \Omega(x, p), \; x_i' = X_i(x, p), \; p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
determine a contact transformation.

We will use this observation right away. Together with the preceding propositions, it settles the main problem in the theory of function groups: it lets us decide under what conditions two given $r$-term function groups can be transferred to each other by contact transformations of the form \hyperlink{lie-tg-II-en-Kap-9-Eq-2}{(2)}.

Suppose, then, that we are given two $r$-term function groups, one $u_1, \dots, u_r$ in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, the other $w_1, \dots, w_r$ in the variables $y_1, \dots, y_n$, $q_1, \dots, q_n$, and ask how to tell whether there is a contact transformation of the form
\hypertarget{lie-tg-II-en-Kap-9-Eq-4}{}
\begin{gather}
\mathfrak{z} = z + \Phi(x, p), \; y_i = \Upsilon_i(x, p), \; q_i = K_i(x, p) \tag{4} \\
\range{i = 1 \cdots n} \notag
\end{gather}
that transfers the group $u_1, \dots, u_r$ to the group $w_1, \dots, w_r$, so that under the contact transformation in question the $r$ functions $u_1, \dots, u_r$ of the $x$, $p$ go over into functions of the $y$, $q$ expressible in terms of $w_1, \dots, w_r$ alone.

For a contact transformation \hyperlink{lie-tg-II-en-Kap-9-Eq-4}{(4)} to transfer one to the other as required, the two function groups $u_1, \dots, u_r$ and $w_1, \dots, w_r$ must contain the same number of independent excellent functions. But this necessary condition is also sufficient.

Indeed, suppose each of the two groups contains exactly $q$ independent excellent functions. Then the group $u_1, \dots, u_r$ can be put in a canonical form \Folio{204}{Chapter 9}{lie-II-contents}{\PrintNumber{204}{204}}
\[
P_1, \dots, P_m, \; X_1, \dots, X_{m+q} \range{2m + q = r},
\]
and the group $w_1, \dots, w_r$ in turn in a canonical form
\[
Q_1, \dots, Q_m, \; Y_1, \dots, Y_{m+q} .
\]
Further, by \hyperlink{lie-tg-II-en-Kap-9-Satz-6}{Proposition~6}, \hyperlink{lie-tg-II-en-S-203}{p.~203}, we can find functions $P$, $X$ of the $x$, $p$ and $Q$, $Y$ of the $y$, $q$ such that
\[
P_1, \dots, P_n, \; X_1, \dots, X_n \quad \text{and} \quad Q_1, \dots, Q_n, \; Y_1, \dots, Y_n
\]
are also canonical groups. Finally, we can find a function $\Omega$ of the $x$, $p$ and a function $O$ of the $y$, $q$ such that the equations
\begin{gather*}
z' = z + \Omega(x, p), \; x_i' = X_i(x, p), \; p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
and the equations
\begin{gather*}
\mathfrak{z}' = \mathfrak{z} + O(y, q), \; y_i' = Y_i(y, q), \; q_i' = Q_i(y, q) \\
\range{i = 1 \cdots n}
\end{gather*}
each represent a contact transformation. But then, by \hyperlink{lie-tg-II-en-S-132}{p.~132}, the equations
\begin{gather*}
\mathfrak{z} + O(y, q) = z + \Omega(x, p), \; Y_i(y, q) = X_i(x, p), \; Q_i(y, q) = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
also determine a contact transformation, and one that takes the form \hyperlink{lie-tg-II-en-Kap-9-Eq-4}{(4)} when solved with respect to $\mathfrak{z}$, $y$, $q$. This contact transformation transfers $P_1, \dots, P_m$, $X_1, \dots, X_{m+q}$ to the corresponding $Q_1, \dots, Q_m$, $Y_1, \dots, Y_{m+q}$ and therefore transfers the function group $u_1, \dots, u_r$ to the group $w_1, \dots, w_r$\Sic{2-K067}. This proves our claim and gives us the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{24}\textit{An $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ can be transferred by a contact transformation of the form}
\begin{gather*}
z' = z + \Omega(x, p), \; x_i' = X_i(x, p), \; p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{to another $r$-term group in the $x$, $p$ if and only if the two function groups contain the same number of independent excellent functions.}\EDNote{fn63}{204}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, Dec. 1872 and March 1873; Math. Ann. vol.~VIII.}

From this we also get the following at once:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{25}\textit{A function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ has only two properties\EDMark{fn63}{*)} that are preserved under all contact transformations of the form} \Folio{205}{Chapter 9}{lie-II-contents}{\PrintNumber{205}{205}}
\begin{gather}
z' = z + \Omega(x, p), \; x_i' = X_i(x, p), \; p_i' = P_i(x, p) \tag{2} \\
\range{i = 1 \cdots n} \notag.
\end{gather}
\textit{The first is its number of terms, the second the number of independent excellent functions the group contains.}

We will count two $r$-term function groups in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ as belonging to the same \textit{type of function groups}\deutsch{Typus von Functionengruppen} whenever one can be transferred to the other by a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-9-Eq-2}{(2)}; on the other hand, we will count them as belonging to different types if no such transformation is possible. By this definition, applying all contact transformations of the form \hyperlink{lie-tg-II-en-Kap-9-Eq-2}{(2)} to a group of the type in question gives us the totality of all $r$-term function groups belonging to one and the same type.

The question now arises: How many different types of $r$-term function groups are there in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$?

\hyperlink{lie-tg-II-en-Thm-24}{Theorem~24} gives the answer at once. Clearly, two $r$-term function groups belong to the same type if and only if both contain the same number, say $q$, of independent excellent functions. There are therefore as many different types of $r$-term function groups as there are different values the number $q$ can take. Here we should note that we must have $q \leqslant r$ and $\leqslant 2n - r$\Sic{2-K068}, and that $r - q$ is always even. We thus see that the number of types in question is finite and $\leqslant r$. And since the number $r$ itself cannot be greater than $2n$, it is also clear that altogether there are only finitely many types of function groups in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$.

If $u_1, \dots, u_r$ is an $r$-term function group with the canonical form
\[
P_1, \dots, P_m, \; X_1, \dots, X_{m+q},
\]
and if $P_{m+1}, \dots, P_n$, $X_{m+q+1}, \dots, X_n$ are functions such that $P_1, \dots, P_n$, $X_1, \dots, X_n$ determine a canonical $2n$-term function group, it is often advisable to introduce the $P$, $X$ as new variables in place of the $p$, $x$ by means of a contact transformation of the form
\begin{gather*}
z' = z + \Omega(x, p), \; x_i' = X_i(x, p), \; p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}.
\end{gather*}
We call these new variables \textit{canonical variables}\deutsch{kanonische Veränderliche}.

\leavevmode \Folio{206}{Chapter 9}{lie-II-contents}{\PrintNumber{206}{206}} On \hyperlink{lie-tg-II-en-S-198}{p.~198} we saw that every $r$-term function group $u_1, \dots, u_r$ in $x_1, \dots, x_n$, $p_1, \dots, p_n$ can be put in canonical form in infinitely many ways.

Let
\[
P_1, \dots, P_m,\ X_1, \dots, X_{m+q} \range{2m + q = r}
\]
and
\[
\mathfrak{P}_1, \dots, \mathfrak{P}_m,\ \mathfrak{X}_1, \dots, \mathfrak{X}_{m+q} \range{2m + q = r}
\]
be two different canonical forms of the same $r$-term function group $u_1, \dots, u_r$, the first written in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, the second in $x_1', \dots, x_n'$, $p_1', \dots, p_n'$. Recalling the argument we used in proving \hyperlink{lie-tg-II-en-Thm-24}{Theorem~24}, \hyperlink{lie-tg-II-en-S-204}{p.~204}, we see that there is a contact transformation of the form
\[
z' = z + \Omega(x, p),\ x_i' = Y_i(x, p),\ p_i' = K_i(x, p) \range{i = 1 \cdots n}
\]
that transfers each $P_i$ to the corresponding $\mathfrak{P}_i$ and each $X_\kappa$ to the corresponding $\mathfrak{X}_\kappa$. Under this contact transformation, every function of $u_1, \dots, u_r$ obviously goes over into a function of $u_1, \dots, u_r$ again; in other words, the function group goes over into itself. Thus:

\textit{Given two different canonical forms of an $r$-term function group $u_1, \dots, u_r$ in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, there is always a contact transformation of the form} \hyperlink{lie-tg-II-en-Kap-9-Eq-2}{(2)} \textit{that leaves the group $u_1, \dots, u_r$ invariant and transfers one canonical form to the other.}

To close, let us state the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{9}{7}\textit{Given an $r$-term function group and a subgroup of it in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, we can always give a canonical form\Sic{2-R3.7} of the $r$-term group in which the subgroup also appears in canonical form.}

We omit the proof, which presents no difficulty at all.\EDNote{fn64}{206}{*)}{Lie, Math. Ann. vol.~VIII, p.~262 f.}

\begin{center}\rule{2cm}{0.4pt}\end{center}

\par\Needspace{10\baselineskip}
\Folio{207}{Chapter 10}{lie-II-contents}{\PrintNumber{207}{207}}

\LieKapitel{lie-tg-II-en}{10}{Solution of a General Transformation Problem.}{Chapter 10. Solution of a General Transformation Problem.}

We return to the general problem that led us to the concept of a ``function group'' when we first tackled it (\hyperlink{lie-tg-II-en-Kap-8}{Chap.~8}, \hyperlink{lie-tg-II-en-S-178}{pp.~178} ff.). Now that we have developed the theory of function groups, we will have no difficulty solving the problem.

The problem at hand can be stated as follows:

We are given $r$ functions $U_1, \dots, U_r$ in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ and $r$ functions $V_1, \dots, V_r$ in the variables $y_1, \dots, y_n$, $q_1, \dots, q_n$. We are to give the conditions under which there is a contact transformation of the form
\hypertarget{lie-tg-II-en-Kap-10-Eq-1}{}
\begin{equation}\tag{1}
\mathfrak{z} = z + \Omega(x, p),\ y_i = \Pi_i(x, p),\ q_i = K_i(x, p) \range{i = 1 \cdots n}
\end{equation}
that transfers $U_1, \dots, U_r$ to $V_1, \dots, V_r$, respectively.

We will first solve this problem in a special case, and then in full generality.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{53}

We begin by restricting ourselves to the special case in which the functions $U_1, \dots, U_r$ are independent of one another and satisfy relations of the form
\hypertarget{lie-tg-II-en-Kap-10-Eq-2}{}
\begin{equation}\tag{2}
(U_i U_\kappa) = \Omega_{i\kappa}(U_1, \dots, U_r) \range{i, \kappa = 1 \cdots r}
\end{equation}
in pairs. In other words, $U_1, \dots, U_r$ are to determine an $r$-term function group.

If under these assumptions there is to be a contact transformation \hyperlink{lie-tg-II-en-Kap-10-Eq-1}{(1)} that transfers $U_1, \dots, U_r$ to $V_1, \dots, V_r$, respectively, then of course $V_1, \dots, V_r$ must first of all be independent of one another as well. Further, we saw earlier (\hyperlink{lie-tg-II-en-Kap-8}{Chap.~8}, \hyperlink{lie-tg-II-en-S-182}{p.~182}) that under every contact transformation \hyperlink{lie-tg-II-en-Kap-10-Eq-1}{(1)} transferring $U_1, \dots, U_r$ to $V_1, \dots, V_r$, equations \hyperlink{lie-tg-II-en-Kap-10-Eq-2}{(2)} take the form
\hypertarget{lie-tg-II-en-Kap-10-Eq-2p}{}
\begin{equation}\tag{2$'$}
(V_i V_\kappa)_{yq} = \Omega_{i\kappa}(V_1, \dots, V_r) \range{i, \kappa = 1 \cdots r}.
\end{equation}
Thus the $r$ independent functions $V_1, \dots, V_r$ must in turn determine an \Folio{208}{Chapter 10}{lie-II-contents}{\PrintNumber{208}{208}} $r$-term function group, and in such a way that each $(V_i V_\kappa)_{yq}$ is expressed in terms of $V_1, \dots, V_r$ in just the same way as $(U_i U_\kappa)_{xp}$ is in terms of $U_1, \dots, U_r$.

We have thus found certain conditions that must hold if there is to be a contact transformation \hyperlink{lie-tg-II-en-Kap-10-Eq-1}{(1)} of the required kind; we will show that these necessary conditions are also sufficient.

Suppose the two systems of functions $U_1, \dots, U_r$ and $V_1, \dots, V_r$ meet these conditions; that is, suppose both $U_1, \dots, U_r$ and $V_1, \dots, V_r$ are independent of one another within their respective systems, and that relations \hyperlink{lie-tg-II-en-Kap-10-Eq-2p}{$(2')$} hold along with relations \hyperlink{lie-tg-II-en-Kap-10-Eq-2}{(2)}.

Following the rules of the previous chapter, we can put the group $U_1, \dots, U_r$ in a canonical form
\[
P_1, \dots, P_m,\ X_1, \dots, X_{m+q} \range{2m + q = r}.
\]
Let this canonical form be determined by the $r$ independent relations
\[
X_i = \Phi_i(U_1, \dots, U_r),\ P_\kappa = \Psi_\kappa(U_1, \dots, U_r) \range{i = 1 \cdots m + q;\ \kappa = 1, \dots, m}. \Sic{2-K070} \]
Further, suppose we have computed the $r$ functions
\[
Y_i = \Phi_i(V_1, \dots, V_r),\ Q_\kappa = \Psi_\kappa(V_1, \dots, V_r) \range{i = 1 \cdots m + q;\ \kappa = 1, \dots, m}, \Sic{2-K070} \]
which are of course independent of one another. Under our assumptions the expressions
\[
(Q_i Q_\kappa)_{yq},\ (Q_i Y_\kappa)_{yq},\ (Y_i Y_\kappa)_{yq}
\]
will be exactly the same functions of $V_1, \dots, V_r$ as the corresponding expressions
\[
(P_i P_\kappa)_{xp},\ (P_i X_\kappa)_{xp},\ (X_i X_\kappa)_{xp}
\]
are of $U_1, \dots, U_r$. So if we recall that the $P$ and the $X$ satisfy the canonical relations
\[
(P_i P_\kappa)_{xp} = (P_i X_\kappa)_{xp} = (X_i X_\kappa)_{xp} \equiv 0 \;\;{\scriptstyle(i \neq \kappa)},\quad (P_i X_i)_{xp} \equiv 1,
\]
we see at once that the same canonical relations
\[
(Q_i Q_\kappa)_{yq} = (Q_i Y_\kappa)_{yq} = (Y_i Y_\kappa)_{yq} \equiv 0 \;\;{\scriptstyle(i \neq \kappa)},\quad (Q_i Y_i)_{yq} \equiv 1
\]
hold between the $Q$ and the $Y$. Consequently, the system of $r$ independent functions $Q_1, \dots, Q_m$, $Y_1, \dots, Y_{m+q}$ is a canonical form of the group $V_1, \dots, V_r$.

Now recall the argument on \hyperlink{lie-tg-II-en-S-203}{p.~203} f. It shows that there is a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-10-Eq-1}{(1)} \Folio{209}{Chapter 10}{lie-II-contents}{\PrintNumber{209}{209}} that transfers the functions $X_1, \dots, X_{m+q}$, $P_1, \dots, P_m$\Sic{2-K071} to $Y_1, \dots, Y_{m+q}$, $Q_1, \dots, Q_m$, respectively. It is plain that this contact transformation also transfers $U_1, \dots, U_r$ to $V_1, \dots, V_r$, respectively; at the same time it of course turns the function group determined by $U_1, \dots, U_r$ into the one determined by $V_1, \dots, V_r$.

Thus the following theorem holds:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{26}\textit{If the $r$ independent functions $U_1, \dots, U_r$ of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ determine an $r$-term function group, and the $r$ independent functions $\mathfrak{U}_1, \dots, \mathfrak{U}_r$ of the variables $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ likewise determine an $r$-term function group, then there is a contact transformation}
\hypertarget{lie-tg-II-en-Kap-10-Eq-3}{}
\begin{equation}\tag{3}
z' = z + \Omega(x, p),\ x_i' = X_i(x, p),\ p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
\textit{that transfers $U_1, \dots, U_r$ to $\mathfrak{U}_1, \dots, \mathfrak{U}_r$, respectively, if and only if each $(\mathfrak{U}_i \mathfrak{U}_\kappa)_{x'p'}$ is expressed in terms of $\mathfrak{U}_1, \dots, \mathfrak{U}_r$ in exactly the same way as the corresponding $(U_i U_\kappa)_{xp}$ is expressed in terms of $U_1, \dots, U_r$.}

Thus if the $r$ independent functions $U_1, \dots, U_r$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ determine an $r$-term function group, the fact that the relations
\[
(U_i U_\kappa)_{xp} = \Omega_{i\kappa}(U_1, \dots, U_r) \range{i, \kappa = 1 \cdots r}
\]
hold is the only property of the system of functions $U_1, \dots, U_r$ that remains invariant under all contact transformations of the form \hyperlink{lie-tg-II-en-Kap-10-Eq-3}{(3)}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{54}

Now let us suppose that the two systems of functions $U_1, \dots, U_r$ and $V_1, \dots, V_r$ that we took as given in the introduction to this chapter are entirely arbitrary, and let us investigate under what conditions there is a contact transformation \hyperlink{lie-tg-II-en-Kap-10-Eq-1}{(1)} that transfers $U_1, \dots, U_r$ to $V_1, \dots, V_r$, respectively.

Suppose that among the $r$ functions $U_1, \dots, U_r$ there are exactly $m$ independent ones, say $U_1, \dots, U_m$, while $U_{m+1}, \dots, U_r$ can be expressed as functions of $U_1, \dots, U_m$ alone:
\[
U_{m+\mu} \equiv W_\mu(U_1, \dots, U_m) \range{\mu = 1 \cdots r - m}.
\]
For there to be a contact transformation of the required kind, it is then obviously necessary that $V_1, \dots, V_m$ also be independent of one another and that $V_{m+1}, \dots, V_r$ can be expressed in terms of $V_1, \dots, V_m$ \Folio{210}{Chapter 10}{lie-II-contents}{\PrintNumber{210}{210}} in exactly the same way as $U_{m+1}, \dots, U_r$ were expressed above in terms of $U_1, \dots, U_m$; that is, we must have
\[
V_{m+\mu} \equiv W_\mu(V_1, \dots, V_m) \range{\mu = 1 \cdots r - m}.
\]
If these conditions hold, we need only ask whether there is a contact transformation \hyperlink{lie-tg-II-en-Kap-10-Eq-1}{(1)} that transfers $U_1, \dots, U_m$ to $V_1, \dots, V_m$, respectively, for under such a contact transformation $U_{m+1}, \dots, U_r$ obviously go over into $V_{m+1}, \dots, V_r$ automatically.

We have thus reduced the case where $U_1, \dots, U_r$ are not independent of one another to the case of a system of independent functions. Without loss of generality, then, we can assume from the outset that $U_1, \dots, U_r$ are independent of one another, in which case $V_1, \dots, V_r$ must of course be independent too.

From now on we assume that both $U_1, \dots, U_r$ and $V_1, \dots, V_r$ are independent within their respective systems.

We form all the expressions $(U_i U_\kappa)_{xp}$ and select from among them as many as possible that are independent of $U_1, \dots, U_r$ and of one another; we denote the functions found in this way by $U_{r+1}', \dots, U_{r_1}'$. Next we form all the expressions $(U_i U_\kappa')_{xp}$, $(U_i' U_\kappa')_{xp}$ and select from among them as many as possible that are independent of $U_1, \dots, U_r$, $U_{r+1}', \dots, U_{r_1}'$ and of one another; let us call them $U_{r_1+1}'', \dots, U_{r_2}''$. Likewise, from the expressions $(U_i U_\kappa'')$, $(U_i' U_\kappa'')$, $(U_i'' U_\kappa'')$ we select as many as possible that are independent of $U_1, \dots, U_{r_2}''$ and of one another, and denote them by $U_{r_2+1}''', \dots, U_{r_3}'''$. In the same way we arrive at certain functions $U_{r_3+1}^{(4)}, \dots, U_{r_4}^{(4)}$ that are independent of $U_1, \dots, U_{r_3}'''$ and of one another, and so on.

The integers we have just defined, $r_1$, $r_2, \dots$, satisfy the conditions
\[
r_1 \geqslant r,\ r_2 \geqslant r_1,\ \dots,\ r_{h+1} \geqslant r_h,\ \dots;
\]
but once an equality $r_{h+1} = r_h$ occurs, $r_{h+2}$, $r_{h+3}, \dots$ are obviously all equal to $r_h$ as well. On the other hand, the numbers $r_1$, $r_2, \dots$ are all $\leqslant 2n$, for after all there are no more than $2n$ independent functions of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$. Consequently, there must be a finite integer $l \geqslant 0$ such that for $h < l$ each $r_{h+1}$ is greater than $r_h$, while $r_{l+1}$, $r_{l+2}$, $\cdots$ are all equal to $r_l$.

\leavevmode \Folio{211}{Chapter 10}{lie-II-contents}{\PrintNumber{211}{211}} Suppose we have found this number $l$ and formed all the functions $U'_{r+1}, \dots, U^{(l)}_{r_l}$. Then
\[
U_1, \dots, U_r,\ U'_{r+1}, \dots, U'_{r_1},\ \dots, U^{(l)}_{r_{l-1}+1}, \dots, U^{(l)}_{r_l}
\]
are independent functions with the property that the expressions
\hypertarget{lie-tg-II-en-Kap-10-Eq-4}{}
\begin{equation}\tag{4}
\left\{
\begin{array}{lcccc}
(U_i U_\kappa)_{xp}, & (U_i U'_\kappa)_{xp} & \cdot & \cdot & (U_i U^{(l)}_\kappa)_{xp} \\
 & (U'_i U'_\kappa)_{xp} & \cdot & \cdot & (U'_i U^{(l)}_\kappa)_{xp} \\
 & & \cdot & \cdot & \cdot \\
 & & & & (U^{(l)}_i U^{(l)}_\kappa)_{xp}
\end{array}
\right.
\end{equation}
can all be expressed as functions of $U_1, \dots, U^{(l)}_{r_l}$ alone. In other words, $U_1, \dots, U^{(l)}_{r_l}$ determine an $r_l$-term function group to which all $r$ functions $U_1, \dots, U_r$ belong, and this is obviously the \textit{smallest} such function group.

Now if a contact transformation \hyperlink{lie-tg-II-en-Kap-10-Eq-1}{(1)} is to transfer the functions $U_1, \dots, U_r$ to $V_1, \dots, V_r$, respectively, it must at the same time transfer $U'_{r+1}, \dots, U'_{r_1}$, $U''_{r_1+1}, \dots, U^{(l)}_{r_l}$ to certain functions $V'_{r+1}, \dots, V'_{r_1}$, $V''_{r_1+1}, \dots, V^{(l)}_{r_l}$ of $y_1, \dots, y_n$, $q_1, \dots, q_n$. These functions $V'_{r+1}, \dots$ are completely determined and easy to give. For $U'_{r+1}, \dots, U'_{r_1}$ are certain $r_1 - r$ of the expressions $(U_i U_\kappa)_{xp}$; under the contact transformation in question, however, every $(U_i U_\kappa)_{xp}$ goes over into the corresponding $(V_i V_\kappa)_{yq}$. Consequently, the functions $V'_{r+1}, \dots, V'_{r_1}$ into which $U'_{r+1}, \dots, U'_{r_1}$ go over are simply those $r_1 - r$ of the expressions $(V_i V_\kappa)_{yq}$ that correspond to those $r_1 - r$ of the expressions $(U_i U_\kappa)_{xp}$. Further, $U''_{r_1+1}, \dots, U''_{r_2}$ are certain $r_2 - r_1$ of the expressions $(U_i U'_\kappa)_{xp}$, $(U'_i U'_\kappa)_{xp}$; the functions $V''_{r_1+1}, \dots, V''_{r_2}$ are of course the corresponding $r_2 - r_1$ of the expressions $(V_i V'_\kappa)_{yq}$, $(V'_i V'_\kappa)_{yq}$. The functions $V'''_{r_2+1}, \dots, V^{(l)}_{r_l}$\Sic{2-K072} can be found in exactly the same way.

Once all the functions $V'_{r+1}, \dots, V^{(l)}_{r_l}$ have been computed, we obviously need only ask whether there is a contact transformation \hyperlink{lie-tg-II-en-Kap-10-Eq-1}{(1)} that transfers $U_1, \dots, U_r$, $U'_{r+1}, \dots, U^{(l)}_{r_l}$ to $V_1, \dots, V_r$, $V'_{r+1}, \dots, V^{(l)}_{r_l}$.

This is very easy to check. For since $U_1, \dots, U^{(l)}_{r_l}$ are independent of one another and determine an \Folio{212}{Chapter 10}{lie-II-contents}{\PrintNumber{212}{212}} $r_l$-term function group, a contact transformation of the required kind can exist only if $V_1, \dots, V^{(l)}_{r_l}$ are independent of one another as well and determine an $r_l$-term function group. Finally, by \hyperlink{lie-tg-II-en-Thm-26}{Theorem~26}, \hyperlink{lie-tg-II-en-S-209}{p.~209}, we must add to these conditions the further one that the functions
\hypertarget{lie-tg-II-en-Kap-10-Eq-5}{}
\begin{equation}\tag{5}
\left\{
\begin{array}{lcccc}
(V_i V_\kappa)_{yq}, & (V_i V'_\kappa)_{yq} & \cdot & \cdot & (V_i V^{(l)}_\kappa)_{yq} \\
 & (V'_i V'_\kappa)_{yq} & \cdot & \cdot & (V'_i V^{(l)}_\kappa)_{yq} \\
 & & \cdot & \cdot & \cdot \\
 & & & & (V^{(l)}_i V^{(l)}_\kappa)_{yq}
\end{array}
\right. \Sic{2-K074} \end{equation}
be expressed in terms of $V_1, \dots, V^{(l)}_{r_l}$ in exactly the same way as the corresponding functions \hyperlink{lie-tg-II-en-Kap-10-Eq-4}{(4)} are expressed in terms of $U_1, \dots, U^{(l)}_{r_l}$. This gives us the necessary and sufficient conditions for a contact transformation of the required kind to exist.

The argument of this paragraph gives us first of all the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{27}\textit{If any $r$ functions $U_1, \dots, U_r$ are given in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ and any $r$ functions $\mathfrak{U}_1, \dots, \mathfrak{U}_r$ in the variables $x'_1, \dots, x'_n$, $p'_1, \dots, p'_n$, we can always decide by differentiation and elimination whether there is a contact transformation of the form}
\begin{gather*}
z' = z + \Omega(x, p),\ x'_i = X_i(x, p),\ p'_i = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{that transfers $U_1, \dots, U_r$ to $\mathfrak{U}_1, \dots, \mathfrak{U}_r$, respectively.}\EDNote{fn65}{212}{*)}{Lie, Math. Ann. vol.~VIII.}

The foregoing argument determines, in addition, all the properties of an arbitrary system of functions $U_1(x,\allowbreak{} p), \dots, U_r(x,\allowbreak{} p)$ that remain invariant under all contact transformations of the form \hyperlink{lie-tg-II-en-Kap-10-Eq-3}{(3)}.

\begin{center}\rule{2cm}{0.4pt}\end{center}

\par\Needspace{10\baselineskip}
\Folio{213}{Chapter 11}{lie-II-contents}{\PrintNumber{213}{213}}

\LieKapitel{lie-tg-II-en}{11}{Homogeneous Function Groups and Their Excellent Functions.}{Chapter 11. Homogeneous Function Groups and Their Excellent Functions.}

In this chapter and the next we restrict ourselves to functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that are homogeneous in the $p$, or, to put it more briefly, we consider only \textit{homogeneous} functions. Accordingly, we use only homogeneous contact transformations; otherwise the arguments of this chapter and the next run entirely parallel to those of the preceding three.

\textit{If $H^{(i)}$ and $H^{(\kappa)}$ are homogeneous functions of degrees $i$ and $\kappa$ in the $p$, respectively, then obviously each term of the expression}
\[
\sum_{\nu=1}^n \left( \frac{\partial H^{(i)}}{\partial p_\nu} \frac{\partial H^{(\kappa)}}{\partial x_\nu} - \frac{\partial H^{(i)}}{\partial x_\nu} \frac{\partial H^{(\kappa)}}{\partial p_\nu} \right) = (H^{(i)} H^{(\kappa)})
\]
\textit{is a homogeneous function of degree $i + \kappa - 1$, and hence so is the whole expression $(H^{(i)} H^{(\kappa)})$.} Thus if we take $m$ homogeneous functions $H_1, \dots, H_m$, even if we repeat the bracket operations $(H_i H_\kappa)$, $\mathbf{(}(H_i H_\kappa) H_j\mathbf{)}$ and so on as often as we like, we still get only homogeneous functions. This naturally suggests introducing the concept of a \textit{homogeneous function group}\deutsch{homogene Functionengruppe}.

\textit{An $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ is to be called homogeneous whenever it contains $r$ independent functions that are homogeneous in the $p$.}

It follows immediately from this definition that a homogeneous function group in $x_1, \dots, x_n$, $p_1, \dots, p_n$ again goes over into a homogeneous function group under every homogeneous contact transformation in these variables.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{55}

Let $r$ independent homogeneous functions $H_1, \dots, H_r$ of a homogeneous $r$-term function group be given, each $H_\kappa$ being homogeneous of degree $s_\kappa$, so that the equations
\[
\sum_{i=1}^n p_i \frac{\partial H_\kappa}{\partial p_i} = s_\kappa H_\kappa \range{\kappa = 1 \cdots r}
\]
hold. Then, if $F$ denotes an arbitrary function of the $H$, we find
\[
\sum_{i=1}^n p_i \frac{\partial F}{\partial p_i} = \sum_{\kappa=1}^r \frac{\partial F}{\partial H_\kappa} \sum_{i=1}^n p_i \frac{\partial H_\kappa}{\partial p_i} = \sum_{\kappa=1}^r s_\kappa H_\kappa \frac{\partial F}{\partial H_\kappa},
\]
\Folio{214}{Chapter 11}{lie-II-contents}{\PrintNumber{214}{214}} where the expression on the right depends only on $H_1, \dots, H_r$. In other words, we have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{11}{1}\textit{If a homogeneous function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ contains the function $F(x, p)$, it always also contains the function}
\[
p_1 \frac{\partial F}{\partial p_1} + \cdots + p_n \frac{\partial F}{\partial p_n}.
\]

This important property characterizes homogeneous groups. For if an $r$-term function group $K_1, \dots, K_r$ is such that whenever $\Phi(K_1, \dots, K_r)$ belongs to the group, so does $\sum p_i \frac{\partial \Phi}{\partial p_i}$, then it contains $r$ independent homogeneous functions and is therefore homogeneous.

The proof is very simple. Under our assumption, the functions $K$ satisfy relations of the form
\[
\sum_{i=1}^n p_i \frac{\partial K_j}{\partial p_i} = \Omega_j(K_1, \dots, K_r) \range{j = 1 \cdots r}.
\]
If all the $\Omega_j$ were zero, the $K_j$ would themselves already be homogeneous, all of order zero. If, on the other hand, not all the $\Omega_j$ vanish, the equation
\[
\sum_{i=1}^n p_i \frac{\partial N(K_1, \dots, K_r)}{\partial p_i} = \sum_{j=1}^r \Omega_j(K_1, \dots, K_r) \frac{\partial N}{\partial K_j} = 0
\]
is a linear partial differential equation in the $r$ variables $K_1, \dots, K_r$. Any $r - 1$ independent solutions $N_1, \dots, N_{r-1}$ of this equation are then just as many independent homogeneous functions of order zero in the group. Finally, to find an $r$-th homogeneous function in the group, independent of $N_1, \dots, N_{r-1}$, we need only find any solution of the differential equation
\[
\sum_{i=1}^n p_i \frac{\partial F(K_1, \dots, K_r)}{\partial p_i} = \sum_{j=1}^r \Omega_j(K_1, \dots, K_r) \frac{\partial F}{\partial K_j} = F.
\]
Every such solution is homogeneous of first order in the $p$, belongs to the group, and is also clearly independent of $N_1, \dots, N_{r-1}$. This proves the assertion made above.

The argument also shows that a homogeneous $r$-term function group always contains at least $r - 1$ independent homogeneous functions of order zero.

If the group contains $r$ such functions, say $N_1, \dots, N_r$, then \Folio{215}{Chapter 11}{lie-II-contents}{\PrintNumber{215}{215}} clearly all its functions are homogeneous of order zero. Now the expressions $(N_i N_\kappa)$ are homogeneous of degree $(-1)$, but on the other hand they are functions of the group and must therefore be of order zero. This is possible only if all the $(N_i N_\kappa)$ vanish identically, that is, if all the functions of the group are pairwise in involution.

If the group contains only $r - 1$ independent homogeneous functions of order zero, say $N_1, \dots, N_{r-1}$, then, as we have seen, we can always find a function $H$ of first order that belongs to the group and is independent of $N_1, \dots, N_{r-1}$. Then $N_1, \dots, N_{r-1}$, $H$ is a form of the group. In some circumstances, however, it may be more convenient to put the group in the form
\[
H_1 = N_1 H,\ \dots, H_{r-1} = N_{r-1} H,\quad H_r = H,
\]
in which all $r$ functions are homogeneous of first order.

Let us now put these separate results together and state them once more:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{28}\textit{A function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ is homogeneous if and only if, whenever the function $F(x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n)$ belongs to the group, the function}
\[
p_1 \frac{\partial F}{\partial p_1} + \cdots + p_n \frac{\partial F}{\partial p_n}
\]
\textit{also belongs to it. If a homogeneous $r$-term function group contains $r$ independent functions homogeneous of order zero in the $p$, then all its functions are homogeneous of order zero and, moreover, are pairwise in involution; in every other case the group can be put in a form in which, apart from one function of first order, only functions of order zero occur.}\EDNote{fn66}{215}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, 1872, 1873; Math. Ann. vol.~VIII.}

To this we add the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{11}{2}\textit{The functions common to two homogeneous function groups themselves form a homogeneous function group.}

Indeed, if $K_1, \dots, K_r$ and $L_1, \dots, L_m$ are two homogeneous function groups, then by \hyperlink{lie-tg-II-en-Kap-8}{Chap.~8}, \hyperlink{lie-tg-II-en-Kap-8-Satz-1}{Proposition~1}, \hyperlink{lie-tg-II-en-S-181}{p.~181}, the functions common to the two groups form, in any event, a function group $g$. Now if $\mathfrak{H}$ is any function of $g$, the function
\[
p_1 \frac{\partial \mathfrak{H}}{\partial p_1} + \cdots + p_n \frac{\partial \mathfrak{H}}{\partial p_n}
\]
always belongs both to the group $K_1, \dots, K_r$ and to the group $L_1, \dots, L_m$, and \Folio{216}{Chapter 11}{lie-II-contents}{\PrintNumber{216}{216}} consequently is again a function of $g$. Thus the group $g$ is indeed homogeneous.

This is a good place for a few remarks on the notion of \textit{homogeneous contact transformations}.

If a contact transformation in the $x, p$
\hypertarget{lie-tg-II-en-Kap-11-Eq-1}{}
\begin{equation}
z' = z + \Omega(x, p), \quad x'_{\kappa} = X_{\kappa}(x, p), \quad p'_{\kappa} = P_{\kappa}(x, p) \tag{1}
\end{equation}
transfers all functions of $x_1, \dots, x_n$, $\frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}$ to functions of $x'_1, \dots, x'_n$, $\frac{p'_1}{p'_n},\allowbreak{} \allowbreak{}\dots, \frac{p'_{n-1}}{p'_n}$, then all the $X_i$ and all the $\frac{P_i}{P_{\kappa}}$ must be of order zero in the $p$. Consequently (see \hyperlink{lie-tg-II-en-S-213}{p.~213}) all the expressions
\[
\left(\frac{P_i}{P_{\kappa}} X_i\right) = \frac{1}{P_{\kappa}}
\]
are homogeneous of degree $(-1)$, and all the $P_{\kappa}$ are homogeneous of first order in the $p$. It follows from the argument on page 133 that $\Omega$ is a constant, which can be set equal to zero without loss of generality. Thus:

\textit{The homogeneous contact transformations in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ are the only contact transformations of the form} \hyperlink{lie-tg-II-en-Kap-11-Eq-1}{(1)} \textit{that transform the quantities}
\[
x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}
\]
\textit{among themselves.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{56}

The following proposition is very useful in studying homogeneous function groups:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{11}{3}\textit{If $H$ is a function of $x_1, \dots, x_n$, $p_1, \dots, p_n$ homogeneous in the $p$, and if $f = K$ is a solution of the linear partial differential equation $(Hf) = 0$, then}
\[
f = p_1 \frac{\partial K}{\partial p_1} + \cdots + p_n \frac{\partial K}{\partial p_n}
\]
\textit{is always a solution of this equation as well.}

To prove it, we set
\[
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} = Bf
\]
and
\[
(Hf) = \sum_{i=1}^n \left(\frac{\partial H}{\partial p_i} \frac{\partial f}{\partial x_i} - \frac{\partial H}{\partial x_i} \frac{\partial f}{\partial p_i}\right) = Af;
\]
then we find
\[
B(A(f)) - A(B(f)) = \sum_{i=1}^n B \frac{\partial H}{\partial p_i} \frac{\partial f}{\partial x_i} - \sum_{i=1}^n \left\{ B \frac{\partial H}{\partial x_i} + (Hp_i) \right\} \frac{\partial f}{\partial p_i}.
\]
\Folio{217}{Chapter 11}{lie-II-contents}{\PrintNumber{217}{217}} Now if $H$ is homogeneous of degree $m$, its differential quotients with respect to the $p_i$ and the $x_i$ are homogeneous of degrees $(m - 1)$ and $m$, respectively, as expressed by the equations
\[
BH = mH, \quad B \frac{\partial H}{\partial p_i} = (m - 1) \frac{\partial H}{\partial p_i}, \quad B \frac{\partial H}{\partial x_i} = m \frac{\partial H}{\partial x_i}.
\]
Hence
\[
BAf - ABf = (m - 1)(Hf),
\]
or, what amounts to the same thing,
\hypertarget{lie-tg-II-en-Kap-11-Eq-A}{}
\begin{equation}
\sum_{i=1}^n p_i \frac{\partial (Hf)}{\partial p_i} - \left(H, \sum_{i=1}^n p_i \frac{\partial f}{\partial p_i}\right) = (m - 1)(Hf). \tag{A}
\end{equation}

Finally, if we replace $f$ here by any solution $K$ of the linear partial differential equation $(Hf) = 0$, two terms vanish identically and we get
\[
\left(H, \sum_{i=1}^n p_i \frac{\partial K}{\partial p_i}\right) \equiv 0,
\]
which proves the proposition.

Now let $H_1, \dots, H_r$ be a homogeneous $r$-term function group, and for simplicity let the $r$ functions $H_1, \dots, H_r$ all be chosen homogeneous.

The $(2n - r)$-term polar group $K_1, \dots, K_{2n-r}$ of the group $H_1, \dots, H_r$ consists of all functions that satisfy the $r$-term complete system
\hypertarget{lie-tg-II-en-Kap-11-Eq-2}{}
\begin{equation}
(H_1 f) = 0, \dots, (H_r f) = 0 \tag{2}
\end{equation}
in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$. But by the proposition just proved, whenever $K$ is a solution of the complete system \hyperlink{lie-tg-II-en-Kap-11-Eq-2}{(2)}, so is $\sum p_i \frac{\partial K}{\partial p_i}$, and hence (\hyperlink{lie-tg-II-en-Thm-28}{Theorem~28}, \hyperlink{lie-tg-II-en-S-215}{p.~215}) the group $K_1, \dots, K_{2n-r}$ is itself homogeneous.

We thus have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{29}\textit{The polar group of a homogeneous function group is also homogeneous.}\EDNote{fn67}{217}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1873; Math. Ann. vol.~VIII.}

The $r + 1$ equations
\hypertarget{lie-tg-II-en-Kap-11-Eq-3}{}
\begin{equation}
(H_1 f) = 0, \dots, (H_r f) = 0, \quad \sum_{i=1}^n p_i \frac{\partial f}{\partial p_i} = 0 \tag{3}
\end{equation}
define all the functions of order zero \Folio{218}{Chapter 11}{lie-II-contents}{\PrintNumber{218}{218}} in the group $K_1, \dots, K_{2n-r}$. There are two possibilities. First, $\sum p_i \frac{\partial f}{\partial p_i} = 0$ may be a consequence of the other $r$ equations \hyperlink{lie-tg-II-en-Kap-11-Eq-3}{(3)}; this clearly occurs if and only if all the functions of the group $K_1, \dots, K_{2n-r}$ are homogeneous of order zero. In the second case the above $r + 1$ equations form an $(r + 1)$-term complete system with $2n - r - 1$ independent solutions, so the group $K_1, \dots, K_{2n-r}$ contains only $2n - r - 1$ independent functions of order zero.

If $U$ is an excellent function of the group $H_1, \dots, H_r$, then $\sum p_i \frac{\partial U}{\partial p_i}$ is also an excellent function, for $\sum p_i \frac{\partial U}{\partial p_i}$, like $U$, belongs both to the group $H_1, \dots, H_r$ and to the group $K_1, \dots, K_{2n-r}$. We conclude:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{11}{4}\textit{The excellent functions of a homogeneous group themselves form a homogeneous group.}

This proposition is clearly a special case of \hyperlink{lie-tg-II-en-Kap-11-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-215}{p.~215}.

As we know, the excellent functions of a function group are pairwise in involution. Now for the excellent functions of a homogeneous function group we must distinguish two cases, since either they are all homogeneous of order zero or they are not.

The question is how to tell, for a given homogeneous function group, which of these two cases occurs.

Given a homogeneous $r$-term function group, let us suppose we have selected from it $r$ independent functions $H_1, \dots, H_r$, all homogeneous of first order in the $p$. As we saw on \hyperlink{lie-tg-II-en-S-214}{p.~214} f., this can always be done, except when all the functions of the group are of order zero. In that case, however, all the functions of the group are pairwise in involution, so the group consists entirely of excellent functions of order zero, and our whole question is settled from the outset.

Thus the $H_1, \dots, H_r$ are all homogeneous of first order. As we saw on \hyperlink{lie-tg-II-en-S-191}{p.~191}, the excellent functions of the group $H_1, \dots, H_r$ are the joint solutions of the $r$ linear partial differential equations
\hypertarget{lie-tg-II-en-Kap-11-Eq-4}{}
\begin{equation}
(H_{\kappa} H_1) \frac{\partial U}{\partial H_1} + \cdots + (H_{\kappa} H_r) \frac{\partial U}{\partial H_r} = 0 \range{\kappa = 1 \cdots r} \tag{4}
\end{equation}
in the $r$ variables $H_1, \dots, H_r$. Moreover, there are exactly $m$ \Folio{219}{Chapter 11}{lie-II-contents}{\PrintNumber{219}{219}} independent excellent functions if all the $(r - m + 1) \times (r - m + 1)$ minors of the determinant
\[
\sum \pm (H_1 H_1) \cdots (H_r H_r)
\]
vanish identically, while not all the $(r - m) \times (r - m)$ minors do. The excellent functions of order zero in our group satisfy not only the above equations but also the following one:
\[
\sum_{i=1}^n p_i \frac{\partial U}{\partial p_i} = \sum_{\kappa=1}^r H_{\kappa} \frac{\partial U}{\partial H_{\kappa}} = 0.
\]
This last equation defines them as homogeneous of order zero. If it is a consequence of \hyperlink{lie-tg-II-en-Kap-11-Eq-4}{(4)}, all the excellent functions of our group are of order zero; otherwise the group contains only $m - 1$ independent excellent functions of order zero.

To settle the question, then, we need only form the matrix
\[
\begin{vmatrix}
(H_1 H_1) & \cdot & (H_1 H_r) \\
\cdot & \cdot & \cdot \\
(H_r H_1) & \cdot & (H_r H_r) \\
H_1 & \cdot & H_r
\end{vmatrix}
\]
and see whether or not all its $(r - m + 1) \times (r - m + 1)$ determinants vanish.

This gives us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{11}{5}\textit{If $H_1, \dots, H_r$ are independent homogeneous functions of first order in a homogeneous $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, then by forming determinants we can find not only the number of independent excellent functions of this group, but also the number of independent excellent functions of order zero.}

If we know that a given $r$-term function group $u_1, \dots, u_r$ is homogeneous, but do not yet know $r$ independent homogeneous functions of first order in it, we can still always tell without integration how many independent excellent functions of order zero the group contains. To do so, we first find, as on \hyperlink{lie-tg-II-en-S-191}{p.~191}, the number $m$ of all its independent excellent functions. We then form a $(2n - r)$-term complete system
\[
A_{\kappa} f = \sum_{i=1}^n \alpha_{\kappa i}(x, p) \frac{\partial f}{\partial x_i} + \sum_{i=1}^n \beta_{\kappa i}(x, p) \frac{\partial f}{\partial p_i} = 0 \range{\kappa = 1 \cdots 2n - r}
\]
having $u_1, \dots, u_r$ as independent solutions. Finally, we set up the system of linear partial differential equations \Folio{220}{Chapter 12}{lie-II-contents}{\PrintNumber{220}{220}}
\[
A_1(f) = 0, \dots, A_{2n-r}(f) = 0, \quad (u_1 f) = 0, \dots, (u_r f) = 0
\]
and see whether it implies the equation
\[
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} = 0.
\]
If it does, all the excellent functions of the group $u_1, \dots, u_r$ are homogeneous of order zero; if not, the group contains only $m - 1$ independent excellent functions of this kind.

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{12}{The Canonical Forms and the Invariant Properties of Homogeneous Function Groups. Solution of a General Transformation Problem.}{Chapter 12. The Canonical Forms and the Invariant Properties of Homogeneous Function Groups. Solution of a General Transformation Problem.}

In this chapter we settle the question of which properties of a homogeneous function group remain invariant under all homogeneous contact transformations. To this end we first develop a theory of canonical forms for homogeneous function groups.

Finally, we will show how the transformation problem treated in \hyperlink{lie-tg-II-en-Kap-10}{Chapter~10} can be settled if we restrict ourselves to homogeneous contact transformations in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$. This will put us in a position to settle the general transformation problem from which we started in the introduction to this Part.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{57}

In \hyperlink{lie-tg-II-en-Kap-9}{Chap.~9} we saw that every function group, whether homogeneous or not, can be put in a canonical form $P_1, \dots, P_m$, $X_1, \dots, X_q$ for which the canonical relations
\[
(P_i X_i) = 1, \quad (P_i P_{\kappa}) = (P_i X_{\kappa}) = (X_i X_{\kappa}) = 0
\]
hold identically. A \textit{homogeneous} function group can be put in a still more special canonical form. As we are about to show, we can always arrange in such a group that the $P_i$ are homogeneous of first order and the $X_i$ homogeneous of order zero in the $p$.

Suppose we are given, in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, any $r$ independent functions $u_1, \dots, u_r$ that determine a homogeneous $r$-term function group.

\leavevmode \Folio{221}{Chapter 12}{lie-II-contents}{\PrintNumber{221}{221}} Let us first consider the special case in which $u_1, \dots, u_r$ form an $r$-term involution system. If the functions $u_1, \dots, u_r$ are all homogeneous of order zero in the $p$, we simply set $X_1 = u_1,\allowbreak{} \allowbreak{}\dots, X_r = u_r$, and we have already put the group in a canonical form. If, on the other hand, $u_1, \dots, u_r$ are not all homogeneous of order zero, then by \hyperlink{lie-tg-II-en-S-215}{p.~215} we can find $r$ independent functions $H_1, \dots, H_r$ of $u_1, \dots, u_r$ that are homogeneous of first order in $p_1, \dots, p_n$\Sic{2-K077}. Then $P_1 = H_1,\allowbreak{} \allowbreak{}\dots, P_r = H_r$ is a canonical form of the group $u_1, \dots, u_r$.

That takes care of the case in which $u_1, \dots, u_r$ form an $r$-term involution system. We may therefore assume from now on that the $r$ functions $u_1, \dots, u_r$ are not all pairwise in involution. By Theorem~28, \hyperlink{lie-tg-II-en-S-215}{p.~215}, this rules out the possibility that $u_1, \dots, u_r$ are all homogeneous of order zero, and so by the same theorem we must be able to put the group $u_1, \dots, u_r$ in a form $N_1, \dots, N_{r-1},\allowbreak{} H$ in which $N_1, \dots, N_{r-1}$ are homogeneous of order zero in the $p$, while $H$ is homogeneous of first order.

We will work with the form $N_1, \dots, N_{r-1},\allowbreak{} H$ of the group $u_1, \dots, u_r$ from now on. We note further that the relations $(u_i u_\kappa) = w_{i\kappa}(u_1, \dots, u_r)$ take the following shape for this form $N_1, \dots, N_{r-1},\allowbreak{} H$ of the group:
\hypertarget{lie-tg-II-en-Kap-12-Eq-1}{}
\begin{gather}
\left\{
\begin{aligned}
(N_{\kappa} H) &= \psi_{\kappa}(N_1, \dots, N_{r-1}) \\
(N_{\kappa} N_j) &= \frac{\varphi_{\kappa j}(N_1, \dots, N_{r-1})}{H}
\end{aligned}
\right. \tag{1} \\
\range{\kappa, j = 1 \cdots r - 1}. \notag
\end{gather}
For the expressions $(N_{\kappa} H)$ and $H(N_{\kappa} N_j)$ are all homogeneous of order zero in the $p$, so they must be expressible as functions of $N_1, \dots, N_{r-1}$ alone.

Under our assumptions, $N_1, \dots, N_{r-1}$ certainly cannot all be excellent functions of our group. (Cf. Proposition~6, \hyperlink{lie-tg-II-en-S-191}{p.~191}.) If, say, $N_1$ is not an excellent function, then we can always find a function
\[
F = H . \Omega(N_1, \dots, N_{r-1})
\]
of first order that satisfies the relation $(FN_1) \equiv 1$ with $N_1$. For the condition-equation for $\Omega$ is
\[
(HN_1)\Omega + \sum_{\kappa=1}^{r-1} H(N_{\kappa} N_1) \frac{\partial \Omega}{\partial N_{\kappa}} = 1,
\]
which, using equations \hyperlink{lie-tg-II-en-Kap-12-Eq-1}{(1)}, takes the form \Folio{222}{Chapter 12}{lie-II-contents}{\PrintNumber{222}{222}}
\hypertarget{lie-tg-II-en-Kap-12-Eq-2}{}
\begin{equation}
\sum_{\kappa=1}^{r-1} \varphi_{\kappa 1}(N_1, \dots, N_{r-1}) \frac{\partial \Omega}{\partial N_{\kappa}} = 1 + \psi_1(N_1, \dots, N_{r-1}) . \Omega. \tag{2}
\end{equation}
Here the coefficients $\varphi_{11}, \dots, \varphi_{r-1,\allowbreak{} 1},\allowbreak{} \psi_1$ do not all vanish, so \hyperlink{lie-tg-II-en-Kap-12-Eq-2}{(2)} is a linear partial differential equation in the variables $N_1, \dots, N_{r-1}$ that has solutions. Every solution of this differential equation, multiplied by $H$, gives a function $F$ of the required kind.

On the other hand, we can also suppose the function $H$ \textit{of first order} chosen so that it is not an excellent function of our group. There are then always functions $\Phi(N_1, \dots, N_{r-1})$ of order zero satisfying the condition
\[
(H\Phi) = \sum_{\kappa=1}^{r-1} (HN_{\kappa}) \frac{\partial \Phi}{\partial N_{\kappa}} = 1.
\]
For this condition is equivalent to the differential equation
\[
\sum_{\kappa=1}^{r-1} \psi_{\kappa}(N_1, \dots, N_{r-1}) \frac{\partial \Phi}{\partial N_{\kappa}} = - 1,
\]
and since by assumption $\psi_1, \dots, \psi_{r-1}$ do not all vanish, this differential equation always has solutions.

We can therefore state the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{12}{1}\textit{If the functions of a homogeneous function group in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ are not pairwise in involution, we can always find in the group two independent functions $P$ and $X$ that satisfy the relation $(PX) \equiv 1$, the first homogeneous of first order in the $p$ and the second homogeneous of order zero. We may choose for either $P$ or $X$, as we please, any function of the group that is not excellent, provided only that it is homogeneous of the right degree.}

Now let $P_1$ and $X_1$ be two such functions of the homogeneous group $N_1, \dots, N_{r-1},\allowbreak{} H$ with the properties stated in the preceding proposition, and let $P_1,\allowbreak{} X_1,\allowbreak{} N'_1, \dots, N'_{r-2}$ be a form of our group. Since the relation $(P_1 X_1) = 1$ holds, we can apply Proposition~2 in Chap.~9, \hyperlink{lie-tg-II-en-S-196}{p.~196} and see that our group contains $r - 2$ functions $u'_1, \dots, u'_{r-2}$ with the following properties: they are independent of one another and of $P_1$ and $X_1$, they are in involution with both $P_1$ and $X_1$, and finally they themselves determine an $(r - 2)$-term function group contained as a subgroup in the $r$-term group. We have \Folio{223}{Chapter 12}{lie-II-contents}{\PrintNumber{223}{223}} thus also found a new form $P_1,\allowbreak{} X_1,\allowbreak{} u'_1, \dots, u'_{r-2}$ for our homogeneous $r$-term group.

We can show that the $(r - 2)$-term function group $u'_1, \dots, u'_{r-2}$ is again homogeneous. Indeed, let $v_1, \dots, v_{2n-r}$ be the $(2n - r)$-term polar group of our $r$-term group. By Theorem~29, \hyperlink{lie-tg-II-en-S-217}{p.~217}, it is also homogeneous. Then $P_1,\allowbreak{} X_1,\allowbreak{} v_1, \dots, v_{2n-r}$ determine a $(2n - r + 2)$-term function group (cf. Chap.~9, \hyperlink{lie-tg-II-en-S-196}{p.~196} f.), and plainly a homogeneous one. The $(r - 2)$-term polar group of this homogeneous group is again homogeneous, and it is clearly none other than the group $u'_1, \dots, u'_{r-2}$ itself.

Thus every homogeneous $r$-term function group whose functions are not pairwise in involution can be put in the form
\begin{gather*}
P_1,\; X_1,\; u'_1, \dots, u'_{r-2} \\
(P_1 X_1) = 1, \quad (P_1 u'_{\kappa}) = (X_1 u'_{\kappa}) = 0 \\
\range{\kappa = 1 \cdots r - 2},
\end{gather*}
where $P_1$ is homogeneous of first order, $X_1$ homogeneous of order zero, and $u'_1, \dots, u'_{r-2}$ themselves determine a homogeneous $(r - 2)$-term function group.

If $u'_1, \dots, u'_{r-2}$ form an $(r - 2)$-term involution system, the group they determine can easily be put in a canonical form as on \hyperlink{lie-tg-II-en-S-221}{p.~221}. Otherwise we treat the group $u'_1, \dots, u'_{r-2}$ just as we did the group $N_1, \dots, N_{r-1},\allowbreak{} H$, that is, we put it in the form
\begin{gather*}
P_2,\; X_2,\; u''_1, \dots, u''_{r-4} \\
(P_2 X_2) = 1, \quad (P_2 u''_{\kappa}) = (X_2 u''_{\kappa}) = 0,
\end{gather*}
where $P_2$ is homogeneous of first order, $X_2$ homogeneous of order zero, and $u''_1, \dots, u''_{r-4}$ themselves determine a homogeneous $(r - 4)$-term group. Continuing in this way, we must finally reach a homogeneous $(r - 2m)$-term group whose functions are pairwise in involution. We then put this group, which consists of the excellent functions of our $r$-term group (cf. Theorem~23, \hyperlink{lie-tg-II-en-S-200}{p.~200}), in a canonical form as on \hyperlink{lie-tg-II-en-S-221}{p.~221}.

For homogeneous function groups, then, Theorem~23, \hyperlink{lie-tg-II-en-S-200}{p.~200} takes the following more special form:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{30}\textit{Every homogeneous $r$-term function group in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ can be put in the form}
\[
P_1, \dots, P_m, \quad X_1, \dots, X_m, \quad U_1, \dots, U_q \qquad \range{2m + q = r};
\]
\Folio{224}{Chapter 12}{lie-II-contents}{\PrintNumber{224}{224}} \textit{here the $P_i$ and $X_i$ are homogeneous functions of first and of zeroth order, respectively, and satisfy the canonical relations}
\begin{gather*}
(P_i P_{\kappa}) = (P_i X_{\kappa}) = (X_i X_{\kappa}) = 0 \\range{i \neq \kappa}, \quad (P_i X_i) = 1 \\
\range{i, \kappa = 1 \cdots m};
\end{gather*}
\textit{further, $U_1, \dots, U_q$ are in involution with one another and with the $2m$ functions $P_1, \dots, P_m,\allowbreak{} X_1, \dots, X_m$, and determine a homogeneous $q$-term function group consisting of the excellent functions of the $r$-term group. According as the excellent functions $U_1, \dots, U_q$ are all homogeneous of order zero or not, the $r$-term group can be put in the first or the second of the two canonical forms}
\[
P_1, \dots, P_m, \quad X_1, \dots, X_m, \quad X_{m+1}, \dots, X_{m+q}
\]
\textit{and}
\[
P_1, \dots, P_m, \quad P_{m+1}, \dots, P_{m+q}, \quad X_1, \dots, X_m,
\]
\textit{where $X_{m+1}, \dots, X_{m+q}$ are homogeneous of order zero and $P_{m+1}, \dots, P_{m+q}$ homogeneous of first order.}\EDNote{fn68}{224}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, March 1873.}

When we speak in what follows of a canonical form of a homogeneous function group, we always mean whichever of the two canonical forms just defined the group can take. We call a homogeneous group already in canonical form a ``canonical homogeneous group'' or, if there is no fear of misunderstanding, simply a ``canonical group''.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{58}

If a homogeneous group containing only excellent functions of order zero is given in canonical form $P_1, \dots, P_m,\allowbreak{} X_1, \dots, X_{m+q}$, we can always find a function $P_{m+1}$ of first order such that $P_1, \dots, P_{m+1},\allowbreak{} X_1, \dots, X_{m+q}$ is a canonical group embracing the original one.

For the polar group of the homogeneous group $P_1, \dots, P_m,\allowbreak{} X_1, \dots, X_m,\allowbreak{} X_{m+2}, \dots, X_{m+q}$ is homogeneous and contains $X_{m+1}$, but not as an excellent function. By Proposition~1, \hyperlink{lie-tg-II-en-S-222}{p.~222} of the preceding paragraph, this polar group therefore certainly contains a function $P_{m+1}$ of first order satisfying the condition $(P_{m+1} X_{m+1}) = 1$. Clearly this $P_{m+1}$ meets all the requirements.

\leavevmode \Folio{225}{Chapter 12}{lie-II-contents}{\PrintNumber{225}{225}} If we apply this procedure $q$ times in succession, we get a canonical homogeneous group $P_1, \dots, P_{m+q},\allowbreak{} X_1, \dots, X_{m+q}$ with no excellent functions. To this we add its homogeneous polar group in canonical form $P_{m+q+1}, \dots, P_n,\allowbreak{} X_{m+q+1}, \dots, X_n$, and so get a canonical homogeneous $2n$-term group $P_1, \dots, P_n,\allowbreak{} X_1, \dots, X_n$ containing the original $r$-term group. Thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{12}{2}\textit{Every homogeneous function group in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that has the canonical form}
\[
P_1, \dots, P_m, \quad X_1, \dots, X_m, \quad X_{m+1}, \dots, X_{m+q}
\]
\textit{is contained in a canonical homogeneous $2n$-term function group, $P_1, \dots, P_n,\allowbreak{} X_1, \dots, X_n$.}

If, for example, we know $n$ independent functions $X_1, \dots, X_n$ of order zero that are pairwise in involution, we can therefore always find $n$ functions $P_1, \dots, P_n$ of first order, independent of one another and of $X_1, \dots, X_n$, that together with the $X$ satisfy the canonical relations. We already know this result from earlier (see \hyperlink{lie-tg-II-en-S-137}{p.~137}); there we also found that these $n$ functions $P_1, \dots, P_n$ are uniquely determined and that the $2n$ functions $X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ satisfy the equation
\[
P_1 dX_1 + \cdots + P_n dX_n = p_1 dx_1 + \cdots + p_n dx_n
\]
identically.

If two homogeneous function groups with the same number of terms both contain only excellent functions of order zero, with the same number of independent ones, they can be put in the respective canonical forms
\[
P_1, \dots, P_m, \quad X_1, \dots, X_{m+q}
\]
and
\[
Q_1, \dots, Q_m, \quad Y_1, \dots, Y_{m+q},
\]
where the $P_i, X_i$ may be written, say, in $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ and the $Q_i, Y_i$ in $y_1, \dots, y_n,\allowbreak{} q_1, \dots, q_n$. By the proposition just stated, we can always find further functions $P_{m+1}, \dots, P_n,\allowbreak{} X_{m+q+1}, \dots, X_n$ and $Q_{m+1}, \dots, Q_n,\allowbreak{} Y_{m+q+1}, \dots, Y_n$ such that
\[
P_1, \dots, P_n, \quad X_1, \dots, X_n
\]
and
\[
Q_1, \dots, Q_n, \quad Y_1, \dots, Y_n
\]
are again canonical homogeneous groups. An earlier proposition (\hyperlink{lie-tg-II-en-S-139}{p.~139}) also shows that the equations
\[
X_i = Y_i, \quad P_i = Q_i \qquad \range{i = 1 \cdots n}
\]
determine a homogeneous contact transformation. It is clear \Folio{226}{Chapter 12}{lie-II-contents}{\PrintNumber{226}{226}} that this contact transformation transfers the homogeneous group $P_1, \dots, P_m$, $X_1, \dots, X_{m+q}$ to the group $Q_1, \dots, Q_m$, $Y_1, \dots, Y_{m+q}$.

We therefore have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{31}\textit{If two homogeneous function groups in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ have the same number of terms and both contain only excellent functions of order zero, with the same number of independent ones, there are always homogeneous contact transformations that transfer one function group to the other.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{59}

We can now be briefer about homogeneous function groups whose excellent functions are not all of order zero.

The canonical form of such a group was $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$. The homogeneous polar group of the homogeneous group $P_1, \dots, P_m$, $P_{m+2}, \dots, P_{m+q}$, $X_1, \dots, X_m$ contains $P_{m+1}$, but not as an excellent function. So (cf. Proposition~1, \hyperlink{lie-tg-II-en-S-222}{p.~222}) there is a function $X_{m+1}$ of order zero in this polar group satisfying the equation $(P_{m+1} X_{m+1}) = 1$. This gives us a canonical homogeneous group $P_1, \dots, P_{m+q}$, $X_1, \dots, X_{m+1}$ containing the original group. Repeating this argument $q$ times gives a group $P_1, \dots, P_{m+q}$, $X_1, \dots, X_{m+q}$ with no excellent functions. If we add to it, as above, its homogeneous polar group in canonical form, we get a canonical homogeneous $2n$-term group $P_1, \dots, P_n$, $X_1, \dots, X_n$. Thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{12}{3}\textit{Every homogeneous function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ that has the canonical form}
\[
P_1, \dots, P_m, \quad P_{m+1}, \dots, P_{m+q}, \quad X_1, \dots, X_m
\]
\textit{is contained in a canonical homogeneous $2n$-term function group, $P_1, \dots, P_n$, $X_1, \dots, X_n$.}

By reasoning much as we did to arrive at \hyperlink{lie-tg-II-en-Thm-31}{Theorem~31} above, we get the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{32}\textit{If two homogeneous function groups in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ have the same number of terms and contain the same number of independent excellent functions, and if, finally, the excellent functions are not all of order zero in either group, there are always homogeneous contact transformations that transfer one function group to the other.}

\leavevmode \Folio{227}{Chapter 12}{lie-II-contents}{\PrintNumber{227}{227}} From \hyperlink{lie-tg-II-en-Thm-31}{Theorems~31} and \hyperlink{lie-tg-II-en-Thm-32}{32} we immediately get the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{33}\textit{A homogeneous function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ has only three properties that are preserved under all homogeneous contact transformations in these variables: first, its number of terms $r$; second, the number $q$ of independent excellent functions it contains; and third, the number $q'$ of independent excellent functions of order zero. This last number $q'$ is always equal either to $q$ or to $q - 1$.}\EDNote{fn69}{227}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, March 1873.}

We count two homogeneous $r$-term groups in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ as belonging to the same \textit{type of homogeneous function groups}\deutsch{Typus homogener Functionengruppen} if one can be transferred to the other by a homogeneous contact transformation in these variables. We count them as belonging to different types, on the other hand, if no such transformation is possible. The number of types of homogeneous $r$-term groups is of course finite, for it depends on the number of possible systems of values $q$, $q'$, and this number is finite, since we must have $q \leqslant r$\Sic{2-K078} and for $q'$ we need consider only the two possibilities $q' = q$ and $q' = q - 1$. Of course, there are only finitely many different types of homogeneous function groups altogether in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{60}

Now let us settle the general transformation problem treated in \hyperlink{lie-tg-II-en-Kap-10}{Chapter~10} under the particular assumption that only homogeneous contact transformations are to be considered. Suppose, then, that we are given $r$ functions $U_1, \dots, U_r$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ and $r$ functions $V_1, \dots, V_r$ of $y_1, \dots, y_n$, $q_1, \dots, q_n$. We ask for criteria for the existence of a homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-12-Eq-3}{}
\begin{gather}
y_i = \Pi_i(x, p), \quad q_i = K_i(x, p) \tag{3} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
that transfers $U_1, \dots, U_r$ to the respective functions $V_1, \dots, V_r$.

Let us first consider the special case in which $U_1, \dots, U_r$ are independent and determine a homogeneous $r$-term function group, so that relations of the form \Folio{228}{Chapter 12}{lie-II-contents}{\PrintNumber{228}{228}}
\hypertarget{lie-tg-II-en-Kap-12-Eq-4}{}
\begin{gather}
\left\{\begin{aligned}
(U_i U_\kappa)_{x p} &= \Omega_{i \kappa}(U_1, \dots, U_r) \\
\sum_{\nu=1}^n p_\nu \frac{\partial U_i}{\partial p_\nu} &= w_i(U_1, \dots, U_r)
\end{aligned}\right. \tag{4} \\
\range{i, \kappa = 1 \cdots r}. \notag
\end{gather}
hold.

If, under these assumptions, there is to be a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-12-Eq-3}{(3)} that takes $U_1, \dots, U_r$ into $V_1, \dots, V_r$, then first of all $V_1, \dots, V_r$ must be independent as well. If we now apply the contact transformation in question to equations \hyperlink{lie-tg-II-en-Kap-12-Eq-4}{(4)}, then, taking into account what was shown on pages 131 and 138, we get the equations
\hypertarget{lie-tg-II-en-Kap-12-Eq-5}{}
\begin{gather}
\left\{\begin{aligned}
(V_i V_\kappa)_{y q} &= \Omega_{i \kappa}(V_1, \dots, V_r) \\
\sum_{\nu=1}^n q_\nu \frac{\partial V_i}{\partial q_\nu} &= w_i(V_1, \dots, V_r)
\end{aligned}\right. \tag{5} \\
\range{i, \kappa = 1 \cdots r}. \notag
\end{gather}
So if a homogeneous contact transformation of the required kind is to exist, $V_1, \dots, V_r$ must in turn determine a homogeneous $r$-term function group, and relations \hyperlink{lie-tg-II-en-Kap-12-Eq-5}{(5)} must hold identically.

The necessary conditions we have just found are also sufficient.

Suppose, then, that the stated conditions are met. We put the homogeneous $r$-term group $U_1, \dots, U_r$ in a canonical form $X_1, \dots, X_m$, $P_1, \dots, P_h$, which we may take to be defined by the equations
\begin{gather*}
X_i = \varphi_i(U_1, \dots, U_r), \quad P_j = \psi_j(U_1, \dots, U_r) \\
\range{i = 1 \cdots m,\ j = 1 \cdots h,\ m + h = r}.
\end{gather*}
Clearly
\begin{align*}
Y_i &= \varphi_i(V_1, \dots, V_r) \range{i = 1 \cdots m} \\
Q_j &= \psi_j(V_1, \dots, V_r) \range{j = 1 \cdots h}
\end{align*}
are then independent functions of the group $V_1, \dots, V_r$ and satisfy the canonical relations. At the same time the $Y$ are homogeneous functions of order zero in the $q$, and the $Q$ homogeneous functions of first order, for we have
\[
\sum_{\nu=1}^n p_\nu \frac{\partial X_i}{\partial p_\nu} = 0, \qquad \sum_{\nu=1}^n p_\nu \frac{\partial P_j}{\partial p_\nu} = P_j;
\]
hence we also have
\[
\sum_{\nu=1}^n q_\nu \frac{\partial Y_i}{\partial q_\nu} = 0, \qquad \sum_{\nu=1}^n q_\nu \frac{\partial Q_j}{\partial q_\nu} = Q_j.
\]
\Folio{229}{Chapter 12}{lie-II-contents}{\PrintNumber{229}{229}} We conclude that $Y_1, \dots, Y_m$, $Q_1, \dots, Q_h$ is a canonical form of the homogeneous function group $V_1, \dots, V_r$. Now, as shown on \hyperlink{lie-tg-II-en-S-225}{pp.~225} and \hyperlink{lie-tg-II-en-S-226}{226}, we can find $2n - r$ functions $X$, $P$ of the $x$, $p$ and $2n - r$ functions $Y$, $Q$ of the $y$, $q$ such that $X_1, \dots, X_n$, $P_1, \dots, P_n$ and $Y_1, \dots, Y_n$, $Q_1, \dots, Q_n$ are two canonical homogeneous $2n$-term function groups. Consequently the $2n$ equations
\[
Y_i = X_i, \quad Q_i = P_i \range{i = 1 \cdots n}
\]
determine a homogeneous contact transformation, and clearly one that transfers $U_1, \dots, U_r$ to the respective functions $V_1, \dots, V_r$. This proves our assertion, and we have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{34}\textit{If the $r$ independent functions $U_1, \dots, U_r$ of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ determine a homogeneous $r$-term function group, and the $r$ independent functions $\mathfrak{U}_1, \dots, \mathfrak{U}_r$ of the variables $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ also determine a homogeneous $r$-term function group, then there is a homogeneous contact transformation}
\[
x_i' = X_i(x, p),\; p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{transferring $U_1, \dots, U_r$ to the respective functions $\mathfrak{U}_1, \dots, \mathfrak{U}_r$ if and only if each of the expressions}
\[
(\mathfrak{U}_i \mathfrak{U}_\kappa)_{x' p'}, \quad \sum_{\nu=1}^n p_\nu' \frac{\partial \mathfrak{U}_i}{\partial p_\nu'} \range{i, \kappa = 1 \cdots r}
\]
\textit{is expressed in terms of $\mathfrak{U}_1, \dots, \mathfrak{U}_r$ in exactly the same way as the corresponding one of the expressions}
\[
(U_i U_\kappa)_{x p}, \quad \sum_{\nu=1}^n p_\nu \frac{\partial U_i}{\partial p_\nu} \range{i, \kappa = 1 \cdots r}
\]
\textit{is expressed in terms of $U_1, \dots, U_r$.}\EDNote{fn70}{229}{*)}{Lie, Mathematische Annalen, vol.~VIII.}

If the functions $U_1, \dots, U_r$ themselves are already homogeneous in the $p$, then of course $\mathfrak{U}_1, \dots, \mathfrak{U}_r$ must be homogeneous in the $p'$, and each $\mathfrak{U}_i$ must be homogeneous of the same degree as the corresponding $U_i$.

\hyperlink{lie-tg-II-en-Thm-34}{Theorem~34} also shows that if the $r$ independent functions $U_1, \dots, U_r$ of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ determine a homogeneous $r$-term function group, then the fact that relations \hyperlink{lie-tg-II-en-Kap-12-Eq-4}{(4)} hold is the only property of the system of functions $U_1, \dots, U_r$ that is preserved under all homogeneous contact transformations in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$.

We now turn to the general case in which the \Folio{230}{Chapter 12}{lie-II-contents}{\PrintNumber{230}{230}} given functions $U_1, \dots, U_r$ and $V_1, \dots, V_r$ are entirely arbitrary. We do, however, want to make at least the assumption that $U_1, \dots, U_r$ are independent. This does not restrict generality (cf. \hyperlink{lie-tg-II-en-S-210}{p.~210}).

If $U_1, \dots, U_r$ are to go over into $V_1, \dots, V_r$ under a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-12-Eq-3}{(3)}, then of course $V_1, \dots, V_r$ must also be independent. In addition, however, under the transformation in question each $(U_i U_\kappa)_{x p}$ must become $(V_i V_\kappa)_{y q}$, and each
\[
p_1 \frac{\partial U_i}{\partial p_1} + \cdots + p_n \frac{\partial U_i}{\partial p_n}
\]
must become
\[
q_1 \frac{\partial V_i}{\partial q_1} + \cdots + q_n \frac{\partial V_i}{\partial q_n}.
\]
This observation, together with what we recall from the argument on pages 210 ff., leads us to proceed as follows. We form all the expressions
\hypertarget{lie-tg-II-en-Kap-12-Eq-6}{}
\begin{equation}
(U_i U_\kappa)_{x p}, \qquad \sum_{\nu=1}^n p_\nu \frac{\partial U_i}{\partial p_\nu} \tag{6}
\end{equation}
and choose as many of them as possible that are independent both of $U_1, \dots, U_r$ and of one another; we denote the functions so found by $U_{r+1}', \dots, U_{r_1}'$. Next we form all the expressions
\hypertarget{lie-tg-II-en-Kap-12-Eq-7}{}
\begin{equation}
(U_i U_\kappa')_{x p}, \quad (U_i' U_\kappa')_{x p}, \quad \sum_{\nu=1}^n p_\nu \frac{\partial U_i'}{\partial p_\nu} \tag{7}
\end{equation}
and choose as many of them as possible that are independent of $U_1, \dots, U_r$, $U_{r+1}', \dots, U_{r_1}'$, and of one another; let us call them $U_{r_1+1}'', \dots, U_{r_2}''$. In the same way we get certain functions $U_{r_2+1}''', \dots, U_{r_3}'''$\Sic{2-K079}, and so on. Eventually we must reach a system of $r_l \geqslant r$\Sic{2-K080} independent functions
\begin{gather*}
U_1, \dots, U_r,\ U_{r+1}', \dots, U_{r_1}',\ U_{r_1+1}'', \dots, U_{r_2}'',\ \dots,\ U_{r_{l-1}+1}^{(l)}, \dots, U_{r_l}^{(l)} \\
\range{r_1 > r,\ r_2 > r_1,\ \dots, r_l > r_{l-1};\ l \geqslant 0}
\end{gather*}
with the property that the expressions
\hypertarget{lie-tg-II-en-Kap-12-Eq-8}{}
\begin{equation}
\left\{\begin{array}{cccc}
\displaystyle \sum_{\nu=1}^n p_\nu \frac{\partial U_i}{\partial p_\nu}, & \displaystyle \sum_{\nu=1}^n p_\nu \frac{\partial U_i'}{\partial p_\nu}, & \cdot\ \cdot & \displaystyle \sum_{\nu=1}^n p_\nu \frac{\partial U_i^{(l)}}{\partial p_\nu} \\[12pt]
(U_i U_\kappa)_{x p}, & (U_i U_\kappa')_{x p}, & \cdot\ \cdot & (U_i U_\kappa^{(l)})_{x p} \\[6pt]
& (U_i' U_\kappa')_{x p}, & \cdot\ \cdot & (U_i' U_\kappa^{(l)})_{x p} \\[6pt]
& & \cdot\ \cdot & \cdot \\[6pt]
& & & (U_i^{(l)} U_\kappa^{(l)})_{x p}
\end{array}\right. \tag{8}
\end{equation}
\Folio{231}{Chapter 12}{lie-II-contents}{\PrintNumber{231}{231}} can all be written as functions of $U_1, \dots, U_{r_l}^{(l)}$ alone. In other words, we must reach a homogeneous $r_l$-term function group $U_1, \dots, U_{r_l}^{(l)}$ embracing the $r$ functions $U_1, \dots, U_r$, and it is plainly the smallest homogeneous function group with this property.

Now among the expressions
\hypertarget{lie-tg-II-en-Kap-12-Eq-6p}{}
\begin{equation}\tag{$6'$}
(V_i V_\kappa)_{yq},\qquad \sum_{\nu=1}^n q_\nu \frac{\partial V_i}{\partial q_\nu}
\end{equation}
we pick out those that correspond to the ones denoted by $U'_{r+1}, \dots, U'_{r_1}$ among expressions \hyperlink{lie-tg-II-en-Kap-12-Eq-6}{(6)}, and call them $V'_{r+1}, \dots, V'_{r_1}$ in the same order. Likewise, among the expressions
\hypertarget{lie-tg-II-en-Kap-12-Eq-7p}{}
\begin{equation}\tag{$7'$}
(V_i V'_\kappa)_{yq},\qquad (V'_i V'_\kappa)_{yq},\qquad \sum_{\nu=1}^n q_\nu \frac{\partial V'_i}{\partial q_\nu}
\end{equation}
we pick out those that correspond to the ones denoted by $U''_{r_1+1}, \dots, U''_{r_2}$ among expressions \hyperlink{lie-tg-II-en-Kap-12-Eq-7}{(7)}, and call them $V''_{r_1+1}, \dots, V''_{r_2}$. In the same way we form the functions $V'''_{r_2+1}, \dots, V_{r_l}^{(l)}$.

If a homogeneous contact transformation transfers $U_1, \dots, U_r$ to the respective functions $V_1, \dots, V_r$, then at the same time it also transfers $U'_{r+1}, \dots, U_{r_l}^{(l)}$ to the respective functions $V'_{r+1}, \dots, V_{r_l}^{(l)}$. We therefore need only decide whether there is a homogeneous contact transformation that transfers $U_1, \dots, U_{r_l}^{(l)}$ to the respective functions $V_1, \dots, V_{r_l}^{(l)}$. But this question is very easy to answer: a homogeneous contact transformation of the required kind exists if and only if $V_1, \dots, V_{r_l}^{(l)}$ are independent and determine a homogeneous $r_l$-term function group, and if, in addition (see \hyperlink{lie-tg-II-en-Thm-34}{Theorem~34}, \hyperlink{lie-tg-II-en-S-229}{p.~229}), each of the functions
\hypertarget{lie-tg-II-en-Kap-12-Eq-8p}{}
\begin{equation}\tag{$8'$}
\left\{
\begin{array}{cccc}
\displaystyle\sum_{\nu=1}^n q_\nu \frac{\partial V_i}{\partial q_\nu}, & \displaystyle\sum_{\nu=1}^n q_\nu \frac{\partial V'_i}{\partial q_\nu}, & \cdot\quad\cdot & \displaystyle\sum_{\nu=1}^n q_\nu \frac{\partial V_i^{(l)}}{\partial q_\nu} \\[12pt]
(V_i V_\kappa)_{yq}, & (V_i V'_\kappa)_{yq}, & \cdot\quad\cdot & (V_i V_\kappa^{(l)})_{yq} \\[4pt]
 & (V'_i V'_\kappa)_{yq}, & \cdot\quad\cdot & (V'_i V_\kappa^{(l)})_{yq} \\[4pt]
 & & \cdot\quad\cdot & \cdot \\[4pt]
 & & & (V_i^{(l)} V_\kappa^{(l)})_{yq}
\end{array}
\right.
\end{equation}
is expressed in terms of $V_1, \dots, V_{r_l}^{(l)}$ in exactly the same way as the corresponding one of the functions \hyperlink{lie-tg-II-en-Kap-12-Eq-8}{(8)} is expressed in terms of $U_1, \dots, U_{r_l}^{(l)}$.

\leavevmode \Folio{232}{Chapter 12}{lie-II-contents}{\PrintNumber{232}{232}} We can now say:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{35}\textit{If any $r$ functions $U_1, \dots, U_r$ are given in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, and any $r$ functions $\mathfrak{U}_1, \dots, \mathfrak{U}_r$ in the variables $x'_1, \dots, x'_n,\allowbreak{} p'_1, \dots, p'_n$, we can always decide by differentiation and elimination whether there is a homogeneous contact transformation}
\[
x'_i = X_i(x, p),\ p'_i = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{that transfers $U_1, \dots, U_r$ to the respective functions $\mathfrak{U}_1, \dots, \mathfrak{U}_r$.}\EDNote{fn71}{232}{*)}{Lie, Math. Ann. vol.~VIII.}

The arguments above also give us all the properties of an arbitrary system of functions $U_1(x,\allowbreak{} p), \dots, U_r(x,\allowbreak{} p)$ that remain invariant under all homogeneous contact transformations in the variables $x, p$. But we will not stop to discuss this point.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{61}

At last we are in a position to settle the general transformation problem posed in the introduction to this Part.

Suppose we are given $m$ functions $F_1, \dots, F_m$ of the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ and $m$ functions $\mathfrak{F}_1, \dots, \mathfrak{F}_m$ of the variables $z',\allowbreak{} x'_1, \dots, x'_n,\allowbreak{} p'_1, \dots, p'_n$. We are to decide whether there is a contact transformation of the form
\hypertarget{lie-tg-II-en-Kap-12-Eq-9}{}
\begin{gather}
z' = Z(z, x, p),\ x'_i = X_i(z, x, p),\ p'_i = P_i(z, x, p) \tag{9} \\
\range{i = 1 \cdots n} \notag
\end{gather}
under which $F_1, \dots, F_m$ become the respective functions $\mathfrak{F}_1, \dots, \mathfrak{F}_m$.

To answer this question, we replace (cf. \hyperlink{lie-tg-II-en-S-139}{pp.~139} ff.) the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ with the homogeneous variables $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ by setting
\begin{gather*}
z = y_{n+1},\ x_1 = y_1,\ \dots, x_n = y_n \\
p_1 = \frac{-q_1}{q_{n+1}},\ \dots, p_n = \frac{-q_n}{q_{n+1}}
\end{gather*}
and, correspondingly,
\begin{gather*}
z' = y'_{n+1},\ x'_1 = y'_1,\ \dots, x'_n = y'_n \\
p'_1 = \frac{-q'_1}{q'_{n+1}},\ \dots, p'_n = \frac{-q'_n}{q'_{n+1}}.
\end{gather*}
\Folio{233}{Chapter 13}{lie-II-contents}{\PrintNumber{233}{233}} It then all comes down to deciding whether there is a homogeneous contact transformation
\[
y'_\nu = Y_\nu(y, q),\ q'_\nu = Q_\nu(y, q) \range{\nu = 1 \cdots n + 1}
\]
that transfers the $m$ functions
\[
F_\mu\!\left(y_{n+1},\ y_1, \dots, y_n,\ \frac{-q_1}{q_{n+1}},\ \dots, \frac{-q_n}{q_{n+1}}\right) \range{\mu = 1 \cdots m}
\]
to the respective functions
\[
\mathfrak{F}_\mu\!\left(y'_{n+1},\ y'_1, \dots, y'_n,\ \frac{-q'_1}{q'_{n+1}},\ \dots, \frac{-q'_n}{q'_{n+1}}\right) \range{\mu = 1 \cdots m}.
\]
But we have just learned how to decide that. Thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{36}\textit{If any $m$ functions $F_1, \dots, F_m$ are given in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, and any $m$ functions $\mathfrak{F}_1, \dots, \mathfrak{F}_m$ in the variables $z',\allowbreak{} x'_1, \dots, x'_n,\allowbreak{} p'_1, \dots, p'_n$, we can always decide by differentiation and elimination whether there is a contact transformation of the form}
\begin{gather}
z' = Z(z, x, p),\ x'_i = X_i(z, x, p),\ p'_i = P_i(z, x, p) \tag{9} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{that transfers $F_1, \dots, F_m$ to the respective functions $\mathfrak{F}_1, \dots, \mathfrak{F}_m$.}

Clearly we can also specify all the properties of an arbitrary system of functions $F_1(z,\allowbreak{} x,\allowbreak{} p), \dots, F_m(z,\allowbreak{} x,\allowbreak{} p)$ that remain invariant under all contact transformations of the form \hyperlink{lie-tg-II-en-Kap-12-Eq-9}{(9)}.

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{13}{The Composition of a Function Group.}{Chapter 13. The Composition of a Function Group.}

This chapter completes the theory of function groups in one essential respect: the first paragraph deals with the theory of arbitrary function groups, the second with the theory of homogeneous function groups.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{62}

If $\varphi_1, \dots, \varphi_r$ are independent functions of an $r$-term function group in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, then, as we know, relations of the form
\hypertarget{lie-tg-II-en-Kap-13-Eq-1}{}
\begin{equation}\tag{1}
(\varphi_i \varphi_\kappa)_{xp} = \Omega_{i\kappa}(\varphi_1, \dots, \varphi_r) \range{i, \kappa = 1 \cdots r}
\end{equation}
hold.

\leavevmode \Folio{234}{Chapter 13}{lie-II-contents}{\PrintNumber{234}{234}} Now it is easy to see that the functions $\Omega_{i\kappa}$ of the quantities $\varphi_1, \dots, \varphi_r$ appearing here satisfy certain conditions independent of the particular form of the function group
\[
\varphi_1(x, p), \dots, \varphi_r(x, p).
\]

First, we have
\[
(\varphi_i \varphi_\kappa)_{xp} + (\varphi_\kappa \varphi_i)_{xp} \equiv 0 \range{i, \kappa = 1 \cdots r},
\]
so the expression $\Omega_{i\kappa} + \Omega_{\kappa i}$ must also vanish identically for all values of $i$ and $\kappa$. Since $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ are independent functions of their arguments, this is possible only if the functions $\Omega_{i\kappa}$ of the variables $\varphi_1, \dots, \varphi_r$ satisfy the equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-2}{}
\begin{equation}\tag{2}
\Omega_{i\kappa}(\varphi_1, \dots, \varphi_r) + \Omega_{\kappa i}(\varphi_1, \dots, \varphi_r) = 0 \range{i, \kappa = 1 \cdots r}
\end{equation}
identically.

Second, between any three of the functions
\[
\varphi_1(x, p), \dots, \varphi_r(x, p)
\]
there is the identity
\begin{gather*}
((\varphi_i \varphi_\kappa) \varphi_j) + ((\varphi_\kappa \varphi_j) \varphi_i) + ((\varphi_j \varphi_i) \varphi_\kappa) \equiv 0 \\
\range{i, \kappa, j = 1 \cdots r}.
\end{gather*}
If we now use \hyperlink{lie-tg-II-en-Kap-13-Eq-1}{(1)} to express the left-hand side in terms of $\varphi_1, \dots, \varphi_r$ and again take into account that $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ are independent functions of their arguments, we see that the $\Omega_{i\kappa}$ as functions of $\varphi_1, \dots, \varphi_r$ also satisfy the equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-3}{}
\begin{gather}
\sum_{\nu=1}^r \left( \Omega_{\nu j} \frac{\partial \Omega_{i\kappa}}{\partial \varphi_\nu} + \Omega_{\nu i} \frac{\partial \Omega_{\kappa j}}{\partial \varphi_\nu} + \Omega_{\nu\kappa} \frac{\partial \Omega_{ji}}{\partial \varphi_\nu} \right) = 0 \tag{3} \\
\range{i, \kappa, j = 1 \cdots r} \notag
\end{gather}
identically.

We therefore have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{13}{1}\textit{If $r$ independent functions $\varphi_1, \dots, \varphi_r$ of the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ determine an $r$-term function group and relations of the form}
\begin{equation}\tag{1}
(\varphi_i \varphi_\kappa)_{xp} = \Omega_{i\kappa}(\varphi_1, \dots, \varphi_r) \range{i, \kappa = 1 \cdots r}
\end{equation}
\textit{therefore hold, then the $\Omega_{i\kappa}$, considered as functions of the quantities $\varphi_1, \dots, \varphi_r$, satisfy equations} \hyperlink{lie-tg-II-en-Kap-13-Eq-2}{(2)} \textit{and} \hyperlink{lie-tg-II-en-Kap-13-Eq-3}{(3)} \textit{identically.}

Conversely, suppose we are given $r^2$ functions $w_{i\kappa}$ of $\varphi_1, \dots, \varphi_r$. We can then ask whether, and under what conditions, it is possible to choose the number $n$ so that in the $2n$ variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ there are $r$ independent \Folio{235}{Chapter 13}{lie-II-contents}{\PrintNumber{235}{235}} functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ that determine an $r$-term function group and satisfy precisely the relations
\hypertarget{lie-tg-II-en-Kap-13-Eq-4}{}
\begin{equation}\tag{4}
(\varphi_i \varphi_\kappa)_{xp} = w_{i\kappa}(\varphi_1, \dots, \varphi_r) \range{i, \kappa = 1 \cdots r}.
\end{equation}

We will answer this question in what follows.

By \hyperlink{lie-tg-II-en-Kap-13-Satz-1}{Proposition~1} above, an $r$-term function group of the required kind can certainly exist only if the functions $w_{i\kappa}$ of the quantities $\varphi_1, \dots, \varphi_r$ satisfy both the equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-5}{}
\begin{equation}\tag{5}
w_{i\kappa} + w_{\kappa i} = 0 \range{i, \kappa = 1 \cdots r}
\end{equation}
and the equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-6}{}
\begin{gather}
\sum_{\nu=1}^r \left( w_{\nu j} \frac{\partial w_{i\kappa}}{\partial \varphi_\nu} + w_{\nu i} \frac{\partial w_{\kappa j}}{\partial \varphi_\nu} + w_{\nu\kappa} \frac{\partial w_{ji}}{\partial \varphi_\nu} \right) = 0 \tag{6} \\
\range{i, \kappa, j = 1 \cdots r} \notag
\end{gather}
identically. But these necessary conditions for the existence of such a function group are also sufficient, as we will now prove.

We assume that the $r^2$ given functions $w_{i\kappa}$ of the quantities $\varphi_1, \dots, \varphi_r$ satisfy equations \hyperlink{lie-tg-II-en-Kap-13-Eq-5}{(5)} and \hyperlink{lie-tg-II-en-Kap-13-Eq-6}{(6)} identically.

If we had already proved that in a suitable number $2n$ of variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ there exists an $r$-term function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ for which relations \hyperlink{lie-tg-II-en-Kap-13-Eq-4}{(4)} hold, we would get, for any two functions $F$ and $\Phi$ of $\varphi_1, \dots, \varphi_r$, the equation
\hypertarget{lie-tg-II-en-Kap-13-Eq-7}{}
\begin{equation}\tag{7}
\left\{
\begin{aligned}
(F \Phi)_{xp} &= \sum_{i,\,\kappa}^{1 \cdots r} \frac{\partial F}{\partial \varphi_i} \frac{\partial \Phi}{\partial \varphi_\kappa} (\varphi_i \varphi_\kappa)_{xp} \\
&= \sum_{i,\,\kappa}^{1 \cdots r} w_{i\kappa}(\varphi_1 \cdot \cdot \varphi_r) \frac{\partial F}{\partial \varphi_i} \frac{\partial \Phi}{\partial \varphi_\kappa}.
\end{aligned}
\right.
\end{equation}
If, on the other hand, we do not yet know whether such a function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ actually exists\,---\,and that is where we stand for now\,---\,then the symbol
\[
(F(\varphi_1, \dots, \varphi_r),\quad \Phi(\varphi_1, \dots, \varphi_r))_{xp}
\]
has no meaning at all. But the expression on the second line of formula \hyperlink{lie-tg-II-en-Kap-13-Eq-7}{(7)} has a meaning in either case. We therefore introduce a new symbol for this expression by setting
\hypertarget{lie-tg-II-en-Kap-13-Eq-8}{}
\begin{equation}\tag{8}
\sum_{i,\,\kappa}^{1 \cdots r} w_{i\kappa}(\varphi_1, \dots, \varphi_r) \frac{\partial F}{\partial \varphi_i} \frac{\partial \Phi}{\partial \varphi_\kappa} = |F \Phi|.
\end{equation}

\leavevmode \Folio{236}{Chapter 13}{lie-II-contents}{\PrintNumber{236}{236}} The new symbol $|\ |$ includes the old symbol $(\ )_{xp}$ as a special case. For if we take $r$ equal to $2n$, write in place of $\varphi_1, \dots, \varphi_{2n}$, in order, $p_1, \dots, p_n$, $x_1, \dots, x_n$, and finally set all the $w_{i\kappa}$ except
\begin{align*}
&w_{1, n+1} = w_{2, n+2} = \cdots = w_{n, 2n} = 1 \\
&w_{n+1, 1} = w_{n+2, 2} = \cdots = w_{2n, n} = - 1
\end{align*}
equal to zero, then equations \hyperlink{lie-tg-II-en-Kap-13-Eq-5}{(5)} and \hyperlink{lie-tg-II-en-Kap-13-Eq-6}{(6)} hold identically; and if $U$ and $V$ denote arbitrary functions of $x_1, \dots, x_n$, $p_1, \dots, p_n$, then
\[
|U V| = \sum_{i=1}^n \left(\frac{\partial U}{\partial p_i} \frac{\partial V}{\partial x_i} - \frac{\partial U}{\partial x_i} \frac{\partial V}{\partial p_i}\right) = (U V)_{xp}.
\]

The new symbol $|\ |$ has the characteristic properties of the old symbol $(\ )_{xp}$.

First of all, because $w_{i\kappa} + w_{\kappa i} \equiv 0$, the identity
\hypertarget{lie-tg-II-en-Kap-13-Eq-9}{}
\begin{equation}\tag{9}
|F \Phi| + |\Phi F| \equiv 0
\end{equation}
holds, which shows, among other things, that the expression $|F F|$ always vanishes. Further, the expression $|\varphi_i \varphi_\kappa|$ clearly has the value $w_{i\kappa}$, and the expression
\[
\sum_{\nu=1}^r w_{\nu j} \frac{\partial w_{i\kappa}}{\partial \varphi_\nu}
\]
consequently has the value $||\varphi_i \varphi_\kappa| \varphi_j|$. But since the functions $w_{i\kappa}(\varphi_1, \dots, \varphi_r)$ satisfy equations \hyperlink{lie-tg-II-en-Kap-13-Eq-6}{(6)} identically, we have the further identity
\hypertarget{lie-tg-II-en-Kap-13-Eq-10}{}
\begin{equation}\tag{10}
||\varphi_i \varphi_\kappa| \varphi_j| + ||\varphi_\kappa \varphi_j| \varphi_i| + ||\varphi_j \varphi_i| \varphi_\kappa| \equiv 0
\end{equation}
for any numbers $i$, $\kappa$, $j$ in the sequence $1, 2, \dots, r$.

It is natural to suppose that an identity of this form holds for any three functions $F$, $\Phi$, $\Psi$ of $\varphi_1, \dots, \varphi_r$ as well. To prove that this supposition is correct, we proceed as follows.

From the two identities
\begin{align*}
|\varphi_i F| &\equiv \sum_{\nu=1}^r |\varphi_i \varphi_\nu| \cdot \frac{\partial F}{\partial \varphi_\nu} \\
|\varphi_\kappa F| &\equiv \sum_{\nu=1}^r |\varphi_\kappa \varphi_\nu| \cdot \frac{\partial F}{\partial \varphi_\nu}
\end{align*}
we get in the usual way
\[
|\varphi_i |\varphi_\kappa F|| - |\varphi_\kappa |\varphi_i F|| \equiv \sum_{\nu=1}^r \{|\varphi_i |\varphi_\kappa \varphi_\nu|| - |\varphi_\kappa |\varphi_i \varphi_\nu||\} \frac{\partial F}{\partial \varphi_\nu},
\]
\Folio{237}{Chapter 13}{lie-II-contents}{\PrintNumber{237}{237}} hence, by \hyperlink{lie-tg-II-en-Kap-13-Eq-10}{(10)},
\hypertarget{lie-tg-II-en-Kap-13-Eq-11}{}
\begin{equation}\tag{11}
|\varphi_i |\varphi_\kappa F|| - |\varphi_\kappa |\varphi_i F|| \equiv ||\varphi_i \varphi_\kappa| F|.
\end{equation}

Likewise, from the identities
\begin{align*}
|\varphi_i \Phi| &\equiv \sum_{\nu=1}^r |\varphi_i \varphi_\nu| \frac{\partial \Phi}{\partial \varphi_\nu} \\
|F \Phi| &\equiv \sum_{\nu=1}^r |F \varphi_\nu| \frac{\partial \Phi}{\partial \varphi_\nu}
\end{align*}
we get the following:
\[
|\varphi_i |F \Phi|| - |F |\varphi_i \Phi|| \equiv \sum_{\nu=1}^r \left\{|\varphi_i |F \varphi_\nu|| - |F |\varphi_i \varphi_\nu||\right\} \frac{\partial \Phi}{\partial \varphi_\nu}.
\]
By \hyperlink{lie-tg-II-en-Kap-13-Eq-11}{(11)} its right-hand side takes the form
\[
\sum_{\nu=1}^r ||\varphi_i F| \varphi_\nu| \frac{\partial \Phi}{\partial \varphi_\nu} \equiv ||\varphi_i F| \Phi|;
\]
thus we have
\hypertarget{lie-tg-II-en-Kap-13-Eq-12}{}
\begin{equation}\tag{12}
|\varphi_i |F \Phi|| - |F |\varphi_i \Phi|| \equiv ||\varphi_i F| \Phi|.
\end{equation}

Finally, from
\begin{align*}
|F \Psi| &\equiv \sum_{\nu=1}^r |F \varphi_\nu| \frac{\partial \Psi}{\partial \varphi_\nu} \\
|\Phi \Psi| &\equiv \sum_{\nu=1}^r |\Phi \varphi_\nu| \frac{\partial \Psi}{\partial \varphi_\nu}
\end{align*}
we get the identity
\[
|F |\Phi \Psi|| - |\Phi |F \Psi|| \equiv \sum_{\nu=1}^r \left\{|F |\Phi \varphi_\nu|| - |\Phi |F \varphi_\nu||\right\} \frac{\partial \Psi}{\partial \varphi_\nu},
\]
and if we use \hyperlink{lie-tg-II-en-Kap-13-Eq-12}{(12)} to rewrite the right-hand side, we get
\hypertarget{lie-tg-II-en-Kap-13-Eq-13}{}
\begin{equation}\tag{13}
|F |\Phi \Psi|| - |\Phi |F \Psi|| \equiv ||F \Phi| \Psi|,
\end{equation}
or, what amounts to the same thing,
\hypertarget{lie-tg-II-en-Kap-13-Eq-14}{}
\begin{equation}\tag{14}
||F \Phi| \Psi| + ||\Phi \Psi| F| + ||\Psi F| \Phi| \equiv 0.
\end{equation}
This confirms our supposition, and we have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{13}{2}\textit{If the $r^2$ functions $w_{i\kappa}$ of the variables $\varphi_1, \dots, \varphi_r$ are such that the equations}
\hypertarget{lie-tg-II-en-Kap-13-Eq-15}{}
\begin{gather}
\left\{
\begin{gathered}
w_{i\kappa}(\varphi_1, \dots, \varphi_r) + w_{\kappa i}(\varphi_1, \dots, \varphi_r) = 0 \\
\sum_{\nu=1}^r \left\{ w_{\nu j} \frac{\partial w_{i\kappa}}{\partial \varphi_\nu} + w_{\nu i} \frac{\partial w_{\kappa j}}{\partial \varphi_\nu} + w_{\nu\kappa} \frac{\partial w_{ji}}{\partial \varphi_\nu} \right\} = 0
\end{gathered}
\right. \tag{15} \\
\range{i, \kappa, j = 1 \cdots r} \notag
\end{gather}
\textit{hold identically, and we set} \Folio{238}{Chapter 13}{lie-II-contents}{\PrintNumber{238}{238}}
\[
\sum_{i,\,\kappa}^{1 \cdots r} w_{i\kappa}(\varphi_1, \dots, \varphi_r) \cdot \frac{\partial F}{\partial \varphi_i} \frac{\partial \Phi}{\partial \varphi_\kappa} = |F \Phi|,
\]
\textit{then any three functions $F$, $\Phi$, $\Psi$ of the $\varphi_\kappa$ always satisfy the identity}
\begin{equation}\tag{14}
||F \Phi| \Psi| + ||\Phi \Psi| F| + ||\Psi F| \Phi| \equiv 0.
\end{equation}

Clearly identity \hyperlink{lie-tg-II-en-Kap-13-Eq-14}{(14)} is a generalization of the Jacobi identity.

With these preparations, we turn to answering the question posed on \hyperlink{lie-tg-II-en-S-234}{p.~234} f. Suppose, then, that we are given $r^2$ functions $w_{i\kappa}$ of $\varphi_1, \dots, \varphi_r$ satisfying equations \hyperlink{lie-tg-II-en-Kap-13-Eq-15}{(15)} identically, and ask whether there is an $r$-term function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ for which precisely the relations
\begin{equation}\tag{4}
(\varphi_i \varphi_\kappa)_{xp} = w_{i\kappa}(\varphi_1, \dots, \varphi_r) \range{i, \kappa = 1 \cdots r}
\end{equation}
hold. To answer this question we proceed as follows: we seek $r = 2m + q$ independent functions $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$ of $\varphi_1, \dots, \varphi_r$ for which relations of the form
\[
|P_i X_i| = 1, \quad |P_i P_\kappa| = |P_i X_\kappa| = |X_i X_\kappa| = 0
\]
hold. Once we have done this, we will be able at once to exhibit an $r$-term function group of the required kind; we will thus find that the answer to our question is yes.

If all the expressions $|\varphi_i \varphi_\kappa|$ vanish identically, we can at once exhibit $2m + q = r$ independent functions $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$ of the desired kind. We simply set $\varphi_1 = P_1,\allowbreak{} \allowbreak{}\dots, \varphi_r = P_r$, and then the relations $|P_i P_\kappa| = 0$ hold automatically. In this case the number $m$ is zero and $q = r$.

From now on we assume that not all the $|\varphi_i \varphi_\kappa|$ vanish identically, and in particular that not all the $|\varphi_1 \varphi_\kappa|$ are identically zero.

We first set $P_1 = \varphi_1$ and look for a function $F$ of $\varphi_1, \dots, \varphi_r$ that satisfies the condition
\[
|P_1 F| = \sum_{\kappa=1}^r w_{1\kappa}(\varphi_1, \dots, \varphi_r) \frac{\partial F}{\partial \varphi_\kappa} = 1.
\]
We choose any solution of this linear partial differential equation for $F$ and call it $X_1$. The fact that this $X_1$ is independent of $P_1$ follows from the identity $|P_1 X_1| = 1$.

We now form the two linear partial differential equations \Folio{239}{Chapter 13}{lie-II-contents}{\PrintNumber{239}{239}}
\hypertarget{lie-tg-II-en-Kap-13-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{aligned}
|P_1 f| &= \sum_{\kappa=1}^r |P_1 \varphi_\kappa| \frac{\partial f}{\partial \varphi_\kappa} = 0 \\
|X_1 f| &= \sum_{\kappa=1}^r |X_1 \varphi_\kappa| \frac{\partial f}{\partial \varphi_\kappa} = 0.
\end{aligned}
\right.
\end{equation}
They are independent, for they do not have all their solutions in common, as we can see just by substituting $X_1$ for $f$. Moreover, they form a two-term complete system: using identity \hyperlink{lie-tg-II-en-Kap-13-Eq-14}{(14)}, we get
\[
|P_1 |X_1 f|| - |X_1 |P_1 f|| \equiv ||P_1 X_1| f| \equiv |1 f| \equiv 0.
\]
It follows that there are exactly $r - 2$ independent functions $\varphi_1', \dots, \varphi_{r-2}'$ of $\varphi_1, \dots, \varphi_r$ that satisfy both equations \hyperlink{lie-tg-II-en-Kap-13-Eq-16}{(16)}. These functions $\varphi_1', \dots, \varphi_{r-2}'$ are independent of $P_1$ and $X_1$; for if we had, say,
\[
P_1 \equiv \Omega(X_1, \varphi_1', \dots, \varphi_{r-2}'),
\]
we would get the absurd equation $|P_1 X_1| = 1 = |\Omega X_1| = 0$\Sic{2-K081}.

Once $\varphi_1', \dots, \varphi_{r-2}'$ have been found, we compute the expressions $|\varphi_i' \varphi_\kappa'|$. If they all vanish, we set $P_2 = \varphi_1',\allowbreak{} \allowbreak{}\dots, P_{r-1} = \varphi_{r-2}'$, and already have the desired system of functions $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$; the number $m$ equals $1$ and $q$ equals $r - 2$. If, on the other hand, not all the $|\varphi_i' \varphi_\kappa'|$ vanish, which of course can happen only when $r > 3$, we may assume, for example, that not all the $|\varphi_1' \varphi_\kappa'|$ are zero. We then set $P_2 = \varphi_1'$ and form the equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-16p}{}
\begin{equation}\tag{16$'$}
|P_1 f| = 0, \quad |X_1 f| = 0, \quad |P_2 f| = 1.
\end{equation}

To find a function $f$ of $\varphi_1, \dots, \varphi_r$ satisfying these conditions, we first look for a function $W$ of $\varphi_1, \dots, \varphi_r$ and $f$ that satisfies the equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{gathered}
A_1(W) = |P_1 W| = 0, \quad A_2(W) = |X_1 W| = 0, \\
A_3(W) = |P_2 W| + \frac{\partial W}{\partial f} = 0.
\end{gathered}
\right.
\end{equation}
These three linear partial differential equations, which are clearly independent, form a three-term complete system in the variables $\varphi_1, \dots, \varphi_r,\allowbreak{} f$, for using identity \hyperlink{lie-tg-II-en-Kap-13-Eq-14}{(14)} we get
\begin{align*}
A_1(A_2(W)) - A_2(A_1(W)) &\equiv ||P_1 X_1|\; W| \equiv |1\; W| \equiv 0 \\
A_1(A_3(W)) - A_3(A_1(W)) &\equiv ||P_1 P_2|\; W| \equiv |0\; W| \equiv 0 \\
A_2(A_3(W)) - A_3(A_2(W)) &\equiv ||X_1 P_2|\; W| \equiv |0\; W| \equiv 0.
\end{align*}
\Folio{240}{Chapter 13}{lie-II-contents}{\PrintNumber{240}{240}} Now if all the solutions of the three-term complete system \hyperlink{lie-tg-II-en-Kap-13-Eq-17}{(17)} were independent of $f$, so that system \hyperlink{lie-tg-II-en-Kap-13-Eq-17}{(17)} included the equation $\frac{\partial W}{\partial f} = 0$, the two equations $|P_1 W| = 0$ and $|X_1 W| = 0$ would imply the equation $|P_2 W| = 0$, and consequently, contrary to our assumption, the expressions $|P_2 \varphi_\kappa'|$ would all vanish. We conclude that the complete system \hyperlink{lie-tg-II-en-Kap-13-Eq-17}{(17)} must have a solution $W(\varphi_1, \dots, \varphi_r,\allowbreak{} f)$ that actually contains $f$. But if we set this solution equal to a constant,
\[
W(\varphi_1, \dots, \varphi_r, f) = \mathrm{const.},
\]
and suppose we solve the equation just written with respect to $f$, we get, as is well known, a solution $f$ of equations \hyperlink{lie-tg-II-en-Kap-13-Eq-16p}{$(16')$}.

Let us suppose we have found a solution of equations \hyperlink{lie-tg-II-en-Kap-13-Eq-16p}{$(16')$} by the method just described, and call it $X_2$. Then $P_1$, $X_1$, $P_2$, $X_2$ are clearly independent and satisfy the desired relations
\hypertarget{lie-tg-II-en-Kap-13-Eq-18}{}
\begin{equation}\tag{18}
\left\{
\begin{gathered}
|P_1 X_1| = |P_2 X_2| = 1, \\
|P_1 P_2| = |P_1 X_2| = |X_1 P_2| = |X_1 X_2| = 0.
\end{gathered}
\right. \Sic{2-R3.19} \end{equation}

Now we set up the four linear partial differential equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-19}{}
\begin{equation}\tag{19}
|P_1 f| = 0, \quad |X_1 f| = 0, \quad |P_2 f| = 0, \quad |X_2 f| = 0
\end{equation}
in the variables $\varphi_1, \dots, \varphi_r$. None of these equations is a consequence of the others, as we see at once if we give $f$ in turn the values $X_1$, $P_1$, $X_2$, $P_2$. Further, using identity \hyperlink{lie-tg-II-en-Kap-13-Eq-14}{(14)} and relations \hyperlink{lie-tg-II-en-Kap-13-Eq-18}{(18)}, we see that equations \hyperlink{lie-tg-II-en-Kap-13-Eq-19}{(19)} form a four-term complete system. This complete system has exactly $r - 4$ independent solutions $\varphi_1'', \dots, \varphi_{r-4}''$, which clearly are independent of $P_1$, $X_1$, $P_2$, $X_2$ as well.

It is clear how to proceed from here and there is no need to explain it. In short, we do succeed in the end in finding $2m + q = r$ independent functions $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$ of $\varphi_1, \dots, \varphi_r$ that satisfy the relations
\hypertarget{lie-tg-II-en-Kap-13-Eq-20}{}
\begin{gather}
|P_i P_j| = |P_i X_\kappa| = |X_\pi X_\kappa| = 0 \quad \range{i \neq \kappa}, \quad |P_i X_i| = 1 \tag{20} \\
\range{i, j = 1 \cdots m + q;\; \pi, \kappa = 1 \cdots m} \notag \Sic{2-K082} \end{gather}
identically.

Once $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$ have been found as functions of $\varphi_1, \dots, \varphi_r$, we can also, conversely, express $\varphi_1, \dots, \varphi_r$ as functions of $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$. If we then let $F$ and $\Phi$ be any two functions of $\varphi_1, \dots, \varphi_r$, we get \Folio{241}{Chapter 13}{lie-II-contents}{\PrintNumber{241}{241}}
\begin{align*}
|F \Phi| &= \sum_{i,\,\kappa}^{1 \cdots m+q} |P_i P_\kappa| \frac{\partial F}{\partial P_i} \frac{\partial \Phi}{\partial P_\kappa} + \sum_{i,\,\kappa}^{1 \cdots m} |X_i X_\kappa| \frac{\partial F}{\partial X_i} \frac{\partial \Phi}{\partial X_\kappa} + \\
&\quad + \sum_{i=1}^{m+q} \sum_{\kappa=1}^m |P_i X_\kappa| \left\{ \frac{\partial F}{\partial P_i} \frac{\partial \Phi}{\partial X_\kappa} - \frac{\partial F}{\partial X_\kappa} \frac{\partial \Phi}{\partial P_i} \right\},
\end{align*}
or, by relations \hyperlink{lie-tg-II-en-Kap-13-Eq-20}{(20)},
\[
|F \Phi| = \sum_{\mu=1}^m \left( \frac{\partial F}{\partial P_\mu} \frac{\partial \Phi}{\partial X_\mu} - \frac{\partial F}{\partial X_\mu} \frac{\partial \Phi}{\partial P_\mu} \right).
\]
In particular,
\[
|\varphi_i \varphi_\kappa| = w_{i\kappa}(\varphi_1, \dots, \varphi_r) = \sum_{\mu=1}^m \left( \frac{\partial \varphi_i}{\partial P_\mu} \frac{\partial \varphi_\kappa}{\partial X_\mu} - \frac{\partial \varphi_i}{\partial X_\mu} \frac{\partial \varphi_\kappa}{\partial P_\mu} \right),
\]
which we can also write as
\[
\sum_{\nu=1}^n \left( \frac{\partial \varphi_i}{\partial P_\nu} \frac{\partial \varphi_\kappa}{\partial X_\nu} - \frac{\partial \varphi_i}{\partial X_\nu} \frac{\partial \varphi_\kappa}{\partial P_\nu} \right) = w_{i\kappa}(\varphi_1, \dots, \varphi_r)
\]
if, along with $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$, we introduce as independent variables any further quantities $P_{m+q+1}, \dots, P_n$, $X_{m+1}, \dots, X_n$ that do not occur in $\varphi_1, \dots, \varphi_r$. With these choices, $\varphi_1(X,\allowbreak{} P), \dots, \varphi_r(X,\allowbreak{} P)$ clearly determine an $r$-term function group in the variables $X_1, \dots, X_n$, $P_1, \dots, P_n$, and one that meets the requirements posed on \hyperlink{lie-tg-II-en-S-238}{p.~238}.

This, incidentally, gives us every $r$-term function group in the $2n$ variables $X_1, \dots, X_n$, $P_1, \dots, P_n$ of the required kind. For if $\psi_1, \dots, \psi_r$ are independent functions of $X_1', \dots, X_n'$, $P_1', \dots, P_n'$ that satisfy the relations
\[
(\psi_i \psi_\kappa)_{X' P'} = w_{i\kappa}(\psi_1, \dots, \psi_r) \range{i, \kappa = 1 \cdots r}
\]
identically, then by \hyperlink{lie-tg-II-en-Thm-26}{Theorem~26}, \hyperlink{lie-tg-II-en-S-209}{p.~209} there is always a contact transformation of the form
\begin{gather*}
Z' = Z + \Omega(X, P), \quad X_i' = \Xi_i(X, P), \quad P_i' = \Pi_i(X, P) \\
\range{i = 1 \cdots n}
\end{gather*}
that takes $\varphi_1(X,\allowbreak{} P), \dots, \varphi_r(X,\allowbreak{} P)$ into the respective functions $\psi_1(X',\allowbreak{} P'), \dots, \psi_r(X',\allowbreak{} P')$. Conversely, if we apply any contact transformation of the stated form to the function group $\varphi_1(X,\allowbreak{} P), \dots, \varphi_r(X,\allowbreak{} P)$, we of course always get another function group of the same kind.

We thus have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{37}\textit{If, at least for some values of $n$, there is to be an $r$-term function group in the $2n$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ containing $r$ independent functions} \Folio{242}{Chapter 13}{lie-II-contents}{\PrintNumber{242}{242}} \textit{$\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ for which relations of the form}
\hypertarget{lie-tg-II-en-Kap-13-Eq-21}{}
\begin{equation}\tag{21}
(\varphi_i \varphi_\kappa)_{xp} = w_{i\kappa}(\varphi_1, \dots, \varphi_r) \range{i, \kappa = 1 \cdots r}
\end{equation}
\textit{hold with prescribed functions $w_{i\kappa}$, then it is necessary and sufficient that the functions $w_{i\kappa}$ of the quantities $\varphi_1, \dots, \varphi_r$ satisfy all the equations}
\hypertarget{lie-tg-II-en-Kap-13-Eq-22}{}
\begin{gather}
\left\{
\begin{gathered}
w_{i\kappa}(\varphi_1, \dots, \varphi_r) + w_{\kappa i}(\varphi_1, \dots, \varphi_r) = 0 \\
\sum_{\nu=1}^r \left\{ w_{\nu j} \frac{\partial w_{i\kappa}}{\partial \varphi_\nu} + w_{\nu i} \frac{\partial w_{\kappa j}}{\partial \varphi_\nu} + w_{\nu\kappa} \frac{\partial w_{ji}}{\partial \varphi_\nu} \right\} = 0
\end{gathered}
\right. \tag{22} \\
\range{i, \kappa, j = 1 \cdots r} \notag
\end{gather}
\textit{identically. If these conditions are met and we have in the $2n$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ an $r$-term function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ for which relations} \hyperlink{lie-tg-II-en-Kap-13-Eq-21}{(21)} \textit{hold, then we find all other such function groups in $2n$ variables by applying the most general contact transformation of the form}
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = \Xi_i(x, p), \quad p_i' = \Pi_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{to $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$.}\EDNote{fn72}{242}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania 1888.}

Given $r^2$ functions $w_{i\kappa}(\varphi_1, \dots, \varphi_r)$ satisfying equations \hyperlink{lie-tg-II-en-Kap-13-Eq-22}{(22)}\Sic{2-K083} identically, in general we can find only by integration an $r$-term function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ for which relations \hyperlink{lie-tg-II-en-Kap-13-Eq-21}{(21)} hold. The argument above shows, moreover, that at most we need to integrate linear partial differential equations of first order, or, what amounts to the same thing, carry out \textit{the integration of simultaneous systems of ordinary differential equations}. On the other hand, we can find \textit{without} integration the integers $m$ and $q$ that occur in the canonical form $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$ of the unknown function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$.

For $q$ is clearly the number of independent excellent functions that the function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ contains. Thus, as on \hyperlink{lie-tg-II-en-S-191}{p.~191}, we find $q$ by examining the determinant $\sum \pm (\varphi_1 \varphi_1) \cdots (\varphi_r \varphi_r)$ or, what amounts to the same thing, by examining the determinant
\[
\begin{vmatrix}
w_{11}(\varphi) & \cdot & w_{1r}(\varphi) \\
\cdot & \cdot & \cdot \\
w_{r1}(\varphi) & \cdot & w_{rr}(\varphi)
\end{vmatrix}.
\]
\Folio{243}{Chapter 13}{lie-II-contents}{\PrintNumber{243}{243}} If this determinant vanishes identically along with all its minors of the $(r - 1)$-th, $\cdots$ $(r - h + 1)$-th orders, but not all its minors of $(r - h)$-th order vanish, then $q$ equals $h$. Once we have found $q$, we find $m$ from the equation $2m = r - q$.

We should add that, without integration, we can also give the smallest number $2n$ of variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ in which there is an $r$-term function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ for which the given relations \hyperlink{lie-tg-II-en-Kap-13-Eq-21}{(21)} hold. It is clear that this smallest number $2n$ has the value $2(m + q)$; for in $2n = 2(m + q)$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ there clearly is an $r$-term function group of the kind in question, but in $2n < 2(m + q)$ variables there is no such function group. For a $(2m + q)$-term function group in $2n < 2(m + q)$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ can never (cf. \hyperlink{lie-tg-II-en-S-176}{p.~176}, Proposition~5) have a canonical form of the shape
\[
P_1, \dots, P_{m+q}, \quad X_1, \dots, X_m.
\]

\begin{kleindruck}

Part of the argument that led to \hyperlink{lie-tg-II-en-Thm-37}{Theorem~37}, \hyperlink{lie-tg-II-en-S-241}{p.~241} can be put a little differently.

Let us return to the point we had reached on \hyperlink{lie-tg-II-en-S-238}{p.~238} after \hyperlink{lie-tg-II-en-Kap-13-Satz-2}{Proposition~2}. As before, suppose we are given $r^2$ functions $w_{i\kappa}$ of $\varphi_1, \dots, \varphi_r$ satisfying equations \hyperlink{lie-tg-II-en-Kap-13-Eq-15}{(15)} identically. We now look for $r = 2m + q$ independent functions $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$ for which relations of the form
\[
|P_i X_i| = 1, \quad |P_i P_\kappa| = |P_i X_\kappa| = |X_i X_\kappa| = 0
\]
hold.

At first we proceed just as before. If not all the $|\varphi_i \varphi_\kappa|$ vanish identically, we find, as on \hyperlink{lie-tg-II-en-S-238}{p.~238} f., $r$ independent functions $P_1$, $X_1$, $\varphi_1', \dots, \varphi_{r-2}'$ of the $\varphi$ such that the equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-23}{}
\begin{gather}
|P_1 X_1| = 1, \quad |P_1 \varphi_\kappa'| = 0, \quad |X_1 \varphi_\kappa'| = 0 \tag{23} \\
\range{\kappa = 1 \cdots r - 2} \notag
\end{gather}
hold identically. But now we form the two identities (cf. \hyperlink{lie-tg-II-en-Kap-13-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-237}{p.~237})
\begin{gather*}
||\varphi_i' \varphi_\kappa'| P_1| + ||\varphi_\kappa' P_1| \varphi_i'| + ||P_1 \varphi_i'| \varphi_\kappa'| \equiv 0 \\
||\varphi_i' \varphi_\kappa'| X_1| + ||\varphi_\kappa' X_1| \varphi_i'| + ||X_1 \varphi_i'| \varphi_\kappa'| \equiv 0,
\end{gather*}
which, by relations \hyperlink{lie-tg-II-en-Kap-13-Eq-23}{(23)}, take the form
\[
||\varphi_i' \varphi_\kappa'| P_1| \equiv 0, \quad ||\varphi_i' \varphi_\kappa'| X_1| \equiv 0.
\]
This shows that, along with $\varphi_1', \dots, \varphi_{r-2}'$, each $|\varphi_i' \varphi_\kappa'|$ is also a solution of the two-term complete system $|P_1 f| = 0$, $|X_1 f| = 0$, and since every solution of this complete system can be expressed as \Folio{244}{Chapter 13}{lie-II-contents}{\PrintNumber{244}{244}} a function of $\varphi_1', \dots, \varphi_{r-2}'$ alone, it follows that relations of the form
\hypertarget{lie-tg-II-en-Kap-13-Eq-24}{}
\begin{equation}\tag{24}
|\varphi_i' \varphi_\kappa'| = \bar{w}_{i\kappa}(\varphi_1', \dots, \varphi_{r-2}') \range{i, \kappa = 1 \cdots r - 2}
\end{equation}
hold.

If not all the $\bar{w}_{i\kappa}$ are identically zero\,---\,if, say, not all the $\bar{w}_{1\kappa}$ are\,---\,then we set $P_2 = \varphi_1'$ and look for a function $F$ of $\varphi_1', \dots, \varphi_{r-2}'$ satisfying the condition
\[
|P_2 F| = \sum_{\kappa=1}^{r-2} \bar{w}_{1\kappa}(\varphi_1', \dots, \varphi_{r-2}') \frac{\partial F}{\partial \varphi_\kappa'} = 1.
\]
If $F(\varphi_1', \dots, \varphi_{r-2}')$ is a solution of this linear partial differential equation in the variables $\varphi_1', \dots, \varphi_{r-2}'$, we set $X_2 = F(\varphi_1', \dots, \varphi_{r-2}')$ and then form the two linear partial differential equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-25}{}
\begin{equation}\tag{25}
\left\{
\begin{aligned}
|P_2 f| &= \sum_{\kappa=1}^{r-2} |P_2 \varphi_\kappa'| \frac{\partial f}{\partial \varphi_\kappa'} = 0 \\
|X_2 f| &= \sum_{\kappa=1}^{r-2} |X_2 \varphi_\kappa'| \frac{\partial f}{\partial \varphi_\kappa'} = 0
\end{aligned}
\right.
\end{equation}
in the variables $\varphi_1', \dots, \varphi_{r-2}'$. Equations~\hyperlink{lie-tg-II-en-Kap-13-Eq-25}{(25)} are clearly independent and also form a two-term complete system, for we get
\[
|P_2 |X_2 f|| - |X_2 |P_2 f|| \equiv ||P_2 X_2| f| \equiv |1 f| \equiv 0.
\]
They therefore have exactly $r - 4$ independent solutions $\varphi_1'', \dots, \varphi_{r-4}''$ in common. It is also easy to see that $P_2$, $X_2$, $\varphi_1'', \dots, \varphi_{r-4}''$ are independent functions of $\varphi_1', \dots, \varphi_{r-2}'$ and that each $|\varphi_i'' \varphi_\kappa''|$ can be written as a function of $\varphi_1'', \dots, \varphi_{r-4}''$ alone.

We now treat the system of functions $\varphi_1'', \dots, \varphi_{r-4}''$ just as we treated the system $\varphi_1', \dots, \varphi_{r-2}'$ before, and, continuing in this way, we finally reach $r$ independent functions $P_1, \dots, P_{m+q}$, $X_1, \dots, X_m$ of the $\varphi$ that satisfy the desired relations
\[
|P_i X_i| = 1, \quad |P_i P_\kappa| = |P_i X_\kappa| = |X_i X_\kappa| = 0.
\]
The rest then goes as on \hyperlink{lie-tg-II-en-S-240}{p.~240} f.

\end{kleindruck}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{63}

We now want to make the general problem treated in the preceding paragraph a little more specific. We will ask under what conditions it is possible to choose the number $n$ so that there is a \textit{homogeneous} $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ with the following properties: it is to contain $r$ independent functions $h_1, \dots, h_r$ that are \Folio{245}{Chapter 13}{lie-II-contents}{\PrintNumber{245}{245}} homogeneous of first order in the $p$, and these $r$ functions are to satisfy prescribed relations of the form
\hypertarget{lie-tg-II-en-Kap-13-Eq-26}{}
\begin{equation}\tag{26}
(h_i h_\kappa)_{xp} = w_{i\kappa}(h_1, \dots, h_r) \range{i, \kappa = 1 \cdots r}.
\end{equation}

For a function group of the required kind to exist, the functions $w_{i\kappa}$ must, by \hyperlink{lie-tg-II-en-Kap-13-Satz-1}{Proposition~1}, \hyperlink{lie-tg-II-en-S-234}{p.~234}, satisfy the equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-27}{}
\begin{gather}
\left\{
\begin{gathered}
w_{i\kappa}(h_1, \dots, h_r) + w_{\kappa i}(h_1, \dots, h_r) = 0 \\
\sum_{\nu=1}^r \left\{ w_{j\nu} \frac{\partial w_{i\kappa}}{\partial h_\nu} + w_{i\nu} \frac{\partial w_{\kappa j}}{\partial h_\nu} + w_{\kappa\nu} \frac{\partial w_{ji}}{\partial h_\nu} \right\} = 0
\end{gathered}
\right. \tag{27} \\
\range{i, \kappa, j = 1 \cdots r} \notag
\end{gather}
identically. In addition, the $w_{i\kappa}$ must now plainly be homogeneous functions of first order in $h_1, \dots, h_r$.

If these conditions are met, we can always suppose, by \hyperlink{lie-tg-II-en-Thm-37}{Theorem~37}, that we are given, say in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, an $r$-term function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ for which the relations
\hypertarget{lie-tg-II-en-Kap-13-Eq-28}{}
\begin{equation}\tag{28}
(\varphi_i \varphi_\kappa)_{xp} = w_{i\kappa}(\varphi_1, \dots, \varphi_r) \range{i, \kappa = 1 \cdots r}
\end{equation}
hold. To be sure, $\varphi_1, \dots, \varphi_r$ need not be homogeneous of first order in the $p$ at all, but we can show that there is always a contact transformation of the form
\hypertarget{lie-tg-II-en-Kap-13-Eq-29}{}
\begin{gather}
z' = z + \Omega(x, p), \quad x_i' = \Xi_i(x, p), \quad p_i' = \Pi_i(x, p) \tag{29} \\
\range{i = 1 \cdots n} \notag
\end{gather}
that transfers $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ to functions $H_1, \dots, H_r$ of $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ that are homogeneous of first order in the $p'$. These functions $H_1, \dots, H_r$ then satisfy the relations
\[
(H_i H_\kappa)_{x' p'} = w_{i\kappa}(H_1, \dots, H_r) \range{i, \kappa = 1 \cdots r}
\]
and so determine a homogeneous $r$-term function group of the required kind.

To show that there is such a contact transformation \hyperlink{lie-tg-II-en-Kap-13-Eq-29}{(29)}, it is enough to put the function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ in a canonical form $P_1, \dots, P_m$, $X_1, \dots, X_q$ {\footnotesize $(m + q = r,\, m > 0)$} in which the $P_i$ are homogeneous of first order and the $X_i$ homogeneous of order zero in $\varphi_1, \dots, \varphi_r$. For once we have such a canonical form, we can express $\varphi_1, \dots, \varphi_r$ as functions of $P_1, \dots, P_m$, $X_1, \dots, X_q$, and they are then plainly homogeneous of first order in $P_1, \dots, P_m$. If we now add \Folio{246}{Chapter 13}{lie-II-contents}{\PrintNumber{246}{246}} to $P_1, \dots, P_m$, $X_1, \dots, X_q$ functions $P_{m+1}, \dots, P_n$, $X_{q+1}, \dots, X_n$ of the $x$, $p$ such that $P_1, \dots, P_n$, $X_1, \dots, X_n$ becomes a canonical $2n$-term group, then by \hyperlink{lie-tg-II-en-Thm-13}{Theorem~13}, \hyperlink{lie-tg-II-en-S-130}{p.~130} there is a contact transformation of the form
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}.
\end{gather*}
It clearly transfers $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ to certain functions $H_1, \dots, H_r$ of $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ that are homogeneous of first order in the $p'$.

All that remains, then, is to find a canonical form $P_1, \dots, P_m$, $X_1, \dots, X_q$ {\footnotesize $(m + q = r,\, m > 0)$} of the function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ in which the $P$ become homogeneous functions of first order in $\varphi_1, \dots, \varphi_r$ and the $X$ homogeneous functions of order zero. That is what we will now do.

If all the $w_{i\kappa}(\varphi_1, \dots, \varphi_r)$ in equations \hyperlink{lie-tg-II-en-Kap-13-Eq-28}{(28)} vanished identically, we could set $P_1 = \varphi_1,\allowbreak{} \allowbreak{}\dots, P_r = \varphi_r$ and would already have a canonical form of the required kind. Let us therefore assume that not all the $w_{i\kappa}$, and in particular not all the $w_{1\kappa}$, are zero.

Under these assumptions we can choose $\varphi_1$ as the function $P_1$, and must first find a function $f$ of the quantities
\[
\frac{\varphi_2}{\varphi_1} = v_1, \dots, \frac{\varphi_r}{\varphi_1} = v_{r-1}
\]
that satisfies the relation $(\varphi_1 f)_{xp} = 1$ with $P_1 = \varphi_1$. For $f$ we thus get the condition
\hypertarget{lie-tg-II-en-Kap-13-Eq-30}{}
\begin{equation}
\sum_{\kappa=1}^{r-1} (\varphi_1 v_\kappa)_{xp} \frac{\partial f}{\partial v_\kappa} = 1,
\tag{30}
\end{equation}
whose coefficients $(\varphi_1 v_\kappa)_{xp}$ are plainly homogeneous of order zero in $\varphi_1, \dots, \varphi_r$ and hence functions of $v_1, \dots, v_{r-1}$ alone. Consequently \hyperlink{lie-tg-II-en-Kap-13-Eq-30}{(30)} is a linear partial differential equation of first order in the variables $v_1, \dots, v_{r-1}$. We choose any solution of this differential equation as $X_1$.

We now form, in the variables $\varphi_1, \dots, \varphi_r$, the two linear partial differential equations
\hypertarget{lie-tg-II-en-Kap-13-Eq-31}{}
\begin{equation}
\left\{
\begin{aligned}
(P_1 F) &= \sum_{\kappa=1}^{r} (P_1 \varphi_\kappa) \frac{\partial F}{\partial \varphi_\kappa} = 0 \\
(X_1 F) &= \sum_{\kappa=1}^{r} (X_1 \varphi_\kappa) \frac{\partial F}{\partial \varphi_\kappa} = 0,
\end{aligned}
\right.
\tag{31} \Sic{2-K084} \end{equation}
\Folio{247}{Chapter 13}{lie-II-contents}{\PrintNumber{247}{247}} which are clearly independent, and show in the usual way that they form a two-term complete system whose $r - 2$ independent solutions are independent of $P_1$ and $X_1$ and determine an $(r - 2)$-term function group in $x_1, \dots, x_n$, $p_1, \dots, p_n$.

If all $r - 2$ independent solutions $F_1, \dots, F_{r-2}$ of this complete system were homogeneous of order zero in the $\varphi$, then the $(F_i F_\kappa)$ would be homogeneous functions of degree $(- 1)$ in $\varphi_1, \dots, \varphi_r$. Since they can be expressed in terms of $F_1, \dots, F_{r-2}$ alone, they would therefore all have to vanish identically. In this case we would set $X_2 = F_1,\allowbreak{} \allowbreak{}\dots, X_{r-1} = F_{r-2}$, and $P_1,\allowbreak{} X_1,\allowbreak{} X_2, \dots, X_{r-1}$ would be a canonical form of our $r$-term function group of the kind we are looking for.

If, on the other hand, not all solutions of the complete system \hyperlink{lie-tg-II-en-Kap-13-Eq-31}{(31)} are homogeneous of order zero in the $\varphi$, then equations \hyperlink{lie-tg-II-en-Kap-13-Eq-31}{(31)} together with
\hypertarget{lie-tg-II-en-Kap-13-Eq-32}{}
\begin{equation}
\varphi_1 \frac{\partial F}{\partial \varphi_1} + \cdots + \varphi_r \frac{\partial F}{\partial \varphi_r} = 0
\tag{32}
\end{equation}
form a three-term complete system. This is very easy to see from the fact that the $(P_1 \varphi_\kappa)$ are homogeneous functions of first order and the $(X_1 \varphi_\kappa)$ homogeneous functions of order zero in $\varphi_1, \dots, \varphi_r$. Now let $\psi_2, \dots, \psi_{r-2}$ be independent solutions of this three-term complete system, and let $\varphi_1'$ be a function of $\varphi_1, \dots, \varphi_r$ satisfying equations \hyperlink{lie-tg-II-en-Kap-13-Eq-31}{(31)} and, in addition, the equation
\hypertarget{lie-tg-II-en-Kap-13-Eq-33}{}
\begin{equation}
\varphi_1 \frac{\partial F}{\partial \varphi_1} + \cdots + \varphi_r \frac{\partial F}{\partial \varphi_r} = F
\tag{33}
\end{equation} ---\,it is also very easy to see that there is such a function $\varphi_1'$. Then
\[
\varphi_1',\; \varphi_2' = \psi_2 \varphi_1', \dots, \varphi_{r-2}' = \psi_{r-2} \varphi_1'
\]
is a form of the $(r - 2)$-term function group we have been discussing. In the relations
\[
(\varphi_i' \varphi_\kappa')_{xp} = \overline{w}_{i\kappa}(\varphi_1', \dots, \varphi_{r-2}') \range{i, \kappa = 1 \cdots r - 2}
\]
that belong to this form of the group in question, the $\overline{w}_{i\kappa}$ are homogeneous functions of first order in $\varphi_1', \dots, \varphi_{r-2}'$. This follows from the fact that each $\varphi_i'$ and likewise each $(\varphi_i' \varphi_\kappa')$ is homogeneous of first order in $\varphi_1, \dots, \varphi_r$.

If we now treat the $(r - 2)$-term group $\varphi_1', \dots, \varphi_{r-2}'$ just as we have treated the $r$-term group $\varphi_1, \dots, \varphi_r$ so far, and continue in this way, we finally get the desired canonical \Folio{248}{Chapter 13}{lie-II-contents}{\PrintNumber{248}{248}} form $P_1, \dots, P_m$, $X_1, \dots, X_q$ of our $r$-term group, with the $P$ homogeneous of first order in the $\varphi$ and the $X$ homogeneous of order zero.

By the argument on \hyperlink{lie-tg-II-en-S-245}{p.~245} f., it has now been proved that, under the assumptions we made about the functions $w_{i\kappa}$, there is always a homogeneous $r$-term function group containing $r$ independent functions $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$ that satisfy the relations
\[
(h_i h_\kappa)_{xp} = w_{i\kappa}(h_1, \dots, h_r) \range{i, \kappa = 1 \cdots r} \Sic{2-K085} \]
and are homogeneous of first order in the $p$.

If we have an $r$-term function group $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$ of this kind in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, and apply to $h_1, \dots, h_r$ any homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-13-Eq-34}{}
\begin{equation}
x_i' = \Xi_i(x, p), \quad p_i' = \Pi_i(x, p) \range{i = 1 \cdots n}
\tag{34}
\end{equation}
in these variables, then of course in $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ we get $r$ independent functions $H_1(x',\allowbreak{} p'), \dots, H_r(x',\allowbreak{} p')$ that are homogeneous of first order in the $p'$ and satisfy the relations
\[
(H_i H_\kappa)_{x' p'} = w_{i\kappa}(H_1, \dots, H_r) \range{i, \kappa = 1 \cdots r}.
\]
Conversely, if $H_1(x',\allowbreak{} p'), \dots, H_r(x',\allowbreak{} p')$ are any $r$ independent functions of the kind just described, then by \hyperlink{lie-tg-II-en-Thm-34}{Theorem~34}, \hyperlink{lie-tg-II-en-S-229}{p.~229} there is always a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-13-Eq-34}{(34)} that transfers $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$ to the respective functions $H_1(x',\allowbreak{} p'), \dots, H_r(x',\allowbreak{} p')$.

We therefore have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{38}\textit{If, at least for some values of $n$, there is to be a homogeneous $r$-term function group in the $2n$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ containing $r$ independent functions $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$ that are homogeneous of first order in the $p$ and satisfy relations of the form}
\begin{equation}
(h_i h_\kappa)_{xp} = w_{i\kappa}(h_1, \dots, h_r) \range{i, \kappa = 1 \cdots r}
\tag{26}
\end{equation}
\textit{with prescribed functions $w_{i\kappa}$, then it is necessary and sufficient that the $w_{i\kappa}$ be homogeneous functions of first order in the $h$ and that they satisfy the equations}
\begin{equation}
\left\{
\begin{gathered}
w_{i\kappa}(h_1, \dots, h_r) + w_{\kappa i}(h_1, \dots, h_r) = 0 \\
\sum_{\nu=1}^{r} \left\{ w_{\nu j} \frac{\partial w_{i\kappa}}{\partial h_\nu} + w_{\nu i} \frac{\partial w_{\kappa j}}{\partial h_\nu} + w_{\nu \kappa} \frac{\partial w_{j i}}{\partial h_\nu} \right\} = 0 \\
\range{i, \kappa, j = 1 \cdots r}
\end{gathered}
\right.
\tag{27}
\end{equation}
\textit{identically. If these conditions are met and we have in the $2n$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ any} \Folio{249}{Chapter 13}{lie-II-contents}{\PrintNumber{249}{249}} \textit{homogeneous $r$-term function group $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$ of the kind in question, then we find all other such function groups in $2n$ variables by applying to $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$ the most general homogeneous contact transformation}
\[
x_i' = \Xi_i(x, p), \quad p_i' = \Pi_i(x, p) \range{i = 1 \cdots n}
\]
\textit{in $x_1, \dots, x_n$, $p_1, \dots, p_n$.}\EDNote{fn73}{249}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania 1888.}

Given $r^2$ functions $w_{i\kappa}(h_1, \dots, h_r)$ homogeneous of first order in the $h$ and satisfying equations \hyperlink{lie-tg-II-en-Kap-13-Eq-27}{(27)} identically, we can \textit{in any case, by integrating simultaneous systems of ordinary differential equations}, find a homogeneous $r$-term function group containing $r$ independent homogeneous functions $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$ of first order for which relations \hyperlink{lie-tg-II-en-Kap-13-Eq-26}{(26)} hold. On the other hand, we can always find \textit{without} integration the integers $m$ and $q$ that occur in the canonical form $P_1, \dots, P_m$, $X_1, \dots, X_q$ considered above for the unknown homogeneous function group $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$.

For the absolute value of the difference $m - q$ equals the number of independent excellent functions that the unknown function group $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$ contains. We can therefore find this difference in absolute value by the method described on \hyperlink{lie-tg-II-en-S-191}{p.~191}, by examining the determinant
\[
\begin{vmatrix}
w_{11}(h) & \cdot & w_{1r}(h) \\
\cdot & \cdot & \cdot \\
w_{r1}(h) & \cdot & w_{rr}(h)
\end{vmatrix}
\]
and its minors.

To find the sign of $m - q$ as well, note the following: the excellent functions of the group $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$ we are looking for are either all of order zero or not all of order zero, according as $q - m$ or $m - q$ is positive. We can decide which of these two cases occurs, using \hyperlink{lie-tg-II-en-S-219}{p.~219}, by examining the matrix
\[
\begin{vmatrix}
w_{11}(h) & \cdot & w_{1r}(h) \\
\cdot & \cdot & \cdot \\
w_{r1}(h) & \cdot & w_{rr}(h) \\
h_1 & \cdot & h_r
\end{vmatrix}.
\]

Once the number $m - q$ is known, we find $m$ and $q$ themselves from the condition $m + q = r$.

\par\Needspace{14\baselineskip}
\Folio{250}{Chapter 14}{lie-II-later}{\PrintNumber{250}{250}}

\LieAbtheilung{lie-tg-II-en}{III}{Infinitesimal Contact Transformations.}{Part III. Infinitesimal Contact Transformations.}

The most important results of the first volume were derived by making constant use of the notion of \textit{infinitesimal point transformations}, while calculations with \textit{finite point transformations} were comparatively rare. In the same way, from now on we will generally use only \textit{infinitesimal contact transformations}, with the \textit{finite} ones taking a back seat. We will see that this simplifies our work just as much as it did in the first volume, when we studied point transformations.

From now on we will take some of the results of the first volume for granted, though only the principal ones.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{14}{The Form of the Infinitesimal Contact Transformations.}{Chapter 14. The Form of the Infinitesimal Contact Transformations.}

In the first Part of this volume we found several categories of \textit{finite} contact transformations; to these there now correspond just as many categories of \textit{infinitesimal} ones. In this chapter we will consider them in turn and determine their general form.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{64}

An infinitesimal transformation
\[
Xf = \zeta(z, x, p)\frac{\partial f}{\partial z} + \sum_{i=1}^{n} \xi_i(z, x, p)\frac{\partial f}{\partial x_i} + \sum_{\kappa=1}^{n} \pi_\kappa(z, x, p)\frac{\partial f}{\partial p_\kappa}
\]
in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ is called an \textit{infinitesimal contact transformation}\deutsch{infinitesimale Berührungstransformation} if it leaves the Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-14-Eq-1}{}
\begin{equation}
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\tag{1}
\end{equation}
invariant.

Since $Xf$ gives $z$, $x$, $p$ the infinitesimal increments
\begin{gather*}
\delta z = \zeta \delta t, \quad \delta x_i = \xi_i \delta t, \quad \delta p_i = \pi_i \delta t \\
\range{i = 1 \cdots n},
\end{gather*}
\Folio{251}{Chapter 14}{lie-II-later}{\PrintNumber{251}{251}} it follows from Vol.~I, p.~531 that it leaves the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-14-Eq-1}{(1)} invariant if and only if the expression
\[
\frac{\delta}{\delta t}(dz - p_1 dx_1 - \cdots - p_n dx_n) = d\zeta - \sum_{i=1}^n (\pi_i dx_i + p_i d\xi_i)
\]
has the form
\[
\sigma(z, x, p) \cdot (dz - p_1 dx_1 - \cdots - p_n dx_n),
\]
or, as we put it then, if an equation of the form
\[
X(dz - p_1 dx_1 - \cdots - p_n dx_n) = \sigma(z, x, p)(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
holds identically.

If we want to find all infinitesimal contact transformations $Xf$, then, we need only determine $\zeta,\allowbreak{} \xi_1, \dots, \xi_n,\allowbreak{} \pi_1, \dots, \pi_n,\allowbreak{} \sigma$ in the most general way so that the following holds identically:
\hypertarget{lie-tg-II-en-Kap-14-Eq-2}{}
\begin{equation}
d\zeta - \sum_{i=1}^n (\pi_i dx_i + p_i d\xi_i) = \sigma(dz - p_1 dx_1 - \cdots - p_n dx_n). \tag{2}
\end{equation}

Equation~\hyperlink{lie-tg-II-en-Kap-14-Eq-2}{(2)} is equivalent to the following system of $2n + 1$ equations:
\hypertarget{lie-tg-II-en-Kap-14-Eq-3}{}
\begin{gather}
\left\{
\begin{aligned}
&\frac{\partial \zeta}{\partial z} - p_1 \frac{\partial \xi_1}{\partial z} - \cdots - p_n \frac{\partial \xi_n}{\partial z} = \sigma \\
&\frac{\partial \zeta}{\partial x_i} - p_1 \frac{\partial \xi_1}{\partial x_i} - \cdots - p_n \frac{\partial \xi_n}{\partial x_i} - \pi_i = -\sigma p_i \\
&\frac{\partial \zeta}{\partial p_i} - p_1 \frac{\partial \xi_1}{\partial p_i} - \cdots - p_n \frac{\partial \xi_n}{\partial p_i} = 0
\end{aligned}
\right. \tag{3} \\
\range{i = 1 \cdots n}. \notag
\end{gather}
We can plainly write this system as follows:
\hypertarget{lie-tg-II-en-Kap-14-Eq-4}{}
\begin{gather}
\left\{
\begin{aligned}
&\frac{\partial}{\partial z}(\zeta - p_1 \xi_1 - \cdots - p_n \xi_n) = \sigma \\
&\frac{\partial}{\partial x_i}(\zeta - p_1 \xi_1 - \cdots - p_n \xi_n) + \sigma p_i = \pi_i \\
&\frac{\partial}{\partial p_i}(\zeta - p_1 \xi_1 - \cdots - p_n \xi_n) = -\xi_i
\end{aligned}
\right. \tag{4} \\
\range{i = 1 \cdots n}. \notag
\end{gather}
If we therefore set
\[
\zeta - p_1 \xi_1 - \cdots - p_n \xi_n = -W,
\]
we get \Folio{252}{Chapter 14}{lie-II-later}{\PrintNumber{252}{252}}
\hypertarget{lie-tg-II-en-Kap-14-Eq-5}{}
\begin{gather}
\left\{
\begin{gathered}
\xi_i = \frac{\partial W}{\partial p_i}, \quad \pi_i = -\frac{\partial W}{\partial x_i} - p_i \frac{\partial W}{\partial z} \\
\zeta = p_1 \frac{\partial W}{\partial p_1} + \cdots + p_n \frac{\partial W}{\partial p_n} - W, \quad \sigma = -\frac{\partial W}{\partial z}
\end{gathered}
\right. \tag{5} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
while the function $W$ remains entirely arbitrary.

Let us state this result as a proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{14}{1}\textit{The most general infinitesimal contact transformation in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ has the form}
\hypertarget{lie-tg-II-en-Kap-14-Eq-6}{}
\begin{gather}
\left\{
\begin{aligned}
&\frac{\delta z}{\delta t} = p_1 \frac{\partial W}{\partial p_1} + \cdots + p_n \frac{\partial W}{\partial p_n} - W \\
&\frac{\delta x_i}{\delta t} = \frac{\partial W}{\partial p_i}, \quad \frac{\delta p_i}{\delta t} = -\frac{\partial W}{\partial x_i} - p_i \frac{\partial W}{\partial z}
\end{aligned}
\right. \tag{6} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
\textit{where $W$ denotes an arbitrary function of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. That} \hyperlink{lie-tg-II-en-Kap-14-Eq-6}{(6)} \textit{is an infinitesimal contact transformation and as such leaves the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ invariant is clear, since by virtue of} \hyperlink{lie-tg-II-en-Kap-14-Eq-6}{(6)} \textit{the identity}
\hypertarget{lie-tg-II-en-Kap-14-Eq-7}{}
\begin{equation}
\frac{\delta}{\delta t}(dz - p_1 dx_1 - \cdots - p_n dx_n) \equiv -\frac{\partial W}{\partial z}(dz - p_1 dx_1 - \cdots - p_n dx_n) \tag{7}
\end{equation}
\textit{holds.}

We call the function $W(z, x, p)$ that determines the infinitesimal contact transformation \hyperlink{lie-tg-II-en-Kap-14-Eq-6}{(6)} the \textit{characteristic function}\deutsch{charakteristische Function} of that transformation.

Given an infinitesimal contact transformation, say
\[
\zeta \frac{\partial f}{\partial z} + \sum_{i=1}^n \xi_i \frac{\partial f}{\partial x_i} + \sum_{i=1}^n \pi_i \frac{\partial f}{\partial p_i},
\]
we can give its characteristic function $W$ at once: it is
\[
W = p_1 \xi_1 + \cdots + p_n \xi_n - \zeta.
\]

Conversely, given any function $W(z, x, p)$, equations \hyperlink{lie-tg-II-en-Kap-14-Eq-6}{(6)} determine the infinitesimal contact transformation that has $W$ as its characteristic function. The symbol of this infinitesimal transformation is
\[
\left(\sum_{i=1}^n p_i \frac{\partial W}{\partial p_i} - W\right) \frac{\partial f}{\partial z} + \sum_{i=1}^n \frac{\partial W}{\partial p_i} \frac{\partial f}{\partial x_i} - \sum_{i=1}^n \left(\frac{\partial W}{\partial x_i} + p_i \frac{\partial W}{\partial z}\right) \frac{\partial f}{\partial p_i},
\]
or, using the sign $[\;]$,
\hypertarget{lie-tg-II-en-Kap-14-Eq-6a}{}
\begin{equation}
[Wf] - W \frac{\partial f}{\partial z}. \tag{6a}
\end{equation}

\leavevmode \Folio{253}{Chapter 14}{lie-II-later}{\PrintNumber{253}{253}} It is immediately clear that two functions $W_1$ and $W_2$ that differ only by a constant factor give two equivalent infinitesimal contact transformations, for their symbols
\[
[W_1 f] - W_1 \frac{\partial f}{\partial z}, \quad [W_2 f] - W_2 \frac{\partial f}{\partial z}
\]
differ only by a constant factor.

It follows from what we have said that the characteristic function $W$ already represents the infinitesimal contact transformation in question all by itself, and so takes the place of the symbol \hyperlink{lie-tg-II-en-Kap-14-Eq-6a}{(6a)} altogether. We are therefore quite justified in speaking simply of \textit{the infinitesimal contact transformation} $W(z, x, p)$.

On the basis of these considerations we can put \hyperlink{lie-tg-II-en-Kap-14-Satz-1}{Proposition~1} as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{39}\textit{Every infinitesimal contact transformation}
\[
\zeta \frac{\partial f}{\partial z} + \sum_{i=1}^n \left(\xi_i \frac{\partial f}{\partial x_i} + \pi_i \frac{\partial f}{\partial p_i}\right)
\]
\textit{is completely determined by the function}
\[
W = p_1 \xi_1 + \cdots + p_n \xi_n - \zeta,
\]
\textit{its so-called characteristic function. Conversely, any function $W(z, x, p)$ is the characteristic function of a uniquely determined infinitesimal contact transformation, which the symbol}
\[
[Wf] - W \frac{\partial f}{\partial z}
\]
\textit{represents.}\EDNote{fn74}{253}{*)}{The notion of an \textit{infinitesimal contact transformation} was introduced in the paper ``Kurzes Resumé mehrerer neuer Theorien'' by \textsc{Sophus Lie}; Verhandlungen der Ges. d. W. zu Christiania, May 3, 1872; cf. also Math. Ann. vol.~VIII, Göttinger Nachrichten, December 1874, Archiv for Mathematik vol.~1, 1876 and vol.~6, 1881, Abhandlungen der Kgl. Sächs. Ges. d. W. 1888.}

\emph{Example}. If we set
\[
W = \sqrt{1 + p_1^2 + p_2^2 + \cdots + p_n^2},
\]
we get
\begin{gather*}
\frac{\delta x_i}{\delta t} = \frac{p_i}{\sqrt{1 + p_1^2 + \cdots + p_n^2}}, \qquad \frac{\delta p_i}{\delta t} = 0 \\
\frac{\delta z}{\delta t} = -\frac{1}{\sqrt{1 + p_1^2 + \cdots + p_n^2}} \\
\range{i = 1 \cdots n}.
\end{gather*}
\Folio{254}{Chapter 14}{lie-II-later}{\PrintNumber{254}{254}} From this we find the equation
\[
\sqrt{\left(\frac{\delta z}{\delta t}\right)^2 + \left(\frac{\delta x_1}{\delta t}\right)^2 + \cdots + \left(\frac{\delta x_n}{\delta t}\right)^2} = 1,
\]
which, in passing, tells us that all the elements $z, x, p$ are displaced by infinitesimal distances $\delta t$ of equal length.

If in particular we choose $n = 2$, we get an infinitesimal contact transformation in ordinary space that displaces each surface element perpendicular to its plane by the infinitesimal distance $\delta t$ (an infinitesimal parallel transformation).

Calculating with infinitesimal contact transformations is considerably simpler than calculating with finite ones. This is due in the first place to the fact that an infinitesimal contact transformation is completely determined by \textit{a single function} $W$ of the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, for it follows at once that \textit{every calculation with infinitesimal contact transformations comes down to a calculation with characteristic functions.}

From Vol.~I we know that in studying transformation groups it generally suffices to consider the infinitesimal transformations. This gives us a tremendous advantage in dealing with groups of contact transformations.

We now turn to a closer study of infinitesimal contact transformations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$.

Every infinitesimal contact transformation in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ generates a one-term group whose transformations are contact transformations, for by Vol.~I, p.~530, they all leave the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
invariant. Conversely, if a one-term group in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ leaves the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
invariant, then its infinitesimal transformation\EDNote{fn75}{254}{*)}{Throughout the text we consider only one-term groups generated by infinitesimal transformations. There seems to be no need to give the arguments in the text as general a form as in Vol.~I.} has the same property. Thus:

\par\Needspace{4\baselineskip}
\Folio{255}{Chapter 14}{lie-II-later}{\PrintNumber{255}{255}} \LieSatz{lie-tg-II-en}{14}{2}\textit{A one-term group in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ is a group of contact transformations if and only if its infinitesimal transformation is a contact transformation.}

If $W$ is the characteristic function of an infinitesimal contact transformation, we sometimes also refer to the one-term group of contact transformations that it generates as \textit{the one-term group} $W$.

An infinitesimal contact transformation reduces to the identity transformation if and only if its symbol vanishes identically, that is, if the increments
\begin{gather*}
\delta z = \left(\sum_{i=1}^n p_i \frac{\partial W}{\partial p_i} - W\right) \delta t, \quad \delta x_i = \frac{\partial W}{\partial p_i} \delta t, \quad \delta p_i = -\left(\frac{\partial W}{\partial x_i} + p_i \frac{\partial W}{\partial z}\right) \delta t \\
\range{i = 1 \cdots n}
\end{gather*}
all vanish identically. As we see from the equation
\[
W = \sum_{i=1}^n p_i \frac{\delta x_i}{\delta t} - \frac{\delta z}{\delta t},
\]
the necessary and sufficient condition for this is that $W$ vanish identically.

If
\[
A_1 f = [W_1 f] - W_1 \frac{\partial f}{\partial z}, \quad A_2 f = [W_2 f] - W_2 \frac{\partial f}{\partial z}
\]
are the symbols of two infinitesimal contact transformations and $c_1, c_2$ are two arbitrary constants, then
\[
c_1 A_1 f + c_2 A_2 f = [c_1 W_1 + c_2 W_2, f] - (c_1 W_1 + c_2 W_2) \frac{\partial f}{\partial z}
\]
is also an infinitesimal contact transformation, with characteristic function $c_1 W_1 + c_2 W_2$.

Now $r$ infinitesimal transformations $A_1 f, \dots, A_r f$ are independent of one another if and only if it is impossible to give $r$ constants $c_1, \dots, c_r$, not all zero, for which the expression $c_1 A_1 f + \cdots + c_r A_r f$ vanishes identically. Hence the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{14}{3}\textit{The $r$ infinitesimal contact transformations}
\[
W_1(z, x, p), \dots, W_r(z, x, p)
\]
\textit{are independent of one another if and only if there is no identity of the form $c_1 W_1 + \cdots + c_r W_r \equiv 0$ among $W_1, \dots, W_r$ in which the constants $c_1, \dots, c_r$ do not all vanish.}

For a \textit{function} $\Phi(z, x, p)$ to admit the infinitesimal \Folio{256}{Chapter 14}{lie-II-later}{\PrintNumber{256}{256}} contact transformation $[W f] - W \frac{\partial f}{\partial z}$, it is necessary and sufficient (Vol.~I, p.~96) that the expression
\[
[W \Phi] - W \frac{\partial \Phi}{\partial z}
\]
vanish identically. If this condition is satisfied, $\Phi(z, x, p)$ also admits all the finite transformations of the one-term group $[W f] - W \frac{\partial f}{\partial z}$.

If, on the other hand, an \textit{equation} $F(z, x, p) = 0$ is to admit the infinitesimal contact transformation $W(z, x, p)$ and hence all the finite contact transformations it generates, it is necessary and sufficient (Vol.~I, p.~112) that the expression
\[
[W F] - W \frac{\partial F}{\partial z}
\]
vanish whenever $F = 0$.

One equation that admits the infinitesimal contact transformation $W(z, x, p)$ is the equation $W = 0$ itself, for the expression
\[
[W W] - W \frac{\partial W}{\partial z}
\]
plainly vanishes when $W = 0$. Conversely, given any equation $\Phi(z, x, p) = 0$, we can at once name an infinitesimal contact transformation under which it remains invariant: one such transformation is $\Phi(z, x, p)$.

The following simple consideration makes it even clearer that the equation $W = 0$ has a certain special status in relation to the infinitesimal contact transformation $W(z, x, p)$.

The infinitesimal contact transformation $W(z, x, p)$ transfers every element $z, x, p$ to an infinitely close one $z + \delta z,\allowbreak{} x + \delta x,\allowbreak{} p + \delta p$. It is natural, then, to ask whether or when this new element is in united position with the element $z, x, p$. The question is very easy to answer. We know that they are in united position if and only if the equation
\[
\frac{\delta z}{\delta t} - p_1 \frac{\delta x_1}{\delta t} - \cdots - p_n \frac{\delta x_n}{\delta t} \equiv - W(z, x, p) = 0 \Sic{2-K086} \]
is satisfied. Thus we see:

\textit{The infinitesimal contact transformation $W(z, x, p)$ transfers the element $z, x, p$ to an infinitely close one in united position with it if and only if the element satisfies the equation $W(z, x, p) = 0$.}

Earlier we repeatedly came across infinitesimal transformations in $z, x, p$ of the form $[W f]$. These \Folio{257}{Chapter 14}{lie-II-later}{\PrintNumber{257}{257}} infinitesimal transformations $[W f]$ are \textit{not} contact transformations, for the expression
\[
p_1 \frac{\delta x_1}{\delta t} + \cdots + p_n \frac{\delta x_n}{\delta t} - \frac{\delta z}{\delta t}
\]
vanishes identically for them, which happens only for infinitesimal contact transformations that reduce to the identity transformation, and the $[W f]$ plainly do not. The transformation $[W f]$ is, however, closely related to a certain infinitesimal contact transformation, namely
\[
[W f] - W \frac{\partial f}{\partial z},
\]
for it plainly gives every system of values $z, x, p$ satisfying the equation $W = 0$ exactly the same increments as that transformation. Taking account of Vol.~I, Chap.~7 and Chap.~14, we can therefore say:

\textit{The infinitesimal transformation}
\[
[W f]
\]
\textit{and the infinitesimal contact transformation}
\[
[W f] - W \frac{\partial f}{\partial z}
\]
\textit{both leave the equation $W = 0$ invariant, and both transform the elements $z, x, p$ that satisfy this equation in the same way. The same holds for the two associated one-term groups.}

If an $m$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$ in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ satisfies the Pfaffian equation $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$, then there are (cf. \hyperlink{lie-tg-II-en-S-41}{p.~41}) $m$ functions $\lambda_1, \dots, \lambda_m$ of the $z, x, p$ such that the equation
\hypertarget{lie-tg-II-en-Kap-14-Eq-A}{}
\begin{equation}\tag{A}
dz - p_1 dx_1 - \cdots - p_n dx_n = \lambda_1 \cdot d\Phi_1 + \cdots + \lambda_m \cdot d\Phi_m
\end{equation}
holds identically in the differentials $dz,\allowbreak{} dx_1, \dots, dx_n,\allowbreak{} dp_1, \dots, dp_n$ at every system of values $z, x, p$ that satisfies $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$. If we therefore make the substitution
\begin{gather*}
dx_i = \frac{\partial W}{\partial p_i} \delta t, \quad dp_i = -\left(\frac{\partial W}{\partial x_i} + p_i \frac{\partial W}{\partial z}\right) \delta t, \\
dz = \left(p_1 \frac{\partial W}{\partial p_1} + \cdots + p_n \frac{\partial W}{\partial p_n} - W\right) \delta t
\end{gather*}
in \hyperlink{lie-tg-II-en-Kap-14-Eq-A}{(A)}, we get an equation
\[
- W = \lambda_1 \left([W \Phi_1] - W \frac{\partial \Phi_1}{\partial z}\right) + \cdots + \lambda_m \left([W \Phi_m] - W \frac{\partial \Phi_m}{\partial z}\right),
\]
\Folio{258}{Chapter 14}{lie-II-later}{\PrintNumber{258}{258}} which holds whenever $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$, no matter how we choose the function $W(z, x, p)$. If in particular we assume that the system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$ admits the infinitesimal contact transformation $W$, then the $m$ expressions
\[
[W \Phi_\mu] - W \frac{\partial \Phi_\mu}{\partial z} \range{\mu = 1 \cdots m}
\]
all vanish whenever $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$, and we have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{14}{4}\textit{If an $m$-term system of equations}
\[
\Phi_\mu(z, x_1, \dots, x_n, p_1, \dots, p_n) = 0 \range{\mu = 1 \cdots m}
\]
\textit{that represents an element manifold of the space $z, x_1, \dots, x_n$ admits the infinitesimal contact transformation $W(z, x, p)$, then all the elements of that element manifold satisfy the equation $W = 0$.}

On the other hand, we have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{14}{5}\textit{If an $m$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$ in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ is such that all the $[\Phi_i \Phi_\kappa]$ vanish whenever $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$, then this system of equations admits every infinitesimal contact transformation whose characteristic function $W$ vanishes whenever $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$.}

Under the assumptions of this proposition, indeed, all the $[W \Phi_\mu]$ and hence all the expressions
\[
[W \Phi_\mu] - W \frac{\partial \Phi_\mu}{\partial z}
\]
vanish whenever $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_m = 0$ (cf. \hyperlink{lie-tg-II-en-Kap-4}{Chap.~4}, \hyperlink{lie-tg-II-en-Kap-4-Satz-6}{Proposition~6}, \hyperlink{lie-tg-II-en-S-91}{p.~91}).

In \hyperlink{lie-tg-II-en-Kap-14-Satz-4}{Proposition~4}, by the nature of the problem, $m \geqslant n + 1$, while in \hyperlink{lie-tg-II-en-Kap-14-Satz-5}{Proposition~5}, $m \leqslant n + 1$. If we therefore restrict ourselves to the case $m = n + 1$, the two propositions together give us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{14}{6}\textit{An $(n + 1)$-term system of equations $\Phi_1 = 0,\allowbreak{} \allowbreak{}\dots, \Phi_{n+1} = 0$ in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that represents an element-$M_n$ of the space $z, x_1, \dots, x_n$ admits the infinitesimal contact transformation $W(z, x, p)$ if and only if all the elements of the element-$M_n$ satisfy the equation $W = 0$.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{65}

Of particular importance among the infinitesimal contact transformations $W(z, x, p)$ are those that leave invariant not only the Pfaffian \textit{equation} $dz - p_1 dx_1 - \cdots - p_n dx_n = 0$ but also the Pfaffian \textit{expression} $dz - p_1 dx_1 - \cdots - p_n dx_n$ itself.

\leavevmode \Folio{259}{Chapter 14}{lie-II-later}{\PrintNumber{259}{259}} An arbitrary infinitesimal contact transformation $W(z, x, p)$ satisfies, as we know, the equation
\[
\frac{\delta}{\delta t}(dz - p_1 dx_1 - \cdots - p_n dx_n) = -\frac{\partial W}{\partial z}(dz - p_1 dx_1 - \cdots - p_n dx_n).
\]
If in particular it also leaves the Pfaffian expression $dz - p_1 dx_1 - \cdots - p_n dx_n$ invariant, then it satisfies (cf. Vol.~I, p.~531) the condition
\[
\frac{\delta}{\delta t}(dz - p_1 dx_1 - \cdots - p_n dx_n) = 0.
\]
But this is the case if and only if $\frac{\partial W}{\partial z}$ vanishes identically, that is, if $W$ is independent of $z$. This gives us the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{40}\textit{An infinitesimal contact transformation with characteristic function $W(z, x, p)$ leaves the Pfaffian expression $dz - p_1 dx_1 - \cdots - p_n dx_n$ invariant if and only if $W$ is a function of the $x, p$ alone. The general symbol for such an infinitesimal contact transformation is}
\hypertarget{lie-tg-II-en-Kap-14-Eq-8}{}
\begin{equation}\tag{8}
(\varphi f) + \left(p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} - \varphi\right) \frac{\partial f}{\partial z},
\end{equation}
\textit{where $\varphi$ denotes an arbitrary function of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$.}

If an infinitesimal contact transformation in the $z, x, p$ leaves the Pfaffian expression $dz - p_1 dx_1 - \cdots - p_n dx_n$ invariant, then so do all the transformations of the one-term group it generates. By \hyperlink{lie-tg-II-en-Kap-5}{Chap.~5}, \hyperlink{lie-tg-II-en-S-146}{p.~146}, \hyperlink{lie-tg-II-en-Kap-5-Satz-19}{Proposition~19}, the transformations in question therefore have the form
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}.
\end{gather*}
Conversely, if we know that all the transformations of a one-term group of contact transformations have the form just written, we can conclude that the group is generated by an infinitesimal \textit{contact} transformation of the form \hyperlink{lie-tg-II-en-Kap-14-Eq-8}{(8)}.

An infinitesimal contact transformation with characteristic function $\varphi(x, p)$ transforms the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ among themselves, and does so by the \textit{reduced} infinitesimal transformation\deutsch{verkürzte infinitesimale Transformation} $(\varphi f)$. Very often it is of interest to consider this reduced transformation on its own. Naturally, the one-term group generated by $(\varphi f)$ transforms the variables $x, p$ in exactly the same way as the one-term group of contact transformations generated by
\[
(\varphi f) + \left(p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} - \varphi\right) \frac{\partial f}{\partial z}.
\]

\leavevmode \Folio{260}{Chapter 14}{lie-II-later}{\PrintNumber{260}{260}} The reduced infinitesimal transformation $(\varphi f)$ reduces to the identity transformation if and only if $\varphi$ is a constant, whereas for the infinitesimal contact transformation
\[
(\varphi f) + \left(p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} - \varphi\right) \frac{\partial f}{\partial z}
\]
this happens only when $\varphi \equiv 0$ (cf. \hyperlink{lie-tg-II-en-S-255}{p.~255}).

For $r$ infinitesimal contact transformations with characteristic functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ to be independent of one another, it is necessary and sufficient, by \hyperlink{lie-tg-II-en-Kap-14-Satz-3}{Proposition~3}, \hyperlink{lie-tg-II-en-S-255}{p.~255}, that there be no identity of the form $c_1 \varphi_1 + \cdots + c_r \varphi_r \equiv 0$ among $\varphi_1, \dots, \varphi_r$. On the other hand, we have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{14}{7}\textit{The reduced infinitesimal transformations}
\[
(\varphi_1 f), \dots, (\varphi_r f)
\]
\textit{in the variables $x, p$ are independent of one another if and only if $\varphi_1, \dots, \varphi_r$ satisfy no identity of the form}
\[
c_1 \varphi_1 + \cdots + c_r \varphi_r \equiv c = \mathrm{const.}
\]

A function $v$ of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ admits the infinitesimal contact transformation $\varphi(x, p)$ if and only if the expression $(\varphi v)$ vanishes identically.

This simple observation is important: among other things, it gives a conceptual interpretation of the relation of involution between two functions of the $x, p$. For example, it gives us at once the following definition of the polar group associated with a given $m$-term function group (cf. \hyperlink{lie-tg-II-en-Thm-20}{Theorem~20}, \hyperlink{lie-tg-II-en-S-184}{p.~184}):

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{41}\textit{If $u_1(x,\allowbreak{} p), \dots, u_m(x,\allowbreak{} p)$ is an $m$-term function group, then its polar group consists of those functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that remain invariant under all infinitesimal contact transformations whose characteristic functions have the form $\psi(u_1, \dots, u_m)$. The functions of the polar group are differential invariants\deutsch{Differentialinvarianten} under every one-term group $\psi$.}\EDNote{fn76}{260}{*)}{Cf. \textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania, February 1875.}

Since the excellent functions of the function group $u_1, \dots, u_m$ are defined by the fact that they also belong to the polar group, we have this further conclusion:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{14}{8}\textit{The excellent functions of a function group $u_1, \dots, u_m$ are the functions of that group that remain invariant under all \Folio{261}{Chapter 14}{lie-II-later}{\PrintNumber{261}{261}} infinitesimal contact transformations whose characteristic functions have the form $\psi(u_1, \dots, u_m)$.}

For this reason we will also call the \textit{excellent} functions of a function group its \textit{invariant functions}; one will grant that the latter name is descriptive, which cannot be said of the former.

The infinitesimal contact transformations we have considered in this paragraph do transform the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ among themselves, but they are not yet the most general infinitesimal contact transformations with this property.

If an infinitesimal contact transformation transforms the $x, p$ among themselves, it gives the $x$ and the $p$ increments that depend only on the $x$ and $p$. That is, its characteristic function $W(z, x, p)$ is such that all $2n$ expressions
\[
\frac{\partial W}{\partial p_i}, \quad \frac{\partial W}{\partial x_i} + p_i \frac{\partial W}{\partial z} \range{i = 1 \cdots n}
\]
are independent of $z$. If we therefore set, for short,
\[
\frac{\partial W}{\partial z} = \Omega,
\]
then
\[
\frac{\partial \Omega}{\partial p_i} = 0, \quad \frac{\partial \Omega}{\partial x_i} + p_i \frac{\partial \Omega}{\partial z} = 0
\]
for every $i = 1 \cdots n$. The first of these equations shows that $\Omega$ is independent of $p_1, \dots, p_n$; the second therefore decomposes into
\[
\frac{\partial \Omega}{\partial x_i} = 0, \quad \frac{\partial \Omega}{\partial z} = 0,
\]
which shows that $\Omega$ is a constant. Finally, from
\[
\frac{\partial W}{\partial z} = \Omega = A = \mathrm{const.}
\]
we get
\[
W = Az + w(x, p).
\]

\textit{It is clear that, conversely, every infinitesimal contact transformation whose characteristic function has the form $Az + w(x, p)$ transforms the variables $x, p$ among themselves.}\EDNote{fn77}{261}{*)}{Archiv for Mathematik, vol.~9, Christiania 1884.}

The category of infinitesimal contact transformations we have just defined is not without interest, although we make little use of it here. Note, incidentally, that \Folio{262}{Chapter 14}{lie-II-later}{\PrintNumber{262}{262}} an infinitesimal contact transformation with characteristic function $Az + w(x, p)$ can be linearly deduced\deutsch{linear ableiten} from the two with characteristic functions $z$ and $w(x, p)$. The infinitesimal contact transformation whose characteristic function is $z$ has the form
\[
[zf] - z \frac{\partial f}{\partial z} = - p_1 \frac{\partial f}{\partial p_1} - \cdots - p_n \frac{\partial f}{\partial p_n} - z \frac{\partial f}{\partial z}.
\]

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{66}

It is entirely in keeping with the course we took in \hyperlink{lie-tg-II-en-Kap-5}{Chapter~5} to turn now to finding all the \textit{infinitesimal transformations} in $x_1, \dots, x_n$, $p_1, \dots, p_n$ \textit{that leave the Pfaffian expression $p_1 dx_1 + \cdots + p_n dx_n$ invariant.}

Any infinitesimal transformation
\[
Xf = \sum_{i=1}^n \xi_i(x, p) \frac{\partial f}{\partial x_i} + \sum_{i=1}^n \pi_i(x, p) \frac{\partial f}{\partial p_i}
\]
in the variables $x, p$ can also be viewed as an infinitesimal transformation in the variables $z, x, p$; as such, it simply gives $z$ the increment $\delta z = 0$. Now if $Xf$, viewed as a transformation in the $x, p$, leaves the Pfaffian expression $p_1 dx_1 + \cdots + p_n dx_n$ invariant, then, viewed as a transformation in the $z, x, p$, it plainly leaves the Pfaffian expression $dz - p_1 dx_1 - \cdots - p_n dx_n$ invariant, and what sets it apart from the other transformations with this property is only that the increment of $z$ vanishes. By \hyperlink{lie-tg-II-en-Thm-40}{Theorem~40}, \hyperlink{lie-tg-II-en-S-259}{p.~259}, $Xf$ therefore has the form
\[
(\varphi f) + \left(p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} - \varphi\right) \frac{\partial f}{\partial z},
\]
where the function $\varphi$ of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ is subject to no restriction other than that the coefficient of $\frac{\partial f}{\partial z}$ must be zero. The differential equation
\[
p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} = \varphi
\]
that we find in this way for $\varphi$ shows that $\varphi$ is homogeneous of first order in the $p$ but otherwise quite arbitrary. Thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{14}{9}\textit{The most general infinitesimal transformation in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ that leaves the Pfaffian expression}
\[
p_1 dx_1 + \cdots + p_n dx_n
\]
\textit{invariant has the form $(hf)$, where $h$ denotes a function of the \Folio{263}{Chapter 14}{lie-II-later}{\PrintNumber{263}{263}} variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ that is quite arbitrary except that it must be homogeneous of first order in the $p$.}

If $h$ is homogeneous of first order in the $p$, then the one-term group generated by $(hf)$ consists entirely (cf. Vol.~I, p.~530) of transformations that leave the Pfaffian expression $p_1 dx_1 + \cdots + p_n dx_n$ invariant, and thus entirely of homogeneous contact transformations in $x_1, \dots, x_n$, $p_1, \dots, p_n$. Conversely, every one-term group of homogeneous contact transformations in the $x, p$ is necessarily generated by an infinitesimal transformation $(hf)$ with $h$ homogeneous of first order in the $p$.

We are therefore only being consistent in calling every infinitesimal transformation $(hf)$ in which $h$ satisfies the homogeneity condition just discussed an \textit{infinitesimal} \textit{homogeneous} \textit{contact transformation}. We naturally call the function $h$ that determines the transformation $(hf)$ its \textit{characteristic function.}

We can therefore state the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{42}\textit{The general form of an infinitesimal homogeneous contact transformation in $x_1, \dots, x_n$, $p_1, \dots, p_n$ is $(hf)$, where $h$, the associated characteristic function, is homogeneous of first order in the $p$ but is otherwise a quite arbitrary function of $x_1, \dots, x_n$, $p_1, \dots, p_n$. Every infinitesimal homogeneous contact transformation generates a one-term group of homogeneous contact transformations; conversely, every one-term group of homogeneous contact transformations is generated by an infinitesimal homogeneous contact transformation.}\EDNote{fn78}{263}{*)}{Lie, Mathematische Annalen vol.~VIII, Göttinger Nachr. December 1874, Archiv for Mathematik vol.~1, Christiania 1876.}

Given an infinitesimal homogeneous contact transformation, say
\[
\sum_{i=1}^n \xi_i(x, p) \frac{\partial f}{\partial x_i} + \sum_{i=1}^n \pi_i(x, p) \frac{\partial f}{\partial p_i},
\]
we can give the associated characteristic function $h$ at once. We have, after all,
\[
h = p_1 \frac{\partial h}{\partial p_1} + \cdots + p_n \frac{\partial h}{\partial p_n};
\]
but clearly
\[
\xi_i(x, p) = \frac{\partial h}{\partial p_i} \range{i = 1 \cdots n},
\]
so that
\[
h = p_1 \xi_1 + \cdots + p_n \xi_n.
\]

\leavevmode \Folio{264}{Chapter 14}{lie-II-later}{\PrintNumber{264}{264}} An infinitesimal homogeneous contact transformation $(hf)$ reduces to the identity transformation if and only if the increments of $x_1, \dots, x_n$, $p_1, \dots, p_n$ all vanish. In this case all the differential quotients of $h$ are zero, so it follows from
\[
h = p_1 \frac{\partial h}{\partial p_1} + \cdots + p_n \frac{\partial h}{\partial p_n}
\]
that $h$ itself vanishes.

If, on the other hand, the infinitesimal homogeneous contact transformation $(hf)$ is to leave all the elements
\[
x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}
\]
at rest\deutsch{in Ruhe}, it is necessary and sufficient that the expressions
\[
\frac{\delta x_1}{\delta t}, \dots, \frac{\delta x_n}{\delta t}, \quad \frac{\delta}{\delta t}\left(\frac{p_1}{p_n}\right), \dots, \frac{\delta}{\delta t}\left(\frac{p_{n-1}}{p_n}\right)
\]
all vanish. But, just as before, $\frac{\delta x_i}{\delta t} = \frac{\partial h}{\partial p_i} = 0$ gives $h = 0$, so our requirement is met if and only if $(hf)$ reduces to the identity transformation.

We can see still more: if an infinitesimal homogeneous contact transformation leaves at rest the point $x_1, \dots, x_n$ associated with each element $x_1, \dots, x_n$, $p_1, \dots, p_n$, then it reduces to the identity transformation and $h$ is zero. This is clear from the outset, for under our assumption $(hf)$ leaves every point $x_1, \dots, x_n$ fixed in its capacity as an element manifold (\hyperlink{lie-tg-II-en-S-170}{p.~170}, \hyperlink{lie-tg-II-en-Kap-6-Satz-8}{Proposition~8}).

If $(h_1 f)$ and $(h_2 f)$ are two infinitesimal homogeneous contact transformations with characteristic functions $h_1$ and $h_2$, then
\[
c_1 (h_1 f) + c_2 (h_2 f) = (c_1 h_1 + c_2 h_2, f)
\]
is also an infinitesimal homogeneous contact transformation; its characteristic function is $c_1 h_1 + c_2 h_2$.

This, together with what we said above, gives the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{14}{10}\textit{The $r$ infinitesimal homogeneous contact transformations}
\[
(h_1 f), \dots, (h_r f)
\]
\textit{are independent of one another if and only if there is no identity of the form}
\[
c_1 h_1 + \cdots + c_r h_r \equiv 0
\]
\textit{among their characteristic functions $h_1, \dots, h_r$ in which the constants $c_1, \dots, c_r$ do not all vanish.}

If $h_1, \dots, h_r$ is a homogeneous function group, then \textit{the} \Folio{265}{Chapter 15}{lie-II-later}{\PrintNumber{265}{265}} \textit{functions of order zero of the associated polar group\Sic{2-R4.1} can plainly also be defined as the functions of $x_1, \dots, x_n$, $\frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}$ that remain invariant under the infinitesimal transformations $(h_1 f), \dots, (h_r f)$. The functions of order zero of the polar group are therefore genuine differential invariants under all the one-term transformation groups $(h_{\kappa} f)$.}

Among the infinitesimal homogeneous contact transformations $(Hf)$, those whose characteristic function $H$ is linear in the $p$ and therefore has the form
\[
H = \xi_1(x_1, \dots, x_n) \cdot p_1 + \cdots + \xi_n(x_1, \dots, x_n) \cdot p_n
\]
are especially important. In this case the increments
\[
\delta x_{\kappa} = \frac{\partial H}{\partial p_{\kappa}} \delta t = \xi_{\kappa}(x_1, \dots, x_n) \cdot \delta t
\]
depend only on $x_1, \dots, x_n$. The corresponding infinitesimal contact transformation is therefore an \textit{infinitesimal point transformation}; more precisely, the infinitesimal homogeneous contact transformation
\[
\left(\sum{}^{i} \xi_i p_i, f\right) = \sum{}^{i} \xi_i \frac{\partial f}{\partial x_i} - \sum{}^{j} \left(\sum{}^{i} \frac{\partial \xi_i}{\partial x_j} p_i\right) \frac{\partial f}{\partial p_j}
\]
comes from \textit{prolonging} (Vol.~I, p.~550 f.) the infinitesimal point transformation $\sum{}^{i} \xi_i \frac{\partial f}{\partial x_i}$.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{15}{Calculating with Infinitesimal Contact Transformations.}{Chapter 15. Calculating with Infinitesimal Contact Transformations.}

In the previous chapter we considered several categories of infinitesimal contact transformations and found their general form. But that is not enough if we are to calculate really effectively with infinitesimal contact transformations. Two more things are needed: first, we must know what comes out when we combine two infinitesimal contact transformations by the bracket operation, and second, we must know how an infinitesimal contact transformation behaves when we use a finite contact transformation to introduce new variables into it.

In this chapter we will settle these two points for the three different categories of infinitesimal \Folio{266}{Chapter 15}{lie-II-later}{\PrintNumber{266}{266}} contact transformations. But we take exactly the opposite course from the previous chapter: we begin with \textit{homogeneous} infinitesimal contact transformations because they have the \textit{simplest} analytical expression and are also the most important for applications; we leave the general infinitesimal contact transformations in $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ until last.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{67}

If
\[
(H_1 f) = A_1 f, \quad (H_2 f) = A_2 f
\]
are two infinitesimal homogeneous contact transformations, the bracket operation gives the infinitesimal transformation
\[
A_1 A_2 f - A_2 A_1 f = \bigl(H_1 (H_2 f)\bigr) - \bigl(H_2 (H_1 f)\bigr),
\]
which according to \hyperlink{lie-tg-II-en-S-173}{p.~173} can be written as follows:
\[
A_1 A_2 f - A_2 A_1 f = \bigl((H_1 H_2) f\bigr).
\]

Here $(H_1 H_2)$, like $H_1$ and $H_2$, is homogeneous of first order in the $p$, so $A_1 A_2 f - A_2 A_1 f$ is again an infinitesimal homogeneous contact transformation. This was to be expected, of course, since (cf. Vol.~I, Theorem~93, p.~531) two infinitesimal transformations $A_1 f$, $A_2 f$ that leave the Pfaffian expression
\[
p_1 dx_1 + \cdots + p_n dx_n
\]
invariant combine to give an infinitesimal transformation $A_1 A_2 f - A_2 A_1 f$ with the same property. What we now find in addition, though, is that $(H_1 H_2)$ is the characteristic function of the new infinitesimal homogeneous contact transformation.

In any case, we have the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{43}\textit{Two infinitesimal homogeneous contact transformations $(H_1 f)$ and $(H_2 f)$, whose characteristic functions are $H_1$ and $H_2$, respectively, give, by the bracket operation, an infinitesimal homogeneous contact transformation with characteristic function $(H_1 H_2)$.}\EDNote{fn79}{266}{*)}{Lie, Göttinger Nachrichten, December 1874; Archiv for Mathematik, vol.~1, Christiania 1876.}

For the two infinitesimal contact transformations $A_1 f$ and $A_2 f$ to be interchangeable\deutsch{vertauschbar}, that is, for the expression
\[
A_1 A_2 f - A_2 A_1 f = \bigl((H_1 H_2) f\bigr)
\]
to vanish identically, it is necessary and sufficient, by \hyperlink{lie-tg-II-en-S-264}{p.~264}, that $(H_1 H_2) \equiv 0$. Thus:

\par\Needspace{4\baselineskip}
\Folio{267}{Chapter 15}{lie-II-later}{\PrintNumber{267}{267}} \LieSatz{lie-tg-II-en}{15}{1}\textit{Two infinitesimal homogeneous contact transformations with characteristic functions $H_1$ and $H_2$ are interchangeable if and only if the expression $(H_1 H_2)$ vanishes identically.}

If we use a homogeneous contact transformation
\[
x_i' = X_i(x_1, \dots, x_n, p_1, \dots, p_n), \quad p_i' = P_i(x_1, \dots, x_n, p_1, \dots, p_n) \range{i = 1 \cdots n}
\]
to introduce the new variables $x', p'$ into the infinitesimal homogeneous contact transformation $(Hf)_{xp}$, then by \hyperlink{lie-tg-II-en-S-131}{p.~131} we get
\[
(Hf)_{xp} = (Hf)_{x'p'},
\]
and $H$, expressed as a function of the $x', p'$, is homogeneous of first order in the $p'$. We can put this result into words as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{2}\textit{If we use a homogeneous contact transformation}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{to introduce the new variables $x', p'$ into an infinitesimal homogeneous contact transformation with characteristic function $H(x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n)$, we get an infinitesimal homogeneous contact transformation whose characteristic function is obtained by expressing $H(x, p)$ in the $x', p'$.}

If we are given $m \leqslant n$ independent functions
\[
H_1(x_1, \dots, x_n, p_1, \dots, p_n), \dots, H_m(x_1, \dots, x_n, p_1, \dots, p_n)
\]
that satisfy the relations $(H_i H_{\kappa}) \equiv 0$ in pairs and are homogeneous of first order in the $p$, we can (cf. \hyperlink{lie-tg-II-en-S-225}{p.~225} f.) use a homogeneous contact transformation to introduce new variables $x', p'$ such that
\[
H_1(x, p) = p_1', \dots, H_m(x, p) = p_m'.
\]
The infinitesimal homogeneous contact transformations
\[
(H_1 f), \dots, (H_m f),
\]
which under our assumptions are interchangeable with one another, then take, in the new variables $x', p'$, the form
\[
(H_{\mu} f)_{xp} = (p_{\mu}' f)_{x'p'} = \frac{\partial f}{\partial x_{\mu}'} \range{\mu = 1 \cdots m}.
\]

Thus we have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{3}\textit{If the infinitesimal homogeneous contact transformations}
\[
(H_1 f), \dots, (H_m f)
\]
\textit{in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ are pairwise interchangeable and} \Folio{268}{Chapter 15}{lie-II-later}{\PrintNumber{268}{268}} \textit{their characteristic functions $H_1, \dots, H_m$ are independent of one another, then we can always use a homogeneous contact transformation to introduce new variables $x', p'$ in which $(H_1 f), \dots, (H_m f)$ become the infinitesimal translations}
\[
\frac{\partial f}{\partial x_1'}, \dots, \frac{\partial f}{\partial x_m'};
\]
\textit{clearly, we must have $m \leqslant n$.}\EDNote{fn80}{268}{*)}{Lie, Verhandlungen der Ges. d. W. zu Christiania, 1872.}

If in particular $m = 2$, then the characteristic functions $H_1, H_2$ are always independent of one another as soon as $(H_1 f)$ and $(H_2 f)$ represent two independent infinitesimal contact transformations. Thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{4}\textit{If two independent infinitesimal homogeneous contact transformations, say $(H_1 f)$ and $(H_2 f)$, are interchangeable, we can always use a homogeneous contact transformation to introduce new variables $x', p'$ in which $(H_1 f)$ and $(H_2 f)$ become the infinitesimal translations $\frac{\partial f}{\partial x_1'}$ and $\frac{\partial f}{\partial x_2'}$.\EDMark{fn80}{*)}}

\emph{Example}. If we apply the method given in \hyperlink{lie-tg-II-en-Thm-15}{Theorem~15}, \hyperlink{lie-tg-II-en-S-150}{p.~150}, to the equation
\[
x_1 x_1' + \cdots + x_n x_n' + 1 = 0,
\]
we get the contact transformation
\begin{align*}
x_i' &= -\frac{p_i}{\sum{}^{\kappa} x_\kappa p_\kappa}, & p_i' &= x_i \sum_{\kappa=1}^n x_\kappa p_\kappa \\
x_i &= -\frac{p_i'}{\sum{}^{\kappa} x_\kappa' p_\kappa'}, & p_i &= x_i' \sum_{\kappa=1}^n x_\kappa' p_\kappa',
\end{align*}
which for $n = 3$ becomes Poncelet's transformation by reciprocal polars.

If we now use this contact transformation to introduce new variables $x', p'$ into the infinitesimal projective transformations
\[
p_i, \quad x_i p_\kappa, \quad x_i \sum x_\kappa p_\kappa,
\]
we get
\begin{align*}
& p_i = x_i' \sum_{\kappa=1}^n x_\kappa' p_\kappa', \\
& x_i p_\kappa = - x_\kappa' p_i', \\
& x_i \sum_{\kappa=1}^n x_\kappa p_\kappa = p_i'.
\end{align*}
\Folio{269}{Chapter 15}{lie-II-later}{\PrintNumber{269}{269}} Thus our contact transformation transfers every infinitesimal projective transformation to another of the same kind; in particular, it transfers every linear homogeneous transformation $\sum c_{i\kappa} x_i p_\kappa$ to another of the same kind.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{68}

Suppose we are now given, in the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, two arbitrary infinitesimal contact transformations of the special form
\begin{align*}
Af &= (\varphi f) + \left(p_1 \frac{\partial \varphi}{\partial p_1} + \cdots + p_n \frac{\partial \varphi}{\partial p_n} - \varphi\right) \frac{\partial f}{\partial z} \\
Bf &= (\psi f) + \left(p_1 \frac{\partial \psi}{\partial p_1} + \cdots + p_n \frac{\partial \psi}{\partial p_n} - \psi\right) \frac{\partial f}{\partial z},
\end{align*}
where $\varphi$ and $\psi$ denote functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. We want to find the form of the infinitesimal transformation $ABf - BAf$.

Since $Af$ and $Bf$ both leave the Pfaffian expression
\[
dz - p_1 dx_1 - \cdots - p_n dx_n
\]
invariant, $ABf - BAf$ must do so as well. It must therefore have the form
\hypertarget{lie-tg-II-en-Kap-15-Eq-1}{}
\begin{equation}
ABf - BAf = (wf) + \left(p_1 \frac{\partial w}{\partial p_1} + \cdots + p_n \frac{\partial w}{\partial p_n} - w\right) \frac{\partial f}{\partial z}, \tag{1}
\end{equation}
where $w$, like $\varphi$ and $\psi$, depends only on the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$.

To find $w$ we can use the Jacobi identity. A direct calculation gives
\begin{gather*}
ABf - BAf = \bigl(\varphi(\psi f)\bigr) - \bigl(\psi(\varphi f)\bigr) + \\
+ \left\{\left(\varphi, \sum_{i=1}^n p_i \frac{\partial \psi}{\partial p_i} - \psi\right) - \left(\psi, \sum_{i=1}^n p_i \frac{\partial \varphi}{\partial p_i} - \varphi\right)\right\} \frac{\partial f}{\partial z},
\end{gather*}
or, taking account of that identity and dropping the terms that cancel in the coefficient of $\frac{\partial f}{\partial z}$,
\begin{gather*}
ABf - BAf = \\
\bigl((\varphi\psi) f\bigr) + \left\{\sum_{i=1}^n p_i \left(\varphi \frac{\partial \psi}{\partial p_i}\right) + \sum_{i=1}^n p_i \left(\frac{\partial \varphi}{\partial p_i} \psi\right) - (\varphi\psi)\right\} \frac{\partial f}{\partial z},
\end{gather*}
which we can also write as
\[
ABf - BAf = \bigl((\varphi\psi) f\bigr) + \left\{\sum_{i=1}^n p_i \frac{\partial (\varphi\psi)}{\partial p_i} - (\varphi\psi)\right\} \frac{\partial f}{\partial z}.
\]
So $w$ is simply $(\varphi\psi)$.

\leavevmode \Folio{270}{Chapter 15}{lie-II-later}{\PrintNumber{270}{270}} In words:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{5}\textit{If $Af$ and $Bf$ are two infinitesimal contact transformations of the special form}
\begin{align*}
Af &= (\varphi f) + \left(\sum_{i=1}^n p_i \frac{\partial \varphi}{\partial p_i} - \varphi\right) \frac{\partial f}{\partial z} \\
Bf &= (\psi f) + \left(\sum_{i=1}^n p_i \frac{\partial \psi}{\partial p_i} - \psi\right) \frac{\partial f}{\partial z}
\end{align*}
\textit{with characteristic functions $\varphi(x, p)$ and $\psi(x, p)$, then $ABf - BAf$ is always an infinitesimal contact transformation of the same kind, and its characteristic function has the form $(\varphi\psi)$.}

\begin{kleindruck}

The preceding arguments show that the notion of an ``infinitesimal contact transformation'' leads necessarily to the Jacobi identity. Indeed, equation \hyperlink{lie-tg-II-en-Kap-15-Eq-1}{(1)} of the text can be written as follows:
\begin{gather*}
\bigl(\varphi(\psi f)\bigr) - \bigl(\psi(\varphi f)\bigr) + \tau \frac{\partial f}{\partial z} = \\
(wf) + \left(p_1 \frac{\partial w}{\partial p_1} + \cdots + p_n \frac{\partial w}{\partial p_n} - w\right) \frac{\partial f}{\partial z}.
\end{gather*}
If we take $f$ here to be an arbitrary function $\chi$ of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ alone, we see that an equation of the form
\[
\bigl(\varphi(\psi\chi)\bigr) - \bigl(\psi(\varphi\chi)\bigr) = (w\chi)
\]
holds identically, with $w$ depending only on $\varphi$ and $\psi$. Both sides of this equation are linear and homogeneous in the differential quotients of $\chi$; equating corresponding coefficients gives expressions for the differential quotients of $w$, from which we can then determine $w$ itself. We find $w = (\varphi\psi) + \mathrm{const.}$, which gives us back the identity
\[
\bigl(\varphi(\psi\chi)\bigr) - \bigl(\psi(\varphi\chi)\bigr) \equiv \bigl((\varphi\psi)\chi\bigr).
\]

\end{kleindruck}

From \hyperlink{lie-tg-II-en-Kap-15-Satz-5}{Proposition~5}, using \hyperlink{lie-tg-II-en-S-255}{p.~255}, we have:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{6}\textit{Two infinitesimal contact transformations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ whose characteristic functions $\varphi$ and $\psi$ depend only on the $x, p$ are interchangeable if and only if the expression $(\varphi\psi)$ vanishes identically.}

On the other hand, for the reduced infinitesimal transformations of the form $(\varphi f)$ we have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{7}\textit{The two infinitesimal transformations $(\varphi f)$ and $(\psi f)$, in which $\varphi$ and $\psi$ denote functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, are interchangeable with each other if and only if the expression $(\varphi\psi)$ reduces to a constant.}

\leavevmode \Folio{271}{Chapter 15}{lie-II-later}{\PrintNumber{271}{271}} Indeed, for the two infinitesimal transformations
\[
A_1 f = (\varphi_1 f), \quad A_2 f = (\varphi_2 f)
\]
in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ to be interchangeable, it is necessary and sufficient that the expression
\[
A_1 A_2 f - A_2 A_1 f = \bigl((\varphi_1 \varphi_2) f\bigr)
\]
vanish identically; by \hyperlink{lie-tg-II-en-S-260}{p.~260}, this happens if and only if $(\varphi_1 \varphi_2)$ is equal to a constant.

If, in an infinitesimal contact transformation
\begin{align*}
Bf &= (\varphi f) + \left(\sum_{\nu=1}^n p_\nu \frac{\partial \varphi}{\partial p_\nu} - \varphi\right) \frac{\partial f}{\partial z} \\
&= [\varphi f]_{zxp} - \varphi \frac{\partial f}{\partial z},
\end{align*}
we use a contact transformation of the special form
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
to introduce the new variables $z',\allowbreak{} x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n'$, we first get (cf. \hyperlink{lie-tg-II-en-S-123}{p.~123}, \hyperlink{lie-tg-II-en-Kap-5-Satz-5}{Proposition~5})
\[
[\varphi f]_{zxp} = [\varphi f]_{z'x'p'}, \quad \frac{\partial f}{\partial z} = \frac{\partial f}{\partial z'} \cdot \frac{\partial z'}{\partial z} = \frac{\partial f}{\partial z'},
\]
so that
\[
[\varphi f]_{zxp} - \varphi \frac{\partial f}{\partial z} = [\varphi f]_{z'x'p'} - \varphi \frac{\partial f}{\partial z'}.
\]
In the new variables, then, we get an infinitesimal contact transformation whose characteristic function depends only on the $x', p'$ and is obtained from $\varphi$ by introducing the $x', p'$ in place of the $x, p$. Hence the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{8}\textit{If, in the infinitesimal contact transformation}
\[
\bigl(\varphi(x, p), f\bigr)_{xp} + \left(\sum_{\nu=1}^n p_\nu \frac{\partial \varphi}{\partial p_\nu} - \varphi\right) \frac{\partial f}{\partial z},
\]
\textit{we use a contact transformation of the form}
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{to introduce the new variables $z',\allowbreak{} x_1', \dots, x_n',\allowbreak{} p_1', \dots, p_n'$, we get an infinitesimal contact transformation}
\[
\bigl(\psi(x', p'), f\bigr)_{x'p'} + \left(\sum_{\nu=1}^n p_\nu' \frac{\partial \psi}{\partial p_\nu'} - \psi\right) \frac{\partial f}{\partial z'}
\]
\Folio{272}{Chapter 15}{lie-II-later}{\PrintNumber{272}{272}} \textit{whose characteristic function $\psi(x', p')$ is obtained by expressing $\varphi(x, p)$ in the new variables.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{69}

As we know, the theory of the most general finite contact transformations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ is the same as the theory of finite \textit{homogeneous} contact transformations in $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$; for by \hyperlink{lie-tg-II-en-S-139}{p.~139} f. we get the most general contact transformation in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ from the most general homogeneous contact transformation in $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ by calculating how the latter transforms the variables
\hypertarget{lie-tg-II-en-Kap-15-Eq-2}{}
\begin{equation}
z = y_{n+1}, \quad x_i = y_i, \quad p_i = -\frac{q_i}{q_{n+1}} \range{i = 1 \cdots n} \tag{2}
\end{equation}
among themselves.

We can already see that the most general infinitesimal homogeneous contact transformation in $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ will likewise transform the variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ in the same way as the most general infinitesimal contact transformation in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. We will first confirm this by calculation and then derive from the propositions of \hyperlink{lie-tg-II-en-Par-67}{\S~67} on infinitesimal homogeneous contact transformations the corresponding propositions on general infinitesimal contact transformations in $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$.

Let $H$ be an arbitrary function of $y_1, \dots, y_{n+1},\allowbreak{} q_1, \dots, q_{n+1}$ homogeneous of first order in the $q$, so that $(Hf)_{yq}$ represents an infinitesimal homogeneous contact transformation in the $y, q$. To find the increments that the variables
\begin{equation}
z = y_{n+1}, \quad x_i = y_i, \quad p_i = -\frac{q_i}{q_{n+1}} \range{i = 1 \cdots n} \tag{2}
\end{equation}
receive under the infinitesimal transformation $(Hf)_{yq}$, we need only calculate the increment that $(Hf)_{yq}$ gives an entirely arbitrary function $F$ of
\[
y_{n+1}, \quad y_1, \dots, y_n, \quad \frac{-q_1}{q_{n+1}}, \dots, \frac{-q_n}{q_{n+1}};
\]
it will turn out that this increment $(HF)_{yq}$ depends only on $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$.

We can set
\[
H = - q_{n+1} \cdot W\left(y_{n+1}, y_1, \dots, y_n, \frac{-q_1}{q_{n+1}}, \dots, \frac{-q_n}{q_{n+1}}\right),
\]
\Folio{273}{Chapter 15}{lie-II-later}{\PrintNumber{273}{273}} where $W$ denotes an arbitrary function of its arguments; then we have
\[
(HF)_{yq} = - q_{n+1} \cdot (WF)_{yq} - W \cdot (q_{n+1} F)_{yq}.
\]
Now the relations \hyperlink{lie-tg-II-en-Kap-15-Eq-2}{(2)} give us, first,
\[
(q_{n+1} F)_{yq} = \frac{\partial F}{\partial z}
\]
and, on the other hand (cf. \hyperlink{lie-tg-II-en-S-143}{p.~143} f.),
\hypertarget{lie-tg-II-en-Kap-15-Eq-3}{}
\begin{equation}
- q_{n+1} (WF)_{yq} = [WF]_{zxp}. \tag{3}
\end{equation}
It follows that we have the equation
\hypertarget{lie-tg-II-en-Kap-15-Eq-4}{}
\begin{equation}
(HF)_{yq} = [WF]_{zxp} - W \frac{\partial F}{\partial z}, \tag{4}
\end{equation}
\textit{which holds identically if $F$ is an arbitrary function of the quantities \hyperlink{lie-tg-II-en-Kap-15-Eq-2}{(2)}.} But the expression on the right of \hyperlink{lie-tg-II-en-Kap-15-Eq-4}{(4)} really does represent the most general infinitesimal contact transformation in the $z, x, p$, for $W$ is an arbitrary function of the $z, x, p$.

This gives us the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{9}\textit{If $H$ and $F$ are arbitrary functions of $y_1, \dots, y_{n+1}$, $q_1, \dots, q_{n+1}$, with the sole restriction that $H$ be homogeneous of first order in the $q$ and $F$ homogeneous of order zero, and if we set}
\[
H = - q_{n+1} \cdot W\!\left(y_{n+1}, y_1, \dots, y_n, \frac{-q_1}{q_{n+1}}, \dots, \frac{-q_n}{q_{n+1}}\right)
\]
\textit{and finally define the quantities $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ by the equations}
\begin{gather*}
z = y_{n+1}, \quad x_1 = y_1, \dots, x_n = y_n \\
p_1 = \frac{-q_1}{q_{n+1}}, \dots, p_n = \frac{-q_n}{q_{n+1}},
\end{gather*}
\textit{then the relation}
\[
(HF)_{yq} = [WF]_{zxp} - W \frac{\partial F}{\partial z}
\]
\textit{holds identically.}

This proposition can also be stated as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{10}\textit{The most general infinitesimal homogeneous contact transformation in the variables $y_1, \dots, y_{n+1}$, $q_1, \dots, q_{n+1}$ transforms the variables}
\begin{gather*}
z = y_{n+1}, \quad x_i = y_i, \quad p_i = \frac{-q_i}{q_{n+1}} \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{exactly as the most general infinitesimal contact transformation in $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ does. Specifically, the infinitesimal homogeneous contact transformation $(Hf)_{yq}$ transforms the $z, x, p$ by the infinitesimal contact transformation} \Folio{274}{Chapter 15}{lie-II-later}{\PrintNumber{274}{274}}
\[
[WF]_{zxp} - W \frac{\partial F}{\partial z},
\]
\textit{where the characteristic function $W(z, x, p)$ is related to the characteristic function $H(y, q)$ by the equation}
\[
W(z, x, p) = \frac{-H(y, q)}{q_{n+1}}.
\]

If
\[
[W_1 F]_{zxp} - W_1 \frac{\partial F}{\partial z} = B_1 F, \quad [W_2 F]_{zxp} - W_2 \frac{\partial F}{\partial z} = B_2 F
\]
are two infinitesimal contact transformations in $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$, then $B_1 B_2 F - B_2 B_1 F$ also leaves the Pfaffian equation
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
invariant and is therefore an infinitesimal contact transformation. In short, an equation of the form
\[
B_1 B_2 F - B_2 B_1 F = [VF]_{zxp} - V \frac{\partial F}{\partial z}
\]
holds.

Let us actually calculate the characteristic function $V$, which can depend only on $W_1$ and $W_2$.

If we set
\[
- q_{n+1} W_1(z, x, p) = H_1(y, q), \quad - q_{n+1} W_2(z, x, p) = H_2(y, q)
\]
and also
\[
(H_1 f)_{yq} = A_1 f, \quad (H_2 f)_{yq} = A_2 f,
\]
and take $F$ to be an arbitrary function of the $z, x, p$, then by \hyperlink{lie-tg-II-en-Kap-15-Satz-9}{Proposition~9}, \hyperlink{lie-tg-II-en-S-273}{p.~273}, the following holds identically:
\hypertarget{lie-tg-II-en-Kap-15-Eq-5}{}
\begin{equation}
\left\{
\begin{aligned}
A_1 F &= (H_1 F)_{yq} = [W_1 F]_{zxp} - W_1 \frac{\partial F}{\partial z} = B_1 F \\
A_2 F &= (H_2 F)_{yq} = [W_2 F]_{zxp} - W_2 \frac{\partial F}{\partial z} = B_2 F.
\end{aligned}
\right. \tag{5}
\end{equation}
It follows that
\[
A_1 A_2 F - A_2 A_1 F = B_1 B_2 F - B_2 B_1 F,
\]
or (cf. \hyperlink{lie-tg-II-en-S-173}{p.~173}),
\[
((H_1 H_2) F)_{yq} = B_1 B_2 F - B_2 B_1 F.
\]
Now $(H_1 H_2)_{yq}$ is homogeneous of first order in the $q$, so we can set
\[
\frac{(H_1 H_2)_{yq}}{q_{n+1}} = - \mathfrak{W}(z, x_1, \dots, x_n, p_1, \dots, p_n)
\]
and get, by \hyperlink{lie-tg-II-en-Kap-15-Satz-9}{Proposition~9}, \hyperlink{lie-tg-II-en-S-273}{p.~273},
\begin{align*}
((H_1 H_2) F)_{yq} &= [\mathfrak{W} F]_{zxp} - \mathfrak{W} \frac{\partial F}{\partial z} \\
&= B_1 B_2 F - B_2 B_1 F.
\end{align*}
\Folio{275}{Chapter 15}{lie-II-later}{\PrintNumber{275}{275}} In other words, the characteristic function $V$ defined above is equal to $\mathfrak{W}$.

To express $\mathfrak{W}$ directly in terms of $W_1$ and $W_2$, note that
\begin{align*}
(H_1 H_2)_{yq} &= (H_1, - q_{n+1} W_2)_{yq} \\
&= - q_{n+1} (H_1 W_2)_{yq} + \frac{\partial H_1}{\partial y_{n+1}} W_2.
\end{align*}
By \hyperlink{lie-tg-II-en-Kap-15-Satz-9}{Proposition~9}, we again have
\[
(H_1 W_2)_{yq} = [W_1 W_2]_{zxp} - W_1 \frac{\partial W_2}{\partial z};
\]
consequently
\begin{align*}
\frac{(H_1 H_2)_{yq}}{q_{n+1}} &= - [W_1 W_2]_{zxp} + W_1 \frac{\partial W_2}{\partial z} + \frac{1}{q_{n+1}} \cdot \frac{\partial H_1}{\partial y_{n+1}} \cdot W_2 \\
&= - [W_1 W_2]_{zxp} + W_1 \frac{\partial W_2}{\partial z} - W_2 \frac{\partial W_1}{\partial z}
\end{align*}
and
\[
\mathfrak{W} = [W_1 W_2]_{zxp} - \left(W_1 \frac{\partial W_2}{\partial z} - W_2 \frac{\partial W_1}{\partial z}\right).
\]

In words, this result is as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{44}\textit{If}
\[
B_\kappa F = [W_\kappa F]_{zxp} - W_\kappa \frac{\partial F}{\partial z} \range{\kappa = 1, 2}
\]
\textit{are two infinitesimal contact transformations in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$, with characteristic functions $W_1(z, x, p)$ and $W_2(z, x, p)$, then $B_1 B_2 F - B_2 B_1 F$ is also an infinitesimal contact transformation, with characteristic function}
\[
\mathfrak{W}(z, x, p) = [W_1 W_2]_{zxp} - \left(W_1 \frac{\partial W_2}{\partial z} - W_2 \frac{\partial W_1}{\partial z}\right),
\]
\textit{so that $B_1 B_2 F - B_2 B_1 F$ has the form}\PrintNote{fn81}{275\,*)}{Lie, Abhandlungen der\Sic{2-R4.3} Kgl. Sächs. Ges. d. W. vol.~XIV, no.~12.}
\[
B_1 B_2 F - B_2 B_1 F = [\mathfrak{W} F]_{zxp} - \mathfrak{W} \frac{\partial F}{\partial z}.\text{\EDMark{fn81}{*)}}.
\]

Let us now examine how an infinitesimal contact transformation
\[
[WF]_{z, x, p} - W \frac{\partial F}{\partial z}
\]
behaves when, in place of the $z, x, p$, we introduce the new variables $z'$, $x'$, $p'$ by means of a contact transformation \Folio{276}{Chapter 15}{lie-II-later}{\PrintNumber{276}{276}}
\hypertarget{lie-tg-II-en-Kap-15-Eq-5a}{}
\begin{gather}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \tag{5a} \\
\range{i = 1 \cdots n} \notag.
\end{gather}

By \hyperlink{lie-tg-II-en-Kap-5}{Chap.~5}, \hyperlink{lie-tg-II-en-Kap-5-Satz-5}{Proposition~5}, \hyperlink{lie-tg-II-en-S-123}{p.~123}, we have
\[
[WF]_{z, x, p} = \rho \cdot [WF]_{z', x', p'},
\]
where $\rho$ is found from the identity
\[
dZ - P_1 dX_1 - \cdots - P_n dX_n = \rho (dz - p_1 dx_1 - \cdots - p_n dx_n).
\]
Further,
\[
\frac{\partial F}{\partial z} = \frac{\partial F}{\partial z'} \cdot \frac{\partial z'}{\partial z} + \sum_{i=1}^n \frac{\partial F}{\partial x_i'} \cdot \frac{\partial x_i'}{\partial z} + \sum_{i=1}^n \frac{\partial F}{\partial p_i'} \cdot \frac{\partial p_i'}{\partial z};
\]
but (cf. \hyperlink{lie-tg-II-en-Kap-5}{Chap.~5}, \hyperlink{lie-tg-II-en-Kap-5-Satz-18}{Proposition~18}, \hyperlink{lie-tg-II-en-S-145}{p.~145}) we have
\hypertarget{lie-tg-II-en-Kap-15-Eq-6}{}
\begin{gather}
\left\{
\begin{aligned}
\frac{\partial z'}{\partial z} &= \rho - \frac{1}{\rho} [\rho Z]_{z, x, p} = \rho - [\rho z']_{z', x', p'} \\
\frac{\partial x_i'}{\partial z} &= - \frac{1}{\rho} [\rho X_i]_{z, x, p} = - [\rho x_i']_{z', x', p'} \\
\frac{\partial p_i'}{\partial z} &= - \frac{1}{\rho} [\rho P_i]_{z, x, p} = - [\rho p_i']_{z', x', p'}
\end{aligned}
\right. \tag{6} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
so we get
\begin{gather*}
\frac{\partial F}{\partial z} = \frac{\partial F}{\partial z'} \left\{ \rho - [\rho z']_{z', x', p'} \right\} - \sum_{i=1}^n \frac{\partial F}{\partial x_i'} [\rho x_i']_{z', x', p'} - \\
- \sum_{i=1}^n \frac{\partial F}{\partial p_i'} [\rho p_i']_{z', x', p'},
\end{gather*}
or
\[
\frac{\partial F}{\partial z} = \rho \frac{\partial F}{\partial z'} - [\rho F]_{z', x', p'}.
\]
We now get
\[
[WF]_{z, x, p} - W \frac{\partial F}{\partial z} = \rho \cdot [WF]_{z', x', p'} + W [\rho F]_{z', x', p'} - \rho W \cdot \frac{\partial F}{\partial z'},
\]
which can be written as follows:
\[
[WF]_{z, x, p} - W \frac{\partial F}{\partial z} = [\rho W, F]_{z', x', p'} - \rho W \cdot \frac{\partial F}{\partial z'}.
\]
Thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{45}\textit{If, in an infinitesimal contact transformation}
\[
[WF]_{z, x, p} - W \cdot \frac{\partial F}{\partial z}
\]
\textit{with characteristic function $W(z, x, p)$, we introduce new variables $z'$, $x'$, $p'$\Sic{2-K088} by means of a contact transformation} \Folio{277}{Chapter 15}{lie-II-later}{\PrintNumber{277}{277}}
\begin{gather}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \tag{5a} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
\textit{we always get another infinitesimal contact transformation in the $z'$, $x'$, $p'$:}
\[
[\mathfrak{W} F]_{z', x', p'} - \mathfrak{W} \frac{\partial F}{\partial z'}.
\]
\textit{The characteristic function $\mathfrak{W}(z',\allowbreak{} x',\allowbreak{} p')$ of this last transformation has the form}
\[
\mathfrak{W}(z', x', p') = \rho(z, x, p) \cdot W(z, x, p),
\]
\textit{where $\rho(z, x, p)$ is defined by the identity}\EDNote{fn82}{277}{*)}{Lie, Abhandlungen der Kgl. Sächsischen Ges. d. W. vol.~XIV, no.~12.}
\[
dZ - \sum_{i=1}^n P_i dX_i \equiv \rho \left( dz - \sum_{i=1}^n p_i dx_i \right).
\]

We will now derive the theorem we have just proved in another way.

Let
\[
[WF]_{z, x, p} - W \frac{\partial F}{\partial z}
\]
be any infinitesimal contact transformation in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$, and let
\hypertarget{lie-tg-II-en-Kap-15-Eq-7}{}
\begin{gather}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \tag{7} \\
\range{i = 1 \cdots n} \notag
\end{gather}
be any finite contact transformation.

If we set
\hypertarget{lie-tg-II-en-Kap-15-Eq-8}{}
\begin{equation}
z = y_{n+1}, \quad x_i = y_i, \quad p_i = \frac{-q_i}{q_{n+1}} \range{i = 1 \cdots n} \tag{8}
\end{equation}
and also
\[
- q_{n+1} \cdot W\!\left(y_{n+1}, y_1, \dots, y_n, \frac{-q_1}{q_{n+1}}, \dots, \frac{-q_n}{q_{n+1}}\right) = H(y, q),
\]
then by \hyperlink{lie-tg-II-en-Kap-15-Satz-10}{Proposition~10}, \hyperlink{lie-tg-II-en-S-273}{p.~273}, we have
\hypertarget{lie-tg-II-en-Kap-15-Eq-9}{}
\begin{equation}
[WF]_{z, x, p} - W \frac{\partial F}{\partial z} = (HF)_{yq}, \tag{9}
\end{equation}
where the expression on the right naturally contains the $y, q$ only in the combinations \hyperlink{lie-tg-II-en-Kap-15-Eq-8}{(8)}. Now the contact transformation \hyperlink{lie-tg-II-en-Kap-15-Eq-7}{(7)} transforms the quantities \hyperlink{lie-tg-II-en-Kap-15-Eq-8}{(8)} in exactly the same way as a certain homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-15-Eq-7p}{}
\begin{equation}
y_\nu' = Y_\nu(y, q), \quad q_\nu' = Q_\nu(y, q) \range{\nu = 1 \cdots n+1} \tag{7$'$}
\end{equation}
in the variables $y_1, \dots, y_{n+1}$, $q_1, \dots, q_{n+1}$, which can easily be written down by following \hyperlink{lie-tg-II-en-S-141}{p.~141}. If we therefore want to know how the left-hand side of \hyperlink{lie-tg-II-en-Kap-15-Eq-9}{(9)} behaves when we apply the \Folio{278}{Chapter 15}{lie-II-later}{\PrintNumber{278}{278}} contact transformation \hyperlink{lie-tg-II-en-Kap-15-Eq-7}{(7)}, we need only use the homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-15-Eq-7p}{$(7')$} to introduce the new variables $y', q'$ into the right-hand side of \hyperlink{lie-tg-II-en-Kap-15-Eq-9}{(9)}, and then take account of the fact that the $y', q'$ are related to the $z', x', p'$ by the relations
\hypertarget{lie-tg-II-en-Kap-15-Eq-8p}{}
\begin{equation}
z' = y'_{n+1}, \; x'_i = y'_i, \; p'_i = \frac{- q'_i}{q'_{n+1}} \qquad \range{i = 1 \cdots n}. \tag{8$'$}
\end{equation}

On applying the homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-15-Eq-7p}{$(7')$}, the expression $(HF)_{yq}$ takes, by \hyperlink{lie-tg-II-en-S-131}{p.~131}, the form
\[
(HF)_{yq} = (HF)_{y'q'}.
\]
Now $H$, viewed as a function of the $y', q'$, is homogeneous of first order in the $q'$, and $F$ is homogeneous of order zero. If we therefore set
\[
H = - q'_{n+1} \cdot \mathfrak{W}\left(y'_{n+1}, \; y'_1, \dots, y'_n, \; \frac{- q'_1}{q'_{n+1}}, \dots, \frac{- q'_n}{q'_{n+1}}\right),
\]
then by \hyperlink{lie-tg-II-en-Kap-15-Satz-10}{Proposition~10}, \hyperlink{lie-tg-II-en-S-273}{p.~273}, we get
\[
(HF)_{y'q'} = [\mathfrak{W} F]_{z', x', p'} - \mathfrak{W} \frac{\partial F}{\partial z'},
\]
so on applying the contact transformation \hyperlink{lie-tg-II-en-Kap-15-Eq-7}{(7)} the left-hand side of \hyperlink{lie-tg-II-en-Kap-15-Eq-9}{(9)} takes the form
\[
[W F]_{z, x, p} - W \frac{\partial F}{\partial z} = [\mathfrak{W} F]_{z', x', p'} - \mathfrak{W} \frac{\partial F}{\partial z'}.
\]
The relation between $\mathfrak{W}$ and $W$ is given by the equation
\[
\mathfrak{W}(z', x', p') = \frac{q_{n+1}}{q'_{n+1}} W(z, x, p),
\]
where the expression $\frac{q_{n+1}}{q'_{n+1}}$ is plainly a function of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ alone. By \hyperlink{lie-tg-II-en-S-140}{p.~140} f., it is precisely the function $\rho(z, x, p)$ defined by the identity
\[
dZ - \sum_{i=1}^n P_i dX_i \equiv \rho(z, x, p) \cdot \left(dz - \sum_{i=1}^n p_i dx_i\right).
\]
Consequently we have
\[
\mathfrak{W}(z', x', p') = \rho(z, x, p) \cdot W(z, x, p),
\]
and this completes the promised new proof of \hyperlink{lie-tg-II-en-Thm-45}{Theorem~45}, \hyperlink{lie-tg-II-en-S-276}{p.~276}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{70}

The importance of the Jacobi identity justifies making room here for a conceptual interpretation of it. The arguments in this paragraph will not, however, be used in what follows.

\leavevmode \Folio{279}{Chapter 15}{lie-II-later}{\PrintNumber{279}{279}} The infinitesimal transformation $(\varphi f)_{xp}$ in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ generates a one-term group whose finite transformations are as follows:
\hypertarget{lie-tg-II-en-Kap-15-Eq-10}{}
\begin{gather}
\left\{
\begin{aligned}
x'_i &= x_i + \frac{\varepsilon}{1} (\varphi x_i)_{xp} + \frac{\varepsilon^2}{1 \cdot 2} \bigl(\varphi(\varphi x_i)\bigr)_{xp} + \cdots \\
p'_i &= p_i + \frac{\varepsilon}{1} (\varphi p_i)_{xp} + \frac{\varepsilon^2}{1 \cdot 2} \bigl(\varphi(\varphi p_i)\bigr)_{xp} + \cdots
\end{aligned}
\right. \tag{10} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
where $\varepsilon$ denotes the parameter of the one-term group.

If we now take $u'$ and $v'$ to be arbitrary functions of $x'_1, \dots, x'_n,\allowbreak{} p'_1, \dots, p'_n$, then according to \hyperlink{lie-tg-II-en-S-131}{p.~131} the transformation equations \hyperlink{lie-tg-II-en-Kap-15-Eq-10}{(10)} imply that the relation
\hypertarget{lie-tg-II-en-Kap-15-Eq-11}{}
\begin{equation}
(u'v')_{x'p'} = (u'v')_{xp} \tag{11}
\end{equation}
holds identically. If we therefore use \hyperlink{lie-tg-II-en-Kap-15-Eq-10}{(10)} to express the $x', p'$ in terms of the $x, p$ on both sides of this equation, we get an identity whatever the value of the parameter $\varepsilon$.

If $\Omega$ is an arbitrary function of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ and $\Omega'$ is the same function of $x'_1, \dots, x'_n,\allowbreak{} p'_1, \dots, p'_n$, then by Vol.~I, p.~52, the equations \hyperlink{lie-tg-II-en-Kap-15-Eq-10}{(10)} give us the equation
\[
\Omega' = \Omega + \frac{\varepsilon}{1} (\varphi \Omega)_{xp} + \frac{\varepsilon^2}{1 \cdot 2} \bigl(\varphi(\varphi \Omega)\bigr)_{xp} + \cdots,
\]
or, as we can write it using a readily understood abbreviation,
\[
\Omega' = \Omega + \frac{\varepsilon}{1} (\varphi \Omega)^1_{xp} + \frac{\varepsilon^2}{1 \cdot 2} (\varphi \Omega)^2_{xp} + \cdots + \frac{\varepsilon^m}{m!} (\varphi \Omega)^m_{xp} + \cdots.
\]

On the one hand, this formula gives
\[
(u'v')_{x'p'} = (uv)_{xp} + \frac{\varepsilon}{1} \bigl(\varphi(uv)\bigr)^1_{xp} + \cdots + \frac{\varepsilon^m}{m!} \bigl(\varphi(uv)\bigr)^m_{xp} + \cdots.
\]
On the other hand, we have
\begin{align*}
(u'v')_{xp} &= \left(u + \frac{\varepsilon}{1} (\varphi u)^1_{xp} + \cdots, \; v + \frac{\varepsilon}{1} (\varphi v)^1_{xp} + \cdots\right)_{xp} \\
&= (uv)_{xp} + \frac{\varepsilon}{1} \bigl\{\bigl(u(\varphi v)^1\bigr) + \bigl((\varphi u)^1 v\bigr)\bigr\} + \cdots.
\end{align*}
Here the coefficient of $\frac{\varepsilon^m}{m!}$ has the simple form
\begin{gather*}
\bigl((\varphi u)^m v\bigr) + \frac{m}{1} \bigl((\varphi u)^{m-1} (\varphi v)^1\bigr) + \\
+ \frac{m(m - 1)}{1 \cdot 2} \bigl((\varphi u)^{m-2} (\varphi v)^2\bigr) + \cdots + \bigl(u(\varphi v)^m\bigr),
\end{gather*}
with the familiar binomial coefficients. Indeed, if $\kappa$ and $l$ are \Folio{280}{Chapter 15}{lie-II-later}{\PrintNumber{280}{280}} fixed positive integers, then the series expansion of $(u'v')_{xp}$ contains just one term of the form
\[
\varepsilon^{\kappa + l} \bigl((\varphi u)^\kappa (\varphi v)^l\bigr),
\]
and that term plainly has the numerical coefficient
\begin{align*}
\frac{1}{\kappa!} \cdot \frac{1}{l!} &= \frac{1}{(\kappa + l)!} \cdot \frac{(\kappa + l)(\kappa + l - 1) \cdots (\kappa + l - \kappa + 1)}{\kappa!} \\
&= \frac{1}{(\kappa + l)!} \cdot \frac{(\kappa + l)(\kappa + l - 1) \cdots (\kappa + l - l + 1)}{l!}.
\end{align*}

If we substitute the expressions we have found for $(u'v')_{x'p'}$ and $(u'v')_{xp}$ into equation \hyperlink{lie-tg-II-en-Kap-15-Eq-11}{(11)}, we must get an identity whatever the value of $\varepsilon$. We thus see that the following infinitely many identities hold among the three arbitrary functions $\varphi, u, v$ of the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$:
\begin{gather*}
\bigl(\varphi(uv)\bigr)^m \equiv \bigl((\varphi u)^m v\bigr) + \frac{m}{1} \bigl((\varphi u)^{m-1} (\varphi v)^1\bigr) + \\
+ \frac{m(m - 1)}{1 \cdot 2} \bigl((\varphi u)^{m-2} (\varphi v)^2\bigr) + \cdots + \bigl(u(\varphi v)^m\bigr) \\
\range{m = 1, 2, 3 \cdots }.
\end{gather*}

The first of these identities is the Jacobi identity we already know,
\[
\bigl(\varphi(uv)\bigr) \equiv \bigl((\varphi u)v\bigr) + \bigl(u(\varphi v)\bigr);
\]
all the others, as one can easily see, are consequences of the Jacobi identity.

The Jacobi identity is thus an immediate consequence of the fact that the bracket expression $(uv)_{xp}$ remains invariant under every transformation
\[
x'_i = X_i(x, p), \qquad p'_i = P_i(x, p) \qquad \range{i = 1 \cdots n}
\]
in which the functions $X$ and $P$ satisfy the canonical relations.

If we take the quantity $\varepsilon$ above to be infinitesimal, equal to $\delta t$, so that the transformation \hyperlink{lie-tg-II-en-Kap-15-Eq-10}{(10)} coincides with the infinitesimal transformation $(\varphi f)_{xp}$, and neglect all powers of $\delta t$ of second and higher order in the calculations above, we can also state our result as follows:

\textit{The Jacobi identity, which holds among any three functions $u, v, \varphi$ of the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, says that the bracket expression $(uv)_{xp}$ remains invariant under every infinitesimal transformation of the form $(\varphi f)_{xp}$.}

\leavevmode \Folio{281}{Chapter 15}{lie-II-later}{\PrintNumber{281}{281}} This gives us a conceptual interpretation of the Jacobi identity.\EDNote{fn83}{281}{*)}{Cf. Lie, Theorie der Transformationsgruppen, Math. Ann. vol.~XVI.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{71}

Here we consider some generalizations of Poisson's theorem (see \hyperlink{lie-tg-II-en-S-173}{p.~173}). As it happens, we make no use of them in this volume.

We can ask: When does the linear partial differential equation of first order
\[
Af = (uf) = 0
\]
in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ admit the infinitesimal transformation $(vf) = Bf$?

The answer is easy to give. The necessary and sufficient condition (Vol.~I, p.~140) is that a relation of the form
\[
ABf - BAf = \lambda(x, p) \cdot Af
\]
hold. Thus we must have
\[
\bigl(u(vf)\bigr) - \bigl(v(uf)\bigr) \equiv \bigl((uv)f\bigr) = \lambda \cdot (uf).
\]
This condition-equation decomposes into
\begin{gather*}
\frac{\partial(uv)}{\partial x_i} = \lambda \frac{\partial u}{\partial x_i}, \qquad \frac{\partial(uv)}{\partial p_i} = \lambda \frac{\partial u}{\partial p_i} \\
\range{i = 1 \cdots n},
\end{gather*}
so $\lambda$, and hence $(uv)$ as well, must be a function of $u$ alone.

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{11}\textit{The linear partial differential equation $(uf) = 0$ in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ admits the infinitesimal transformation $(vf)$ if and only if $(uv)$ is a function of $u$ alone.}

The more general question is also easily settled: When does a linear partial differential equation $(P_1, f) = 0$ in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ admit the infinitesimal transformation
\[
Bf = \sum_{\kappa}  \xi_\kappa(x, p) \frac{\partial f}{\partial x_\kappa} + \sum_{\kappa}  \pi_\kappa(x, p) \frac{\partial f}{\partial p_\kappa}\,?
\]
?

To answer this question, we introduce canonical variables $X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ in which $(P_1 f) = 0$ takes the form
\[
(P_1 f) = \frac{\partial f}{\partial X_1} = 0.
\]
If now
\[
Bf = \sum_{\kappa}  \alpha_\kappa(X, P) \frac{\partial f}{\partial X_\kappa} + \sum_{\kappa}  \beta_\kappa(X, P) \frac{\partial f}{\partial P_\kappa},
\]
\Folio{282}{Chapter 16}{lie-II-later}{\PrintNumber{282}{282}} we see at once that the necessary and sufficient condition is that $\alpha_2, \dots, \alpha_n,\allowbreak{} \beta_1, \dots, \beta_n$ be independent of $X_1$.

If $w$ is a solution of the differential equation $(uf) = 0$ and $(vf)$ is an infinitesimal transformation that leaves the equation $(uf) = 0$ invariant, then $(vw)$ is also a solution of $(uf) = 0$ (Vol.~I, p.~130). Combining this with \hyperlink{lie-tg-II-en-Kap-15-Satz-11}{Proposition~11}, just proved, gives us a first generalization of Poisson's theorem:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{12}\textit{If $w$ is a solution of the differential equation $(uf) = 0$ in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ and $v$ is any function such that the expression $(uv)$ is a function of $u$ alone, then $(vw)$ is always a solution of $(uf) = 0$ as well.}

This proposition, which incidentally could also be deduced directly from the Jacobi identity, can be generalized in several directions. For example, we have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{15}{13}\textit{If $w_1, \dots, w_m$ are solutions of the equation $(uf) = 0$ that satisfy the relations $(w_i w_\kappa) \equiv 0$ in pairs, and if, on the other hand, the function $v$ is such that $(uv)$ has the form}
\[
(uv) = \Omega(u, w_1, \dots, w_m),
\]
\textit{then $(vw_1), \dots, (vw_m)$ are all solutions of $(uf) = 0$.}

Indeed, under the assumptions of this proposition, the first and third terms on the left of the identity
\[
\bigl((uv)w_\kappa\bigr) + \bigl((vw_\kappa)u\bigr) + \bigl((w_\kappa u)v\bigr) \equiv 0
\]
vanish, so we do indeed have
\[
\bigl((vw_\kappa)u\bigr) \equiv 0 \qquad \range{\kappa = 1 \cdots m}.
\]

There are still other generalizations of Poisson's theorem that do not follow directly from the Jacobi identity, but this is not the place to go into them.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{16}{A Generalization of the Theory of Homogeneous Function Groups. Function Groups Regarded as Infinite Transformation Groups.}{Chapter 16. A Generalization of the Theory of Homogeneous Function Groups. Function Groups Regarded as Infinite Transformation Groups.}

In this chapter we deal chiefly with finite contact transformations of the special form
\hypertarget{lie-tg-II-en-Kap-16-Eq-1}{}
\begin{gather}
z' = Az + \Omega(x, p), \quad x'_i = X_i(x, p), \quad p'_i = P_i(x, p) \tag{1} \\
\range{i = 1 \cdots n} \notag
\end{gather}
and with the associated infinitesimal contact transformations, \Folio{283}{Chapter 16}{lie-II-later}{\PrintNumber{283}{283}} whose characteristic functions, by \hyperlink{lie-tg-II-en-S-261}{p.~261}, have the form $\varepsilon z + w(x,\allowbreak{} p)$, where $\varepsilon$ denotes a constant.

The arguments in this chapter, incidentally, are not needed to understand the chapters that follow; if we include them all the same, it is because they are important in their own right.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{72}

First, a few simple definitions and propositions.

We say (Vol.~I, p.~95) that a function $U$ of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ remains invariant under a given contact transformation of the form \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)} if \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)} implies a relation of the form
\[
U(z', x_1', \dots, x_n', p_1', \dots, p_n') = U(z, x_1, \dots, x_n, p_1, \dots, p_n).
\]
It follows at once \textit{that the homogeneous contact transformations}
\[
z' = z, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \qquad \range{i = 1 \cdots n}
\]
\textit{in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ can also be defined as those contact transformations of the form \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)} that leave the function $z$ invariant.}

If $u_1(x,\allowbreak{} p), \dots, u_r(x,\allowbreak{} p)$ is an $r$-term function group and \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)} gives relations of the form
\hypertarget{lie-tg-II-en-Kap-16-Eq-2}{}
\begin{equation}
u_\kappa(x', p') = F_\kappa\bigl(u_1(x, p), \dots, u_r(x, p)\bigr) \qquad \range{\kappa = 1 \cdots r}, \tag{2}
\end{equation}
then we say that the function group $u_1, \dots, u_r$ remains invariant under the contact transformation \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)}, or that it admits the transformation \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)}. Under the stated assumptions, and only under them, the contact transformation \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)} transfers every function of the function group $u_1, \dots, u_r$ to another function of the group.

The definition just given can be put a little differently. If $v_1, \dots, v_{2n-r}$ is the polar group of the function group $u_1, \dots, u_r$, then the latter consists of all solutions of the complete system
\hypertarget{lie-tg-II-en-Kap-16-Eq-3}{}
\begin{equation}
(v_1 f)_{x, p} = 0, \dots, (v_{2n-r} f)_{x, p} = 0. \tag{3}
\end{equation}
Now if the function group $u_1, \dots, u_r$ remains invariant under the contact transformation \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)}, then (Vol.~I, p.~138) so does the complete system \hyperlink{lie-tg-II-en-Kap-16-Eq-3}{(3)}, and conversely. Thus we can say:

\textit{The $r$-term function group $u_1(x,\allowbreak{} p), \dots, u_r(x,\allowbreak{} p)$ remains invariant under the contact transformation \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)} if and only if the complete system}
\begin{equation}
(v_1 f)_{x, p} = 0, \dots, (v_{2n-r} f)_{x, p} = 0 \tag{3}
\end{equation}
\textit{belonging to its polar group $v_1, \dots, v_{2n-r}$ remains invariant under \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)}.}

\leavevmode \Folio{284}{Chapter 16}{lie-II-later}{\PrintNumber{284}{284}} At the same time we have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{16}{1}\textit{If the $r$-term function group $u_1(x,\allowbreak{} p), \dots, u_r(x,\allowbreak{} p)$ remains invariant under the contact transformation}
\begin{gather}
z' = Az + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \tag{1} \\
\range{i = 1 \cdots n} \notag,
\end{gather}
\textit{then the same holds for the associated polar group $v_1, \dots, v_{2n-r}$.}

This proposition follows immediately from the fact that every contact transformation \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)} transfers two reciprocal groups to two reciprocal groups (see \hyperlink{lie-tg-II-en-S-185}{p.~185}).

For the \textit{infinitesimal} contact transformation $\varepsilon z + w(x,\allowbreak{} p)$, whose symbol is
\[
[\varepsilon z + w(x, p), f]_{z, x, p} - \bigl(\varepsilon z + w(x, p)\bigr) \frac{\partial f}{\partial z},
\]
to leave the function $U(z, x, p)$ invariant, it is necessary and sufficient (\hyperlink{lie-tg-II-en-S-255}{p.~255} f.) that the expression
\[
[\varepsilon z + w(x, p), U]_{z, x, p} - \bigl(\varepsilon z + w(x, p)\bigr) \frac{\partial U}{\partial z}
\]
vanish identically.

If the infinitesimal contact transformation under discussion leaves the complete system \hyperlink{lie-tg-II-en-Kap-16-Eq-3}{(3)} defined above invariant, we say that \textit{it leaves the function group $u_1(x,\allowbreak{} p), \dots, u_r(x,\allowbreak{} p)$ invariant.} By Vol.~I, Chap.~8, we can therefore also put it this way:

\textit{The $r$-term function group $u_1(x,\allowbreak{} p), \dots, u_r(x,\allowbreak{} p)$ admits the infinitesimal contact transformation $\varepsilon z + w(x,\allowbreak{} p)$ if and only if $r$ relations of the form}
\begin{gather*}
[\varepsilon z + w(x, p), u_\kappa]_{z, x, p} = \Pi_\kappa(u_1, \dots, u_r) \\
\range{\kappa = 1 \cdots r}
\end{gather*}
\textit{hold.}

For the complete system \hyperlink{lie-tg-II-en-Kap-16-Eq-3}{(3)} to remain invariant under all the \textit{finite} transformations of the one-term group
\[
[\varepsilon z + w(x, p), f]_{z, x, p} - \bigl(\varepsilon z + w(x, p)\bigr) \frac{\partial f}{\partial z},
\]
it is necessary and sufficient, by Vol.~I, Chap.~8, that it remain invariant under the \textit{infinitesimal} transformation of that one-term group. It follows that:

\textit{The $r$-term function group $u_1(x,\allowbreak{} p), \dots, u_r(x,\allowbreak{} p)$ admits all the finite contact transformations of the one-term group $\varepsilon z + w(x,\allowbreak{} p)$ if and only if it admits\Sic{2-K089} the infinitesimal contact transformation $\varepsilon z + w(x,\allowbreak{} p)$.}

\leavevmode \Folio{285}{Chapter 16}{lie-II-later}{\PrintNumber{285}{285}} If the function group $u_1(x,\allowbreak{} p), \dots, u_r(x,\allowbreak{} p)$ admits all the finite transformations of the one-term group $\varepsilon z + w(x,\allowbreak{} p)$, then by \hyperlink{lie-tg-II-en-Kap-16-Satz-1}{Proposition~1}, \hyperlink{lie-tg-II-en-S-284}{p.~284}, the same holds for the associated polar group $v_1, \dots, v_{2n-r}$. Combining this with what we have just said gives the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{16}{2}\textit{If an $r$-term function group $u_1(x,\allowbreak{} p), \dots, u_r(x,\allowbreak{} p)$ admits the infinitesimal contact transformation $\varepsilon z + w(x,\allowbreak{} p)$, then its associated polar group $v_1(x,\allowbreak{} p), \dots, v_{2n-r}(x,\allowbreak{} p)$ has the same property.}

This proposition can plainly also be stated as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{46}\textit{If $r$ independent functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ of an $r$-term function group satisfy $r$ relations of the form}
\begin{gather*}
[\varepsilon z + w(x, p), \varphi_\kappa]_{z, x, p} = U_\kappa(\varphi_1, \dots, \varphi_r) \\
\range{\kappa = 1 \cdots r},
\end{gather*}
\textit{then any $2n - r$ independent functions $\psi_1(x,\allowbreak{} p), \dots, \psi_{2n-r}(x,\allowbreak{} p)$ of the associated $(2n - r)$-term polar group satisfy relations of the corresponding form}
\begin{gather*}
[\varepsilon z + w(x, p), \psi_j]_{z, x, p} = V_j(\psi_1, \dots, \psi_{2n-r}) \\
\range{j = 1 \cdots 2n - r}.
\end{gather*}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{73}

The discussion in the previous paragraph gives us a deeper insight into the theory of homogeneous function groups and at the same time gives us a generalization of that theory.

An $r$-term function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ is homogeneous, by \hyperlink{lie-tg-II-en-Thm-28}{Theorem~28}, \hyperlink{lie-tg-II-en-S-215}{p.~215}, whenever $r$ relations of the form
\hypertarget{lie-tg-II-en-Kap-16-Eq-4}{}
\begin{equation}
\sum_{i=1}^n p_i \frac{\partial \varphi_\kappa}{\partial p_i} = U_\kappa(\varphi_1, \dots, \varphi_r) \qquad \range{\kappa = 1 \cdots r} \tag{4}
\end{equation}
hold. Comparing these with the symbol of the infinitesimal contact transformation $z$, which is
\[
[zf]_{z, x, p} - z \frac{\partial f}{\partial z} = - \sum_{i=1}^n p_i \frac{\partial f}{\partial p_i} - z \frac{\partial f}{\partial z},
\]
we see that the relations \hyperlink{lie-tg-II-en-Kap-16-Eq-4}{(4)} can be written as follows:
\[
[z\varphi_\kappa]_{z, x, p} = - U_\kappa(\varphi_1, \dots, \varphi_r) \qquad \range{\kappa = 1 \cdots r}.
\]

On the basis of what we said in the previous paragraph, we can therefore replace the old definition of homogeneous function groups with the following one:\EDNote{fn84}{285}{*)}{Cf. Lie, Verhandlungen der Ges. d. W. zu Christiania, December 1872.}

\leavevmode \Folio{286}{Chapter 16}{lie-II-later}{\PrintNumber{286}{286}} \textit{An $r$-term function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ is called homogeneous if it admits the infinitesimal contact transformation with characteristic function $z$.}

But if the function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ admits the infinitesimal contact transformation $z$, then by \hyperlink{lie-tg-II-en-Kap-16-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-285}{p.~285}, so does the associated polar group, which is therefore homogeneous as well.

This gives us a new proof and \textit{at the same time a conceptual explanation of the fundamental theorem of the theory of homogeneous function groups}, according to which the polar group of a homogeneous function group is also homogeneous (see \hyperlink{lie-tg-II-en-Thm-29}{Theorem~29}, \hyperlink{lie-tg-II-en-S-217}{p.~217}).

Moreover, \hyperlink{lie-tg-II-en-Kap-16-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-285}{p.~285}, makes it clear that the whole notion of homogeneous function groups is only a special case of a more general notion. We can, in fact, consider all function groups that admit any one \textit{given} infinitesimal contact transformation of the form $\varepsilon z + w(x,\allowbreak{} p)$. By \hyperlink{lie-tg-II-en-Kap-16-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-285}{p.~285}, the totality of all these function groups then has the property that the polar group of any function group in the set always belongs to the set as well.

Incidentally, \hyperlink{lie-tg-II-en-Kap-16-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-285}{p.~285}, can also be derived in another way.

If an $r$-term function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$, whose polar group is $\psi_1(x,\allowbreak{} p), \dots, \psi_{2n-r}(x,\allowbreak{} p)$, admits the infinitesimal contact transformation $\varepsilon z + w(x,\allowbreak{} p)$, then by \hyperlink{lie-tg-II-en-S-284}{p.~284} there are relations of the form
\hypertarget{lie-tg-II-en-Kap-16-Eq-5}{}
\begin{equation}
[\varepsilon z + w(x, p), \varphi_\kappa]_{z, x, p} = \Phi_\kappa(\varphi_1, \dots, \varphi_r) \qquad \range{\kappa = 1 \cdots r}. \tag{5}
\end{equation}
If, to begin with, $\varepsilon$ is zero, we can write these equations as
\[
(w \varphi_\kappa)_{x, p} = \Phi_\kappa(\varphi_1, \dots, \varphi_r) \qquad \range{\kappa = 1 \cdots r}.
\]
But if we substitute these expressions into the Jacobi identity
\[
\bigl((w \varphi_\kappa) \psi_j\bigr) + \bigl((\varphi_\kappa \psi_j) w\bigr) + \bigl((\psi_j w) \varphi_\kappa\bigr) = 0
\]
and take account of the fact that the first two terms on the left vanish, we find that relations of the form
\[
(w \psi_j)_{x, p} = \Psi_j(\psi_1, \dots, \psi_{2n-r}) \qquad \range{j = 1 \cdots 2n - r}
\]
hold. If, on the other hand, $\varepsilon \neq 0$, we use a contact transformation of the form
\begin{gather*}
z' = \varepsilon z + w(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
\Folio{287}{Chapter 16}{lie-II-later}{\PrintNumber{287}{287}} to introduce the new variables $z', x', p'$. If the $\varphi_\kappa$ and $\psi_j$ become $\bar{\varphi}_\kappa(x',\allowbreak{} p')$ and $\bar{\psi}_j(x', p')$, respectively, then \hyperlink{lie-tg-II-en-Kap-16-Eq-5}{(5)} becomes
\hypertarget{lie-tg-II-en-Kap-16-Eq-5p}{}
\begin{equation}
[z' \bar{\varphi}_\kappa]_{z', x', p'} = \frac{1}{\varepsilon} \Phi_\kappa(\bar{\varphi}_1, \dots, \bar{\varphi}_r) \qquad \range{\kappa = 1 \cdots r}, \tag{5$'$}
\end{equation}
which shows that the function group $\bar{\varphi}_1, \dots, \bar{\varphi}_r$ is homogeneous. By \hyperlink{lie-tg-II-en-Thm-29}{Theorem~29}, \hyperlink{lie-tg-II-en-S-217}{p.~217}, the associated polar group $\bar{\psi}_1, \dots, \bar{\psi}_{2n-r}$ is homogeneous as well, so there are relations of the form
\[
[z' \bar{\psi}_j]_{z', x', p'} = \Psi_j(\bar{\psi}_1, \dots, \bar{\psi}_{2n-r}) \qquad \range{j = 1 \cdots 2n - r},
\]
and these, when we reintroduce the old variables $z, x, p$, take the form
\begin{gather*}
[\varepsilon z + w(x, p), \psi_j]_{z, x, p} = \varepsilon \Psi_j(\psi_1, \dots, \psi_{2n-r}) \\
\range{j = 1 \cdots 2n - r}.
\end{gather*}
Both cases thus confirm \hyperlink{lie-tg-II-en-Thm-46}{Theorem~46}, \hyperlink{lie-tg-II-en-S-285}{p.~285}.

By quite similar considerations, we get the following proposition from \hyperlink{lie-tg-II-en-Thm-30}{Theorem~30} in \hyperlink{lie-tg-II-en-Kap-12}{Chap.~12}, \hyperlink{lie-tg-II-en-S-223}{p.~223}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{16}{3}\textit{If the $r$-term function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ admits the infinitesimal contact transformation $z + w(x, p)$, so that $r$ relations of the form}
\[
[z + w(x, p), \varphi_\kappa] = \Phi_\kappa(\varphi_1, \dots, \varphi_r) \qquad \range{\kappa = 1 \cdots r}
\]
\textit{hold, then we can always put this group into a canonical form $X_1, \dots, X_m,\allowbreak{} P_1, \dots, P_q$ such that the equations}
\begin{gather*}
[X_i, z + w(x, p)]_{z, x, p} = 0, \quad [P_j, z + w(x, p)]_{z, x, p} = P_j \\
\range{i = 1 \cdots m;\; j = 1 \cdots q}
\end{gather*}
\textit{are satisfied identically.}

This proposition gives us a new way to answer the question whether there is a contact transformation \hyperlink{lie-tg-II-en-Kap-16-Eq-1}{(1)} that transfers $s$ given functions $U_1(x,\allowbreak{} p), \dots, U_s(x,\allowbreak{} p)$ to $s$ other functions $V_1(x',\allowbreak{} p'), \dots, V_s(x',\allowbreak{} p')$ and also leaves a given function $z + w(x, p)$ invariant. There is no reason, however, to go into this in more detail.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{74}

Let $u_1(x,\allowbreak{} p), \dots, u_r(x,\allowbreak{} p)$ be any $r$-term function group, and let $X_1, \dots, X_{m+q},\allowbreak{} P_1, \dots, P_m$ be a canonical form of this group.

If we now take $U$ to be an arbitrary function of the group, then
\hypertarget{lie-tg-II-en-Kap-16-Eq-6}{}
\begin{equation}
[Uf] - U \frac{\partial f}{\partial z} \tag{6} \Sic{2-K090} \end{equation}
is an infinitesimal contact transformation that leaves the function group $u_1, \dots, u_r$ invariant. At the same time this infinitesimal transformation \Folio{288}{Chapter 16}{lie-II-later}{\PrintNumber{288}{288}} leaves \textit{each individual function} of the polar group associated with $u_1, \dots, u_r$ invariant, and hence in particular every excellent function of the group $u_1, \dots, u_r$. Moreover, it is easy to see that it is the most general \textit{infinitesimal} contact transformation of the form
\[
[\varphi(x, p), f] - \varphi(x, p)\frac{\partial f}{\partial z} \Sic{2-K090} \]
with these properties.

On the other hand, we want to find all the \textit{finite} contact transformations of the form
\hypertarget{lie-tg-II-en-Kap-16-Eq-7}{}
\begin{gather}
z' = z + O(x, p), \quad x'_i = \Xi_i(x, p), \quad p'_i = \Pi_i(x, p) \tag{7} \\
\range{i = 1 \cdots n} \notag
\end{gather}
that leave invariant the function group $u_1, \dots, u_r$ and at the same time every individual function of the associated polar group, and hence every excellent function of the group $u_1, \dots, u_r$ as well.

If $X_{m+q+1}, \dots, X_n$, $P_{m+1}, \dots, P_n$ are functions of the $x, p$ such that $X_1, \dots, X_n$, $P_1, \dots, P_n$ define a canonical $2n$-term function group, then in particular $X_{m+1}, \dots, X_n$, $P_{m+q+1}, \dots, P_n$ is a canonical form of the polar group associated with $u_1, \dots, u_r$. So all we need do is find the most general contact transformation \hyperlink{lie-tg-II-en-Kap-16-Eq-7}{(7)} that transfers the system of functions $X_1, \dots, X_{m+q}$, $P_1, \dots, P_m$ to another canonical form of the group $u_1, \dots, u_r$ and at the same time leaves the functions $X_{m+1}, \dots, X_n$, $P_{m+q+1}, \dots, P_n$ all invariant.

To solve this problem, we first find the most general canonical form $\mathfrak{X}_1, \dots, \mathfrak{X}_{m+q}$, $\mathfrak{P}_1, \dots, \mathfrak{P}_m$ of the function group $u_1, \dots, u_r$ for which $\mathfrak{X}_{m+1}, \dots, \mathfrak{X}_{m+q}$ are equal, in order, to $X_{m+1}, \dots, X_{m+q}$. Next, in the most general way we add to the functions $\mathfrak{X}_1, \dots, \mathfrak{X}_m$, $X_{m+1}, \dots, X_n$, $\mathfrak{P}_1, \dots, \mathfrak{P}_m$, $P_{m+q+1}, \dots, P_n$ further functions $\mathfrak{P}_{m+1}, \dots, \mathfrak{P}_{m+q}$ such that they form a canonical $2n$-term group. Finally, following \hyperlink{lie-tg-II-en-Thm-13}{Theorem~13}, \hyperlink{lie-tg-II-en-S-130}{p.~130}, we look for two functions $A(x, p)$ and $B(x, p)$ such that the equations
\begin{gather*}
\bar{z} = z + A(x, p), \quad \bar{x}_i = X_i(x, p), \quad \bar{p}_i = P_i(x, p) \\
\range{i = 1 \cdots n} \Sic{2-K091} \end{gather*}
and the equations
\begin{gather*}
\bar{z} = z + B(x, p), \quad \bar{x}_1 = \mathfrak{X}_1(x, p), \dots, \bar{x}_m = \mathfrak{X}_m(x, p) \\
\bar{x}_{m+1} = X_{m+1}(x, p), \dots, \bar{x}_n = X_n(x, p) \\
\bar{p}_1 = \mathfrak{P}_1(x, p), \dots, \bar{p}_{m+q} = \mathfrak{P}_{m+q}(x, p) \\
\bar{p}_{m+q+1} = P_{m+q+1}(x, p), \dots, \bar{p}_n = P_n(x, p)
\end{gather*}
\Folio{289}{Chapter 16}{lie-II-later}{\PrintNumber{289}{289}} each represent a contact transformation. Then by \hyperlink{lie-tg-II-en-S-132}{p.~132}, solving
\hypertarget{lie-tg-II-en-Kap-16-Eq-8}{}
\begin{equation}
\left\{
\begin{gathered}
z' + B(x', p') = z + A(x, p) \\
\mathfrak{X}_1(x', p') = X_1(x, p), \dots, \mathfrak{X}_m(x', p') = X_m(x, p) \\
X_{m+1}(x', p') = X_{m+1}(x, p), \dots, X_n(x', p') = X_n(x, p) \\
\mathfrak{P}_1(x', p') = P_1(x, p), \dots, \mathfrak{P}_{m+q}(x', p') = P_{m+q}(x, p) \\
P_{m+q+1}(x', p') = P_{m+q+1}(x, p), \dots, P_n(x', p') = P_n(x, p)
\end{gathered}
\right.
\tag{8}
\end{equation}
with respect to the $z', x', p'$ gives a contact transformation, and this is plainly the most general one of the form \hyperlink{lie-tg-II-en-Kap-16-Eq-7}{(7)} that leaves invariant the function group $u_1, \dots, u_r$ and at the same time all the functions of its polar group.

It is clear that all the contact transformations \hyperlink{lie-tg-II-en-Kap-16-Eq-8}{(8)} together form an infinite continuous transformation group with transformations inverse by pairs, and that this transformation group contains all the infinitesimal contact transformations
\begin{equation}
[Uf] - U\frac{\partial f}{\partial z}, \tag{6} \Sic{2-K092} \end{equation}
no matter what function of $u_1, \dots, u_r$ we take $U$ to be. Conversely, it is clear that for every \textit{infinitesimal} contact transformation \hyperlink{lie-tg-II-en-Kap-16-Eq-8}{(8)} the associated characteristic function depends only on $x_1, \dots, x_n$, $p_1, \dots, p_n$, for after all $z' - z$ is a function of the $x, p$ alone. It follows that the form \hyperlink{lie-tg-II-en-Kap-16-Eq-6}{(6)}, in which $U$ denotes an arbitrary function of $u_1, \dots, u_r$, embraces all the infinitesimal transformations of the infinite transformation group \hyperlink{lie-tg-II-en-Kap-16-Eq-8}{(8)}. Thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{47}\textit{If $u_1, \dots, u_r$ is any $r$-term function group in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, then there is an infinite continuous group of contact transformations whose infinitesimal transformations are all included in the form}
\begin{equation}
[Uf] - U\frac{\partial f}{\partial z}, \tag{6} \Sic{2-K093} \end{equation}
\textit{where $U$ denotes an arbitrary function of $u_1, \dots, u_r$.}

The infinite transformation group mentioned here plainly embraces all the one-term transformation groups of the form \hyperlink{lie-tg-II-en-Kap-16-Eq-6}{(6)}; whether, on the other hand, each of its finite transformations belongs to such a one-term group must remain undecided here.

If we drop the top equation from \hyperlink{lie-tg-II-en-Kap-16-Eq-8}{(8)}, we naturally get, in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ \Folio{290}{Chapter 16}{lie-II-later}{\PrintNumber{290}{290}} alone, an infinite group of reduced contact transformations. The infinitesimal transformations of this group are likewise reduced contact transformations, all of the form
\[
(U(u_1, \dots, u_r), f)_{x, p},
\]
where $U$ denotes an arbitrary function of its arguments.

We noted earlier (\hyperlink{lie-tg-II-en-S-260}{p.~260}) that \textit{the excellent functions} of an $r$-term function group, and likewise \textit{the functions of the associated polar group}, are \textit{differential invariants} under all one-term groups of the form $(U(u_1, \dots, u_r),\allowbreak{} f)$. But they are plainly also, at the same time, \textit{differential invariants under all the finite transformations of our infinite group} of contact transformations \hyperlink{lie-tg-II-en-Kap-16-Eq-8}{(8)}.

Let us state the following proposition here without further justification:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{16}{4}\textit{If the transformations of an infinite continuous transformation group are inverse by pairs, then every function that admits all the \emph{infinitesimal} transformations of the group also remains invariant under all its \emph{finite} transformations.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

Let us now sketch several questions.\EDNote{fn85}{290}{*)}{A number of such questions are settled in Verh. d. Ges. d. W. zu Christiania, February 1875, in the paper ``Discussion aller Integrationsmethoden der partiellen Differentialgleichungen erster Ordnung'' by \textsc{Sophus Lie}; cf. also Math. Ann. vol.~XI.}

Given an $r$-term function group $u_1(x,\allowbreak{} p), \dots, u_r(x,\allowbreak{} p)$, we can ask for all finite contact transformations of the form \hyperlink{lie-tg-II-en-Kap-16-Eq-7}{(7)} that leave the function group invariant. Naturally, all these transformations together form an infinite transformation group whose infinitesimal and finite transformations, we may mention in passing, can always be found directly without difficulty.

We can further look for all finite or infinitesimal contact transformations of the form \hyperlink{lie-tg-II-en-Kap-16-Eq-7}{(7)} that leave \textit{several} given function groups or functions invariant at the same time; here too, of course, we get infinite transformation groups in general.

On the other hand, we can look for \textit{all complete systems} in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ \textit{that remain invariant under such an infinite group.}\EDNote{fn86}{290}{**)}{Problems of this kind belong to the \textit{general theory of differential invariants}; cf. the paper just cited, Discussion, etc.}

\leavevmode \Folio{291}{Chapter 16}{lie-II-later}{\PrintNumber{291}{291}} It goes without saying that we can also carry out corresponding investigations if we restrict ourselves from the outset to homogeneous contact transformations in the $x, p$.

Let us give just one worked example here.

Suppose a function $u$ of the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ is given. We first ask for all infinitesimal contact transformations $\varphi(x, p)$ that leave $u$ invariant.

For the infinitesimal contact transformation $\varphi(x, p)$ to leave the function $u$ invariant, it is necessary and sufficient, by \hyperlink{lie-tg-II-en-S-255}{p.~255} f., that the expression $(\varphi u)$ vanish identically, so $\varphi(x, p)$ is an arbitrary function of the $(2n - 1)$-term polar group associated with $u$. If we set $u = X_1$ and if $X_1, \dots, X_n$, $P_1, \dots, P_n$ are canonical variables (cf. \hyperlink{lie-tg-II-en-S-205}{p.~205}), then the polar group in question has the form $X_1, \dots, X_n$, $P_2, \dots, P_n$. The most general infinitesimal contact transformation with the property we seek is therefore
\hypertarget{lie-tg-II-en-Kap-16-Eq-9}{}
\begin{equation}
[\Phi(X_1, \dots, X_n, P_2, \dots, P_n), f] - \Phi\frac{\partial f}{\partial z}, \tag{9} \Sic{2-K094} \end{equation}
where $\Phi$ denotes an arbitrary function of its arguments.

Now we look for all complete systems in $x_1, \dots, x_n$, $p_1, \dots, p_n$ that remain invariant under all infinitesimal contact transformations of the form \hyperlink{lie-tg-II-en-Kap-16-Eq-9}{(9)}.

If $W(x, p)$ is a solution of one of the complete systems we seek, then
\[
(\Phi(X_1, \dots, X_n, P_2, \dots, P_n), W)_{xp}
\]
must always be a solution of that system as well, for any choice whatever of $\Phi$.

Now let us express the most general solution of one of the complete systems we seek as a function of $X_1, \dots, X_n$, $P_1, \dots, P_n$, and suppose that in this representation it has the form
\[
\Omega(X_1, \dots, X_n, P_1, \dots, P_n).
\]

Suppose first that $\Omega$ is not independent of all $2n - 2$ quantities $X_2, \dots, X_n$, $P_2, \dots, P_n$, but contains, say, $X_\kappa$, where $\kappa$ is greater than $1$\Sic{2-K095} (if it contains $P_\kappa$ {\footnotesize $(\kappa > 1)$}, we arrive at exactly the same result). We form the two expressions
\[
(P_\kappa \Omega) = \frac{\partial \Omega}{\partial X_\kappa}, \qquad (P_\kappa^2, \Omega) = 2 P_\kappa \frac{\partial \Omega}{\partial X_\kappa},
\]
which, by what we have just said, are also solutions of the complete system in question, and since $\frac{\partial \Omega}{\partial X_\kappa}$ does not vanish identically, we see that $P_\kappa$ itself is a solution. It now follows that \Folio{292}{Chapter 16}{lie-II-later}{\PrintNumber{292}{292}}
\begin{gather*}
(P_\kappa, X_\kappa^2) = 2 X_\kappa, \qquad (P_\kappa, X_\kappa X_j) = X_j \\
\range{j = 1 \cdots n;\; j \neq \kappa}
\end{gather*}
are solutions of the complete system as well, and thus that the system has the $2n - 1$ independent solutions $X_1, \dots, X_n$, $P_2, \dots, P_n$. It cannot have any more independent solutions, so its form is simply $(X_1 f) = 0$ or, what amounts to the same thing, $(uf) = 0$.

Suppose, on the other hand, that $\Omega$ is independent of $X_2, \dots, X_n$, $P_2, \dots, P_n$ and is thus a function only of $X_1$, $P_1$: $\Omega(X_1, P_1)$. Then $\Omega$ must also be independent of $P_1$, for otherwise the expressions
\[
(X_1 \Omega) = -\frac{\partial \Omega}{\partial P_1}, \qquad (X_1 X_2, \Omega) = -X_2 \frac{\partial \Omega}{\partial P_1}
\]
would be solutions of the complete system in question, and hence $X_2$ would be a solution too, even though the most general solution is supposed to depend only on $X_1$ and $P_1$. In this case, then, the most general solution is a function of $X_1$ alone, and the complete system in question is
\begin{gather*}
(X_1 f) = 0, \dots, (X_n f) = 0 \\
(P_2 f) = 0, \dots, (P_n f) = 0.
\end{gather*}

This gives us the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{16}{5}\textit{If a complete system in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ admits all infinitesimal contact transformations in the $x, p$ that leave the function $u(x, p)$ invariant, then either it can be put in the form}
\[
(uf)_{xp} = 0,
\]
\textit{or it is $(2n - 1)$-term and has only the one solution $u$.}

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}

\LieAbtheilung{lie-tg-II-en}{IV}{General Theory of the Finite Continuous Groups of Contact Transformations.}{Part IV. General Theory of the Finite Continuous Groups of Contact Transformations.}

In this Part we develop the concept of finite continuous groups of contact transformations and derive the most important properties of such groups.

First, though, we fill a gap left in the first volume. There we found that the $r$ independent infinitesimal transformations
\[
X_\kappa(f) = \sum_{i=1}^n \xi_{\kappa i}(x_1, \dots, x_n)\frac{\partial f}{\partial x_i} \range{\kappa = 1 \cdots r}
\]
\Folio{293}{Chapter 16}{lie-II-later}{\PrintNumber{293}{293}} of an $r$-term group satisfy relations of the form
\hypertarget{lie-tg-II-en-Kap-16-Eq-A}{}
\begin{equation}\tag{A}
X_i\bigl(X_\kappa(f)\bigr) - X_\kappa\bigl(X_i(f)\bigr) = \sum_{s=1}^r c_{i\kappa s} X_s f \qquad \range{i, \kappa = 1 \cdots r},
\end{equation}
and also that the constants $c_{i\kappa s}$ in these relations satisfy the equations
\hypertarget{lie-tg-II-en-Kap-16-Eq-B}{}
\begin{gather}
\left\{
\begin{gathered}
c_{i\kappa s} + c_{\kappa i s} = 0 \\
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0
\end{gathered}
\right. \tag{B} \\
\range{i, \kappa, j, s = 1 \cdots r} \notag.
\end{gather}
We also announced \textit{that, conversely, whenever $r^3$ constants $c_{i\kappa s}$ are given that satisfy the relations} \hyperlink{lie-tg-II-en-Kap-16-Eq-B}{(B)}, \textit{there is always an $r$-term group of point transformations with composition $c_{i\kappa s}$, that is, a group containing $r$ independent infinitesimal transformations $X_1 f, \dots, X_r f$ that satisfy the relations} \hyperlink{lie-tg-II-en-Kap-16-Eq-A}{(A)}. We will now actually prove this fundamental theorem, and at the same time we will find that all groups of \textit{point} transformations of given composition can in any case be determined by integrating ordinary differential equations.

In \hyperlink{lie-tg-II-en-Kap-18}{Chapter~18} we then develop the concept of finite continuous groups of contact transformations and carry over the main theories of the first volume to groups of this kind. The theory of similarity of two groups of contact transformations takes a particularly simple form here.

From the rest of this Part we may also single out the proof that all groups of \textit{contact} transformations of given composition can in any case be determined by integrating ordinary differential equations (\hyperlink{lie-tg-II-en-Kap-20}{Chapter~20}).

In \hyperlink{lie-tg-II-en-Kap-21}{Chapter~21} we then introduce the notions of reducibility and irreducibility for groups of contact transformations. Finally, in the closing chapter (\hyperlink{lie-tg-II-en-Kap-22}{Chap.~22}) of this Part, we show that every finite continuous group of contact transformations has differential invariants, and at the same time give a method for finding all these differential invariants by integrating ordinary differential equations.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{294}{Chapter 17}{lie-II-later}{\PrintNumber{294}{294}}

\LieKapitel{lie-tg-II-en}{17}{Proof That Groups with a Given Composition Exist.}{Chapter 17. Proof That Groups with a Given Composition Exist.}

Suppose a composition is given, that is, $r^3$ constants $c_{i\kappa s}$ satisfying the equations
\hypertarget{lie-tg-II-en-Kap-17-Eq-1}{}
\begin{gather}
\left\{
\begin{gathered}
c_{i\kappa s} + c_{\kappa i s} = 0 \\
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0
\end{gathered}
\right. \tag{1} \\
\range{i, \kappa, j, s = 1 \cdots r} \notag.
\end{gather}
We claim that in a suitable number $m$ of variables $y_1, \dots, y_m$ there are $r$ independent infinitesimal point transformations
\[
Y_\kappa(f) = \sum_{\mu=1}^m \eta_{\kappa\mu}(y_1, \dots, y_m) \frac{\partial f}{\partial y_\mu} \qquad \range{\kappa = 1 \cdots r}
\]
that satisfy the relations
\hypertarget{lie-tg-II-en-Kap-17-Eq-2}{}
\begin{equation}\tag{2}
Y_i\bigl(Y_\kappa(f)\bigr) - Y_\kappa\bigl(Y_i(f)\bigr) = \sum_{s=1}^r c_{i\kappa s} Y_s f \qquad \range{i, \kappa = 1 \cdots r}
\end{equation}
and thus generate an $r$-term group with composition $c_{i\kappa s}$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{75}

First we will show that, with a suitable choice of $n$, there are always $r$ independent functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ of the $2n$ variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the relations
\hypertarget{lie-tg-II-en-Kap-17-Eq-3}{}
\begin{gather}
(\varphi_i \varphi_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} \varphi_s = w_{i\kappa}(\varphi_1, \dots, \varphi_r) \tag{3} \\
\range{i, \kappa = 1 \cdots r} \notag.
\end{gather}

By \hyperlink{lie-tg-II-en-Thm-37}{Theorem~37}, \hyperlink{lie-tg-II-en-S-241}{p.~241}, for $r$ such functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ to exist, it is necessary and sufficient that the $w_{i\kappa}(\varphi_1, \dots, \varphi_r)$ satisfy the relations
\hypertarget{lie-tg-II-en-Kap-17-Eq-4}{}
\begin{gather}
\left\{
\begin{gathered}
w_{i\kappa} + w_{\kappa i} = 0 \\
\sum_{\nu=1}^r \left\{ w_{\nu j} \frac{\partial w_{i\kappa}}{\partial \varphi_\nu} + w_{\nu i} \frac{\partial w_{\kappa j}}{\partial \varphi_\nu} + w_{\nu\kappa} \frac{\partial w_{ji}}{\partial \varphi_\nu} \right\} = 0
\end{gathered}
\right. \tag{4} \\
\range{i, \kappa, j = 1 \cdots r} \notag
\end{gather}
identically. Now the relations in the first line are plainly satisfied because $c_{i\kappa s} + c_{\kappa i s} = 0$, while those in the second line, when actually worked out, take the form \Folio{295}{Chapter 17}{lie-II-later}{\PrintNumber{295}{295}}
\[
\sum_{s=1}^r \varphi_s \cdot \sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0
\]
and so are also identities by \hyperlink{lie-tg-II-en-Kap-17-Eq-1}{(1)}. Thus there certainly are $r$ independent functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ of the stated kind, and we have the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{17}{1}\textit{If $r^3$ constants $c_{i\kappa s}$ are given that satisfy the equations}
\begin{gather}
\left\{
\begin{gathered}
c_{i\kappa s} + c_{\kappa i s} = 0 \\
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0
\end{gathered}
\right. \tag{1} \\
\range{i, \kappa, j, s = 1 \cdots r} \notag,
\end{gather}
\textit{then, with a suitable choice of $n$, it is always possible to find $r$ independent functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ of the $2n$ variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that satisfy the relations}
\begin{equation}\tag{3}
(\varphi_i \varphi_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} \varphi_s \qquad \range{i, \kappa = 1 \cdots r},
\end{equation}
\textit{and to find $r$ such functions $\varphi_1, \dots, \varphi_r$ one need at most integrate ordinary differential equations.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

Now let $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ be independent functions satisfying relations \hyperlink{lie-tg-II-en-Kap-17-Eq-3}{(3)}.

Consider the $r$ infinitesimal transformations
\[
(\varphi_1 f)_{xp}, \dots, (\varphi_r f)_{xp}
\]
in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$. By Proposition~7, \hyperlink{lie-tg-II-en-S-260}{p.~260}, these transformations are independent of one another, for $\varphi_1, \dots, \varphi_r$, being independent functions of the $x, p$, satisfy no linear relation
\[
c_1 \varphi_1 + \cdots + c_r \varphi_r + c = 0
\]
with constant coefficients.

If for the moment we set
\[
(\varphi_\kappa f) = A_\kappa(f) \qquad \range{\kappa = 1 \cdots r},
\]
we get
\begin{align*}
A_i\bigl(A_\kappa(f)\bigr) - A_\kappa\bigl(A_i(f)\bigr) &= \bigl(\varphi_i(\varphi_\kappa f)\bigr) - \bigl(\varphi_\kappa(\varphi_i f)\bigr) \\
&= \bigl((\varphi_i \varphi_\kappa) f\bigr) \\
&= \sum_{s=1}^r c_{i\kappa s} (\varphi_s f),
\end{align*}
or \Folio{296}{Chapter 17}{lie-II-later}{\PrintNumber{296}{296}}
\begin{gather*}
A_i\bigl(A_\kappa(f)\bigr) - A_\kappa\bigl(A_i(f)\bigr) = \sum_{s=1}^r c_{i\kappa s} A_s(f) \\
\range{i, \kappa = 1 \cdots r}.
\end{gather*}
Thus $A_1(f), \dots, A_r(f)$ are $r$ independent infinitesimal transformations in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ that generate an $r$-term group with composition $c_{i\kappa s}$.

This proves the claim made at the beginning of the chapter. For if we choose $m = 2n$ for the number mentioned there and write $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ in place of $y_1, \dots, y_m$, we need only set $Y_\kappa f = A_\kappa f$.

The $r$-term function group given by $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ has a $(2n - r)$-term polar group given by $\psi_1(x,\allowbreak{} p), \dots, \psi_{2n-r}(x,\allowbreak{} p)$. If we introduce the $2n - r$ independent functions $\psi_1, \dots, \psi_{2n-r}$ of this polar group, together with $r$ suitable quantities $z_1, \dots, z_r$, as new independent variables, the $r$ infinitesimal transformations
\[
A_\kappa(f) = (\varphi_\kappa f)_{xp} \qquad \range{\kappa = 1 \cdots r}
\]
plainly take the form
\begin{gather*}
A_\kappa(f) = \sum_{j=1}^r \zeta_{\kappa j}(z_1, \dots, z_r, \psi_1, \dots, \psi_{2n-r}) \frac{\partial f}{\partial z_j} \\
\range{\kappa = 1 \cdots r}.
\end{gather*}
Now the $r$ linear partial differential equations
\[
(\varphi_1 f)_{xp} = 0, \dots, (\varphi_r f)_{xp} = 0
\]
are independent of one another, since $\varphi_1, \dots, \varphi_r$ are independent functions of the $x, p$. Hence the $r$ linear partial differential equations
\[
\sum_{j=1}^r \zeta_{\kappa j}(z_1, \dots, z_r, \psi_1, \dots, \psi_{2n-r}) \frac{\partial f}{\partial z_j} = 0 \qquad \range{\kappa = 1 \cdots r}
\]
must also be independent of one another, and must remain so when we take the quantities $\psi_1, \dots, \psi_{2n-r}$ to be arbitrary constants instead of variables. It follows that the $r$ infinitesimal transformations
\begin{gather*}
\mathfrak{A}_\kappa(f) = \sum_{j=1}^r \zeta_{\kappa j}(z_1, \dots, z_r, C_1, \dots, C_{2n-r}) \frac{\partial f}{\partial z_j} \\
\range{\kappa = 1 \cdots r}
\end{gather*}
in the variables $z_1, \dots, z_r$ are independent of one another. At the same time it is clear that these infinitesimal transformations generate an $r$-term group in $z_1, \dots, z_r$, and that this group is necessarily simply transitive\deutsch{einfach transitiv}. Thus:

\par\Needspace{4\baselineskip}
\Folio{297}{Chapter 17}{lie-II-later}{\PrintNumber{297}{297}} \LieTheorem{lie-tg-II-en}{48}\textit{Given $r^3$ constants}
\[
c_{i\kappa s} \qquad \range{i, \kappa, s = 1 \cdots r}
\]
\textit{that satisfy the relations}
\begin{gather}
\left\{
\begin{gathered}
c_{i\kappa s} + c_{\kappa i s} = 0 \\
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0
\end{gathered}
\right. \tag{1} \\
\range{i, \kappa, j, s = 1 \cdots r} \notag,
\end{gather}
\textit{we can always construct, by integrating ordinary differential equations, a simply transitive $r$-term group of point transformations with composition $c_{i\kappa s}$.}\EDNote{fn87}{297}{*)}{\textsc{Lie}, Verhandlungen der Ges. d. W. zu Christiania 1888; cf. also Archiv for Mathematik, vol.~1, Christiania 1876; Math. Ann. vol.~XVI and Berichte der Kgl. Sächs. Ges. d. W. 1888.}

But once a simply transitive group of point transformations with composition $c_{i\kappa s}$ has been determined, Vol.~I, Chap.~22 shows how to find all the other groups of point transformations of this composition by integrating ordinary differential equations as well. Hence the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{17}{2}\textit{If we have $r^3$ constants}
\[
c_{i\kappa s} \qquad \range{i, \kappa, s = 1 \cdots r}
\]
\textit{that satisfy the relations}
\begin{gather}
\left\{
\begin{gathered}
c_{i\kappa s} + c_{\kappa i s} = 0 \\
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0
\end{gathered}
\right. \tag{1} \\
\range{i, \kappa, j, s = 1 \cdots r} \notag,
\end{gather}
\textit{there is no limit to the number of groups of point transformations with composition $c_{i\kappa s}$. All these groups can in any case be found by integrating ordinary differential equations.}

Since in relations \hyperlink{lie-tg-II-en-Kap-17-Eq-3}{(3)} the $w_{i\kappa}$ are homogeneous functions of first order in $\varphi_1, \dots, \varphi_r$, \hyperlink{lie-tg-II-en-Thm-38}{Theorem~38}, \hyperlink{lie-tg-II-en-S-248}{p.~248}, tells us that in particular there are also $r$ independent functions $h_1(x,\allowbreak{} p), \dots, h_r(x,\allowbreak{} p)$ that are homogeneous of first order in the $p$ and satisfy the relations
\[
(h_i h_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} h_s \qquad \range{i, \kappa = 1 \cdots r}.
\]
Then
\[
(h_1 f)_{xp}, \dots, (h_r f)_{xp}
\]
\Folio{298}{Chapter 18}{lie-II-later}{\PrintNumber{298}{298}} are plainly infinitesimal \textit{homogeneous} contact transformations and generate an $r$-term group with composition $c_{i\kappa s}$. Thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{17}{3}\textit{If we have $r^3$ constants}
\[
c_{i\kappa s} \range{i, \kappa, s = 1 \cdots r}
\]
\textit{that satisfy the relations}
\begin{equation}\tag{1}
\left\{\begin{gathered}
c_{i\kappa s} + c_{\kappa i s} = 0 \\
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu \kappa s} \} = 0 \\
\range{i, \kappa, j, s = 1 \cdots r},
\end{gathered}\right.
\end{equation}
\textit{we can always find, in any case by integrating ordinary differential equations, $r$ independent infinitesimal homogeneous contact transformations}
\[
B_\kappa(f) = (h_\kappa f)_{xp} \range{\kappa = 1 \cdots r}
\]
\textit{that satisfy the relations}
\begin{gather*}
B_i\bigl(B_\kappa(f)\bigr) - B_\kappa\bigl(B_i(f)\bigr) = \sum_{s=1}^r c_{i\kappa s} B_s(f) \\
\range{i, \kappa = 1 \cdots r}
\end{gather*}
\textit{and thus generate an $r$-term group with composition $c_{i\kappa s}$; the infinitesimal transformations}
\[
\sum_{\kappa=1}^r e_\kappa (h_\kappa f) = \left( \sum_{\kappa=1}^r e_\kappa h_\kappa, \, f \right)
\]
\textit{of this group are all infinitesimal homogeneous contact transformations.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{18}{Generalities on Finite Continuous Groups of Contact Transformations.}{Chapter 18. Generalities on Finite Continuous Groups of Contact Transformations.}

In the investigations that follow on finite continuous groups of contact transformations, we will deal chiefly with groups of \textit{homogeneous} contact transformations.

This does not restrict generality. For in \hyperlink{lie-tg-II-en-Kap-5}{Chap.~5}, \hyperlink{lie-tg-II-en-S-140}{pp.~140} ff., we showed that to each homogeneous contact transformation in the $2n$ variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ there corresponds a uniquely determined contact transformation in the $2n - 1$ variables
\begin{gather*}
z = x_n, \quad y_\kappa = x_\kappa, \quad q_\kappa = - \frac{p_\kappa}{p_n} \\
\range{\kappa = 1 \cdots n - 1},
\end{gather*}
\Folio{299}{Chapter 18}{lie-II-later}{\PrintNumber{299}{299}} and that this sets up a univalent invertible correspondence between the two categories of contact transformations just described. We also showed then that if we execute two contact transformations of the same category one after the other and find the transformations of the other category corresponding to these two and to the third transformation of the first category that they produce, we always get three transformations, the third of which is produced by executing the first two one after the other.

Thus if we have $\infty^r$ such transformations of one category forming an $r$-term continuous group, the $\infty^r$ corresponding transformations of the other category also form an $r$-term group, plainly holoedrically isomorphic to the first.

In any case, we need to carry out the following investigations in detail only for groups of homogeneous contact transformations; it will then be no trouble at all to transfer them to groups of nonhomogeneous contact transformations.

The following is also clear: every subgroup of an $r$-term group of contact transformations again consists of contact transformations. Applying this remark to the one-term subgroups of the group in question, we see (cf. \hyperlink{lie-tg-II-en-Kap-14-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-255}{p.~255}) that the group is generated by $r$ independent infinitesimal \textit{contact} transformations. Conversely, it is clear that an $r$-term group generated by $r$ independent infinitesimal contact transformations consists entirely of contact transformations.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{76}

Every $r$-term group of homogeneous contact transformations in $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ contains $r$ independent infinitesimal homogeneous contact transformations $(H_1 f), \dots, (H_r f)$. The $r$ characteristic functions $H_1, \dots, H_r$ of these infinitesimal transformations are homogeneous in the $p$ and, by \hyperlink{lie-tg-II-en-Kap-14}{Chap.~14}, \hyperlink{lie-tg-II-en-Kap-14-Satz-10}{Proposition~10}, \hyperlink{lie-tg-II-en-S-264}{p.~264}, satisfy no linear relation $\varepsilon_1 H_1 + \cdots + \varepsilon_r H_r = 0$ with constant coefficients.

It is clear that the characteristic function of the general infinitesimal transformation $e_1 (H_1 f) + \cdots + e_r (H_r f)$ of our group has the form $e_1 H_1 + \cdots + e_r H_r$. If we now write, for a moment, $A_\kappa f$ in place of $(H_\kappa f)$, then by Vol.~I, Theorem~22, p.~150, there are relations of the form \Folio{300}{Chapter 18}{lie-II-later}{\PrintNumber{300}{300}}
\[
A_i A_\kappa f - A_\kappa A_i f = \sum_{s=1}^r c_{i\kappa s} A_s f.
\]
Now
\[
A_i A_\kappa f - A_\kappa A_i f = \bigl(H_i (H_\kappa f)\bigr) - \bigl(H_\kappa (H_i f)\bigr) = \bigl((H_i H_\kappa) f\bigr),
\]
so these relations take the form
\[
\bigl((H_i H_\kappa) f\bigr) = \sum_{s=1}^r c_{i\kappa s} (H_s f),
\]
which we can also write as
\[
\left( (H_i H_\kappa) - \sum_{s=1}^r c_{i\kappa s} H_s, \, f \right) \equiv 0.
\]
But from this we can conclude (cf. \hyperlink{lie-tg-II-en-Kap-14}{Chap.~14}, \hyperlink{lie-tg-II-en-S-264}{p.~264}) that the characteristic functions $H_1, \dots, H_r$ satisfy the following relations:
\hypertarget{lie-tg-II-en-Kap-18-Eq-1}{}
\begin{equation}\tag{1}
\left\{\begin{gathered}
(H_i H_\kappa) = \sum_{s=1}^r c_{i\kappa s} H_s \\
\range{i, \kappa = 1 \cdots r}.
\end{gathered}\right.
\end{equation}

Conversely, if $(H_1 f), \dots, (H_r f)$ are independent infinitesimal homogeneous contact transformations whose characteristic functions $H_1, \dots, H_r$ satisfy relations of the form \hyperlink{lie-tg-II-en-Kap-18-Eq-1}{(1)}, they plainly generate an $r$-term group of homogeneous contact transformations.

So we have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{49}\textit{For $r$ infinitesimal homogeneous contact transformations $(H_1 f), \dots, (H_r f)$ in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ to generate an $r$-term group of homogeneous contact transformations, it is necessary and sufficient that the $r$ characteristic functions $H_1, \dots, H_r$ satisfy no linear relation $\varepsilon_1 H_1 + \cdots + \varepsilon_r H_r = 0$ with constant coefficients, but do satisfy relations of the form}
\begin{equation}\tag{1}
\left\{\begin{gathered}
(H_i H_\kappa) = \sum_{s=1}^r c_{i\kappa s} H_s \\
\range{i, \kappa = 1 \cdots r}.
\end{gathered}\right.
\end{equation}
\textit{Every $r$-term group of homogeneous contact transformations is generated by $r$ such infinitesimal homogeneous contact transformations $(H_1 f), \dots, (H_r f)$; the} \Folio{301}{Chapter 18}{lie-II-later}{\PrintNumber{301}{301}} \textit{characteristic function of the general infinitesimal transformation of the group in question is}\PrintNote{fn88}{301\,*)}{Lie, Math. Ann. vol.~VIII; Göttinger Nachrichten, December 1874; Archiv for Mathematik vol.~I, Christiania 1876.}
\[
e_1 H_1 + \cdots + e_r H_r.\text{\EDMark{fn88}{*)}}.
\]

For brevity, we will also speak from now on \textit{of the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations} or, where there is no risk of misunderstanding, simply \textit{of the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$.}

Given an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations, we can ask for the characteristic functions of the infinitesimal transformations of all the subgroups contained in this $r$-term group. To do this we need only solve algebraic equations. This follows directly from Theorem~33, p.~210 of Vol.~I, for the problem simply comes down to finding all the subgroups of the $r$-term group $(H_1 f), \dots, (H_r f)$.

The constants $c_{i\kappa s}$ in equations \hyperlink{lie-tg-II-en-Kap-18-Eq-1}{(1)} are linked by the relations
\hypertarget{lie-tg-II-en-Kap-18-Eq-2}{}
\begin{equation}\tag{2}
\left\{\begin{gathered}
\sum_{\nu=1}^r (c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu \kappa s}) = 0 \\
\range{i, \kappa, j, s = 1 \cdots r}.
\end{gathered}\right.
\end{equation}
We can derive these relations either by forming the familiar identity for any three of the infinitesimal transformations $A_\kappa f = (H_\kappa f)$ or by forming the identity for any three of the characteristic functions $H_1, \dots, H_r$.

The system of $c_{i\kappa s}$ in equations \hyperlink{lie-tg-II-en-Kap-18-Eq-1}{(1)} determines the \textit{composition} of the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$, just as for groups of point transformations. Indeed, if we put $(H_\kappa f) = A_\kappa f$, the equations $(H_i H_\kappa) = \sum c_{i\kappa s} H_s$ imply the relations
\[
A_i A_\kappa f - A_\kappa A_i f = \sum_{s=1}^r c_{i\kappa s} A_s f.
\]
This shows that the \textit{adjoint group}\deutsch{adjungirte Gruppe} of the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ has the usual form
\[
E_\mu f = \sum_{\kappa,\,j}^{1 \cdots r} c_{j\mu\kappa} e_j \frac{\partial f}{\partial e_\kappa} \range{\mu = 1 \cdots r}.
\]

\leavevmode \Folio{302}{Chapter 18}{lie-II-later}{\PrintNumber{302}{302}} Further (cf. Vol.~I, p.~291), two $r$-term groups $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and $K_1(x,\allowbreak{} p), \dots, K_r(x,\allowbreak{} p)$ of homogeneous contact transformations are \textit{equally composed}\deutsch{gleichzusammengesetzt} or \textit{holoedrically isomorphic} if and only if we can find in the second group $r$ independent infinitesimal transformations
\begin{gather*}
(K'_j f) = g_{j1} (K_1 f) + \cdots + g_{jr} (K_r f) \\
\range{j = 1 \cdots r}
\end{gather*}
such that, along with the relations
\[
\bigl(H_i (H_j f)\bigr) - \bigl(H_j (H_i f)\bigr) = \sum_{s=1}^r c_{ijs} (H_s f),
\]
the relations
\[
\bigl(K'_i (K'_j f)\bigr) - \bigl(K'_j (K'_i f)\bigr) = \sum_{s=1}^r c_{ijs} (K'_s f)
\]
of the same form also hold. We can now put this as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{18}{1}\textit{Two $r$-term groups $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and $K_1(x,\allowbreak{} p), \dots, K_r(x,\allowbreak{} p)$ of homogeneous contact transformations are equally composed if and only if we can find $r$ characteristic functions
\[
K'_j = \sum_{i=1}^r g_{ji} \cdot K_i(x, p) \range{j = 1 \cdots r}
\]
with no homogeneous linear relation among them, such that the relations
\[
(H_i H_j) = \sum_{s=1}^r c_{ijs} H_s \range{i, j = 1 \cdots r}
\]
and
\[
(K'_i K'_j) = \sum_{s=1}^r c_{ijs} K'_s \range{i, j = 1 \cdots r} \Sic{2-K097} \]
both hold, with the same constants $c_{ijs}$ in both sets.}

If we choose the $r^2$ constants $g_{ji}$ as generally as possible subject to the conditions of this proposition and associate to each characteristic function $e_1 H_1 + \cdots + e_r H_r$ the function $e_1 K'_1 + \cdots + e_r K'_r$, we plainly put the two groups $H_1, \dots, H_r$ and $K_1, \dots, K_r$ in holoedrically isomorphic correspondence in the most general way.

For the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations to be an invariant subgroup of the $(r + m)$-term group $H_1(x,\allowbreak{} p), \dots, H_{r+m}(x,\allowbreak{} p)$, it is necessary and sufficient, by Vol.~I, \Folio{303}{Chapter 18}{lie-II-later}{\PrintNumber{303}{303}} Theorem~47, p.~261, that relations of the form
\begin{gather*}
\bigl(H_\kappa(H_{r+\mu} f)\bigr) - \bigl(H_{r+\mu}(H_\kappa f)\bigr) = \sum_{s=1}^r c_{\kappa, r+\mu, s} (H_s f) \\
\range{\kappa = 1 \cdots r, \quad \mu = 1 \cdots m}
\end{gather*}
hold. From this we get, in the familiar way, the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{18}{2}\textit{The $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations is an invariant subgroup of the $(r + m)$-term group $H_1(x,\allowbreak{} p), \dots, H_{r+m}(x,\allowbreak{} p)$ if and only if relations of the form
\begin{gather*}
(H_\kappa H_{r+\mu}) = c_{\kappa, r+\mu, 1} H_1 + \cdots + c_{\kappa, r+\mu, r} H_r \\
\range{\kappa = 1 \cdots r, \quad \mu = 1 \cdots m}
\end{gather*}
hold.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{77}

If $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ is an $r$-term group of homogeneous contact transformations, a certain number of the $r$ \textit{functions} $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$, say exactly $m$, will be independent of one another. Suppose that $H_1, \dots, H_m$ are independent of one another, while $H_{m+1}, \dots, H_r$ can be expressed in terms of $H_1, \dots, H_m$ alone:
\hypertarget{lie-tg-II-en-Kap-18-Eq-3}{}
\begin{equation}
H_{m+\kappa} \equiv \Omega_{m+\kappa}(H_1, \dots, H_m) \range{\kappa = 1 \cdots r - m}. \tag{3}
\end{equation}
Under these assumptions, equations \hyperlink{lie-tg-II-en-Kap-18-Eq-1}{(1)} give the following relations among $H_1, \dots, H_m$:
\hypertarget{lie-tg-II-en-Kap-18-Eq-4}{}
\begin{equation}
\left\{\begin{gathered}
(H_\mu H_\nu) = \sum_{s=1}^m c_{\mu\nu s} H_s + \sum_{\kappa=1}^{r-m} c_{\mu\nu, m+\kappa} \Omega_{m+\kappa}(H_1, \dots, H_m) \\
\range{\mu, \nu = 1 \cdots m}.
\end{gathered}\right. \tag{4}
\end{equation}
In other words, $H_1, \dots, H_m$ determine an $m$-term \textit{function group}, which is of course homogeneous and also contains $H_{m+1}, \dots, H_r$. This gives us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{18}{3}\textit{Each $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations has a uniquely determined homogeneous \emph{function group} associated with it.}\EDNote{fn89}{303}{*)}{Archiv for Mathematik vol.~1, Christiania 1876.} \textit{This group is determined by the functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and contains the characteristic functions of all infinitesimal transformations of the $r$-term group. Its number of terms is the number of independent functions among $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$.}

\leavevmode \Folio{304}{Chapter 18}{lie-II-later}{\PrintNumber{304}{304}} To distinguish it from the function group determined by the functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$, we will henceforth call the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations the \textit{transformation group} $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$.

If the $c_{i\kappa s}$ are given and the form of the relations $H_{m+\kappa} - \Omega_{m+\kappa} = 0$ is known, we can state the \textit{type} (cf. \hyperlink{lie-tg-II-en-S-227}{p.~227}) of the homogeneous function group in question at once.

The \textit{invariants} of the transformation group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ (Vol.~I, p.~215) are those functions of the $x, p$ that admit the $r$ infinitesimal transformations $(H_1 f), \dots, (H_r f)$; they are thus the joint solutions of the $r$ linear partial differential equations
\[
(H_1 f) = 0, \dots, (H_r f) = 0
\]
in the variables $x, p$. If, as above, $H_1, \dots, H_m$ are independent of one another, while $H_{m+1}, \dots, H_r$ can be expressed in terms of $H_1, \dots, H_m$ alone, these equations reduce to the $m$ independent equations
\[
(H_1 f) = 0, \dots, (H_m f) = 0,
\]
which by \hyperlink{lie-tg-II-en-Thm-19}{Theorem~19}, \hyperlink{lie-tg-II-en-S-183}{p.~183}, form an $m$-term complete system. But by \hyperlink{lie-tg-II-en-Thm-20}{Theorem~20}, \hyperlink{lie-tg-II-en-S-184}{p.~184}, the solutions of this complete system form the polar group of the $m$-term function group given by $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$, so:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{50}\textit{The invariants of the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations are the functions of the polar group belonging to the function group determined by the functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$.}

In particular we have:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{18}{4}\textit{The invariants of the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations that are homogeneous of order zero in the $p$ can also be defined as the functions of order zero in the polar group belonging to the function group determined by the functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$.}

If we ask for all the invariants of the transformation group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ that belong to the function group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ itself, the answer is: they are the excellent functions of the function group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$. If any of these invariants are of order zero in the $p$, then of course they are the excellent functions of order zero of that function group.

\leavevmode \Folio{305}{Chapter 18}{lie-II-later}{\PrintNumber{305}{305}} If we want to extend the notion of \textit{transitivity} to groups of homogeneous contact transformations, we can take two different points of view.

\textit{First}, we can call the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations transitive if it transforms the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ transitively. In this case the group is transitive if and only if it has no invariants or, what comes to the same thing, if exactly $2n$ of the functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ are independent of one another.

\textit{Second}, we can call the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ transitive if it transforms the variables
\[
x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}
\]
transitively. On this view the group is transitive if and only if it has no invariants of order zero; that is, the polar group of the function group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ must contain no functions of order zero.

Whenever what matters is that we are dealing with a group of homogeneous \textit{contact transformations} of the manifold $x_1, \dots, x_n$, we will prefer the second definition of transitivity. For in these circumstances all that matters is how the elements
\[
x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}
\]
of the $n$-times extended point space $x_1, \dots, x_n$ are transformed, and we will naturally call a group transitive if it transfers any element in general position\deutsch{von allgemeiner Lage} to any other, that is, if it has no invariant of order zero. If, on the other hand, it has exactly $l$ independent invariants of order zero
\[
N_1\left(x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}\right), \dots, N_l\left(x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}\right),
\]
it decomposes the family of all $\infty^{2n-1}$ elements of the space $x_1, \dots, x_n$ into $\infty^{l}$ individually invariant families $N_1(x,\allowbreak{} p) = a_1,\allowbreak{} \allowbreak{}\dots, N_l(x,\allowbreak{} p) = a_l$ of $\infty^{2n-l-1}$ elements each, and the group is intransitive.

Things are somewhat different when we try to extend the notions of \textit{primitivity} and \textit{imprimitivity} to groups of homogeneous contact transformations.

For every homogeneous contact transformation in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ leaves the linear partial differential equation
\hypertarget{lie-tg-II-en-Kap-18-Eq-5}{}
\begin{equation}
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} = 0 \tag{5}
\end{equation}
invariant (\hyperlink{lie-tg-II-en-S-137}{p.~137}), so every $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ transforms the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ imprimitively, since it already transforms the variables \Folio{306}{Chapter 18}{lie-II-later}{\PrintNumber{306}{306}}
\[
x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}
\]
among themselves. Consequently, it makes sense to speak of ``primitivity'' for a group of homogeneous contact transformations only if it transforms the variables
\[
x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}
\]
primitively, that is, if in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ it leaves invariant no two- or more-term complete system that embraces equation \hyperlink{lie-tg-II-en-Kap-18-Eq-5}{(5)}. If a group of homogeneous contact transformations is not primitive in this sense, we will call it imprimitive.

To avoid misunderstandings, it is best to say explicitly each time in what sense the notions of transitivity and primitivity are being applied to a group of homogeneous contact transformations.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{78}

Let $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ be an $r$-term group of homogeneous contact transformations. If we use a homogeneous contact transformation
\[
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \range{i = 1 \cdots n}
\]
to introduce the new variables $y_1, \dots, y_n,\allowbreak{} q_1, \dots, q_n$ into this group, we get a new $r$-term group of homogeneous contact transformations. If $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ become $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ in that order when we introduce the $y, q$, then by \hyperlink{lie-tg-II-en-S-267}{p.~267} the infinitesimal transformations $(H_1 f)_{xp}, \dots, (H_r f)_{xp}$ go over into the corresponding transformations $(K_1 f)_{yq}, \dots, (K_r f)_{yq}$, which are then independent infinitesimal transformations of the new group. Thus the characteristic function of the general infinitesimal transformation of our new group is $e_1 K_1(y,\allowbreak{} q) + \cdots + e_r K_r(y,\allowbreak{} q)$ or, as we can also put it:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{18}{5}\textit{If, in an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations, we use a homogeneous contact transformation
\[
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \range{i = 1 \cdots n}
\]
to introduce the new variables $y_1, \dots, y_n,\allowbreak{} q_1, \dots, q_n$, we get a new $r$-term group $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ of homogeneous contact transformations; to find the characteristic functions $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ of this new group, we introduce the new variables $y, q$ into the characteristic functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of the original group.}

\leavevmode \Folio{307}{Chapter 18}{lie-II-later}{\PrintNumber{307}{307}} \emph{Example}. If, in the general projective group
\[
p_i, \quad x_i p_\kappa, \quad x_i \sum_{\kappa=1}^n x_\kappa p_\kappa,
\]
we introduce the new variables $x', p'$ by the contact transformation
\[
x'_i = -\frac{p_i}{\sum x_\kappa p_\kappa}, \qquad p'_i = x_i \sum_{\kappa=1}^n x_\kappa p_\kappa,
\]
we get the general projective group again (see \hyperlink{lie-tg-II-en-S-268}{p.~268}). This transfers every subgroup of the general projective group to a subgroup of that same group. We call two such projective groups \textit{dualistic} groups. The group dualistic to a linear homogeneous group is itself a linear homogeneous group. For example, the group \textit{dualistic} to the \textit{adjoint group} of any transformation group is likewise a linear homogeneous group.

By \hyperlink{lie-tg-II-en-Kap-18-Satz-3}{Proposition~3}, \hyperlink{lie-tg-II-en-S-303}{p.~303}, the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations has a uniquely determined homogeneous function group $H_1, \dots, H_m$ associated with it, to which all $r$ functions $H_1, \dots, H_r$ belong. Suppose that
\begin{gather*}
X_1(x, p), \dots, X_\lambda(x, p), \quad P_1(x, p), \dots, P_\mu(x, p) \\
\range{\lambda + \mu \leqslant r}
\end{gather*}
is a canonical form of this function group, and further that
\[
X_{\lambda+1}(x, p), \dots, X_n(x, p), \quad P_{\mu+1}(x, p), \dots, P_n(x, p)
\]
are functions such that $X_1, \dots, X_n,\allowbreak{} P_1, \dots, P_n$ together form a canonical homogeneous $2n$-term function group.

Under these assumptions, if we use the homogeneous contact transformation
\[
y_i = X_i(x, p), \quad q_i = P_i(x, p) \range{i = 1 \cdots n}
\]
to replace the $x, p$ by the new variables $y_1, \dots, y_n,\allowbreak{} q_1, \dots, q_n$, then $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ plainly become functions of $y_1, \dots, y_\lambda,\allowbreak{} q_1, \dots, q_\mu$ alone:
\[
H_\kappa(x, p) = \Omega_\kappa(y_1, \dots, y_\lambda, q_1, \dots, q_\mu) \range{\kappa = 1 \cdots r}.
\]
Hence the infinitesimal transformations $(H_\kappa f)_{xp}$ of our $r$-term group take the following form:
\begin{gather*}
(H_\kappa f)_{xp} = (\Omega_\kappa f)_{yq} = \sum_{j=1}^\mu  \frac{\partial \Omega_\kappa}{\partial q_j} \frac{\partial f}{\partial y_j} - \sum_{i=1}^\lambda  \frac{\partial \Omega_\kappa}{\partial y_i} \frac{\partial f}{\partial q_i} \\
\range{\kappa = 1 \cdots r}.
\end{gather*}
\Folio{308}{Chapter 18}{lie-II-later}{\PrintNumber{308}{308}} This shows us what form the finite equations of our group take in the new variables. For if $\mu \geqslant \lambda$, the finite equations have the form
\hypertarget{lie-tg-II-en-Kap-18-Eq-6}{}
\begin{equation}\tag{6}
\left\{
\begin{aligned}
&y_i' = \Phi_i(y_1, \dots, y_\lambda, q_1, \dots, q_\mu, a_1, \dots, a_r) \\
&q_i' = \Psi_i(y_1, \dots, y_\lambda, q_1, \dots, q_\mu, a_1, \dots, a_r) \\
&\quad \range{i = 1 \cdots \lambda} \\
&y_{\lambda+1}' = y_{\lambda+1} + \Xi_1(y_1, \dots, y_\lambda, q_1, \dots, q_\mu, a_1 \cdot\cdot a_r) \\
&\ \cdot \quad \cdot \quad \cdot \\
&y_\mu' = y_\mu + \Xi_{\mu-\lambda}(y_1, \dots, y_\lambda, q_1, \dots, q_\mu, a_1, \dots, a_r) \\
&q_{\lambda+1}' = q_{\lambda+1}, \dots, q_\mu' = q_\mu \\
&y_{\mu+1}' = y_{\mu+1}, \dots, y_n' = y_n \\
&q_{\mu+1}' = q_{\mu+1}, \dots, q_n' = q_n.
\end{aligned}
\right.
\end{equation}
When $\lambda > \mu$, the finite equations take much the same form, which hardly needs to be written out separately.

We saw above (\hyperlink{lie-tg-II-en-S-304}{p.~304}) that the transformation group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ leaves invariant all the functions of the polar group belonging to the homogeneous function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$. In form \hyperlink{lie-tg-II-en-Kap-18-Eq-6}{(6)} of the transformation group, the invariance of the functions of the polar group is plain: for if $\mu \geqslant \lambda$, then in the variables $y, q$ the polar group of the function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ takes the form $q_{\lambda+1}, \dots, q_\mu,\allowbreak{} q_{\mu+1}, \dots, q_n,\allowbreak{} y_{\mu+1}, \dots, y_n$.

We may add that the form of the functions $\Phi, \Psi, \Xi$ in equations \hyperlink{lie-tg-II-en-Kap-18-Eq-6}{(6)} is completely determined by $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and by the chosen canonical form $X_1(x,\allowbreak{} p), \dots, X_\lambda(x,\allowbreak{} p),\allowbreak{} P_1(x,\allowbreak{} p), \dots, P_\mu(x,\allowbreak{} p)$ of the function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{79}

Let $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ be an $r$-term group of homogeneous contact transformations in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ and $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ a group of the same kind in the variables $y_1, \dots, y_n,\allowbreak{} q_1, \dots, q_n$. If there is a homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-18-Eq-7}{}
\begin{equation}\tag{7}
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \range{i = 1 \cdots n}
\end{equation}
that transfers the finite transformations of the first group to those of the second, the two groups are said to be \textit{similar under the homogeneous contact transformation} \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)}.

For the two groups $H_1, \dots, H_r$ and $K_1, \dots, K_r$ to be similar under the homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)}, it is necessary and sufficient, by \Folio{309}{Chapter 18}{lie-II-later}{\PrintNumber{309}{309}} Vol.~I, Theorem~61, p.~329, that the $r$ infinitesimal transformations $(H_1 f)_{xp}, \dots, (H_r f)_{xp}$ of the first group become $r$ infinitesimal transformations of the group $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ when transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)} is executed. So from what we said on \hyperlink{lie-tg-II-en-S-267}{p.~267} we get the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{51}\textit{Two $r$-term groups $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ of homogeneous contact transformations in $2n$ variables are similar under a homogeneous contact transformation if and only if there is a homogeneous contact transformation
\begin{equation}\tag{7}
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \range{i = 1 \cdots n}
\end{equation}
under which each $H_i(x, p)$ takes the form $g_{i1} K_1(y,\allowbreak{} q) + \cdots + g_{ir} K_r(y,\allowbreak{} q)$, where the $g_{ij}$ are constants.}\EDNote{fn90}{309}{*)}{Cf. \textsc{Lie}, Math. Ann. vol.~VIII, p.~303; Göttinger Nachrichten, December 1874; Archiv for Mathematik, vol.~1, p.~185, Christiania 1876.}

If the two groups $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ are similar in the sense just given, and we put
\begin{gather*}
g_{i1} K_1(y, q) + \cdots + g_{ir} K_r(y, q) = K_i'(y, q) \\
\range{i = 1 \cdots r},
\end{gather*}
then, because the bracket symbol is invariant, the relations
\[
(H_i H_j)_{xp} = \sum_{s=1}^r c_{ijs} H_s
\]
become
\[
(K_i' K_j')_{yq} = \sum_{s=1}^r c_{ijs} K_s'
\]
when we execute the contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)}. This agrees with Theorem~62, p.~330 of Vol.~I, according to which only equally composed groups can be similar.

It is of course very important to be able to decide whether two given $r$-term groups $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ of homogeneous contact transformations are similar under a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)}. We will now show how to decide this, but we assume that the two groups are equally composed: if they were not, similarity would be ruled out from the outset.

\leavevmode \Folio{310}{Chapter 18}{lie-II-later}{\PrintNumber{310}{310}} If the relations
\[
(H_i H_j)_{xp} = \sum_{s=1}^r c_{ijs} H_s
\]
hold, we first choose, as generally as possible, $r^2$ constants $g_{ij}$ with nonzero determinant such that the $r$ characteristic functions
\begin{gather*}
K_i' = g_{i1} K_1(y, q) + \cdots + g_{ir} K_r(y, q) \\
\range{i = 1 \cdots r}
\end{gather*}
are linked by the relations
\[
(K_i' K_j')_{yq} = \sum_{s=1}^r c_{ijs} K_s'
\]
with the same constants $c_{ijs}$. In other words, we put the group $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ in holoedrically isomorphic correspondence with the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ in the most general way. The only question now is whether the arbitrary elements in the $g_{ij}$ can be specialized so that there is a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)} that transfers $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ to $K_1'(y,\allowbreak{} q), \dots, K_r'(y,\allowbreak{} q)$, term for term. We can settle this question using the arguments of \hyperlink{lie-tg-II-en-Par-60}{\S~60}, \hyperlink{lie-tg-II-en-S-227}{pp.~227} ff.

For suppose $H_1, \dots, H_m$ are independent functions of $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, while $H_{m+1}, \dots, H_r$ can be expressed in terms of $H_1, \dots, H_m$ alone:
\[
H_{m+j} \equiv \Omega_{m+j}(H_1, \dots, H_m) \range{j = 1 \cdots r - m}.
\]
Then $H_1, \dots, H_m$ determine a homogeneous $m$-term function group, to which $H_{m+1}, \dots, H_r$ also belong. If there is to be a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)} that transfers $H_1, \dots, H_r$ to $K_1', \dots, K_r'$, it must be possible to specialize the arbitrary elements in the $g_{ij}$ so that $K_1', \dots, K_m'$ become independent functions of $y_1, \dots, y_n,\allowbreak{} q_1, \dots, q_n$ and determine a homogeneous $m$-term function group, to which $K_{m+1}', \dots, K_r'$ also belong. Moreover, $K_{m+1}', \dots, K_r'$ must be expressed in terms of $K_1', \dots, K_m'$ in exactly the same way as $H_{m+1}, \dots, H_r$ are expressed in terms of $H_1, \dots, H_m$; that is, we must have
\[
K_{m+j}' \equiv \Omega_{m+j}(K_1', \dots, K_m') \range{j = 1 \cdots r - m}.
\]

But these necessary conditions are also sufficient for a contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)} of the required kind to exist. For if they hold, $H_1, \dots, H_m$ satisfy the relations
\begin{gather*}
(H_\mu H_\nu)_{xp} = \sum_{s=1}^m c_{\mu\nu s} H_s + \sum_{j=1}^{r-m} c_{\mu\nu, m+j} \Omega_{m+j}(H_1, \dots, H_m) \\
\range{\mu, \nu = 1 \cdots m},
\end{gather*}
\Folio{311}{Chapter 18}{lie-II-later}{\PrintNumber{311}{311}} and $K_1', \dots, K_m'$ satisfy the relations
\begin{gather*}
(K_\mu' K_\nu')_{yq} = \sum_{s=1}^m c_{\mu\nu s} K_s' + \sum_{j=1}^{r-m} c_{\mu\nu, m+j} \Omega_{m+j}(K_1', \dots, K_m') \\
\range{\mu, \nu = 1 \cdots m}.
\end{gather*}
Now since $H_1, \dots, H_m$ are all homogeneous of first order in $p_1, \dots, p_n$ and $K_1', \dots, K_m'$ are homogeneous of first order in $q_1, \dots, q_n$, by \hyperlink{lie-tg-II-en-Thm-34}{Theorem~34}, \hyperlink{lie-tg-II-en-S-229}{p.~229}, there is certainly a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)} that transfers $H_1, \dots, H_m$ to $K_1', \dots, K_m'$, term for term. But this transformation at the same time transfers $H_{m+1}, \dots, H_r$ to $K_{m+1}', \dots, K_r'$, so it meets all the requirements. This gives us the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{52}\textit{For two $r$-term groups $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ of homogeneous contact transformations in $2n$ variables to be similar under a homogeneous contact transformation
\begin{equation}\tag{7}
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \range{i = 1 \cdots n},
\end{equation}
the first requirement is that they be equally composed. If this condition is met, choose, as generally as possible, $r^2$ constants $g_{ij}$ with nonzero determinant so that $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and the functions
\[
K_i'(y, q) = g_{i1} K_1(y, q) + \cdots + g_{ir} K_r(y, q) \range{i = 1 \cdots r}
\]
satisfy relations of the same form, namely
\[
(H_i H_j)_{xp} = \sum_{s=1}^r c_{ijs} H_s
\]
and
\[
(K_i' K_j')_{yq} = \sum_{s=1}^r c_{ijs} K_s'.
\]
Now suppose that $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ are independent functions, while $H_{m+1}, \dots, H_r$ can be expressed in terms of $H_1, \dots, H_m$ alone:
\[
H_{m+\mu} \equiv \Omega_{m+\mu}(H_1, \dots, H_m) \range{\mu = 1 \cdots r - m}.
\]
Then the two groups $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ are similar in the required way if and only if the arbitrary elements in the $g_{ij}$ can be specialized so that $K_1'(y,\allowbreak{} q), \dots, K_m'(y,\allowbreak{} q)$ become independent of one another, while $K_{m+1}', \dots, K_r'$ can be expressed in terms of $K_1', \dots, K_m'$ alone as follows:\EDNote{fn91}{311}{*)}{\textsc{Lie}, Archiv for Mathematik, vol.~1, p.~187, Christiania 1876.}
\[
K_{m+\mu}' \equiv \Omega_{m+\mu}(K_1', \dots, K_m') \range{\mu = 1 \cdots r - m}.
\]
}

\leavevmode \Folio{312}{Chapter 18}{lie-II-later}{\PrintNumber{312}{312}} In particular, this theorem shows that the two groups $H_1, \dots, H_r$ and $K_1, \dots, K_r$ can be similar only if there are exactly as many independent functions among $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ as among $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$. If, on the other hand, the two groups really are similar, we find the most general homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)} that transfers one group to the other as follows: we specialize the arbitrary elements in the $g_{ij}$ in the most general way that satisfies the conditions of the theorem, and then look for the most general homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)} that transfers $H_1, \dots, H_m$ to $K_1', \dots, K_m'$, term for term.

Let a simple example illustrate the theorem we have just proved. We will ask whether the group
\[
H_1 = p_1 + p_2, \quad H_2 = x_1 p_1 + x_2 p_2, \quad H_3 = x_1^2 p_1 + x_2^2 p_2
\]
is similar under a homogeneous contact transformation to the group
\[
K_1 = q_1, \quad K_2 = y_1 q_1 + \frac{1}{2} y_2 q_2, \quad K_3 = y_1^2 q_1 + y_1 y_2 q_2.
\]

The relations
\[
(H_1 H_2)_{xp} = H_1, \quad (H_1 H_3)_{xp} = 2 H_2, \quad (H_2 H_3)_{xp} = H_3
\]
hold, as do
\[
(K_1 K_2)_{yq} = K_1, \quad (K_1 K_3)_{yq} = 2 K_2, \quad (K_2 K_3)_{yq} = K_3,
\]
so the two groups are equally composed. Moreover, since $H_1, H_2, H_3$ are independent functions of $x_1, x_2, p_1, p_2$ and $K_1, K_2, K_3$ are likewise independent functions of $y_1, y_2, q_1, q_2$, our theorem assures us that there is a homogeneous contact transformation under which the equations
\hypertarget{lie-tg-II-en-Kap-18-Eq-A}{}
\begin{equation}\tag{A}
\left\{
\begin{aligned}
p_1 + p_2 &= q_1 \\
x_1 p_1 + x_2 p_2 &= y_1 q_1 + \frac{1}{2} y_2 q_2 \\
x_1^2 p_1 + x_2^2 p_2 &= y_1^2 q_1 + y_1 y_2 q_2
\end{aligned}
\right.
\end{equation}
hold identically.

Solving equations \hyperlink{lie-tg-II-en-Kap-18-Eq-A}{(A)} gives
\begin{gather*}
y_1 = \frac{x_1\sqrt{p_1} + i x_2\sqrt{p_2}}{\sqrt{p_1} + i\sqrt{p_2}}, \quad q_1 = p_1 + p_2 \\
y_2 q_2 = 2 i (x_1 - x_2)\sqrt{p_1 p_2}.
\end{gather*}
To find \Folio{313}{Chapter 18}{lie-II-later}{\PrintNumber{313}{313}}
\[
y_2 = \Phi\left(x_1, x_2, \frac{p_1}{p_2}\right),
\]
we have the differential equations
\[
(q_1, y_2)_{xp} = 0, \quad (y_1 q_1, y_2)_{xp} = 0, \quad (y_2 q_2, y_2)_{xp} = y_2;
\]
integrating them, we find
\[
y_2 = C \cdot \sqrt{x_1 - x_2} \cdot \frac{\sqrt[4]{p_1 p_2}}{\sqrt{p_1} + i \sqrt{p_2}}.
\]
Finally we also get
\[
q_2 = \frac{2 i}{C} \cdot \sqrt{x_1 - x_2} \cdot \sqrt[4]{p_1 p_2} (\sqrt{p_1} + i \sqrt{p_2}),
\]
and this completely determines the required contact transformation.

What is remarkable is that $H_1, H_2, H_3$ can also be taken as a group of point transformations in the variables $x_1, x_2$ and $K_1, K_2, K_3$ as a group of the same kind in the variables $y_1, y_2$, yet these two groups are not similar under any point transformation
\[
y_1 = \varphi_1(x_1, x_2), \qquad y_2 = \varphi_2(x_1, x_2)
\]
(cf. Vol.~I, p.~362).

So far, we have applied the notion of similarity only to groups of homogeneous contact transformations in the same number of variables. This assumption can be dropped. If, for example, the group $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ has only $2h < 2n$ variables $y_1, \dots, y_h,\allowbreak{} q_1, \dots, q_h$, we can add $2(n - h)$ variables $y_{h+1}, \dots, y_n,\allowbreak{} q_{h+1}, \dots, q_n$, which the group $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ does not transform at all, that is, which are transformed only by the identity transformation
\begin{gather*}
y'_{h+1} = y_{h+1}, \dots, y'_n = y_n \\
q'_{h+1} = q_{h+1}, \dots, q'_n = q_n.
\end{gather*}
If the group $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ in the $2n$ variables $y_1, \dots, y_n,\allowbreak{} q_1, \dots, q_n$ is then similar to the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ under a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-7}{(7)}, we can extend the notion of similarity by saying that the group $K_1, \dots, K_r$ in the $2h$ variables $y_1, \dots, y_h,\allowbreak{} q_1, \dots, q_h$ is also similar, under a homogeneous contact transformation, to the group $H_1, \dots, H_r$ in the $2n$ variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ (cf. Vol.~I, p.~361 f., where a similar usage is introduced for groups of point transformations). In \Folio{314}{Chapter 18}{lie-II-later}{\PrintNumber{314}{314}} what follows, however, when we speak of the similarity of two groups under a homogeneous contact transformation, we always mean, unless we explicitly say otherwise, similarity in the original, narrower sense, where the two groups have the same number of variables.

We add the following remark to what we have said about extending the notion of similarity between two groups of homogeneous contact transformations.

Given an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ in the $2n$ variables $x_1, \dots, x_n,\allowbreak{} p_1 \cdot\cdot p_n$, we may ask how small the number $2h$ can be if there is still to be, in the $2h$ variables $y_1, \dots, y_h,\allowbreak{} q_1, \dots, q_h$, an $r$-term group $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ of homogeneous contact transformations similar to the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ under a homogeneous contact transformation, the word ``similar'' being taken in that wider sense.

The question is easy to answer. For let $X_1(x,\allowbreak{} p), \dots, X_\lambda(x,\allowbreak{} p),\allowbreak{} P_1(x,\allowbreak{} p), \dots, P_\mu(x,\allowbreak{} p)$, as in \hyperlink{lie-tg-II-en-Par-78}{\S~78}, \hyperlink{lie-tg-II-en-S-307}{p.~307}, be a canonical form of the homogeneous function group determined by $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$, and suppose, say, that $\mu \geqslant \lambda$. What we said there shows at once that in the $2h = 2\mu$ variables $y_1, \dots, y_\mu,\allowbreak{} q_1, \dots, q_\mu$ there is an $r$-term group of homogeneous contact transformations similar to the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$; we get it by dropping from group \hyperlink{lie-tg-II-en-Kap-18-Eq-6}{(6)} the variables $y_{\mu+1}, \dots, y_n,\allowbreak{} q_{\mu+1}, \dots, q_n$, which that group does not transform at all. At the same time it is plain that in $2h < 2\mu$ variables $y_1, \dots, y_h,\allowbreak{} q_1, \dots, q_h$ there is no $r$-term group of homogeneous contact transformations similar to the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$. For if $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ were such a group, then $K_1(y,\allowbreak{} q), \dots, K_r(y,\allowbreak{} q)$ would have to determine a homogeneous $(\lambda + \mu)$-term function group that could take the canonical form $Y_1(y,\allowbreak{} q), \dots, Y_\lambda(y,\allowbreak{} q),\allowbreak{} Q_1(y,\allowbreak{} q), \dots, Q_\mu(y,\allowbreak{} q)$; but in the $2h < 2\mu$ variables $y_1, \dots, y_h,\allowbreak{} q_1, \dots, q_h$ there is no function group at all with such a canonical form.

If two $r$-term groups $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and $K_1(x',\allowbreak{} p'), \dots, K_r(x',\allowbreak{} p')$ of homogeneous contact transformations are given in $2n$ variables, we may also ask the more general question whether in the $2n$ variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ there is any transformation at all
\hypertarget{lie-tg-II-en-Kap-18-Eq-8}{}
\begin{equation}
x'_i = F_i(x, p), \quad p'_i = \Phi_i(x, p) \qquad \range{i = 1 \cdots n} \tag{8}
\end{equation}
\Folio{315}{Chapter 18}{lie-II-later}{\PrintNumber{315}{315}} that transfers one transformation group to the other, without requiring \hyperlink{lie-tg-II-en-Kap-18-Eq-8}{(8)} to be a homogeneous contact transformation. We can answer this question by the rules of Chap.~19 in Vol.~I, for all we are asking is whether the two $r$-term groups of point transformations $(H_1 f)_{xp}, \dots, (H_r f)_{xp}$ and $(K_1 f)_{x'p'}, \dots, (K_r f)_{x'p'}$ are similar under a point transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-8}{(8)}.

On the other hand, we may ask whether the two given groups of homogeneous contact transformations are similar under a transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-8}{(8)} that is not a homogeneous contact transformation. The following remarks make this question easier to answer.

Every homogeneous contact transformation in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$ leaves the Pfaffian expression $p_1 dx_1 + \cdots + p_n dx_n$ invariant; in fact, it leaves every Pfaffian expression of the form $c(p_1 dx_1 + \cdots + p_n dx_n)$ invariant, whatever the value of the constant $c$. The same, of course, holds for every \textit{group} of homogeneous contact transformations in $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$.

Now if the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ leaves only the $\infty^1$ Pfaffian expressions $c(p_1 dx_1 + \cdots + p_n dx_n)$ invariant, and no other Pfaffian expression
\hypertarget{lie-tg-II-en-Kap-18-Eq-9}{}
\begin{equation}
\sum_{i=1}^n \bigl(\alpha_i(x, p) dx_i + \beta_i(x, p) dp_i\bigr), \tag{9}
\end{equation}
then the two groups $H_1, \dots, H_r$ and $K_1, \dots, K_r$ can be similar under a transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-8}{(8)} only if the group $K_1(x',\allowbreak{} p'), \dots, K_r(x',\allowbreak{} p')$ likewise leaves only the $\infty^1$ Pfaffian expressions $c(p'_1 dx'_1 + \cdots + p'_n dx'_n)$ invariant. Any transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-8}{(8)} under which the two groups are similar must then leave the family of $\infty^1$ Pfaffian expressions $c(p_1 dx_1 + \cdots + p_n dx_n)$ invariant, so it must have the form
\hypertarget{lie-tg-II-en-Kap-18-Eq-10}{}
\begin{equation}
x'_i = X_i(x, p), \quad p'_i = \varepsilon \cdot P_i(x, p) \qquad \range{i = 1 \cdots n}, \tag{10}
\end{equation}
where $\varepsilon$ is a constant and
\hypertarget{lie-tg-II-en-Kap-18-Eq-11}{}
\begin{equation}
x'_i = X_i(x, p), \quad p'_i = P_i(x, p) \qquad \range{i = 1 \cdots n} \tag{11}
\end{equation}
is a homogeneous contact transformation. We see at once that in this case, if the two groups are similar under any transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-8}{(8)} at all, they are also similar under a homogeneous contact transformation. Further, if \hyperlink{lie-tg-II-en-Kap-18-Eq-11}{(11)} is the most general homogeneous contact transformation under which the two groups are similar and we take $\varepsilon$ to be an arbitrary constant, then \hyperlink{lie-tg-II-en-Kap-18-Eq-10}{(10)} is the most general transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-8}{(8)} under which the two groups are similar.

If, on the other hand, the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ leaves invariant not only the $\infty^1$ Pfaffian expressions $c(p_1 dx_1 + \cdots + p_n dx_n)$ but also other Pfaffian expressions \hyperlink{lie-tg-II-en-Kap-18-Eq-9}{(9)}, and if the group $K_1(x',\allowbreak{} p'), \dots, K_r(x',\allowbreak{} p')$ does the same, then the two groups may very well be similar under a transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-8}{(8)} that is not a homogeneous contact transformation, \Folio{316}{Chapter 18}{lie-II-later}{\PrintNumber{316}{316}} even if they are not similar under any homogeneous contact transformation.

If exactly $m < 2n$ of the functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ are independent of one another, then the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ has exactly $2n - m > 0$ independent invariants $J_1(x,\allowbreak{} p), \dots, J_{2n-m}(x,\allowbreak{} p)$, and besides the $\infty^1$ Pfaffian expressions $c(p_1 dx_1 + \cdots + p_n dx_n)$ it leaves invariant every Pfaffian expression of the form
\[
\Omega(J_1, \dots, J_{2n-m}) \sum_{i=1}^n p_i dx_i + \sum_{\nu=1}^{2n-m} \Omega_\nu(J_1, \dots, J_{2n-m}) dJ_\nu,
\]
whatever functions of their arguments the $\Omega$ may be.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{80}

The arguments in this paragraph are important in their own right, but they can be skipped without making what follows any harder to understand.

If an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ is given in the variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, we can ask for all homogeneous contact transformations
\hypertarget{lie-tg-II-en-Kap-18-Eq-12}{}
\begin{equation}
x'_i = X_i(x, p), \quad p'_i = P_i(x, p) \qquad \range{i = 1 \cdots n} \tag{12}
\end{equation}
that transfer the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ into itself. The totality of all these transformations naturally forms a group, namely the largest group of homogeneous contact transformations that contains the group $H_1, \dots, H_r$ as an invariant subgroup. It is clear that the group so defined need be neither finite nor continuous.

For a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-12}{(12)} to transfer the group $H_1, \dots, H_r$ into itself, it is necessary and sufficient that it transfer the $r$ independent infinitesimal transformations $(H_1 f), \dots, (H_r f)$ of the group to $r$ such transformations of the group. Or, what comes to the same thing, it is necessary and sufficient that it bring the $r$ characteristic functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ to the form
\[
H_\kappa(x, p) = \sum_{j=1}^r g_{\kappa j} H_j(x', p') \qquad \range{\kappa = 1 \cdots r},
\]
where the $g_{\kappa j}$ are constants. So to find the most general homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-12}{(12)} that transfers the group $H_1, \dots, H_r$ into itself, we proceed as follows:

First we put the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ in \Folio{317}{Chapter 18}{lie-II-later}{\PrintNumber{317}{317}} holoedrically isomorphic correspondence with itself in the most general way; that is, if the relations
\[
(H_i H_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} H_s \qquad \range{i, \kappa = 1 \cdots r}
\]
hold, we choose, as generally as possible, $r^2$ constants $\gamma_{\kappa j}$ with nonzero determinant so that the characteristic functions
\[
\mathfrak{H}_\kappa(x, p) = \sum_{j=1}^r \gamma_{\kappa j} H_j(x, p) \qquad \range{\kappa = 1 \cdots r}
\]
also satisfy the relations
\[
(\mathfrak{H}_i \mathfrak{H}_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} \mathfrak{H}_s \qquad \range{i, \kappa = 1 \cdots r}.
\]
Next we specialize the arbitrary elements in the $\gamma_{\kappa j}$ as far as necessary (cf. the preceding paragraph) so that there is a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-12}{(12)} transferring $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ to $\mathfrak{H}_1(x',\allowbreak{} p'), \dots, \mathfrak{H}_r(x',\allowbreak{} p')$, term for term, and finally we find the most general homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-12}{(12)} that does so. This solves the problem.

What arbitrary elements, then, does the contact transformation so defined depend on? Arbitrary functions, or only arbitrary parameters? We can reduce this question to a simpler one.

Suppose we are given any system of values of the $\gamma_{\kappa j}$ for which $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ can be transferred to $\mathfrak{H}_1(x',\allowbreak{} p'), \dots, \mathfrak{H}_r(x',\allowbreak{} p')$ by a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-12}{(12)}. If $\mathfrak{T}$ is any transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-12}{(12)} that does this, and $S$ is the most general homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-12}{(12)} that leaves each of the functions $H_\kappa(x, p)$ invariant, then plainly $S\mathfrak{T}$ is the most general transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-12}{(12)} that transfers $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ to $\mathfrak{H}_1(x',\allowbreak{} p'), \dots, \mathfrak{H}_r(x',\allowbreak{} p')$. Consequently the most general homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-12}{(12)} that transfers the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ into itself can be written in the form $ST$, where the transformation $T$ contains only the arbitrary elements present in the most general system of values of the $\gamma_{\kappa j}$, that is, only arbitrary parameters. So the question we just asked comes down to deciding whether the transformation $S$ depends on arbitrary functions or not, and that is just what we will do below (\hyperlink{lie-tg-II-en-S-319}{p.~319}). Here \Folio{318}{Chapter 18}{lie-II-later}{\PrintNumber{318}{318}} we add only that all the transformations $S$ together also form a group, of course (cf. \hyperlink{lie-tg-II-en-S-288}{p.~288} f.).

We can also pose the somewhat more specific problem of finding all one-term groups $K(x, p)$ of homogeneous contact transformations that leave the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ invariant.

Put $(H_j f)_{xp} = A_j(f)$ and $(K f)_{xp} = B(f)$. By Vol.~I, Theorem~43, p.~252, the one-term group $Bf$ leaves the group $A_1(f), \dots, A_r(f)$ invariant if and only if there are $r$ relations of the form
\hypertarget{lie-tg-II-en-Kap-18-Eq-13}{}
\begin{gather}
B\bigl(A_j(f)\bigr) - A_j\bigl(B(f)\bigr) = \sum_{s=1}^r l_{js} A_s(f) \tag{13} \\
\range{j = 1 \cdots r} \notag
\end{gather}
in which the $l_{js}$ are constants. These equations \hyperlink{lie-tg-II-en-Kap-18-Eq-13}{(13)} can be written as follows:
\[
\bigl(K(H_j f)\bigr) - \bigl(H_j(Kf)\bigr) = \sum_{s=1}^r l_{js} (H_s f) = \bigl((K H_j) f\bigr).
\]
From this we get in the familiar way
\hypertarget{lie-tg-II-en-Kap-18-Eq-14}{}
\begin{equation}
(K H_j) = \sum_{s=1}^r l_{js} H_s \qquad \range{j = 1 \cdots r}. \tag{14}
\end{equation}
So we have the following proposition, which, incidentally, is not essentially different from \hyperlink{lie-tg-II-en-Kap-18-Satz-2}{Proposition~2} derived on \hyperlink{lie-tg-II-en-S-303}{p.~303}.

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{18}{6}\textit{An $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations remains invariant under all transformations of a one-term group $K(x, p)$ of the same kind if and only if $r$ relations of the form
\begin{equation}
(K H_j)_{xp} = \sum_{s=1}^r l_{js} H_s \qquad \range{j = 1 \cdots r} \tag{14}
\end{equation}
hold with certain constants $l_{js}$.}

We will not go any further into finding all such one-term groups $K(x, p)$; among them we will consider only those that leave each of the functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ invariant.

For the one-term group $K(x, p)$ of homogeneous contact transformations to leave the $r$ infinitesimal transformations or, what comes to the same thing, the $r$ functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ invariant, \Folio{319}{Chapter 18}{lie-II-later}{\PrintNumber{319}{319}} it is necessary and sufficient that the infinitesimal transformation $(K f)_{xp}$ do so, that is, that the $r$ equations
\[
(K H_1) = 0, \dots, (K H_m) = 0, \dots, (K H_r) = 0
\]
hold identically. Thus the function $K(x, p)$ must belong to the polar group of the homogeneous function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$, and since it is the characteristic function of an infinitesimal homogeneous contact transformation, it must be homogeneous of first order in the $p$. \textit{So to find the most general one-term group $K(x, p)$ of homogeneous contact transformations that leaves $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ individually invariant, we need only find the most general homogeneous function of first order in the polar group belonging to the function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$.}

If the polar group of the function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ contains only functions of order zero in the $p$, plainly there is no one-term group of homogeneous contact transformations that leaves $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ invariant. In all other cases the polar group in question, since it is homogeneous, can be put in the form
\[
J(x, p), \quad N_1(x, p), \dots, N_\mu(x, p),
\]
where $J$ is homogeneous of first order and the $N$ of order zero (cf. \hyperlink{lie-tg-II-en-S-215}{p.~215}). Then the most general one-term group $K(x, p)$ of homogeneous contact transformations that leaves $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ individually invariant has the following form:
\[
J(x, p) \cdot \Omega(N_1, \dots, N_\mu),
\]
where the function $\Omega$ is entirely arbitrary. \textit{The most general one-term group in question thus depends on arbitrary functions if the number $\mu$ is greater than zero}; but if $\mu = 0$, there is only a single one-term group of this kind.

Plainly, the totality of one-term groups of homogeneous contact transformations that leave $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ invariant is contained in the totality of homogeneous contact transformations that do the same. Now if the former depends on arbitrary functions, so must the latter, and conversely (cf. \hyperlink{lie-tg-II-en-S-287}{p.~287} f.). \textit{This answers the question raised above, whether the most general homogeneous contact transformation that leaves $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ individually invariant depends on arbitrary functions or not.}

\leavevmode \Folio{320}{Chapter 18}{lie-II-later}{\PrintNumber{320}{320}} If we want to find all transformations
\hypertarget{lie-tg-II-en-Kap-18-Eq-15}{}
\begin{equation}
x_i' = \Phi_i(x, p), \quad p_i' = \Psi_i(x, p) \qquad \range{i = 1 \cdots n} \tag{15}
\end{equation}
that leave the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ invariant, including those that are not homogeneous contact transformations, we proceed as directed in Vol.~I, p.~360 f.

Finally, we might also ask for all transformations \hyperlink{lie-tg-II-en-Kap-18-Eq-15}{(15)} that leave the $r$ infinitesimal transformations $(H_1 f), \dots, (H_r f)$ individually invariant. These would be found by following the procedure in Vol.~I, pp.~367 ff.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{81}

Now a few remarks, very briefly, on $r$-term groups of contact transformations in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$.

The $\infty^r$ transformations of such a group fall into $\infty^{r-1}$ one-term groups generated by infinitesimal contact transformations (cf. \hyperlink{lie-tg-II-en-S-255}{p.~255}, \hyperlink{lie-tg-II-en-Kap-14-Satz-2}{Proposition~2}). Now if
\[
A_\kappa(f) = [W_\kappa f] - W_\kappa \frac{\partial f}{\partial z} \qquad \range{\kappa = 1 \cdots r}
\]
are the symbols of $r$ independent infinitesimal transformations of the group, there are relations of the familiar form
\[
A_i\bigl(A_\kappa(f)\bigr) - A_\kappa\bigl(A_i(f)\bigr) = \sum_{s=1}^r c_{i\kappa s} A_s(f);
\]
but by \hyperlink{lie-tg-II-en-Kap-15}{Chap.~15}, \hyperlink{lie-tg-II-en-Thm-44}{Theorem~44}, \hyperlink{lie-tg-II-en-S-275}{p.~275}, we have
\[
A_i\bigl(A_\kappa(f)\bigr) - A_\kappa\bigl(A_i(f)\bigr) = [\Omega f] - \Omega \frac{\partial f}{\partial z},
\]
where $\Omega$ has the form
\[
\Omega = [W_i W_\kappa] - W_i \frac{\partial W_\kappa}{\partial z} + W_\kappa \frac{\partial W_i}{\partial z}
\]
or, as we will write for short,
\[
\Omega = \{W_i W_\kappa\}.
\]

It follows that the expression
\[
\left[\Omega - \sum_{s=1}^r c_{i\kappa s} W_s, f\right] - \left(\Omega - \sum_{s=1}^r c_{i\kappa s} W_s\right) \frac{\partial f}{\partial z}
\]
vanishes identically, which by \hyperlink{lie-tg-II-en-S-255}{p.~255} occurs if and only if the characteristic functions $W_1, \dots, W_r$ are linked by the following relations:
\begin{gather*}
\{W_i W_\kappa\} = \sum_{s=1}^r c_{i\kappa s} W_s \\
\range{i, \kappa = 1 \cdots r}.
\end{gather*}

\leavevmode \Folio{321}{Chapter 18}{lie-II-later}{\PrintNumber{321}{321}} Conversely, let
\[
[W_\kappa f] - W_\kappa \frac{\partial f}{\partial z} \qquad \range{\kappa = 1 \cdots r}
\]
be $r$ infinitesimal contact transformations whose characteristic functions $W_1, \dots, W_r$ satisfy no linear relation
\[
\varepsilon_1 W_1 + \cdots + \varepsilon_r W_r = 0
\]
but do satisfy relations of the form
\[
\{W_i W_\kappa\} = \sum_{s=1}^r c_{i\kappa s} W_s \qquad \range{i, \kappa = 1 \cdots r}.
\]
Then these infinitesimal transformations are independent of one another (cf. \hyperlink{lie-tg-II-en-S-255}{p.~255}) and generate an $r$-term group, of course a group of contact transformations.

So:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{53}\textit{For $r$ infinitesimal contact transformations
\hypertarget{lie-tg-II-en-Kap-18-Eq-16}{}
\begin{equation}
[W_\kappa f] - W_\kappa \frac{\partial f}{\partial z} \qquad \range{\kappa = 1 \cdots r} \tag{16}
\end{equation}
in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ to generate an $r$-term group of contact transformations, it is necessary and sufficient that their $r$ characteristic functions $W_1, \dots, W_r$ satisfy no linear relation
\[
\varepsilon_1 W_1 + \cdots + \varepsilon_r W_r = 0
\]
with constant coefficients, but do satisfy relations of the form
\hypertarget{lie-tg-II-en-Kap-18-Eq-17}{}
\begin{equation}
\{W_i W_\kappa\} = \sum_{s=1}^r c_{i\kappa s} W_s \qquad \range{i, \kappa = 1 \cdots r}. \tag{17}
\end{equation}
Conversely, every $r$-term group of contact transformations in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ is generated by $r$ such infinitesimal contact transformations.}\EDNote{fn92}{321}{*)}{Cf. \textsc{Lie}, Göttinger Nachrichten, December 1874; Abhandlungen der Kgl. Sächs. Ges. d. W., vol.~XIV, no.~12.}

If $r$ infinitesimal contact transformations \hyperlink{lie-tg-II-en-Kap-18-Eq-16}{(16)} with characteristic functions $W_1, \dots, W_r$ generate an $r$-term group of contact transformations, we also call this group, for short, the group $W_1, \dots, W_r$.

Notice that one of the characteristic functions $W_1, \dots, W_r$ may very well be a mere constant.

\leavevmode \Folio{322}{Chapter 18}{lie-II-later}{\PrintNumber{322}{322}} The constants $c_{i\kappa s}$ in equations \hyperlink{lie-tg-II-en-Kap-18-Eq-17}{(17)} determine the composition of the $r$-term group of contact transformations in question. So it is easy to see how to find the characteristic functions of the infinitesimal transformations of all the subgroups contained in the group. Further, if we have two $r$-term groups of contact transformations, each given by the characteristic functions of $r$ independent infinitesimal transformations, we can tell at once from the relations \hyperlink{lie-tg-II-en-Kap-18-Eq-17}{(17)} for the two groups whether or not they are equally composed.

The notions of transitivity and intransitivity, primitivity and imprimitivity, carry over directly to groups of contact transformations in $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$.

The $r$-term group $W_1(z,\allowbreak{} x,\allowbreak{} p), \dots, W_r(z,\allowbreak{} x,\allowbreak{} p)$ of contact transformations is \textit{transitive} if and only if exactly $2n + 1$ of the $r$ linear partial differential equations
\[
[W_\kappa f] - W_\kappa \frac{\partial f}{\partial z} = 0 \qquad \range{\kappa = 1 \cdots r}
\]
in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ are independent of one another. It is \textit{primitive} if and only if the $r$ infinitesimal transformations
\[
[W_\kappa f] - W_\kappa \frac{\partial f}{\partial z} \qquad \range{\kappa = 1 \cdots r}
\]
leave invariant no $q$-term complete system ($0 < q < 2n + 1$)
\begin{gather*}
C_j f = \sum_{i=1}^n \left(\alpha_{ji}(z, x, p) \frac{\partial f}{\partial x_i} + \beta_{ji}(z, x, p) \frac{\partial f}{\partial p_i}\right) + \gamma_j(z, x, p) \frac{\partial f}{\partial z} = 0 \\
\range{j = 1 \cdots q}
\end{gather*}
in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$.

Let
\hypertarget{lie-tg-II-en-Kap-18-Eq-18}{}
\begin{gather}
\bar{z} = Z(z, x, p), \quad \bar{x}_i = X_i(z, x, p), \quad \bar{p}_i = P_i(z, x, p) \tag{18} \\
\range{i = 1 \cdots n} \notag
\end{gather}
be a contact transformation that satisfies the equation
\[
d\bar{z} - \bar{p}_1 d\bar{x}_1 - \cdots - \bar{p}_n d\bar{x}_n = \rho(z, x, p)(dz - p_1 dx_1 - \cdots - p_n dx_n)
\]
identically. If we then use this contact transformation to introduce the new variables $\bar{z}$, $\bar{x}$, $\bar{p}$ into the $r$-term group $W_1(z,\allowbreak{} x,\allowbreak{} p), \dots, W_r(z,\allowbreak{} x,\allowbreak{} p)$ of contact transformations, we get, in the $\bar{z}$, $\bar{x}$, $\bar{p}$, a new $r$-term group of \Folio{323}{Chapter 18}{lie-II-later}{\PrintNumber{323}{323}} contact transformations containing $r$ independent infinitesimal contact transformations with characteristic functions
\[
\mathfrak{W}_\kappa(\bar{z}, \bar{x}, \bar{p}) = \rho(z, x, p) \cdot W_\kappa(z, x, p) \qquad \range{\kappa = 1 \cdots r}.
\]

Given two $r$-term groups $W_1(z,\allowbreak{} x,\allowbreak{} p), \dots, W_r(z,\allowbreak{} x,\allowbreak{} p)$ and $V_1(\bar{z},\allowbreak{} \bar{x},\allowbreak{} \bar{p}), \dots, V_r(\bar{z},\allowbreak{} \bar{x},\allowbreak{} \bar{p})$ of contact transformations, if we want to decide whether they are similar under a contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-18}{(18)}, we must first see whether they are equally composed. If they are, it all comes down to whether there is a contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-18}{(18)} that transfers the $r$ infinitesimal transformations
\[
[W_\kappa f]_{zxp} - W_\kappa \frac{\partial f}{\partial z} \qquad \range{\kappa = 1 \cdots r}
\]
to $r$ infinitesimal transformations of the form
\[
\sum_{j=1}^r g_{\kappa j} \left([V_j f]_{\bar{z}\bar{x}\bar{p}} - V_j \frac{\partial f}{\partial \bar{z}}\right) \qquad \range{\kappa = 1 \cdots r}. \Sic{2-K098} \]
But we need not solve this problem directly. For we can follow \hyperlink{lie-tg-II-en-S-273}{p.~273} and write the two groups, and also the characteristic functions of their infinitesimal transformations, in $2n + 2$ homogeneous variables: $y_1, \dots, y_{n+1}$, $q_1, \dots, q_{n+1}$ for the first group and $\bar{y}_1, \dots, \bar{y}_{n+1}$, $\bar{q}_1, \dots, \bar{q}_{n+1}$ for the second. This gives two $r$-term groups $H_1(y,\allowbreak{} q), \dots, H_r(y,\allowbreak{} q)$ and $K_1(\bar{y},\allowbreak{} \bar{q}), \dots, K_r(\bar{y},\allowbreak{} \bar{q})$ of homogeneous contact transformations. If they are similar under a homogeneous contact transformation
\[
\bar{y}_i = Y_i(y, q), \quad \bar{q}_i = Q_i(y, q) \qquad \range{i = 1 \cdots n + 1},
\]
then the groups $W_1, \dots, W_r$ and $V_1, \dots, V_r$ are also similar under a contact transformation \hyperlink{lie-tg-II-en-Kap-18-Eq-18}{(18)}; otherwise they are not.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{82}

Finally, we will pause briefly over a particular kind of contact transformation in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$, namely those of the form
\hypertarget{lie-tg-II-en-Kap-18-Eq-19}{}
\begin{gather}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \tag{19} \\
\range{i = 1 \cdots n} \notag.
\end{gather}
The corresponding infinitesimal contact transformations, as we know, have the form
\[
Af = (\varphi f)_{xp} + \left(\sum_{\nu=1}^n p_\nu \frac{\partial \varphi}{\partial p_\nu} - \varphi\right)\frac{\partial f}{\partial z},
\]
where $\varphi$ denotes an arbitrary function of $x_1, \dots, x_n$, $p_1, \dots, p_n$ alone.

By \hyperlink{lie-tg-II-en-S-260}{p.~260}, $r$ infinitesimal contact transformations \Folio{324}{Chapter 18}{lie-II-later}{\PrintNumber{324}{324}} $A_1 f, \dots, A_r f$ of this kind are independent of one another if their $r$ characteristic functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ satisfy no linear relation $\gamma_1 \varphi_1 + \cdots + \gamma_r \varphi_r = 0$ with constant coefficients. Now if $A_1 f, \dots, A_r f$ are independent infinitesimal transformations and are to generate an $r$-term group, equations of the form
\[
A_i(A_\kappa(f)) - A_\kappa(A_i(f)) = \sum_{s=1}^r c_{i\kappa s} A_s f
\]
must hold. Written differently (cf. \hyperlink{lie-tg-II-en-S-269}{p.~269}), these are
\begin{gather*}
((\varphi_i \varphi_\kappa) f) + \left(\sum_{\nu=1}^n p_\nu \frac{\partial (\varphi_i \varphi_\kappa)}{\partial p_\nu} - (\varphi_i \varphi_\kappa)\right)\frac{\partial f}{\partial z} = \\
= \sum_{s=1}^r c_{i\kappa s} A_s f,
\end{gather*}
which, again by \hyperlink{lie-tg-II-en-S-260}{p.~260}, are equivalent to the following equations:
\[
(\varphi_i \varphi_\kappa) = \sum_{s=1}^r c_{i\kappa s} \varphi_s \qquad \range{i, \kappa = 1 \cdots r}.
\]

We can therefore state the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{18}{7}\textit{For $r$ infinitesimal contact transformations of the form
\[
(\varphi_\kappa f)_{xp} + \left(\sum_{\nu=1}^n p_\nu \frac{\partial \varphi_\kappa}{\partial p_\nu} - \varphi_\kappa\right)\frac{\partial f}{\partial z} \qquad \range{\kappa = 1 \cdots r}
\]
in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ to generate an $r$-term group of contact transformations, it is necessary and sufficient that the $r$ characteristic functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ satisfy no linear relation of the form $\gamma_1 \varphi_1 + \cdots + \gamma_r \varphi_r = 0$ with constant coefficients, but do satisfy relations of the form
\hypertarget{lie-tg-II-en-Kap-18-Eq-20}{}
\begin{equation}
(\varphi_i \varphi_\kappa) = \sum_{s=1}^r c_{i\kappa s} \varphi_s \qquad \range{i, \kappa = 1 \cdots r}. \tag{20}
\end{equation}
Conversely, every $r$-term group of contact transformations whose transformations have the form
\begin{gather}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \tag{19} \\
\range{i = 1 \cdots n} \notag
\end{gather}
is generated by $r$ such infinitesimal contact transformations.}

We can divide the groups of contact transformations discussed here into two classes. The first class includes all \Folio{325}{Chapter 18}{lie-II-later}{\PrintNumber{325}{325}} groups that contain the characteristic function $\varphi(x, p) = 1$ and hence the infinitesimal contact transformation
\[
\frac{\partial f}{\partial z};
\]
the second includes all the others. It is clear that every $r$-term group of the second class is contained as an invariant subgroup in an $(r + 1)$-term group of the first class.

The quantities $c_{i\kappa s}$ in equations \hyperlink{lie-tg-II-en-Kap-18-Eq-20}{(20)} determine the composition of the group in question; it is thus clear at once how to find all its subgroups and how to decide whether two given $r$-term groups of this kind are equally composed.

Finally, it remains to see under what conditions two $r$-term groups of the kind just discussed are similar under a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-18-Eq-19}{(19)}. Arguments that differ little from those of \hyperlink{lie-tg-II-en-Par-79}{\S~79} give us the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{54}\textit{For two $r$-term groups of contact transformations
\[
(\varphi_\kappa f)_{xp} + \left(\sum_{\nu=1}^n p_\nu \frac{\partial \varphi_\kappa}{\partial p_\nu} - \varphi_\kappa\right)\frac{\partial f}{\partial z} \qquad \range{\kappa = 1 \cdots r}
\]
and
\[
(\psi_\kappa f)_{xp} + \left(\sum_{\nu=1}^n p_\nu \frac{\partial \psi_\kappa}{\partial p_\nu} - \psi_\kappa\right)\frac{\partial f}{\partial z} \qquad \range{\kappa = 1 \cdots r}
\]
to be similar under a contact transformation of the form
\begin{equation}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \qquad \range{i = 1 \cdots n}, \tag{19}
\end{equation}
the first requirement is that they be equally composed. If they do, choose $r^2$ constants $g_{\kappa j}$ with nonzero determinant, as generally as possible, so that the functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ and the functions
\begin{gather*}
\bar{\psi}_\kappa(x, p) = g_{\kappa 1} \psi_1(x, p) + \cdots + g_{\kappa r} \psi_r(x, p) \\
\range{\kappa = 1 \cdots r}
\end{gather*}
satisfy relations of the same form, namely
\[
(\varphi_i \varphi_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} \varphi_s
\]
and
\[
(\bar{\psi}_i \bar{\psi}_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} \bar{\psi}_s.
\]
\Folio{326}{Chapter 18}{lie-II-later}{\PrintNumber{326}{326}} Now suppose $\varphi_1, \dots, \varphi_m$ are independent functions, while $\varphi_{m+1}, \dots, \varphi_r$ can be expressed in terms of $\varphi_1, \dots, \varphi_m$ alone:
\[
\varphi_{m+\mu} \equiv \Omega_{m+\mu}(\varphi_1, \dots, \varphi_m) \qquad \range{\mu = 1 \cdots r - m}.
\]
Then the two groups are similar in the required way if and only if the arbitrary elements in the $g_{\kappa j}$ can be specialized so that $\bar{\psi}_1, \dots, \bar{\psi}_m$ become independent of one another, while $\bar{\psi}_{m+1}, \dots, \bar{\psi}_r$ can be expressed in terms of $\bar{\psi}_1, \dots, \bar{\psi}_m$ alone as follows:
\[
\bar{\psi}_{m+\mu} \equiv \Omega_{m+\mu}(\bar{\psi}_1, \dots, \bar{\psi}_m) \qquad \range{\mu = 1 \cdots r - m}.
\]
}

Groups of contact transformations in $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ whose infinitesimal transformations have characteristic functions of the form $\varepsilon z + w(x,\allowbreak{} p)$ may also claim some interest. Here $\varepsilon$ is a constant and $w(x, p)$ is a function of $x_1, \dots, x_n$, $p_1, \dots, p_n$ alone. The infinitesimal transformations of these groups naturally have the form
\[
[\varepsilon z + w(x, p), f] - (\varepsilon z + w(x, p))\frac{\partial f}{\partial z}.
\]

If
\[
\varepsilon_\kappa z + w_\kappa(x, p) \qquad \range{\kappa = 1 \cdots r}
\]
are the characteristic functions of $r$ independent infinitesimal transformations of an $r$-term group of this kind, and the $\varepsilon_\kappa$ are not all zero, the group in question contains an $(r - 1)$-term invariant subgroup whose infinitesimal transformations have the form we just considered:
\hypertarget{lie-tg-II-en-Kap-18-Eq-21}{}
\begin{equation}
(\varphi_j f)_{xp} + \left(\sum_{\nu=1}^n p_\nu \frac{\partial \varphi_j}{\partial p_\nu} - \varphi_j\right)\frac{\partial f}{\partial z} \qquad \range{j = 1 \cdots r - 1}. \tag{21}
\end{equation}

Suppose the $\varepsilon_\kappa$ are not all zero. The simplest case is when one of the functions $w_\kappa$ vanishes. The group then contains an infinitesimal transformation with characteristic function $-z$\Sic{2-K099}, which thus reads
\[
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} + z \frac{\partial f}{\partial z};
\]
in addition it contains $r - 1$ independent infinitesimal transformations of the form \hyperlink{lie-tg-II-en-Kap-18-Eq-21}{(21)}. The more general case, in which no characteristic function $z$ occurs, can be reduced to this simplest case. For if, say, $w_1(x, p)$ and $\varepsilon_1$ are both $\neq 0$, we need only use a contact transformation of the form
\begin{gather*}
z' = z + \frac{w_1(x, p)}{\varepsilon_1}, \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
to introduce new variables. This gives us, in the $z'$, $x'$, $p'$, \Folio{327}{Chapter 19}{lie-II-later}{\PrintNumber{327}{327}} an $r$-term group of contact transformations in which the characteristic function $z'$ occurs.

If $z$ and $\varphi_1(x,\allowbreak{} p), \dots, \varphi_{r-1}(x,\allowbreak{} p)$ are the characteristic functions of $r$ independent infinitesimal transformations of an $r$-term group of contact transformations, there are of course relations of the form \hyperlink{lie-tg-II-en-Kap-18-Eq-17}{(17)}, but in this case they take the particular form
\begin{gather*}
(\varphi_i \varphi_\kappa)_{xp} = \sum_{s=1}^{r-1} c_{i\kappa s} \varphi_s \\
\sum_{\nu=1}^n p_\nu \frac{\partial \varphi_i}{\partial p_\nu} = \sum_{s=1}^{r-1} d_{is} \varphi_s \\
\range{i, \kappa = 1 \cdots r - 1}.
\end{gather*}

Finally, we may sometimes have occasion to consider groups in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ generated by reduced infinitesimal transformations of the form $(\varphi f)_{xp}$. For these groups we can derive the following quite easily (cf. \hyperlink{lie-tg-II-en-S-260}{p.~260}):

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{18}{8}\textit{The $r$ reduced infinitesimal transformations
\[
(\varphi_1 f)_{xp}, \dots, (\varphi_r f)_{xp}
\]
in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ generate an $r$-term group if and only if the $r$ functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ satisfy no linear relation
\[
\gamma_1 \cdot \varphi_1(x, p) + \cdots + \gamma_r \cdot \varphi_r(x, p) = \gamma_{r+1}
\]
with constant coefficients, but do satisfy relations of the form
\[
(\varphi_i \varphi_\kappa) = \sum_{s=1}^r c_{i\kappa s} \varphi_s + d_{i\kappa} \qquad \range{i, \kappa = 1 \cdots r},
\]
where both the $c_{i\kappa s}$ and the $d_{i\kappa}$ are constants.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{19}{The Group Dualistic to the Adjoint Group.}{Chapter 19. The Group Dualistic to the Adjoint Group.}

We have already spoken of the adjoint group of an $r$-term group of contact transformations (see \hyperlink{lie-tg-II-en-Kap-18}{Chapter~18}, \hyperlink{lie-tg-II-en-S-301}{p.~301}). In two places (Vol.~I, p.~493 and Vol.~II, p.~307) we have also already mentioned the group dualistic to the adjoint group. This dualistic group will play a large part in the \Folio{328}{Chapter 19}{lie-II-later}{\PrintNumber{328}{328}} next chapter, when we find all groups of contact transformations of given composition. So it can claim an interest of its own, apart from the adjoint group, and it seems right to devote a chapter to it as well, though a short one. In this chapter we assume familiarity with essentially only the theories from the first volume up to and including \hyperlink{lie-tg-II-en-Kap-15}{Chapter~15}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{83}

Let
\[
(H_1 f)_{xp} = A_1(f), \dots, (H_r f)_{xp} = A_r(f)
\]
be independent infinitesimal transformations of an $r$-term group $G_r$ of homogeneous contact transformations, so that relations of the form
\hypertarget{lie-tg-II-en-Kap-19-Eq-1}{}
\begin{gather}
A_i(A_\kappa(f)) - A_\kappa(A_i(f)) = \sum_{s=1}^r c_{i\kappa s} A_s(f) \tag{1} \\
\range{i, \kappa = 1 \cdots r} \notag
\end{gather}
hold. By \hyperlink{lie-tg-II-en-S-300}{p.~300} they may also be replaced by the equivalent relations
\hypertarget{lie-tg-II-en-Kap-19-Eq-2}{}
\begin{equation}
(H_i H_\kappa) = \sum_{s=1}^r c_{i\kappa s} H_s \range{i, \kappa = 1 \cdots r}. \tag{2}
\end{equation}
Let
\hypertarget{lie-tg-II-en-Kap-19-Eq-3}{}
\begin{gather}
x'_i = F_i(x, p; a_1, \dots, a_r), \quad p'_i = \Phi_i(x, p; a_1, \dots, a_r) \tag{3} \\
\range{i = 1 \cdots n} \notag
\end{gather}
be the finite equations of the group $G_r$.

By Vol.~I, p.~80 f., under our assumptions \hyperlink{lie-tg-II-en-Kap-19-Eq-3}{(3)} gives relations of the form
\hypertarget{lie-tg-II-en-Kap-19-Eq-4}{}
\begin{gather}
(H'_\kappa f)_{x'p'} = \sum_{j=1}^r w_{\kappa j}(a_1, \dots, a_r) \cdot (H_j f)_{xp} \tag{4} \\
\range{\kappa = 1 \cdots r}, \notag
\end{gather}
where, as usual, $H'_\kappa$ stands for $H_\kappa(x'_1, \dots, x'_n,\allowbreak{} p'_1, \dots, p'_n)$. But the transformations \hyperlink{lie-tg-II-en-Kap-19-Eq-3}{(3)} are homogeneous contact transformations, so we have (see \hyperlink{lie-tg-II-en-S-131}{p.~131})
\[
(H'_\kappa f)_{x'p'} = (H'_\kappa f)_{xp},
\]
and \hyperlink{lie-tg-II-en-Kap-19-Eq-4}{(4)} gives
\[
\left(H'_\kappa - \sum_{j=1}^r w_{\kappa j}(a) H_j, f\right)_{xp} = 0 \qquad {\scriptstyle(\kappa = 1 \cdots r)}, \Sic{2-K100} \]
\Folio{329}{Chapter 19}{lie-II-later}{\PrintNumber{329}{329}} from which it follows in the familiar way that
\hypertarget{lie-tg-II-en-Kap-19-Eq-5}{}
\begin{equation}
H'_\kappa = \sum_{j=1}^r w_{\kappa j}(a_1 \cdot\cdot a_r) \cdot H_j \range{\kappa = 1 \cdots r}. \tag{5}
\end{equation}

If we further set
\hypertarget{lie-tg-II-en-Kap-19-Eq-3p}{}
\begin{gather}
x''_i = F_i(x', p'; b_1, \dots, b_r), \quad p''_i = \Phi_i(x', p'; b_1, \dots, b_r) \tag{3$'$} \\
\range{i = 1 \cdots n}, \notag
\end{gather}
we likewise find
\hypertarget{lie-tg-II-en-Kap-19-Eq-5p}{}
\begin{equation}
H''_\kappa = \sum_{j=1}^r w_{\kappa j}(b_1, \dots, b_r) \cdot H'_j \range{\kappa = 1 \cdots r}, \tag{5$'$}
\end{equation}
or, using \hyperlink{lie-tg-II-en-Kap-19-Eq-5}{(5)},
\hypertarget{lie-tg-II-en-Kap-19-Eq-5pp}{}
\begin{equation}
H''_\kappa = \sum_{j,\,l}^{1 \cdots r} w_{\kappa j}(b) \cdot w_{jl}(a) \cdot H_l \range{\kappa = 1 \cdots r}. \tag{5$''$}
\end{equation}
On the other hand, \hyperlink{lie-tg-II-en-Kap-19-Eq-3}{(3)} and \hyperlink{lie-tg-II-en-Kap-19-Eq-3p}{$(3')$} give
\begin{gather*}
x''_i = F_i(x, p; c_1, \dots, c_r), \quad p''_i = \Phi_i(x, p; c_1, \dots, c_r) \\
\range{i = 1 \cdots n},
\end{gather*}
where $c_1, \dots, c_r$ are defined by equations of the form
\hypertarget{lie-tg-II-en-Kap-19-Eq-6}{}
\begin{equation}
c_\kappa = \varphi_\kappa(a_1, \dots, a_r; b_1, \dots, b_r) \range{\kappa = 1 \cdots r}, \tag{6}
\end{equation}
for the transformations \hyperlink{lie-tg-II-en-Kap-19-Eq-3}{(3)} do, after all, form a group. We thus get another expression for the $H''_\kappa$:
\hypertarget{lie-tg-II-en-Kap-19-Eq-5ppp}{}
\begin{equation}
H''_\kappa = \sum_{j=1}^r w_{\kappa j}(c_1, \dots, c_r) \cdot H_j \range{\kappa = 1 \cdots r}. \tag{5$'''$}
\end{equation}
Since by \hyperlink{lie-tg-II-en-Kap-19-Eq-6}{(6)} these equations must agree identically with equations \hyperlink{lie-tg-II-en-Kap-19-Eq-5pp}{$(5'')$}, we see \textit{that equations \hyperlink{lie-tg-II-en-Kap-19-Eq-5}{(5)} represent a group $\Gamma$ as soon as we regard the quantities $H_1, \dots, H_r$ in them as independent variables.}

The transformations of this new group $\Gamma$ correspond in a certain sense to those of the group $G_r$ given by
\begin{gather}
x'_i = F_i(x, p; a), \quad p'_i = \Phi_i(x, p; a) \tag{3} \\
\range{i = 1 \cdots n} \notag.
\end{gather}
Indeed, if $T_{(a)}$ and $T_{(b)}$ are two transformations of $G_r$ and, when executed one after the other, give the transformation $T_{(a)} T_{(b)} = T_{(c)}$, the corresponding transformations of the group $\Gamma$\,---\,let us call them $\mathfrak{T}_{(a)}$, $\mathfrak{T}_{(b)}$, and $\mathfrak{T}_{(c)}$\,---\,stand in the same relation $\mathfrak{T}_{(a)} \mathfrak{T}_{(b)} = \mathfrak{T}_{(c)}$.

\leavevmode \Folio{330}{Chapter 19}{lie-II-later}{\PrintNumber{330}{330}} If we were to take the notion of isomorphism as known, we could simply say: The group $\Gamma$ in the variables $H_1, \dots, H_r$ is \textit{isomorphic} to the group $G_r$ in the variables $x, p$.

To the identity transformation of $G_r$ there again corresponds the identity transformation in $\Gamma$. To transformations of $G_r$ that form a subgroup there correspond transformations of $\Gamma$ that likewise form a subgroup, though in some cases this subgroup of $\Gamma$ may shrink to the identity transformation. It follows that each one-term subgroup of $G_r$ corresponds either to a one-term subgroup of $\Gamma$ or to the identity transformation, and each infinitesimal transformation of $G_r$ corresponds either to an infinitesimal transformation or to the identity transformation of $\Gamma$.

These considerations show that the finite transformations
\begin{equation}
H'_\kappa = \sum_{j=1}^r w_{\kappa j}(a_1, \dots, a_r) \cdot H_j \range{\kappa = 1 \cdots r} \tag{5}
\end{equation}
of the group $\Gamma$ can be arranged in one-term groups, each of which contains the identity transformation and is thus generated by an infinitesimal transformation.

Let
\hypertarget{lie-tg-II-en-Kap-19-Eq-7}{}
\begin{gather}
\bar{x}_i = \mathfrak{F}_i(x, p; t), \quad \bar{p}_i = \mathfrak{P}_i(x, p; t) \tag{7} \\
\range{i = 1 \cdots n} \notag
\end{gather}
be a one-term subgroup of $G_r$ of this kind, corresponding to the identity transformation in $\Gamma$. Then equations \hyperlink{lie-tg-II-en-Kap-19-Eq-7}{(7)} give
\[
\overline{H}_\kappa = H_\kappa(\bar{x}, \bar{p}) = H_\kappa(x, p) \range{\kappa = 1 \cdots r},
\]
and consequently also
\hypertarget{lie-tg-II-en-Kap-19-Eq-8}{}
\begin{equation}
(\overline{H}_\kappa f)_{\bar{x}\,\bar{p}} = (H_\kappa f)_{xp} \range{\kappa = 1 \cdots r}, \tag{8}
\end{equation}
since the one-term group \hyperlink{lie-tg-II-en-Kap-19-Eq-7}{(7)} consists, after all, of homogeneous contact transformations. Equations~\hyperlink{lie-tg-II-en-Kap-19-Eq-8}{(8)} show that the one-term group \hyperlink{lie-tg-II-en-Kap-19-Eq-7}{(7)} leaves each of the $r$ infinitesimal transformations $(H_1 f), \dots, (H_r f)$ invariant; but by Vol.~I, p.~259, the necessary and sufficient condition for this is that the one-term subgroup of $G_r$ in question be generated by an infinitesimal transformation that is interchangeable with $(H_1 f), \dots, (H_r f)$.

If, then, $G_r$ contains exactly $m$ independent infinitesimal transformations that are interchangeable with $(H_1 f), \dots, (H_r f)$, the group $\Gamma$ contains exactly $r - m$ independent infinitesimal transformations. For under this assumption \Folio{331}{Chapter 19}{lie-II-later}{\PrintNumber{331}{331}} $G_r$ contains exactly $r - m$ independent infinitesimal transformations out of which no infinitesimal transformation interchangeable with $(H_1 f), \dots, (H_r f)$ can be linearly deduced, and, as is easy to see, these $r - m$ transformations correspond to just as many independent infinitesimal transformations of $\Gamma$.

There is no difficulty in actually writing down the infinitesimal transformations of $\Gamma$.

Indeed, if
\[
\lambda_1 (H_1 f) + \cdots + \lambda_r (H_r f)
\]
or, in short,
\[
\lambda_1 H_1 + \cdots + \lambda_r H_r
\]
is the general infinitesimal transformation of $G_r$, the finite equations of this group can be expressed in the familiar way (Vol.~I, p.~74) by series in powers of $\lambda_1, \dots, \lambda_r$:
\hypertarget{lie-tg-II-en-Kap-19-Eq-9}{}
\begin{equation}
\tag{9}
\left\{
\begin{gathered}
\begin{aligned}
x'_i &= x_i + \sum_{j=1}^r \lambda_j \frac{\partial H_j}{\partial p_i} + \cdots \\
p'_i &= p_i - \sum_{j=1}^r \lambda_j \frac{\partial H_j}{\partial x_i} + \cdots
\end{aligned}
\\
\range{i = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
We substitute these values of $x', p'$ into $H_\kappa(x',\allowbreak{} p') = H'_\kappa$ and thus get the expansion of $H'_\kappa$ in powers of $\lambda_1, \dots, \lambda_r$:
\begin{gather*}
H'_\kappa = H_\kappa + \sum_{j=1}^r \lambda_j \sum_{i=1}^n \left(\frac{\partial H_j}{\partial p_i} \frac{\partial H_\kappa}{\partial x_i} - \frac{\partial H_j}{\partial x_i} \frac{\partial H_\kappa}{\partial p_i}\right) + \cdots \\
\range{\kappa = 1 \cdots r},
\end{gather*}
which may also be written
\hypertarget{lie-tg-II-en-Kap-19-Eq-10}{}
\begin{equation}
\tag{10}
\left\{
\begin{gathered}
\begin{aligned}
H'_\kappa &= H_\kappa + \sum_{j=1}^r \lambda_j (H_j H_\kappa) + \cdots \\
&= H_\kappa + \sum_{j,\,s}^{1 \cdots r} \lambda_j c_{j\kappa s} H_s + \cdots
\end{aligned}
\\
\range{\kappa = 1 \cdots r}.
\end{gathered}
\right.
\end{equation}
If we now take $\lambda_1, \dots, \lambda_r$ to be infinitely small, we get an infinitesimal transformation of the group $\Gamma$, namely
\[
\sum_{j=1}^r \lambda_j \sum_{\kappa,\,s}^{1 \cdots r} c_{j\kappa s} H_s \frac{\partial f}{\partial H_\kappa},
\]
which can be linearly deduced from the following $r$ transformations: \Folio{332}{Chapter 19}{lie-II-later}{\PrintNumber{332}{332}}
\hypertarget{lie-tg-II-en-Kap-19-Eq-11}{}
\begin{equation}
B_j f = \sum_{\kappa,\,s}^{1 \cdots r} c_{j\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \range{j = 1 \cdots r}. \tag{11}
\end{equation}

The question is whether we have now found all the infinitesimal transformations of $\Gamma$. For it is conceivable a priori that in the series expansions \hyperlink{lie-tg-II-en-Kap-19-Eq-10}{(10)} in powers of the $\lambda$ we might have to keep terms of the second or even higher order to get all the infinitesimal transformations of $\Gamma$.

To make sure of this, we must first establish how many of the infinitesimal transformations $B_1 f, \dots, B_r f$ are independent of one another.

If $B_1 f, \dots, B_r f$ are not independent of one another, there is at least one relation among them of the form
\[
l_1 \cdot B_1 f + \cdots + l_r \cdot B_r f = 0,
\]
where the $l$ denote constants. It follows that the expression
\[
\sum_{j=1}^r l_j \sum_{s=1}^r c_{j\kappa s} H_s,
\]
or, what amounts to the same thing, the expression
\[
\sum_{j=1}^r l_j (H_j H_\kappa)_{xp} = \left(\sum_{j=1}^r l_j H_j, H_\kappa\right)_{xp},
\]
vanishes identically; in other words, the infinitesimal transformation $l_1 \cdot H_1(x,\allowbreak{} p) + \cdots + l_r \cdot H_r(x,\allowbreak{} p)$ is interchangeable with $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$. Now if $G_r$ contains exactly $m$ independent infinitesimal transformations that are interchangeable with $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$, then among $B_1 f, \dots, B_r f$ there are exactly $m$ and no more independent relations of the form $l_1 B_1 f + \cdots + l_r B_r f = 0$. That is, among the infinitesimal transformations $B_1 f, \dots, B_r f$ there are exactly $r - m$ independent ones, just as many as the group $\Gamma$ contains under our assumption. Consequently, $\Gamma$ contains no infinitesimal transformation independent of $B_1 f, \dots, B_r f$.

A calculation like the one in Vol.~I, Chapter~16, p.~274, shows that $B_1 f, \dots, B_r f$ satisfy the relations
\begin{gather*}
B_i(B_\kappa(f)) - B_\kappa(B_i(f)) = \sum_{s=1}^r c_{i\kappa s} B_s f \\
\range{i, \kappa = 1 \cdots r}.
\end{gather*}

\leavevmode \Folio{333}{Chapter 19}{lie-II-later}{\PrintNumber{333}{333}} This gives another proof that $B_1 f, \dots, B_r f$ generate a group and that this group is isomorphic to $G_r$.

Let us also note that the infinitesimal transformations $B_1 f, \dots, B_r f$ generate a group together with
\[
Bf = \sum_{\kappa=1}^r H_\kappa \frac{\partial f}{\partial H_\kappa};
\]
indeed, all $r$ expressions $B\bigl(B_\kappa(f)\bigr) - B_\kappa\bigl(B(f)\bigr)$ vanish identically.

We sum up the results of this chapter as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{55}\textit{If}
\begin{gather}
x_i' = F_i(x, p;\, a_1, \dots, a_r), \quad p_i' = \Phi_i(x, p;\, a_1, \dots, a_r) \tag{3} \\
\range{i = 1 \cdots n} \notag \Sic{2-R4.13} \end{gather}
\textit{are the finite equations of an $r$-term group of homogeneous contact transformations generated by the infinitesimal homogeneous contact transformations $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$, then relations of the form}
\begin{gather*}
H_\kappa(x', p') = \sum_{j=1}^r w_{\kappa j}(a_1, \dots, a_r) \cdot H_j(x, p) \\
\range{\kappa = 1 \cdots r}
\end{gather*}
\textit{hold. If we now regard $H_1, \dots, H_r$ as independent variables, the equations}
\[
H_\kappa' = \sum_{j=1}^r w_{\kappa j}(a_1, \dots, a_r) H_j \qquad \range{\kappa = 1 \cdots r}
\]
\textit{represent a linear homogeneous group generated by the infinitesimal transformations}
\begin{equation}
\sum_{\kappa,\,s}^{1 \cdots r} c_{j\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \qquad \range{j = 1 \cdots r}. \tag{11}
\end{equation}
\textit{This linear homogeneous group contains exactly $r - m$ independent infinitesimal transformations whenever the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ contains exactly $m$ independent infinitesimal transformations that are interchangeable with $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$.}\EDNote{fn93}{333}{*)}{\textsc{Lie}, Archiv for Mathematik, vol.~I, Christiania 1876; Math. Ann. vol.~XVI, p.~495.}

\leavevmode \Folio{334}{Chapter 19}{lie-II-later}{\PrintNumber{334}{334}} We call the linear homogeneous group just discussed the \textit{group dualistic to the adjoint group}; like the adjoint group, it is isomorphic to the original group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{84}

If any $r^3$ constants $c_{i\kappa s}$ are given that satisfy the familiar relations
\hypertarget{lie-tg-II-en-Kap-19-Eq-12}{}
\begin{gather}
\left\{
\begin{gathered}
c_{i\kappa s} + c_{\kappa i s} = 0 \\
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0
\end{gathered}
\right. \tag{12} \\
\range{i, \kappa, j, s = 1 \cdots r} \notag,
\end{gather}
then by \hyperlink{lie-tg-II-en-Kap-17}{Chapter~17} there are always $r$-term groups of homogeneous contact transformations containing $r$ independent infinitesimal transformations $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ that satisfy the relations
\[
(H_i H_\kappa) = \sum_{s=1}^r c_{i\kappa s} H_s \qquad \range{i, \kappa = 1 \cdots r}.
\]
It follows that the infinitesimal transformations
\begin{gather*}
B_j f = \sum_{\kappa,\,s}^{1 \cdots r} c_{j\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \\
\range{j = 1 \cdots r}
\end{gather*}
generate a group, linear and homogeneous of course. This already follows, incidentally, from the remark on \hyperlink{lie-tg-II-en-S-332}{p.~332}. Thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{19}{1}\textit{If $r^3$ constants}
\[
c_{i\kappa s} \qquad \range{i, \kappa, s = 1 \cdots r}
\]
\textit{satisfy the relations}
\begin{gather}
\left\{
\begin{gathered}
c_{i\kappa s} + c_{\kappa i s} = 0 \\
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0
\end{gathered}
\right. \tag{12} \\
\range{i, \kappa, j, s = 1 \cdots r}, \notag
\end{gather}
\textit{then the linear homogeneous infinitesimal transformations}
\begin{gather*}
B_j f = \sum_{\kappa,\,s}^{1 \cdots r} c_{j\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \\
\range{j = 1 \cdots r}
\end{gather*}
\textit{always generate a group.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\leavevmode \Folio{335}{Chapter 19}{lie-II-later}{\PrintNumber{335}{335}} We will now briefly give a new and, at bottom, simpler proof of some of the results of \hyperlink{lie-tg-II-en-Par-83}{\S~83}:

We consider again the group
\[
(H_1 f), \dots, (H_r f)
\]
in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$. If $x_\kappa' = F_\kappa$, $p_\kappa' = \Phi_\kappa$ are the corresponding finite equations and $\varphi$ is an arbitrary function of $x, p$, then the following formula holds (cf. Vol.~I, p.~74):
\[
\varphi(x_1', \dots, x_n',\, p_1', \dots, p_n') = \varphi(x, p) + \sum_{j=1}^r \lambda_j (H_j \varphi) + \frac{1}{1 \cdot 2} \sum_{i,\,j}^{1 \cdots r} \lambda_i \lambda_j \bigl(H_i(H_j \varphi)\bigr) + \cdots;
\]
in particular,
\hypertarget{lie-tg-II-en-Kap-19-Eq-13}{}
\begin{gather}
H_\kappa(x', p') = H_\kappa(x, p) + \sum_{j=1}^r \lambda_j (H_j H_\kappa) + \frac{1}{1 \cdot 2} \sum_{i,\,j}^{1 \cdots r} \lambda_i \lambda_j \bigl(H_i(H_j H_\kappa)\bigr) + \cdots \tag{13} \\
\range{\kappa = 1 \cdots r}. \notag
\end{gather}
If we write $H_\kappa'$ here in place of $H_\kappa(x', p')$ and also replace the bracket expressions $(H_j H_\kappa)$ by their values as functions of the $H$, we get the finite equations of the group $\Gamma$ considered earlier.

Now, on the other hand, we consider in the variables $H_1, \dots, H_r$ the $r$ infinitesimal transformations
\[
B_j f = |H_j f| = \sum_{\kappa=1}^r |H_j H_\kappa| \frac{\partial f}{\partial H_\kappa} = \sum_{\kappa,\,s}^{1 \cdots r} c_{j\kappa s} H_s \frac{\partial f}{\partial H_\kappa},
\]
together with the most general infinitesimal transformation that can be derived from them,
\[
\sum_{j=1}^r \lambda_j B_j f = Cf.
\]
The finite equations of the corresponding one-term group are given (cf. Vol.~I, p.~74) by the familiar formula
\[
H_\kappa' = H_\kappa + C H_\kappa + \frac{1}{1 \cdot 2} C C H_\kappa + \cdots,
\]
which can also be written as follows:
\[
H_\kappa' = H_\kappa + \sum_{j=1}^r \lambda_j |H_j H_\kappa| + \frac{1}{1 \cdot 2} \sum_{i,\,j}^{1 \cdots r} \lambda_i \lambda_j \bigl|H_i |H_j H_\kappa|\bigr| + \cdots.
\]

Comparing this last formula with formula \hyperlink{lie-tg-II-en-Kap-19-Eq-13}{(13)}, we see at once that the group $\Gamma$ is generated by the $r$ infinitesimal transformations $B_j f$.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{336}{Chapter 20}{lie-II-later}{\PrintNumber{336}{336}}

\LieKapitel{lie-tg-II-en}{20}{Determination of All Groups of Contact Transformations That Have a Given Composition.}{Chapter 20. Determination of All Groups of Contact Transformations That Have a Given Composition.}

If we have a system of $r^3$ constants $c_{i\kappa s}$ satisfying all relations of the form
\hypertarget{lie-tg-II-en-Kap-20-Eq-1}{}
\begin{gather}
\left\{
\begin{gathered}
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0 \\
c_{i\kappa s} + c_{\kappa i s} = 0
\end{gathered}
\right. \tag{1} \\
\range{i, \kappa, j, s = 1 \cdots r} \notag,
\end{gather}
then, as was proved in \hyperlink{lie-tg-II-en-Kap-17}{Chapter~17}, there are always $r$-term transformation groups of composition $c_{i\kappa s}$.

We will now \textit{determine all $r$-term groups of homogeneous contact transformations that have the given composition $c_{i\kappa s}$.}\EDNote{fn94}{336}{*)}{\textsc{Lie}, Theorie der Transformationsgruppen II; Archiv for Mathematik, vol.~I, Christiania 1876.} We do not count two such groups as distinct if they are similar under a homogeneous contact transformation, and we take similarity in the general sense discussed on \hyperlink{lie-tg-II-en-S-313}{p.~313}; so we are not concerned with whether the two groups contain the same number of independent variables or not.

Once we have determined all $r$-term groups of homogeneous contact transformations that have the given composition $c_{i\kappa s}$, we can at once give all groups of contact transformations of that composition in $z$, $x_1$, $x_2, \dots$, $p_1$, $p_2, \dots$ as well. This follows directly from the fact that, by \hyperlink{lie-tg-II-en-S-142}{p.~142}, the infinite group of all homogeneous contact transformations in the $2n + 2$ variables $y_1, \dots, y_{n+1}$, $q_1, \dots, q_{n+1}$ can be put into holoedrically isomorphic correspondence with the infinite group of all contact transformations in the $2n + 1$ variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$.

Finally, in the last section of the chapter we also determine all $r$-term groups of composition $c_{i\kappa s}$ that consist of contact transformations of the special form
\begin{gather*}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \\
\range{i = 1, 2 \cdots }.
\end{gather*}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{85}

In the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, suppose we are given an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous \Folio{337}{Chapter 20}{lie-II-later}{\PrintNumber{337}{337}} contact transformations. Let the composition of this group be $c_{i\kappa s}$; that is, let relations of the form
\hypertarget{lie-tg-II-en-Kap-20-Eq-2}{}
\begin{gather}
(H_i H_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} H_s(x, p) \tag{2} \\
\range{i, \kappa = 1 \cdots r} \notag
\end{gather}
hold. Suppose further that the functions $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ are independent of one another, while $H_{m+1}(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ can be expressed in terms of $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ alone as follows:
\hypertarget{lie-tg-II-en-Kap-20-Eq-3}{}
\begin{gather}
H_{m+j}(x, p) \equiv W_{m+j}\bigl(H_1(x, p), \dots, H_m(x, p)\bigr) \tag{3} \\
\range{j = 1 \cdots r - m}. \notag
\end{gather}

Under these assumptions the equations
\hypertarget{lie-tg-II-en-Kap-20-Eq-4}{}
\begin{equation}
H_{m+j} - W_{m+j}(H_1, \dots, H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{4}
\end{equation}
become identities under the substitution
\hypertarget{lie-tg-II-en-Kap-20-Eq-5}{}
\begin{equation}
H_1 = H_1(x, p), \dots, H_r = H_r(x, p); \tag{5}
\end{equation}
conversely, every relation among $H_1, \dots, H_r$ that becomes an identity under the substitution \hyperlink{lie-tg-II-en-Kap-20-Eq-5}{(5)} is a consequence of equations \hyperlink{lie-tg-II-en-Kap-20-Eq-4}{(4)}. Now the expression
\[
\Bigl(\varphi,\, H_{m+j}(x, p) - W_{m+j}\bigl(H_1(x, p), \dots, H_m(x, p)\bigr)\Bigr)_{xp}
\]
plainly vanishes identically, whatever function of $x, p$ we take for $\varphi$; so, using \hyperlink{lie-tg-II-en-Kap-20-Eq-2}{(2)} and setting $\varphi$ equal in turn to $H_1, \dots, H_m, \dots, H_r$, we see that the equations
\hypertarget{lie-tg-II-en-Kap-20-Eq-6}{}
\begin{gather}
\sum_{s=1}^r c_{i,\, m+j,\, s} H_s - \sum_{\mu=1}^m \frac{\partial W_{m+j}(H_1, \dots, H_m)}{\partial H_\mu} \cdot \sum_{s=1}^r c_{i\mu s} H_s = 0 \tag{6} \\
\range{i = 1 \cdots r;\; j = 1 \cdots r - m} \notag
\end{gather}
are satisfied identically under the substitution \hyperlink{lie-tg-II-en-Kap-20-Eq-5}{(5)}. Consequently, relations \hyperlink{lie-tg-II-en-Kap-20-Eq-6}{(6)} among the quantities $H_1, \dots, H_r$ must be a consequence of relations \hyperlink{lie-tg-II-en-Kap-20-Eq-4}{(4)}. Now if we set, as in \hyperlink{lie-tg-II-en-Kap-19}{Chapter~19}, \hyperlink{lie-tg-II-en-S-332}{p.~332},
\begin{gather*}
B_i f = \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \\
\range{i = 1 \cdots r},
\end{gather*}
equations \hyperlink{lie-tg-II-en-Kap-20-Eq-6}{(6)} can also be written
\hypertarget{lie-tg-II-en-Kap-20-Eq-6p}{}
\begin{gather}
B_i\bigl(H_{m+j} - W_{m+j}(H_1, \dots, H_m)\bigr) = 0 \tag{6$'$} \\
\range{i = 1 \cdots r;\; j = 1 \cdots r - m}; \notag
\end{gather}
so the fact that equations \hyperlink{lie-tg-II-en-Kap-20-Eq-6}{(6)} are a consequence of equations \hyperlink{lie-tg-II-en-Kap-20-Eq-4}{(4)} can be stated simply as follows:

\leavevmode \Folio{338}{Chapter 20}{lie-II-later}{\PrintNumber{338}{338}} The system of equations
\begin{equation}
H_{m+j} - W_{m+j}(H_1, \dots, H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{4}
\end{equation}
in the $r$ variables $H_1, \dots, H_r$ admits the $r$ infinitesimal transformations $B_1 f, \dots, B_r f$ in these variables.

Finally, if we recall that $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ are homogeneous functions of first order in $p_1, \dots, p_n$, we see at once that the $W_{m+j}$ are homogeneous functions of first order in $H_1, \dots, H_m$; it follows that each of the equations $H_{m+j} - W_{m+j} = 0$ admits the infinitesimal transformation
\[
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}
\]
in the variables $H_1, \dots, H_r$. The same is of course true of the whole system \hyperlink{lie-tg-II-en-Kap-20-Eq-4}{(4)}.

We thus have the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{20}{1}\textit{If $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ is an $r$-term group of homogeneous contact transformations in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, if further the composition of this group is determined by the equations}
\[
(H_i H_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} H_s \qquad \range{i, \kappa = 1 \cdots r},
\]
\textit{and if finally the functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ are linked by exactly $r - m$ independent relations, which may, for example, be put in the form}
\begin{equation}
H_{m+j} - W_{m+j}(H_1, \dots, H_m) = 0 \qquad \range{j = 1 \cdots r - m}, \tag{4}
\end{equation}
\textit{then the $r - m$ equations $H_{m+j} - W_{m+j} = 0$ in the $r$ independent variables $H_1, \dots, H_r$ define a system of equations that admits the $r + 1$ infinitesimal transformations}
\begin{gather*}
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}, \\
B_i f = \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \qquad \range{i = 1 \cdots r}
\end{gather*}
\textit{in these variables.}

As we saw in the preceding chapter, $B_1 f, \dots, B_r f$ generate a group dualistic to the adjoint group of $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$. The transformations $B_1 f, \dots, B_r f$, $Bf$ also generate a group together.

\par\Needspace{5\baselineskip}
\Folio{339}{Chapter 20}{lie-II-later}{\PrintNumber{339}{339}}

\LiePar{lie-tg-II-en}{86}

Now let us suppose, conversely, that we are given an arbitrary system of $r^3$ constants $c_{i\kappa s}$ satisfying the familiar conditions
\begin{equation}
\left\{\begin{gathered}
c_{i\kappa s} + c_{\kappa i s} = 0 \\
\sum_{\nu=1}^r (c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu \kappa s}) = 0 \\
\range{i, \kappa, j, s = 1 \cdots r}.
\end{gathered}\right. \tag{1}
\end{equation}

With these $c_{i\kappa s}$ we form, in the variables $H_1, \dots, H_r$, the $r$ infinitesimal transformations
\begin{gather*}
B_i f = \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \\
\range{i = 1 \cdots r},
\end{gather*}
which need not, to be sure, be independent of one another but, by \hyperlink{lie-tg-II-en-Kap-19-Satz-1}{Proposition~1}, \hyperlink{lie-tg-II-en-S-334}{p.~334}, always generate a linear homogeneous group. We then choose any system of equations in the variables $H_1, \dots, H_r$ that admits both $B_1 f, \dots, B_r f$ and the infinitesimal transformation
\[
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}
\]
and that in addition implies no homogeneous linear relation
\[
c_1 H_1 + \cdots + c_r H_r = 0
\]
among $H_1, \dots, H_r$. For simplicity we suppose that the system in question is given already in solved form:
\hypertarget{lie-tg-II-en-Kap-20-Eq-7}{}
\begin{equation}
H_{m+j} - w_{m+j}(H_1, \dots, H_m) = 0 \qquad \range{j = 1 \cdots r - m}. \tag{7}
\end{equation}
Here it is by no means out of the question that the integer $m$ is equal to $r$: this will always happen when the system chosen consists only of the identity $0 = 0$.

Under these assumptions there is always an $r$-term group $H_1(x_1, \dots,\allowbreak{} p_1, \dots), \dots, H_r(x_1, \dots,\allowbreak{} p_1, \dots)$ of homogeneous contact transformations with the given composition $c_{i\kappa s}$ whose characteristic functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ are linked by precisely the $r - m$ relations
\begin{equation}
H_{m+j} - w_{m+j}(H_1, \dots, H_m) = 0 \qquad \range{j = 1 \cdots r - m}, \tag{7}
\end{equation}
and not by any relation independent of them.

\leavevmode \Folio{340}{Chapter 20}{lie-II-later}{\PrintNumber{340}{340}} We will prove this below in full generality, drawing on the arguments of \hyperlink{lie-tg-II-en-Kap-13}{Chapter~13}, though we should mention that the special case $m = r$ was already settled in \hyperlink{lie-tg-II-en-Kap-17}{Chapter~17}.

Let $\alpha$ and $\beta$ each denote any one of the numbers $1, 2, \dots, m$, and set
\[
|H_\alpha H_\beta| = \sum_{\mu=1}^m c_{\alpha\beta\mu} H_\mu + \sum_{j=1}^{r-m} c_{\alpha\beta,\, m+j} w_{m+j}(H_1, \dots, H_m),
\]
which we may also write as
\begin{gather*}
|H_\alpha H_\beta| = \sum_{s=1}^r c_{\alpha\beta s} H_s \\
\range{\alpha, \beta = 1 \cdots m}
\end{gather*}
provided we take $H_{m+1}, \dots, H_r$ to be expressed as functions of $H_1, \dots, H_m$ by the equations $H_{m+j} = w_{m+j}(H_1, \dots, H_m)$. Furthermore, if $F$ and $\Phi$ are two arbitrary functions of $H_1, \dots, H_m$, we define the expression $|F\Phi|$ as before by
\[
|F\Phi| = \sum_{\alpha,\,\beta}^{1 \cdots m} |H_\alpha H_\beta| \frac{\partial F}{\partial H_\alpha} \frac{\partial \Phi}{\partial H_\beta}.
\]

Since the system of equations $H_{m+j} - w_{m+j} = 0$ admits the infinitesimal transformations
\[
B_i f = \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \qquad \range{i = 1 \cdots r},
\]
the equations
\hypertarget{lie-tg-II-en-Kap-20-Eq-8}{}
\begin{gather}
\sum_{s=1}^r c_{i,\, m+j,\, s} H_s - \sum_{\mu=1}^m \frac{\partial w_{m+j}(H_1, \dots, H_m)}{\partial H_\mu} \sum_{s=1}^r c_{i\mu s} H_s = 0 \tag{8} \\
\range{i = 1 \cdots r;\quad j = 1 \cdots r - m} \notag
\end{gather}
become identities under the substitution
\[
H_{m+1} = w_{m+1}(H_1, \dots, H_m), \dots, H_r = w_r(H_1, \dots, H_m).
\]
It follows that the equations
\begin{align*}
|H_\alpha w_{m+j}| &= \sum_{\beta=1}^m |H_\alpha H_\beta| \frac{\partial w_{m+j}}{\partial H_\beta} \\
&= \sum_{\beta=1}^m \frac{\partial w_{m+j}}{\partial H_\beta} \sum_{s=1}^r c_{\alpha\beta s} H_s
\end{align*}
\Folio{341}{Chapter 20}{lie-II-later}{\PrintNumber{341}{341}} can be put in the following form:
\[
|H_\alpha w_{m+j}| = \sum_{s=1}^r c_{\alpha,\, m+j,\, s} H_s.
\]
In the same way we find
\begin{align*}
|w_{m+\kappa} w_{m+j}| &= \sum_{\beta=1}^m |w_{m+\kappa} H_\beta| \frac{\partial w_{m+j}}{\partial H_\beta} \\
&= \sum_{s=1}^r c_{m+\kappa,\, m+j,\, s} H_s;
\end{align*}
thus the formula
\[
|H_i H_\kappa| = \sum_{s=1}^r c_{i\kappa s} H_s
\]
holds for all $i,\allowbreak{} \kappa = 1 \allowbreak{}\cdots r$, as long as we replace $H_{m+1}, \dots, H_r$ throughout by the corresponding $w_{m+1}, \dots, w_r$. If we now recall that the $c_{i\kappa s}$ satisfy the familiar relations \hyperlink{lie-tg-II-en-Kap-20-Eq-1}{(1)}, we see that the equation
\[
||H_i H_\kappa| H_j| + ||H_\kappa H_j| H_i| + ||H_j H_i| H_\kappa| = 0
\]
holds identically, whatever numbers among $1, 2, \dots, r$ we take for $i, \kappa, j$; in particular, it therefore also holds when $i, \kappa, j$ denote any three of the numbers $1, 2, \dots, m$.

Finally, we must stress that the $m^2$ expressions $|H_\alpha H_\beta|$ are homogeneous functions of first order in $H_1, \dots, H_m$; this follows directly from the fact that the system of equations $H_{m+j} - w_{m+j} = 0$ admits the infinitesimal transformation
\[
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}.
\]

From \hyperlink{lie-tg-II-en-Thm-38}{Theorem~38} in \hyperlink{lie-tg-II-en-Kap-13}{Chap.~13}, \hyperlink{lie-tg-II-en-S-248}{p.~248}, we now conclude that, in a suitable number of variables $x_1, \dots$, $p_1, \dots$, there is a homogeneous $m$-term function group, $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$, whose $m$ independent functions $H_\alpha(x, p)$ satisfy the relations
\begin{gather*}
(H_\alpha H_\beta)_{xp} = \sum_{\mu=1}^m c_{\alpha\beta\mu} H_\mu(x, p) + \sum_{j=1}^{r-m} c_{\alpha\beta,\, m+j} w_{m+j}(H_1, \dots, H_m) \\
\range{\alpha, \beta = 1 \cdots m}
\end{gather*}
and are also homogeneous of first order in the $p$. Suppose we have determined such a homogeneous $m$-term function group, $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$. If we then set
\[
w_{m+j}\bigl(H_1(x, p), \dots, H_m(x, p)\bigr) = H_{m+j}(x, p) \qquad \range{j = 1 \cdots r - m},
\]
\Folio{342}{Chapter 20}{lie-II-later}{\PrintNumber{342}{342}} the $H_{m+j}(x, p)$ will plainly be homogeneous of first order in the $p$ as well, and it is also clear that equations \hyperlink{lie-tg-II-en-Kap-20-Eq-8}{(8)} are satisfied identically under the substitution $H_1 = H_1(x,\allowbreak{} p),\allowbreak{} \allowbreak{}\dots, H_r = H_r(x,\allowbreak{} p)$. Hence for $\alpha,\allowbreak{} \beta = 1 \allowbreak{}\cdots m$, $j,\allowbreak{} \kappa = 1 \allowbreak{}\cdots r - m$ we get the relations
\begin{align*}
(H_\alpha H_\beta)_{xp} &= \sum_{s=1}^r c_{\alpha\beta s} H_s(x, p) \\
(H_\alpha H_{m+j})_{xp} &= \sum_{\beta=1}^m (H_\alpha H_\beta)_{xp} \frac{\partial w_{m+j}}{\partial H_\beta} = \sum_{s=1}^r c_{\alpha,\, m+j,\, s} H_s(x, p) \\
(H_{m+\kappa} H_{m+j})_{xp} &= \sum_{\beta=1}^m (H_{m+\kappa} H_\beta)_{xp} \frac{\partial w_{m+j}}{\partial H_\beta} = \sum_{s=1}^r c_{m+\kappa,\, m+j,\, s} H_s(x, p).
\end{align*}
Now there can plainly be no relation among $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ that is independent of the equations
\begin{equation}
H_{m+j} - w_{m+j}(H_1, \dots, H_m) = 0 \qquad \range{j = 1 \cdots r - m}, \tag{7}
\end{equation}
and since by our assumption no homogeneous linear relation $c_1 H_1 + \cdots + c_r H_r = 0$ follows from these last equations, $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ is an $r$-term group of homogeneous contact transformations. This group does indeed have the given composition $c_{i\kappa s}$, and its characteristic functions are indeed linked by precisely the $r - m$ independent relations \hyperlink{lie-tg-II-en-Kap-20-Eq-7}{(7)} that we chose. This proves the assertion made on \hyperlink{lie-tg-II-en-S-339}{p.~339}.

Now let $\mathfrak{H}_1(y_1, \dots,\allowbreak{} q_1, \dots), \dots, \mathfrak{H}_r(y_1, \dots,\allowbreak{} q_1, \dots)$ be any other $r$-term group of homogeneous contact transformations that also has the given composition $c_{i\kappa s}$, and suppose that its characteristic functions $\mathfrak{H}_1(y,\allowbreak{} q), \dots, \mathfrak{H}_r(y,\allowbreak{} q)$ are of the same kind as $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$. That is, first, the relations
\[
(\mathfrak{H}_i \mathfrak{H}_\kappa)_{yq} = \sum_{s=1}^r c_{i\kappa s} \mathfrak{H}_s(y, q) \qquad \range{i, \kappa = 1 \cdots r}
\]
are to hold, and second, $\mathfrak{H}_{m+1}(y,\allowbreak{} q), \dots, \mathfrak{H}_r(y,\allowbreak{} q)$ are to be expressed in terms of the independent functions $\mathfrak{H}_1(y,\allowbreak{} q), \dots, \mathfrak{H}_m(y,\allowbreak{} q)$ in the same way as $H_{m+1}(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ in terms of $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$:
\begin{gather*}
\mathfrak{H}_{m+j}(y, q) \equiv w_{m+j}\bigl(\mathfrak{H}_1(y, q), \dots, \mathfrak{H}_m(y, q)\bigr) \\
\range{j = 1 \cdots r - m}.
\end{gather*}
We do not, however, require the number of variables $y_1, \dots$, $q_1, \dots$ to be exactly the same as the number of $x_1, \dots$, $p_1, \dots$. Under these assumptions, by \hyperlink{lie-tg-II-en-Thm-52}{Theorem~52}, \hyperlink{lie-tg-II-en-S-311}{p.~311}, the two groups $H_1, \dots, H_r$ and \Folio{343}{Chapter 20}{lie-II-later}{\PrintNumber{343}{343}} $\mathfrak{H}_1, \dots, \mathfrak{H}_r$ are similar under a homogeneous contact transformation, taking the word ``similar'' in the broader sense defined on \hyperlink{lie-tg-II-en-S-313}{p.~313}.

So if we know even a single $r$-term group of homogeneous contact transformations whose characteristic functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ satisfy the relations
\[
(H_i H_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} H_s \qquad \range{i, \kappa = 1 \cdots r}
\]
and are linked by exactly $r - m$ independent relations of the form
\[
H_{m+j} = w_{m+j}(H_1, \dots, H_m) \qquad \range{j = 1 \cdots r - m},
\]
then we know all groups of this kind; but from the point of view we take here (cf. \hyperlink{lie-tg-II-en-S-336}{p.~336}), none of these groups is to be counted as distinct from the others.

Let us first bring these results together in a separate proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{20}{2}\textit{If the $r^3$ constants $c_{i\kappa s}$ satisfy the equations}
\begin{equation}
\left\{
\begin{gathered}
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0 \\
c_{i\kappa s} + c_{\kappa i s} = 0
\end{gathered}
\right. \tag{1}
\end{equation}
\textit{and if}
\begin{equation}
H_{m+j} - w_{m+j}(H_1, \dots, H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{7}
\end{equation}
\textit{is any $r - m$-term system of equations that admits the $r + 1$ infinitesimal transformations}
\begin{gather*}
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r} \\
B_i f = \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \qquad \range{i = 1 \cdots r}
\end{gather*}
\textit{in the variables $H_1, \dots, H_r$ but implies no homogeneous linear relation $c_1 H_1 + \cdots + c_r H_r = 0$ among the $H$, then there is always an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations whose characteristic functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ satisfy the relations}
\[
(H_i H_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} H_s(x, p) \qquad \range{i, \kappa = 1 \cdots r}
\]
\textit{and are linked by precisely the relations} \hyperlink{lie-tg-II-en-Kap-20-Eq-7}{(7)}\textit{, while there is no relation among $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$. We find such a} \Folio{344}{Chapter 20}{lie-II-later}{\PrintNumber{344}{344}} \textit{group by determining, in sufficiently many variables $x_1, x_2, \dots$, $p_1, p_2, \dots$, a homogeneous $m$-term function group, $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$, whose $m$ functions $H_1, \dots, H_m$ are homogeneous of first order in the $p$ and satisfy the relations}
\begin{gather*}
(H_\alpha H_\beta)_{xp} = \sum_{\mu=1}^m c_{\alpha\beta\mu} H_\mu + \sum_{j=1}^{r-m} c_{\alpha\beta,\,m+j} w_{m+j}(H_1, \dots, H_m) \\
\range{\alpha, \beta = 1 \cdots m}
\end{gather*}
\textit{identically; the group of homogeneous contact transformations in question then has the form}
\begin{gather*}
H_1(x, p), \dots, H_m(x, p) \\
H_{m+j}(x, p) \equiv w_{m+j}\bigl(H_1(x, p), \dots, H_m(x, p)\bigr) \\
\range{j = 1 \cdots r - m}.
\end{gather*}
\textit{Every other such group of homogeneous contact transformations is similar under a homogeneous contact transformation to the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ found in this way.}

If we want to know the least number of variables $x_1, \dots$, $p_1, \dots$ in which there is an $r$-term group of the kind considered here, we need only determine, following \hyperlink{lie-tg-II-en-S-191}{p.~191}, the number $\pi$ of independent excellent functions that the $m$-term function group, $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$, contains; the smallest possible number of variables is then $m + \pi$. Of course, the number $\pi$ can be found without actually determining the function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{87}

The arguments of the preceding two paragraphs show at once how to proceed to determine \textit{all} $r$-term groups of homogeneous contact transformations that have a given composition $c_{i\kappa s}$.

In \hyperlink{lie-tg-II-en-Par-85}{\S~85} we saw that to every $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ there corresponds a certain system of equations in the variables $H_1, \dots, H_r$ that admits the $r + 1$ infinitesimal transformations $Bf$, $B_1 f, \dots, B_r f$. In \hyperlink{lie-tg-II-en-Par-86}{\S~86} we showed that, conversely, for every system of equations in $H_1, \dots, H_r$ that admits $Bf$, $B_1 f, \dots, B_r f$ and implies no relation of the form
\[
c_1 H_1 + \cdots + c_r H_r = 0,
\]
an $r$-term group of homogeneous contact transformations can be found, and that all groups \Folio{345}{Chapter 20}{lie-II-later}{\PrintNumber{345}{345}} corresponding to the system in question are similar to one another under a homogeneous contact transformation. We thus have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{56}\textit{All $r$-term groups of homogeneous contact transformations that have a given composition $c_{i\kappa s}$ can be found as follows. First form in the variables $H_1, \dots, H_r$ the $r + 1$ infinitesimal transformations}
\begin{gather*}
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}, \\
B_i f = \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \qquad \range{i = 1 \cdots r},
\end{gather*}
\textit{which generate a linear homogeneous transformation group. Then determine all systems of equations in $H_1, \dots, H_r$ that admit $Bf$, $B_1 f, \dots, B_r f$, but exclude all those that imply a homogeneous linear relation $c_1 H_1 + \cdots + c_r H_r = 0$. If}
\[
H_{m+j} = w_{m+j}(H_1, \dots, H_m) \qquad \range{j = 1 \cdots r - m}
\]
\textit{is one of the systems found, follow the rules of \hyperlink{lie-tg-II-en-Kap-20-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-343}{p.~343}, to determine in a suitable number of variables $x_1, \dots$, $p_1, \dots$ an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ whose characteristic functions $H_1, \dots, H_r$ satisfy the relations}
\[
(H_i H_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} H_s \qquad \range{i, \kappa = 1 \cdots r}
\]
\textit{and are linked by the $r - m$ relations $H_{m+j} - w_{m+j} = 0$, while there is no relation among $H_1, \dots, H_m$ alone. All the systems of equations found must be treated in this way. Every $r$-term group of homogeneous contact transformations that has the composition $c_{i\kappa s}$ is then similar under a homogeneous contact transformation to one of the groups so found.}\EDNote{fn95}{345}{*)}{\textsc{Lie}, Archiv for Math. vol.~I, Christiania 1876; Math. Ann. vol.~XVI; Berichte der Kgl. Sächsischen Ges. d. W., February 1888.}

The preceding theorem shows that \textit{all $r$-term groups of homogeneous contact transformations of given composition can in any case be determined by integrating simultaneous systems of ordinary differential equations.}\EDMark{fn95}{*)}

\leavevmode \Folio{346}{Chapter 20}{lie-II-later}{\PrintNumber{346}{346}} First of all, \textit{finding all the systems of equations that admit the infinitesimal transformations $Bf$, $B_1 f, \dots, B_r f$ is an executable operation.} The reason is that the group generated by $Bf$, $B_1 f, \dots, B_r f$ is linear and homogeneous, so its finite transformations can be found by solving algebraic equations; from the finite transformations of this group the invariant systems of equations in question can then be found by elimination, as in Vol.~I, Chap.~14, Theorem~37, p.~226.

On the other hand, by \hyperlink{lie-tg-II-en-Kap-20-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-343}{p.~343}, we still have to find an $m$-term function group, $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$, of a certain kind. But we saw in \hyperlink{lie-tg-II-en-Kap-13}{Chapter~13}, \hyperlink{lie-tg-II-en-S-244}{p.~244} f., that to find it we need only integrate simultaneous systems of ordinary differential equations.

It is quite natural to ask for the smallest number of variables $x_1, \dots$, $p_1, \dots$ in which there is an $r$-term group of homogeneous contact transformations with the composition $c_{i\kappa s}$. To answer this, find for each system of equations that admits the infinitesimal transformations $Bf$, $B_1 f, \dots, B_r f$ the corresponding number $\pi$ defined on \hyperlink{lie-tg-II-en-S-344}{p.~344}. The least of the resulting numbers $m + \pi$ is the number of variables sought. Clearly, there is no need in doing this to know a group of composition $c_{i\kappa s}$.

Since \hyperlink{lie-tg-II-en-Thm-56}{Theorem~56} allows us to find all $r$-term groups of homogeneous contact transformations that have a given composition $c_{i\kappa s}$, we are also, as we pointed out at the beginning of the chapter (on \hyperlink{lie-tg-II-en-S-336}{p.~336}), \textit{able to determine all $r$-term groups of contact transformations in $z$, $x_1, \dots$, $p_1, \dots$ whose composition is the given one.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{88}

The problem of determining all $r$-term groups of homogeneous contact transformations with given composition $c_{i\kappa s}$ led us to another: to find a homogeneous $m$-term function group, $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$, whose functions $H_1, \dots, H_m$ are homogeneous of first order in the $p$ and satisfy the relations
\begin{gather*}
(H_\alpha H_\beta)_{xp} = \sum_{\mu=1}^m c_{\alpha\beta\mu} H_\mu + \sum_{j=1}^{r-m} c_{\alpha\beta,\,m+j} w_{m+j}(H_1, \dots, H_m) = |H_\alpha H_\beta| \\
\range{\alpha, \beta = 1 \cdots m}
\end{gather*}
\Folio{347}{Chapter 20}{lie-II-later}{\PrintNumber{347}{347}} identically. That such a function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ exists followed from the arguments in \hyperlink{lie-tg-II-en-Kap-13}{Chapter~13}, \hyperlink{lie-tg-II-en-Par-63}{\S~63}, which show that there are always $m$ independent functions $X_1, \dots, X_\alpha$, $P_1, \dots, P_\beta$ of $H_1, \dots, H_m$ satisfying the familiar relations
\begin{gather*}
|X_i X_\kappa| = |X_i P_\kappa| = |P_i P_\kappa| = 0, \qquad |P_i X_i| = 1 \\
\sum_{\kappa=1}^m H_\kappa \frac{\partial X_i}{\partial H_\kappa} = 0, \qquad \sum_{\kappa=1}^m H_\kappa \frac{\partial P_i}{\partial H_\kappa} = P_i.
\end{gather*}
The chapter just cited also gave a method for finding $m$ such quantities $X$, $P$, and thus a way to determine a homogeneous function group of the required kind by \textit{integrating ordinary differential equations}.

That method, however, is by no means the simplest way to reach our goal, and so the question arises which method is the simplest. But this question belongs to the theory of differential equations, and we will not go into it at length here. We will concern ourselves in detail only with the excellent functions of the function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ we are seeking; finding them as functions of $H_1, \dots, H_m$ turns out to be particularly simple and, as we will see, requires only executable operations.

Let $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ be any $m$ independent functions that are homogeneous of first order in the $p$ and satisfy the relations
\hypertarget{lie-tg-II-en-Kap-20-Eq-9}{}
\begin{gather}
(H_\alpha H_\beta)_{xp} = \sum_{\mu=1}^m c_{\alpha\beta\mu} H_\mu + \sum_{j=1}^{r-m} c_{\alpha\beta,\,m+j} w_{m+j}(H_1, \dots, H_m) \tag{9} \\
\range{\alpha, \beta = 1 \cdots m} \notag
\end{gather}
identically. We are by no means assuming that these functions $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ are given, but we do know that there are $m$ such functions, and so we can speak of them.

By \hyperlink{lie-tg-II-en-S-189}{p.~189} f., the most general excellent function $U(H_1, \dots, H_m)$ of the homogeneous $m$-term function group, $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$, is the most general joint solution of the $m$ linear partial differential equations
\begin{gather*}
(H_\alpha H_1) \frac{\partial f}{\partial H_1} + \cdots + (H_\alpha H_m) \frac{\partial f}{\partial H_m} = 0 \\
\range{\alpha = 1 \cdots m}
\end{gather*}
in the variables $H_1, \dots, H_m$, and so in our case the most general joint solution of the $m$ equations \Folio{348}{Chapter 20}{lie-II-later}{\PrintNumber{348}{348}}
\hypertarget{lie-tg-II-en-Kap-20-Eq-10}{}
\begin{gather}
\sum_{\beta=1}^m \left\{\sum_{\mu=1}^m c_{\alpha\beta\mu} H_\mu + \sum_{j=1}^{r-m} c_{\alpha\beta,\, m+j} w_{m+j}(H_1, \dots, H_m)\right\} \frac{\partial U}{\partial H_\beta} = 0 \tag{10} \\
\range{\alpha = 1 \cdots m}. \notag
\end{gather}
The independent equations among these form a complete system, and its number of terms gives at once the number of independent excellent functions of the group.

We will show that the joint solutions of equations \hyperlink{lie-tg-II-en-Kap-20-Eq-10}{(10)} can be found by executable operations.

To do so, we interpret $H_1, \dots, H_r$ as the point coordinates of an $r$-times extended space. The points of this space are transformed by the group
\[
B_i f = \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \qquad \range{i = 1 \cdots r}
\]
in such a way that the manifold represented by the equations
\[
H_{m+j} - w_{m+j}(H_1, \dots, H_m) = 0 \qquad \range{j = 1 \cdots r - m}
\]
remains invariant.

The points of this manifold are permuted among themselves by the group $B_1 f, \dots, B_r f$, and by Vol.~I, p.~233, Theorem~40, they are again transformed by a group. If we take $H_1, \dots, H_m$ as the coordinates of the individual points on the manifold
\[
H_{m+j} - w_{m+j} = 0,
\]
the infinitesimal transformations of this new group take the form
\hypertarget{lie-tg-II-en-Kap-20-Eq-11}{}
\begin{gather}
W_\kappa f = \sum_{\beta=1}^m \left\{\sum_{\mu=1}^m c_{\kappa\beta\mu} H_\mu + \sum_{j=1}^{r-m} c_{\kappa\beta,\, m+j} w_{m+j}\right\} \frac{\partial f}{\partial H_\beta} \tag{11} \\
\range{\kappa = 1 \cdots r}. \notag
\end{gather}
But if we bear in mind that the system of equations
\[
H_{m+j} - w_{m+j} = 0
\]
admits the $r$ infinitesimal transformations $B_i f$, so that the equations
\begin{gather*}
B_i\bigl(H_{m+j} - w_{m+j}(H_1, \dots, H_m)\bigr) = 0 \\
\range{i = 1 \cdots r;\; j = 1 \cdots r - m}
\end{gather*}
become identities under the substitution
\[
H_{m+1} = w_{m+1}(H_1, \dots, H_m), \dots, H_r = w_r(H_1, \dots, H_m),
\]
we see that $W_1 f, \dots, W_r f$ are linked by the identities \Folio{349}{Chapter 20}{lie-II-later}{\PrintNumber{349}{349}}
\begin{gather*}
W_{m+j} f \equiv \sum_{\beta=1}^m \frac{\partial w_{m+j}}{\partial H_\beta} \cdot W_\beta f \\
\range{j = 1 \cdots r - m}.
\end{gather*}
It follows that the system of equations \hyperlink{lie-tg-II-en-Kap-20-Eq-10}{(10)} is equivalent to the system of equations $W_1 f = 0,\allowbreak{} \allowbreak{}\dots, W_r f = 0$; in other words, \textit{the joint solutions of equations \hyperlink{lie-tg-II-en-Kap-20-Eq-10}{(10)} are nothing other than the invariants of the group $W_1 f, \dots, W_r f$.}

And these invariants can be found by executable operations. To begin with, the finite equations of the group $B_1 f, \dots, B_r f$ can themselves be written down by executable operations. Once we have found these equations, we can at once write down, by Vol.~I, p.~233, the finite equations of the group $W_1 f, \dots, W_r f$ that transforms the points of the invariant manifold $H_{m+j} - w_{m+j} = 0$. The invariants of the group $W_1 f, \dots, W_r f$ are then found by elimination (Vol.~I, Theorem~35, p.~218).

This proves that the excellent functions of the $m$-term function group, $H_1, \dots, H_m$, can be found by executable operations.

Setting any absolute invariant of the group $W_1 f, \dots, W_r f$ equal to an arbitrary constant gives a family of $\infty^1$ subsidiary domains of the manifold $H_{m+j} - w_{m+j} = 0$. Of course, each one of these subsidiary domains remains invariant under the group $W_1 f, \dots, W_r f$ and at the same time under the group $B_1 f, \dots, B_r f$. So if the manifold $H_{m+j} - w_{m+j} = 0$ is one of those that we called ``the smallest manifolds invariant under the group $B_1 f, \dots, B_r f$'' in Vol.~I, p.~224, the function group $H_1, \dots, H_m$ has no excellent functions at all; such functions occur, rather, if and only if the group $B_1 f, \dots, B_r f$ decomposes the manifold $H_{m+j} - w_{m+j} = 0$ into a continuous family of individually invariant subsidiary domains.

Among the excellent functions of the homogeneous $m$-term function group, $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$, there are in particular functions homogeneous of order zero in the $p$. It is remarkable that these too can be found by executable operations.

Indeed, the excellent functions of order zero of the function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ are those of its excellent functions that are homogeneous of \Folio{350}{Chapter 20}{lie-II-later}{\PrintNumber{350}{350}} degree zero in $H_1, \dots, H_m$, or, what amounts to the same thing, those functions of $H_1, \dots, H_m$ that admit the infinitesimal transformation
\[
Wf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_m \frac{\partial f}{\partial H_m}.
\]
Consequently, they can also be defined as the invariants of the transformation group $W_1 f, \dots, W_r f,\allowbreak{} Wf$; but it is plain that the invariants of this group can be found by executable operations.

If the homogeneous function group $H_1(x,\allowbreak{} p) \cdot\cdot H_m(x,\allowbreak{} p)$ contains exactly $l$ independent excellent functions, then all its excellent functions together form, by \hyperlink{lie-tg-II-en-Kap-11-Satz-4}{Proposition~4}, \hyperlink{lie-tg-II-en-S-218}{p.~218}, a homogeneous $l$-term function group whose functions are pairwise in involution. We will now also show how to put this $l$-term function group into canonical form.

If all the excellent functions of the function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ are of order zero in the $p$, we find\,---\,by executable operations\,---\,$l$ independent ones among them, say
\[
U_1\left(\frac{H_1}{H_m}, \dots, \frac{H_{m-1}}{H_m}\right), \dots, U_l\left(\frac{H_1}{H_m}, \dots, \frac{H_{m-1}}{H_m}\right);
\]
then $U_1, \dots, U_l$ is already a canonical form for our $l$-term function group. In every other case the function group $H_1, \dots, H_m$ has only $l - 1$ independent excellent functions of order zero. We therefore suppose we have found $l - 1$ such functions,
\[
\mathfrak{U}_1\left(\frac{H_1}{H_m}, \dots, \frac{H_{m-1}}{H_m}\right), \dots, \mathfrak{U}_{l-1}\left(\frac{H_1}{H_m}, \dots, \frac{H_{m-1}}{H_m}\right),
\]
and an arbitrary excellent function $U(H_1, \dots, H_m)$ independent of them\,---\,all by executable operations. To put the function group $\mathfrak{U}_1, \dots, \mathfrak{U}_{l-1},\allowbreak{} U$ into canonical form, we still have to find a function $F(\mathfrak{U}_1, \dots, \mathfrak{U}_{l-1},\allowbreak{} U)$ that is homogeneous of first order in the $p$ or, what amounts to the same thing, in $H_1, \dots, H_m$. For this function $F$ we get the differential equation
\[
\sum_{\mu=1}^m H_\mu \frac{\partial F}{\partial H_\mu} = F,
\]
which plainly takes the simple form
\[
\sum_{\mu=1}^m H_\mu \frac{\partial U}{\partial H_\mu} \cdot \frac{\partial F}{\partial U} = F.
\]
\Folio{351}{Chapter 20}{lie-II-later}{\PrintNumber{351}{351}} Here the factor multiplying $\frac{\partial F}{\partial U}$, which certainly does not vanish, can be expressed as a function of $\mathfrak{U}_1, \dots, \mathfrak{U}_{l-1},\allowbreak{} U$, so $F$ itself is found by a quadrature. Once we know $F$, $F\mathfrak{U}_1,\allowbreak{} \allowbreak{}\dots, F\mathfrak{U}_{l-1},\allowbreak{} F$ is a canonical form for the $l$-term function group.

We state the results of this paragraph as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{57}\textit{If the $r^3$ constants $c_{i\kappa s}$ satisfy the equations}
\begin{equation}
\left\{
\begin{gathered}
\sum_{\nu=1}^r \{c_{i\kappa\nu} c_{\nu js} + c_{\kappa j\nu} c_{\nu is} + c_{ji\nu} c_{\nu\kappa s}\} = 0 \\
c_{i\kappa s} + c_{\kappa is} = 0
\end{gathered}
\right. \tag{1}
\end{equation}
\textit{and the system of equations}
\begin{equation}
H_{m+j} - w_{m+j}(H_1, \dots, H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{7}
\end{equation}
\textit{admits the $r + 1$ infinitesimal transformations}
\begin{gather*}
Bf = H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r} \\
B_i f = \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \qquad \range{i = 1 \cdots r},
\end{gather*}
\textit{then in a suitable number of variables $x_1, \dots,\allowbreak{} p_1, \dots$ there are always $m$ independent functions $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ that are homogeneous of first order in the $p$ and satisfy the equations}
\begin{gather}
(H_\alpha H_\beta)_{xp} = \sum_{\mu=1}^m c_{\alpha\beta\mu} H_\mu + \sum_{j=1}^{r-m} c_{\alpha\beta,\, m+j} w_{m+j}(H_1, \dots, H_m) \tag{9} \\
\range{\alpha, \beta = 1 \cdots m} \notag
\end{gather}
\textit{identically. Even before we know $m$ such functions $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$, we can always, by executable operations, express all the excellent functions $U(H_1, \dots, H_m)$ of the homogeneous $m$-term function group determined by $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ in terms of $H_1, \dots, H_m$, including in particular all the excellent functions of order zero of this function group. If we want to put the homogeneous function group formed by the excellent functions of the function group $H_1(x,\allowbreak{} p), \dots, H_m(x,\allowbreak{} p)$ into canonical form, we need, apart from executable operations, at most one quadrature.}

\leavevmode \Folio{352}{Chapter 20}{lie-II-later}{\PrintNumber{352}{352}} Let us also state the following proposition, which is contained in the theorem just stated.

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{20}{3}\textit{If we are given, in the $2n$ variables $x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n$, an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations, then by executable operations we can always find all the excellent functions and all the excellent functions of order zero of the homogeneous function group determined by the independent functions among $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$. To put the homogeneous function group formed by all these excellent functions into canonical form, we need, apart from executable operations, at most one quadrature.}

\begin{kleindruck}

In what precedes we expressed the excellent functions of our unknown function group $H_1, \dots, H_m$ as functions of $H_1, \dots, H_m$ by a single quadrature that is not even always needed. To find $m$ independent functions $X_1, \dots, X_\alpha,\allowbreak{} P_1, \dots, P_\beta$ of $H_1, \dots, H_m$ that satisfy the familiar relations
\hypertarget{lie-tg-II-en-Kap-20-Eq-A}{}
\begin{equation}
\left\{
\begin{gathered}
|P_i X_i| = 1, \quad |X_i X_\kappa| = |X_i P_\kappa| = |P_i P_\kappa| = 0 \qquad \range{i \neq \kappa} \\
\sum_{\kappa=1}^m H_\kappa \frac{\partial X_i}{\partial H_\kappa} = 0, \quad \sum_{\kappa=1}^m H_\kappa \frac{\partial P_i}{\partial H_\kappa} = P_i,
\end{gathered}
\right. \tag{A}
\end{equation}
certain integrations are needed. We will indicate, though without a detailed justification, the simplest way to find them; for simplicity we confine ourselves to the case in which all the excellent functions of our function group are of order zero in the $H_\kappa$.

Let
\[
N_1 = \mathsf{N}_1(H_1, \dots, H_m), \dots, N_\nu = \mathsf{N}_\nu(H_1, \dots, H_m)
\]
be the excellent functions of our group that we have already found. If now $m = 2\mu + \nu$ and accordingly $X_1, \dots, X_\mu, \dots, X_{\mu+\nu},\allowbreak{} P_1, \dots, P_\mu$ is the standard form of our homogeneous function group, we set
\[
X_{\mu+1} = N_1, \dots, X_{\mu+\nu} = N_\nu
\]
and take any function independent of $N_1, \dots, N_\nu$ and of order zero in $H_1, \dots, H_m$ as $X_1$. We then form the two linear partial differential equations
\[
|X_1 f| = 0, \quad \sum_{\kappa=1}^m H_\kappa \frac{\partial f}{\partial H_\kappa} = 0,
\]
which plainly have joint solutions, and choose a solution independent of $N_1, \dots, N_\nu$ and $X_1$ as $X_2$. Next we choose a solution, independent of $N_1, \dots, N_\nu,\allowbreak{} X_1$ and $X_2$, of the equations
\[
|X_1 f| = 0, \quad |X_2 f| = 0, \quad \sum_{\kappa=1}^m H_\kappa \frac{\partial f}{\partial H_\kappa} = 0
\]

\end{kleindruck}

\leavevmode \Folio{353}{Chapter 20}{lie-II-later}{\PrintNumber{353}{353}} as $X_3$, and so on. We find in this way, one after another, exactly $\mu$ functions of order zero, $X_1,\allowbreak{} X_2, \dots, X_\mu$, of $H_1, \dots, H_m$, which together with $X_{\mu+1}, \dots, X_{\mu+\nu}$ form a $(\mu + \nu)$-term involution system.

We then look for $\mu$ functions $P_1, \dots, P_\mu$ of $H_1, \dots, H_m$ that satisfy the equations
\begin{gather*}
|X_\kappa P_i| = 0, \quad |P_i X_i| = 1, \quad \sum_{s=1}^m H_s \frac{\partial P_i}{\partial H_s} = P_i \\
\range{\kappa \neq i, \quad i = 1, 2 \cdots \mu, \quad \kappa = 1 \cdots \mu + \nu}.
\end{gather*}
It turns out that, for each $i$, these equations have a single joint solution $P_i$, which is found without integration, and that all the $|P_i P_\kappa|$ vanish identically as well.

We have now found $2\mu + \nu$ independent functions $X_1, \dots, X_{\mu+\nu}$, $P_1, \dots, P_\mu$ of $H_1, \dots, H_m$ that satisfy relations \hyperlink{lie-tg-II-en-Kap-20-Eq-A}{(A)}. If we then express the $H_\kappa$ as functions of the $X$ and $P$,
\[
H_\kappa = V_\kappa(X_1, \dots, X_{\mu+\nu}, P_1, \dots, P_\mu),
\]
the $m$ functions
\[
H_\kappa = V_\kappa(x_1, \dots, x_{\mu+\nu}, p_1, \dots, p_\mu)
\]
in the variables $x_1, \dots, x_{\mu+\nu}$, $p_1, \dots, p_{\mu+\nu}$ determine a function group of the required kind.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{89}

To illustrate the preceding arguments with an example, let us determine all three-term groups $H_1(x,\allowbreak{} p),\allowbreak{} H_2(x,\allowbreak{} p),\allowbreak{} H_3(x,\allowbreak{} p)$ of homogeneous contact transformations that are equally composed with the general projective group
\[
X_1 f = \frac{df}{dx}, \quad X_2 f = x \frac{df}{dx}, \quad X_3 f = x^2 \frac{df}{dx}
\]
of the once-extended manifold.

We require
\[
(H_1 H_2)_{xp} = H_1, \quad (H_1 H_3)_{xp} = 2H_2, \quad (H_2 H_3)_{xp} = H_3,
\]
so we get
\begin{align*}
B_1 f &= H_1 \frac{\partial f}{\partial H_2} + 2H_2 \frac{\partial f}{\partial H_3} \\
B_2 f &= -H_1 \frac{\partial f}{\partial H_1} + H_3 \frac{\partial f}{\partial H_3} \\
B_3 f &= -2H_2 \frac{\partial f}{\partial H_1} - H_3 \frac{\partial f}{\partial H_2},
\end{align*}
to which we add
\[
Bf = H_1 \frac{\partial f}{\partial H_1} + H_2 \frac{\partial f}{\partial H_2} + H_3 \frac{\partial f}{\partial H_3}.
\]

\leavevmode \Folio{354}{Chapter 20}{lie-II-later}{\PrintNumber{354}{354}} By forming all the $3 \times 3$ and $2 \times 2$ determinants of the matrix
\[
\begin{vmatrix}
0 & H_1 & 2H_2 \\
-H_1 & 0 & H_3 \\
-2H_2 & -H_3 & 0 \\
H_1 & H_2 & H_3
\end{vmatrix},
\]
we readily see that $H_1 H_3 - H_2^2 = 0$ is the only system of equations invariant under the group $B_1 f,\allowbreak{} B_2 f,\allowbreak{} B_3 f,\allowbreak{} Bf$ that contains no equation linear in the $H$. So we must distinguish two cases, and in each it is enough to give \textit{one} corresponding group; all the others are then similar to this one under a homogeneous contact transformation.

In the first case there are no relations at all among $H_1, H_2, H_3$. To find the excellent functions of the function group $H_1, H_2, H_3$, we must therefore interpret $H_1, H_2, H_3$ as point coordinates in thrice-extended space and see whether the group $B_1 f, B_2 f, B_3 f$ decomposes this space into a continuous family of individually invariant manifolds. We find that each of the $\infty^1$ surfaces of second degree $H_1 H_3 - H_2^2 = \mathrm{const.}$ remains invariant under the group $B_1 f, B_2 f, B_3 f$, but that these surfaces do not break up into continuous families of invariant subsidiary domains. It follows that the most general excellent function of the function group $H_1, H_2, H_3$ is an arbitrary function of $H_1 H_3 - H_2^2$. A canonical form for the homogeneous function group formed by these excellent functions is the function of first order $\sqrt{H_1 H_3 - H_2^2}$. The following can serve as a representative of the groups of homogeneous contact transformations in this case:
\[
H_1 = p_1 + p_2, \quad H_2 = x_1 p_1 + x_2 p_2, \quad H_3 = x_1^2 p_1 + x_2^2 p_2;
\]
plainly no such group exists in fewer than four variables $x_1, \dots,\allowbreak{} p_1, \dots$.

The second case is characterized by the equation $H_1 H_3 - H_2^2 = 0$, which represents a cone of second degree invariant under the group $B_i f, Bf$. The corresponding function group $H_1, H_2$ is two-term and has no excellent functions. We see the latter either from the relation $(H_1 H_2) = H_1$ or from the fact that the cone is not split into a continuous family of invariant subsidiary domains by the group $B_1 f, B_2 f, B_3 f$. All groups that \Folio{355}{Chapter 20}{lie-II-later}{\PrintNumber{355}{355}} belong to this case are similar under a homogeneous contact transformation to the group
\[
H_1 = p_1, \quad H_2 = x_1 p_1, \quad H_3 = x_1^2 p_1.
\]

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{90}

The results of \hyperlink{lie-tg-II-en-Par-86}{\S\S~86}, 87 are incomplete in one respect and still need to be supplemented. We have indeed shown how to find all groups of homogeneous contact transformations that have a given composition $c_{i\kappa s}$. But so far we know only the following:

\textit{First.} To each system of equations in $H_1, \dots, H_r$ that remains invariant under the group $B_1 f, \dots, B_r f,\allowbreak{} Bf$ and yields no linear relation among the $H$, there correspond certain $r$-term groups of homogeneous contact transformations that have the composition $c_{i\kappa s}$ and are similar to one another under a homogeneous contact transformation. \textit{Second.} If we have written down \textit{one} corresponding group for each of the systems of equations in question, then every $r$-term group of homogeneous contact transformations that has the composition $c_{i\kappa s}$ is similar under a homogeneous contact transformation to one of the groups found.

What we do not yet know, on the other hand, is when two distinct systems among those systems of equations also give two groups that we count as distinct, that is, two groups that are not similar under a homogeneous contact transformation, with the word ``similar'' taken in the broader sense defined on \hyperlink{lie-tg-II-en-S-313}{p.~313}. We must therefore still state the conditions under which two different systems of equations in the $H$ lead to two groups similar to each other. This is what we will now do, but we may assume that the two systems of equations contain one and the same number of independent equations: if they did not, they would certainly give two groups that are not similar to each other.

As before, let
\begin{equation}
H_{m+j} - w_{m+j}(H_1, \dots, H_m) = 0 \qquad \range{j = 1 \cdots r - m} \tag{7}
\end{equation}
be a system of equations that admits the group \Folio{356}{Chapter 20}{lie-II-later}{\PrintNumber{356}{356}}
\begin{align*}
Bf &= H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r} \\
B_i f &= \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \qquad \range{i = 1 \cdots r}
\end{align*}
and implies no homogeneous linear relation among the $H$. Let
\[
H_1(x_1, \dots, p_1, \dots), \dots, H_r(x_1, \dots, p_1, \dots)
\]
be a corresponding $r$-term group of homogeneous contact transformations, where the functions $H_\kappa(x, p)$ satisfy the relations
\hypertarget{lie-tg-II-en-Kap-20-Eq-12}{}
\begin{equation}
(H_i H_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} H_s \qquad \range{i, \kappa = 1 \cdots r}. \tag{12}
\end{equation}

On the other hand, let
\hypertarget{lie-tg-II-en-Kap-20-Eq-7p}{}
\begin{equation}
\mathfrak{H}_{\alpha_{m+j}} = \mathfrak{w}_{m+j}(\mathfrak{H}_{\alpha_1}, \dots, \mathfrak{H}_{\alpha_m}) \qquad \range{j = 1 \cdots r - m} \tag{7$'$}
\end{equation}
be a system of equations in $\mathfrak{H}_1, \dots, \mathfrak{H}_r$ that admits the group
\begin{align*}
\mathfrak{B}f &= \mathfrak{H}_1 \frac{\partial f}{\partial \mathfrak{H}_1} + \cdots + \mathfrak{H}_r \frac{\partial f}{\partial \mathfrak{H}_r} \\
\mathfrak{B}_i f &= \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} \mathfrak{H}_s \frac{\partial f}{\partial \mathfrak{H}_\kappa} \qquad \range{i = 1 \cdots r}.
\end{align*}
Let
\[
\mathfrak{H}_1(y_1, \dots, q_1, \dots), \dots, \mathfrak{H}_r(y_1, \dots, q_1, \dots)
\]
be a corresponding $r$-term group of homogeneous contact transformations, where the $\mathfrak{H}_\kappa(y,\allowbreak{} q)$ satisfy the relations
\hypertarget{lie-tg-II-en-Kap-20-Eq-12p}{}
\begin{equation}
(\mathfrak{H}_i \mathfrak{H}_\kappa)_{yq} = \sum_{s=1}^r c_{i\kappa s} \mathfrak{H}_s \qquad \range{i, \kappa = 1 \cdots r}. \tag{12$'$}
\end{equation}

If two such groups of contact transformations $H_1, \dots, H_r$ and $\mathfrak{H}_1, \dots, \mathfrak{H}_r$ are already known, it is easy to decide whether they are similar under a homogeneous contact transformation in the sense of \hyperlink{lie-tg-II-en-S-313}{p.~313}.

Indeed, we may assume without loss of generality that there are as many $y, q$ as $x, p$. If, for example, there were fewer $y, q$ than $x, p$, we could, as on \hyperlink{lie-tg-II-en-S-313}{p.~313}, add to the $y, q$ certain new variables $y, q$ that are not transformed by the group $\mathfrak{H}_1(y,\allowbreak{} q), \dots, \mathfrak{H}_r(y,\allowbreak{} q)$. Let us therefore assume that the number of the $x, p$ and the number of the $y, q$ are both $2n$.

\leavevmode \Folio{357}{Chapter 20}{lie-II-later}{\PrintNumber{357}{357}} Now for the two groups $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ and $\mathfrak{H}_1(y,\allowbreak{} q), \dots, \mathfrak{H}_r(y,\allowbreak{} q)$ to be similar to each other, it is necessary and sufficient, by \hyperlink{lie-tg-II-en-Thm-51}{Theorem~51}, \hyperlink{lie-tg-II-en-S-309}{p.~309}, that there be a homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-20-Eq-13}{}
\begin{equation}
y_i = Y_i(x, p), \quad q_i = Q_i(x, p) \qquad \range{i = 1 \cdots n} \tag{13}
\end{equation}
under which each $\mathfrak{H}_i(y, q)$ takes the form
\hypertarget{lie-tg-II-en-Kap-20-Eq-14}{}
\begin{equation}
\mathfrak{H}_i(y, q) = \sum_{j=1}^r g_{ij} H_j(x, p) \qquad \range{i = 1 \cdots r}; \tag{14}
\end{equation}
here the $g_{ij}$ are constants whose determinant does not vanish. If there is such a transformation, the $r$ infinitesimal transformations
\[
\overline{H}_i(x, p) = \sum_{j=1}^r g_{ij} H_j(x, p) \qquad \range{i = 1 \cdots r}
\]
satisfy the relations
\hypertarget{lie-tg-II-en-Kap-20-Eq-A-2}{}
\begin{equation}
(\overline{H}_i \overline{H}_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} \overline{H}_s, \tag{A}
\end{equation}
while the system of equations
\[
\overline{H}_{\alpha_{m+j}} = \mathfrak{w}_{m+j}\left(\overline{H}_{\alpha_1}, \dots, \overline{H}_{\alpha_m}\right) \qquad \range{j = 1 \cdots r - m}
\]
becomes equivalent to the system of equations $H_{m+j} = w_{m+j}(H_1, \dots, H_m)$. Conversely, if it is possible to find $r^2$ constants $g_{ij}$ of nonvanishing determinant such that equations \hyperlink{lie-tg-II-en-Kap-20-Eq-A-2}{(A)} hold while the system of equations $\overline{H}_{\alpha_{m+j}} = \mathfrak{w}_{m+j}$ becomes equivalent to the system of equations $H_{m+j} = w_{m+j}$, then (\hyperlink{lie-tg-II-en-Thm-52}{Theorem~52}, \hyperlink{lie-tg-II-en-S-311}{p.~311}) there is certainly a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-20-Eq-13}{(13)} that brings each $\mathfrak{H}_i(y, q)$ into the form $\sum_{j}  g_{ij} H_j(x,\allowbreak{} p)$.

So if we already know two groups of homogeneous contact transformations $H_1, \dots, H_r$ and $\mathfrak{H}_1, \dots, \mathfrak{H}_r$ that correspond to systems \hyperlink{lie-tg-II-en-Kap-20-Eq-7}{(7)} and \hyperlink{lie-tg-II-en-Kap-20-Eq-7p}{$(7')$} in the way we have explained, then we can settle at once, by the arguments of the chapter before last, whether these two systems of equations give similar groups.

Here, however, we take it that we know only the two systems of equations \hyperlink{lie-tg-II-en-Kap-20-Eq-7}{(7)} and \hyperlink{lie-tg-II-en-Kap-20-Eq-7p}{$(7')$}, and we want to know whether the corresponding, still unknown groups of contact transformations, which we continue to denote by $H_1, \dots, H_r$ and $\mathfrak{H}_1, \dots, \mathfrak{H}_r$, are similar under a homogeneous contact transformation or not.

\leavevmode \Folio{358}{Chapter 20}{lie-II-later}{\PrintNumber{358}{358}} If there is a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-20-Eq-13}{(13)} that brings each $\mathfrak{H}_i(y, q)$ into the form $\sum_{j}  g_{ij} H_j(x,\allowbreak{} p)$, then we have the identity
\hypertarget{lie-tg-II-en-Kap-20-Eq-15}{}
\begin{equation}
\mathfrak{H}_i(Y, Q) \equiv \sum_{j=1}^r g_{ij} H_j(x, p) \range{i = 1 \cdots r}. \tag{15}
\end{equation}
If we substitute these values into equations \hyperlink{lie-tg-II-en-Kap-20-Eq-12p}{$(12')$}, bearing in mind that $(\mathfrak{H}_i \mathfrak{H}_\kappa)_{xp} = (\mathfrak{H}_i \mathfrak{H}_\kappa)_{yq}$ (cf. \hyperlink{lie-tg-II-en-S-131}{p.~131}), then \hyperlink{lie-tg-II-en-Kap-20-Eq-12}{(12)} shows that the equations
\begin{gather*}
\sum_{j,\,\pi}^{1 \cdots r} g_{ij} g_{\kappa\pi} \sum_{s=1}^r c_{j\pi s} H_s(x, p) = \sum_{\tau=1}^r c_{i\kappa\tau} \sum_{s=1}^r g_{\tau s} H_s(x, p) \\
\range{i, \kappa = 1 \cdots r}
\end{gather*}
hold identically. Since $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ are not linked by any linear relation, these equations in turn decompose into the following:
\hypertarget{lie-tg-II-en-Kap-20-Eq-16}{}
\begin{gather}
\sum_{j,\,\pi}^{1 \cdots r} g_{ij} g_{\kappa\pi} c_{j\pi s} = \sum_{\tau=1}^r c_{i\kappa\tau} g_{\tau s} \tag{16} \\
\range{i, \kappa, s = 1 \cdots r}. \notag
\end{gather}
If, on the other hand, we substitute the values \hyperlink{lie-tg-II-en-Kap-20-Eq-15}{(15)} of the $\mathfrak{H}_i(Y, Q)$ into equations \hyperlink{lie-tg-II-en-Kap-20-Eq-7p}{$(7')$}, which are satisfied identically by the $\mathfrak{H}_i(y, q)$ and hence also by the $\mathfrak{H}_i(Y, Q)$, we get $r - m$ independent equations among the $H$ that are satisfied identically by the functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$. But this system of $r - m$ independent equations must plainly be equivalent to the system
\begin{equation}
H_{m+j} - w_{m+j}(H_1, \dots, H_m) = 0 \range{j = 1 \cdots r - m}, \tag{7}
\end{equation}
for $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ are not linked by any relation independent of equations \hyperlink{lie-tg-II-en-Kap-20-Eq-7}{(7)}.

If, then, there is to be a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-20-Eq-13}{(13)} of the kind described, the following is certainly necessary: \textit{It must be possible to find $r^2$ constants $g_{ij}$ of nonvanishing determinant that, first, satisfy equations} \hyperlink{lie-tg-II-en-Kap-20-Eq-16}{(16)} \textit{identically and, second, are such that the system of equations} \hyperlink{lie-tg-II-en-Kap-20-Eq-7p}{$(7')$} \textit{becomes, under the substitution}
\[
\mathfrak{H}_i = \sum_{j=1}^r g_{ij} H_j \range{i = 1 \cdots r},
\]
\textit{a system of equations equivalent to system} \hyperlink{lie-tg-II-en-Kap-20-Eq-7}{(7)}.

But the necessary conditions we have found are also sufficient. For if there are $r^2$ constants $g_{ij}$ with the \Folio{359}{Chapter 20}{lie-II-later}{\PrintNumber{359}{359}} stated properties, the $r$ characteristic functions
\[
\overline{H}_i(x, p) = \sum_{j=1}^r g_{ij} H_j(x, p) \range{i = 1 \cdots r}
\]
plainly satisfy the relations
\[
(\overline{H}_i \overline{H}_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} \overline{H}_s(x, p) \range{i, \kappa = 1 \cdots r}
\]
and are in addition linked by precisely the $r - m$ independent relations
\[
\overline{H}_{\alpha_{m+j}} = \mathfrak{w}_{m+j}(\overline{H}_{\alpha_1}, \dots, \overline{H}_{\alpha_m}) \range{j = 1 \cdots r - m}.
\]
Hence by \hyperlink{lie-tg-II-en-Thm-52}{Theorem~52}, \hyperlink{lie-tg-II-en-S-311}{p.~311}, there is certainly a homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-20-Eq-13}{(13)} that transfers $\overline{H}_1(x,\allowbreak{} p), \dots, \overline{H}_r(x,\allowbreak{} p)$ to the corresponding $\mathfrak{H}_1(y,\allowbreak{} q), \dots, \mathfrak{H}_r(y,\allowbreak{} q)$, and this contact transformation meets all the requirements.

Let us first sum up our results once more; for convenience we use the two symbols
\hypertarget{lie-tg-II-en-Kap-20-Eq-17}{}
\begin{equation}
\left\{
\begin{aligned}
\sum_{i,\,\kappa}^{1 \cdots r} \frac{\partial \varphi(H_1, \dots, H_r)}{\partial H_i} \cdot \frac{\partial \chi(H_1, \dots, H_r)}{\partial H_\kappa} \cdot \sum_{s=1}^r c_{i\kappa s} H_s &= |\varphi\chi|_H \\
\sum_{i,\,\kappa}^{1 \cdots r} \frac{\partial U(\mathfrak{H}_1, \dots, \mathfrak{H}_r)}{\partial \mathfrak{H}_i} \cdot \frac{\partial V(\mathfrak{H}_1, \dots, \mathfrak{H}_r)}{\partial \mathfrak{H}_\kappa} \cdot \sum_{s=1}^r c_{i\kappa s} \mathfrak{H}_s &= |UV|_\mathfrak{H}.
\end{aligned}
\right. \tag{17}
\end{equation}
Then we can say:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{20}{4}\textit{Suppose we have two $r - m$-term systems of equations in the variables $H_1, \dots, H_r$:}
\[
H_{m+j} = w_{m+j}(H_1, \dots, H_m) \range{j = 1 \cdots r - m}
\]
\textit{and}
\[
H_{\alpha_{m+j}} = \mathfrak{w}_{m+j}(H_{\alpha_1}, \dots, H_{\alpha_m}) \range{j = 1 \cdots r - m}.
\]
\textit{If both admit the group $Bf$, $B_1 f, \dots, B_r f$ and neither implies a homogeneous linear relation among $H_1, \dots, H_r$, they give $r$-term groups of homogeneous contact transformations of composition $c_{i\kappa s}$ that are similar to one another under a homogeneous contact transformation if and only if we can give $r^2$ constants $g_{ij}$ of nonvanishing determinant with the following properties. First, the $r$ expressions}
\[
\mathfrak{H}_i = \sum_{j=1}^r g_{ij} H_j \range{i = 1 \cdots r}
\]
\Folio{360}{Chapter 20}{lie-II-later}{\PrintNumber{360}{360}} \textit{must satisfy the symbolic equations}
\hypertarget{lie-tg-II-en-Kap-20-Eq-18}{}
\begin{equation}
|\mathfrak{H}_i \mathfrak{H}_\kappa|_H = |\mathfrak{H}_i \mathfrak{H}_\kappa|_\mathfrak{H} \range{i, \kappa = 1 \cdots r} \tag{18}
\end{equation}
\textit{or, written out in full, the equations}
\hypertarget{lie-tg-II-en-Kap-20-Eq-19}{}
\begin{gather}
\sum_{j,\,\pi}^{1 \cdots r} g_{ij} g_{\kappa\pi} \sum_{s=1}^r c_{j\pi s} H_s = \sum_{\tau=1}^r c_{i\kappa\tau} \sum_{s=1}^r g_{\tau s} H_s \tag{19} \\
\range{i, \kappa = 1 \cdots r} \notag
\end{gather}
\textit{identically for all values of the $H$; and second, the system of equations}
\[
\mathfrak{H}_{\alpha_{m+j}} = \mathfrak{w}_{m+j}(\mathfrak{H}_{\alpha_1}, \dots, \mathfrak{H}_{\alpha_m}) \range{j = 1 \cdots r - m}
\]
\textit{must become equivalent, under the substitution}
\[
\mathfrak{H}_i = \sum_{j=1}^r g_{ij} H_j \range{i = 1 \cdots r},
\]
\textit{to the system $H_{m+j} = w_{m+j}(H_1, \dots, H_m)$.}

Let us now recast the criterion stated in the preceding proposition a little.

If the symbolic equations
\begin{equation}
|\mathfrak{H}_i \mathfrak{H}_\kappa|_H = |\mathfrak{H}_i \mathfrak{H}_\kappa|_\mathfrak{H} \range{i, \kappa = 1 \cdots r} \tag{18}
\end{equation}
hold identically for all values of $H_1, \dots, H_r$, then we also have the identity
\hypertarget{lie-tg-II-en-Kap-20-Eq-20}{}
\begin{equation}
|\varphi f|_H = |\varphi f|_\mathfrak{H}, \tag{20}
\end{equation}
whatever functions of $H_1, \dots, H_r$ we take for $\varphi$ and $f$. Conversely, it is clear that if \hyperlink{lie-tg-II-en-Kap-20-Eq-20}{(20)} holds, equations \hyperlink{lie-tg-II-en-Kap-20-Eq-18}{(18)} hold too, so that the single equation \hyperlink{lie-tg-II-en-Kap-20-Eq-20}{(20)} is equivalent to system \hyperlink{lie-tg-II-en-Kap-20-Eq-18}{(18)}. In particular, the $r$ symbolic equations
\hypertarget{lie-tg-II-en-Kap-20-Eq-21}{}
\begin{equation}
|\mathfrak{H}_i f|_H = |\mathfrak{H}_i f|_\mathfrak{H} \range{i = 1 \cdots r} \tag{21}
\end{equation}
now hold as well, and taken together they too are equivalent to the full set of equations \hyperlink{lie-tg-II-en-Kap-20-Eq-18}{(18)}. Using the symbols
\begin{align*}
B_i f &= \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} = |H_i f|_H \\
\mathfrak{B}_i f &= \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} \mathfrak{H}_s \frac{\partial f}{\partial \mathfrak{H}_\kappa} = |\mathfrak{H}_i f|_\mathfrak{H}, \Sic{2-K102} \end{align*}
however, we can write equations \hyperlink{lie-tg-II-en-Kap-20-Eq-21}{(21)} as follows:
\hypertarget{lie-tg-II-en-Kap-20-Eq-22}{}
\begin{equation}
\sum_{j=1}^r g_{ij} B_j f = \mathfrak{B}_i f \range{i = 1 \cdots r}. \tag{22}
\end{equation}

\leavevmode \Folio{361}{Chapter 20}{lie-II-later}{\PrintNumber{361}{361}} So we have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{58}\textit{If the $r^3$ constants $c_{i\kappa s}$ satisfy the equations}
\begin{equation}
\left\{
\begin{gathered}
\sum_{\nu=1}^r \{ c_{i\kappa\nu} c_{\nu j s} + c_{\kappa j \nu} c_{\nu i s} + c_{j i \nu} c_{\nu\kappa s} \} = 0 \\
c_{i\kappa s} + c_{\kappa i s} = 0 \\
\range{i, \kappa, j, s = 1 \cdots r}
\end{gathered}
\right. \tag{1}
\end{equation}
\textit{and if the two systems of equations}
\[
H_{m+j} - w_{m+j}(H_1, \dots, H_m) = 0 \range{j = 1 \cdots r - m}
\]
\textit{and}
\[
H_{\alpha_{m+j}} - \mathfrak{w}_{m+j}(H_{\alpha_1}, \dots, H_{\alpha_m}) = 0 \range{j = 1 \cdots r - m},
\]
\textit{neither of which implies a homogeneous linear relation among $H_1, \dots, H_r$, admit the $r + 1$ infinitesimal transformations}
\begin{align*}
Bf &= H_1 \frac{\partial f}{\partial H_1} + \cdots + H_r \frac{\partial f}{\partial H_r}, \\
B_i f &= \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} H_s \frac{\partial f}{\partial H_\kappa} \range{i = 1 \cdots r},
\end{align*}
\textit{then certain $r$-term groups of homogeneous contact transformations of composition $c_{i\kappa s}$ correspond to each of these two systems of equations. Now the groups that correspond to one of the systems are similar under a homogeneous contact transformation to those that correspond to the other}\EDNote{fn96}{361}{*)}{Cf. \textsc{Lie}, Berichte der Kgl. Sächsischen Ges. d. W., February 1888.}\textit{ if and only if there is a linear homogeneous transformation of the form}
\hypertarget{lie-tg-II-en-Kap-20-Eq-23}{}
\begin{equation}
\mathfrak{H}_i = \sum_{j=1}^r g_{ij} H_j \range{i = 1 \cdots r} \tag{23}
\end{equation}
\textit{that transfers one system of equations to the other and moreover gives}
\hypertarget{lie-tg-II-en-Kap-20-Eq-22a}{}
\begin{gather}
\sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} \mathfrak{H}_s \frac{\partial f}{\partial \mathfrak{H}_\kappa} = \mathfrak{B}_i f = \sum_{j=1}^r g_{ij} B_j f \tag{22a} \\
\range{i = 1 \cdots r}. \notag
\end{gather}

Thus, to decide whether the two systems of equations \hyperlink{lie-tg-II-en-Kap-20-Eq-7}{(7)} and \hyperlink{lie-tg-II-en-Kap-20-Eq-7p}{$(7')$} lead to groups that are similar to each other, we must first determine all transformations
\begin{equation}
\mathfrak{H}_i = \sum_{j=1}^r g_{ij} H_j \range{i = 1 \cdots r} \tag{23}
\end{equation}
\Folio{362}{Chapter 20}{lie-II-later}{\PrintNumber{362}{362}} that satisfy equations \hyperlink{lie-tg-II-en-Kap-20-Eq-22a}{(22a)}, and then see whether among the transformations found there is one that transfers the system of equations $H_{m+j} - w_{m+j} = 0$ to the system $\mathfrak{H}_{\alpha_{m+j}} - \mathfrak{w}_{m+j} = 0$. To find all transformations \hyperlink{lie-tg-II-en-Kap-20-Eq-23}{(23)} that satisfy equations \hyperlink{lie-tg-II-en-Kap-20-Eq-22a}{(22a)}, we first determine all transformations \hyperlink{lie-tg-II-en-Kap-20-Eq-23}{(23)} \textit{that leave the group $B_1 f, \dots, B_r f$ invariant}, and then single out those that leave the group $B_1 f, \dots, B_r f$ invariant in such a way that equations \hyperlink{lie-tg-II-en-Kap-20-Eq-22a}{(22a)} are satisfied. These last transformations plainly form a group of their own.

We divide all the $r$-term groups of homogeneous contact transformations of composition $c_{i\kappa s}$ into a number of \textit{types}, always counting two groups that are similar under a homogeneous contact transformation as belonging to the same type, and two groups that are not similar as belonging to different types.

The arguments of this paragraph put us in a position to determine how many distinct types of $r$-term groups of homogeneous contact transformations with composition $c_{i\kappa s}$ we have to distinguish. We first determine all systems of equations in $H_1, \dots, H_r$ that admit the $r + 1$ infinitesimal transformations $Bf$, $B_1 f, \dots, B_r f$ and imply no linear relation among the $H$. Next we look for the most general transformation
\begin{equation}
\mathfrak{H}_i = \sum_{j=1}^r g_{ij} H_j \range{i = 1 \cdots r} \tag{23}
\end{equation}
under which the equations
\begin{equation}
\mathfrak{B}_i f = \sum_{j=1}^r g_{ij} B_j f \range{i = 1 \cdots r} \tag{22}
\end{equation}
hold. We then divide the systems of equations found into classes, putting two systems in the same class if and only if one can be transferred to the other by one of the transformations \hyperlink{lie-tg-II-en-Kap-20-Eq-23}{(23)} we have found. The number of classes so found is equal to the number of types of groups to be distinguished. Clearly, we need only executable operations to determine this number.

If we want a group of each type, we need only choose one system of equations from each of the classes \Folio{363}{Chapter 20}{lie-II-later}{\PrintNumber{363}{363}} of systems of equations just discussed and find a corresponding group as in \hyperlink{lie-tg-II-en-Par-87}{\S~87}.\EDNote{fn97}{363}{*)}{In the next volume we return to these investigations and derive some further general results. Cf. Vol.~I, Chap.~14, and Archiv for Mathematik, vol.~I, Christiania 1876.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{91}

As a simple application of the results of the preceding paragraph, let us see what different types there are of groups of homogeneous contact transformations that are equally composed with the four-term group
\[
X_1 f = \frac{\partial f}{\partial x}, \quad X_2 f = x \frac{\partial f}{\partial x}, \quad X_3 f = x^2 \frac{\partial f}{\partial x}, \quad X_4 f = \frac{\partial f}{\partial y}
\]
of point transformations of the $x, y$ plane.

We require
\begin{gather*}
(H_1 H_2)_{xp} = H_1, \quad (H_1 H_3)_{xp} = 2 H_2, \quad (H_2 H_3)_{xp} = H_3 \\
(H_1 H_4)_{xp} = (H_2 H_4)_{xp} = (H_3 H_4)_{xp} = 0,
\end{gather*}
so we get
\begin{align*}
B_1 f &= H_1 \frac{\partial f}{\partial H_2} + 2 H_2 \frac{\partial f}{\partial H_3} \\
B_2 f &= - H_1 \frac{\partial f}{\partial H_1} + H_3 \frac{\partial f}{\partial H_3} \\
B_3 f &= - 2 H_2 \frac{\partial f}{\partial H_1} - H_3 \frac{\partial f}{\partial H_2} \\
B_4 f &= 0 \\
B f &= H_1 \frac{\partial f}{\partial H_1} + H_2 \frac{\partial f}{\partial H_2} + H_3 \frac{\partial f}{\partial H_3} + H_4 \frac{\partial f}{\partial H_4}.
\end{align*}
The determinant
\[
\begin{vmatrix}
0 & H_1 & 2 H_2 & 0 \\
- H_1 & 0 & H_3 & 0 \\
- 2 H_2 & - H_3 & 0 & 0 \\
H_1 & H_2 & H_3 & H_4
\end{vmatrix}
\]
vanishes identically, so the equations
\[
B f = 0, \quad B_\kappa f = 0 \qquad \range{\kappa = 1 \cdots 4}
\]
have a joint solution, namely $\frac{H_2^2 - H_1 H_3}{H_4^2}$. It follows that the $\infty^1$ systems of equations \Folio{364}{Chapter 20}{lie-II-later}{\PrintNumber{364}{364}}
\hypertarget{lie-tg-II-en-Kap-20-Eq-24}{}
\begin{equation}
H_2^2 - H_1 H_3 = C \cdot H_4^2 \tag{24}
\end{equation}
remain invariant under the group $Bf,\allowbreak{} B_1 f, \dots, B_4 f$. But as we can see by setting the $3 \times 3$ minors of that determinant equal to zero, these are the only invariant systems of equations from which no homogeneous linear relation among $H_1, \dots, H_4$ follows.

We must now examine what happens to systems \hyperlink{lie-tg-II-en-Kap-20-Eq-24}{(24)} when we execute transformations of the form
\hypertarget{lie-tg-II-en-Kap-20-Eq-25}{}
\begin{equation}
\mathfrak{H}_i = \sum_{j=1}^4 g_{ij} H_j \qquad \range{i = 1 \cdots 4} \tag{25}
\end{equation}
that satisfy the equations
\[
\mathfrak{B}_i f = \sum_{j=1}^4 g_{ij} B_j f \qquad \range{i = 1 \cdots 4}.
\]
For this, however, we need not write down the most general transformation \hyperlink{lie-tg-II-en-Kap-20-Eq-25}{(25)} of this kind; it is enough to note that every transformation of the form
\hypertarget{lie-tg-II-en-Kap-20-Eq-26}{}
\begin{equation}
\mathfrak{H}_1 = H_1, \quad \mathfrak{H}_2 = H_2, \quad \mathfrak{H}_3 = H_3, \quad \mathfrak{H}_4 = c \cdot H_4 \tag{26}
\end{equation}
gives the equations
\[
\mathfrak{B}_1 f = B_1 f, \quad \mathfrak{B}_2 f = B_2 f, \quad \mathfrak{B}_3 f = B_3 f, \quad \mathfrak{B}_4 f = c \cdot B_4 f
\]
and that so long as $C \neq 0$ we can transfer any system \hyperlink{lie-tg-II-en-Kap-20-Eq-24}{(24)} to any other by a transformation of the form \hyperlink{lie-tg-II-en-Kap-20-Eq-26}{(26)}.

We must therefore distinguish two cases: first $C \neq 0$ and second $C = 0$. In the first case we can always arrange that $C = 1$. To the two systems of equations
\[
H_2^2 - H_1 H_3 = 0
\]
and
\[
H_2^2 - H_1 H_3 = H_4^2
\]
there correspond two different types of groups. As a representative of one we may choose the group
\[
H_1 = p_1, \quad H_2 = x_1 p_1, \quad H_3 = x_1^2 p_1, \quad H_4 = p_2,
\]
and as a representative of the other the group
\begin{gather*}
H_1 = x_2 p_1, \quad H_2 = \frac{x_1 p_1 - x_2 p_2}{2}, \quad H_3 = - x_1 p_2 \\
H_4 = \frac{x_1 p_1 + x_2 p_2}{2}.
\end{gather*}

\leavevmode \Folio{365}{Chapter 20}{lie-II-later}{\PrintNumber{365}{365}} Finally, there are also all the groups of the given composition whose characteristic functions satisfy no relations. As a representative of these groups, which are all similar to one another, we choose the group $x_2 p_1,\frac{1}{2}(x_1 p_1 - x_2 p_2),-x_1 p_2,x_3 p_3$\Sic{2-K103}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{92}

Let us now say a few words about a problem that closely resembles the one settled in \hyperlink{lie-tg-II-en-Par-87}{\S~87} but is nonetheless of interest in its own right.

We now want to consider groups of contact transformations in the variables $z,\allowbreak{} x_1, \dots,\allowbreak{} p_1, \dots$, but only those whose infinitesimal transformations have the special form
\[
(\varphi f)_{xp} + \left(\sum p_\nu \frac{\partial \varphi}{\partial p_\nu} - \varphi\right) \frac{\partial f}{\partial z},
\]
where $\varphi$ denotes a function of $x, p$ alone. If $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ is an $r$-term group of this kind and $\psi_1(x',\allowbreak{} p'), \dots, \psi_r(x',\allowbreak{} p')$ is another, we do not count these two groups as distinct if they are similar under a contact transformation of the form
\hypertarget{lie-tg-II-en-Kap-20-Eq-27}{}
\begin{gather}
z' = z + \Omega(x, p), \quad x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \tag{27} \\
\range{i = 1, 2 \cdots } \notag
\end{gather}
(cf. \hyperlink{lie-tg-II-en-S-325}{p.~325}). Here we take the word ``similar'' in its more general sense; that is, we do not require the two groups $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ and $\psi_1(x',\allowbreak{} p'), \dots, \psi_r(x',\allowbreak{} p')$ to contain the same number of independent variables.

If $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ is an $r$-term group of contact transformations, then by Proposition~7, \hyperlink{lie-tg-II-en-S-324}{p.~324}, there are relations of the form
\[
(\varphi_i \varphi_\kappa)_{xp} = \sum_{s=1}^r c_{i\kappa s} \varphi_s(x, p) \qquad \range{i, \kappa = 1 \cdots r}.
\]
There is always an $m \leqslant r$-term function group to which all $r$ functions $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ belong. For suppose, for simplicity, that $\varphi_1(x,\allowbreak{} p), \dots, \varphi_m(x,\allowbreak{} p)$ are independent of one another, while $\varphi_{m+1}(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ can be expressed as follows:
\[
\varphi_{m+j}(x, p) \equiv \Omega_{m+j}(\varphi_1(x, p), \dots, \varphi_m(x, p)) \qquad \range{j = 1 \cdots r - m}.
\]
Then $\varphi_1(x,\allowbreak{} p), \dots, \varphi_m(x,\allowbreak{} p)$ plainly determine an $m$-term function group to which $\varphi_{m+1}(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ also belong. If, further, we regard \Folio{366}{Chapter 20}{lie-II-later}{\PrintNumber{366}{366}} the quantities $\varphi_1, \dots, \varphi_r$ as variables, we can prove in exactly the same way as in \hyperlink{lie-tg-II-en-Par-85}{\S~85} that the system of equations
\[
\varphi_{m+j} - \Omega_{m+j}(\varphi_1, \dots, \varphi_m) = 0 \qquad \range{j = 1 \cdots r - m}
\]
admits the linear homogeneous group
\[
B_i f = \sum_{\kappa,\,s}^{1 \cdots r} c_{i\kappa s} \varphi_s \frac{\partial f}{\partial \varphi_\kappa} \qquad \range{i = 1 \cdots r}
\]
in the variables $\varphi_1, \dots, \varphi_r$.

These two observations are the starting point of the investigation here, just as they were then. We can therefore be brief.

If a composition $c_{i\kappa s}$ is given and we seek all $r$-term groups $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ of contact transformations that have this composition, first form, in the variables $\varphi_1, \dots, \varphi_r$, the $r$ linear homogeneous infinitesimal transformations $B_1 f, \dots, B_r f$. Then look for all systems of equations in $\varphi_1, \dots, \varphi_r$ that admit the group $B_1 f, \dots, B_r f$, but exclude all those that imply a homogeneous linear equation $c_1 \varphi_1 + \cdots + c_r \varphi_r = 0$ among the $\varphi$.\EDNote{fn98}{366}{*)}{We can also leave $z$ entirely out of account and look for all $r$-term groups of composition $c_{i\kappa s}$ generated by $r$ independent infinitesimal transformations of the form $(\varphi_1 f)_{xp}, \dots, (\varphi_r f)_{xp}$; in that case we must also exclude any invariant systems of equations that imply a relation of the form $c_1 \varphi_1 + \cdots + c_r \varphi_r = \mathrm{const.}$} If
\[
\varphi_{m+j} = \Omega_{m+j}(\varphi_1, \dots, \varphi_m) \qquad \range{j = 1 \cdots r - m}
\]
is one of the systems found, follow \hyperlink{lie-tg-II-en-Kap-13}{Chapter~13} in determining, in sufficiently many variables $x_1,\allowbreak{} p_1,\allowbreak{} x_2,\allowbreak{} p_2, \dots$, an $m$-term function group, $\varphi_1(x,\allowbreak{} p), \dots, \varphi_m(x,\allowbreak{} p)$, for which the relations
\begin{gather*}
(\varphi_\alpha \varphi_\beta)_{xp} = \sum_{\mu=1}^m c_{\alpha\beta\mu} \varphi_\mu + \sum_{j=1}^{r-m} c_{\alpha\beta,\, m+j} \Omega_{m+j}(\varphi_1, \dots, \varphi_m) \\
\range{\alpha, \beta = 1 \cdots m}
\end{gather*}
hold. If we then go on to compute $\varphi_{m+1}(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ from the relations $\varphi_{m+j} = \Omega_{m+j}(\varphi_1, \dots, \varphi_m)$, then $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ is an $r$-term group of contact transformations with the given composition $c_{i\kappa s}$. Finally, if $\psi_1(x',\allowbreak{} p'), \dots, \psi_r(x',\allowbreak{} p')$ is any other $r$-term group of contact transformations corresponding to the system of equations $\varphi_{m+j} - \Omega_{m+j} = 0$, it is \Folio{367}{Chapter 20}{lie-II-later}{\PrintNumber{367}{367}} always similar under a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-20-Eq-27}{(27)} to the group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_r(x,\allowbreak{} p)$ (\hyperlink{lie-tg-II-en-S-325}{p.~325}, Theorem~54).

Of course, arguments like those we gave in \hyperlink{lie-tg-II-en-Par-88}{\S~88} can also be made here, but we will not go into them. Let us simply note, first, that finding all systems of equations that admit the group $B_1 f, \dots, B_r f$ is an executable operation, and second, that the arguments in \hyperlink{lie-tg-II-en-Par-88}{\S~88} give directly the excellent functions of the function group $\varphi_1(x,\allowbreak{} p), \dots, \varphi_m(x,\allowbreak{} p)$, of course by executable operations.

Finally, the arguments of \hyperlink{lie-tg-II-en-Par-90}{\S~90} remain valid almost word for word in the present case as well.

Let us take up the example treated in \hyperlink{lie-tg-II-en-Par-89}{\S~89} again under our present, somewhat different assumptions. Thus we want to determine all three-term groups $\varphi_1(x, p)$, $\varphi_2(x, p)$, $\varphi_3(x, p)$ of contact transformations that have the composition
\[
(\varphi_1 \varphi_2)_{xp} = \varphi_1, \quad (\varphi_1 \varphi_3)_{xp} = 2 \varphi_2, \quad (\varphi_2 \varphi_3)_{xp} = \varphi_3.
\]

The infinitesimal transformations $B_i f$ are
\begin{align*}
B_1 f &= \varphi_1 \frac{\partial f}{\partial \varphi_2} + 2 \varphi_2 \frac{\partial f}{\partial \varphi_3} \\
B_2 f &= - \varphi_1 \frac{\partial f}{\partial \varphi_1} + \varphi_3 \frac{\partial f}{\partial \varphi_3} \\
B_3 f &= - 2 \varphi_2 \frac{\partial f}{\partial \varphi_1} - \varphi_3 \frac{\partial f}{\partial \varphi_2}.
\end{align*}
The only system of equations that remains invariant under them and does not imply a homogeneous linear relation among the $\varphi$ has the form
\hypertarget{lie-tg-II-en-Kap-20-Eq-28}{}
\begin{equation}
\varphi_2^2 - \varphi_1 \varphi_3 = \mathrm{const.} = a^2. \tag{28}
\end{equation}

The parameter $a$ that appears here cannot be removed, for every substitution
\[
\varphi_i' = \sum_{j=1}^3 g_{ij} \varphi_j \qquad \range{i = 1 \cdots 3}
\]
that gives
\[
B_i' f = \sum_{j=1}^3 g_{ij} B_j f \qquad \range{i = 1 \cdots 3}
\]
also gives
\[
\varphi_2'^2 - \varphi_1' \varphi_3' = \varphi_2^2 - \varphi_1 \varphi_3.
\]
\Folio{368}{Chapter 20}{lie-II-later}{\PrintNumber{368}{368}} This follows at once from the fact that the largest linear homogeneous group in which the group $B_i f$ is invariant has the form
\[
B_1 f, \; B_2 f, \; B_3 f, \qquad Bf = \varphi_1 \frac{\partial f}{\partial \varphi_1} + \varphi_2 \frac{\partial f}{\partial \varphi_2} + \varphi_3 \frac{\partial f}{\partial \varphi_3}.
\]

We must now distinguish two cases.

In the first, the functions $\varphi_1$, $\varphi_2$, $\varphi_3$ are not linked by any relation. All the groups in this case are similar under a contact transformation \hyperlink{lie-tg-II-en-Kap-20-Eq-27}{(27)} to the group
\[
\varphi_1 = p_1 + p_2, \qquad \varphi_2 = x_1 p_1 + x_2 p_2, \qquad \varphi_3 = x_1^2 p_1 + x_2^2 p_2.
\]

In the second case, relation \hyperlink{lie-tg-II-en-Kap-20-Eq-28}{(28)} holds among $\varphi_1$, $\varphi_2$, $\varphi_3$, so we must have
\[
(\varphi_1 \varphi_2)_{xp} = \varphi_1, \qquad \varphi_3 = \frac{\varphi_2^2 - a^2}{\varphi_1}.
\]
One two-term function group, $\varphi_1(x, p)$, $\varphi_2(x, p)$, satisfying the condition $(\varphi_1 \varphi_2)_{xp} = \varphi_1$ is $\varphi_1 = p_1$, $\varphi_2 = x_1 p_1$; but we prefer the following function group:
\hypertarget{lie-tg-II-en-Kap-20-Eq-29}{}
\begin{equation}\tag{29}
\varphi_1 = p_1, \qquad \varphi_2 = x_1 p_1 + \alpha,
\end{equation}
because by choosing the arbitrary constant $\alpha$ we get a more convenient expression for $\varphi_3$ than we would if we set $\varphi_1 = p_1$, $\varphi_2 = x_1 p_1$. Equations~\hyperlink{lie-tg-II-en-Kap-20-Eq-29}{(29)} now give
\[
\varphi_3 = \frac{x_1^2 p_1^2 + 2\alpha x_1 p_1 + \alpha^2 - a^2}{p_1},
\]
so if we take $\alpha$ equal to $a$ we have
\[
\varphi_3 = x_1^2 p_1 + 2 a x_1.
\]
Thus a group belonging to this case is
\[
\varphi_1 = p_1, \qquad \varphi_2 = x_1 p_1 + a, \qquad \varphi_3 = x_1^2 p_1 + 2 a x_1.
\]
Every other group $\varphi_1(x, p)$, $\varphi_2(x, p)$, $\varphi_3(x, p)$ for which the relation $\varphi_2^2 - \varphi_1 \varphi_3 = a^2$ holds is similar under a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-20-Eq-27}{(27)} to the one just written down.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{369}{Chapter 21}{lie-II-later}{\PrintNumber{369}{369}}

\LieKapitel{lie-tg-II-en}{21}{Reducible and Irreducible Groups of Contact Transformations.}{Chapter 21. Reducible and Irreducible Groups of Contact Transformations.}

If we introduce new variables into a group $G$ of contact transformations of an $m$-times extended space by means of a contact transformation, we get a new group similar to the original one. If among the groups of contact transformations similar to the group $G$ there are any that consist entirely of point transformations of the $m$-times extended space, we call $G$ \textit{reducible}\deutsch{reducibel}; otherwise we call it \textit{irreducible}\deutsch{irreducibel}.

In this chapter we deal with the notions of reducibility and irreducibility for groups of contact transformations; in particular, we develop criteria for deciding whether a given group of contact transformations is reducible or irreducible. To speak with the necessary precision, we first consider groups of homogeneous contact transformations and then groups of contact transformations in $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{93}

In the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, let an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations be given. If we use a homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-21-Eq-1}{}
\begin{equation}\tag{1}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
to introduce the new variables $x_1', \dots, x_n'$, $p_1', \dots, p_n'$ into this group, we get a new group of homogeneous contact transformations. The characteristic functions $K_1(x',\allowbreak{} p'), \dots, K_r(x',\allowbreak{} p')$ of this new group are found simply by using equations \hyperlink{lie-tg-II-en-Kap-21-Eq-1}{(1)} to express $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ in terms of the $x'$, $p'$ (cf. \hyperlink{lie-tg-II-en-Kap-18-Satz-5}{Proposition~5}, \hyperlink{lie-tg-II-en-S-306}{p.~306}). For the new group $K_1(x',\allowbreak{} p'), \dots, K_r(x',\allowbreak{} p')$ to consist entirely of point transformations in the variables $x_1', \dots, x_n'$, it is necessary and sufficient, by \hyperlink{lie-tg-II-en-S-265}{p.~265}, that the $r$ functions $K_1(x',\allowbreak{} p'), \dots, K_r(x',\allowbreak{} p')$, which are in any case homogeneous of first order in the $p'$, also be \textit{linear} functions of $p_1', \dots, p_n'$:
\[
K_j(x', p') = \sum_{i=1}^n \eta_{ji}(x_1', \dots, x_n') \cdot p_i' \range{j = 1 \cdots r}.
\]

\leavevmode \Folio{370}{Chapter 21}{lie-II-later}{\PrintNumber{370}{370}} As far as groups of \textit{homogeneous} contact transformations are concerned, we can now give the following more precise form to the definition of reducibility and irreducibility that we gave in the introduction to the chapter:

\textit{An $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ is called \emph{reducible} if there is a homogeneous contact transformation}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{under which the characteristic functions $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ become linear homogeneous functions of $p_1', \dots, p_n'$:}
\[
H_\kappa(x, p) = \sum_{i=1}^n \eta_{\kappa i}(x_1', \dots, x_n') \cdot p_i' \range{\kappa = 1 \cdots r};
\]
\textit{it is called \emph{irreducible} if there is no such contact transformation.}

If the $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations is reducible and if
\begin{equation}\tag{1}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
is a homogeneous contact transformation that transfers the $H_\kappa(x, p)$ to linear homogeneous functions of the $p'$ of the form
\[
H_\kappa(x, p) = \sum_{i=1}^n \eta_{\kappa i}(x_1', \dots, x_n') \cdot p_i' \range{\kappa = 1 \cdots r},
\]
then by \hyperlink{lie-tg-II-en-Kap-21-Eq-1}{(1)} there are relations of the form
\begin{gather*}
(H_\kappa X_\nu)_{xp} = \left( \sum_{i=1}^n \eta_{\kappa i}(x') p_i', \, x_\nu' \right)_{x' p'} = \eta_{\kappa\nu}(x_1', \dots, x_n') \\
\range{\kappa = 1 \cdots r;\; \nu = 1 \cdots n}.
\end{gather*}
Thus we have identically
\[
(H_\kappa X_\nu)_{xp} \equiv \eta_{\kappa\nu}(X_1, \dots, X_n) \range{\kappa = 1 \cdots r;\; \nu = 1 \cdots n}.
\]
Note also that $X_1(x,\allowbreak{} p), \dots, X_n(x,\allowbreak{} p)$ are homogeneous functions of order zero in the $p$ and are pairwise in involution. This follows because equations \hyperlink{lie-tg-II-en-Kap-21-Eq-1}{(1)} represent a homogeneous contact transformation.

Conversely, if there are $n$ independent functions $\Xi_1, \dots, \Xi_n$ of $x_1, \dots, x_n$, $p_1, \dots, p_n$ that are homogeneous of order zero in the $p$, are pairwise in involution, and finally satisfy identically $r \cdot n$ relations of the form \Folio{371}{Chapter 21}{lie-II-later}{\PrintNumber{371}{371}}
\hypertarget{lie-tg-II-en-Kap-21-Eq-2}{}
\begin{gather}
(H_\kappa \Xi_\nu)_{xp} = \Phi_{\kappa\nu}(\Xi_1, \dots, \Xi_n) \tag{2} \\
\range{\kappa = 1 \cdots r;\; \nu = 1 \cdots n} \notag,
\end{gather}
then the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ is reducible.

Indeed, under these assumptions we can find, and without integration (cf. \hyperlink{lie-tg-II-en-S-137}{p.~137}, Proposition~15), $n$ homogeneous functions of first order $\Pi_1(x,\allowbreak{} p), \dots, \Pi_n(x,\allowbreak{} p)$ such that $\Xi_1, \dots, \Xi_n$, $\Pi_1, \dots, \Pi_n$ satisfy the canonical relations. By \hyperlink{lie-tg-II-en-Thm-14}{Theorem~14}, \hyperlink{lie-tg-II-en-S-137}{p.~137},
\hypertarget{lie-tg-II-en-Kap-21-Eq-3}{}
\begin{equation}\tag{3}
x_i' = \Xi_i(x, p), \quad p_i' = \Pi_i(x, p) \range{i = 1 \cdots n}
\end{equation}
is then a homogeneous contact transformation. If we use it to introduce the new variables $x'$, $p'$ into equations \hyperlink{lie-tg-II-en-Kap-21-Eq-2}{(2)}, we get
\begin{gather*}
(H_\kappa \Xi_\nu)_{xp} = (H_\kappa x_\nu')_{x' p'} = \frac{\partial H_\kappa}{\partial p_\nu'} = \Phi_{\kappa\nu}(x_1', \dots, x_n') \\
\range{\kappa = 1 \cdots r;\; \nu = 1 \cdots n}.
\end{gather*}
Finally, recalling that the $H_\kappa$ must become homogeneous functions of first order in the $p_i'$, we get at once
\begin{gather*}
\sum_{\nu=1}^n p_\nu' \frac{\partial H_\kappa}{\partial p_\nu'} = H_\kappa = \sum_{\nu=1}^n \Phi_{\kappa\nu}(x_1', \dots, x_n') p_\nu' \\
\range{\kappa = 1 \cdots r}.
\end{gather*}
Thus, when we execute the contact transformation \hyperlink{lie-tg-II-en-Kap-21-Eq-3}{(3)}, the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ goes over into a group of point transformations and so really is reducible.

This gives us the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{59}\textit{For an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations to be reducible, that is, for it to be similar under a homogeneous contact transformation}
\[
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\]
\textit{to a group of point transformations in the variables $x_1', \dots, x_n'$, it is necessary and sufficient that there be $n$ independent functions $\Xi_1, \dots, \Xi_n$ of}
\[
x_1, \dots, x_n, \quad \frac{p_1}{p_n}, \dots, \frac{p_{n-1}}{p_n}
\]
\textit{that are pairwise in involution and satisfy $r \cdot n$ relations of the form}
\begin{gather*}
(H_\kappa \Xi_\nu)_{xp} = \Phi_{\kappa\nu}(\Xi_1, \dots, \Xi_n) \\
\range{\kappa = 1 \cdots r;\; \nu = 1 \cdots n}.
\end{gather*}
\textit{If there are $n$ such functions, there is a uniquely} \Folio{372}{Chapter 21}{lie-II-later}{\PrintNumber{372}{372}} \textit{determined homogeneous contact transformation of the form}
\[
x_i' = \Xi_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n},
\]
\textit{and it transfers the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ to the group of point transformations}
\[
\sum_{\nu=1}^n \Phi_{\kappa\nu}(x_1', \dots, x_n') p_\nu' \range{\kappa = 1 \cdots r}.
\]

The criterion we have found for the reducibility of a group of homogeneous contact transformations can be stated in another way.

We have found that the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations is reducible if there are $n$ independent homogeneous functions of order zero $\Xi_1(x,\allowbreak{} p), \dots, \Xi_n(x,\allowbreak{} p)$ that are pairwise in involution and satisfy identically $r \cdot n$ relations of the form
\begin{gather*}
(H_\kappa \Xi_\nu)_{xp} = \Phi_{\kappa\nu}(\Xi_1, \dots, \Xi_n) \\
\range{\kappa = 1 \cdots r;\; \nu = 1 \cdots n}.
\end{gather*}
Now the functions $\Xi_1(x,\allowbreak{} p), \dots, \Xi_n(x,\allowbreak{} p)$ are solutions of a uniquely determined $n$-term complete system
\begin{gather*}
A_i f = \sum_{\nu=1}^n \left\{ \alpha_{i\nu}(x, p) \frac{\partial f}{\partial x_\nu} + \beta_{i\nu}(x, p) \frac{\partial f}{\partial p_\nu} \right\} = 0 \\
\range{i = 1 \cdots n}
\end{gather*}
in the $2n$ variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, and this complete system, by Vol.~I, Chap.~8, Proposition~1, p.~139, admits each of the infinitesimal transformations $(H_\kappa f)_{xp}$ and hence the whole group $(H_1 f)_{xp}, \dots, (H_r f)_{xp}$.

A reducible group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ is thus characterized by leaving invariant an $n$-term complete system in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ whose solutions are homogeneous of order zero in the $p$ and are also pairwise in involution. Clearly, this complete system embraces the equation
\[
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} = 0.
\]

We can therefore also state the criterion in \hyperlink{lie-tg-II-en-Thm-59}{Theorem~59}, \hyperlink{lie-tg-II-en-S-371}{p.~371}, as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{21}{1}\textit{An $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$} \Folio{373}{Chapter 21}{lie-II-later}{\PrintNumber{373}{373}} \textit{is reducible if and only if in these variables there is an $n$-term complete system of the form}
\[
A_1 f = 0, \;\dots,\; A_{n-1} f = 0, \qquad \sum_{i=1}^n p_i \frac{\partial f}{\partial p_i} = 0
\]
\textit{that admits the $r$ infinitesimal transformations $(H_1 f)_{xp}, \dots, (H_r f)_{xp}$ and whose solutions, moreover, are pairwise in involution.}

If for a moment we put the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ on an equal footing, we can view any group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations as a group of point transformations of the $2n$-times extended space $x_1, \dots, x_n$, $p_1, \dots, p_n$. Such a group of point transformations is always imprimitive (cf. \hyperlink{lie-tg-II-en-S-305}{p.~305} f.), since it leaves the linear partial differential equation
\[
p_1 \frac{\partial f}{\partial p_1} + \cdots + p_n \frac{\partial f}{\partial p_n} = 0
\]
invariant. But it may also be imprimitive in another way; in particular, it certainly is if the group $H_1, \dots, H_r$ of contact transformations is reducible. This gives a necessary criterion for the reducibility of a group of homogeneous contact transformations, but as we have just seen, it is by no means sufficient.

\hyperlink{lie-tg-II-en-Kap-21-Satz-1}{Proposition~1} reduces the question whether a given group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations is reducible to the study of the complete systems that remain invariant under the group $(H_1 f)_{xp}, \dots, (H_r f)_{xp}$. Finding these complete systems does in general require integration (cf. Vol.~I, Chapter~25, ``On Differential Invariants'', \S~132), but we should point out that one can always decide without integration whether there is a complete system of the kind described in \hyperlink{lie-tg-II-en-Kap-21-Satz-1}{Proposition~1}. In other words, one can always decide by executable operations whether a given $r$-term group of homogeneous contact transformations is reducible or not. We omit the proof.

Finally, we will develop a third, conceptual formulation of our criterion for the reducibility of a group of homogeneous contact transformations. We begin with a few general remarks.

Let
\[
U_\kappa f = \sum_{i=1}^n v_{\kappa i}(u_1, \dots, u_n) \frac{\partial f}{\partial u_i} \range{\kappa = 1 \cdots r}
\]
\Folio{374}{Chapter 21}{lie-II-later}{\PrintNumber{374}{374}} be an $r$-term group of point transformations in the variables $u_1, \dots, u_n$ that leaves invariant a family
\hypertarget{lie-tg-II-en-Kap-21-Eq-4}{}
\begin{equation}\tag{4}
\Omega_\mu(u_1, \dots, u_n,\; l_1, \dots, l_h) = 0 \range{\mu = 1 \cdots m}
\end{equation}
of $\infty^h$ distinct manifolds of the space $u_1, \dots, u_n$. Thus (cf. Vol.~I, Chap.~23, p.~467) there are $r$ infinitesimal transformations
\[
L_\kappa f = \sum_{\tau=1}^h \lambda_{\kappa\tau}(l_1, \dots, l_h) \frac{\partial f}{\partial l_\tau} \range{\kappa = 1 \cdots r}
\]
in the variables $l_1, \dots, l_h$ such that the system of equations \hyperlink{lie-tg-II-en-Kap-21-Eq-4}{(4)} in the $n + h$ variables $u_1, \dots, u_n$, $l_1, \dots, l_h$ admits the $r$ infinitesimal transformations
\[
U_1 f + L_1 f, \;\dots,\; U_r f + L_r f. \Sic{2-K104} \]
If we now replace the $u$ by new variables $\mathfrak{u}_1, \dots, \mathfrak{u}_n$, the group $U_1 f, \dots, U_r f$ becomes a new group
\[
\mathfrak{U}_\kappa f = \sum_{i=1}^n \bar{v}_{\kappa i}(\mathfrak{u}_1, \dots, \mathfrak{u}_n) \frac{\partial f}{\partial \mathfrak{u}_i} \range{\kappa = 1 \cdots r}, \Sic{2-R5.8} \]
and \hyperlink{lie-tg-II-en-Kap-21-Eq-4}{(4)} becomes a new system of equations
\hypertarget{lie-tg-II-en-Kap-21-Eq-4p}{}
\begin{equation}\tag{4$'$}
\mathfrak{D}_\mu(\mathfrak{u}_1, \dots, \mathfrak{u}_n,\; l_1, \dots, l_h) = 0 \range{\mu = 1 \cdots m},
\end{equation}
which again represents a family of $\infty^h$ distinct manifolds. \textit{This new family of manifolds admits the group $\mathfrak{U}_1 f, \dots, \mathfrak{U}_r f$}, for the system of equations \hyperlink{lie-tg-II-en-Kap-21-Eq-4p}{(4')} in the variables $\mathfrak{u}_1, \dots, \mathfrak{u}_n$, $l_1, \dots, l_h$ plainly admits the $r$ infinitesimal transformations
\[
\mathfrak{U}_1 f + L_1 f, \;\dots,\; \mathfrak{U}_r f + L_r f
\]
in these variables.

Let us now apply what we have said to reducible groups of homogeneous contact transformations.

In the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, let any reducible group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations be given, and let
\hypertarget{lie-tg-II-en-Kap-21-Eq-5}{}
\begin{equation}\tag{5}
x_i' = X_i(x, p), \quad p_i' = P_i(x, p) \range{i = 1 \cdots n}
\end{equation}
be a homogeneous contact transformation that transfers this group to the group
\hypertarget{lie-tg-II-en-Kap-21-Eq-6}{}
\begin{equation}\tag{6}
\sum_{i=1}^n \eta_{\kappa i}(x_1', \dots, x_n') p_i' \range{\kappa = 1 \cdots r},
\end{equation}
which consists entirely of point transformations.

\leavevmode \Folio{375}{Chapter 21}{lie-II-later}{\PrintNumber{375}{375}} The group \hyperlink{lie-tg-II-en-Kap-21-Eq-6}{(6)} leaves invariant the family of all $\infty^n$ points
\hypertarget{lie-tg-II-en-Kap-21-Eq-7}{}
\begin{equation}\tag{7}
x_1' = a_1, \;\dots,\; x_n' = a_n
\end{equation}
of the space $x_1', \dots, x_n'$. If we now go back to the old variables $x$, $p$ by means of the contact transformation \hyperlink{lie-tg-II-en-Kap-21-Eq-5}{(5)}, the group \hyperlink{lie-tg-II-en-Kap-21-Eq-6}{(6)} goes over into the original group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$. At the same time the family \hyperlink{lie-tg-II-en-Kap-21-Eq-7}{(7)} of all the points of the space $x_1', \dots, x_n'$ becomes a family
\hypertarget{lie-tg-II-en-Kap-21-Eq-7p}{}
\begin{equation}\tag{7$'$}
X_1(x, p) = a_1, \;\dots,\; X_n(x, p) = a_n
\end{equation}
of $\infty^n$ element-$M_{n-1}$'s of the space $x_1, \dots, x_n$ (cf. \hyperlink{lie-tg-II-en-S-168}{p.~168}, Proposition~7), and from our remarks above it follows that the totality of these $\infty^n$ element-$M_{n-1}$'s remains invariant under the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$. Moreover, it is plain that the elements $x$, $p$ of the $\infty^n$ element-$M_{n-1}$'s \hyperlink{lie-tg-II-en-Kap-21-Eq-7p}{(7')} satisfy no relation; after all, the arbitrary constants $a_1, \dots, a_n$ cannot be eliminated from equations \hyperlink{lie-tg-II-en-Kap-21-Eq-7p}{(7')}.

Thus, if an $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ is to be reducible, there must be a family of $\infty^n$ element-$M_{n-1}$'s of the space $x_1, \dots, x_n$ invariant under the group, and it must be a family whose elements $x$, $p$ satisfy no relation.

This condition is necessary, but it is also sufficient. For if it is satisfied, we need only use a suitable homogeneous contact transformation to transfer the family of $\infty^n$ element-$M_{n-1}$'s in question to the family of all points of the $n$-times extended point space, which by \hyperlink{lie-tg-II-en-Kap-6-Satz-8}{Proposition~8}, \hyperlink{lie-tg-II-en-S-170}{p.~170}, is always possible. Under this transformation the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ goes over into a new one that leaves the family of all points invariant, and hence into a group that consists entirely of point transformations.

This gives us the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{21}{2}\textit{An $r$-term group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ of homogeneous contact transformations in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$ is reducible if and only if it leaves invariant a family of $\infty^n$ element-$M_{n-1}$'s of the space $x_1, \dots, x_n$ whose elements $x$, $p$ satisfy no relation of the form $F(x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n) = 0$.}

The preceding proposition is only a new (third) formulation of the criterion in \hyperlink{lie-tg-II-en-Thm-59}{Theorem~59}, \hyperlink{lie-tg-II-en-S-371}{p.~371}. Indeed, any family of $\infty^n$ element-$M_{n-1}$'s of the space $x_1, \dots, x_n$ whose elements satisfy no relation is represented (cf. \hyperlink{lie-tg-II-en-S-110}{p.~110}) by $n$ independent equations of the form
\hypertarget{lie-tg-II-en-Kap-21-Eq-8}{}
\begin{equation}\tag{8}
N_1(x_1, \dots, x_n,\; p_1, \dots, p_n) = a_1, \;\dots,\; N_n(x_1, \dots, x_n,\; p_1, \dots, p_n) = a_n,
\end{equation}
\Folio{376}{Chapter 21}{lie-II-later}{\PrintNumber{376}{376}} where $N_1, \dots, N_n$ are homogeneous functions of order zero in the $p$ and are pairwise in involution, while $a_1, \dots, a_n$ denote arbitrary constants. Now such a family \hyperlink{lie-tg-II-en-Kap-21-Eq-8}{(8)} admits the group $H_1(x,\allowbreak{} p), \dots, H_r(x,\allowbreak{} p)$ or, what comes to the same thing, the $r$ infinitesimal transformations $(H_1 f)_{xp}, \dots, (H_r f)_{xp}$, if and only if $r \cdot n$ relations of the form
\begin{gather*}
(H_\kappa N_\nu)_{xp} = \Phi_{\kappa\nu}(N_1, \dots, N_n) \\
\range{\kappa = 1 \cdots r;\; \nu = 1 \cdots n}
\end{gather*}
hold identically. For only in this case are there $r$ infinitesimal transformations of the form
\[
(H_\kappa f) + \sum_{i=1}^n \alpha_{\kappa i}(a_1, \dots, a_n) \frac{\partial f}{\partial a_i} \range{\kappa = 1 \cdots r}
\]
that leave the system of equations \hyperlink{lie-tg-II-en-Kap-21-Eq-8}{(8)} in the variables $x_1, \dots, x_n$, $p_1, \dots, p_n$, $a_1, \dots, a_n$ invariant (Vol.~I, pp.~467 and 468). \hyperlink{lie-tg-II-en-Kap-21-Satz-2}{Proposition~2} is thus really only another form of \hyperlink{lie-tg-II-en-Thm-59}{Theorem~59}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{94}

The results of the preceding paragraph carry over easily to groups of contact transformations in $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$.

An $r$-term group
\[
B_\kappa f = [W_\kappa f]_{zxp} - W_\kappa \frac{\partial f}{\partial z} \range{\kappa = 1 \cdots r}
\]
of contact transformations in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ is called \textit{reducible} if it can be transferred by a contact transformation
\begin{gather*}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \\
\range{i = 1 \cdots n}
\end{gather*}
to a group of contact transformations consisting entirely of point transformations of the space $z'$, $x_1', \dots, x_n'$. If it cannot be transferred to such a group, it is called \textit{irreducible}.

For the group $B_1 f, \dots, B_r f$ to be \textit{reducible}, it is necessary and sufficient that \textit{it leave invariant a family of $\infty^{n+1}$ element-$M_n$'s of the space $z$, $x_1, \dots, x_n$ whose elements $z$, $x$, $p$ satisfy no relation of the form $\Omega(z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} p_1, \dots, p_n) = 0$.} Such a family of element-$M_n$'s is represented by $n + 1$ equations of the form
\[
\mathsf{Z}_i(z,\; x_1, \dots, x_n,\; p_1, \dots, p_n) = a_i \range{i = 1 \cdots n + 1},
\]
where the $\mathsf{Z}_i$ are independent of one another and are pairwise in involution, so that the expressions $[\mathsf{Z}_i \mathsf{Z}_\kappa]$ all vanish identically. We can also put it this way:

\par\Needspace{4\baselineskip}
\Folio{377}{Chapter 21}{lie-II-later}{\PrintNumber{377}{377}} \LieTheorem{lie-tg-II-en}{60}\textit{An $r$-term group}
\[
B_\kappa f = [W_\kappa f]_{zxp} - W_\kappa \frac{\partial f}{\partial z} \range{\kappa = 1 \cdots r}
\]
\textit{of contact transformations in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ is reducible if and only if in these variables there is an $n$-term complete system that admits the group and whose solutions are pairwise in involution.}

Of course we can also say: \textit{the group $B_1 f, \dots, B_r f$ is reducible if and only if there are $n + 1$ independent functions $\mathsf{Z}_1, \dots, \mathsf{Z}_{n+1}$ of $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$ that are pairwise in involution and satisfy $r(n + 1)$ relations of the form}
\begin{gather*}
B_\kappa \mathsf{Z}_i = \Phi_{\kappa i}(\mathsf{Z}_1, \dots, \mathsf{Z}_{n+1}) \\
\range{\kappa = 1 \cdots r;\; i = 1 \cdots n + 1}
\end{gather*}
\textit{identically.}

If the group $B_1 f, \dots, B_r f$ is transitive in the variables $z$, $x_1, \dots, x_n$, $p_1, \dots, p_n$, its largest subgroup leaving an element $z$, $x$, $p$ in general position invariant has $r - 2n - 1$ parameters. For the group $B_1 f, \dots, B_r f$ to be reducible, the subgroup just discussed must in any case be contained in an $(r - n - 1)$-term subgroup\Sic{2-R5.10}, but that is not yet sufficient.

If we are given a group of contact transformations in the $x$, $p$ of the form
\[
(\varphi_\kappa f) + \left( \sum_{i=1}^n p_i \frac{\partial \varphi_\kappa}{\partial p_i} - \varphi_\kappa \right) \frac{\partial f}{\partial z} \range{\kappa = 1 \cdots r},
\]
we see easily that it can be transferred by a contact transformation of the form
\[
z' = z + \Omega(x, p), \quad x_\kappa' = X_\kappa(x, p), \quad p_\kappa' = P_\kappa(x, p)
\]
to a group of point transformations of the form
\[
\sum{}^{i} \xi_{\kappa i}(x_1', \dots, x_n') \frac{\partial f}{\partial x_i'} + \zeta_\kappa(x_1', \dots, x_n',\; z') \frac{\partial f}{\partial z'}
\]
if and only if there are $n$ independent functions
\[
X_\kappa(x_1, \dots, x_n,\; p_1, \dots, p_n) \range{\kappa = 1 \cdots n}
\]
of the $x$, $p$ that are pairwise in involution and also satisfy $r \cdot n$ relations of the form
\[
(\varphi_\kappa X_i) = \xi_{\kappa i}(X_1, \dots, X_n) \range{\kappa = 1 \cdots r;\; i = 1 \cdots n};
\]
the $\zeta_\kappa(x',\allowbreak{} z')$ then plainly depend only on $x_1', \dots, x_n'$.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{378}{Chapter 22}{lie-II-later}{\PrintNumber{378}{378}}

\LieKapitel{lie-tg-II-en}{22}{Prolongation of Contact Transformations and of Groups of Contact Transformations. Differential Invariants of Such Groups.}{Chapter 22. Prolongation of Contact Transformations and of Groups of Contact Transformations. Differential Invariants of Such Groups.}

Under a contact transformation
\hypertarget{lie-tg-II-en-Kap-22-Eq-1}{}
\begin{gather}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \tag{1} \\
\range{i = 1 \cdots n} \notag
\end{gather}
of the space $z, x_1, \dots, x_n$, every element-$M_n$ of this space goes over into an element-$M_n$ again, by \hyperlink{lie-tg-II-en-S-156}{p.~156}~f. But the various element-$M_n$'s behave differently, as was explained in \hyperlink{lie-tg-II-en-Kap-6}{Chapter~6}, \hyperlink{lie-tg-II-en-Par-42}{\S\S~42}, \hyperlink{lie-tg-II-en-Par-43}{43}. If we have an element-$M_n$ from whose equations exactly $m > 1$ independent relations among $z, x_1, \dots, x_n$ alone follow, then when we execute a contact transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)} we do not in general get an element-$M_n$ whose analytic expression yields exactly $m$ independent relations among $z', x_1', \dots, x_n'$ alone. If, on the other hand, we have an element-$M_n$ for which the number $m$ just defined is exactly $1$, that is, an element-$M_n$ of the particular form
\hypertarget{lie-tg-II-en-Kap-22-Eq-2}{}
\begin{equation}
z - F(x_1, \dots, x_n) = 0, \quad p_1 - \frac{\partial F}{\partial x_1} = 0, \; \dots, p_n - \frac{\partial F}{\partial x_n} = 0,
\tag{2}
\end{equation}
then under the contact transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)} it is in general transformed into an element-$M_n$ from whose equations just one relation among $z', x_1', \dots, x_n'$ alone follows.

\textit{The element-$M_n$'s of the form \hyperlink{lie-tg-II-en-Kap-22-Eq-2}{(2)} are thus the only ones of the space $z, x_1, \dots, x_n$ that, when we execute a contact transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)}, in general turn into element-$M_n$'s of the analogous form}
\hypertarget{lie-tg-II-en-Kap-22-Eq-2p}{}
\begin{equation}
z' - \Phi(x_1', \dots, x_n') = 0, \quad p_1' - \frac{\partial \Phi}{\partial x_1'} = 0, \; \dots, p_n' - \frac{\partial \Phi}{\partial x_n'} = 0.
\tag{2$'$}
\end{equation}
In \hyperlink{lie-tg-II-en-Kap-6}{Chapter~6}, \hyperlink{lie-tg-II-en-S-161}{p.~161}~f., we also saw that the element-$M_n$ \hyperlink{lie-tg-II-en-Kap-22-Eq-2}{(2)} fails to go over into an element-$M_n$ of the form \hyperlink{lie-tg-II-en-Kap-22-Eq-2p}{(2')} under the contact transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)} if and only if the function $F(x_1, \dots, x_n)$ satisfies a certain partial differential equation. Using the notation
\[
\frac{\partial z}{\partial x_i} = p_i, \quad \frac{\partial^2 z}{\partial x_i \partial x_\nu} = p_{i\nu} \range{i, \nu = 1 \cdots n}
\]
and the abbreviations
\begin{gather*}
\frac{\partial X_i}{\partial x_\nu} + p_\nu \frac{\partial X_i}{\partial z} + \sum_{j=1}^n p_{j\nu} \frac{\partial X_i}{\partial p_j} = \frac{d X_i}{d x_\nu} \\
\range{i, \nu = 1 \cdots n}, \Sic{2-K105} \end{gather*}
we can write this differential equation as follows: \Folio{379}{Chapter 22}{lie-II-later}{\PrintNumber{379}{379}}
\hypertarget{lie-tg-II-en-Kap-22-Eq-3}{}
\begin{equation}
D =
\begin{vmatrix}
\dfrac{d X_1}{d x_1} & \cdot & \dfrac{d X_n}{d x_1} \\[1.2ex]
\cdot & \cdot & \cdot \\[0.8ex]
\dfrac{d X_1}{d x_n} & \cdot & \dfrac{d X_n}{d x_n}
\end{vmatrix}
= 0.
\tag{3}
\end{equation}
It is in general of second order (cf.~\hyperlink{lie-tg-II-en-S-164}{p.~164}), and is of first order only if $X_1, \dots, X_n$ are all free of $p_1, \dots, p_n$; but in this case $Z$ too is free of the $p$, and the contact transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)} is nothing but a prolonged point transformation of the space $z, x_1, \dots, x_n$. Finally, we recall that the determinant $D$ never vanishes identically.

Thus if in equations \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)} we take $z$ to be an arbitrary function of $x_1, \dots, x_n$, ruling out only functions that satisfy the differential equation $D = 0$, and take $p_1, \dots, p_n$ to be the partial differential quotients of first order of $z$ with respect to $x_1, \dots, x_n$, equations \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)} define $z'$ as a function of $x_1', \dots, x_n'$, and $p_1', \dots, p_n'$ become the partial differential quotients of first order of $z'$ with respect to $x_1', \dots, x_n'$. Our contact transformation determines the $p_\kappa'$ as functions of $z, x_1, \dots, x_n$, $p_1, \dots, p_n$.

It is natural to suppose that the $m$-th-order partial differential quotients of $z'$ with respect to $x_1', \dots, x_n'$ can, even for $m > 1$, be expressed in terms of $z, x_1, \dots, x_n$ and the partial differential quotients of $z$ with respect to $x_1, \dots, x_n$ from the first through the $m$-th order. We will now show that this supposition is correct.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{95}

The partial differential quotients of second order
\[
\frac{\partial^2 z}{\partial x_i \partial x_\nu} = p_{i\nu}, \quad \frac{\partial^2 z'}{\partial x_i' \partial x_\nu'} = p_{i\nu}' \range{i, \nu = 1 \cdots n}
\]
are defined by equations
\hypertarget{lie-tg-II-en-Kap-22-Eq-4}{}
\begin{equation}
d p_i = \sum_{\nu=1}^n p_{i\nu} d x_\nu \range{i = 1 \cdots n}
\tag{4}
\end{equation}
and
\hypertarget{lie-tg-II-en-Kap-22-Eq-4p}{}
\begin{equation}
d p_i' = \sum_{\nu=1}^n p_{i\nu}' d x_\nu' \range{i = 1 \cdots n},
\tag{4$'$}
\end{equation}
\Folio{380}{Chapter 22}{lie-II-later}{\PrintNumber{380}{380}} respectively. If we substitute in \hyperlink{lie-tg-II-en-Kap-22-Eq-4p}{(4')} the values of $p_1', \dots, p_n'$, $x_1', \dots, x_n'$ given by \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)}, we get
\[
d P_i = \sum_{\nu=1}^n p_{i\nu}' d X_\nu \range{i = 1 \cdots n}
\]
or, written out in full,
\begin{gather*}
\frac{\partial P_i}{\partial z} dz + \sum_{j=1}^n \frac{\partial P_i}{\partial x_j} dx_j + \sum_{j=1}^n \frac{\partial P_i}{\partial p_j} dp_j = \\
= \sum_{\nu=1}^n p_{i\nu}' \left\{ \frac{\partial X_\nu}{\partial z} dz + \sum_{j=1}^n \frac{\partial X_\nu}{\partial x_j} dx_j + \sum_{j=1}^n \frac{\partial X_\nu}{\partial p_j} dp_j \right\}.
\end{gather*}
If in these equations we express $dz, dp_1, \dots, dp_n$ in terms of $dx_1, \dots, dx_n$ by means of equations
\[
dz - p_1 dx_1 - \cdots - p_n dx_n = 0
\]
and \hyperlink{lie-tg-II-en-Kap-22-Eq-4}{(4)}, we get $n$ equations of the form
\[
\sum_{\nu=1}^n U_{i\nu} dx_\nu = 0 \range{i = 1 \cdots n},
\]
each of which in turn breaks up into $n$ different equations, since $dx_1, \dots, dx_n$ are entirely arbitrary. Thus, to determine the $p_{i\kappa}'$, we have the following $n^2$ equations:
\begin{gather*}
\frac{\partial P_i}{\partial x_j} + p_j \frac{\partial P_i}{\partial z} + \sum_{\kappa=1}^n p_{\kappa j} \frac{\partial P_i}{\partial p_\kappa} = \sum_{\nu=1}^n p_{i\nu}' \left\{ \frac{\partial X_\nu}{\partial x_j} + p_j \frac{\partial X_\nu}{\partial z} + \sum_{\kappa=1}^n p_{\kappa j} \frac{\partial X_\nu}{\partial p_\kappa} \right\} \\
\range{i, j = 1 \cdots n}.
\end{gather*}
Using the abbreviations from \hyperlink{lie-tg-II-en-S-378}{p.~378}, we can write these as follows:
\hypertarget{lie-tg-II-en-Kap-22-Eq-5}{}
\begin{equation}
\frac{d P_i}{d x_j} = \sum_{\nu=1}^n p_{i\nu}' \frac{d X_\nu}{d x_j} \range{i, j = 1 \cdots n}.
\tag{5}
\end{equation}
Since the determinant $D$ does not vanish identically, we can plainly solve these equations with respect to the $n^2$ quantities $p_{i\kappa}'$. This appears to give two different values for $p_{i\nu}'$ and $p_{\nu i}'$ whenever $i$ differs from $\nu$, but only in appearance. After all, $p_{i\nu}'$ must equal $p_{\nu i}'$, and this equality must hold identically; otherwise there would be an equation among the $z,\allowbreak{} x_i,\allowbreak{} p_i,\allowbreak{} p_{i\nu}$, and that is ruled out because we take $z$ to be an arbitrary function of $x_1, \dots, x_n$.

We have now shown that equations \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)} of a contact transformation let us express the $p_{i\nu}'$ as functions of the $z,\allowbreak{} x_i,\allowbreak{} p_i,\allowbreak{} p_{i\nu}$: \Folio{381}{Chapter 22}{lie-II-later}{\PrintNumber{381}{381}}
\begin{gather*}
p_{i\nu}' = P_{i\nu}(z,\; x_1, \dots, x_n,\; p_1, \dots, p_n,\; p_{11}, \dots, p_{nn}) \\
\range{i, \nu = 1 \cdots n}.
\end{gather*}
Here $P_{i\nu} \equiv P_{\nu i}$. \textit{If the functions $Z, X_1, \dots, X_n$, $P_1, \dots, P_n$ are regular in a neighbourhood\deutsch{Umgebung} of $z^0,\allowbreak{} x_1^0, \dots, x_n^0,\allowbreak{} p_1^0, \dots, p_n^0$ and the determinant $D$ does not vanish for the system of values $z^0,\allowbreak{} x_i^0,\allowbreak{} p_i^0,\allowbreak{} p_{i\nu}^0$, then the $P_{i\nu}$ are plainly also regular in a neighbourhood of $z^0,\allowbreak{} x_i^0,\allowbreak{} p_i^0,\allowbreak{} p_{i\nu}^0$.}

Every contact transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)} thus transforms not only the $z, x, p$ but also the partial differential quotients of second order of $z$, by means of the \textit{prolonged} transformation
\hypertarget{lie-tg-II-en-Kap-22-Eq-6}{}
\begin{gather}
z' = Z, \quad x_i' = X_i, \quad p_i' = P_i, \quad p_{i\nu}' = P_{i\nu} \tag{6} \\
\range{i, \nu = 1 \cdots n}. \notag
\end{gather}
This prolonged transformation can also be defined as the transformation in the variables $z,\allowbreak{} x_i,\allowbreak{} p_i,\allowbreak{} p_{i\nu}$ that has the form
\hypertarget{lie-tg-II-en-Kap-22-Eq-7}{}
\begin{gather}
z' = Z, \quad x_i' = X_i, \quad p_i' = P_i, \quad p_{i\nu}' = \Pi_{i\nu} \tag{7} \\
\range{i, \nu = 1 \cdots n} \notag
\end{gather}
and leaves invariant the system of Pfaffian equations
\hypertarget{lie-tg-II-en-Kap-22-Eq-8}{}
\begin{gather}
dz - \sum_{\nu=1}^n p_\nu dx_\nu = 0, \quad dp_i - \sum_{\nu=1}^n p_{i\nu} dx_\nu = 0 \tag{8} \\
\range{i = 1 \cdots n} \notag.
\end{gather}
Indeed, if transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-7}{(7)} is to leave system \hyperlink{lie-tg-II-en-Kap-22-Eq-8}{(8)} invariant, then besides the familiar identity
\[
dZ - \sum_{\nu=1}^n P_\nu dX_\nu = \rho(z, x, p) \cdot \left( dz - \sum_{\nu=1}^n p_\nu dx_\nu \right)
\]
there must also be $n$ identities of the form
\begin{gather*}
dP_i - \sum_{\nu=1}^n \Pi_{i\nu} dX_\nu = \sigma_i \cdot \left( dz - \sum_{\nu=1}^n p_\nu dx_\nu \right) + \\
+ \sum_{j=1}^n \tau_{ij} \left( dp_j - \sum_{\nu=1}^n p_{j\nu} dx_\nu \right) \\
\range{i = 1 \cdots n}.
\end{gather*}
From these conditions we first get uniquely determined values for the $\sigma_i$ and $\tau_{ij}$ and then a series of equations for the $\Pi_{i\nu}$ showing that each $\Pi_{i\nu} = P_{i\nu}$.

The contact transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)} transforms the differential quotients of third order of $z$ just as it does those of second order. If we set \Folio{382}{Chapter 22}{lie-II-later}{\PrintNumber{382}{382}}
\[
\frac{\partial^3 z}{\partial x_i \partial x_\mu \partial x_\nu} = p_{i\mu\nu},
\]
then we have
\[
d P_{i\mu} = \sum_{\nu=1}^n p_{i\mu\nu}' d X_\nu \range{i, \mu = 1 \cdots n}.
\]
If we expand this equation, taking relations \hyperlink{lie-tg-II-en-Kap-22-Eq-8}{(8)} into account, and then, since $dx_1, \dots, dx_n$ are arbitrary, split it in each case into $n$ equations, we find
\begin{gather*}
\frac{\partial P_{i\mu}}{\partial x_\tau} + p_\tau \frac{\partial P_{i\mu}}{\partial z} + \cdots + p_{nn\tau} \frac{\partial P_{i\mu}}{\partial p_{nn}} = \sum_{\nu=1}^n p_{i\mu\nu}' \frac{d X_\nu}{d x_\tau} \\
\range{i, \mu, \tau = 1 \cdots n}.
\end{gather*}
Since $D$ does not vanish, we can then determine all the $p_{i\mu\nu}'$ as functions of the $z,\allowbreak{} x_i,\allowbreak{} p_i,\allowbreak{} p_{i\nu},\allowbreak{} p_{i\mu\nu}$. Clearly, the apparently different values we get in this way for $p_{i\mu\nu}'$, $p_{i\nu\mu}'$, and so on must be identical with one another; otherwise there would be relations among the $z,\allowbreak{} x_i,\allowbreak{} p_i,\allowbreak{} p_{i\nu},\allowbreak{} p_{i\mu\nu}$, which cannot happen as long as $z$ is an arbitrary function of $x_1, \dots, x_n$. If we find $p_{i\nu\mu}' = P_{i\nu\mu}$, then
\hypertarget{lie-tg-II-en-Kap-22-Eq-9}{}
\begin{gather}
z' = Z, \quad x_i' = X_i, \quad p_i' = P_i, \quad p_{i\nu}' = P_{i\nu}, \quad p_{i\mu\nu}' = P_{i\mu\nu} \tag{9} \\
\range{i, \mu, \nu = 1 \cdots n} \notag
\end{gather}
is the transformation that tells us how the third differential quotients of $z$ are transformed under \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)}. This prolonged transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-9}{(9)} is plainly completely defined by the fact that it leaves invariant the system of Pfaffian equations
\hypertarget{lie-tg-II-en-Kap-22-Eq-10}{}
\begin{gather}
\left\{
\begin{gathered}
dz - \sum_{\tau=1}^n p_\tau dx_\tau = 0, \quad dp_i - \sum_{\tau=1}^n p_{i\tau} dx_\tau = 0 \\[0.8ex]
dp_{i\nu} - \sum_{\tau=1}^n p_{i\nu\tau} dx_\tau = 0
\end{gathered}
\right. \tag{10} \\
\range{i, \nu = 1 \cdots n} \notag.
\end{gather}

Continuing in this way, we can reach differential quotients of any order and always find that the $m$-th-order differential quotients of $z'$ can be expressed in terms of $z, x_1, \dots, x_n$ and the differential quotients of $z$ from the first through the $m$-th order. This gives us a number of prolonged transformations, each characterized by leaving invariant a certain system of Pfaffian equations. \textit{The equations of these prolonged} \Folio{383}{Chapter 22}{lie-II-later}{\PrintNumber{383}{383}} \textit{transformations are regular for every system of values $z^0$, $x_i{}^0$, $p_i{}^0$, $p_{i\nu}{}^0$ for which $D$ does not vanish.}

Thus the following holds:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{61}\textit{Every contact transformation}
\begin{gather}
z' = Z(z, x, p), \quad x_i' = X_i(z, x, p), \quad p_i' = P_i(z, x, p) \tag{1} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{of the space $z, x_1, \dots, x_n$ transforms not only the first differential quotients $p_1, \dots, p_n$ of $z$ with respect to the $x$, but also all the higher-order differential quotients of $z$. By taking into account all the differential quotients of $z$ up to a specified order, we get from \hyperlink{lie-tg-II-en-Kap-22-Eq-1}{(1)} a prolonged transformation defined by leaving invariant a certain system of Pfaffian equations.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{96}

Let the equations
\hypertarget{lie-tg-II-en-Kap-22-Eq-11}{}
\begin{equation}
\left\{
\begin{gathered}
z' = Z(z, x, p; a_1, \dots, a_r), \quad x_i' = X_i(z, x, p; a), \\
p_i' = P_i(z, x, p; a) \\
\range{i = 1 \cdots n}
\end{gathered}
\right. \tag{11}
\end{equation}
represent an $r$-term group of contact transformations of the space $z, x_1, \dots, x_n$. We add equations
\hypertarget{lie-tg-II-en-Kap-22-Eq-12}{}
\begin{gather}
p_{i\nu}' = P_{i\nu}(z, x_1, \dots, x_n, p_1, \dots, p_n, p_{11}, \dots, p_{nn}; a_1, \dots, a_r) \tag{12} \\
\range{i, \nu = 1 \cdots n} \notag
\end{gather}
chosen so that \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)} and \hyperlink{lie-tg-II-en-Kap-22-Eq-12}{(12)}, taken together, represent transformations that leave invariant the system of Pfaffian equations
\begin{gather}
dz - \sum_{\nu=1}^n p_\nu dx_\nu = 0, \quad dp_i - \sum_{\nu=1}^n p_{i\nu} dx_\nu = 0 \tag{8} \\
\range{i = 1 \cdots n} \notag.
\end{gather}
In addition, we form the equations
\hypertarget{lie-tg-II-en-Kap-22-Eq-13}{}
\begin{gather}
\left\{
\begin{gathered}
z'' = Z(z', x', p'; b_1, \dots, b_r), \quad x_i'' = X_i(z', x', p'; b) \\
p_i'' = P_i(z', x', p'; b), \quad p_{i\nu}'' = P_{i\nu}(z', x', p', p_{11}', \dots, p_{nn}'; b)
\end{gathered}
\right. \tag{13} \\
\range{i, \nu = 1 \cdots n}. \notag
\end{gather}
If we now execute first the transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)}, \hyperlink{lie-tg-II-en-Kap-22-Eq-12}{(12)} and then \hyperlink{lie-tg-II-en-Kap-22-Eq-13}{(13)}, under our assumptions we get a transformation of the form
\hypertarget{lie-tg-II-en-Kap-22-Eq-14}{}
\begin{equation}
\left\{
\begin{gathered}
z'' = Z(z, x, p; c_1, \dots, c_r), \quad x_i'' = X_i(z, x, p; c) \\
p_i'' = P_i(z, x, p; c), \quad p_{i\nu}'' = Q_{i\nu}(z, x, p, p_{11}, \dots, p_{nn}; a, b) \\
\range{i, \nu = 1 \cdots n},
\end{gathered}
\right. \tag{14}
\end{equation}
\Folio{384}{Chapter 22}{lie-II-later}{\PrintNumber{384}{384}} in which the $c$ denote certain functions of $a_1, \dots, a_r,\allowbreak{} b_1, \dots, b_r$. It is plain that the transformation \hyperlink{lie-tg-II-en-Kap-22-Eq-14}{(14)} in turn leaves the system of Pfaffian equations \hyperlink{lie-tg-II-en-Kap-22-Eq-8}{(8)} invariant, so the function $Q_{i\nu}$ has the form $P_{i\nu}(z,\allowbreak{} x,\allowbreak{} p, \dots; c)$. That is, the $\infty^r$ transformations \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)}, \hyperlink{lie-tg-II-en-Kap-22-Eq-12}{(12)}, which arose by prolonging the transformations of the group \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)}, form an $r$-term transformation group. This \textit{prolonged} group is equally composed with the original group \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)}, for it plainly has the same parameter group as that group.

We can in turn prolong the prolonged group we have found by including the differential quotients of third order of $z$, and so on. In short, we have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{62}\textit{For every $r$-term group}
\begin{equation}
\left\{
\begin{gathered}
z' = Z(z, x, p; a_1, \dots, a_r), \quad x_i' = X_i(z, x, p; a_1, \dots, a_r) \\
p_i' = P_i(z, x, p; a_1, \dots, a_r) \\
\range{i = 1 \cdots n}
\end{gathered}
\right. \tag{11}
\end{equation}
\textit{of contact transformations of the space $z, x_1, \dots, x_n$, not only the variables $z, x, p$ but also the differential quotients of second, third, $\cdots N$-th order of $z$ with respect to the $x$ are transformed by a group equally composed with the original group \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)}.}\EDNote{fn99}{384}{*)}{\textsc{Lie}, Abhandlungen der Kgl. Sächs. Ges. d. W. vol.~XIV, no.~12.}

Let
\begin{equation}
\left\{
\begin{gathered}
z' = Z(z, x, p; a_1, \dots, a_r), \quad x_i' = X_i(z, x, p; a), \\
p_i' = P_i(z, x, p; a) \\
\range{i = 1 \cdots n}
\end{gathered}
\right. \tag{11}
\end{equation}
again be an $r$-term group of contact transformations of the space $z, x_1, \dots, x_n$, and let it be generated by the $r$ independent infinitesimal contact transformations
\begin{gather*}
B_\kappa f = \zeta_\kappa(z, x, p) \frac{\partial f}{\partial z} + \sum_{\nu=1}^n \xi_{\kappa\nu}(z, x, p) \frac{\partial f}{\partial x_\nu} + \sum_{\nu=1}^n \pi_{\kappa\nu}(z, x, p) \frac{\partial f}{\partial p_\nu} \\
\range{\kappa = 1 \cdots r}.
\end{gather*}
Let the identity transformation of group \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)} have parameters $a_1{}^0, \dots, a_r{}^0$, and let the requirements on pp.~14--17 and 74 of Vol.~I be satisfied.

Under these assumptions, by Vol.~I, p.~33, Theorem~3, equations \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)} give equations of the form \Folio{385}{Chapter 22}{lie-II-later}{\PrintNumber{385}{385}}
\hypertarget{lie-tg-II-en-Kap-22-Eq-15}{}
\begin{equation}
\left\{
\begin{gathered}
\begin{aligned}
\zeta_\kappa(z', x', p') &= \sum_{j=1}^r \alpha_{\kappa j}(a) \cdot \frac{\partial z'}{\partial a_j} \\
\xi_{\kappa i}(z', x', p') &= \sum_{j=1}^r \alpha_{\kappa j}(a) \cdot \frac{\partial x_i'}{\partial a_j} \\
\pi_{\kappa i}(z', x', p') &= \sum_{j=1}^r \alpha_{\kappa j}(a) \cdot \frac{\partial p_i'}{\partial a_j}
\end{aligned} \\
\range{\kappa = 1 \cdots r;\; i = 1 \cdots n},
\end{gathered}
\right. \tag{15}
\end{equation}
where the determinant of the $\alpha_{\kappa j}(a)$ does not vanish for $a_1 = a_1{}^0,\allowbreak{} \allowbreak{}\dots, a_r = a_r{}^0$.

Now if
\hypertarget{lie-tg-II-en-Kap-22-Eq-16}{}
\begin{equation}
\left\{
\begin{gathered}
z' = Z(z, x, p; a), \quad x_i' = X_i(z, x, p; a), \quad p_i' = P_i(z, x, p; a) \\
p_{i\nu}' = P_{i\nu}(z, x, p, p_{11}, \dots, p_{nn}; a) \\
\range{i, \nu = 1 \cdots n}
\end{gathered}
\right. \tag{16}
\end{equation}
is the prolonged group corresponding to \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)}, then by \hyperlink{lie-tg-II-en-Kap-22-Eq-16}{(16)} we have equations of the form
\hypertarget{lie-tg-II-en-Kap-22-Eq-17}{}
\begin{equation}
\left\{
\begin{gathered}
\begin{aligned}
\bar{\zeta}_\kappa(z', x', p', p_{11}', \dots, p_{nn}') &= \sum_{j=1}^r \bar{\alpha}_{\kappa j}(a) \cdot \frac{\partial z'}{\partial a_j} \\
\bar{\xi}_{\kappa i}(z', x', p', p_{11}', \dots, p_{nn}') &= \sum_{j=1}^r \bar{\alpha}_{\kappa j}(a) \cdot \frac{\partial x_i'}{\partial a_j} \\
\bar{\pi}_{\kappa i}(z', x', p', p_{11}', \dots, p_{nn}') &= \sum_{j=1}^r \bar{\alpha}_{\kappa j}(a) \cdot \frac{\partial p_i'}{\partial a_j}
\end{aligned} \\
\range{\kappa = 1 \cdots r;\; i = 1 \cdots n}
\end{gathered}
\right. \tag{17}
\end{equation}
\hypertarget{lie-tg-II-en-Kap-22-Eq-17p}{}
\begin{gather}
\pi_{\kappa i\nu}(z', x', p', p_{11}', \dots, p_{nn}') = \sum_{j=1}^r \bar{\alpha}_{\kappa j}(a) \cdot \frac{\partial p_{i\nu}'}{\partial a_j} \tag{17$'$} \\
\range{\kappa = 1 \cdots r;\; i, \nu = 1 \cdots n}. \notag
\end{gather}
From \hyperlink{lie-tg-II-en-Kap-22-Eq-17}{(17)} we see that the $\bar{\zeta}_\kappa,\allowbreak{} \bar{\xi}_{\kappa i},\allowbreak{} \bar{\pi}_{\kappa i}$ depend only on $z', x', p'$, not on $p_{11}', \dots, p_{nn}'$. Since the functions $\zeta_\kappa,\allowbreak{} \xi_{\kappa i},\allowbreak{} \pi_{\kappa i},\allowbreak{} \alpha_{\kappa j}(a)$ are uniquely determined by equations \hyperlink{lie-tg-II-en-Kap-22-Eq-15}{(15)}, and equations \hyperlink{lie-tg-II-en-Kap-22-Eq-15}{(15)} and \hyperlink{lie-tg-II-en-Kap-22-Eq-17}{(17)} are formed in the same way, we get
\begin{gather*}
\bar{\zeta}_\kappa = \zeta_\kappa, \quad \bar{\xi}_{\kappa j} = \xi_{\kappa j}, \quad \bar{\pi}_{\kappa j} = \pi_{\kappa j}, \quad \bar{\alpha}_{\kappa j}(a) = \alpha_{\kappa j}(a) \\
\range{\kappa, j = 1 \cdots r}. \Sic{2-K106} \end{gather*}
Consequently, the determinant of the $\bar{\alpha}_{\kappa j}(a)$ also does not vanish for $a_1 = a_1{}^0,\allowbreak{} \allowbreak{}\dots, a_r = a_r{}^0$, and so from equations \hyperlink{lie-tg-II-en-Kap-22-Eq-17}{(17)}, \hyperlink{lie-tg-II-en-Kap-22-Eq-17p}{$(17')$} we can conclude (Vol.~I, p.~74) that the prolonged group \hyperlink{lie-tg-II-en-Kap-22-Eq-16}{(16)} is itself generated by the $r$ independent infinitesimal transformations \Folio{386}{Chapter 22}{lie-II-later}{\PrintNumber{386}{386}}
\begin{gather*}
\zeta_\kappa \frac{\partial f}{\partial z} + \sum_{i=1}^n \xi_{\kappa i} \frac{\partial f}{\partial x_i} + \sum_{i=1}^n \pi_{\kappa i} \frac{\partial f}{\partial p_i} + \\
+ \sum_{i=1}^n \sum_{\nu=1}^i \pi_{\kappa i\nu} \frac{\partial f}{\partial p_{i\nu}}.
\end{gather*}
But these infinitesimal transformations have the form
\begin{gather*}
B_\kappa^{(1)} f = B_\kappa f + \sum_{i=1}^n \sum_{\nu=1}^i \pi_{\kappa i\nu} \frac{\partial f}{\partial p_{i\nu}} \\
\range{\kappa = 1 \cdots r}.
\end{gather*}

\textit{The prolonged group \hyperlink{lie-tg-II-en-Kap-22-Eq-16}{(16)} is thus generated by $r$ independent infinitesimal transformations that arise by prolonging the infinitesimal transformations of the original group \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)}.}

To actually compute the $B_\kappa^{(1)} f$, recall that the system of Pfaffian equations
\begin{gather}
dz - \sum_{\nu=1}^n p_\nu dx_\nu = 0, \quad dp_i - \sum_{\nu=1}^n p_{i\nu} dx_\nu = 0 \tag{8} \\
\range{i = 1 \cdots n} \notag
\end{gather}
admits all the finite and hence all the infinitesimal transformations of the prolonged group \hyperlink{lie-tg-II-en-Kap-22-Eq-16}{(16)}. We conclude from this that there are relations of the form
\begin{gather*}
B_\kappa^{(1)} \left( dp_i - \sum_{\nu=1}^n p_{i\nu} dx_\nu \right) = \sigma_{\kappa i} \left( dz - \sum_{\nu=1}^n p_\nu dx_\nu \right) + \\
+ \sum_{j=1}^n \tau_{\kappa ij} \left( dp_j - \sum_{\nu=1}^n p_{j\nu} dx_\nu \right).
\end{gather*}
The left-hand sides of these relations have the form
\[
d\pi_{\kappa i} - \sum_{\nu=1}^n \pi_{\kappa i\nu} dx_\nu - \sum_{\nu=1}^n p_{i\nu} d\xi_{\kappa\nu}.
\]
Comparing the coefficients on the two sides, we first find the $\sigma_{\kappa i},\allowbreak{} \tau_{\kappa ij}$ and then get
\hypertarget{lie-tg-II-en-Kap-22-Eq-18}{}
\begin{gather}
\pi_{\kappa i\nu} = \frac{d\pi_{\kappa i}}{dx_\nu} - \sum_{j=1}^n p_{ij} \frac{d\xi_{\kappa j}}{dx_\nu} \tag{18} \\
\range{\kappa = 1 \cdots r;\; i, \nu = 1 \cdots n}, \notag
\end{gather}
where as usual we set
\[
\frac{\partial U}{\partial x_\nu} + p_\nu \frac{\partial U}{\partial z} + \sum_{\mu=1}^n p_{\mu\nu} \frac{\partial U}{\partial p_\mu} = \frac{dU}{dx_\nu}.
\]
\Folio{387}{Chapter 22}{lie-II-later}{\PrintNumber{387}{387}} This determines the $\pi_{\kappa i\nu}$. The very nature of the matter makes it clear that they are only apparently overdetermined, since the quantities $z,\allowbreak{} x,\allowbreak{} p,\allowbreak{} p_{11}, \dots, p_{nn}$ are not linked by relations.

Among the $r$ independent infinitesimal transformations
\begin{gather*}
B_\kappa^{(1)} f = B_\kappa f + \sum_{i=1}^n \sum_{\nu=1}^i \pi_{\kappa i\nu} \frac{\partial f}{\partial p_{i\nu}} \\
\range{\kappa = 1 \cdots r}
\end{gather*}
of the prolonged group \hyperlink{lie-tg-II-en-Kap-22-Eq-16}{(16)}, we now have relations of the form
\begin{align*}
{}[B_\kappa^{(1)}, B_j^{(1)}] &= \sum_{s=1}^r c'_{\kappa j s} B_s^{(1)} f \\
&= \sum_{s=1}^r c'_{\kappa j s} \left( B_s f + \sum_{\tau=1}^n \sum_{\nu=1}^\tau  \pi_{s\tau\nu} \frac{\partial f}{\partial p_{\tau\nu}} \right). \Sic{2-K108} \end{align*}
On the other hand, however, we have
\begin{align*}
{}[B_\kappa^{(1)}, B_j^{(1)}] &= [B_\kappa, B_j] + \sum_{\tau=1}^n \sum_{\nu=1}^\tau  \psi_{\kappa j\tau\nu} \frac{\partial f}{\partial p_{\tau\nu}} \\
&= \sum_{s=1}^r c_{\kappa j s} B_s f + \sum_{\tau=1}^n \sum_{\nu=1}^\tau  \psi_{\kappa j\tau\nu} \frac{\partial f}{\partial p_{\tau\nu}},
\end{align*}
so we get
\begin{gather*}
\sum_{s=1}^r c_{\kappa j s} B_s f + \sum_{\tau=1}^n \sum_{\nu=1}^\tau  \psi_{\kappa j\tau\nu} \frac{\partial f}{\partial p_{\tau\nu}} = \\
= \sum_{s=1}^r c'_{\kappa j s} B_s f + \sum_{\tau=1}^n \sum_{\nu=1}^\tau  \sum_{s=1}^r c'_{\kappa j s} \pi_{s\tau\nu} \frac{\partial f}{\partial p_{\tau\nu}}, \Sic{2-K108} \end{gather*}
from which it follows at once that $c'_{\kappa j s} = c_{\kappa j s}$. In this way too we see what we already saw above (\hyperlink{lie-tg-II-en-S-384}{p.~384}): the prolonged group \hyperlink{lie-tg-II-en-Kap-22-Eq-16}{(16)} is equally composed with the original group \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)}.

Of course, exactly the same reasoning applies when we have prolonged the group \hyperlink{lie-tg-II-en-Kap-22-Eq-11}{(11)} by including all the differential quotients of $z$ up to a certain order. We can therefore say:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{63}\textit{If the $r$-term group}
\begin{gather}
z' = Z(z, x, p; a), \quad x_i' = X_i(z, x, p; a), \quad p_i' = P_i(z, x, p; a) \tag{11} \\
\range{i = 1 \cdots n} \notag
\end{gather}
\textit{of contact transformations of the space $z, x_1, \dots, x_n$ is generated by $r$ independent infinitesimal transformations $B_1 f, \dots, B_r f$ and is prolonged by including all the differential quotients of $z$ through order $N$, then the resulting prolonged group is also generated by $r$ independent infinitesimal transformations} \Folio{388}{Chapter 22}{lie-II-later}{\PrintNumber{388}{388}}
\[
B_1^{(N-1)} f, \dots, B_r^{(N-1)} f.
\]
\textit{If the $B_\kappa f$ satisfy the relations}
\[
[B_\kappa, B_j] = \sum_{s=1}^r c_{\kappa j s} B_s f \range{\kappa, j = 1 \cdots r},
\]
\textit{then the $B_\kappa^{(N-1)} f$ satisfy the same relations}
\[
[B_\kappa^{(N-1)}, B_j^{(N-1)}] = \sum_{s=1}^r c_{\kappa j s} B_s^{(N-1)} f \range{\kappa, j = 1 \cdots r}.
\]

If we choose the number $N$ large enough, the complete system
\[
B_1^{(N-1)} f = 0, \dots, B_r^{(N-1)} f = 0
\]
will always have solutions. These solutions are then invariants of the prolonged group $B_1^{(N-1)} f, \dots, B_r^{(N-1)} f$, and we take them as \textit{differential invariants} of the original group of contact transformations $B_1 f, \dots, B_r f$. Thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{64}\textit{Every finite continuous group of contact transformations of the space $z, x_1, \dots, x_n$ determines an infinite series of differential invariants that can be defined as the solutions of complete systems.}\EDNote{fn100}{388}{*)}{Lie, Abhandlungen der Kgl. Sächs. Ges. d. W. vol.~XIV, no.~12.}

If we know the finite equations of the original group, we also know the finite equations of every corresponding prolonged group. We can therefore form all the invariants of the latter, that is, all the differential invariants of the original group, without integration (cf. Vol.~I, p.~218, Theorem~35). In any case, once we know a sufficient number of differential invariants, we can produce arbitrarily many new ones by differentiation. But we will not go into this point any further.

Every system of equations that remains invariant under a prolonged group of course represents a system of differential equations that admits the original group. All such systems can be found by the rules of Chap.~14 of Vol.~I, and without integration if the finite equations of the original group are given. But for each such system of equations we still have to check separately whether it satisfies the integrability conditions. Naturally, nothing general can be said about that.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{389}{Chapter 23}{lie-II-later}{\PrintNumber{389}{389}}

\LieAbtheilung{lie-tg-II-en}{V}{}{Part V. Special Investigations on Groups of Contact Transformations}

In the preceding Part we dealt with the general theory of finite continuous groups of contact transformations. In the present Part we will treat some particularly important special classes of such groups.

We begin by finding all irreducible groups of contact transformations of the plane. We will find a six-term, a seven-term, and a ten-term group of this kind and will show that every irreducible group of contact transformations of the plane is similar to one of these three groups under a contact transformation. In particular, by a suitable contact transformation we are able to turn the ten-term group into the group consisting of all contact transformations of the plane that transfer circles to circles. We also find the largest subgroups contained in the ten-term group, among them the two irreducible groups with six and seven parameters (\hyperlink{lie-tg-II-en-Kap-23}{Chapters~23} and \hyperlink{lie-tg-II-en-Kap-24}{24}).

When we transfer the investigations just outlined to the space of $n$ dimensions, we find not all irreducible groups of contact transformations of that space, but still three of the most important. Note in particular that in every space of a given number of dimensions we get a \textit{simple} group of this kind (\hyperlink{lie-tg-II-en-Kap-25}{Chapter~25}).

Finally, in the last chapter of the Part~(\hyperlink{lie-tg-II-en-Kap-26}{Chapter~26}) we derive a remarkable proposition that is of great value in finding certain groups of contact transformations of $n$-times extended space.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{23}{Determination of All Irreducible Groups of Contact Transformations of the Plane.}{Chapter 23. Determination of All Irreducible Groups of Contact Transformations of the Plane.}

If we choose $z, x$ as coordinates of the points of a plane and
\[
z, x, y = \frac{dz}{dx}
\]
\Folio{390}{Chapter 23}{lie-II-later}{\PrintNumber{390}{390}} as coordinates of the line elements, then by \hyperlink{lie-tg-II-en-Kap-1}{Chapter~1} the contact transformations of that plane are the transformations in $z, x, y$ that leave the Pfaffian equation $dz - y dx = 0$ invariant.

The groups of contact transformations of the plane fall into two categories: they are either \textit{reducible} or \textit{irreducible}. The former are similar under contact transformations to groups of (prolonged) point transformations of the plane, the latter are not (cf. \hyperlink{lie-tg-II-en-Kap-21}{Chap.~21}). Now since we find all groups of \textit{point} transformations of the plane in Vol.~III, \textit{we may confine ourselves here to the irreducible groups of contact transformations of the plane.}\EDNote{fn101}{390}{*)}{The results derived in this chapter were first stated and proved in \textsc{Sophus Lie}'s papers ``Ueber Gruppen von Transformationen'' and ``Theorie der Transformationsgruppen'', Göttinger Nachr. Dec. 1874 and Archiv for Math. vols.~3 and 4, Christiania 1878 and 1879.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{97}

To rule out the reducible groups from the outset, we first need to recall the conditions under which a given group of contact transformations of the plane is reducible. We do this by applying what we developed in \hyperlink{lie-tg-II-en-Kap-21}{Chapter~21} to the particular case of the plane and then adding a few remarks that arise in this very case.

Let
\begin{gather*}
B_\kappa f = \xi_\kappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\kappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\kappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\kappa = 1 \cdots r}
\end{gather*}
be independent infinitesimal transformations of an $r$-term group of contact transformations of the plane $x, z$. By \hyperlink{lie-tg-II-en-S-376}{p.~376}, this group is reducible if and only if the $\infty^{3}$ line elements of the plane can be arranged into $\infty^{2}$ element-$M_1$'s whose totality remains invariant under the group while the individual element-$M_1$'s in it are permuted. We can state this condition for the reducibility of the group $B_1 f, \dots, B_r f$ analytically as follows (cf. \hyperlink{lie-tg-II-en-S-377}{p.~377}): \textit{It is necessary and sufficient that there be two independent functions $u$ and $v$ of $x, z, y$ which are in involution}
\hypertarget{lie-tg-II-en-Kap-23-Eq-1}{}
\begin{equation}
[u v] = \frac{\partial u}{\partial y} \left( \frac{\partial v}{\partial x} + y \frac{\partial v}{\partial z} \right) - \frac{\partial v}{\partial y} \left( \frac{\partial u}{\partial x} + y \frac{\partial u}{\partial z} \right) \equiv 0
\tag{1} \Sic{2-K109} \end{equation}
\Folio{391}{Chapter 23}{lie-II-later}{\PrintNumber{391}{391}} \textit{and which also satisfy $2r$ relations of the form}
\hypertarget{lie-tg-II-en-Kap-23-Eq-2}{}
\begin{gather}
B_\kappa u = \varphi_\kappa(u, v), \quad B_\kappa v = \chi_\kappa(u, v) \tag{2} \\
\range{\kappa = 1 \cdots r} \notag.
\end{gather}
The equations $u = \mathrm{const.}$, $v = \mathrm{const.}$ then represent a family of $\infty^{2}$ element-$M_1$'s invariant under the group.

By \hyperlink{lie-tg-II-en-S-377}{p.~377}, we can also put it this way:

\textit{Our group $B_1 f, \dots, B_r f$ is reducible if and only if it leaves invariant a linear partial differential equation}
\hypertarget{lie-tg-II-en-Kap-23-Eq-3}{}
\begin{equation}
\alpha(x, z, y) \frac{\partial f}{\partial x} + \gamma(x, z, y) \frac{\partial f}{\partial z} + \beta(x, z, y) \frac{\partial f}{\partial y} = 0
\tag{3}
\end{equation}
\textit{any two independent solutions of which are in involution.}

Let \hyperlink{lie-tg-II-en-Kap-23-Eq-3}{(3)} be a linear partial differential equation with two independent solutions $u$ and $v$ in involution. On the one hand, we then have identically
\begin{gather*}
\alpha \frac{\partial u}{\partial x} + \gamma \frac{\partial u}{\partial z} + \beta \frac{\partial u}{\partial y} \equiv 0 \\
\alpha \frac{\partial v}{\partial x} + \gamma \frac{\partial v}{\partial z} + \beta \frac{\partial v}{\partial y} \equiv 0,
\end{gather*}
from which it follows that
\hypertarget{lie-tg-II-en-Kap-23-Eq-4}{}
\begin{equation}
\frac{\alpha}{\frac{\partial u}{\partial y} \frac{\partial v}{\partial z} - \frac{\partial v}{\partial y} \frac{\partial u}{\partial z}} \equiv \frac{\gamma}{\frac{\partial v}{\partial y} \frac{\partial u}{\partial x} - \frac{\partial u}{\partial y} \frac{\partial v}{\partial x}} \equiv \frac{\beta}{\frac{\partial u}{\partial z} \frac{\partial v}{\partial x} - \frac{\partial v}{\partial z} \frac{\partial u}{\partial x}}.
\tag{4}
\end{equation}
On the other hand, because $u$ and $v$ are in involution, we have
\hypertarget{lie-tg-II-en-Kap-23-Eq-5}{}
\begin{equation}
\frac{\partial u}{\partial y} \frac{\partial v}{\partial x} - \frac{\partial v}{\partial y} \frac{\partial u}{\partial x} + y \left( \frac{\partial u}{\partial y} \frac{\partial v}{\partial z} - \frac{\partial v}{\partial y} \frac{\partial u}{\partial z} \right) \equiv 0.
\tag{5}
\end{equation}
From this we see that the first two denominators in equations \hyperlink{lie-tg-II-en-Kap-23-Eq-4}{(4)} are either both zero or both nonzero. In the first case we must have $\alpha = \gamma = 0$; in the second we get $\gamma \equiv \alpha y$. In both cases, then, the differential equation \hyperlink{lie-tg-II-en-Kap-23-Eq-3}{(3)} has the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-3p}{}
\begin{equation}
\alpha(x, z, y) \cdot \left( \frac{\partial f}{\partial x} + y \frac{\partial f}{\partial z} \right) + \beta(x, z, y) \cdot \frac{\partial f}{\partial y} = 0,
\tag{3$'$}
\end{equation}
where of course $\alpha$ and $\beta$ must not vanish simultaneously.

Conversely, it is easy to see that two independent solutions $u$ and $v$ of a differential equation of the form \hyperlink{lie-tg-II-en-Kap-23-Eq-3p}{$(3')$} are always in involution. Indeed, the identities \Folio{392}{Chapter 23}{lie-II-later}{\PrintNumber{392}{392}}
\begin{gather*}
\alpha \left( \frac{\partial u}{\partial x} + y \frac{\partial u}{\partial z} \right) + \beta \frac{\partial u}{\partial y} \equiv 0 \\
\alpha \left( \frac{\partial v}{\partial x} + y \frac{\partial v}{\partial z} \right) + \beta \frac{\partial v}{\partial y} \equiv 0
\end{gather*}
plainly imply the relation of involution \hyperlink{lie-tg-II-en-Kap-23-Eq-5}{(5)} between $u$ and $v$, since $\alpha$ and $\beta$ do not both vanish.

What we have said proves the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{23}{1}\textit{An $r$-term group}
\begin{gather*}
B_\kappa f = \xi_\kappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\kappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\kappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\kappa = 1 \cdots r}
\end{gather*}
\textit{of contact transformations of the plane $x, z$ is reducible if and only if it leaves invariant a linear partial differential equation of the form}
\begin{equation}
\alpha(x, z, y) \cdot \left( \frac{\partial f}{\partial x} + y \frac{\partial f}{\partial z} \right) + \beta(x, z, y) \cdot \frac{\partial f}{\partial y} = 0.
\tag{3$'$} \Sic{2-K110} \end{equation}

In particular, a reducible group $B_1 f, \dots, B_r f$ of contact transformations can also consist entirely of (prolonged) point transformations of the plane $x, z$. Let us note that this happens if and only if the group leaves invariant a differential equation of the form \hyperlink{lie-tg-II-en-Kap-23-Eq-3p}{$(3')$} in which the function $\alpha$ vanishes, hence a differential equation all of whose solutions are free of $y$; for only on this assumption does the group leave invariant the family of $\infty^{2}$ element-$M_1$'s formed by all the points of the plane $x, z$. ---

We can give \hyperlink{lie-tg-II-en-Kap-23-Satz-1}{Proposition~1} yet another form. The linear partial differential equation
\begin{equation}
\alpha(x, z, y) \frac{\partial f}{\partial x} + \gamma(x, z, y) \frac{\partial f}{\partial z} + \beta(x, z, y) \frac{\partial f}{\partial y} = 0
\tag{3}
\end{equation}
and the simultaneous system
\hypertarget{lie-tg-II-en-Kap-23-Eq-6}{}
\begin{equation}
\frac{dx}{\alpha} = \frac{dz}{\gamma} = \frac{dy}{\beta}
\tag{6}
\end{equation}
are invariantly linked: that is, any transformation in the variables $x, z, y$ that leaves \hyperlink{lie-tg-II-en-Kap-23-Eq-3}{(3)} invariant also leaves \hyperlink{lie-tg-II-en-Kap-23-Eq-6}{(6)} invariant, and conversely. We can therefore also say:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{23}{2}\textit{For an $r$-term group}
\begin{gather*}
B_\kappa f = \xi_\kappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\kappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\kappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\kappa = 1 \cdots r}
\end{gather*}
\Folio{393}{Chapter 23}{lie-II-later}{\PrintNumber{393}{393}} \textit{of contact transformations of the plane $x, z$ to be reducible, it is necessary and sufficient that it leave invariant a simultaneous system of the form}
\hypertarget{lie-tg-II-en-Kap-23-Eq-7}{}
\begin{equation}\tag{7}
\frac{dx}{\alpha(x, z, y)} = \frac{dz}{y \cdot \alpha(x, z, y)} = \frac{dy}{\beta(x, z, y)}.
\end{equation}

Finally, we want to prove the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{23}{3}\textit{An irreducible group}
\begin{gather*}
B_\kappa f = \xi_\kappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\kappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\kappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\kappa = 1 \cdots r}
\end{gather*}
\textit{of contact transformations of the plane $x, z$ leaves no Pfaffian equation}
\[
\lambda(x, z, y) \cdot dx + \nu(x, z, y) \cdot dz + \mu(x, z, y) \cdot dy = 0
\]
\textit{invariant apart from the equation $dz - ydx = 0$.}

For if the group left invariant the two distinct Pfaffian equations
\[
dz - ydx = 0, \qquad \lambda dx + \nu dz + \mu dy = 0,
\]
it would also leave invariant the simultaneous system
\[
\frac{dx}{\mu} = \frac{dz}{y \cdot \mu} = \frac{dy}{-\lambda - y \cdot \nu}
\]
they determine, and so, by \hyperlink{lie-tg-II-en-Kap-23-Satz-2}{Proposition~2}, it would not be irreducible, contrary to the assumption of the proposition we are proving.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{98}

Until now we have always taken the quantities $x, z, y$ to be coordinates of the line elements in the plane $x, z$, but we can also interpret them as point coordinates in a thrice-extended space. We will do that now, first making clear to ourselves the connection between these two points of view.

Under the new interpretation, each line element of the plane $x, z$ corresponds to a point in the space $x, z, y$. Each element-$M_1$ of the plane $x, z$ corresponds in the space $x, z, y$ to a curve satisfying the Pfaffian equation $dz - ydx = 0$, whether the element-$M_1$ in question consists of all the elements of a curve or all the elements of a point of the plane $x, z$. Conversely, to every curve of the space $x, z, y$ that satisfies $dz - ydx = 0$ there corresponds an element-$M_1$ of the plane $x, z$. If, then, we call every curve of the space $x, z, y$ that satisfies the Pfaffian equation $dz - ydx = 0$ \Folio{394}{Chapter 23}{lie-II-later}{\PrintNumber{394}{394}} an integral curve of this equation, we can say: \textit{The element-$M_1$'s of the plane $x, z$ are represented in the space $x, z, y$ by the integral curves of the Pfaffian equation $dz - ydx = 0$, and conversely} (cf. \hyperlink{lie-tg-II-en-S-14}{p.~14}).

The equation $dz - ydx = 0$, for its part, has a very simple geometrical meaning for the space $x, z, y$. It assigns to each of the $\infty^{3}$ points $x, z, y$ of this space $\infty^{1}$ directions of progress $dx : dy : dz$, which form a plane pencil. The totality of the $\infty^{3}$ pencils of directions so defined is plainly the whole geometrical picture of the Pfaffian equation $dz - ydx = 0$.

A curve of the space $x, z, y$ thus satisfies the Pfaffian equation $dz - ydx = 0$ or, what comes to the same thing, is an integral curve of this equation, if at each point of the curve the direction given by the tangent to the curve there lies in the pencil of directions associated to that point.

On the other hand, in the space $x, z, y$ a contact transformation of the plane $x, z$ represents a point transformation that leaves invariant the totality of the pencils of directions just discussed, and conversely every point transformation of the space $x, z, y$ that leaves the totality of these pencils invariant corresponds to a contact transformation of the plane $x, z$. Every such point transformation of the space $x, z, y$ transfers integral curves of the Pfaffian equation $dz - ydx = 0$ to integral curves again, and conversely every point transformation of the space $x, z, y$ that turns integral curves of $dz - ydx = 0$ into integral curves again is the image of a contact transformation of the plane $x, z$ (cf. \hyperlink{lie-tg-II-en-S-15}{p.~15} f.).

A reducible group of contact transformations of the plane $x, z$ appears in the space $x, z, y$ as an imprimitive group of point transformations: after all, it leaves invariant a linear partial differential equation of the particular form
\[
\alpha \frac{\partial f}{\partial x} + \alpha y \frac{\partial f}{\partial z} + \beta \frac{\partial f}{\partial y} = 0
\]
or, what comes to the same thing, a simultaneous system of the form
\begin{equation}\tag{7}
\frac{dx}{\alpha(x, z, y)} = \frac{dz}{y \cdot \alpha(x, z, y)} = \frac{dy}{\beta(x, z, y)}.
\end{equation}

Our problem of finding all irreducible groups of contact transformations of the plane $x, z$ can thus also be stated this way: \textit{we must find all groups of point transformations of the space} \Folio{395}{Chapter 23}{lie-II-later}{\PrintNumber{395}{395}} \textit{$x, z, y$ that leave the Pfaffian equation $dz - ydx = 0$ invariant but do not leave invariant a simultaneous system of the particular form \hyperlink{lie-tg-II-en-Kap-23-Eq-7}{(7)}.} The second of these two conditions could also be put as follows: \textit{No family of $\infty^{2}$ integral curves of the equation $dz - ydx = 0$ is to remain invariant under the group.}

Since by \hyperlink{lie-tg-II-en-Kap-23-Satz-3}{Proposition~3}, \hyperlink{lie-tg-II-en-S-393}{p.~393}, an irreducible group $B_1 f, \dots, B_r f$ of contact transformations of the plane $x, z$ leaves invariant only the one Pfaffian equation $dz - ydx = 0$, we can easily see that any such group, as a group of point transformations of the space $x, z, y$, is \textit{transitive}. If it were not, there would necessarily be in the space $x, z, y$ a family of $\infty^{1}$ surfaces $\psi(x,\allowbreak{} z,\allowbreak{} y) = \mathrm{const.}$ invariant under the group, and from this it would follow that the Pfaffian equation $d\psi = 0$, which is plainly different from $dz - ydx = 0$, remains invariant under the group. That is just what \hyperlink{lie-tg-II-en-Kap-23-Satz-3}{Proposition~3} rules out. Thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{23}{4}\textit{Every irreducible group}
\begin{gather*}
B_\kappa f = \xi_\kappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\kappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\kappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\kappa = 1 \cdots r}
\end{gather*}
\textit{of contact transformations of the plane $x, z$, viewed as a group of point transformations of the space $x, z, y$, is \emph{transitive}.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{99}

Let
\begin{gather*}
B_\kappa f = \xi_\kappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\kappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\kappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\kappa = 1 \cdots r}
\end{gather*}
again be independent infinitesimal transformations of an $r$-term group of contact transformations of the plane $x, z$.

Since we are concerned only with irreducible groups and since by the proposition just proved every irreducible group of contact transformations of the plane $x, z$ must be transitive as a group of the space $x, z, y$, we will make the additional assumption \textit{that the group $B_1 f, \dots, B_r f$ is transitive as a group of the space $x, z, y$.} We will then have to find under what conditions this group $B_1 f, \dots, B_r f$ is at the same time irreducible.

For a moment we regard $x, z, y$ as functions of an auxiliary variable $t$, which is not transformed by our group, and prolong the group by including the differential quotients \Folio{396}{Chapter 23}{lie-II-later}{\PrintNumber{396}{396}}
\[
\frac{dx}{dt} = x', \quad \frac{dz}{dt} = z', \quad \frac{dy}{dt} = y'.
\]

In this way we get (cf. Vol.~I, p.~524 f.) a new $r$-term group in the variables $x, y, z, x', y', z'$ with the $r$ independent infinitesimal transformations
\begin{gather*}
B_\kappa' f = B_\kappa f + \xi_\kappa' \frac{\partial f}{\partial x'} + \zeta_\kappa' \frac{\partial f}{\partial z'} + \eta_\kappa' \frac{\partial f}{\partial y'} \\
\range{\kappa = 1 \cdots r},
\end{gather*}
where $\xi_\kappa'$ is short for
\[
x' \frac{\partial \xi_\kappa}{\partial x} + z' \frac{\partial \xi_\kappa}{\partial z} + y' \frac{\partial \xi_\kappa}{\partial y}, \Sic{2-K111} \]
while $\zeta_\kappa',\allowbreak{} \eta_\kappa'$ have corresponding meanings.

We can take $x', z', y'$ as homogeneous coordinates of the directions through the point $x, z, y$, and thus take the six quantities $x, z, y, x', z', y'$ as the determination pieces of the line elements of the space $x, z, y$ (loc. cit., p.~525). Under this interpretation, the group $B_1' f, \dots, B_r' f$ tells us how the group $B_1 f, \dots, B_r f$ transforms the line elements of the space $x, z, y$.

It makes no difference, incidentally, whether we take the quantities $x, z, y, x', z', y'$ or the quantities $x, z, y, dx, dz, dy$ as coordinates of the line elements of the space $x, z, y$. For the group $B_1' f, \dots, B_r' f$ plainly transforms $x, z, y, x', z', y'$ in just the same way as the group $B_1 f, \dots, B_r f$ transforms the quantities $x, z, y, dx, dz, dy$. Now since $B_1 f, \dots, B_r f$, as a group of contact transformations of the plane $x, z$, leaves the Pfaffian equation $dz - ydx = 0$ invariant, it is clear that under the prolonged group $B_1' f, \dots, B_r' f$ the equation
\[
z' - y \cdot x' = 0
\]
remains invariant.

Now imagine that in the $B_\kappa f$ we expand the $\xi_\kappa,\allowbreak{} \zeta_\kappa,\allowbreak{} \eta_\kappa$ in powers of $x - x_0,\allowbreak{} z - z_0,\allowbreak{} y - y_0$, taking $x_0, z_0, y_0$ to be a \textit{point in general position}, that is, one at which the $\xi_\kappa,\allowbreak{} \zeta_\kappa,\allowbreak{} \eta_\kappa$ behave regularly (Vol.~I, p.~118) and which, moreover, neither itself remains invariant under the group $B_1 f, \dots, B_r f$ nor lies on an invariant curve or invariant surface of the space $x, z, y$. There certainly are such points $x_0, z_0, y_0$, since by assumption $B_1 f, \dots, B_r f$ is transitive as a group of the space $x, z, y$.

Among the infinitesimal transformations $e_1 B_1 f + \cdots + e_r B_r f$ we consider in particular those that leave the point $x_0, z_0, y_0$ invariant, or in other words those in whose series expansions in powers of $x - x_0,\allowbreak{} z - z_0,\allowbreak{} y - y_0$ only terms of first and higher orders \Folio{397}{Chapter 23}{lie-II-later}{\PrintNumber{397}{397}} occur. Because the group $B_1 f, \dots, B_r f$ is transitive, it contains exactly $r - 3$ independent transformations of this kind (see Vol.~I, p.~217), say the following:
\begin{gather*}
\mathsf{B}_j f = \mathfrak{x}_j \frac{\partial f}{\partial x} + \mathfrak{z}_j \frac{\partial f}{\partial z} + \mathfrak{y}_j \frac{\partial f}{\partial y} \\
\range{j = 1 \cdots r - 3},
\end{gather*}
where, for example, if we drop the terms of second and higher orders, $\mathfrak{x}_j$ has the form
\[
\mathfrak{x}_j = a_{j1}(x - x_0) + a_{j2}(z - z_0) + a_{j3}(y - y_0) + \cdots,
\]
while $\mathfrak{z}_j$ and $\mathfrak{y}_j$ are formed in the same way. Of course, $\mathsf{B}_1 f, \dots, \mathsf{B}_{r-3} f$ generate an $(r - 3)$-term subgroup of the group $B_1 f, \dots, B_r f$.

If we prolong the $\mathsf{B}_j f$ just as we did the $B_\kappa f$ before, we get $r - 3$ independent infinitesimal transformations of the form
\begin{gather*}
\mathsf{B}_j' f = \mathsf{B}_j f + \mathfrak{x}_j' \frac{\partial f}{\partial x'} + \mathfrak{z}_j' \frac{\partial f}{\partial z'} + \mathfrak{y}_j' \frac{\partial f}{\partial y'} \\
\range{j = 1 \cdots r - 3},
\end{gather*}
where, for example, $\mathfrak{x}_j'$ is given by
\[
\mathfrak{x}_j' = (a_{j1} + \cdots) x' + (a_{j2} + \cdots) z' + (a_{j3} + \cdots) y'.
\]
These transformations $\mathsf{B}_1' f, \dots, \mathsf{B}_{r-3}' f$ of course belong to the group $B_1' f, \dots, B_r' f$ and generate an $(r - 3)$-term subgroup of it, a subgroup that leaves the point $x_0, z_0, y_0$ invariant but permutes the directions $dx : dz : dy$ or $x' : z' : y'$ through that point. To find out how these directions are permuted, we need only (Vol.~I, p.~600) replace $x, y, z$ by $x_0, y_0, z_0$ in the $\mathsf{B}_j' f$; we then get $r - 3$ infinitesimal transformations
\begin{gather*}
\mathfrak{B}_j f = (a_{j1} x' + a_{j2} z' + a_{j3} y') \frac{\partial f}{\partial x'} + (c_{j1} x' + c_{j2} z' + c_{j3} y') \frac{\partial f}{\partial z'} + \\
+ (b_{j1} x' + b_{j2} z' + b_{j3} y') \frac{\partial f}{\partial y'} \\
\range{j = 1 \cdots r - 3}
\end{gather*}
that transform the directions through $x_0, z_0, y_0$ just as $\mathsf{B}_1' f, \dots, \mathsf{B}_{r-3}' f$ do and that themselves generate a group, although in general not an $(r - 3)$-term group, since they need not be independent of one another.

Recall (see Vol.~I, \S~149, pp.~599 ff.) that $\mathfrak{B}_1 f, \dots, \mathfrak{B}_{r-3}f$ are determined by the terms of first order in the series expansions of the infinitesimal transformations of the group $\mathsf{B}_1 f, \dots, \mathsf{B}_{r-3}f$. But we can also see this directly, for we plainly get the infinitesimal transformations $\mathfrak{B}_1 f \cdot\cdot$ \Folio{398}{Chapter 23}{lie-II-later}{\PrintNumber{398}{398}} $\mathfrak{B}_{r-3}f$ if in $\mathsf{B}_1 f, \dots, \mathsf{B}_{r-3}f$ we drop all terms of second and higher orders and also replace
\[
x - x_0, \quad z - z_0, \quad y - y_0, \quad \frac{\partial f}{\partial x}, \quad \frac{\partial f}{\partial z}, \quad \frac{\partial f}{\partial y}
\]
in order by
\[
x', \quad z', \quad y', \quad \frac{\partial f}{\partial x'}, \quad \frac{\partial f}{\partial z'}, \quad \frac{\partial f}{\partial y'}.
\]
At the same time we see that, conversely, the terms of first order in the series expansion of the general infinitesimal transformation of the group $\mathsf{B}_1 f, \dots, \mathsf{B}_{r-3}f$ are determined by the infinitesimal transformations $\mathfrak{B}_1 f, \dots, \mathfrak{B}_{r-3}f$.

For brevity we will denote the group $\mathfrak{B}_1 f, \dots, \mathfrak{B}_{r-3}f$ by $\mathfrak{G}$.

As we saw on \hyperlink{lie-tg-II-en-S-394}{p.~394}, the Pfaffian equation $dz - ydx = 0$ associates to each point of the space $x, z, y$ a plane pencil of $\infty^1$ directions $dx : dz : dy$ or $x' : z' : y'$ through it, and the totality of all these pencils remains invariant under every point transformation of the space $x, z, y$ that is a contact transformation of the plane $x, z$. It follows that every contact transformation of the plane $x, z$ that leaves the point $x_0, z_0, y_0$ of the space $x, z, y$ invariant also fixes the pencil of $\infty^1$ directions $x' : y' : z'$ associated to that point. This pencil therefore remains invariant under the group $\mathsf{B}_1' f, \dots, \mathsf{B}_{r-3}' f$ and likewise under the group $\mathfrak{G}$; the $\infty^1$ directions of the pencil, by contrast, are transformed by both groups.

The pencil of directions associated to the point $x_0, z_0, y_0$ is represented by the equation $z' - y_0 \cdot x' = 0$, so we can use $x'$ and $y'$ as homogeneous coordinates of the directions of this pencil. Since the pencil remains invariant under the group $\mathfrak{G}$, we can say at once how this group transforms its $\infty^1$ directions. We need only (see Vol.~I, p.~233 f.) drop the terms containing $\frac{\partial f}{\partial z'}$ from the infinitesimal transformations $\mathfrak{B}_1 f, \dots, \mathfrak{B}_{r-3}f$ of $\mathfrak{G}$ and make the substitution $z' = y_0 \cdot x'$ in the remaining terms. We then get in $x', y'$ the $r - 3$ reduced infinitesimal transformations
\begin{gather*}
\overline{\mathfrak{B}}_j f = ((a_{j1} + y_0 a_{j2}) x' + a_{j3} y') \frac{\partial f}{\partial x'} + ((b_{j1} + y_0 b_{j2}) x' + b_{j3} y') \frac{\partial f}{\partial y'} \\
\range{j = 1 \cdots r - 3}
\end{gather*}
that in turn generate a group and transform the directions of this pencil in just the same way as $\mathfrak{G}$ does, and hence just as $\mathsf{B}_1' f, \dots, \mathsf{B}_{r-3}' f$ do.

\leavevmode \Folio{399}{Chapter 23}{lie-II-later}{\PrintNumber{399}{399}} The group $\overline{\mathfrak{B}}_1 f, \dots, \overline{\mathfrak{B}}_{r-3}f$, which for short we will denote by $\overline{\mathfrak{G}}$, is a subgroup of the general linear homogeneous group of a twice-extended manifold and so is at most four-term. If it is four-term, then by Vol.~I, p.~557 f., it transforms the $\infty^1$ directions $x' : y'$ of our pencil by the general projective group of the once-extended manifold and so leaves no direction $x' : y'$ fixed.

If the group $\overline{\mathfrak{G}}$ is three-term, we must distinguish two cases. Either it contains the infinitesimal transformation
\[
x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'},
\]
which leaves all $\infty^1$ directions $x' : y'$ at rest, or it does not contain this transformation.

In the second of the two cases, $\overline{\mathfrak{G}}$ plainly contains three independent infinitesimal transformations of the form
\begin{align*}
x' \frac{\partial f}{\partial y'} &+ \lambda \left( x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} \right) \\
x' \frac{\partial f}{\partial x'} - y' \frac{\partial f}{\partial y'} &+ \mu \left( x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} \right) \\
y' \frac{\partial f}{\partial x'} &+ \nu \left( x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} \right).
\end{align*}
Here, however, the constants $\lambda, \mu, \nu$ are all zero, as we see at once by taking the brackets of the three infinitesimal transformations in pairs. Thus in this case $\overline{\mathfrak{G}}$ is nothing but the special linear homogeneous group of the twice-extended manifold and transforms the $\infty^1$ directions $x' : y'$ by the general projective group of the once-extended manifold. There is therefore no direction $x' : y'$ invariant under $\overline{\mathfrak{G}}$.

In the first of the two cases, $\overline{\mathfrak{G}}$ contains three independent infinitesimal transformations of the form
\begin{align*}
Y f &= x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} \\
Y_1 f &= \alpha_1 y' \frac{\partial f}{\partial x'} + \beta_1 \left( x' \frac{\partial f}{\partial x'} - y' \frac{\partial f}{\partial y'} \right) + \gamma_1 x' \frac{\partial f}{\partial y'} \\
Y_2 f &= \alpha_2 y' \frac{\partial f}{\partial x'} + \beta_2 \left( x' \frac{\partial f}{\partial x'} - y' \frac{\partial f}{\partial y'} \right) + \gamma_2 x' \frac{\partial f}{\partial y'},
\end{align*}
where $Y_1 f$ and $Y_2 f$ belong to the special linear homogeneous group and plainly generate a two-term group on their own. Hence we can, \Folio{400}{Chapter 23}{lie-II-later}{\PrintNumber{400}{400}} by Vol.~I, p.~592, suppose the infinitesimal transformations $Y_1 f$ and $Y_2 f$ chosen from the outset so that a relation of the form
\[
Y_1(Y_2(f)) - Y_2(Y_1(f)) = c \cdot Y_1(f)
\]
holds. Since $Y f$ leaves all the directions $x' : y'$ fixed, $\overline{\mathfrak{G}}$ transforms these directions by only a two-term group, and in just the same way as the two-term group $Y_1 f, Y_2 f$. To this last group, however, we can apply Proposition~4 on p.~589 of Vol.~I, according to which it leaves at least one direction $x' : y'$ at rest. So we see that in the present case too there is certainly a direction invariant under the group $\overline{\mathfrak{G}}$.

Finally, if the group $\overline{\mathfrak{G}}$ contains only two independent infinitesimal transformations or even fewer, we see in much the same way that it always fixes at least one direction $x' : y'$.

This proves that there are only two cases in which the group $\overline{\mathfrak{G}}$ leaves no direction of the pencil belonging to the point $x_0, z_0, y_0$ fixed: in one case $\overline{\mathfrak{G}}$ is the general linear homogeneous group of the twice-extended manifold; in the other it is the special one.

We will now show that the presence or absence of a direction invariant under $\overline{\mathfrak{G}}$ determines whether the group $B_1 f, \dots, B_r f$ of contact transformations of the plane $x, z$ is reducible or not.

Let $x_0' : y_0'$ be a direction of the pencil $z' - y_0 x' = 0$ that stays at rest under $\overline{\mathfrak{G}}$ and so also under $\mathfrak{G}$. Together with the point $x_0, z_0, y_0$, this direction then forms a line element of the space $x, z, y$ that keeps its position under the $(r - 3)$-term group $\mathsf{B}_1' f, \dots, \mathsf{B}_{r-3}' f$, for this group fixes the point $x_0, z_0, y_0$ and transforms the directions through it in just the same way as the group $\mathfrak{G}$. But the $r$-term group $B_1' f, \dots, B_r' f$ plainly contains no infinitesimal transformation independent of $\mathsf{B}_1' f, \dots, \mathsf{B}_{r-3}' f$ that leaves the point $x_0, z_0, y_0$ invariant, and so no such transformation that leaves the line element in question invariant either. It follows (Vol.~I, Theorem~85, p.~483) that under all $\infty^r$ transformations of the group $B_1' f, \dots, B_r' f$ this line element takes up exactly $\infty^3$ different positions in the space $x, z, y$, the totality of which remains invariant under this group. Since the group $B_1' f, \dots, B_r' f$ also transforms the points of the space $x, z, y$ transitively and $x_0, z_0, y_0$ is a point in general position, \Folio{401}{Chapter 23}{lie-II-later}{\PrintNumber{401}{401}} it is clear that of the $\infty^3$ line elements we have found, one belongs to each of the $\infty^3$ points of the space $x, z, y$. Finally, recall also that the group $B_1' f, \dots, B_r' f$ leaves the equation $z' - yx' = 0$ invariant and that consequently each of these $\infty^3$ line elements, just like the one through the point $x_0, z_0, y_0$, satisfies the equation $z' - yx' = 0$. Our family of $\infty^3$ line elements invariant under the group $B_1' f, \dots, B_r' f$ can therefore be represented by two equations of the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-8}{}
\begin{equation}\tag{8}
\frac{x'}{\alpha(x, z, y)} = \frac{z'}{y \cdot \alpha(x, z, y)} = \frac{y'}{\beta(x, z, y)}.
\end{equation}

We have thus proved that if the group $\overline{\mathfrak{G}}$ defined above leaves a direction $x' : y'$ invariant, then there is a family of $\infty^3$ line elements $x,\allowbreak{} z,\allowbreak{} y,\allowbreak{} x' : z' : y'$ of the space, represented by equations of the form \hyperlink{lie-tg-II-en-Kap-23-Eq-8}{(8)}, that remains invariant under the group $B_1' f, \dots, B_r' f$. But it follows at once that the group $B_1 f, \dots, B_r f$ of contact transformations of the plane $x, z$ leaves invariant a simultaneous system of the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-9}{}
\begin{equation}\tag{9}
\frac{dx}{\alpha(x, z, y)} = \frac{dz}{y \cdot \alpha(x, z, y)} = \frac{dy}{\beta(x, z, y)},
\end{equation}
in other words, that it is reducible (see \hyperlink{lie-tg-II-en-Kap-23-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-392}{p.~392}).

Conversely, if the group $B_1 f, \dots, B_r f$ is a reducible group of contact transformations of the plane $x, z$, then by \hyperlink{lie-tg-II-en-Kap-23-Satz-2}{Proposition~2}, \hyperlink{lie-tg-II-en-S-392}{p.~392}, it leaves invariant a simultaneous system of the form \hyperlink{lie-tg-II-en-Kap-23-Eq-9}{(9)}. Consequently, equations \hyperlink{lie-tg-II-en-Kap-23-Eq-8}{(8)} represent a family of $\infty^3$ line elements that remains invariant under the corresponding prolonged group $B_1' f, \dots, B_r' f$. Now if $x_0, z_0, y_0$ is again a point in general position, then the equations
\[
x = x_0, \quad z = z_0, \quad y = y_0, \quad \frac{x'}{\alpha(x_0, z_0, y_0)} = \frac{z'}{y_0 \cdot \alpha(x_0, z_0, y_0)} = \frac{y'}{\beta(x_0, z_0, y_0)}
\]
plainly define a line element through the point $x_0, z_0, y_0$ that remains invariant under the group $\mathsf{B}_1' f, \dots, \mathsf{B}_{r-3}' f$. At the same time it is clear that this line element, which plainly belongs to the pencil $z' - y_0 x' = 0$, also keeps its position under the group $\mathfrak{G}$ and likewise under the group $\overline{\mathfrak{G}}$.

It follows from all this that our $r$-term group $B_1 f, \dots, B_r f$ of contact transformations of the plane $x, z$ is irreducible if and only if the corresponding group $\overline{\mathfrak{G}}$, defined on \hyperlink{lie-tg-II-en-S-398}{p.~398} f., leaves no direction $x' : y'$ invariant.

\leavevmode \Folio{402}{Chapter 23}{lie-II-later}{\PrintNumber{402}{402}} Finally, recalling what we said on \hyperlink{lie-tg-II-en-S-400}{p.~400}, we can also state the result we have found as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{23}{5}\textit{If an $r$-term group}
\begin{gather*}
B_\kappa f = \xi_\kappa(x, z, y) \frac{\partial f}{\partial x} + \zeta_\kappa(x, z, y) \frac{\partial f}{\partial z} + \eta_\kappa(x, z, y) \frac{\partial f}{\partial y} \\
\range{\kappa = 1 \cdots r}
\end{gather*}
\textit{of contact transformations of the plane $x, z$ is transitive as a group of the space $x, z, y$ and is to be irreducible at the same time, it is necessary and sufficient that the corresponding group $\overline{\mathfrak{G}}$ be either the general or the special linear homogeneous group in $x', y'$, that is, that $\overline{\mathfrak{G}}$ have one of the two forms}
\[
x' \frac{\partial f}{\partial y'}, \quad x' \frac{\partial f}{\partial x'} - y' \frac{\partial f}{\partial y'}, \quad y' \frac{\partial f}{\partial x'}, \quad x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'}
\]
\textit{and}
\[
x' \frac{\partial f}{\partial y'}, \quad x' \frac{\partial f}{\partial x'} - y' \frac{\partial f}{\partial y'}, \quad y' \frac{\partial f}{\partial x'}.
\]

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{100}

For now we confine ourselves to studying a single infinitesimal contact transformation
\[
B f = \xi(x, z, y) \frac{\partial f}{\partial x} + \zeta(x, z, y) \frac{\partial f}{\partial z} + \eta(x, z, y) \frac{\partial f}{\partial y}
\]
of the plane $x, z$. We take $x_0, z_0, y_0$ to be any system of values in whose neighbourhood $\xi, \zeta, \eta$ behave regularly; in fact we consider only such systems of values.

We first try to use a contact transformation of the plane $x, z$ to introduce new variables $\bar{x},\allowbreak{} \bar{z},\allowbreak{} \bar{y}$ such that the system of values $x = x_0$, $z = z_0$, $y = y_0$ goes over into $\bar{x} = 0$, $\bar{z} = 0$, $\bar{y} = 0$. To that end we set
\[
x = \alpha \bar{x} + \beta \bar{z} + \mu, \quad z = \gamma \bar{x} + \delta \bar{z} + \nu,
\]
where $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \delta,\allowbreak{} \mu,\allowbreak{} \nu$ denote constants and, of course, $\alpha\delta - \beta\gamma$ must not vanish. The first thing we still have to do is to determine $y$ as a function of $\bar{x},\allowbreak{} \bar{z},\allowbreak{} \bar{y}$ so that an equation of the form
\[
dz - ydx = \rho(d\bar{z} - \bar{y} d\bar{x})
\]
holds. This gives
\[
(\gamma - \alpha y) d\bar{x} + (\delta - \beta y) d\bar{z} = \rho(d\bar{z} - \bar{y} d\bar{x}),
\]
hence
\[
\rho = \delta - \beta y, \quad -\rho \bar{y} = \gamma - \alpha y,
\]
and therefore \Folio{403}{Chapter 23}{lie-II-later}{\PrintNumber{403}{403}}
\[
y = \frac{\gamma + \delta\bar{y}}{\alpha + \beta\bar{y}},
\]
so that the equations
\hypertarget{lie-tg-II-en-Kap-23-Eq-10}{}
\begin{equation}
\tag{10}
\left\{
\begin{gathered}
x = \alpha\bar{x} + \beta\bar{z} + \mu, \qquad z = \gamma\bar{x} + \delta \bar{z} + \nu \\
y = \frac{\gamma + \delta\bar{y}}{\alpha + \beta\bar{y}}
\end{gathered}
\right. \Sic{2-K112} \end{equation}
represent a contact transformation, specifically a prolonged point transformation of the plane $x, z$. The six constants $\alpha, \beta, \dots$ can now easily be chosen so that for $\bar{x} = \bar{z} = \bar{y} = 0$ the variables $x, z, y$ take the values $x_0, z_0, y_0$, respectively. For we need only set $\mu = x_0$, $\nu = z_0$, $\alpha y_0 = \gamma$, which we can always do without $\alpha\delta - \beta\gamma$ becoming zero.

If $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \delta,\allowbreak{} \mu,\allowbreak{} \nu$ are chosen as indicated, then $x, z, y$ plainly become ordinary power series in $\bar{x},\allowbreak{} \bar{z},\allowbreak{} \bar{y}$, and conversely $\bar{x},\allowbreak{} \bar{z},\allowbreak{} \bar{y}$ become ordinary power series in $x - x_0$, $z - z_0$, $y - y_0$. Thus, if we use the contact transformation \hyperlink{lie-tg-II-en-Kap-23-Eq-10}{(10)} to introduce the new variables $\bar{x},\allowbreak{} \bar{z},\allowbreak{} \bar{y}$ into $Bf$, the contact transformation
\[
Bf = \mathfrak{x}(\bar{x}, \bar{z}, \bar{y})\frac{\partial f}{\partial \bar{x}} + \mathfrak{z}(\bar{x}, \bar{z}, \bar{y})\frac{\partial f}{\partial \bar{z}} + \mathfrak{y}(\bar{x}, \bar{z}, \bar{y})\frac{\partial f}{\partial \bar{y}} = \bar{B}f \Sic{2-K113} \]
of the plane $\bar{x}, \bar{z}$ that we get in this way (see \hyperlink{lie-tg-II-en-Thm-45}{Theorem~45}, \hyperlink{lie-tg-II-en-S-276}{p.~276}) is such that $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} \mathfrak{y}$ behave regularly in a neighbourhood of $\bar{x} = \bar{z} = \bar{y} = 0$. At the same time, from Vol.~I, p.~196 f., we see that if the series expansion of $Bf$ in powers of $x - x_0$, $z - z_0$, $y - y_0$ starts with $m$-th-order terms, then the series expansion of $\bar{B}f$ in powers of $\bar{x}, \bar{z}, \bar{y}$\Sic{2-K115} likewise starts with $m$-th-order terms.

\textit{Thus if we know that one or more infinitesimal contact transformations}
\[
B_\kappa f = \xi_\kappa(x, z, y)\frac{\partial f}{\partial x} + \zeta_\kappa(x, z, y)\frac{\partial f}{\partial z} + \eta_\kappa(x, z, y)\frac{\partial f}{\partial y} \range{\kappa = 1, 2 \cdots }
\]
\textit{of the plane $x, z$ behave regularly in a neighbourhood of the system of values $x = x_0$, $z = z_0$, $y = y_0$, we can assume without loss of generality that $x_0 = z_0 = y_0 = 0$. Consequently, in this chapter we consider only groups $B_1f, \dots, B_rf$ whose infinitesimal transformations behave regularly in a neighbourhood of the system of values $x = y = z = 0$.}

We now go on to work out the lowest-order terms in the series expansion of an arbitrary infinitesimal \Folio{404}{Chapter 23}{lie-II-later}{\PrintNumber{404}{404}} contact transformation of the plane $x, z$. In light of what we have just said, we can limit ourselves here to series expansions in powers of $x, z, y$.

By \hyperlink{lie-tg-II-en-Thm-39}{Theorem~39}, \hyperlink{lie-tg-II-en-S-253}{p.~253}, every infinitesimal contact transformation
\[
Bf = \xi(x, z, y)\frac{\partial f}{\partial x} + \eta(x, z, y)\frac{\partial f}{\partial y} + \zeta(x, z, y)\frac{\partial f}{\partial z}
\]
of the plane $x, z$ is completely determined by its characteristic function $W(x, z, y)$, for we have
\[
\xi = \frac{\partial W}{\partial y}, \quad \eta = -\frac{\partial W}{\partial x} - y\frac{\partial W}{\partial z}, \quad \zeta = -W + y\frac{\partial W}{\partial y}.
\]
Since it follows from this that
\[
W = y\xi - \zeta,
\]
\textit{$W$ is plainly regular in a neighbourhood of $x = z = y = 0$ precisely when $\xi, \eta, \zeta$ are.} We can therefore confine ourselves to the case where $W$ is an ordinary power series in $x, y, z$:
\begin{gather*}
W = A + Bx + Cy + Dz + Ex^2 + Fxy + \\
+ Gy^2 + Hxz + Jyz + Kz^2 + \cdots.
\end{gather*}

Each $m$-th-order term in the expression for $W$ affects the terms of $(m - 1)$-th and $m$-th order in the corresponding series expansions of $\xi$ and $\eta$, but in the expansion of $\zeta$ only the terms of $m$-th order. Thus, to see what terms of zeroth and first order can begin the series expansion of an infinitesimal contact transformation in a neighbourhood of $x = y = z = 0$, we need only put a general entire rational function\deutsch{ganze Function} of second degree in $x, y, z$ for $W$ and compute the corresponding values of $\xi, \eta, \zeta$. But we can do exactly the same thing more conveniently by giving the characteristic function $W$ the values
\[
1, \; x, \; y, \; z, \; x^2, \; xy, \; y^2, \; xz, \; yz, \; z^2
\]
in turn and writing down the corresponding infinitesimal contact transformations $Bf$. Using the abbreviations
\[
\frac{\partial f}{\partial x} = p, \quad \frac{\partial f}{\partial y} = q, \quad \frac{\partial f}{\partial z} = r,
\]
which we will use regularly from now on, we get the following table: \Folio{405}{Chapter 23}{lie-II-later}{\PrintNumber{405}{405}}

\hypertarget{lie-tg-II-en-Kap-23-Eq-11}{}
\begin{center}
\tablenumber{11}
\begin{tabular}{|c|c||c|c|}
\hline
$W$ & $Bf$ & $W$ & $Bf$ \\
\hline\hline
$-1$ & $r$ & $xy$ & $xp - yq$ \\
$-x$ & $q + xr$ & $y^2$ & $2yp + y^2r$ \\
$y$ & $p$ & $-xz$ & $(z + xy)q + xzr$ \\
$-z$ & $yq + zr$ & $yz$ & $zp - y^2q$ \\
$-x^2$ & $2xq + x^2r$ & $-z^2$ & $2yzq + z^2r$ \\
\hline
\end{tabular}
\end{center}
From it we can read off at once what terms of zeroth and first order in $x, y, z$ can occur in the series expansion of an arbitrary infinitesimal contact transformation. In particular, it is clear that an infinitesimal contact transformation containing only terms of first and higher orders in $x, y, z$ must have the form
\[
\lambda \cdot xq + \mu(xp - yq) + \nu \cdot yp + \pi(yq + zr) + \rho \cdot zp + \sigma \cdot zq + \cdots,
\]
where $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi,\allowbreak{} \rho,\allowbreak{} \sigma$ denote constants and the left out terms are of second and higher orders.

We add one more remark that will have some important applications in what follows.

Let $Af$ and $Bf$ be two infinitesimal contact transformations of the plane $x, z$, with characteristic functions $U(x, y, z)$ and $V(x, y, z)$ respectively. Then by \hyperlink{lie-tg-II-en-Thm-44}{Theorem~44}, \hyperlink{lie-tg-II-en-S-275}{p.~275}, $ABf - BAf$ is also an infinitesimal contact transformation of the plane $x, z$, with characteristic function
\[
\Omega = \frac{\partial U}{\partial y}\left(\frac{\partial V}{\partial x} + y\frac{\partial V}{\partial z}\right) - \frac{\partial V}{\partial y}\left(\frac{\partial U}{\partial x} + y\frac{\partial U}{\partial z}\right) - U\frac{\partial V}{\partial z} + V\frac{\partial U}{\partial z}.
\]
Now we note that the lowest-order terms in the series expansion of $\Omega$ in powers of $x, y, z$ are in general determined by the lowest-order terms in the series expansions of $U$ and $V$. For if $U$ and $V$ begin with terms of $\mu$-th and $\nu$-th order respectively,
\[
U = \alpha_\mu + \cdots, \qquad V = \beta_\nu + \cdots,
\]
then $\Omega$ begins with a term of $(\mu + \nu - 2)$-th order of the form
\[
\frac{\partial \alpha_\mu}{\partial y}\frac{\partial \beta_\nu}{\partial x} - \frac{\partial \alpha_\mu}{\partial x}\frac{\partial \beta_\nu}{\partial y}.
\]
This sometimes tells us more about the form of the infinitesimal contact transformation $ABf - BAf$ \Folio{406}{Chapter 23}{lie-II-later}{\PrintNumber{406}{406}} than directly computing the lowest-order terms of $ABf - BAf$ from the lowest-order terms of $Af$ and $Bf$ (see Vol.~I, p.~193).

Incidentally, in what follows, as in Vol.~I, we will abbreviate the expression $ABf - BAf$ by $[A, B]$. It is easy to see that this kind of abbreviation is just a special case of the symbol $(\varphi\psi)_{xp}$. After all, every infinitesimal contact transformation
\[
Bf = \xi(x, y, z)p + \eta(x, y, z)q + \zeta(x, y, z)r
\]
of the plane $x, z$ is at the same time an infinitesimal point transformation of the space $x, y, z$, and so can also be viewed as an infinitesimal homogeneous contact transformation in the variables $x, y, z, p, q, r$.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{101}

We now return to the study of \textit{irreducible} groups of contact transformations of the plane $x, z$. Let $G$ be such a group, an $r$-term one, generated by the $r$ independent infinitesimal contact transformations
\[
B_\kappa f = \xi_\kappa(x, y, z)\frac{\partial f}{\partial x} + \eta_\kappa(x, y, z)\frac{\partial f}{\partial y} + \zeta_\kappa(x, y, z)\frac{\partial f}{\partial z} \range{\kappa = 1 \cdots r}.
\]

We think of the infinitesimal transformations of $G$ as expanded in powers of $x - x_0$, $y - y_0$, $z - z_0$ in a neighbourhood of a system of values $x_0, y_0, z_0$ in \textit{general position} (cf. \hyperlink{lie-tg-II-en-S-396}{p.~396}). By \hyperlink{lie-tg-II-en-S-403}{p.~403}, however, we may assume that $x_0, y_0, z_0$ are all zero.

The irreducible group $G$ of contact transformations of the plane $x, z$ is transitive as a group of the space $x, y, z$ (see \hyperlink{lie-tg-II-en-S-395}{p.~395}). It therefore contains (cf. Vol.~I, p.~217, Proposition~5), in a neighbourhood of $x = y = z = 0$, three independent infinitesimal contact transformations of the form
\[
A_1f = p + \cdots, \quad A_2f = q + \cdots, \quad A_3f = r + \cdots,
\]
where the left out terms are of first or higher order in $x, y, z$. Now, apart from powers of second and higher orders, the characteristic functions of $A_1f$ and $A_2f$\Sic{2-K116} have the form
\[
U_1 = y + \mathfrak{a}z + \cdots, \quad U_2 = -x + \mathfrak{b}z + \cdots,
\]
as we can see at once from table \hyperlink{lie-tg-II-en-Kap-23-Eq-11}{(11)}, \hyperlink{lie-tg-II-en-S-405}{p.~405}. Thus, by \hyperlink{lie-tg-II-en-S-405}{p.~405}, the \Folio{407}{Chapter 23}{lie-II-later}{\PrintNumber{407}{407}} characteristic function of the infinitesimal contact transformation $A_1A_2f - A_2A_1f = [A_1, A_2]$ is
\[
\frac{\partial}{\partial y}(y + \mathfrak{a}z) \cdot \frac{\partial}{\partial x}(-x + \mathfrak{b}z) - \frac{\partial}{\partial x}(y + \mathfrak{a}z) \cdot \frac{\partial}{\partial y}(-x + \mathfrak{b}z) + \cdots,
\]
or, on carrying out the calculation,
\[
-1 + \cdots,
\]
where the left out terms are of first and higher order. It follows that the terms of zeroth order in
\[
A_1A_2f - A_2A_1f = [A_1, A_2] = [p + \cdots,\quad q + \cdots]
\]
have the form $r + ap + bq$, so that there is a relation of the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-12}{}
\begin{equation}
\tag{12}
[p + \cdots,\quad q + \cdots] = r + ap + bq + \cdots,
\end{equation}
in which $a$ and $b$ denote certain constants that we cannot yet determine more precisely, and the left out terms are all of first or higher order in $x, y, z$. This formula, which of course holds for reducible groups too, will be of considerable use to us later.

The group $G$ contains $r - 3$ independent infinitesimal contact transformations that leave the system of values $x = y = z = 0$ invariant and generate an $(r - 3)$-term subgroup. As on \hyperlink{lie-tg-II-en-S-397}{p.~397}, we denote these $r - 3$ infinitesimal transformations by $\mathsf{B}_1f, \dots, \mathsf{B}_{r-3}f$.

The series expansions of the infinitesimal contact transformations $\mathsf{B}_1f, \dots, \mathsf{B}_{r-3}f$ contain only terms of first and higher order in $x, y, z$. The general infinitesimal transformation of the group $\mathsf{B}_1f, \dots, \mathsf{B}_{r-3}f$ must therefore (see \hyperlink{lie-tg-II-en-S-405}{p.~405}) have the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-13}{}
\begin{equation}
\tag{13}
\left\{
\begin{gathered}
\lambda \cdot xq + \mu(xp - yq) + \nu \cdot yp + \pi(yq + zr) + \\
+ \rho \cdot zp + \sigma \cdot zq + \cdots,
\end{gathered}
\right.
\end{equation}
where the left out terms are of second and higher order in $x, y, z$, and where $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi,\allowbreak{} \rho,\allowbreak{} \sigma$ depend on the particular nature of the group $\mathsf{B}_1f, \dots, \mathsf{B}_{r-3}f$. Now, by \hyperlink{lie-tg-II-en-S-397}{p.~397} f., there belongs to the group $\mathsf{B}_1f, \dots, \mathsf{B}_{r-3}f$ a certain linear homogeneous group $\mathfrak{G}$ that tells us how the directions through the invariant point $x = y = z = 0$ are transformed by the group $\mathsf{B}_1f, \dots, \mathsf{B}_{r-3}f$, when we view the latter as a group of the space $x, z, y$. The general infinitesimal transformation of $\mathfrak{G}$ is determined by the terms of first order in the series expansions of $\mathsf{B}_1f, \dots, \mathsf{B}_{r-3}f$ and therefore has the form (see \hyperlink{lie-tg-II-en-S-397}{p.~397} f.) \Folio{408}{Chapter 23}{lie-II-later}{\PrintNumber{408}{408}}
\hypertarget{lie-tg-II-en-Kap-23-Eq-14}{}
\begin{equation}
\left\{
\begin{gathered}
\lambda \cdot x'q' + \mu(x'p' - y'q') + \nu \cdot y'p' + \pi(y'q' + z'r') + \\
+ \rho \cdot z'p' + \sigma \cdot z'q',
\end{gathered}
\right. \tag{14}
\end{equation}
where $p', q', r'$ stand for
\[
\frac{\partial f}{\partial x'}, \quad \frac{\partial f}{\partial y'}, \quad \frac{\partial f}{\partial z'},
\]
and where $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi,\allowbreak{} \rho,\allowbreak{} \sigma$ have the same values as in expression \hyperlink{lie-tg-II-en-Kap-23-Eq-13}{(13)}.

The group $\mathfrak{G}$ in turn leaves invariant the pencil of $\infty^1$ directions $x' : y' : z'$ that the Pfaffian equation $dz - ydx = 0$ associates to the point $x = y = z = 0$ in the space $x, y, z$, and it transforms the $\infty^1$ directions of this pencil by a certain group $\overline{\mathfrak{G}}$. Bearing in mind that $z' = 0$ is the equation of the pencil in question, and choosing $x', y'$ as homogeneous coordinates for the directions of the pencil, as on \hyperlink{lie-tg-II-en-S-398}{p.~398}, we see at once that the general infinitesimal transformation of $\overline{\mathfrak{G}}$ has the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-15}{}
\begin{equation}
\lambda \cdot x'q' + \mu(x'p' - y'q') + \nu \cdot y'p' + \pi \cdot y'q'. \tag{15}
\end{equation}
Here $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi$ have the same values as in \hyperlink{lie-tg-II-en-Kap-23-Eq-14}{(14)} and in \hyperlink{lie-tg-II-en-Kap-23-Eq-13}{(13)}.

But $B_1 f, \dots, B_r f$ is to be irreducible as a group of contact transformations of the plane $x, z$, and for this it is necessary and sufficient, by \hyperlink{lie-tg-II-en-S-402}{p.~402}, that the group $\overline{\mathfrak{G}}$ have one of the two forms
\hypertarget{lie-tg-II-en-Kap-23-Eq-mathfrakA}{}
\begin{equation}
x'q', \quad x'p' - y'q', \quad y'p', \quad x'p' + y'q' \tag{$\mathfrak{A}$}
\end{equation}
and
\hypertarget{lie-tg-II-en-Kap-23-Eq-mathfrakB}{}
\begin{equation}
x'q', \quad x'p' - y'q', \quad y'p'. \tag{$\mathfrak{B}$}
\end{equation}
From this we can work back to the different forms that the group $\mathfrak{G}$ can have.

If $\overline{\mathfrak{G}}$ has form ($\mathfrak{A}$), then expression \hyperlink{lie-tg-II-en-Kap-23-Eq-15}{(15)} represents the general infinitesimal transformation of $\overline{\mathfrak{G}}$ when we take $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi$ in it to be arbitrary parameters. In the general infinitesimal transformation \hyperlink{lie-tg-II-en-Kap-23-Eq-14}{(14)} of $\mathfrak{G}$, then, $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi$ are also arbitrary parameters. It follows that $\mathfrak{G}$ must in any case \Folio{409}{Chapter 23}{lie-II-later}{\PrintNumber{409}{409}} contain four independent infinitesimal transformations of the form
\begin{align*}
C_1 f &= x'q' + \alpha_1 z'p' + \beta_1 z'q' \\
C_2 f &= x'p' - y'q' + \alpha_2 z'p' + \beta_2 z'q' \\
C_3 f &= y'p' + \alpha_3 z'p' + \beta_3 z'q' \\
C_4 f &= x'p' + y'q' + 2z'r' + \alpha_4 z'p' + \beta_4 z'q',
\end{align*}
where $x'p' + y'q' + 2z'r' = x'p' - y'q' + 2(y'q' + z'r')$ has been introduced in place of $y'q' + z'r'$ to put $x'$ and $y'$ on an equal footing to a certain extent. Besides $C_1 f, \dots, C_4 f$, there may also be infinitesimal transformations in $\mathfrak{G}$ of the form
\[
Df = \lambda \cdot z'p' + \mu \cdot z'q'.
\]

If $\mathfrak{G}$ contains an infinitesimal transformation of the form $Df$, then it also contains the transformations
\[
[D, C_1] = \lambda \cdot z'q', \quad [D, C_3] = \mu \cdot z'p';
\]
and since $\lambda$ and $\mu$ cannot both vanish, it contains both $z'p'$ and $z'q'$ and consequently has the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-16}{}
\begin{equation}
x'q', \quad x'p' - y'q', \quad y'p', \quad x'p' + y'q' + 2z'r', \quad z'p', \quad z'q'. \tag{16}
\end{equation}

Suppose, on the other hand, that $\mathfrak{G}$ contains no infinitesimal transformation of the form $Df$. In this case, by taking the bracket, we get
\[
[C_1, C_3] = x'p' - y'q' + \beta_1 z'p' - \alpha_3 z'q',
\]
a transformation that must belong to $\mathfrak{G}$. Now since there is no transformation of the form $Df$ in $\mathfrak{G}$, we conclude that $\alpha_2 = \beta_1$ and $\beta_2 = -\alpha_3$, and that $C_2 f$ has the form
\[
C_2 f = (x' + \beta_1 z')p' - (y' + \alpha_3 z')q'.
\]
We now find
\begin{align*}
{}[C_1, C_2] &= -2(x' + \beta_1 z')q' + \alpha_1 z'p' \\
{}[C_2, C_3] &= -2(y' + \alpha_3 z')p' + \beta_3 z'q',
\end{align*}
so $\alpha_1 = \beta_3 = 0$. Finally, we get
\[
[C_2, C_4] = -\beta_1 z'p' + \alpha_3 z'q' - \alpha_4 z'p' + \beta_4 z'q',
\]
and this expression must of course vanish, so $\alpha_4 = -\beta_1$ and $\beta_4 = -\alpha_3$.

The group $\mathfrak{G}$ therefore has the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-17}{}
\begin{equation}
\left\{
\begin{gathered}
(x' + \alpha z')q', \quad (x' + \alpha z')p' - (y' + \beta z')q', \quad (y' + \beta z')p' \\
(x' + \alpha z')p' + (y' + \beta z')q' + 2z'(r' - \alpha p' - \beta q'),
\end{gathered}
\right. \tag{17}
\end{equation}
where the constants $\alpha$ and $\beta$ remain entirely undetermined.

It remains to investigate what $\mathfrak{G}$ is like when $\overline{\mathfrak{G}}$\Sic{2-K117} has form ($\mathfrak{B}$).

In this case, reasoning in much the same way as before, we find that $\mathfrak{G}$ has either the form \Folio{410}{Chapter 23}{lie-II-later}{\PrintNumber{410}{410}}
\hypertarget{lie-tg-II-en-Kap-23-Eq-18}{}
\begin{equation}
(x' + \alpha z')q', \quad (x' + \alpha z')p' - (y' + \beta z')q', \quad (y' + \beta z')p' \tag{18}
\end{equation}
or the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-19}{}
\begin{equation}
x'q', \quad x'p' - y'q', \quad y'p', \quad z'p', \quad z'q'. \tag{19}
\end{equation}

This gives all the forms that $\mathfrak{G}$ can have when $B_1 f, \dots, B_r f$ is an irreducible group of contact transformations of the plane $x, z$. At the same time, we know conversely that the group $B_1 f, \dots, B_r f$ is always irreducible if the corresponding group $\mathfrak{G}$ has one of the four forms \hyperlink{lie-tg-II-en-Kap-23-Eq-16}{(16)} to \hyperlink{lie-tg-II-en-Kap-23-Eq-19}{(19)} that we have found. For if $\mathfrak{G}$ has one of these forms, then $\overline{\mathfrak{G}}$ has either form ($\mathfrak{A}$) or form ($\mathfrak{B}$), and by \hyperlink{lie-tg-II-en-S-402}{p.~402} the irreducibility of $B_1 f, \dots, B_r f$ follows.

By \hyperlink{lie-tg-II-en-S-398}{p.~398}, the infinitesimal transformations of the group $\mathfrak{G}$ completely determine the terms of first order in the series expansion of the general infinitesimal transformation of the group $\mathsf{B}_1 f, \dots, \mathsf{B}_{r-3} f$, so we can write down all the different forms that these terms of first order can take. There are of course four such forms, corresponding to the four forms of $\mathfrak{G}$. In each of the four cases we find the terms of first order in question by forming the general infinitesimal transformation of $\mathfrak{G}$ and dropping the primes from $x', y', z'$ throughout.

Now the group $\mathsf{B}_1 f, \dots, \mathsf{B}_{r-3} f$ contains all infinitesimal transformations of the group $B_1 f, \dots, B_r f$ whose series expansions in $x, y, z$ begin with terms of first or higher order. In other words, it contains all infinitesimal transformations of the group $B_1 f, \dots, B_r f$ that are of first or higher order in the $x, y, z$ (for this way of speaking, cf. Vol.~I, p.~191). If, then, we know the terms of first order in the series expansion of the general infinitesimal transformation of the group $\mathsf{B}_1 f, \dots, \mathsf{B}_{r-3} f$, we can say at once how many independent infinitesimal transformations of first order in $x, y, z$ the group $B_1 f, \dots, B_r f$ contains, and we can also give the initial terms\deutsch{Anfangsglieder} in the series expansions of these transformations of first order.

This is what we find about the forms that the infinitesimal transformations of the group $B_1 f, \dots, B_r f$ can take:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{65}\textit{For an $r$-term group $B_1 f, \dots, B_r f$ of contact transformations of the plane $x, z$ to be irreducible, it} \Folio{411}{Chapter 23}{lie-II-later}{\PrintNumber{411}{411}} \textit{is necessary and sufficient}\EDNote{fn102}{411}{*)}{For ease of expression, we tacitly restrict ourselves in the text (cf. \hyperlink{lie-tg-II-en-S-403}{p.~403}) to groups whose infinitesimal transformations
\[
B_\kappa f = \xi_\kappa(x, y, z)p + \eta_\kappa(x, y, z)q + \zeta_\kappa(x, y, z)r
\]
can be expanded in $x, y, z$. We also assume that the system of values $x = y = z = 0$ represents a point in general position (Vol.~I, p.~203) in the space $x, y, z$. To state the theorem in a form valid in general, we need only replace $x, y, z$ by $x - x_0,\allowbreak{} y - y_0,\allowbreak{} z - z_0$, in that order, and then add that $x_0, y_0, z_0$ is to denote a point in general position.}\textit{, first, that it contain three independent infinitesimal transformations of zeroth order in $x, y, z$, of the form}
\[
p + \cdots, \quad q + \cdots, \quad r + \cdots,
\]
\textit{and second, that it also contain either three or four or five or six independent infinitesimal transformations of first order in $x, y, z$ out of which no transformation of second or higher order can be linearly deduced. In the first case the infinitesimal transformations of first order in question must have the form}
\hypertarget{lie-tg-II-en-Kap-23-Eq-I}{}
\begin{equation}
(x + \alpha z)q + \cdots, \quad (x + \alpha z)p - (y + \beta z)q + \cdots, \quad (y + \beta z)p + \cdots, \tag{I}
\end{equation}
\textit{in the second case the form}
\hypertarget{lie-tg-II-en-Kap-23-Eq-II}{}
\begin{equation}
\left\{
\begin{gathered}
(x + \alpha z)q + \cdots, \quad (x + \alpha z)p - (y + \beta z)q + \cdots, \quad (y + \beta z)p + \cdots \\
(x + \alpha z)p + (y + \beta z)q + 2z(r - \alpha p - \beta q) + \cdots,
\end{gathered}
\right. \tag{II}
\end{equation}
\textit{in the third case the form}
\hypertarget{lie-tg-II-en-Kap-23-Eq-III}{}
\begin{equation}
xq + \cdots, \quad xp - yq + \cdots, \quad yp + \cdots, \quad zp + \cdots, \quad zq + \cdots, \tag{III}
\end{equation}
\textit{and in the fourth and last case the form}
\hypertarget{lie-tg-II-en-Kap-23-Eq-IV}{}
\begin{equation}
\left\{
\begin{gathered}
xq + \cdots, \quad xp - yq + \cdots, \quad yp + \cdots, \quad zp + \cdots, \quad zq + \cdots \\
xp + yq + 2zr + \cdots,
\end{gathered}
\right. \tag{IV}
\end{equation}
\textit{where in each case the left out terms are of second or higher order in $x, y, z$.}

The four cases just listed correspond, in order, to the four forms \hyperlink{lie-tg-II-en-Kap-23-Eq-18}{(18)}, \hyperlink{lie-tg-II-en-Kap-23-Eq-17}{(17)}, \hyperlink{lie-tg-II-en-Kap-23-Eq-19}{(19)}, \hyperlink{lie-tg-II-en-Kap-23-Eq-16}{(16)} of the group $\mathfrak{G}$.

Of course, besides the infinitesimal transformations we have written down, the group $B_1 f, \dots, B_r f$ may also contain others whose series expansions in the $x, y, z$ begin with terms of second or higher order.

To find all irreducible groups of contact transformations of the plane $x, z$, we must therefore take up in turn the four \Folio{412}{Chapter 23}{lie-II-later}{\PrintNumber{412}{412}} different cases \hyperlink{lie-tg-II-en-Kap-23-Eq-I}{(I)} to \hyperlink{lie-tg-II-en-Kap-23-Eq-IV}{(IV)}. We do not yet know whether there actually are groups of contact transformations in each of these four cases, but we do know that every group of contact transformations that falls under one of the four cases is irreducible.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{102}

We first look for all groups\EDNote{fn103}{412}{*)}{In the text, here as throughout the rest of this chapter, we restrict ourselves to groups whose infinitesimal transformations can be expanded in $x, y, z$. Since we expressly require three of these series expansions to have the form
\[
p + \cdots, \quad q + \cdots, \quad r + \cdots,
\]
the system of values $x = y = z = 0$ is certainly a point in general position in the space $x, y, z$.} of contact transformations that contain six infinitesimal transformations of the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-20}{}
\begin{equation}
\left\{
\begin{gathered}
p + \cdots, \quad q + \cdots, \quad r + \cdots \\
(x + \alpha z)q + \cdots, \quad (x + \alpha z)p - (y + \beta z)q + \cdots, \quad (y + \beta z)p + \cdots.
\end{gathered}
\right. \tag{20}
\end{equation}
There may be certain additional infinitesimal transformations of second and higher order in $x, y, z$, but in every infinitesimal transformation of first order in the group the terms of first order must be linearly deducible from
\[
(x + \alpha z)q, \quad (x + \alpha z)p - (y + \beta z)q, \quad (y + \beta z)p.
\]
We know already, moreover (see \hyperlink{lie-tg-II-en-S-407}{p.~407}), that there is a relation of the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-21}{}
\begin{equation}
[p + \cdots, \; q + \cdots] = r + \lambda p + \mu q + \cdots, \tag{21}
\end{equation}
in which all the left out terms are of first or higher order in $x, y, z$.

Let $G$ stand, quite generally, for a group of contact transformations of the plane $x, z$ that meets these requirements; \textit{it is then certain from the outset that any group $G$\,---\,if there is one at all\,---\,is irreducible and consequently leaves no Pfaffian equation invariant other than the familiar one $dz - ydx = 0$.}

To shorten the work, we introduce new variables $x', y', z'$ by the transformation
\hypertarget{lie-tg-II-en-Kap-23-Eq-22}{}
\begin{equation}
x' = x + \alpha z, \quad y' = y + \beta z, \quad z' = z. \tag{22}
\end{equation}
The six infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-20}{(20)} of our group $G$ then take the form \Folio{413}{Chapter 23}{lie-II-later}{\PrintNumber{413}{413}}
\hypertarget{lie-tg-II-en-Kap-23-Eq-20p}{}
\begin{equation}\tag{20$'$}
\left\{\begin{gathered}
p + \cdots = p' + \cdots, \quad q + \cdots = q' + \cdots, \quad r + \cdots = r' + \alpha p' + \beta q' + \cdots \\
(x + \alpha z)q + \cdots = x'q' + \cdots, \quad (y + \beta z)p + \cdots = y'p' + \cdots \\
(x + \alpha z)p - (y + \beta z)q + \cdots = x'p' - y'q' + \cdots;
\end{gathered}\right.
\end{equation}
the group $G$ itself thus goes over into a new group $G'$ that contains the following six infinitesimal transformations:
\hypertarget{lie-tg-II-en-Kap-23-Eq-20pp}{}
\begin{equation}\tag{20$''$}
\left\{\begin{gathered}
p' + \cdots, \quad q' + \cdots, \quad r' + \cdots \\
x'q' + \cdots, \quad x'p' - y'q' + \cdots, \quad y'p' + \cdots.
\end{gathered}\right.
\end{equation}
The group $G'$ may also contain certain infinitesimal transformations of second and higher order in $x', y', z'$, but in every infinitesimal transformation of first order that it contains the terms of first order must be linearly deducible from
\[
x'q', \quad x'p' - y'q', \quad y'p'.
\]
Finally, of course, corresponding to equation \hyperlink{lie-tg-II-en-Kap-23-Eq-21}{(21)}, there is a relation between $p' + \cdots$ and $q' + \cdots$ of the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-21p}{}
\begin{equation}\tag{21$'$}
[p' + \cdots,\; q' + \cdots] = r' + \lambda' p' + \mu' q' + \cdots,
\end{equation}
where the left out terms are of first and higher order in $x', y', z'$.

\begin{kleindruck}

Note that transformation \hyperlink{lie-tg-II-en-Kap-23-Eq-22}{(22)} is not in general a contact transformation of the plane $x, z$. For it transfers the Pfaffian equation $dz - ydx = 0$ to
\hypertarget{lie-tg-II-en-Kap-23-Eq-A}{}
\begin{equation}\tag{A}
dz' - \frac{y' - \beta z'}{1 + \alpha y' - \alpha \beta z'} \cdot dx' = 0
\end{equation}
and is therefore a contact transformation only when $\alpha$ and $\beta$ are both zero. It follows at the same time that $G'$ too is a group of contact transformations only when $\alpha$ and $\beta$ vanish: just as $G$ leaves only the one Pfaffian equation $dz - ydx = 0$ invariant, so $G'$ can leave only the one Pfaffian equation \hyperlink{lie-tg-II-en-Kap-23-Eq-A}{(A)} invariant and no other.

\end{kleindruck}

Besides the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-20pp}{$(20'')$}, the group $G'$ may also contain certain transformations of second and higher order in $x', y', z'$, but we may assume (see Vol.~I, Theorem~29, p.~192) that none occur beyond the $s$-th order, where $s$ is a finite positive integer.

Let an infinitesimal transformation of $s$-th order in $G'$ be
\[
B^{(s)}f = \xi'_s p' + \eta'_s q' + \zeta'_s r' + \cdots,
\]
where $\xi'_s,\allowbreak{} \eta'_s,\allowbreak{} \zeta'_s$ denote entire homogeneous functions of degree $s$ in $x', y', z'$, while the higher-order terms are, as always, \Folio{414}{Chapter 23}{lie-II-later}{\PrintNumber{414}{414}} omitted. If $\zeta'_s$ were not zero, then by taking successive brackets of $B^{(s)}f$ in a suitable order a number of times with $p' + \cdots$, $q' + \cdots$, $r' + \cdots$, we would eventually get an infinitesimal transformation of first order of a form that, by \hyperlink{lie-tg-II-en-S-413}{p.~413}, cannot occur in $G'$. In the same way we see that $\xi'_s$ and $\eta'_s$ are both free of $z'$.

Since $\xi'_s$ and $\eta'_s$ cannot both vanish, let us assume that $\xi'_s$ is nonzero (if $\xi'_s = 0$ and $\eta'_s \neq 0$, much the same calculation takes us to the result). If we now take the bracket of $B^{(s)}f$ with $x'q' + \cdots$ enough times in succession, we eventually get a transformation of the form
\[
x'^s p' + \bar{\eta}_s q' + \cdots,
\]
and from this, by taking the bracket with $p' + \cdots$, we get
\[
s x'^{s-1} p' + \frac{\partial \bar{\eta}_s}{\partial x'} q' + \cdots.
\]
Finally, forming the expression
\[
\left[x'^{s-1} p' + \frac{1}{s}\frac{\partial \bar{\eta}_s}{\partial x'} q' + \cdots,\; x'^s p' + \bar{\eta}_s q' + \cdots\right] = x'^{2s-2} p' + \eta q' + \cdots,
\]
we get an infinitesimal transformation of $(2s - 2)$-th order, so we must have $2s - 2 \leqslant s$, or $s \leqslant 2$. Thus if $s > 1$, it must have the value 2.

If $s = 2$, our group $G'$ contains an infinitesimal transformation of the form
\[
B^{(2)}f = x'^2 p' + (ax'^2 + bx'y' + cy'^2)q' + \cdots.
\]
Taking the bracket here once with $p' + \cdots$ and once with $q' + \cdots$, and recalling that no transformation $y'q' + \cdots$ occurs, we find $b = -2$ and $c = 0$. If we now take the bracket of
\[
B^{(2)}f = x'^2 p' + (ax'^2 - 2x'y')q' + \cdots
\]
with $x'q' + \cdots$, we get $-3x'^2 q' + \cdots$, and finally we get
\[
[x'^2 p' + (ax'^2 - 2x'y')q' + \cdots,\; x'^2 q' + \cdots] = 4x'^3 q' + \cdots,
\]
a transformation of third order. This is a contradiction. Consequently $s$ cannot be greater than 1, and our group $G'$ cannot contain an infinitesimal transformation independent of the six transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-20pp}{$(20'')$}.

We must now find the relations among the six independent infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-20pp}{$(20'')$} of our six-term group $G'$.

\leavevmode \Folio{415}{Chapter 23}{lie-II-later}{\PrintNumber{415}{415}} For convenience we introduce some abbreviations by setting
\hypertarget{lie-tg-II-en-Kap-23-Eq-23}{}
\begin{equation}\tag{23}
\left\{\begin{gathered}
p' + \cdots = P, \quad q' + \cdots = Q, \quad r' + \cdot\cdot = R, \\
x'q' + \cdots = XQ, \quad x'p' - y'q' + \cdots = XP - YQ, \quad y'p' + \cdots = YP.
\end{gathered}\right.
\end{equation}
Here, for example, $XQ$ is by no means the product of two quantities $X$ and $Q$, but only the symbol for the infinitesimal transformation $x'q' + \cdots$.

Since there are no higher-order infinitesimal transformations, we can write down at once the relations among the infinitesimal transformations of first order of $G'$. They are
\hypertarget{lie-tg-II-en-Kap-23-Eq-24}{}
\begin{equation}\tag{24}
\left\{\begin{gathered}
{}[XQ,\; XP - YQ] = -2XQ, \quad [YP,\; XP - YQ] = 2YP \\
{}[XQ,\; YP] = XP - YQ.
\end{gathered}\right.
\end{equation}

There are also relations of the form
\begin{gather*}
{}[Q,\; XQ] = \alpha_1 \cdot XQ + \beta_1(XP - YQ) + \gamma_1 \cdot YP \\
{}[Q,\; XP - YQ] = -Q + \alpha_2 \cdot XQ + \beta_2(XP - YQ) + \gamma_2 \cdot YP.
\end{gather*}
To simplify them, we make the substitution
\[
Q' = Q + A \cdot XQ + B(XP - YQ) + C \cdot YP,
\]
introducing $Q'$ in place of $Q$. This does not materially change relation \hyperlink{lie-tg-II-en-Kap-23-Eq-21p}{$(21')$}, which, written out in full, is plainly
\hypertarget{lie-tg-II-en-Kap-23-Eq-21pp}{}
\begin{equation}\tag{21$''$}
\left\{\begin{gathered}
{}[P, Q] = R + \lambda' \cdot P + \mu' \cdot Q + \nu' \cdot XQ + \pi'(XP - YQ) + \\
+ \rho' \cdot YP.
\end{gathered}\right.
\end{equation}
We get
\begin{gather*}
{}[Q',\; XP - YQ] = -Q' + (\alpha_2 - A)XQ + (\beta_2 + B)(XP - YQ) + \\
+ (\gamma_2 + 3C)YP, \Sic{2-K118} \end{gather*}
and by choosing $A = \alpha_2$, $B = -\beta_2$, $3C = -\gamma_2$, we see that in the expression for $[Q,\; XP - YQ]$ we may simply set $\alpha_2$, $\beta_2$, and $\gamma_2$ equal to zero.

We can therefore assume that $[Q,\; XP - YQ] = -Q$. But if we form the identity
\begin{gather*}
\bigl[[Q,\; XQ],\, XP - YQ\bigr] + \bigl[[XQ,\; XP - YQ],\, Q\bigr] + \\
+ \bigl[[XP - YQ,\; Q],\, XQ\bigr] = 0,
\end{gather*}
we get
\[
\alpha_1 XQ + 3\beta_1(XP - YQ) + 5\gamma_1 \cdot YP = 0,
\]
so $\alpha_1 = \beta_1 = \gamma_1 = 0$, and hence
\[
[Q,\; XQ] = 0, \qquad [Q,\; XP - YQ] = -Q.
\]

\leavevmode \Folio{416}{Chapter 23}{lie-II-later}{\PrintNumber{416}{416}} Next there is an equation
\[
[Q,\; YP] = P + a \cdot XQ + b(XP - YQ) + c \cdot YP.
\]
We introduce the right-hand side as our new $P$, which does not materially change relation \hyperlink{lie-tg-II-en-Kap-23-Eq-21pp}{$(21'')$}, and get
\[
[Q,\; YP] = P.
\]
Moreover, since in the identity
\[
\bigl[[Q,\; YP],\, XQ\bigr] + \bigl[[YP,\; XQ],\, Q\bigr] + \bigl[[XQ,\; Q],\, YP\bigr] = 0
\]
the last two terms give just $-Q$, we have
\[
[P,\; XQ] = Q.
\]
We now form the identity
\begin{gather*}
\bigl[[Q,\; YP],\, XP - YQ\bigr] + \bigl[[YP,\; XP - YQ],\, Q\bigr] + \\
+ \bigl[[XP - YQ,\; Q],\, YP\bigr] = 0
\end{gather*}
and find
\[
[P,\; XP - YQ] = P.
\]
Finally, we have
\[
[P,\; YP] = \alpha \cdot XQ + \beta(XP - YQ) + \gamma \cdot YP,
\]
but the identity
\begin{gather*}
\bigl[[P,\; YP],\, XP - YQ\bigr] + \bigl[[YP,\; XP - YQ],\, P\bigr] + \\
+ \bigl[[XP - YQ,\; P],\, YP\bigr] = 0
\end{gather*}
gives at once
\[
-5\alpha \cdot XQ - 3\beta(XP - YQ) - \gamma \cdot YP = 0.
\]
Consequently $\alpha = \beta = \gamma = 0$, and
\[
[P,\; YP] = 0.
\]
This gives us the following relations:
\hypertarget{lie-tg-II-en-Kap-23-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{gathered}
{}[P,\; XQ] = Q, \quad [P,\; XP - YQ] = P, \quad [P,\; YP] = 0 \\
{}[Q,\; XQ] = 0, \quad [Q,\; XP - YQ] = -Q, \quad [Q,\; YP] = P.
\end{gathered}\right.
\end{equation}

In equation \hyperlink{lie-tg-II-en-Kap-23-Eq-21pp}{$(21'')$} we introduce the right-hand side as our new $R$, and then we have
\[
[P, Q] = R.
\]
But
\begin{gather*}
\bigl[[P, Q],\, XQ\bigr] + \bigl[[Q,\; XQ],\, P\bigr] + \bigl[[XQ,\; P],\, Q\bigr] = 0 \\
\bigl[[P, Q],\, XP - YQ\bigr] + \bigl[[Q,\; XP - YQ],\, P\bigr] + \bigl[[XP - YQ,\; P],\, Q\bigr] = 0 \\
\bigl[[P, Q],\, YP\bigr] + \bigl[[Q,\; YP],\, P\bigr] + \bigl[[YP,\; P],\, Q\bigr] = 0,
\end{gather*}
and from these, using \hyperlink{lie-tg-II-en-Kap-23-Eq-25}{(25)}, we get
\[
[R,\; XQ] = [R,\; XP - YQ] = [R,\; YP] = 0.
\]

Further, we have
\[
[P, R] = \alpha' P + \beta' Q + \gamma' R + \delta' \cdot XQ + \varepsilon'(XP - YQ) + \vartheta' \cdot YP.
\]
\Folio{417}{Chapter 23}{lie-II-later}{\PrintNumber{417}{417}} Working out the identity
\[
\bigl[[P, R],\, XP - YQ\bigr] + \bigl[[R,\; XP - YQ],\, P\bigr] + \bigl[[XP - YQ,\; P],\, R\bigr] = 0
\]
gives
\[
\alpha' P - \beta' Q - 2\delta' XQ + 2\vartheta' YP = [P, R],
\]
so $[P, R] = \alpha' P$, and of course likewise $[Q, R] = \beta'' Q$. Finally, the two identities
\begin{gather*}
\bigl[[P, R],\, XQ\bigr] + \bigl[[R,\; XQ],\, P\bigr] + \bigl[[XQ,\; P],\, R\bigr] = 0 \\
\bigl[[P, Q],\, R\bigr] + \bigl[[Q, R],\, P\bigr] + \bigl[[R, P],\, Q\bigr] = 0
\end{gather*}
give the relations
\[
(\alpha' - \beta'')Q = 0, \qquad -(\beta'' + \alpha')R = 0,
\]
so that $\alpha'$ and $\beta''$ both vanish as well.

We therefore have the relations
\hypertarget{lie-tg-II-en-Kap-23-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
{}[R,\; XQ] = [R,\; XP - YQ] = [R,\; YP] = 0 \\
{}[P, Q] = R, \quad [P, R] = [Q, R] = 0.
\end{gathered}\right.
\end{equation}

This brings all the relations among the six independent infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-20pp}{$(20'')$} of the six-term group $G'$ into a simple canonical form.

\begin{kleindruck}

We may note that after normalization the infinitesimal transformations $P, Q, R$ and so on of our group $G'$ now have the following forms:
\begin{gather*}
P = p' + \cdots, \quad Q = q' + \cdots, \quad R = r' + \lambda'' p' + \mu'' q' + \cdots \\
XQ = x'q' + \cdots, \quad XP - YQ = x'p' - y'q' + \cdots, \quad YP = y'p' + \cdots.
\end{gather*}
But since $[R,\; XQ]$ and $[R,\; YP]$ vanish, it is obvious that $\lambda'' = \mu'' = 0$, so that $R$ too has the simple form
\[
R = r' + \cdots,
\]
where the left out terms are of first and higher order in $x', y', z'$.

\end{kleindruck}

It remains to determine the infinitesimal transformations $P, Q, R$ and so on themselves. We will do this now, choosing the variables so that the group $G'$ takes as simple a form as possible.

The three infinitesimal transformations $P, Q, R$ generate a simply transitive group in the variables $x', y', z'$. Consider, on the other hand, the three infinitesimal transformations
\[
p, \quad q + xr, \quad r,
\]
which, we may note in passing, leave the Pfaffian equation $dz - ydx = 0$ invariant. Clearly they in turn generate, \Folio{418}{Chapter 23}{lie-II-later}{\PrintNumber{418}{418}} in the variables $x, y, z$, a simply transitive group equally composed with the group $P, Q, R$. Thus there is a transformation between the variables $x', y', z'$ and $x, y, z$ (Vol.~I, Theorem~64, p.~340) under which the equations
\[ P = p, \quad Q = q + xr, \quad R = r \]
hold.

Under the transformation we have just discussed, $XQ$ of course takes a new form:
\[ XQ = \xi_1(x, y, z) \cdot p + \eta_1(x, y, z) \cdot q + \zeta_1(x, y, z) \cdot r, \]
where, by the relations
\[ [P, XQ] = Q, \quad [Q, XQ] = [R, XQ] = 0, \]
$\xi_1,\allowbreak{} \eta_1,\allowbreak{} \zeta_1$ must satisfy the differential equations
\begin{gather*}
\frac{\partial \xi_1}{\partial x} = 0, \quad \frac{\partial \eta_1}{\partial x} = 1, \quad \frac{\partial \zeta_1}{\partial x} = x \\
\frac{\partial \xi_1}{\partial y} + x\frac{\partial \xi_1}{\partial z} = \frac{\partial \eta_1}{\partial y} + x\frac{\partial \eta_1}{\partial z} = \frac{\partial \zeta_1}{\partial y} + x\frac{\partial \zeta_1}{\partial z} - \xi_1 = 0 \\
\frac{\partial \xi_1}{\partial z} = \frac{\partial \eta_1}{\partial z} = \frac{\partial \zeta_1}{\partial z} = 0.
\end{gather*}
Integrating, we find
\[ XQ = ap + (b + x)q + \left(c + ay + \frac{x^2}{2}\right)r, \]
where $a, b, c$ denote constants.

Next, let
\[ YP = \xi_2 \cdot p + \eta_2 \cdot q + \zeta_2 \cdot r. \]
Then for $\xi_2,\allowbreak{} \eta_2,\allowbreak{} \zeta_2$ the relations
\[ [P, YP] = 0, \quad [Q, YP] = P, \quad [R, YP] = 0 \]
give the following differential equations:
\begin{gather*}
\frac{\partial \xi_2}{\partial x} = \frac{\partial \eta_2}{\partial x} = \frac{\partial \zeta_2}{\partial x} = \frac{\partial \xi_2}{\partial z} = \frac{\partial \eta_2}{\partial z} = \frac{\partial \zeta_2}{\partial z} = 0 \\
\frac{\partial \xi_2}{\partial y} + x\frac{\partial \xi_2}{\partial z} - 1 = \frac{\partial \eta_2}{\partial y} + x\frac{\partial \eta_2}{\partial z} = \frac{\partial \zeta_2}{\partial y} + x\frac{\partial \zeta_2}{\partial z} - \xi_2 = 0.
\end{gather*}
From these we find
\[ YP = (\alpha + y)p + \beta q + \left(\gamma + \alpha y + \frac{y^2}{2}\right)r, \]
where $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ also denote constants. Since $XP - YQ = [XQ, YP]$, we also get
\[ XP - YQ = (b + x)p - (\alpha + y)q - \{\beta a - b(\alpha + y)\}r. \]

\leavevmode \Folio{419}{Chapter 23}{lie-II-later}{\PrintNumber{419}{419}} Now we must have $[XQ,\allowbreak{} XP - YQ] = -2 \cdot XQ$, so
\[ ap - 2(b + x)q + \{b(b + x) - x(b + x) + a(\alpha + y)\}r = -2 \cdot XQ, \]
from which it follows that $a = 0$, $b^2 = -2c$. Further, we must have
\[ [YP, XP - YQ] = 2 \cdot YP, \]
and hence
\[ 2(\alpha + y)p - \beta q + \{b\beta + (\alpha + y)^2\}r = 2 \cdot YP, \]
or $\beta = 0$, $\alpha^2 = 2\gamma$. We therefore have
\begin{gather*}
XQ = (x + b)q + \frac{1}{2}(x^2 - b^2)r, \\
YP = (y + \alpha)p + \frac{1}{2}(y + \alpha)^2r, \\
XP - YQ = (x + b)p - (y + \alpha)q + b(y + \alpha)r.
\end{gather*}
As one readily checks, the relations
\begin{gather*}
{}[P, XP - YQ] = P, \quad [Q, XP - YQ] = -Q \\
{}[R, XP - YQ] = 0
\end{gather*}
are now also satisfied identically.

To get rid of the constants $\alpha$ and $b$, let us try setting
\[ x'' = x + b, \quad y'' = y + \alpha, \quad z'' = \varphi(x, y, z), \]
which gives
\begin{gather*}
p = p'' + \frac{\partial \varphi}{\partial x} \cdot r'', \quad r = \frac{\partial \varphi}{\partial z} \cdot r'' \\
q + xr = q'' + \left(\frac{\partial \varphi}{\partial y} + x\frac{\partial \varphi}{\partial z}\right)r''.
\end{gather*}
The infinitesimal transformations $p, q + xr, r$ plainly remain unchanged when the new variables $x'', y'', z''$ are introduced if the equations
\[ \frac{\partial \varphi}{\partial x} = 0, \quad \frac{\partial \varphi}{\partial z} = 1, \quad \frac{\partial \varphi}{\partial y} + x\frac{\partial \varphi}{\partial z} = x'' = x + b \]
hold, that is, if $\varphi$ has the form
\[ \varphi = z + by + \mathrm{const.} \]
But if we use this value of $\varphi$, we get
\begin{gather*}
P = p'', \quad Q = q'' + x''r'', \quad R = r'' \\
XQ = x''q'' + \frac{1}{2}x''^2r'', \quad YP = y''p'' + \frac{1}{2}y''^2r'' \\
XP - YQ = x''p'' - y''q''.
\end{gather*}

We have thus found the six-term group
\hypertarget{lie-tg-II-en-Kap-23-Eq-27}{}
\begin{equation}\tag{27}
\boxed{p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r}.
\end{equation}
The group $G'$ defined on \hyperlink{lie-tg-II-en-S-413}{p.~413} is similar to it by \Folio{420}{Chapter 23}{lie-II-later}{\PrintNumber{420}{420}} a point transformation between the variables $x, y, z$ and $x', y', z'$; $G'$ in turn is similar, by transformation \hyperlink{lie-tg-II-en-Kap-23-Eq-22}{(22)}, to the group $G$ that we are really trying to determine. It follows that every group $G$ of contact transformations of the plane $x, z$ that has the properties stated at the beginning of this paragraph is similar to group \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)} by a point transformation in the variables $x, y, z$.

Now group \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)} is indeed a group of contact transformations of the plane $x, z$, for all its infinitesimal transformations are infinitesimal contact transformations, as table \hyperlink{lie-tg-II-en-Kap-23-Eq-11}{(11)} on \hyperlink{lie-tg-II-en-S-405}{p.~405} shows. Moreover, group \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)} plainly meets all the requirements imposed at the beginning of this paragraph (\hyperlink{lie-tg-II-en-S-412}{p.~412}). It is therefore irreducible and leaves no Pfaffian equation invariant that differs from $dz - ydx = 0$.

Further, we know that every other group $G$ of contact transformations of the plane $x, z$ that has the properties given on \hyperlink{lie-tg-II-en-S-412}{p.~412} can leave no further Pfaffian equation invariant besides $dz - ydx = 0$. It follows that the transformation in the variables $x, y, z$ that transfers an arbitrary group $G$ to group \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)} at the same time transfers the Pfaffian equation $dz - ydx = 0$ into itself; in other words, it is a contact transformation of the plane $x, z$.

We see, then, that every irreducible group of contact transformations of the plane $x, z$ that has the properties stated at the beginning of this paragraph is similar to group \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)} by a \textit{contact transformation}.

It seems useful to give another proof of the irreducibility of group \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)}.

To begin with, it does not consist entirely of prolonged point transformations of the plane $x, z$, for it contains an infinitesimal contact transformation, namely $yp + \frac{1}{2}y^2r$, that plainly did not arise by prolonging an infinitesimal point transformation
\[ \xi(x, z)p + \eta(x, z)r \Sic{2-K119} \]
of the plane $x, z$. If group \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)} were reducible, then, it would have to leave invariant (cf. \hyperlink{lie-tg-II-en-Kap-23-Satz-1}{Proposition~1}, \hyperlink{lie-tg-II-en-S-392}{p.~392}, and the remark after that proposition) a linear partial differential equation of the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-28}{}
\begin{equation}\tag{28}
Af = \frac{\partial f}{\partial x} + y\frac{\partial f}{\partial z} + \omega(x, y, z)\frac{\partial f}{\partial y} = 0.
\end{equation}

\leavevmode \Folio{421}{Chapter 23}{lie-II-later}{\PrintNumber{421}{421}} To determine $\omega$, we take the bracket of $Af$ in turn with $p, r, q + xr$ and so find the equations
\[ \frac{\partial \omega}{\partial x} \cdot \frac{\partial f}{\partial y} = 0, \quad \frac{\partial \omega}{\partial z} \cdot \frac{\partial f}{\partial y} = 0, \quad \left(\frac{\partial \omega}{\partial y} + x\frac{\partial \omega}{\partial z}\right)\frac{\partial f}{\partial y} = 0, \]
which, under our assumption, must follow from $Af = 0$ (see Vol.~I, Theorem~20, p.~140). It follows that $\omega$ is a constant. Taking the bracket with $xp - yq$ now gives
\[ \frac{\partial f}{\partial x} + y\frac{\partial f}{\partial z} - \omega\frac{\partial f}{\partial y}, \]
so $\omega$ must be zero. Finally, we take the bracket of
\[ Af = \frac{\partial f}{\partial x} + y\frac{\partial f}{\partial z} \]
with $xq + \frac{1}{2}x^2r$ and thus get the equation
\[ \frac{\partial f}{\partial y} = 0, \]
which cannot follow from $Af = 0$. This is a contradiction, so group \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)} cannot leave any differential equation of the particular form \hyperlink{lie-tg-II-en-Kap-23-Eq-28}{(28)} invariant; it really is irreducible.

We can now state the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{66}\textit{If a group of contact transformations of the plane $x, z$ whose infinitesimal transformations behave regularly in a neighbourhood of the system of values $x = y = z = 0$ contains six independent infinitesimal transformations of the form}
\begin{gather*}
p + \cdots, \quad q + \cdots, \quad r + \cdots \\
(x + \alpha z)q + \cdots, \quad (y + \beta z)p + \cdots \\
(x + \alpha z)p - (y + \beta z)q + \cdots
\end{gather*}
\textit{and contains no infinitesimal transformation of first order in $x, y, z$ whose terms of first order cannot be linearly deduced from}
\[ (x + \alpha z)q, \quad (x + \alpha z)p - (y + \beta z)q, \quad (y + \beta z)p, \]
\textit{then it is six-term and is similar to the irreducible group}
\begin{equation}\tag{27}
\boxed{p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r}
\end{equation}
\textit{of contact transformations of the plane $x, z$ by a contact transformation of that plane.}

We may also mention that the characteristic functions of the infinitesimal contact transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)} are as follows: \Folio{422}{Chapter 23}{lie-II-later}{\PrintNumber{422}{422}}
\[ \boxed{1,\; x,\; y,\; x^2,\; xy,\; y^2}; \]
here we have disregarded the order and numerical factors of the transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{103}

We now look for all groups of contact transformations that contain, in a neighbourhood of $x = y = z = 0$, seven infinitesimal transformations of the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-29}{}
\begin{equation}\tag{29}
\left\{
\begin{gathered}
p + \cdots, \quad q + \cdots, \quad r + \cdots \\
(x + \alpha z)q + \cdots, \quad (x + \alpha z)p - (y + \beta z)q + \cdots, \quad (y + \beta z)p + \cdots \\
(x + \alpha z)p + (y + \beta z)q + 2z(r - \alpha p - \beta q) + \cdots,
\end{gathered}
\right.
\end{equation}
on the assumption that in every infinitesimal transformation of the group that is of first order in $x, y, z$, the terms of first order can be linearly deduced from
\begin{gather*}
(x + \alpha z)q, \quad (x + \alpha z)p - (y + \beta z)q, \quad (y + \beta z)p \\
(x + \alpha z)p + (y + \beta z)q + 2z(r - \alpha p - \beta q).
\end{gather*}
We again use $G$ to denote an arbitrary group that meets these requirements.

We again introduce the new variables
\[ x' = x + \alpha z, \quad y' = y + \beta z, \quad z' = z \]
and thus get in place of $G$ a new group $G'$ that contains, in a neighbourhood of $x' = y' = z' = 0$, seven infinitesimal transformations of the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-29p}{}
\begin{equation}\tag{29$'$}
\left\{
\begin{gathered}
p' + \cdots, \quad q' + \cdots, \quad r' + \cdots \\
x'q' + \cdots, \quad x'p' - y'q' + \cdots, \quad y'p' + \cdots \\
x'p' + y'q' + 2z'r' + \cdots.
\end{gathered}
\right.
\end{equation}
We know from the outset that there is a relation of the form
\[ [p' + \cdots, \quad q' + \cdots] = r' + \lambda p' + \mu q' + \cdots, \]
where the left out terms are of first and higher order\Sic{2-K120} in $x', y', z'$.

The group $G'$ may also contain infinitesimal transformations of second and higher order in $x', y', z'$, say up to and including the $s$-th order, and let
\[ B^{(s)}f = \xi'_s \frac{\partial f}{\partial x'} + \eta'_s \frac{\partial f}{\partial y'} + \zeta'_s \frac{\partial f}{\partial z'} + \cdots \]
be one of its transformations of $s$-th order in $x', y', z'$.

\leavevmode \Folio{423}{Chapter 23}{lie-II-later}{\PrintNumber{423}{423}} As in the preceding case, we readily see that $\xi'_s$ and $\eta'_s$ must be free of $z'$. Moreover, $x'$ and $y'$ cannot possibly occur in $\zeta'_s$, for otherwise, by repeatedly taking the bracket with $r' + \cdots$ and, if necessary, also with $p' + \cdots,\; q' + \cdots$, we would get a transformation of first order in $x', y', z'$ that the group does not contain. Thus $B^{(s)}f$ has the form
\[
\xi'_s(x', y') \cdot p' + \eta'_s(x', y') \cdot q' + C \cdot z'^s r' + \cdots.
\]

If $C$ were nonzero, taking the bracket with $r' + \cdots$ $(s - 1)$ times would give an inadmissible transformation of first order, namely $z'r' + \cdots$, so $C$ must vanish. But now, just as in the preceding paragraph, we see that $s > 1$ is impossible, and thus that $G'$ contains no infinitesimal transformation independent of the seven transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-29p}{$(29')$}.

For the first six of the transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-29p}{$(29')$} we introduce the symbols $P,\allowbreak{} Q,\allowbreak{} R,\allowbreak{} XQ,\allowbreak{} XP - YQ,\allowbreak{} YP$ as before, and we also set $x'p' + y'q' + 2z'r' + \cdots = U$. Then we have at once
\hypertarget{lie-tg-II-en-Kap-23-Eq-30}{}
\begin{equation}\tag{30}
\left\{\begin{gathered}
{}[XQ,\; XP - YQ] = -2XQ, \quad [XQ,\; YP] = XP - YQ, \\
{}[YP,\; XP - YQ] = 2YP \\
{}[XQ,\; U] = 0, \quad [XP - YQ,\; U] = 0, \quad [YP,\; U] = 0.
\end{gathered}\right.
\end{equation}

Further, there are relations of the form
\begin{gather*}
{}[P, U] = P + \sum_{i=1}^3 \alpha_i T_i + \beta U \\
{}[Q, U] = Q + \sum_{i=1}^3 \gamma_i T_i + \delta U,
\end{gather*}
where $T_1, T_2, T_3$ stand for $XQ, XP - YQ, YP$ for short. If we introduce the right-hand sides here as our new $P$ and $Q$, in that order, we get simply
\hypertarget{lie-tg-II-en-Kap-23-Eq-31}{}
\begin{equation}\tag{31}
[P, U] = P, \qquad [Q, U] = Q.
\end{equation}

The identity
\[
\bigl[[P, U],\, T_i\bigr] + \bigl[[U, T_i],\, P\bigr] + \bigl[[T_i, P],\, U\bigr] = 0
\]
now gives the value of $[P, T_i]$ at once, and in the same way we get the value of $[Q, T_i]$. In fact, we find
\hypertarget{lie-tg-II-en-Kap-23-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{gathered}
{}[P,\; XQ] = Q, \quad [P,\; XP - YQ] = P, \quad [P,\; YP] = 0 \\
{}[Q,\; YP] = P, \quad [Q,\; XP - YQ] = -Q, \quad [Q,\; XQ] = 0.
\end{gathered}\right.
\end{equation}

As in the preceding case, we set $[P, Q] = R$. Then, by forming the identities \Folio{424}{Chapter 23}{lie-II-later}{\PrintNumber{424}{424}}
\begin{gather*}
\bigl[[P, Q],\, T_i\bigr] + \bigl[[Q, T_i],\, P\bigr] + \bigl[[T_i, P],\, Q\bigr] = 0 \\
\bigl[[P, Q],\, U\bigr] + [Q, P] - [P, Q] = 0,
\end{gather*}
we find the relations
\hypertarget{lie-tg-II-en-Kap-23-Eq-33}{}
\begin{equation}\tag{33}
\left\{\begin{gathered}
{}[R,\; XQ] = [R,\; XP - YQ] = [R,\; YP] = 0 \\
{}[R, U] = 2R.
\end{gathered}\right.
\end{equation}

Finally, we have
\[
[P, R] = \alpha' P + \beta' Q + \gamma' R + \sum_{i=1}^3 \delta'_i T_i + \varepsilon' U,
\]
but the identity
\[
\bigl[[P, R],\, U\bigr] + 2[R, P] - [P, R] = 0
\]
shows at once that $\alpha' = \beta' = \cdots = \varepsilon' = 0$, so the relations
\hypertarget{lie-tg-II-en-Kap-23-Eq-34}{}
\begin{equation}\tag{34}
[P, Q] = R, \qquad [P, R] = [Q, R] = 0
\end{equation}
hold.

This brings all the relations among the seven infinitesimal transformations of the group $G'$ into canonical form.

Clearly $G'$ contains a six-term subgroup, namely the one generated by the six infinitesimal transformations
\[
P, \quad Q, \quad R, \quad XQ, \quad XP - YQ, \quad YP.
\]
Now since this six-term group meets the requirements stated at the beginning of the preceding paragraph, we can bring it into the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-35}{}
\begin{equation}\tag{35}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r
\end{equation}
by introducing suitable new variables.

The new form $\xi p + \eta q + \zeta r$ that $U$ takes under this change of variables is determined by the relations
\begin{gather*}
{}[P, U] = P, \quad [R, U] = 2R, \quad [Q, U] = Q, \\
{}[XP - YQ,\; U] = 0.
\end{gather*}
These give the following differential equations:
\begin{gather*}
\frac{\partial \xi}{\partial x} = 1, \quad \frac{\partial \eta}{\partial x} = \frac{\partial \zeta}{\partial x} = \frac{\partial \xi}{\partial z} = \frac{\partial \eta}{\partial z} = 0, \quad \frac{\partial \zeta}{\partial z} = 2 \\
\frac{\partial \xi}{\partial y} + x\frac{\partial \xi}{\partial z} = \frac{\partial \eta}{\partial y} + x\frac{\partial \eta}{\partial z} - 1 = \frac{\partial \zeta}{\partial y} + x\frac{\partial \zeta}{\partial z} - \xi - x = 0 \\
x\frac{\partial \xi}{\partial x} - y\frac{\partial \xi}{\partial y} - \xi = x\frac{\partial \eta}{\partial x} - y\frac{\partial \eta}{\partial y} + \eta = x\frac{\partial \zeta}{\partial x} - y\frac{\partial \zeta}{\partial y} = 0,
\end{gather*}
from which we find by integration \Folio{425}{Chapter 23}{lie-II-later}{\PrintNumber{425}{425}}
\[
\xi = x, \quad \eta = y, \quad \zeta = 2(z + c).
\]
Finally, if we introduce $z + c$ as our new $z$, which does not change subgroup \hyperlink{lie-tg-II-en-Kap-23-Eq-35}{(35)}, then $U$ takes the form
\[
U = xp + yq + 2zr
\]
and clearly also satisfies the relations
\[
[XQ,\; U] = [YP,\; U] = 0.
\]

Thus in the new variables $x, y, z$ the group $G'$ takes the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-36}{}
\begin{equation}\tag{36}
\boxed{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr
\end{gathered}}.
\end{equation}

As table \hyperlink{lie-tg-II-en-Kap-23-Eq-11}{(11)}, \hyperlink{lie-tg-II-en-S-405}{p.~405}, shows, the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-36}{(36)} are all infinitesimal contact transformations. Thus group \hyperlink{lie-tg-II-en-Kap-23-Eq-36}{(36)} is a group of contact transformations of the plane $x, z$, and an irreducible one, for it contains the six-term subgroup \hyperlink{lie-tg-II-en-Kap-23-Eq-35}{(35)}, which, by \hyperlink{lie-tg-II-en-S-420}{p.~420}, is irreducible. Just as in the preceding paragraph, this gives us the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{67}\textit{If a group of contact transformations of the plane $x, z$ whose infinitesimal transformations behave regularly in a neighbourhood of the system of values $x = y = z = 0$ contains seven independent infinitesimal transformations of the form}
\begin{gather*}
p + \cdots, \quad q + \cdots, \quad r + \cdots \\
(x + \alpha z)q + \cdots, \quad (x + \alpha z)p - (y + \beta z)q + \cdots, \quad (y + \beta z)p + \cdots \\
(x + \alpha z)p + (y + \beta z)q + 2z(r - \alpha p - \beta q) + \cdots
\end{gather*}
\textit{and contains no infinitesimal transformation of first order in $x, y, z$ whose terms of first order cannot be linearly deduced from}
\begin{gather*}
(x + \alpha z)q, \quad (x + \alpha z)p - (y + \beta z)q, \quad (y + \beta z)p \\
(x + \alpha z)p + (y + \beta z)q + 2z(r - \alpha p - \beta q),
\end{gather*}
\textit{then it is seven-term and is similar to the irreducible group}
\begin{equation}\tag{36}
\boxed{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr
\end{gathered}}
\end{equation}
\textit{of contact transformations of the plane $x, z$ by a contact transformation of that plane.}

\leavevmode \Folio{426}{Chapter 23}{lie-II-later}{\PrintNumber{426}{426}} Disregarding order and numerical factors, the characteristic functions of the infinitesimal contact transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-36}{(36)} are as follows:
\[
\boxed{1,\; x,\; y,\; z - \frac{1}{2}xy,\; x^2,\; xy,\; y^2}.
\]

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{104}

Of the four cases distinguished on \hyperlink{lie-tg-II-en-S-411}{p.~411}, we still have the third and fourth to settle.

In the third case we have to determine all groups of contact transformations that contain eight independent infinitesimal transformations of the form
\begin{gather*}
p + \cdots, \quad q + \cdots, \quad r + \cdots \\
xq + \cdots, \quad xp - yq + \cdots, \quad yp + \cdots, \quad zp + \cdots, \quad zq + \cdots,
\end{gather*}
on the assumption that in every infinitesimal transformation of the group that is of first order in the $x, y, z$, the terms of first order can be linearly deduced from
\[
xq, \quad xp - yq, \quad yp, \quad zp, \quad zq.
\]

The two infinitesimal contact transformations
\[
q + \cdots, \quad zp + \cdots
\]
have two characteristic functions whose series expansions, in that order, are
\[
-x - \alpha z + \cdots, \quad yz + \kappa z^2 + \cdots,
\]
where $\alpha$ and $\kappa$ denote certain constants that we cannot determine more precisely. Thus, by \hyperlink{lie-tg-II-en-S-405}{p.~405}, the infinitesimal contact transformation $[q + \cdots,\; zp + \cdots]$ has the characteristic function
\begin{gather*}
-\frac{\partial}{\partial y}(x + \alpha z) \cdot \frac{\partial}{\partial x}(yz + \kappa z^2) + \\
+ \frac{\partial}{\partial x}(x + \alpha z) \cdot \frac{\partial}{\partial y}(yz + \kappa z^2) + \cdots = z + \cdots,
\end{gather*}
where the left out terms are of second and higher order in $x, y, z$. Now an infinitesimal contact transformation with a characteristic function of the form $z + \cdots$ has, as one readily checks (cf. \hyperlink{lie-tg-II-en-S-405}{p.~405}), the form
\[
-(yq + zr) + \lambda \cdot xq + \mu(xp - yq) + \nu \cdot yp + \pi \cdot zp + \rho \cdot zq + \cdots,
\]
where $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi,\allowbreak{} \rho$ are certain constants and the left out terms are of second or higher order in $x, y, z$. \Folio{427}{Chapter 23}{lie-II-later}{\PrintNumber{427}{427}} But in our case an infinitesimal transformation of this kind cannot occur, so we have a contradiction.

\textit{This proves that there are no groups at all of the required kind.}

We come to the fourth and last case.

We are looking for all groups of contact transformations of the plane $x, z$ that contain nine infinitesimal transformations of the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-37}{}
\begin{equation}\tag{37}
\left\{\begin{gathered}
P = p + \cdots, \quad Q = q + \cdots, \quad R = r + \cdots \\
XQ = xq + \cdots, \quad XP - YQ = xp - yq + \cdots, \quad YP = yp + \cdots \\
U = xp + yq + 2zr + \cdots, \quad ZP = zp + \cdots, \quad ZQ = zq + \cdots.
\end{gathered}\right.
\end{equation}
We assume that the groups in question contain no infinitesimal transformation of first order in $x, y, z$ whose terms of first order cannot be linearly deduced from
\[
xq, \quad xp - yq, \quad yp, \quad xp + yq + 2zr, \quad zp, \quad zq.
\]
We recall, moreover, that we know from the outset that there is a relation of the form
\[
[p + \cdots,\; q + \cdots] = r + \lambda p + \mu q + \cdots,
\]
where the left out terms are of first and higher order (see \hyperlink{lie-tg-II-en-S-407}{p.~407}).

Again, let $G$ denote any group that meets these requirements.

Since the two infinitesimal contact transformations $ZP$ and $ZQ$ have characteristic functions of the forms $yz + \alpha z^2 + \cdots$ and $-xz + \beta z^2 + \cdots$, it follows by \hyperlink{lie-tg-II-en-S-405}{p.~405} that $[ZP, ZQ]$, which of course also belongs to the group $G$, has a characteristic function of the form $-z^2 + \cdots$ and therefore has the form
\[
[ZP, ZQ] = \xi_2 \cdot p + \eta_2 \cdot q + z^2 r + \cdots,
\]
where $\xi_2$ and $\eta_2$ are entire homogeneous functions of second degree in $x, y, z$, while the order of the left out terms is greater than 2.

Suppose now that the group $G$ contains further infinitesimal transformations whose order in $x, y, z$ is greater than 1 and at most, say, $s$, and let
\[
B^{(s)}f = \xi_s \cdot p + \eta_s \cdot q + \zeta_s \cdot r + \cdots
\]
be a transformation of $s$-th order in $G$. As in \hyperlink{lie-tg-II-en-Par-102}{\S~102}, we see first that $\zeta_s$ must have the form $C \cdot z^s$. Now if $s > 2$, taking the bracket of $B^{(s)}f$ with $\xi_2 p + \eta_2 q + z^2 r + \cdots$\Sic{2-K121} gives a transformation of $(s + 1)$-th order: \Folio{428}{Chapter 23}{lie-II-later}{\PrintNumber{428}{428}}
\[
\xi_{s+1}p + \eta_{s+1}q + C \cdot z^{s+1}r + \cdots,
\]
so $C$ must have the value zero. If, on the other hand, $s = 2$, we can use $\xi_2 p + \eta_2 q + z^2 r + \cdots$ to get rid of $C$. In either case we reach a transformation of the form
\[
\xi_s(x, y, z)p + \eta_s(x, y, z)q + \cdots.
\]
By repeatedly taking the bracket of this transformation with $zp + \cdots$ and $zq + \cdots$, we eventually get
\[
Az^s p + Bz^s q + \cdots,
\]
where $A$ and $B$ cannot both vanish; then by taking brackets with $xq + \cdots$ and $yp + \cdots$ we find both transformations $z^s p + \cdots$, $z^s q + \cdots$.

The expressions
\begin{gather*}
{}[z^s p + \cdots, \quad \xi_2 p + \eta_2 q + z^2 r + \cdots] \\
{}[z^s q + \cdots, \quad \xi_2 p + \eta_2 q + z^2 r + \cdots]
\end{gather*}
are infinitesimal transformations of $(s + 1)$-th order and must therefore vanish identically. This gives
\[
\frac{\partial \xi_2}{\partial x} - sz = 0, \quad \frac{\partial \eta_2}{\partial y} - sz = 0, \quad \frac{\partial \eta_2}{\partial x} = \frac{\partial \xi_2}{\partial y} = 0,
\]
or
\[
\xi_2 = sxz + l \cdot z^2, \quad \eta_2 = syz + m \cdot z^2.
\]
Taking the bracket of $\xi_2 p + \eta_2 q + z^2 r + \cdots$ with $r + \cdots$ thus gives a transformation of first order
\[
(sx + 2lz)p + (sy + 2mz)q + 2zr + \cdots
\]
that must be contained in $G$. But this is possible only if $s = 1$, and that is precisely the case we have ruled out.

This proves that, apart from the infinitesimal transformation
\[
\xi_2 p + \eta_2 q + z^2 r + \cdots,
\]
$G$ cannot contain any infinitesimal transformation whose order in $x, y, z$ is greater than $1$.

To determine $\xi_2$ and $\eta_2$, we note that the expressions
\begin{gather*}
{}[zp + \cdots, \quad \xi_2 p + \eta_2 q + z^2 r + \cdots] \\
{}[zq + \cdots, \quad \xi_2 p + \eta_2 q + z^2 r + \cdots]
\end{gather*}
must vanish, since otherwise they would give infinitesimal transformations of second order that belonged to $G$ but did not have the form $\xi_2 p + \eta_2 q + z^2 r + \cdots$. Much as before, this gives
\[
\xi_2 = xz + lz^2, \quad \eta_2 = yz + mz^2,
\]
\Folio{429}{Chapter 23}{lie-II-later}{\PrintNumber{429}{429}} and by taking brackets with $xq + \cdots$, $yp + \cdots$ we find, finally, that $l$ and $m$ are both zero.

Only one infinitesimal transformation, then, is added to the nine infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-37}{(37)} of the group $G$ already given, namely
\[
V = xzp + yzq + z^2 r + \cdots,
\]
and by what we have just seen, $[ZP,\; ZQ] = V$.

We now go on to write down the relations among the ten infinitesimal transformations of $G$. As in \hyperlink{lie-tg-II-en-Par-103}{\S~103}, we sometimes denote the expressions $XQ$, $XP - YQ$, $YP$ by $T_1, T_2, T_3$ for short.

We have at once
\hypertarget{lie-tg-II-en-Kap-23-Eq-38}{}
\begin{equation}\tag{38}
\left\{
\begin{gathered}
{}[XQ,\; V] = [XP - YQ,\; V] = [YP,\; V] = 0 \\
{}[ZP,\; V] = [ZQ,\; V] = 0, \quad [U, V] = 2V \\
{}[ZP,\; ZQ] = V.
\end{gathered}
\right.
\end{equation}

There are also certain relations of the form
\begin{gather*}
{}[T_i, U] = a_i V \range{i = 1, 2, 3} \\
{}[ZP,\; U] = -ZP + bV, \quad [ZQ,\; U] = -ZQ + cV.
\end{gather*}
By adding a suitable multiple of $V$ to each of the transformations $T_i$, $ZP$, $ZQ$, we can make $a_i, b$ and $c$ vanish without changing relations \hyperlink{lie-tg-II-en-Kap-23-Eq-38}{(38)}. This gives us
\hypertarget{lie-tg-II-en-Kap-23-Eq-39}{}
\begin{equation}\tag{39}
\left\{
\begin{gathered}
{}[ZP,\; U] = -ZP, \quad [ZQ,\; U] = -ZQ \\
{}[XQ,\; U] = [XP - YQ,\; U] = [YP,\; U] = 0.
\end{gathered}
\right.
\end{equation}

If we form the identity between $T_i, T_\kappa$ and $U$, we find that, since $[T_i, U]$ and $[T_\kappa, U]$ vanish, $\bigl[[T_i, T_\kappa],\, U\bigr]$ is always zero as well. Now $[T_i, T_\kappa]$ has the form $\delta_{i\kappa} T_j + \beta_{i\kappa} V$, where $\delta_{i\kappa}$ takes one of the values $-2, +1, +2$, so every $\beta_{i\kappa}$ must be zero, and we have
\hypertarget{lie-tg-II-en-Kap-23-Eq-40}{}
\begin{equation}\tag{40}
\left\{
\begin{gathered}
{}[XQ,\; XP - YQ] = -2XQ, \quad [YP,\; XP - YQ] = 2YP \\
{}[XQ,\; YP] = XP - YQ.
\end{gathered}
\right.
\end{equation}

If we denote $ZP$ and $ZQ$ by $S_1$ and $S_2$, there are equations of the form
\[
[T_i, S_\kappa] = \varepsilon_{i\kappa} S_j + \gamma_{i\kappa} V,
\]
where $\varepsilon$ can take the values $0, 1, -1$. But the identity
\[
\bigl[[T_i, S_\kappa],\, U\bigr] - [S_\kappa, T_i] = 0
\]
shows that $\gamma_{i\kappa}$ vanishes, so we get
\hypertarget{lie-tg-II-en-Kap-23-Eq-41}{}
\begin{equation}\tag{41}
\left\{
\begin{gathered}
{}[ZP,\; XQ] = ZQ, \quad [ZP,\; XP - YQ] = ZP, \quad [ZP,\; YP] = 0 \\
{}[ZQ,\; XQ] = 0, \quad [ZQ,\; XP - YQ] = -ZQ, \quad [ZQ,\; YP] = ZP.
\end{gathered}
\right.
\end{equation}

\leavevmode \Folio{430}{Chapter 23}{lie-II-later}{\PrintNumber{430}{430}} In the equation
\[
[R, U] = 2R + \sum \alpha_i T_i + \sum \beta_\kappa S_\kappa + \gamma U + \delta V
\]
we introduce
\[
R + \frac{1}{2}(\sum \alpha_i T_i + \gamma U) + \frac{1}{3}\sum \beta_\kappa S_\kappa + \frac{1}{4}\delta V
\]
as our new $R$ and get $[R, U] = 2R$. Further, $[R, V] = U + aV$, but the identity
\[
\bigl[[R, V],\, U\bigr] - 2[V, R] - 2[R, V] = 0 \Sic{2-K122} \]
shows that $a$ vanishes, so $[R, V] = U$. We also have
\[
[R, T_i] = \sum \lambda_i T_i + \sum \mu_\kappa S_\kappa + \nu U + \pi V,
\]
but the identity
\[
\bigl[[R, T_i],\, U\bigr] - 2[R, T_i] = 0
\]
at once gives $[R, T_i] = 0$. Thus the relations
\hypertarget{lie-tg-II-en-Kap-23-Eq-42}{}
\begin{equation}\tag{42}
\left\{
\begin{gathered}
{}[R, V] = U, \quad [R, U] = 2R \\
{}[R,\; XQ] = [R,\; XP - YQ] = [R,\; YP] = 0
\end{gathered}
\right.
\end{equation}
hold.

We normalize the transformations $P$ and $Q$ so that the relations
\hypertarget{lie-tg-II-en-Kap-23-Eq-43}{}
\begin{equation}\tag{43}
[R,\; ZP] = P, \quad [R,\; ZQ] = Q
\end{equation}
hold. Then we form the identities
\[
\bigl[[R, S_i],\, T_\kappa\bigr] + \bigl[[S_i, T_\kappa],\, R\bigr] + \bigl[[T_\kappa, R],\, S_i\bigr] = 0,
\]
bearing in mind that $[R, T_i] = 0$ and $[T_i, S_\kappa] = \varepsilon_{i\kappa} S_j$. We find
\hypertarget{lie-tg-II-en-Kap-23-Eq-44}{}
\begin{equation}\tag{44}
\left\{
\begin{gathered}
{}[P,\; XQ] = Q, \quad [P,\; XP - YQ] = P, \quad [P,\; YP] = 0 \\
{}[Q,\; XQ] = 0, \quad [Q,\; XP - YQ] = -Q, \quad [Q,\; YP] = P.
\end{gathered}
\right.
\end{equation}

In just the same way, the identities
\begin{gather*}
\bigl[[R, S_\kappa],\, V\bigr] + \bigl[[S_\kappa, V],\, R\bigr] + \bigl[[V, R],\, S_\kappa\bigr] = 0 \\
\bigl[[R, S_\kappa],\, U\bigr] + \bigl[[S_\kappa, U],\, R\bigr] + \bigl[[U, R],\, S_\kappa\bigr] = 0
\end{gather*}
show that the relations
\hypertarget{lie-tg-II-en-Kap-23-Eq-45}{}
\begin{equation}\tag{45}
\left\{
\begin{gathered}
{}[P, V] = ZP, \quad [Q, V] = ZQ \\
{}[P, U] = P, \quad [Q, U] = Q
\end{gathered}
\right.
\end{equation}
hold.

The two identities
\[
\bigl[[P,\; ZP],\, YP\bigr] = 0, \quad \bigl[[P,\; ZP],\, XP - YQ\bigr] - 2[P,\; ZP] = 0
\]
show that in the expression
\begin{gather*}
{}[P,\; ZP] = \alpha' \cdot XQ + \beta' \cdot (XP - YQ) + \gamma' \cdot YP + \\
+ \delta' \cdot ZP + \varepsilon' \cdot ZQ + \vartheta' \cdot U + \kappa' \cdot V
\end{gather*}
\Folio{431}{Chapter 23}{lie-II-later}{\PrintNumber{431}{431}} all the coefficients except $\gamma'$ vanish, so $[P,\; ZP] = \gamma' \cdot YP$. We also have
\begin{gather*}
\bigl[[R,\; ZP],\, ZQ\bigr] + [V, R] + \bigl[[ZQ,\; R],\, ZP\bigr] = 0 \\
\bigl[[P,\; ZP],\, XQ\bigr] + [ZQ,\; P] - [Q,\; ZP] = 0,
\end{gather*}
from which it follows that
\[
[P,\; ZQ] - [Q,\; ZP] = U, \quad [P,\; ZQ] + [Q,\; ZP] = -\gamma'(XP - YQ),
\]
or
\begin{gather*}
{}[P,\; ZQ] = \frac{1}{2}U - \frac{1}{2}\gamma'(XP - YQ) \\
{}[Q,\; ZP] = -\frac{1}{2}U - \frac{1}{2}\gamma'(XP - YQ).
\end{gather*}

From the identity
\[
\bigl[[P,\; ZP],\, ZQ\bigr] + [V, P] + \bigl[[ZQ,\; P],\, ZP\bigr] = 0
\]
we find
\[
-\gamma' \cdot ZP - ZP - \frac{1}{2}ZP - \frac{1}{2}\gamma' \cdot ZP = 0,
\]
so $\gamma' = -1$, and the identity
\[
\bigl[[Q,\; ZP],\, XQ\bigr] + [ZQ,\; Q] = 0
\]
also gives $[Q,\; ZQ] = XQ$. Thus the relations
\hypertarget{lie-tg-II-en-Kap-23-Eq-46}{}
\begin{equation}\tag{46}
\left\{
\begin{gathered}
{}[P,\; ZP] = -YP, \quad [P,\; ZQ] = \frac{1}{2}(XP - YQ) + \frac{1}{2}U \\
{}[Q,\; ZQ] = XQ, \quad [Q,\; ZP] = \frac{1}{2}(XP - YQ) - \frac{1}{2}U
\end{gathered}
\right.
\end{equation}
hold.

By forming the identity
\[
\bigl[[P, R],\, U\bigr] - 3[P, R] = 0
\]
we get $[P, R] = 0$ at once, and likewise $[Q, R] = 0$. Finally, from the identity
\[
\bigl[[R,\; ZP],\, Q\bigr] - \frac{1}{2}[XP - YQ - U,\; R] = 0
\]
we find the relation $[P, Q] = R$. Thus
\hypertarget{lie-tg-II-en-Kap-23-Eq-47}{}
\begin{equation}\tag{47}
[P, R] = [Q, R] = 0, \quad [P, Q] = R.
\end{equation}

This brings all the relations among the ten infinitesimal transformations of $G$ into a simple canonical form.

Now the seven infinitesimal transformations
\[
P, \quad Q, \quad R, \quad XQ, \quad XP - YQ, \quad YP, \quad U
\]
clearly generate a seven-term subgroup of $G$, and by \hyperlink{lie-tg-II-en-Thm-67}{Theorem~67}, \hyperlink{lie-tg-II-en-S-425}{p.~425}, this subgroup is similar by a contact transformation of the plane $x, z$ to the group
\begin{gather*}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2 r, \quad xp - yq, \quad yp + \frac{1}{2}y^2 r \\
xp + yq + 2zr.
\end{gather*}
\Folio{432}{Chapter 23}{lie-II-later}{\PrintNumber{432}{432}} If, then, we introduce new variables in $G$ by this contact transformation, we get
\begin{gather*}
P = p, \quad Q = q + xr, \quad R = r, \quad U = xp + yq + 2zr \\
XQ = xq + \frac{1}{2}x^2 r, \quad XP - YQ = xp - yq, \quad YP = yp + \frac{1}{2}y^2 r.
\end{gather*}

The new form $\xi p + \eta q + \zeta r$ that the transformation $ZP$ takes in the new variables is determined by the relations
\begin{gather*}
{}[P,\; ZP] = -\left(yp + \frac{1}{2}y^2 r\right), \quad [R,\; ZP] = p \\
{}[Q,\; ZP] = -(yq + zr), \quad [U,\; ZP] = ZP,
\end{gather*}
which give
\begin{gather*}
\frac{\partial \xi}{\partial x} = -y, \quad \frac{\partial \eta}{\partial x} = 0, \quad \frac{\partial \zeta}{\partial x} = -\frac{1}{2}y^2 \\
\frac{\partial \xi}{\partial z} = 1, \quad \frac{\partial \eta}{\partial z} = \frac{\partial \zeta}{\partial z} = 0 \\
\frac{\partial \xi}{\partial y} + x\frac{\partial \xi}{\partial z} = \frac{\partial \eta}{\partial y} + x\frac{\partial \eta}{\partial z} + y = \frac{\partial \zeta}{\partial y} + x\frac{\partial \zeta}{\partial z} - \xi + z = 0 \\
x\frac{\partial \xi}{\partial x} + y\frac{\partial \xi}{\partial y} + 2z\frac{\partial \xi}{\partial z} = 2\xi, \quad x\frac{\partial \eta}{\partial x} + y\frac{\partial \eta}{\partial y} + 2z\frac{\partial \eta}{\partial z} = 2\eta \\
x\frac{\partial \zeta}{\partial x} + y\frac{\partial \zeta}{\partial y} + 2z\frac{\partial \zeta}{\partial z} = 3\zeta.
\end{gather*}

From these we find
\[
\xi = z - xy, \quad \eta = -\frac{1}{2}y^2, \quad \zeta = -\frac{1}{2}xy^2
\]
and hence
\[
ZP = (z - xy)p - \frac{1}{2}y^2 q - \frac{1}{2}xy^2 r.
\]
Further, $[ZP,\; XQ] = ZQ$, so
\[
ZQ = \frac{1}{2}x^2 p + zq + xzr,
\]
and finally
\[
[ZP,\; ZQ] = V = \left(xz - \frac{1}{2}x^2 y\right)p + \left(yz - \frac{1}{2}xy^2\right)q + \left(z^2 - \frac{1}{4}x^2 y^2\right)r.
\]
Thus in the new variables our group $G$ has the form
\hypertarget{lie-tg-II-en-Kap-23-Eq-48}{}
\begin{equation}\tag{48}
\boxed{
\begin{gathered}
p,\; q + xr,\; r,\; xq + \frac{1}{2}x^2 r,\; xp - yq,\; yp + \frac{1}{2}y^2 r \\
xp + yq + 2zr,\; (z - xy)p - \frac{1}{2}y^2 q - \frac{1}{2}xy^2 r,\; \frac{1}{2}x^2 p + zq + xzr \\
\left(xz - \frac{1}{2}x^2 y\right)p + \left(yz - \frac{1}{2}xy^2\right)q + \left(z^2 - \frac{1}{4}x^2 y^2\right)r
\end{gathered}
}.
\end{equation}

All ten infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-23-Eq-48}{(48)} leave the Pfaffian equation $dz - ydx = 0$ invariant and so are infinitesimal contact transformations of the plane $x, z$. In fact, apart from order and numerical factors, their characteristic functions are as follows: \Folio{433}{Chapter 23}{lie-II-later}{\PrintNumber{433}{433}}
\[
\boxed{\begin{gathered}
1, \quad x, \quad y, \quad z - \frac{1}{2}xy, \quad x^2, \quad xy, \quad y^2 \\
x\left(z - \frac{1}{2}xy\right), \quad y\left(z - \frac{1}{2}xy\right), \quad \left(z - \frac{1}{2}xy\right)^2
\end{gathered}}.
\]
Group \hyperlink{lie-tg-II-en-Kap-23-Eq-48}{(48)} is therefore a group of contact transformations of the plane $x, z$, and plainly an irreducible one, for it contains a six-term subgroup and a seven-term subgroup that are both irreducible [group \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)} on \hyperlink{lie-tg-II-en-S-419}{p.~419} and group \hyperlink{lie-tg-II-en-Kap-23-Eq-36}{(36)} on \hyperlink{lie-tg-II-en-S-425}{p.~425}].

We can now state the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{68}\textit{If a group of contact transformations of the plane $x, z$ whose infinitesimal transformations behave regularly in a neighbourhood of the system of values $x = y = z = 0$ contains nine independent infinitesimal transformations of the form}
\begin{gather*}
p + \cdots, \quad q + \cdots, \quad r + \cdots, \\
xq + \cdots, \quad xp - yq + \cdots, \quad yp + \cdots \\
xp + yq + 2zr + \cdots, \quad zp + \cdots, \quad zq + \cdots
\end{gather*}
\textit{and contains no infinitesimal transformation of first order in $x, y, z$ whose terms of first order\Sic{2-R5.11} cannot be linearly deduced from}
\[
xq, \quad xp - yq, \quad yp, \quad zp, \quad zq, \quad xp + yq + 2zr,
\]
\textit{then it is ten-term and contains one more infinitesimal transformation, of second order, which has the form}
\[
xzp + yzq + z^2r + \cdots;
\]
\textit{at the same time, it is similar to the irreducible group}
\begin{equation}\tag{48}
\boxed{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr, \quad (z - xy)p - \frac{1}{2}y^2q - \frac{1}{2}xy^2r, \quad \frac{1}{2}x^2p + zq + xzr \\
\left(xz - \frac{1}{2}x^2y\right)p + \left(yz - \frac{1}{2}xy^2\right)q + \left(z^2 - \frac{1}{4}x^2y^2\right)r
\end{gathered}}
\end{equation}
\textit{of contact transformations of the plane $x, z$ by a contact transformation of that plane.}

Finally, putting together the results of the whole chapter, we arrive at the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{69}\textit{Every finite continuous irreducible group of contact transformations of the plane $x, z$ is either six- or seven- or ten-term. It is similar, by a \Folio{434}{Chapter 24}{lie-II-later}{\PrintNumber{434}{434}} contact transformation of the plane $x, z$, either to group \hyperlink{lie-tg-II-en-Kap-23-Eq-27}{(27)} on \hyperlink{lie-tg-II-en-S-419}{p.~419}, to group \hyperlink{lie-tg-II-en-Kap-23-Eq-36}{(36)} on \hyperlink{lie-tg-II-en-S-425}{p.~425}, or, finally, to group \hyperlink{lie-tg-II-en-Kap-23-Eq-48}{(48)} on \hyperlink{lie-tg-II-en-S-432}{p.~432}.}\EDNote{fn104}{434}{*)}{Lie, Göttinger Nachrichten, Dec. 1874; Theorie der Transformationsgruppen IV, V, Archiv for Mathematik, Christiania 1878 and 1879. The method used in this chapter to derive the theorems is already set out in the last paper cited.}

\par\Needspace{10\baselineskip}

\LieKapitel{lie-tg-II-en}{24}{A Closer Look at the Irreducible Groups of Contact Transformations of the Plane.}{Chapter 24. A Closer Look at the Irreducible Groups of Contact Transformations of the Plane.}

In the preceding chapter we determined all the irreducible groups of contact transformations of the plane and found that there are only three different types of such groups: a six-term type, a seven-term type, and a ten-term type. We now want to look a little more closely at the three groups we found in the preceding chapter as representatives of these three types. We first examine the composition of these groups and settle the most important questions that arise about it: we determine the invariant subgroups of all three groups and find, in particular, that the ten-term group is simple. This includes as well the task of determining the largest subgroups of the ten-term group, which we carry out in a later paragraph (in \hyperlink{lie-tg-II-en-Par-111}{\S~111}). We also ask which differential equations of lowest order remain invariant under the ten-term group. Finally, we turn to those groups of point transformations that are isomorphic to our ten-term group of contact transformations of the plane and have as few variables as possible.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{105}

In this paragraph we determine all the invariant subgroups of the three irreducible groups of contact transformations that we found in the preceding chapter. We begin with the \textit{six}-term group
\hypertarget{lie-tg-II-en-Kap-24-Eq-1}{}
\begin{equation}\tag{1}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r.
\end{equation}

An invariant subgroup $g$ of \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)} must in any case contain an infinitesimal transformation of the form \Folio{435}{Chapter 24}{lie-II-later}{\PrintNumber{435}{435}}
\hypertarget{lie-tg-II-en-Kap-24-Eq-2}{}
\begin{equation}\tag{2}
\alpha p + \beta(q + xr) + \gamma r,
\end{equation}
for from any infinitesimal transformation of $g$ not of the form \hyperlink{lie-tg-II-en-Kap-24-Eq-2}{(2)} we get, by taking the bracket with $p$ or $q + xr$, a transformation of the form \hyperlink{lie-tg-II-en-Kap-24-Eq-2}{(2)} that belongs to $g$. If we now take the bracket of \hyperlink{lie-tg-II-en-Kap-24-Eq-2}{(2)} with $q + xr$ and with $p$, we find that with \hyperlink{lie-tg-II-en-Kap-24-Eq-2}{(2)}, $g$ also contains both transformations $\alpha r$ and $\beta r$. From this we can conclude that $r$ occurs in the invariant subgroup $g$ in any case: otherwise we would have to have $\alpha = \beta = 0$, and then $\gamma$ would vanish as well, so that $g$ would contain no infinitesimal transformation of the form \hyperlink{lie-tg-II-en-Kap-24-Eq-2}{(2)} at all and hence no infinitesimal transformation at all.

Clearly $r$ itself generates a one-term invariant subgroup of the six-term group \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}. Indeed, it is an excellent infinitesimal transformation of that group, since it is interchangeable with all the transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)} (see Vol.~I, p.~276).

If the invariant subgroup $g$ of \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)} contains other infinitesimal transformations besides $r$, then it certainly contains one of the form
\hypertarget{lie-tg-II-en-Kap-24-Eq-3}{}
\begin{equation}\tag{3}
\alpha p + \beta(q + xr),
\end{equation}
for every transformation different from $r$ that is not of the form \hyperlink{lie-tg-II-en-Kap-24-Eq-2}{(2)}\Sic{2-K123} gives, by taking the bracket with $p$ or $q + xr$, a transformation \hyperlink{lie-tg-II-en-Kap-24-Eq-2}{(2)} in which $\alpha$ and $\beta$ do not both vanish. But taking the bracket of \hyperlink{lie-tg-II-en-Kap-24-Eq-3}{(3)} with $xp - yq$, $xq + \frac{1}{2}x^2r$, and $yp + \frac{1}{2}y^2r$ gives
\[
\alpha p - \beta(q + xr), \quad \alpha(q + xr), \quad \beta p,
\]
so $p$ and $q + xr$ must both occur in $g$; and indeed $p, q + xr, r$ is an invariant subgroup of \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}.

Finally, besides $p, q + xr, r$, $g$ might also contain an infinitesimal transformation of the form
\hypertarget{lie-tg-II-en-Kap-24-Eq-4}{}
\begin{equation}\tag{4}
\lambda\left(xq + \frac{1}{2}x^2r\right) + \mu(xp - yq) + \nu\left(yp + \frac{1}{2}y^2r\right),
\end{equation}
but that is impossible: taking the bracket of \hyperlink{lie-tg-II-en-Kap-24-Eq-4}{(4)} with $xq + \frac{1}{2}x^2r$ and so on would show at once that $g$ contained all three infinitesimal transformations $xq + \frac{1}{2}x^2r$ and so on, so that it coincided with group \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}. Consequently group \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)} has no invariant subgroups other than the two we have just found:
\[
r; \quad p, \quad q + xr, \quad r.
\]

We now come to the seven-term group
\hypertarget{lie-tg-II-en-Kap-24-Eq-5}{}
\begin{equation}\tag{5}
\left\{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr,
\end{gathered}\right.
\end{equation}
\Folio{436}{Chapter 24}{lie-II-later}{\PrintNumber{436}{436}} which arises from the six-term group \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)} by adjoining the transformation $xp + yq + 2zr$.

Since \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)} is plainly an invariant subgroup of group \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}, and since the same holds for the only two invariant subgroups of group \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}, namely the two groups
\[
r; \quad p, \quad q + xr, \quad r,
\]
we need only look for those invariant subgroups of \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)} that are not contained in group \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}. Every such invariant subgroup of \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}, if it is $m$-term, contains an $(m - 1)$-term subgroup that belongs to group \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)} and is invariant in it (cf. Vol.~I, p.~211, Proposition~7, and p.~264, Proposition~10). Thus there can be at most two kinds of invariant subgroups of this sort in group \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}: first, two-term subgroups whose infinitesimal transformations have the form
\hypertarget{lie-tg-II-en-Kap-24-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{gathered}
r, \quad xp + yq + 2zr + \alpha p + \beta(q + xr) + \\
+ \gamma\left(xq + \frac{1}{2}x^2r\right) + \delta(xp - yq) + \varepsilon\left(yp + \frac{1}{2}y^2r\right),
\end{gathered}\right.
\end{equation}
and second, four-term subgroups of the form
\[
\left\{\begin{gathered}
p, \quad q + xr, \quad r, \quad xp + yq + 2zr + \\
+ \gamma'\left(xq + \frac{1}{2}x^2r\right) + \delta'(xp - yq) + \varepsilon'\left(yp + \frac{1}{2}y^2r\right).
\end{gathered}\right.
\]
In the first case, taking brackets with $p$ and $q + xr$ would give two infinitesimal transformations of the form
\begin{gather*}
p + \beta r + \gamma(q + xr) + \delta p \\
q + xr - \alpha r - \delta(q + xr) + \varepsilon p,
\end{gather*}
which would have to reduce to $\beta r$ and $-\alpha r$, in that order. Since this is impossible, we see that group \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)} has no two-term invariant subgroup of the form \hyperlink{lie-tg-II-en-Kap-24-Eq-6}{(6)}. In the second case, on the other hand, taking brackets with $xq + \frac{1}{2}x^2r$ and so on shows that $\gamma',\allowbreak{} \delta',\allowbreak{} \varepsilon'$ must vanish and that
\[
p, \quad q + xr, \quad r, \quad xp + yq + 2zr
\]
is an invariant subgroup of \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}.

This accounts for all the invariant subgroups of \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}.

Finally, the ten-term irreducible group of contact transformations
\hypertarget{lie-tg-II-en-Kap-24-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr \\
(z - xy)p - \frac{1}{2}y^2q - \frac{1}{2}xy^2r, \quad zq + \frac{1}{2}x^2p + xzr \\
\left(xz - \frac{1}{2}x^2y\right)p + \left(yz - \frac{1}{2}xy^2\right)q + \left(z^2 - \frac{1}{4}x^2y^2\right)r
\end{gathered}\right.
\end{equation}
\Folio{437}{Chapter 24}{lie-II-later}{\PrintNumber{437}{437}} has no invariant subgroup at all. As one readily sees, any such subgroup would have to contain a transformation of the form \hyperlink{lie-tg-II-en-Kap-24-Eq-2}{(2)}, and so in particular the transformation $r$. Taking brackets of $r$ with
\[
(z - xy)p - \frac{1}{2}y^2q - \frac{1}{2}xy^2r \quad \text{etc.}
\]
would now give $p, q + xr$ and $xp + yq + 2zr$, and taking brackets of these transformations with $(z - xy)p + \cdots$ and so on would give all the remaining transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)}.

These results give us the following important theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{70}\textit{The ten-term irreducible group}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr \\
(z - xy)p - \frac{1}{2}y^2q - \frac{1}{2}xy^2r, \quad zq + \frac{1}{2}x^2p + xzr \\
\left(xz - \frac{1}{2}x^2y\right)p + \left(yz - \frac{1}{2}xy^2\right)q + \left(z^2 - \frac{1}{4}x^2y^2\right)r
\end{gathered}\right.
\end{equation}
\textit{of contact transformations of the plane $x, z$ is \gesperrt{simple}. The seven-term irreducible group}
\begin{equation}\tag{5}
\left\{\begin{gathered}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r \\
xp + yq + 2zr
\end{gathered}\right.
\end{equation}
\textit{contains four invariant subgroups, namely the six-term irreducible group}
\begin{equation}\tag{1}
p, \quad q + xr, \quad r, \quad xq + \frac{1}{2}x^2r, \quad xp - yq, \quad yp + \frac{1}{2}y^2r
\end{equation}
\textit{and the following three besides:}
\begin{gather*}
p, \quad q + xr, \quad r, \quad xp + yq + 2zr; \\
p, \quad q + xr, \quad r; \\
r.
\end{gather*}
\textit{Finally, the six-term irreducible group \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)} contains two invariant subgroups, namely}
\[
p, \quad q + xr, \quad r \qquad \text{\textit{and}} \qquad r.
\]

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{106}

The three groups \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} are irreducible groups of contact transformations of the plane $x, z$; consequently they leave invariant neither the family of all $\infty^2$ points nor any family
\[
\psi(x, z, a, b) = 0
\]
of $\infty^2$ curves of the plane $x, z$. There is therefore certainly no ordinary differential equation of second order
\[
\frac{d^2z}{dx^2} = \omega\left(x, z, \frac{dz}{dx}\right) \Sic{2-K124} \]
\Folio{438}{Chapter 24}{lie-II-later}{\PrintNumber{438}{438}} that remains invariant under any of our three groups. There may, on the other hand, be ordinary differential equations of third order that admit our three groups.

To find the differential equations of third order in question, we regard $z$ as a function of $x$ and $y$ as the differential quotient of $z$ with respect to $x$, and prolong the ten infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} according to the rules of \hyperlink{lie-tg-II-en-Kap-22}{Chap.~22} by including the second and third differential quotients of $z$. If we use the abbreviations
\[
y = \frac{dz}{dx} = z', \quad \frac{d^2z}{dx^2} = z'', \quad \frac{d^3z}{dx^3} = z''',
\]
we get the following prolonged infinitesimal transformations:
\[
\begin{array}{@{}r@{\quad}c@{\quad}l@{}}
p & \text{yields:} & \dfrac{\partial f}{\partial x} \\[1.8ex]
r & \text{''} & \dfrac{\partial f}{\partial z} \\[1.8ex]
xr + q & \text{''} & x\dfrac{\partial f}{\partial z} + \dfrac{\partial f}{\partial z'} \\[1.8ex]
\frac{1}{2}x^2r + xq & \text{''} & \frac{1}{2}x^2\dfrac{\partial f}{\partial z} + x\dfrac{\partial f}{\partial z'} + \dfrac{\partial f}{\partial z''} \\[1.8ex]
xp - yq & \text{''} & x\dfrac{\partial f}{\partial x} - z'\dfrac{\partial f}{\partial z'} - 2z''\dfrac{\partial f}{\partial z''} - 3z'''\dfrac{\partial f}{\partial z'''} \\[1.8ex]
yp + \frac{1}{2}y^2r & \text{''} & z'\dfrac{\partial f}{\partial x} + \frac{1}{2}z'^2\dfrac{\partial f}{\partial z} - z''^2\dfrac{\partial f}{\partial z''} - 3z''z'''\dfrac{\partial f}{\partial z'''} \\[1.8ex]
xp + 2zr + yq & \text{''} & x\dfrac{\partial f}{\partial x} + 2z\dfrac{\partial f}{\partial z} + z'\dfrac{\partial f}{\partial z'} - z'''\dfrac{\partial f}{\partial z'''}.
\end{array}
\]
We will not write out the other three prolonged infinitesimal transformations because of their length, and will only note that all three give $z'''$ an increment that contains the factor $z'''$ and therefore vanishes along with $z'''$.

The first five of the above infinitesimal transformations, $p$ and so on, plainly generate a five-term group contained in each of our three irreducible groups. Prolongation gives us from this group a five-term group in the five variables $x, z, z', z'', z'''$, and a simply transitive one, for the determinant of its five infinitesimal transformations has the nonvanishing value $-3z'''$\Sic{2-K125}. It follows that the equation $z''' = 0$ is the only equation of the form $z''' = \chi(x,\allowbreak{} z,\allowbreak{} z',\allowbreak{} z'')$ that remains invariant under the five-term group in question. Now $z''' = 0$ also admits the other \Folio{439}{Chapter 24}{lie-II-later}{\PrintNumber{439}{439}} five prolonged infinitesimal transformations\,---\,under each of them, after all, $z'''$ receives an increment that vanishes along with $z'''$\,---\,so the equation $z''' = 0$ admits each of our three irreducible groups and is moreover the only differential equation of third order that does so. We may add that the ten-term group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} is the largest continuous group of contact transformations under which the differential equation $z''' = 0$ remains invariant. For the largest continuous group of this kind embraces the ten-term irreducible group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} and is therefore plainly itself irreducible; it is also finite,\EDNote{fn105}{439}{*)}{An ordinary differential equation between $x$ and $z$ of order greater than two never admits infinitely many independent infinitesimal contact transformations.} so by \hyperlink{lie-tg-II-en-Thm-69}{Theorem~69}, \hyperlink{lie-tg-II-en-S-433}{p.~433}, it can have no more than ten parameters, that is, it coincides with group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)}.

We thus have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{71}\textit{Every irreducible group of contact transformations of the plane leaves only one differential equation of third order invariant. If a suitable contact transformation has brought the group into one of the three forms \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} (see \hyperlink{lie-tg-II-en-S-437}{p.~437}), the differential equation in question takes the form}
\[
\frac{d^3z}{dx^3} = 0,
\]
\textit{where $x$ and $z$ denote point coordinates in the plane. In particular, the ten-term irreducible group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} is the largest continuous group of contact transformations of the plane $x, z$ that leaves this differential equation invariant.}

We can also state the preceding theorem as follows: Only one family of $\infty^3$ curves of the plane remains invariant under an irreducible group of contact transformations of the plane $x, z$. If a suitable contact transformation has brought the group into one of the three forms \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} (see \hyperlink{lie-tg-II-en-S-437}{p.~437}), the equation of the family in question is
\[
z = a + 2bx + cx^2.
\]
Thus the family itself consists of all the $\infty^3$ conic sections that touch the infinitely far straight line at one and the same point, that is, of all the conic sections that have an (infinitely far) line element in common.

\leavevmode \Folio{440}{Chapter 24}{lie-II-later}{\PrintNumber{440}{440}} In a later paragraph (\hyperlink{lie-tg-II-en-Par-110}{\S~110}) we go into the question of invariant differential equations a little more closely, though we will then confine ourselves mainly to the ten-term group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{107}

If we introduce the new variables $\mathfrak{z},\allowbreak{} \mathfrak{x},\allowbreak{} \mathfrak{y}$ into an irreducible group of contact transformations of the plane $x, z$ by a contact transformation
\[
\mathfrak{z} = \gamma(z, x, y), \quad \mathfrak{x} = \alpha(z, x, y), \quad \mathfrak{y} = \beta(z, x, y),
\]
we of course get an irreducible group of contact transformations of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$. Now there is a certain contact transformation that brings our ten-term irreducible group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} into another simple form, a very remarkable one.

The contact transformation in question is defined by the equation
\[
4\mathfrak{x}(z - \mathfrak{z}) + x^2 = 0,
\]
from which we find, by the rules of \hyperlink{lie-tg-II-en-Kap-1}{Chap.~1}, \hyperlink{lie-tg-II-en-S-10}{p.~10}, the following equations for the contact transformation:
\hypertarget{lie-tg-II-en-Kap-24-Eq-8}{}
\begin{equation}\tag{8}
\left\{
\begin{aligned}
z &= \mathfrak{z} + \mathfrak{x}\mathfrak{y} \\
x &= 2\mathfrak{x} \cdot \sqrt{-\mathfrak{y}} \\
y &= -\sqrt{-\mathfrak{y}}.
\end{aligned}
\right.
\end{equation}
Clearly
\[
dz - ydx = d\mathfrak{z} - \mathfrak{y}d\mathfrak{x},
\]
so $\rho$ has the value $1$. Thus to find the characteristic functions of the infinitesimal transformations into which the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} go under the contact transformation \hyperlink{lie-tg-II-en-Kap-24-Eq-8}{(8)}, we introduce into the characteristic functions
\[
1,\; x,\; y,\; x^2,\; xy,\; y^2,\; z - \frac{1}{2}xy,\; x(z - \frac{1}{2}xy),\; y(z - \frac{1}{2}xy),\; (z - \frac{1}{2}xy)^2
\]
of the transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} the new variables $\mathfrak{z},\allowbreak{} \mathfrak{x},\allowbreak{} \mathfrak{y}$. When we do this and drop the inessential factor $\sqrt{-1}$, we get the following characteristic functions:
\hypertarget{lie-tg-II-en-Kap-24-Eq-9}{}
\begin{equation}\tag{9}
\left\{
\begin{gathered}
1, \quad \mathfrak{x}\sqrt{\mathfrak{y}}, \quad \sqrt{\mathfrak{y}}, \quad \mathfrak{x}^2\mathfrak{y}, \quad \mathfrak{x}\mathfrak{y}, \quad \mathfrak{y}, \quad \mathfrak{z} \\
\mathfrak{x}\mathfrak{z}\sqrt{\mathfrak{y}}, \quad \mathfrak{z}\sqrt{\mathfrak{y}}, \quad \mathfrak{z}^2.
\end{gathered}
\right. \Sic{2-K126} \end{equation}
This, then, is the form that group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} takes in the new variables $\mathfrak{z},\allowbreak{} \mathfrak{x},\allowbreak{} \mathfrak{y}$.

It is of interest to write group \hyperlink{lie-tg-II-en-Kap-24-Eq-9}{(9)} as a group of homogeneous contact transformations in four variables $x_1, x_2,$ \Folio{441}{Chapter 24}{lie-II-later}{\PrintNumber{441}{441}} $p_1, p_2$. To do so we need only set
\[
\mathfrak{x} = x_1, \quad \mathfrak{z} = x_2, \quad \mathfrak{y} = -\frac{p_1}{p_2}
\]
and also multiply each of the characteristic functions \hyperlink{lie-tg-II-en-Kap-24-Eq-9}{(9)} by $p_2$ (cf. \hyperlink{lie-tg-II-en-S-273}{p.~273}, Proposition~10). In this way we find the following group of homogeneous contact transformations
\hypertarget{lie-tg-II-en-Kap-24-Eq-10}{}
\begin{equation}\tag{10}
\left\{
\begin{gathered}
p_1, \quad x_1 p_1, \quad x_1^2 p_1, \quad p_2, \quad x_2 p_2, \quad x_2^2 p_2, \\
\sqrt{p_1 p_2}, \quad x_1\sqrt{p_1 p_2}, \quad x_2\sqrt{p_1 p_2}, \quad x_1 x_2\sqrt{p_1 p_2},
\end{gathered}
\right.
\end{equation}
whose form shows a certain symmetry.

The family of curves
\[
z = a + 2bx + cx^2
\]
that remains invariant under group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} is of course transformed by the contact transformation \hyperlink{lie-tg-II-en-Kap-24-Eq-8}{(8)} into a family of curves invariant under group \hyperlink{lie-tg-II-en-Kap-24-Eq-9}{(9)}. To find the equation of this new family of curves, we must apply the contact transformation \hyperlink{lie-tg-II-en-Kap-24-Eq-8}{(8)} to the two equations
\[
z = a + 2bx + cx^2, \quad y = 2b + 2cx
\]
and eliminate $\mathfrak{y}$ from the resulting two equations
\begin{gather*}
\mathfrak{z} + \mathfrak{x}\mathfrak{y} = a + 4b\mathfrak{x}\sqrt{-\mathfrak{y}} - 4c\mathfrak{x}^2\mathfrak{y} \\
-\sqrt{-\mathfrak{y}} = 2b + 4c\mathfrak{x}\sqrt{-\mathfrak{y}}.
\end{gather*}
We find
\hypertarget{lie-tg-II-en-Kap-24-Eq-11}{}
\begin{equation}\tag{11}
4c\mathfrak{x}\mathfrak{z} + 4(b^2 - ac)\mathfrak{x} + \mathfrak{z} - a = 0,
\end{equation}
an equation that represents all the conic sections passing through two particular (infinitely far) points.

It goes without saying that group \hyperlink{lie-tg-II-en-Kap-24-Eq-9}{(9)} is the largest continuous group of contact transformations that leaves the family of curves \hyperlink{lie-tg-II-en-Kap-24-Eq-11}{(11)} invariant.

Finally, let us use the point transformation
\hypertarget{lie-tg-II-en-Kap-24-Eq-12}{}
\begin{equation}\tag{12}
\mathfrak{z} = z - ix, \quad \mathfrak{x} = z + ix
\end{equation}
of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ to move the two points through which the $\infty^3$ conic sections \hyperlink{lie-tg-II-en-Kap-24-Eq-11}{(11)} pass to the two infinitely far circular points. The family of curves \hyperlink{lie-tg-II-en-Kap-24-Eq-11}{(11)} then goes over into the family of all $\infty^3$ circles
\hypertarget{lie-tg-II-en-Kap-24-Eq-13}{}
\begin{equation}\tag{13}
4c(x^2 + z^2) + 4(b^2 - ac)(z + ix) + z - ix - a = 0
\end{equation}
of the plane $x, z$.

\leavevmode \Folio{442}{Chapter 24}{lie-II-later}{\PrintNumber{442}{442}} To find the ten-term group of contact transformations under which the family \hyperlink{lie-tg-II-en-Kap-24-Eq-13}{(13)} remains invariant, we must prolong the point transformation \hyperlink{lie-tg-II-en-Kap-24-Eq-12}{(12)} (cf. \hyperlink{lie-tg-II-en-S-3}{p.~3}) and apply the resulting contact transformation
\hypertarget{lie-tg-II-en-Kap-24-Eq-14}{}
\begin{equation}\tag{14}
\left\{
\begin{gathered}
\mathfrak{z} = z - ix, \quad \mathfrak{x} = z + ix \\
\mathfrak{y} = \frac{y - i}{y + i}
\end{gathered}
\right.
\end{equation}
to group \hyperlink{lie-tg-II-en-Kap-24-Eq-9}{(9)}. Now since under \hyperlink{lie-tg-II-en-Kap-24-Eq-14}{(14)} the equation
\[
d\mathfrak{z} - \mathfrak{y}d\mathfrak{x} = \frac{2i}{y + i}(dz - ydx)
\]
holds, we need only (cf. \hyperlink{lie-tg-II-en-S-276}{p.~276}, \hyperlink{lie-tg-II-en-Thm-45}{Theorem~45}) apply the contact transformation \hyperlink{lie-tg-II-en-Kap-24-Eq-14}{(14)} to the characteristic functions \hyperlink{lie-tg-II-en-Kap-24-Eq-9}{(9)} and then multiply each of these functions by $(y + i)$; of course we can drop the factor $\frac{1}{2i}$. This gives us from group \hyperlink{lie-tg-II-en-Kap-24-Eq-9}{(9)} the following new group of contact transformations:
\hypertarget{lie-tg-II-en-Kap-24-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
y + i,\; (z + ix)\sqrt{y^2 + 1},\; \sqrt{y^2 + 1},\; (z + ix)^2(y - i),\; (z + ix)(y - i) \\
y - i,\; (z - ix)(y + i),\; (z^2 + x^2)\sqrt{y^2 + 1},\; (z - ix)\sqrt{1 + y^2},\; (z - ix)^2(y + i).
\end{gathered}
\right.
\end{equation}
In place of the ten imaginary infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-15}{(15)}, we can of course use the ten real transformations
\hypertarget{lie-tg-II-en-Kap-24-Eq-15p}{}
\begin{equation}\tag{15$'$}
\left\{
\begin{gathered}
1,\; y,\; z - xy,\; x + zy,\; 2zx + (z^2 - x^2)y,\; z^2 - x^2 - 2xzy \\
\sqrt{y^2 + 1},\; x\sqrt{y^2 + 1},\; z\sqrt{y^2 + 1},\; (x^2 + z^2)\sqrt{y^2 + 1}.
\end{gathered}
\right.
\end{equation}

It goes without saying that \hyperlink{lie-tg-II-en-Kap-24-Eq-15p}{$(15')$} is the largest continuous group of contact transformations that leaves the family \hyperlink{lie-tg-II-en-Kap-24-Eq-13}{(13)} of all circles of the plane $x, z$ invariant.

We will also write group \hyperlink{lie-tg-II-en-Kap-24-Eq-15p}{$(15')$} as a group of homogeneous contact transformations. If we set
\[
x = x_1, \quad z = x_2, \quad y = \frac{-p_1}{p_2},
\]
we get the characteristic functions of the corresponding group of homogeneous contact transformations in the form
\hypertarget{lie-tg-II-en-Kap-24-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
p_1, \quad p_2, \quad x_1 p_2 - x_2 p_1, \quad x_1 p_1 + x_2 p_2 \\
(x_1^2 - x_2^2)p_1 + 2x_1 x_2 p_2, \quad 2x_1 x_2 p_1 + (x_2^2 - x_1^2)p_2 \\
\sqrt{p_1^2 + p_2^2},\; x_1\sqrt{p_1^2 + p_2^2},\; x_2\sqrt{p_1^2 + p_2^2},\; (x_1^2 + x_2^2)\sqrt{p_1^2 + p_2^2}.
\end{gathered}
\right.
\end{equation}
\Folio{443}{Chapter 24}{lie-II-later}{\PrintNumber{443}{443}} Of these transformations, the first two are infinitesimal \textit{translations} of the plane $x_1, x_2$; the first three generate the group of all movements\deutsch{Bewegungen}, the first four the group of all similitudes\deutsch{Aehnlichkeitstransformationen} of that plane; the first six generate the largest continuous group of point transformations of the plane $x_1, x_2$ under which circles go over into circles (the largest finite group of conformal point transformations); finally, $\sqrt{p_1^2 + p_2^2}$ is an infinitesimal parallel transformation.

Putting together the main results of this paragraph, we can state the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{72}\textit{There are $\infty^{10}$ contact transformations of the plane that transfer circles to circles. The totality of these transformations forms an irreducible group of contact transformations that is not contained in any larger finite continuous group of contact transformations. Every ten-term irreducible group of contact transformations of the plane is similar to this group by a contact transformation, including, in particular, the ten-term group of contact transformations that leaves invariant the family of all $\infty^3$ conic sections with a common line element.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{108}

In the preceding chapter we already made use of the fact that every group of contact transformations of the plane can also be viewed as a group of point transformations of thrice-extended space. From now on we will base our study of the irreducible groups of contact transformations of the plane mainly on this latter point of view. But we will again start from the forms of these groups found in the preceding chapter, namely the three groups \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}, and \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} on \hyperlink{lie-tg-II-en-S-437}{p.~437}.

If, in the three irreducible groups of contact transformations of the plane $x, z$ just mentioned, we interpret the quantities $x, z, y$ as point coordinates of a thrice-extended space, these groups appear as groups of point transformations of the space $x, z, y$, specifically as groups that leave the equation
\[ dz - ydx = 0 \]
invariant, but not a different Pfaffian equation
\[ \alpha(x, z, y)dx + \gamma(x, z, y)dz + \beta(x, z, y)dy = 0 \]
(see \hyperlink{lie-tg-II-en-S-393}{p.~393}, Proposition~3).

\leavevmode \Folio{444}{Chapter 24}{lie-II-later}{\PrintNumber{444}{444}} Are these three groups of point transformations of the space $x, z, y$ primitive, then, or are they not?

None of our three groups can leave a family of $\infty^1$ surfaces $\varphi(x,\allowbreak{} z,\allowbreak{} y) = \mathrm{const.}$ of the space $x, z, y$ invariant, for along with the family of surfaces it would also leave invariant a Pfaffian equation different from $dz - ydx = 0$, namely $d\varphi = 0$, and that is ruled out.

So if one of our groups is imprimitive, it leaves no family of $\infty^1$ surfaces invariant, at any rate, but only a family of $\infty^2$ curves of the space $x, z, y$. For the six- and seven-term groups we can give such a family of curves at once. By \hyperlink{lie-tg-II-en-Thm-70}{Theorem~70}, \hyperlink{lie-tg-II-en-S-437}{p.~437}, both contain the invariant one-term subgroup $r$ and consequently leave invariant the equation
\[ \frac{\partial f}{\partial z} = 0 \]
or, what amounts to the same thing, the family of curves $x = \mathrm{const.}$, $y = \mathrm{const.}$ Both groups are therefore imprimitive, and the six-term group is even systatic, for $r$, as we already said on \hyperlink{lie-tg-II-en-S-435}{p.~435}, is an excellent infinitesimal transformation of the six-term group (cf. Vol.~I, p.~510, Proposition~3).

If the six-term group left invariant a further family of $\infty^2$ curves different from the family $x = \mathrm{const.}$, $y = \mathrm{const.}$, it would have to leave invariant a linear partial differential equation different from $\frac{\partial f}{\partial z} = 0$, of the form
\[ \lambda(x, z, y)\frac{\partial f}{\partial x} + \nu(x, z, y)\frac{\partial f}{\partial z} + \mu(x, z, y)\frac{\partial f}{\partial y} = 0. \]
But then the system of the two equations
\[ \frac{\partial f}{\partial z} = 0, \qquad \lambda\frac{\partial f}{\partial x} + \mu\frac{\partial f}{\partial y} = 0 \]
would also remain invariant, and hence so would the Pfaffian equation
\[ \mu dx - \lambda dy = 0, \]
in which $\lambda$ and $\mu$ would not both be zero. This is ruled out by Proposition~3, \hyperlink{lie-tg-II-en-S-393}{p.~393}, so apart from the family $x = \mathrm{const.}$, $y = \mathrm{const.}$ there is no family of $\infty^2$ curves that remains invariant under the six-term group. The same, of course, holds for the seven-term group, which, as we know, contains the six-term group as a subgroup.

Finally, the ten-term group, of which the \Folio{445}{Chapter 24}{lie-II-later}{\PrintNumber{445}{445}} seven-term group is in turn a subgroup, does not even leave the family of curves $x = \mathrm{const.}$, $y = \mathrm{const.}$ invariant, since it plainly does not leave the equation $\frac{\partial f}{\partial z} = 0$ invariant. It is therefore primitive.

We can therefore say:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{73}\textit{If we view the three groups \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} on \hyperlink{lie-tg-II-en-S-437}{p.~437}, which are irreducible groups of contact transformations of the plane $x, z$, as groups of point transformations of the thrice-extended space $x, z, y$, then only the ten-term group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} is primitive, whereas the other two are imprimitive, the six-term group even systatic. The six- and seven-term groups both leave the family of $\infty^2$ curves $x = \mathrm{const.}$, $y = \mathrm{const.}$ invariant, but there is no other family of $\infty^2$ curves, and in particular no family of $\infty^1$ surfaces, that remains invariant under either of these two groups.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{109}

As groups of contact transformations of the plane $x, z$, our three groups left the family of $\infty^3$ curves
\[ z = a + 2bx + cx^2 \]
invariant. Now for each curve $z = \varphi(x)$ of the plane $x, z$ there is a corresponding curve of the space $x, z, y$ that satisfies the Pfaffian equation
\[ dz - ydx = 0, \]
namely the curve $z = \varphi(x)$, $y = \varphi'(x)$. Thus our three groups, viewed as groups of the space $x, z, y$, must leave invariant the family of $\infty^3$ integral curves
\hypertarget{lie-tg-II-en-Kap-24-Eq-17}{}
\begin{equation}\tag{17}
z = a + 2bx + cx^2, \qquad y = 2b + 2cx
\end{equation}
of the Pfaffian equation $dz - ydx = 0$.

Since equations \hyperlink{lie-tg-II-en-Kap-24-Eq-17}{(17)} can also be written
\hypertarget{lie-tg-II-en-Kap-24-Eq-17p}{}
\begin{equation}\tag{17$'$}
z - \frac{1}{2}xy = a + bx, \qquad \frac{1}{2}y = b + cx,
\end{equation}
it is natural to replace $x, z, y$ with the new variables $x_1, z_1, y_1$ by means of the transformation
\hypertarget{lie-tg-II-en-Kap-24-Eq-18}{}
\begin{equation}\tag{18}
x_1 = x, \qquad z_1 = z - \frac{1}{2}xy, \qquad y_1 = \frac{1}{2}y.
\end{equation}
This gives us, in place of \hyperlink{lie-tg-II-en-Kap-24-Eq-17}{(17)}, the linear equations
\hypertarget{lie-tg-II-en-Kap-24-Eq-19}{}
\begin{equation}\tag{19}
z_1 = a + bx_1, \qquad y_1 = b + cx_1,
\end{equation}
which, if we interpret $x_1, z_1, y_1$ as rectangular coordinates of a thrice-extended space, represent a family of $\infty^3$ straight lines of that space. Of course these $\infty^3$ \Folio{446}{Chapter 24}{lie-II-later}{\PrintNumber{446}{446}} straight lines are all integral curves of the Pfaffian equation we get from $dz - ydx = 0$ by introducing $x_1, y_1, z_1$, that is, integral curves of the Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-24-Eq-20}{}
\begin{equation}\tag{20}
dz_1 + x_1 dy_1 - y_1 dx_1 = 0.
\end{equation}

In the new variables $x_1, z_1, y_1$ we get, in place of our three groups \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} (\hyperlink{lie-tg-II-en-S-437}{p.~437}), the following groups of point transformations of the space $x_1, z_1, y_1$, in that order:
\hypertarget{lie-tg-II-en-Kap-24-Eq-21}{}
\begin{equation}\tag{21}
\boxed{p_1 - y_1 r_1, \quad q_1 + x_1 r_1, \quad r_1, \quad x_1 q_1, \quad x_1 p_1 - y_1 q_1, \quad y_1 p_1}
\end{equation}
\hypertarget{lie-tg-II-en-Kap-24-Eq-22}{}
\begin{equation}\tag{22}
\boxed{
\begin{gathered}
p_1 - y_1 r_1, \quad q_1 + x_1 r_1, \quad r_1, \quad x_1 q_1, \quad x_1 p_1 - y_1 q_1, \quad y_1 p_1 \\
x_1 p_1 + y_1 q_1 + 2z_1 r_1
\end{gathered}
}
\end{equation}
\hypertarget{lie-tg-II-en-Kap-24-Eq-23}{}
\begin{equation}\tag{23}
\boxed{
\begin{gathered}
p_1 - y_1 r_1,\; q_1 + x_1 r_1,\; r_1,\; x_1 q_1,\; x_1 p_1 - y_1 q_1,\; y_1 p_1,\; x_1 p_1 + y_1 q_1 + 2z_1 r_1 \\
z_1 p_1 - y_1(x_1 p_1 + y_1 q_1 + z_1 r_1), \quad z_1 q_1 + x_1(x_1 p_1 + y_1 q_1 + z_1 r_1) \\
z_1(x_1 p_1 + y_1 q_1 + z_1 r_1)
\end{gathered}
}.
\end{equation}
These groups of course leave the Pfaffian equation
\begin{equation}\tag{20}
dz_1 + x_1 dy_1 - y_1 dx_1 = 0
\end{equation}
invariant, but not a different Pfaffian equation
\[ \lambda(x_1, y_1, z_1)dx_1 + \mu(x_1, y_1, z_1)dy_1 + \nu(x_1, y_1, z_1)dz_1 = 0. \]
They also leave the family of $\infty^3$ straight lines
\begin{equation}\tag{19}
z_1 = a + bx_1, \qquad y_1 = b + cx_1
\end{equation}
invariant.

Through each point of the space $x_1, y_1, z_1$ there clearly pass exactly $\infty^1$ different straight lines of the family \hyperlink{lie-tg-II-en-Kap-24-Eq-19}{(19)}. Now since all the straight lines of the family \hyperlink{lie-tg-II-en-Kap-24-Eq-19}{(19)} satisfy equation \hyperlink{lie-tg-II-en-Kap-24-Eq-20}{(20)}, which is linear and homogeneous in $dx_1, dy_1, dz_1$, we see at once that the $\infty^1$ straight lines of the family \hyperlink{lie-tg-II-en-Kap-24-Eq-19}{(19)} through any point $x_1, y_1, z_1$ we choose always lie in one and the same plane. On the other hand, it is easy to check that every plane of the space $x_1, y_1, z_1$ also contains exactly $\infty^1$ different straight lines of the family \hyperlink{lie-tg-II-en-Kap-24-Eq-19}{(19)}, and that these $\infty^1$ straight lines always pass through a single point\Sic{2-K127} of the plane in question. Thus the family of $\infty^3$ straight lines \hyperlink{lie-tg-II-en-Kap-24-Eq-19}{(19)} associates to every point of the space $x_1, y_1, z_1$ a unique plane through it, and to every plane of this space a unique point in it. Now every transformation belonging to one of the three groups \hyperlink{lie-tg-II-en-Kap-24-Eq-21}{(21)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-22}{(22)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)} \Folio{447}{Chapter 24}{lie-II-later}{\PrintNumber{447}{447}} transfers every point of the space $x_1, z_1, y_1$ to a point again and every straight line of the family \hyperlink{lie-tg-II-en-Kap-24-Eq-19}{(19)} to a straight line of that family again. It must therefore also transfer the plane associated to an arbitrary point and passing through it to a plane again, and consequently transfer every plane to a plane. This shows that the three groups \hyperlink{lie-tg-II-en-Kap-24-Eq-21}{(21)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-22}{(22)}, \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)} are all subgroups of the general projective group of the space $x_1, z_1, y_1$. We could, to be sure, already have seen this from the infinitesimal transformations of our groups, for they are all projective (Vol.~I, p.~554 f.).

Möbius was the first to consider triply infinite families of lines of the kind we found in the family \hyperlink{lie-tg-II-en-Kap-24-Eq-19}{(19)} above, and introduced them into mathematics as ``null systems''; later it was Chasles in particular who made use of them. Plücker introduced the name ``linear line complex'' for such a family of lines; one also says, more briefly, ``linear complex''.

Plücker showed that the most general linear complex is represented by the most general homogeneous linear equation in the six line coordinates named after him. As coordinates of a straight line of the space $x_1, y_1, z_1$ he chose the six quantities
\begin{gather*}
x_2 - x_1, \quad y_2 - y_1, \quad z_2 - z_1 \\
x_1 y_2 - y_1 x_2, \quad y_1 z_2 - z_1 y_2, \quad z_1 x_2 - x_1 z_2, \Sic{2-K128} \end{gather*}
where $x_1, y_1, z_1$ and $x_2, y_2, z_2$ are two arbitrary points on the straight line in question. If we now let the three quantities $x_2, y_2, z_2$, in particular, differ infinitesimally from the corresponding quantities $x_1, y_1, z_1$, we arrive at the line coordinates
\[ dx_1, \quad dy_1, \quad dz_1, \quad x_1 dy_1 - y_1 dx_1, \quad y_1 dz_1 - z_1 dy_1, \quad z_1 dx_1 - x_1 dz_1. \]
A homogeneous equation of first degree in these quantities, that is, an equation of the form
\begin{gather*}
Adx_1 + Bdy_1 + Cdz_1 + D(x_1 dy_1 - y_1 dx_1) + \\
+ E(y_1 dz_1 - z_1 dy_1) + F(z_1 dx_1 - x_1 dz_1) = 0
\end{gather*}
with constant coefficients, then represents the most general linear complex of the space $x_1, y_1, z_1$. We see from this that there are exactly $\infty^5$ different linear complexes in the thrice-extended space $x_1, y_1, z_1$. On the other hand, we note that the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-24-Eq-20}{(20)} represents a certain linear complex, plainly the one formed by the $\infty^3$ straight lines \hyperlink{lie-tg-II-en-Kap-24-Eq-19}{(19)}.

Under a projective transformation of the space $x_1, y_1, z_1$, every linear complex of that space of course goes over into a linear \Folio{448}{Chapter 24}{lie-II-later}{\PrintNumber{448}{448}} complex. Now there are exactly $\infty^{15}$ projective transformations in the space $x_1, y_1, z_1$, but only $\infty^5$ linear complexes, so it follows that every linear complex admits at least $\infty^{10}$ projective transformations (cf. Vol.~I, p.~482, Proposition~10). The work above confirms this, for it shows that the linear complex
\begin{equation}\tag{20}
dz_1 + x_1 dy_1 - y_1 dx_1 = 0
\end{equation}
admits the ten-term projective group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)}.

We could take it as known from line geometry that any linear complex that does not consist of all the straight lines cutting a fixed straight line can be transferred to any other such complex by projective transformations. We could then conclude immediately that every such complex admits exactly $\infty^{10}$ collineations and no more. This conclusion would also apply to the complex \hyperlink{lie-tg-II-en-Kap-24-Eq-20}{(20)}, for it plainly does not consist entirely of straight lines cutting a fixed straight line. But there is no need at all to use these propositions of line geometry; we reach the same result by the following argument:

The ten-term group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} on \hyperlink{lie-tg-II-en-S-437}{p.~437}, which leaves the Pfaffian equation $dz - ydx = 0$ invariant, is contained in no larger finite continuous group that also leaves the Pfaffian equation $dz - ydx = 0$ invariant; after all, we would necessarily have found such a larger group in the preceding chapter. The very same thing of course holds for the group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)} and the Pfaffian equation $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$. In particular, the group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)} cannot be contained in any larger continuous projective group that leaves the linear complex
\begin{equation}\tag{20}
dz_1 + x_1 dy_1 - y_1 dx_1 = 0
\end{equation}
invariant.

There is also a quite direct way to see that the ten-term group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)} is the largest continuous projective group admitted by the linear complex \hyperlink{lie-tg-II-en-Kap-24-Eq-20}{(20)}: if we look for all the infinitesimal collineations of the space $x_1, y_1, z_1$ that leave the equation $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ invariant, we find exactly ten independent transformations of this kind, precisely the transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)}.

Finally, one might still imagine that the largest projective group $\Gamma$ that leaves the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-24-Eq-20}{(20)} invariant consists of a series of discrete families of transformations. But this too is not the case; the group $\Gamma$ coincides with the group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)}. We can prove this by \Folio{449}{Chapter 24}{lie-II-later}{\PrintNumber{449}{449}} putting the group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)} into holoedrically isomorphic correspondence with itself in the most general way and then looking for the most general transformation in $x_1, y_1, z_1$ that transfers the group into itself. We will find that this most general transformation is precisely the most general transformation of the group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)}.

In the foregoing we have used the developments of Chap.~18 in Vol.~I, from which it follows that the group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)}, as the largest continuous group contained in $\Gamma$, remains invariant under all transformations of $\Gamma$. We stress this here as a point of method, for similar arguments are very often useful in practice.

We will now sum up the results of this paragraph in a theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{74}\textit{Every ten-term irreducible group of contact transformations of the plane $x, z$ is equally composed with the ten-term projective group of a linear complex in thrice-extended space. If we interpret the $\infty^3$ line elements of the plane, which the first group transforms, as points of a thrice-extended space, we get a group of point transformations of this space that is similar, by a point transformation, to the group of the linear complex.}

In the same way, the seven-term irreducible group of contact transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)} (see \hyperlink{lie-tg-II-en-S-437}{p.~437}) is equally composed with the seven-term projective group \hyperlink{lie-tg-II-en-Kap-24-Eq-22}{(22)} (see \hyperlink{lie-tg-II-en-S-446}{p.~446}) of thrice-extended space and is, if you like, similar to it. This seven-term projective group leaves the linear complex
\[ dz_1 + x_1 dy_1 - y_1 dx_1 = 0 \]
invariant, and also the infinitely far plane and, on this plane, the point $x_1 = y_1 = 0$ that the linear complex associates to the plane. We can also easily see that the group \hyperlink{lie-tg-II-en-Kap-24-Eq-22}{(22)} is the most general projective group that leaves these figures invariant.

Finally, the six-term irreducible group of contact transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)} (see \hyperlink{lie-tg-II-en-S-437}{p.~437}) is equally composed with the six-term projective group \hyperlink{lie-tg-II-en-Kap-24-Eq-21}{(21)} (see \hyperlink{lie-tg-II-en-S-446}{p.~446}) of space of three dimensions and is, if you like, similar to it. The latter differs from the seven-term projective group \hyperlink{lie-tg-II-en-Kap-24-Eq-22}{(22)} only in that it also leaves all volumes of the space $x_1, y_1, z_1$ invariant.

The two groups \hyperlink{lie-tg-II-en-Kap-24-Eq-1}{(1)} and \hyperlink{lie-tg-II-en-Kap-24-Eq-5}{(5)}, viewed as groups of the space \Folio{450}{Chapter 24}{lie-II-later}{\PrintNumber{450}{450}} $x, y, z$, were imprimitive (cf. \hyperlink{lie-tg-II-en-S-445}{p.~445}), so of course the two projective groups \hyperlink{lie-tg-II-en-Kap-24-Eq-22}{(22)} and \hyperlink{lie-tg-II-en-Kap-24-Eq-21}{(21)} of the space $x_1, y_1, z_1$ must likewise be imprimitive. Indeed, their imprimitivity is immediately apparent: they both leave a point invariant and consequently also the bundle of the $\infty^2$ straight lines through it.

For some purposes it is desirable to have the group of the linear complex in homogeneous form. We will give this homogeneous form and draw a few conclusions from it.

If we follow Vol.~I, p.~578 f., and replace the nonhomogeneous variables $x_1, y_1, z_1$ with four homogeneous variables $x_1, \dots, x_4$, then the group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)} of the linear complex $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ takes the form
\hypertarget{lie-tg-II-en-Kap-24-Eq-24}{}
\begin{equation}\tag{24}
\boxed{\begin{gathered}
x_4 p_1 - x_2 p_3, \quad x_4 p_2 + x_1 p_3, \quad x_4 p_3 \\
x_1 p_2, \quad x_1 p_1 - x_2 p_2, \quad x_2 p_1, \quad x_3 p_3 - x_4 p_4 \\
x_3 p_1 + x_2 p_4, \quad x_3 p_2 - x_1 p_4, \quad x_3 p_4
\end{gathered}},
\end{equation}
and the linear complex itself appears in the form
\hypertarget{lie-tg-II-en-Kap-24-Eq-25}{}
\begin{equation}\tag{25}
x_1 dx_2 - x_2 dx_1 + x_4 dx_3 - x_3 dx_4 = 0.
\end{equation}

From the form \hyperlink{lie-tg-II-en-Kap-24-Eq-24}{(24)} we can see that our group can transfer any point of thrice-extended space to any other. This means at the same time that it can transfer any plane to any other, for the linear complex associates to every point of space a plane through it and to every plane a point in it, uniquely in both directions.

If, on the other hand, we fix an arbitrary point, then under the remaining transformations of our group any straight line of the complex through that point can plainly still go over into any other, and likewise any straight line through the point that does not belong to the complex can go over into any other. But our group can transfer the point itself to any other point, so it follows that our group can transfer any one of the $\infty^3$ straight lines of the complex to any other, and likewise any straight line that does not belong to the complex to any other.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{110}

By considering the ten-term projective group of a linear complex, we can easily derive several new theorems about the ten-term irreducible \Folio{451}{Chapter 24}{lie-II-later}{\PrintNumber{451}{451}} group of contact transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} (see \hyperlink{lie-tg-II-en-S-437}{p.~437}). For example, on this approach there is no difficulty at all in deciding what families of curves of the plane $x, z$ remain invariant under the latter group, provided we restrict ourselves to families with no more than eight parameters.

To solve the problem, we need only find all families of curves of space of three dimensions that satisfy the equation $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$, admit the ten-term projective group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)}, and have no more than eight parameters.

Every space curve belonging to a family of the kind described admits at least $\infty^2$ collineations of space and is therefore\EDNote{fn106}{451}{*)}{See Klein and Lie, Comptes Rendus 1870.} either a twisted curve of third order or a plane curve. It cannot be a plane curve that is not straight, for all its tangents are lines of the complex, but all the lines of the complex in a plane envelop a point, not a curve. Thus the curve in question is either a twisted space curve of third order or a line of the complex.

One invariant family of curves of the required kind is therefore the family we already know, the family of $\infty^3$ straight lines of the linear complex $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$; every other family we seek must consist of twisted curves of third order. Now it is known that the tangents of a twisted curve of third order always belong to a uniquely determined linear complex, which likewise stays at rest under all $\infty^3$ collineations that leave the curve in question invariant. Conversely, there are always curves of third order that stand in this relation to a linear complex. For the complex $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ there is, for example, the curve
\hypertarget{lie-tg-II-en-Kap-24-Eq-26}{}
\begin{equation}\tag{26}
x_1 = t, \quad y_1 = t^2, \quad z_1 = -\frac{1}{3} t^3,
\end{equation}
for this curve plainly satisfies the equation of the complex. It does indeed admit an exactly three-term subgroup of the ten-term group of the complex, namely the three-term group
\begin{gather*}
p_1 + 2x_1 q_1 - y_1 r_1, \quad x_1 p_1 + 2y_1 q_1 + 3z_1 r_1, \\
x_1^2 p_1 + x_1 y_1 q_1 + x_1 z_1 r_1 + z_1 q_1 - \frac{2}{3} y_1 p_1.
\end{gather*}
Under the full ten-term group of the complex, the curve \hyperlink{lie-tg-II-en-Kap-24-Eq-26}{(26)} of course takes exactly $\infty^7$ different positions.

It follows from what we have said that each of the \Folio{452}{Chapter 24}{lie-II-later}{\PrintNumber{452}{452}} families of curves we seek that does not coincide with the family of all $\infty^3$ straight lines of our linear complex has exactly seven parameters and consists entirely of twisted curves of third order.

Applying these results to the ten-term group of contact transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} (see \hyperlink{lie-tg-II-en-S-437}{p.~437}) of the plane $x, z$, we see that apart from the differential equation of third order $z''' = 0$ (see \hyperlink{lie-tg-II-en-S-439}{p.~439}), this group leaves invariant only one or more ordinary differential equations of the seventh order in $z$ and $x$, and no other differential equation whose order does not exceed eight. It remains to determine the differential equations of the seventh order in question. To do this, we prolong the group \hyperlink{lie-tg-II-en-Kap-24-Eq-7}{(7)} by including the differential quotients of $z$ with respect to $x$ up to and including the seventh order. By forming determinants we then find, first, the invariant differential equation of third order $z''' = 0$ and, second, one more invariant differential equation of the seventh order, which cannot be split any further into factors. We will not write down this differential equation, but will content ourselves with stating the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{75}\textit{Every ten-term irreducible group of contact transformations of a plane leaves invariant only two ordinary differential equations of order no greater than eight, namely, first, a differential equation of third order and, second, one of the seventh order.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{111}

We now turn to determining the largest subgroups of the ten-term projective group of a linear complex. Knowing these subgroups is useful for a number of purposes, including the theory of integration.

First let us recall what we said on \hyperlink{lie-tg-II-en-S-450}{p.~450}. We saw there that the ten-term projective group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)} of the linear complex $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ can transfer any of the $\infty^3$ points of the space $x_1, y_1, z_1$ to any other, and likewise any of the $\infty^3$ straight lines of the complex to any other. It follows that within the ten-term group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)}\,---\,let us call it $G_{10}$ for short\,---\,there are two distinct families of $\infty^3$ seven-term subgroups each. Each subgroup in one family consists of all the transformations of $G_{10}$ that fix a particular point. Along with this point, of course, the plane \Folio{453}{Chapter 24}{lie-II-later}{\PrintNumber{453}{453}} formed by the $\infty^1$ straight lines of the complex through it also remains invariant. Each subgroup in the other family consists of all the transformations of $G_{10}$ that leave a straight line of the complex invariant. The subgroups of each family are, of course, conjugate\deutsch{gleichberechtigt} to one another within $G_{10}$.

The seven-term group \hyperlink{lie-tg-II-en-Kap-24-Eq-22}{(22)} on \hyperlink{lie-tg-II-en-S-446}{p.~446}, whose invariant point lies infinitely far, can serve as a representative of the first family. To get a representative of the other family, we choose the axis of the pencil of planes $y = \mathrm{const.}$ as the invariant line of the complex. This gives us the seven-term group
\hypertarget{lie-tg-II-en-Kap-24-Eq-27}{}
\begin{equation}\tag{27}
\boxed{
\begin{gathered}
p_1 - y_1 r_1, \quad q_1 + x_1 r_1, \quad r_1, \quad x_1 p_1 - y_1 q_1, \quad y_1 p_1 \\
x_1 p_1 + y_1 q_1 + 2 z_1 r_1, \quad z_1 p_1 - y_1 (x_1 p_1 + y_1 q_1 + z_1 r_1)
\end{gathered}
}.
\end{equation}

The seven-term group \hyperlink{lie-tg-II-en-Kap-24-Eq-27}{(27)} is not equally composed with the group \hyperlink{lie-tg-II-en-Kap-24-Eq-22}{(22)}, for while the latter contains an invariant one-term subgroup, namely $r_1$, there is no invariant one-term subgroup in the group \hyperlink{lie-tg-II-en-Kap-24-Eq-27}{(27)}.

Indeed, if
\begin{gather*}
S = \alpha (p_1 - y_1 r_1) + \beta (q_1 + x_1 r_1) + \gamma r_1 + \delta (x_1 p_1 - y_1 q_1) + \varepsilon \cdot y_1 p_1 + \\
+ \vartheta (x_1 p_1 + y_1 q_1 + 2 z_1 r_1) + \kappa (z_1 p_1 - y_1 (x_1 p_1 + y_1 q_1 + z_1 r_1))
\end{gather*}
is to be an invariant one-term subgroup of the group \hyperlink{lie-tg-II-en-Kap-24-Eq-27}{(27)}, then
\[
[r_1, S] = 2 \vartheta r_1 + \kappa (p_1 - y_1 r_1)
\]
may differ from $S$ only by a constant factor. Thus $\vartheta$ and $\kappa$ must both vanish. In the same way, by considering the two expressions
\begin{gather*}
{}[p_1 - y_1 r_1, S] = 2 \beta \cdot r_1 + \delta (p_1 - y_1 r_1) \\
{}[q_1 + x_1 r_1, S] = - 2 \alpha \cdot r_1 - \delta (q_1 + x_1 r_1) + \varepsilon (p_1 - y_1 r_1),
\end{gather*}
we see that $\delta$ and $\varepsilon$, $\alpha$ and $\beta$ all vanish. Finally,
\[
[S, z_1 p_1 - y_1 (x_1 p_1 + y_1 q_1 + z_1 r_1)] = \gamma (p_1 - y_1 r_1)
\]
shows that $\gamma$ cannot be nonzero either. This proves that the group \hyperlink{lie-tg-II-en-Kap-24-Eq-27}{(27)} does indeed contain no invariant one-term subgroup.

Since our $G_{10}$ contains seven-term subgroups, as we saw a moment ago, we will find its largest subgroups if we determine all its subgroups with seven or more parameters. We will do this now.

\leavevmode \Folio{454}{Chapter 24}{lie-II-later}{\PrintNumber{454}{454}} First we will prove that every subgroup of $G_{10}$ is imprimitive, and specifically that it leaves invariant a family of $\infty^2$ curves filling the whole space $x_1, y_1, z_1$.

If, by equations \hyperlink{lie-tg-II-en-Kap-24-Eq-18}{(18)}, \hyperlink{lie-tg-II-en-S-445}{p.~445}, we map the points of the space $x_1, y_1, z_1$ onto the line elements $x, y, z$ of the plane $x, z$, a ten-term irreducible group of contact transformations of the plane $x, z$ corresponds to $G_{10}$; at the same time, of course, a certain group of contact transformations $\gamma$ of the plane corresponds to each subgroup $g$ of $G_{10}$. Now if $\gamma$ is irreducible, it has either six or seven parameters, and so by the arguments on \hyperlink{lie-tg-II-en-S-443}{pp.~443} ff. the corresponding subgroup $g$ of $G_{10}$ is imprimitive and leaves invariant a family of $\infty^2$ curves of the space $x_1, y_1, z_1$. If, on the other hand, the group of contact transformations $\gamma$ is reducible, then by \hyperlink{lie-tg-II-en-Kap-23}{Chap.~23}, \hyperlink{lie-tg-II-en-S-390}{p.~390}, there is a family of $\infty^2$ element-$M_1$'s in the plane $x, z$ invariant under $\gamma$. To this family there of course corresponds a family of $\infty^2$ curves in the space $x_1, y_1, z_1$ invariant under $g$, all of which satisfy the Pfaffian equation $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$; that is, as one says, a family of $\infty^2$ curves of the linear complex $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$, invariant under $g$.

This proves that every subgroup of $G_{10}$ leaves invariant a family of $\infty^2$ curves of the space $x_1, y_1, z_1$. Moreover, it is clear that in each case the curves of the invariant family in question fill the whole space, for we see at once that a curve of the family passes through each point of the space.

We will now use this result to study the seven- and more-term subgroups of $G_{10}$.

If a subgroup $g$ of $G_{10}$ has seven or more parameters, then each of the $\infty^2$ curves of the family invariant under $g$ admits at least $\infty^5$ projective transformations and is consequently either a plane curve that is not straight or a straight line.

The first of these two cases, we may note in passing, can occur only if the invariant family does not consist of curves of the complex, for a plane curve that is not straight cannot satisfy the equation $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$, as we saw above (on \hyperlink{lie-tg-II-en-S-451}{p.~451}).

Now if the first case occurs, the $\infty^2$ planes of these curves envelop either a curved surface invariant under $g$, an invariant curve, or an invariant point. If, on the other hand, the second case occurs, we have an invariant family of $\infty^2$ straight lines, that is, a system of rays that remains invariant under $g$. \Folio{455}{Chapter 24}{lie-II-later}{\PrintNumber{455}{455}} This system of rays always has a focal figure, which is of course invariant as well, namely either a focal surface, a focal curve, or a focal point; any focal surface there may be cannot, of course, be a plane.

We see, then, that every subgroup $g$ of $G_{10}$ with seven or more parameters leaves invariant either a curved surface, a curve, or a point.

We showed earlier that each point of the space $x_1, y_1, z_1$ admits only $\infty^7$ transformations of $G_{10}$ (see \hyperlink{lie-tg-II-en-S-452}{p.~452}). So if a point remains invariant under $g$, then $g$ has exactly seven parameters and is identical with the largest subgroup of $G_{10}$ under which that point stays at rest.

If, on the other hand, $g$ leaves a curved surface invariant, then this surface admits at least $\infty^7$ collineations, and consequently each of its $\infty^1$ asymptotic curves admits $\infty^6$ of them. So these curves cannot be twisted; by a known theorem, they must be straight lines. Now if the surface were developable with a twisted curve as its edge of regression, this curve too would have to remain invariant, and that is impossible, since a twisted curve admits only $\infty^3$ collineations. Nor can the surface be a nondegenerate surface of second degree, for such a surface admits only $\infty^6$ collineations. Hence the surface can only be a cone. But if a cone remains invariant under $g$, its vertex also stays fixed, so we are back to the case of an invariant point that we have already dealt with.

There remains the case in which $g$ leaves a curve invariant. This curve plainly cannot be twisted. If it were a plane curve but not straight, its plane would stay fixed and in that plane so would the point associated to the plane by the linear complex. We would thus be back in the case we have already dealt with. So the curve must be a straight line, and specifically a straight line of the complex, for any other straight line takes exactly $\infty^4$ different positions under $G_{10}$ and therefore admits only a six-term subgroup, whereas each of the $\infty^3$ straight lines of the complex admits a seven-term subgroup.

We have now found all the subgroups of $G_{10}$ with seven or more parameters, so we can say:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{76}\textit{The ten-term projective group of a linear complex in thrice-extended space contains no subgroup with more than seven parameters, and its seven-term subgroups are only of two kinds: each seven-term subgroup of one kind consists of all transformations} \Folio{456}{Chapter 24}{lie-II-later}{\PrintNumber{456}{456}} \textit{of the ten-term group that leave a particular point invariant, and each of the other kind consists of all transformations that leave a particular line of the complex invariant.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

We will now briefly set out a new and essentially simpler method for determining the largest subgroups of our ten-term group.

The ten-term projective group $G_{10}$ of the linear complex $dz_1 + x_1 dy_1 - y_1 dx_1 = 0$ contains one and only one infinitesimal translation, namely $r_1$. If we represent each infinitesimal translation by a surface element of the space $x_1, y_1, z_1$, as in Vol.~I, p.~577, then the image of the infinitesimal translation $r_1$ is a surface element consisting of the infinitely far plane and the point the linear complex associates to the infinitely far plane.

Now if we take into account that the one-term subgroup $r_1$ of $G_{10}$ is invariant under the seven-term subgroup \hyperlink{lie-tg-II-en-Kap-24-Eq-22}{(22)}, but not under any larger subgroup of $G_{10}$, we see that $G_{10}$ contains exactly $\infty^3$ different infinitesimal transformations that are conjugate to the infinitesimal translation $r_1$ within it and, of course, also within the general projective group of the space $x_1, y_1, z_1$. These $\infty^3$ transformations conjugate to $r_1$ are of course represented by $\infty^3$ surface elements of the space $x_1, y_1, z_1$, and in each plane of the space there is one such surface element, consisting of that plane and the point associated to it by the linear complex.

Apart from the $\infty^3$ infinitesimal transformations just described, $G_{10}$ contains no infinitesimal transformation conjugate to an infinitesimal translation within the general projective group of the space $x_1, y_1, z_1$. For if $S$ were such an infinitesimal transformation, we could use a suitable transformation of $G_{10}$ to transfer the plane of the surface element belonging to $S$ to the infinitely far plane. Hence $S$ would also be conjugate to an infinitesimal translation within $G_{10}$, but that is impossible, for $r_1$ is the only infinitesimal translation in $G_{10}$, and $S$ was supposed not to belong to the $\infty^3$ infinitesimal transformations conjugate to $r_1$ within $G_{10}$.

If a subgroup of $G_{10}$ contains all the $\infty^3$ infinitesimal transformations \Folio{457}{Chapter 24}{lie-II-later}{\PrintNumber{457}{457}} conjugate to $r_1$, then, as we can check by combining them, it contains all the infinitesimal transformations of $G_{10}$ and thus coincides with $G_{10}$ itself. It follows that every nine-term subgroup of $G_{10}$ contains exactly $\infty^2$ infinitesimal transformations conjugate to $r_1$ within $G_{10}$. In the same way, every eight-term subgroup of $G_{10}$ contains either $\infty^1$ or $\infty^2$ such transformations, and finally every seven-term subgroup either $\infty^0$ or $\infty^1$ or $\infty^2$. It goes without saying that the totality of the infinitesimal transformations conjugate to $r_1$ that are in the subgroup remains invariant under that subgroup. Now if we recall that each infinitesimal transformation conjugate to $r_1$ is represented by a surface element, we see that every subgroup of $G_{10}$ with nine, eight, or seven parameters leaves invariant a family of $\infty^2$ or $\infty^1$ or $\infty^0$ surface elements. And from this it follows, finally, that every such subgroup fixes either a curved surface, a curve, or a point.

We are thus back where we were on \hyperlink{lie-tg-II-en-S-455}{p.~455}, only then we reached that point by a different argument. From here on, to finish determining the subgroups in question we would only be repeating what we said before.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{112}

We will now use the results of the preceding paragraph to determine, in as few variables as possible, all groups of point transformations that are equally composed with the $G_{10}$ of the linear complex or, what amounts to the same thing, with a ten-term irreducible group of contact transformations of the plane.

Since the $G_{10}$ of the linear complex has only seven-term subgroups, but no nine-term ones and no eight-term ones either, ten-term groups of point transformations with the required composition can exist only in three or more variables. We will therefore confine ourselves to looking for these groups in three variables.

A ten-term group of point transformations of thrice-extended space that is equally composed with the $G_{10}$ of the linear complex is necessarily transitive, indeed primitive, for if it left a family of $\infty^1$ surfaces or one of $\infty^2$ curves \Folio{458}{Chapter 24}{lie-II-later}{\PrintNumber{458}{458}} invariant, it would plainly have to contain a nine-term or an eight-term subgroup, which it does not.

First, following the rules in Vol.~I, Theorem~81, p.~446, we can very easily decide how many different types of groups of the required kind there are. We know that the $G_{10}$ of a linear complex contains only two distinct kinds of seven-term subgroups. A representative of one kind is the seven-term subgroup $g_7$, which leaves a point invariant; a representative of the other is the seven-term subgroup $\gamma_7$, which fixes a straight line of the complex. Since $G_{10}$ is simple, neither $g_7$ nor $\gamma_7$ contains a subgroup invariant under $G_{10}$. Thus each of these two subgroups has a corresponding type of group of the required kind. The two types are, moreover, different from one another, since the two subgroups $g_7$ and $\gamma_7$ are not equally composed (see \hyperlink{lie-tg-II-en-S-453}{p.~453}) and, consequently, it is not possible to put $G_{10}$ in holoedrically isomorphic correspondence with itself in such a way that $g_7$ corresponds to $\gamma_7$. There are therefore exactly two different types of groups of the required kind.

To find a representative for each of these two types, we now proceed as in Theorems~85 and 86 on pp.~483 and 489 of Vol.~I. We take any two figures $F_1$ and $F_2$ in the space of the linear complex, the first invariant under $g_7$, the second under $\gamma_7$, while neither admits $G_{10}$. We apply all $\infty^{10}$ transformations of $G_{10}$ to these figures and specify the $\infty^{3}$ positions that $F_1$ takes and the $\infty^{3}$ positions that $F_2$ takes by three parameters each. Then in each of these systems of three parameters we get a ten-term group equally composed with the group of the linear complex, and the two groups found in this way are plainly representatives of the two types just mentioned.

For the figure $F_1$ we can choose an arbitrary point of the space $x_1, y_1, z_1$; a representative of the type determined by $g_7$ is therefore the group \hyperlink{lie-tg-II-en-Kap-24-Eq-23}{(23)} (see \hyperlink{lie-tg-II-en-S-446}{p.~446}) of the linear complex itself.

For the figure $F_2$ we can choose an arbitrary line of the complex, but we prefer to take a slightly different route.

We know that there is a ten-term irreducible group of contact transformations in the plane that leaves the family of all circles
\[
(x - a)^2 + (z - c)^2 + b^2 = 0
\]
\Folio{459}{Chapter 24}{lie-II-later}{\PrintNumber{459}{459}} invariant (see \hyperlink{lie-tg-II-en-S-443}{p.~443}). If we now write the family of all circles as a family of element-$M_1$'s in the plane $x, z$, that is, in the form
\hypertarget{lie-tg-II-en-Kap-24-Eq-28}{}
\begin{equation}
\tag{28}
\left\{
\begin{gathered}
(x - a)^2 + (z - c)^2 + b^2 = 0 \\
x - a + y(z - c) = 0,
\end{gathered}
\right.
\end{equation}
and interpret $x, y, z$ as point coordinates of a thrice-extended space, then that ten-term group of contact transformations of the plane $x, z$ appears as a group of point transformations of the space $x, y, z$, and specifically as a group that leaves the family of $\infty^{3}$ curves \hyperlink{lie-tg-II-en-Kap-24-Eq-28}{(28)} invariant.

Let us call the ten-term group of point transformations just defined $\mathfrak{G}_{10}$ for short. It is clear that this $\mathfrak{G}_{10}$ is similar to the group of the linear complex by a point transformation that transfers the $\infty^{3}$ curves \hyperlink{lie-tg-II-en-Kap-24-Eq-28}{(28)} to the $\infty^{3}$ lines of the complex. So another way to find the representative still missing for the type determined by $\gamma_7$ is to calculate the group by which the parameters $a, b, c$ of the family of curves \hyperlink{lie-tg-II-en-Kap-24-Eq-28}{(28)} are transformed under $\mathfrak{G}_{10}$.

Here is how we get the group in question. If
\[
\xi_\kappa(x, y, z) \frac{\partial f}{\partial x} + \eta_\kappa(x, y, z) \frac{\partial f}{\partial y} + \zeta_\kappa(x, y, z) \frac{\partial f}{\partial z} \range{\kappa = 1 \cdots 10}
\]
are the infinitesimal transformations of $\mathfrak{G}_{10}$, we calculate for each $\kappa$ three functions $\alpha_\kappa,\allowbreak{} \beta_\kappa,\allowbreak{} \gamma_\kappa$ of $a, b, c$ such that the system of equations \hyperlink{lie-tg-II-en-Kap-24-Eq-28}{(28)} in the six variables $x, y, z, a, b, c$ admits the infinitesimal transformation
\[
\xi_\kappa \frac{\partial f}{\partial x} + \eta_\kappa \frac{\partial f}{\partial y} + \zeta_\kappa \frac{\partial f}{\partial z} + \alpha_\kappa \frac{\partial f}{\partial a} + \beta_\kappa \frac{\partial f}{\partial b} + \gamma_\kappa \frac{\partial f}{\partial c}.
\]
Then
\[
\alpha_\kappa(a, b, c) \frac{\partial f}{\partial a} + \beta_\kappa(a, b, c) \frac{\partial f}{\partial b} + \gamma_\kappa(a, b, c) \frac{\partial f}{\partial c} \range{\kappa = 1 \cdots 10}
\]
are the infinitesimal transformations of the group we seek. These infinitesimal transformations are as follows:
\hypertarget{lie-tg-II-en-Kap-24-Eq-29}{}
\begin{equation}
\tag{29}
\left\{
\begin{gathered}
\frac{\partial f}{\partial a}, \quad \frac{\partial f}{\partial b}, \quad \frac{\partial f}{\partial c} \\
c \frac{\partial f}{\partial b} - b \frac{\partial f}{\partial c}, \quad a \frac{\partial f}{\partial c} - c \frac{\partial f}{\partial a}, \quad b \frac{\partial f}{\partial a} - a \frac{\partial f}{\partial \unclear{b}} \\
a \frac{\partial f}{\partial a} + b \frac{\partial f}{\partial b} + c \frac{\partial f}{\partial c}
\end{gathered}
\right.
\end{equation}
\Folio{460}{Chapter 24}{lie-II-later}{\PrintNumber{460}{460}}
\begin{equation}
\tag{29}
\left\{
\begin{aligned}
& (a^2 - b^2 - c^2) \frac{\partial f}{\partial a} + 2ab \frac{\partial f}{\partial b} + 2ac \frac{\partial f}{\partial c} \\
& 2ba \frac{\partial f}{\partial a} + (b^2 - c^2 - a^2) \frac{\partial f}{\partial b} + 2bc \frac{\partial f}{\partial c} \\
& 2ca \frac{\partial f}{\partial a} + 2cb \frac{\partial f}{\partial b} + (c^2 - a^2 - b^2) \frac{\partial f}{\partial c}.
\end{aligned}
\right.
\end{equation}
Of these, the first three generate the group of all translations of a thrice-extended space, and the first six the group of all movements.

The ten-term group of all contact transformations of the plane that transfer circles to circles of course transfers two infinitely close circles that touch each other to two such circles. Now $da^2 + db^2 + dc^2 = 0$ is the condition for the two infinitely close circles with parameters $a, b, c$ and $a + da,\allowbreak{} b + db,\allowbreak{} c + dc$ to touch. We can therefore conclude that the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-29}{(29)} all leave the equation $da^2 + db^2 + dc^2 = 0$ invariant, so they are conformal infinitesimal transformations. It would even be easy to prove that the most general conformal infinitesimal transformation of the space $a, b, c$ can be linearly deduced from the ten transformations \hyperlink{lie-tg-II-en-Kap-24-Eq-29}{(29)}.

We thus have the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{77}\textit{In three variables there are only two types of groups of point transformations that are equally composed with a ten-term irreducible group of contact transformations of the plane. Representatives of these two types of groups are, first, the projective group of a linear complex and, second, the group of all conformal point transformations of space.}

To this we add the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{24}{1}\textit{The projective group of a linear complex in thrice-extended space and the group of all conformal transformations of this space are equally composed; they are both simple and both contain subgroups with seven parameters, but no subgroups with more than seven parameters.}

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{461}{Chapter 25}{lie-II-later}{\PrintNumber{461}{461}}

\LieKapitel{lie-tg-II-en}{25}{A Class of Irreducible Groups of Contact Transformations of $(n + 1)$-Times Extended Space.}{Chapter 25. A Class of Irreducible Groups of Contact Transformations of (n + 1)-Times Extended Space.}

Developments quite analogous to those we carried out for the plane in \hyperlink{lie-tg-II-en-Kap-23}{Chap.~23} can also be carried out for space of $n + 1$ dimensions. There is, to be sure, an essential difference. In the plane our considerations yielded \textit{all} irreducible finite continuous groups of contact transformations; in the generalization we are about to make, on the other hand, we will find only one class of irreducible groups of contact transformations of $(n + 1)$-times extended space, but precisely the most important one. Besides, the analogy between what follows and what we said in \hyperlink{lie-tg-II-en-Kap-23}{Chap.~23} is so striking that we can be a little briefer on some points here.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{113}

Before we can specify precisely which groups of contact transformations we want to determine in this chapter, we must say a few things first.

By \hyperlink{lie-tg-II-en-Kap-5}{Chap.~5}, a contact transformation of the $(n + 1)$-times extended space $z, x_1, \dots, x_n$ is a transformation in the $2n + 1$ variables $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$ that leaves the Pfaffian equation
\[
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\]
invariant. We write $y_1, \dots, y_n$ here in place of the $p_1, \dots, p_n$ used in \hyperlink{lie-tg-II-en-Kap-5}{Chap.~5}, because we will later use $p_1, \dots, p_n$ in a different sense (see \hyperlink{lie-tg-II-en-S-464}{p.~464}). \textit{Throughout this chapter, then, the quantities $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$ are to be understood as the coordinates of the elements of the space $z, x_1, \dots, x_n$.}

By \hyperlink{lie-tg-II-en-Thm-39}{Theorem~39}, \hyperlink{lie-tg-II-en-S-253}{p.~253}, every infinitesimal contact transformation
\[
Bf = \sum_{i=1}^n \xi_i(x, y, z) \frac{\partial f}{\partial x_i} + \sum_{i=1}^n \eta_i(x, y, z) \frac{\partial f}{\partial y_i} + \zeta(x, y, z) \frac{\partial f}{\partial z}
\]
of the space $z, x_1, \dots, x_n$ is completely determined by a certain function $W$ of $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$, its so-called characteristic function, for
\hypertarget{lie-tg-II-en-Kap-25-Eq-1}{}
\begin{equation}
\tag{1}
\xi_i = \frac{\partial W}{\partial y_i}, \quad \eta_i = -\frac{\partial W}{\partial x_i} - y_i \frac{\partial W}{\partial z}, \quad \zeta = -W + \sum_{\nu=1}^n y_\nu \frac{\partial W}{\partial y_\nu} \range{i = 1 \cdots n}.
\end{equation}
\Folio{462}{Chapter 25}{lie-II-later}{\PrintNumber{462}{462}} Conversely, the characteristic function $W$ of the infinitesimal contact transformation $Bf$ is also completely determined by that transformation, for
\hypertarget{lie-tg-II-en-Kap-25-Eq-2}{}
\begin{equation}
\tag{2}
W = \sum_{\nu=1}^n y_\nu \xi_\nu - \zeta.
\end{equation}
We get the most general infinitesimal contact transformation of the space $z, x_1, \dots, x_n$ by taking the characteristic function $W$ to be an arbitrary function of $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$.

If the functions $\xi_i, \eta_i, \zeta$ in the infinitesimal contact transformation $Bf$ are all regular in the neighbourhood of the system of values $x_1^0, \dots, x_n^0,\allowbreak{} y_1^0, \dots, y_n^0,\allowbreak{} z^0$, then the characteristic function $W$ of $Bf$ behaves regularly in the neighbourhood of the same system of values. The converse of course also holds: if $W$ behaves regularly at $x_i^0, y_i^0, z^0$, then the $\xi_i, \eta_i, \zeta$ have the same property. Much as in \hyperlink{lie-tg-II-en-Kap-23}{Chap.~23} (see \hyperlink{lie-tg-II-en-S-402}{p.~402} f.), we can now show that by a contact transformation of the space $z, x_1, \dots, x_n$ we can always introduce new variables $\bar{x}_1, \dots, \bar{x}_n,\allowbreak{} \bar{y}_1, \dots, \bar{y}_n,\allowbreak{} \bar{z}$ such that the system of values $x_i^0, y_i^0, z^0$ goes over into $\bar{x}_i = \bar{y}_i = \bar{z} = 0$. If the $\xi_i, \eta_i, \zeta$ behave regularly in the neighbourhood of $x_i^0, y_i^0, z^0$, then under that contact transformation $Bf$ becomes an infinitesimal contact transformation
\[
Bf = \sum_{i=1}^n \mathfrak{x}_i(\bar{x}, \bar{y}, \bar{z}) \frac{\partial f}{\partial \bar{x}_i} + \sum_{i=1}^n \mathfrak{y}_i(\bar{x}, \bar{y}, \bar{z}) \frac{\partial f}{\partial \bar{y}_i} + \mathfrak{z}(\bar{x}, \bar{y}, \bar{z}) \frac{\partial f}{\partial \bar{z}} = \bar{B}f
\]
in which the $\mathfrak{x}_i,\allowbreak{} \mathfrak{y}_i,\allowbreak{} \mathfrak{z}$ behave regularly in the neighbourhood of $\bar{x}_i = \bar{y}_i = \bar{z} = 0$; of course the same holds for the characteristic function
\[
\mathfrak{W}(\bar{x}, \bar{y}, \bar{z}) = \sum_{\nu=1}^n \bar{y}_\nu \mathfrak{x}_\nu - \mathfrak{z}
\]
of the infinitesimal transformation $\bar{B}f$.

If
\[
B_\kappa f = \sum_{i=1}^n \xi_{\kappa i}(x, y, z) \frac{\partial f}{\partial x_i} + \sum_{i=1}^n \eta_{\kappa i}(x, y, z) \frac{\partial f}{\partial y_i} + \zeta_\kappa(x, y, z) \frac{\partial f}{\partial z} \range{\kappa = 1 \cdots r}
\]
form an $r$-term group of contact transformations of the space $z, x_1, \dots, x_n$, we always assume (see Vol.~I, p.~171) that all the functions $\xi_{\kappa i},\allowbreak{} \eta_{\kappa i},\allowbreak{} \zeta_\kappa$ behave regularly in the neighbourhood of one and the same system of values $x_i^0, y_i^0, z^0$ in general position. But what we have just said allows us to assume, without loss of generality, that $x_1^0, \dots, x_n^0,\allowbreak{} y_1^0, \dots, y_n^0,\allowbreak{} z^0$ are all \Folio{463}{Chapter 25}{lie-II-later}{\PrintNumber{463}{463}} zero. \textit{Throughout what follows, then, we need only consider those groups of contact transformations of the space $z, x_1, \dots, x_n$ whose infinitesimal transformations $B_1 f, \dots, B_r f$ have characteristic functions $W_1, \dots, W_r$ that are ordinary power series in $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$:}
\[
W_\kappa = \mathfrak{A}_\kappa + \sum_{\nu=1}^n (\mathfrak{B}_{\kappa\nu} x_\nu + \mathfrak{C}_{\kappa\nu} y_\nu) + \mathfrak{D}_\kappa z + \cdots.
\]
Here $\mathfrak{A},\allowbreak{} \mathfrak{B},\allowbreak{} \mathfrak{C},\allowbreak{} \mathfrak{D}$, and so on, of course denote constants.

Let $B_1 f$ and $B_2 f$ be two infinitesimal contact transformations with characteristic functions $W_1$ and $W_2$. Then, as we saw earlier (\hyperlink{lie-tg-II-en-Thm-44}{Theorem~44}, \hyperlink{lie-tg-II-en-S-275}{p.~275}), $B_1 B_2 f - B_2 B_1 f$ is also an infinitesimal contact transformation, with characteristic function
\begin{gather*}
\Omega = \sum_{\nu=1}^n \left[ \frac{\partial W_1}{\partial y_\nu} \left( \frac{\partial W_2}{\partial x_\nu} + y_\nu \frac{\partial W_2}{\partial z} \right) - \frac{\partial W_2}{\partial y_\nu} \left( \frac{\partial W_1}{\partial x_\nu} + y_\nu \frac{\partial W_1}{\partial z} \right) \right] - \\
- W_1 \frac{\partial W_2}{\partial z} + W_2 \frac{\partial W_1}{\partial z}.
\end{gather*}
For this characteristic function $\Omega$ we will from now on use the symbol introduced on \hyperlink{lie-tg-II-en-S-320}{p.~320}:
\[
\Omega = \{ W_1 W_2 \}.
\]
And we will say, for short, \textit{that the characteristic function $\{ W_1 W_2 \}$ arises by combining the two characteristic functions $W_1$ and $W_2$.}

From the terms of lowest order in the series expansions of $W_1$ and $W_2$ we can in general calculate the term of lowest order in the series expansion of $\{ W_1 W_2 \}$. Suppose, for example, that the series expansions for $W_1$ and $W_2$ begin with terms of the $\mu$-th and $\nu$-th orders, respectively, and thus have the form
\[
W_1 = \alpha_\mu(x, y, z) + \cdots, \qquad W_2 = \beta_\nu(x, y, z) + \cdots,
\]
where $\alpha_\mu$ and $\beta_\nu$ denote entire homogeneous functions of the $\mu$-th and $\nu$-th degrees, respectively, in $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, and the terms of higher order have been left out. Then the term of lowest order in the expansion of $\{ W_1 W_2 \}$ is usually of order $\mu + \nu - 2$ and has the form \Folio{464}{Chapter 25}{lie-II-later}{\PrintNumber{464}{464}}
\hypertarget{lie-tg-II-en-Kap-25-Eq-3}{}
\begin{equation}\tag{3}
\sum_{i=1}^n \left( \frac{\partial \alpha_\mu}{\partial y_i} \frac{\partial \beta_\nu}{\partial x_i} - \frac{\partial \alpha_\mu}{\partial x_i} \frac{\partial \beta_\nu}{\partial y_i} \right).
\end{equation}
If, however, this expression vanishes identically, there is still one case in which the term of lowest order in $\{ W_1 W_2 \}$ is completely determined by $\alpha_\mu$ and $\beta_\nu$, namely when $\alpha_\mu$ and $\beta_\nu$ are both free of $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$; in this case the expansion of $\{ W_1 W_2 \}$ begins with a term of $(\mu + \nu - 1)$-th order, which has the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-4}{}
\begin{equation}\tag{4}
- \alpha_\mu \frac{\partial \beta_\nu}{\partial z} + \beta_\nu \frac{\partial \alpha_\mu}{\partial z}. \Sic{2-K129} \end{equation}
If, on the other hand, the expression \hyperlink{lie-tg-II-en-Kap-25-Eq-3}{(3)} vanishes identically without $\alpha_\mu$ and $\beta_\nu$ both being free of $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$, we can assert only that the series expansion of $\{ W_1 W_2 \}$ begins with a term of $(\mu + \nu - 1)$-th or higher order; we can say nothing about the form of the initial term.

If we look at the infinitesimal contact transformation $Bf$ corresponding to the characteristic function $W$, we notice that each term of $m$-th order in $W$ affects the terms of the $(m - 1)$-th and $m$-th orders in the series expansions of $\xi_1, \dots, \xi_n,\allowbreak{} \eta_1, \dots, \eta_n$, but in the expansion of $\zeta$ only the terms of $m$-th order. So if the series expansion of $Bf$ begins with a term of order zero or one in the $x_i, y_i, z$, then $W$ begins with a term of order zero, one, or at most two.

If, then, we want to know what form the terms of lowest order can take in an infinitesimal contact transformation whose series expansion begins with terms of order zero or one, we need only assign the characteristic function $W$ the values
\begin{gather*}
1, \quad x_i, \quad y_i, \quad z, \quad x_i x_\kappa, \quad x_i y_\kappa, \quad y_i y_\kappa, \quad x_i z, \quad y_i z, \quad z^2 \\
\range{i, \kappa = 1 \cdots n} \Sic{2-K130} \end{gather*}
in turn and calculate the corresponding infinitesimal contact transformations $Bf$. In this way, using the abbreviations
\[
\frac{\partial f}{\partial x_i} = p_i, \quad \frac{\partial f}{\partial y_i} = q_i, \quad \frac{\partial f}{\partial z} = r,
\]
which we will use regularly from now on, we get the following table: \Folio{465}{Chapter 25}{lie-II-later}{\PrintNumber{465}{465}}

\hypertarget{lie-tg-II-en-Kap-25-Eq-5}{}
\begin{center}
\tablenumber{5}
\begin{tabular}{|c|c||c|c|}
\hline
$W$ & $Bf$ & $W$ & $Bf$ \\
\hline\hline
$-1$ & $r$ & $x_i y_\kappa$ & $x_i p_\kappa - y_\kappa q_i$ \\
$-x_i$ & $q_i + x_i r$ & $y_i y_\kappa$ & $y_i p_\kappa + y_\kappa p_i + y_i y_\kappa r$ \\
$y_i$ & $p_i$ & $-x_i z$ & $\displaystyle z q_i + x_i \sum_{\nu=1}^n y_\nu q_\nu + x_i z r$ \\
$-z$ & $\displaystyle \sum_{\nu=1}^n y_\nu q_\nu + z r$ & $y_i z$ & $\displaystyle z p_i - y_i \sum_{\nu=1}^n y_\nu q_\nu$ \\
$-x_i x_\kappa$ & $x_i q_\kappa + x_\kappa q_i + x_i x_\kappa r$ & $-z^2$ & $\displaystyle 2z \sum_{\nu=1}^n y_\nu q_\nu + z^2 r$ \\
\hline
\end{tabular}
\end{center}
We can read off at once what terms of order zero and one can occur in the series expansion of an infinitesimal contact transformation; in particular, we see that an infinitesimal contact transformation containing only terms of first and higher orders in the $x_i, y_i, z$ must have the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-6}{}
\begin{equation}\tag{6}
\left\{
\begin{aligned}
&\sum_{i,\,\kappa}^{1 \cdots n} \{ \alpha_{i\kappa} (x_i q_\kappa + x_\kappa q_i) + \beta_{i\kappa} (x_i p_\kappa - y_\kappa q_i) + \gamma_{i\kappa} (y_i p_\kappa + y_\kappa p_i) \} + \\
&\qquad + \sum_{i=1}^n (\delta_i \cdot z p_i + \varepsilon_i \cdot z q_i) + \vartheta \left( \sum_{i=1}^n y_i q_i + z r \right) + \cdots.
\end{aligned}
\right.
\end{equation}
Here the $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \delta,\allowbreak{} \varepsilon,\allowbreak{} \vartheta$ denote constants, and the terms of second and higher orders in the $x_i, y_i, z$ have been left out.

It is clear from what we have just said that, in the neighbourhood of the system of values $x_i = y_i = z = 0$, a group of contact transformations of the space $z, x_1, \dots, x_n$ contains at most
\[
2 \left( \frac{n(n - 1)}{1 \cdot 2} + n \right) + n^2 + 2n + 1 = (n + 1)(2n + 1)
\]
independent infinitesimal transformations of first order in the $x_i, y_i, z$ out of which no transformation of second or higher order can be linearly deduced (cf. Vol.~I, p.~191).

We will now apply to the present case the considerations we set out on \hyperlink{lie-tg-II-en-S-393}{pp.~393} ff. for contact transformations of the plane; that is, \textit{we will interpret the variables} \Folio{466}{Chapter 25}{lie-II-later}{\PrintNumber{466}{466}} \textit{$x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$ as point coordinates in a $(2n + 1)$-times extended space.}

On this view, the Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-25-Eq-7}{}
\begin{equation}\tag{7}
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\end{equation}
assigns to each point of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$ a plane bundle of $\infty^{2n - 1}$ directions, and the totality of the $\infty^{2n + 1}$ bundles so defined is plainly the complete geometric picture of the Pfaffian equation. \textit{The contact transformations of the space $z, x_1, \dots, x_n$ can therefore also be defined as those point transformations of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$ that leave the totality of the bundles of directions we have just described invariant, but permute the individual bundles among themselves.}

Now suppose we are given an arbitrary infinitesimal contact transformation
\[
Bf = \sum_{i=1}^n \xi_i(x, y, z) p_i + \sum_{i=1}^n \eta_i(x, y, z) q_i + \zeta(x, y, z) r
\]
of the space $z, x_1, \dots, x_n$ that, as an infinitesimal point transformation of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, leaves the point $x_i = y_i = z = 0$ invariant. If we write only the terms of $Bf$ that are of first order in the $x_i, y_i, z$, then, as we saw on \hyperlink{lie-tg-II-en-S-465}{p.~465}, $Bf$ has the form \hyperlink{lie-tg-II-en-Kap-25-Eq-6}{(6)}:
\begin{equation}\tag{6}
\left\{
\begin{aligned}
&Bf = \sum_{i,\,\kappa}^{1 \cdots n} \{ \alpha_{i\kappa} (x_i q_\kappa + x_\kappa q_i) + \beta_{i\kappa} (x_i p_\kappa - y_\kappa q_i) + \\
&+ \gamma_{i\kappa} (y_i p_\kappa + y_\kappa p_i) \} + \sum_{i=1}^n (\delta_i \cdot z p_i + \varepsilon_i \cdot z q_i) + \\
&\qquad\qquad + \vartheta \left( \sum_{\nu=1}^n y_\nu q_\nu + z r \right) + \cdots.
\end{aligned}
\right.
\end{equation}

The infinitesimal transformation $Bf$ permutes among themselves the $\infty^{2n}$ directions $dx_i : dy_i : dz$ through the point $x_i = y_i = z = 0$, and it does so by an infinitesimal transformation $\mathfrak{B}f$ completely determined by the terms of first order in $Bf$ (see Vol.~I, p.~600 f.). If we choose $x_1', \dots, x_n',\allowbreak{} y_1', \dots, y_n',\allowbreak{} z'$ as homogeneous coordinates of these directions and put
\[
\frac{\partial f}{\partial x_i'} = p_i', \quad \frac{\partial f}{\partial y_i'} = q_i', \quad \frac{\partial f}{\partial z'} = r',
\]
\Folio{467}{Chapter 25}{lie-II-later}{\PrintNumber{467}{467}} then $\mathfrak{B}f$ takes the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-6p}{}
\begin{equation}\tag{6$'$}
\left\{
\begin{aligned}
&\mathfrak{B}f = \sum_{i,\,\kappa}^{1 \cdots n} \{ \alpha_{i\kappa} (x_i' q_\kappa' + x_\kappa' q_i') + \beta_{i\kappa} (x_i' p_\kappa' - y_\kappa' q_i') + \\
&+ \gamma_{i\kappa} (y_i' p_\kappa' + y_\kappa' p_i') \} + \sum_{i=1}^n (\delta_i \cdot z' p_i' + \varepsilon_i \cdot z' q_i') + \\
&\qquad\qquad + \vartheta \left( \sum_{\nu=1}^n y_\nu' q_\nu' + z' r' \right).
\end{aligned}
\right.
\end{equation}

Since the infinitesimal transformation $Bf$ leaves invariant both the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-25-Eq-7}{(7)} and the point $x_i = y_i = z = 0$, it must also leave invariant the bundle of $\infty^{2n - 1}$ directions associated to this point by equation \hyperlink{lie-tg-II-en-Kap-25-Eq-7}{(7)}. It follows that $\mathfrak{B}f$ also leaves this bundle at rest, as we can see directly by noting that the bundle is represented by the equation $z' = 0$. Now while the bundle $z' = 0$ stays at rest, the infinitesimal transformation $\mathfrak{B}f$ permutes the individual directions of the bundle among themselves, and does so by an infinitesimal transformation $\overline{\mathfrak{B}}f$ that, if we choose $x_1', \dots, x_n',\allowbreak{} y_1', \dots, y_n'$ as homogeneous coordinates of the directions of the bundle, takes the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-6pp}{}
\begin{equation}\tag{6$''$}
\left\{
\begin{aligned}
&\overline{\mathfrak{B}}f = \sum_{i,\,\kappa}^{1 \cdots n} \{ \alpha_{i\kappa} (x_i' q_\kappa' + x_\kappa' q_i') + \beta_{i\kappa} (x_i' p_\kappa' - y_\kappa' q_i') + \\
&\qquad\quad + \gamma_{i\kappa} (y_i' p_\kappa' + y_\kappa' p_i') \} + \vartheta \cdot \sum_{\nu=1}^n y_\nu' q_\nu'.
\end{aligned}
\right.
\end{equation}

For the infinitesimal transformation $\overline{\mathfrak{B}}f$ to leave fixed each of the $\infty^{2n - 1}$ directions $x_1', \dots, x_n',\allowbreak{} y_1', \dots, y_n'$ of the bundle $z' = 0$, it is necessary and sufficient that it have the form
\[
\lambda \left( \sum_{\nu=1}^n x_\nu' p_\nu' + \sum_{\nu=1}^n y_\nu' q_\nu' \right),
\]
where $\lambda$ denotes a constant, which of course may also have the value zero. As we can easily check, this happens if and only if, first, all the $\alpha_{i\kappa}$ and $\gamma_{i\kappa}$ vanish; second, all the $\beta_{i\kappa}$ in which $i$ differs from $\kappa$ vanish; and, third and last, the relations
\[
\vartheta = 2\beta_{11} = 2\beta_{22} = \cdots = 2\beta_{nn}
\]
\Folio{468}{Chapter 25}{lie-II-later}{\PrintNumber{468}{468}} hold between $\beta_{11}, \dots, \beta_{nn}$ and $\vartheta$. Now $\mathfrak{B}f$ transforms the directions of the bundle $z' = 0$ exactly as $\overline{\mathfrak{B}}f$ does, so it follows that $\mathfrak{B}f$ leaves each direction of this bundle fixed if and only if it has the form
\[
\beta_{11} \left( \sum_{\nu=1}^n x'_\nu p'_\nu + \sum_{\nu=1}^n y'_\nu q'_\nu + 2 z' r' \right) + \sum_{i=1}^n (\delta_i \cdot z' p'_i + \varepsilon_i \cdot z' q'_i),
\]
that is, if it can be linearly deduced from the $2n + 1$ infinitesimal transformations
\[
z' p'_1, \dots, z' p'_n, \quad z' q'_1, \dots, z' q'_n, \quad \sum_{\nu=1}^n (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z' r'.
\]
On the other hand, if we remember that the most general infinitesimal transformation of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-6p}{$(6')$} can be linearly deduced from the $(n + 1)(2n + 1)$ independent infinitesimal transformations
\begin{gather*}
x'_i q'_\kappa + x'_\kappa q'_i, \quad x'_i p'_\kappa - y'_\kappa q'_i, \quad y'_i p'_\kappa + y'_\kappa p'_i \\
z' p'_i, \quad z' q'_i, \quad \sum_{\nu=1}^n (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z' r' \\
\range{i, \kappa = 1 \cdots n},
\end{gather*}
we see that there are no more than $n(2n + 1)$ independent infinitesimal transformations of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-6p}{$(6')$} that actually transform the directions of the bundle $z' = 0$ and out of which no infinitesimal transformation that leaves each direction of this bundle fixed can be linearly deduced. We see at the same time that an infinitesimal transformation of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-6p}{$(6')$} actually transforms the directions of the bundle $z' = 0$ if and only if it can be linearly deduced from $n(2n + 1)$ infinitesimal transformations of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-8}{}
\begin{gather}
\left\{
\begin{aligned}
&x'_i q'_\kappa + x'_\kappa q'_i + \sum_{j=1}^n (\mathfrak{a}_{i\kappa j} z' p'_j + \mathfrak{b}_{i\kappa j} z' q'_j) + \mathfrak{c}_{i\kappa} \left( \sum_{\nu=1}^n (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z' r' \right) \\
&x'_i p'_\kappa - y'_\kappa q'_i + \sum_{j=1}^n (\mathfrak{a}'_{i\kappa j} z' p'_j + \mathfrak{b}'_{i\kappa j} z' q'_j) + \mathfrak{c}'_{i\kappa} \left( \sum_{\nu=1}^n (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z' r' \right) \\
&y'_i p'_\kappa + y'_\kappa p'_i + \sum_{j=1}^n (\mathfrak{a}''_{i\kappa j} z' p'_j + \mathfrak{b}''_{i\kappa j} z' q'_j) + \mathfrak{c}''_{i\kappa} \left( \sum_{\nu=1}^n (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z' r' \right)
\end{aligned}
\right. \tag{8} \\
\range{i, \kappa = 1 \cdots n} \notag.
\end{gather}
Here we assume that the coefficients
\[
\mathfrak{a}_{i\kappa j}, \quad \mathfrak{b}_{i\kappa j}, \quad \mathfrak{c}_{i\kappa}, \quad \mathfrak{a}''_{i\kappa j}, \quad \mathfrak{b}''_{i\kappa j}, \quad \mathfrak{c}''_{i\kappa}
\]
do not change their values if $i$ and $\kappa$ are exchanged.

\leavevmode \Folio{469}{Chapter 25}{lie-II-later}{\PrintNumber{469}{469}} If we apply what we have found to the infinitesimal contact transformations of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-6}{(6)}, we get the following:

If the series expansion of an infinitesimal contact transformation $Bf$ of the space $z, x_1, \dots, x_n$ begins with terms of second or higher order in the $x_i, y_i, z$, then this transformation, viewed as an infinitesimal point transformation of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, in fact leaves invariant every direction through the point $x_i = y_i = z = 0$. This follows because the constants $\alpha_{i\kappa},\allowbreak{} \beta_{i\kappa},\allowbreak{} \gamma_{i\kappa},\allowbreak{} \delta_i,\allowbreak{} \varepsilon_i,\allowbreak{} \vartheta$ all have the value zero for this transformation $Bf$, and hence the corresponding infinitesimal transformation $\mathfrak{B}f$ vanishes identically.

If, on the other hand, the series expansion of an infinitesimal contact transformation $Bf$ begins with terms of first order in the $x_i, y_i, z$, or, what amounts to the same thing, if $Bf$ is an infinitesimal transformation of first order in the $x_i, y_i, z$, we must distinguish two cases: either $Bf$, viewed as an infinitesimal point transformation of the space $x_i, y_i, z$, leaves each direction of the bundle $z' = 0$ fixed, or it actually transforms the directions of this bundle.

In the first case, on dropping the terms of second and higher orders, $Bf$ has the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-9}{}
\begin{equation}\tag{9}
\sum_{i=1}^n \delta_i \cdot z p_i + \sum_{i=1}^n \varepsilon_i \cdot z q_i + \vartheta \left( \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots,
\end{equation}
where the constants $\delta_i,\allowbreak{} \varepsilon_i,\allowbreak{} \vartheta$ can take any values, except of course that they must not all vanish.

In the second case, $Bf$ must be linearly deducible from $n(2n + 1)$ infinitesimal transformations of first order of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-10}{}
\begin{gather}
\left\{
\begin{aligned}
&x_i q_\kappa + x_\kappa q_i + \sum_{j=1}^n (\mathfrak{a}_{i\kappa j} z p_j + \mathfrak{b}_{i\kappa j} z q_j) + \mathfrak{c}_{i\kappa} \left( \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots \\
&x_i p_\kappa - y_\kappa q_i + \sum_{j=1}^n (\mathfrak{a}'_{i\kappa j} z p_j + \mathfrak{b}'_{i\kappa j} z q_j) + \mathfrak{c}'_{i\kappa} \left( \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots \\
&y_i p_\kappa + y_\kappa p_i + \sum_{j=1}^n (\mathfrak{a}''_{i\kappa j} z p_j + \mathfrak{b}''_{i\kappa j} z q_j) + \mathfrak{c}''_{i\kappa} \left( \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots
\end{aligned}
\right. \tag{10} \\
\range{i, \kappa = 1 \cdots n} \notag.
\end{gather}
Here we assume that the constants
\[
\mathfrak{a}_{i\kappa j}, \quad \mathfrak{b}_{i\kappa j}, \quad \mathfrak{c}_{i\kappa}, \quad \mathfrak{a}''_{i\kappa j}, \quad \mathfrak{b}''_{i\kappa j}, \quad \mathfrak{c}''_{i\kappa}
\]
do not change their values \Folio{470}{Chapter 25}{lie-II-later}{\PrintNumber{470}{470}} when $i$ and $\kappa$ are exchanged; the left out terms are of second and higher orders in the $x_i, y_i, z$.

We see, then: \textit{Among those infinitesimal contact transformations of the space $z, x_1, \dots, x_n$ that, viewed as infinitesimal point transformations of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, leave the point $x_i = y_i = z = 0$ fixed, there are at most $n(2n + 1)$ independent ones that actually transform the $\infty^{2n-1}$ directions\Sic{2-K131} of the bundle $z' = 0$ and out of which no infinitesimal transformation that fixes each direction of this bundle can be linearly deduced. If we have exactly $n(2n + 1)$ independent infinitesimal contact transformations of the kind just described, we can always choose $n(2n + 1)$ infinitesimal transformations of first order of the form} \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)} \textit{from which the given transformations can be linearly deduced.}

We are now at last in a position to define the groups of contact transformations of the space $z, x_1, \dots, x_n$ that we want to determine in this chapter. We require two things of these groups:

\textit{Each of the groups we are looking for must \emph{first} be transitive as a group of point transformations of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, and \emph{second}, among its infinitesimal transformations that leave invariant the point in general position given by $x_i = y_i = z = 0$, it must contain as many independent ones as possible, that is, more precisely, exactly $n(2n + 1)$ out of which no infinitesimal transformation that fixes each direction of the bundle $z' = 0$ can be linearly deduced.}

We will see that every group of contact transformations of the space $z, x_1, \dots, x_n$ having both of these properties is \textit{irreducible}.

The first of our two requirements means, by Vol.~I, p.~217, Proposition~5, that in the neighbourhood of $x_i = y_i = z = 0$ the group must contain exactly $2n + 1$ independent infinitesimal transformations of zeroth order in the $x_i, y_i, z$ out of which no infinitesimal transformation of first order can be linearly deduced. In other words: \textit{the group must contain $2n + 1$ infinitesimal transformations of the form}
\hypertarget{lie-tg-II-en-Kap-25-Eq-11}{}
\begin{gather}
p_i + \cdots, \quad q_i + \cdots, \quad r + \cdots \tag{11} \\
\range{i = 1 \cdots n} \notag,
\end{gather}
\textit{where the left out terms are of first and higher orders in the $x_i, y_i, z$.}

\leavevmode \Folio{471}{Chapter 25}{lie-II-later}{\PrintNumber{471}{471}} The second requirement is that in the neighbourhood of $x_i = y_i = z = 0$ the group must contain exactly $n(2n + 1)$ independent infinitesimal transformations of first order of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)}. Besides these, the group can of course contain one or more infinitesimal transformations of first order of the form
\begin{equation}\tag{9}
\sum_{i=1}^n \delta_i \cdot z p_i + \sum_{i=1}^n \varepsilon_i \cdot z q_i + \vartheta \left( \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots,
\end{equation}
for our requirements say nothing about how many infinitesimal transformations it contains that leave each direction of the bundle $z' = 0$ fixed.

We should also mention that apart from the $n(2n + 1)$ infinitesimal transformations of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)} and certain ones of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-9}{(9)}, the group can contain no other infinitesimal transformations of first order in the $x_i, y_i, z$, for it is, after all, a group of contact transformations of the space $z, x_1, \dots, x_n$, and all its infinitesimal transformations of first order must therefore have the form \hyperlink{lie-tg-II-en-Kap-25-Eq-6}{(6)}.

\begin{kleindruck}

We can put the definition above of the groups we seek somewhat differently. There are no more than $n(2n + 1)$ independent infinitesimal contact transformations that leave the point $x_i = y_i = z = 0$ fixed and out of which none can be linearly deduced that fixes each direction of the bundle $z' = 0$. So it is clear from the outset that a group of contact transformations of the space $z, x_1, \dots, x_n$, when the point $x_i = y_i = z = 0$ is fixed, can transform the directions of the bundle $z' = 0$ by at most an $n(2n + 1)$-term group. It follows that we can also state the second of our two requirements as follows: Each of the groups we seek must, as a group of point transformations of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, be such that when a point in general position is fixed, it transforms the $\infty^{2n-1}$ directions of the bundle associated to that point in the most general way possible, that is, by an exactly $n(2n + 1)$-term group.

\end{kleindruck}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{114}

We already know that, in the neighbourhood of $x_i = y_i = z = 0$, the groups we are trying to determine contain $n(2n + 1)$ independent infinitesimal transformations of first order of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)}. The question is whether any other infinitesimal transformations of first order occur, but we can already say this much: if any such transformations occur at all, they must have the form \Folio{472}{Chapter 25}{lie-II-later}{\PrintNumber{472}{472}}
\begin{equation}\tag{9}
\sum_{i=1}^n \delta_i \cdot z p_i + \sum_{i=1}^n \varepsilon_i \cdot z q_i + \vartheta \left( \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) + \cdots.
\end{equation}

Let us first consider those groups of the required kind that contain no transformation of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-9}{(9)}. Let $G$ be such a group.

Along with the transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)}, the group $G$ contains all those that arise by combining the transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)} in pairs. Now combining the transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)} in pairs reproduces every expression of the form
\[
x_i q_\kappa + x_\kappa q_i, \quad x_i p_\kappa - y_\kappa q_i, \quad y_i p_\kappa + y_\kappa p_i,
\]
but never the expression
\[
\sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r.
\]
So if the $\mathfrak{c}_{i\kappa},\allowbreak{} \mathfrak{c}'_{i\kappa},\allowbreak{} \mathfrak{c}''_{i\kappa}$ were not all zero, $G$ would necessarily contain a transformation of the form
\[
\sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \sum_{i=1}^n (\delta_i \cdot z p_i + \varepsilon_i \cdot z q_i) + \cdots,
\]
which is ruled out. The $\mathfrak{c}_{i\kappa},\allowbreak{} \mathfrak{c}'_{i\kappa},\allowbreak{} \mathfrak{c}''_{i\kappa}$ must therefore all vanish.

To determine the remaining coefficients in \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)}, we note that $G$ must contain two transformations of the form
\begin{gather*}
x_i q_i + \sum_{j=1}^n (\alpha_{ij} z p_j + \beta_{ij} z q_j) + \cdots \\
y_i p_i + \sum_{j=1}^n (\alpha''_{ij} z p_j + \beta''_{ij} z q_j) + \cdots.
\end{gather*}
By combining these we get
\[
x_i p_i - y_i q_i + \beta_{ii} z p_i - \alpha''_{ii} z q_i + \cdots, \Sic{2-K132} \]
and by combining this transformation again with the first two we find
\begin{align*}
- 2 x_i q_i &+ \alpha_{ii} z p_i - 2 \beta_{ii} z q_i + \cdots \\
2 y_i p_i &+ 2 \alpha''_{ii} z p_i - \beta''_{ii} z q_i + \cdots,
\end{align*}
all of them transformations belonging to the group $G$.

\leavevmode \Folio{473}{Chapter 25}{lie-II-later}{\PrintNumber{473}{473}} Since $G$ contains no transformation of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-9}{(9)}, $\alpha_{ii}$ and $\beta''_{ii}$ must vanish, and we have the transformations
\begin{gather*}
(x_i + \beta_{ii} z) q_i + \cdots, \quad (y_i + \alpha''_{ii} z) p_i + \cdots \\
(x_i + \beta_{ii} z) p_i - (y_i + \alpha''_{ii} z) q_i + \cdots,
\end{gather*}
or, if for brevity we put
\[
x_i + \beta_{ii} z = x'_i, \quad y_i + \alpha''_{ii} z = y'_i,
\]
the transformations
\begin{gather*}
x'_i q'_i + \cdots, \quad x'_i p'_i - y'_i q'_i + \cdots, \quad y'_i p'_i + \cdots \\
\range{i = 1 \cdots n}.
\end{gather*}
The remaining transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)} can now be written
\begin{gather*}
x'_i q'_\kappa + x'_\kappa q'_i + \sum_{j=1}^n (\lambda_{i\kappa j} z p'_j + \mu_{i\kappa j} z q'_j) + \cdots \\
x'_i p'_\kappa - y'_\kappa q'_i + \sum_{j=1}^n (\lambda'_{i\kappa j} z p'_j + \mu'_{i\kappa j} z q'_j) + \cdots \\
y'_i p'_\kappa + y'_\kappa p'_i + \sum_{j=1}^n (\lambda''_{i\kappa j} z p'_j + \mu''_{i\kappa j} z q'_j) + \cdots \\
\range{i, \kappa = 1 \cdots n;\; i \neq \kappa}.
\end{gather*}
But if we combine the first row here with $x'_i p'_i - y'_i q'_i + \cdots$, we get
\[
x'_i q'_\kappa + x'_\kappa q'_i - \lambda_{i\kappa i} z p'_i + \mu_{i\kappa i} z q'_i + \cdots,
\]
and by exchanging $i$ and $\kappa$,
\[
x'_\kappa q'_i + x'_i q'_\kappa - \lambda_{\kappa i \kappa} z p'_\kappa + \mu_{\kappa i \kappa} z q'_\kappa + \cdots;
\]
hence all the $\lambda_{i\kappa j}$ and all the $\mu_{i\kappa j}$ must be zero. In the same way we find that the $\lambda'',\allowbreak{} \mu'',\allowbreak{} \lambda',\allowbreak{} \mu'$ all vanish as well.

\textit{If, then, a group $G$ of the required kind contains only $n(2n + 1)$ infinitesimal transformations of first order of the form} \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)}, \textit{but no transformation of the form} \hyperlink{lie-tg-II-en-Kap-25-Eq-9}{(9)}, \textit{it contains exactly $n(2n + 1)$ independent infinitesimal transformations of first order of the following form:}
\hypertarget{lie-tg-II-en-Kap-25-Eq-I}{}
\begin{equation}\tag{I}
\left\{
\begin{gathered}
(x_i + \alpha_i z) q_\kappa + (x_\kappa + \alpha_\kappa z) q_i + \cdots, \quad (y_i + \beta_i z) p_\kappa + (y_\kappa + \beta_\kappa z) p_i + \cdots \\
(x_i + \alpha_i z) p_\kappa - (y_\kappa + \beta_\kappa z) q_i + \cdots \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
\textit{But it contains no infinitesimal transformation of first order in the $x_i, y_i, z$ whose terms of first order cannot be linearly deduced from the terms of first order of the transformations} \hyperlink{lie-tg-II-en-Kap-25-Eq-I}{(I)}. \textit{The $2n$ constants $\alpha_1, \dots, \alpha_n,\allowbreak{} \beta_1, \dots, \beta_n$ remain completely undetermined here.}

\leavevmode \Folio{474}{Chapter 25}{lie-II-later}{\PrintNumber{474}{474}} We come now to those groups of the required kind that contain, besides $n(2n + 1)$ transformations of first order of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)}, at least one infinitesimal transformation of first order of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-9}{(9)}.

If such a group $G$ contains no transformation of the special form
\hypertarget{lie-tg-II-en-Kap-25-Eq-12}{}
\begin{equation}\tag{12}
\sum_{i=1}^n \delta_i \cdot z p_i + \sum_{i=1}^n \varepsilon_i \cdot z q_i + \cdots,
\end{equation}
it can contain, besides $n(2n + 1)$ infinitesimal transformations of first order of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)}, only one more of first order, of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-13}{}
\begin{equation}\tag{13}
\sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \sum_{i=1}^n \delta'_i \cdot z p_i + \sum_{i=1}^n \varepsilon'_i \cdot z q_i + \cdots.
\end{equation}
In this case we can plainly set all the coefficients $\mathfrak{c}_{i\kappa},\allowbreak{} \mathfrak{c}'_{i\kappa},\allowbreak{} \mathfrak{c}''_{i\kappa}$ in the transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)} equal to zero, and then find just as before that the transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)} have the form \hyperlink{lie-tg-II-en-Kap-25-Eq-I}{(I)}. By combining \hyperlink{lie-tg-II-en-Kap-25-Eq-13}{(13)} with
\[
(x_i + \alpha_i z) p_i - (y_i + \beta_i z) q_i + \cdots,
\]
we find
\[
- \alpha_i z p_i + \beta_i z q_i - \delta'_i \cdot z p_i + \varepsilon'_i \cdot z q_i + \cdots,
\]
a transformation that must be of second order in the $x_i, y_i, z$, since no transformations of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-12}{(12)} occur in $G$. Thus we find that $\delta'_i = - \alpha_i$, $\varepsilon'_i = - \beta_i$, so that transformation \hyperlink{lie-tg-II-en-Kap-25-Eq-13}{(13)} takes the form
\[
\sum_{\nu=1}^n ((x_\nu + \alpha_\nu z) p_\nu + (y_\nu + \beta_\nu z) q_\nu) + 2 z \left( r - \sum_{\nu=1}^n (\alpha_\nu p_\nu + \beta_\nu q_\nu) \right) + \cdots.
\]

The only case left is that in which the group $G$, besides $n(2n + 1)$ transformations of first order of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)}, contains at least one more of the form
\begin{equation}\tag{12}
\sum_{i=1}^n \delta_i \cdot z p_i + \sum_{i=1}^n \varepsilon_i \cdot z q_i + \cdots.
\end{equation}

In this case we can first assume that all the $\mathfrak{c}_{i\kappa},\allowbreak{} \mathfrak{c}'_{i\kappa},\allowbreak{} \mathfrak{c}''_{i\kappa}$ in the transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)} are zero. For if $G$ contains no transformation of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-13}{(13)}, we see by combining the transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)} in pairs, as on \hyperlink{lie-tg-II-en-S-472}{p.~472}, that \Folio{475}{Chapter 25}{lie-II-later}{\PrintNumber{475}{475}} the $\mathfrak{c},\allowbreak{} \mathfrak{c}',\allowbreak{} \mathfrak{c}''$ are zero; if, on the other hand, $G$ does contain a transformation of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-13}{(13)}, we can use it to make the $\mathfrak{c},\allowbreak{} \mathfrak{c}',\allowbreak{} \mathfrak{c}''$ zero.

If we now combine \hyperlink{lie-tg-II-en-Kap-25-Eq-12}{(12)} with the transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)}, after setting all the $\mathfrak{c},\allowbreak{} \mathfrak{c}',\allowbreak{} \mathfrak{c}''$ in them equal to zero, we see at once that $G$ in fact contains all $2n$ infinitesimal transformations
\[
z p_i + \cdots, \quad z q_i + \cdots \range{i = 1 \cdots n};
\]
besides these transformations there may, of course, be one of the form
\[
\sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \cdots.
\]

The argument we have just carried out gives the following:

\textit{If, besides $n(2n + 1)$ transformations of first order of the form} \hyperlink{lie-tg-II-en-Kap-25-Eq-10}{(10)}, \textit{a group $G$ of the required kind contains at least one more of the form} \hyperlink{lie-tg-II-en-Kap-25-Eq-9}{(9)}, \textit{it contains either $n(2n + 1) + 1$ independent infinitesimal transformations of first order of the form}
\hypertarget{lie-tg-II-en-Kap-25-Eq-II}{}
\begin{equation}\tag{II}
\left\{
\begin{gathered}
(x_i + \alpha_i z) q_\kappa + (x_\kappa + \alpha_\kappa z) q_i + \cdots, \quad (y_i + \beta_i z) p_\kappa + (y_\kappa + \beta_\kappa z) p_i + \cdots \\
(x_i + \alpha_i z) p_\kappa - (y_\kappa + \beta_\kappa z) q_i + \cdots \\
\sum_{\nu=1}^n ((x_\nu + \alpha_\nu z) p_\nu + (y_\nu + \beta_\nu z) q_\nu) + 2 z \left( r - \sum_{\nu=1}^n (\alpha_\nu p_\nu + \beta_\nu q_\nu) \right) + \cdots \\
\range{i, \kappa = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
\textit{or $n(2n + 3)$ such transformations of the form}
\hypertarget{lie-tg-II-en-Kap-25-Eq-III}{}
\begin{equation}\tag{III}
\left\{
\begin{gathered}
x_i q_\kappa + x_\kappa q_i + \cdots, \quad x_i p_\kappa - y_\kappa q_i + \cdots, \quad y_i p_\kappa + y_\kappa p_i + \cdots \\
z p_i + \cdots, \quad z q_i + \cdots \\
\range{i, \kappa = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
\textit{or, finally, $(n + 1)(2n + 1)$ such transformations of the form}
\hypertarget{lie-tg-II-en-Kap-25-Eq-IV}{}
\begin{equation}\tag{IV}
\left\{
\begin{gathered}
x_i q_\kappa + x_\kappa q_i + \cdots, \quad x_i p_\kappa - y_\kappa q_i + \cdots, \quad y_i p_\kappa + y_\kappa p_i + \cdots \\
z p_i + \cdots, \quad z q_i + \cdot\cdot. \\
\sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \cdots \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
\textit{In each of these three cases the group contains only those} \Folio{476}{Chapter 25}{lie-II-later}{\PrintNumber{476}{476}} \textit{infinitesimal transformations of first order whose terms of first order can be linearly deduced from the terms of first order of the transformations listed in the case in question.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{115}

From what we have developed so far, we can say the following about the groups we seek:

\textit{First.} In the neighbourhood of $x_i = y_i = z = 0$, each of the groups we seek contains exactly $2n + 1$ independent infinitesimal transformations of zeroth order of the form
\begin{gather}
p_i + \cdots, \quad q_i + \cdots, \quad r + \cdots \tag{11} \\
\range{i = 1 \cdots n}. \notag
\end{gather}

\textit{Second.} As for the infinitesimal transformations in such a group that are of first order in the $x_i, y_i, z$, four different cases must be distinguished. The group can contain either $n(2n + 1)$ or $n(2n + 1) + 1$ or $n(2n + 3)$ or, finally, $(n + 1)(2n + 1)$ independent infinitesimal transformations of first order out of which no infinitesimal transformation of second or higher order can be linearly deduced. The infinitesimal transformations of first order in these cases have the forms \hyperlink{lie-tg-II-en-Kap-25-Eq-I}{(I)}, \hyperlink{lie-tg-II-en-Kap-25-Eq-II}{(II)}, \hyperlink{lie-tg-II-en-Kap-25-Eq-III}{(III)}, \hyperlink{lie-tg-II-en-Kap-25-Eq-IV}{(IV)}, in that order.

The question now is what kinds of infinitesimal transformations of second and higher order can occur in our groups.

To make this question easier to answer, let us take advantage of the fact that we are looking for groups of contact transformations. All the infinitesimal transformations that occur are therefore infinitesimal contact transformations and, as such, are completely determined by their characteristic functions. From now on we will accordingly consider the characteristic functions rather than the infinitesimal transformations in our groups to which they correspond.

We begin by going through, one by one, the infinitesimal contact transformations that are of zeroth or first order in the $x_i, y_i, z$, and for each such transformation $Bf$ we write down the series expansion of its characteristic function $W$. With the help of Table \hyperlink{lie-tg-II-en-Kap-25-Eq-5}{(5)}, \hyperlink{lie-tg-II-en-S-465}{p.~465}, this presents no difficulty at all. We thus get the following new table: \Folio{477}{Chapter 25}{lie-II-later}{\PrintNumber{477}{477}}

\hypertarget{lie-tg-II-en-Kap-25-Eq-14}{}
\begin{center}
\tablenumber{14}
\begin{tabular}{|c|c|}
\hline
$Bf$ & $W$ \\
\hline\hline
$r + \cdots$ & $- 1 + \cdots$ \\
$p_i + \cdots$ & $y_i + \mu_i z + \cdots$ \\
$q_i + \cdots$ & $- x_i - \lambda_i z + \cdots$ \\
$x_i q_\kappa + x_\kappa q_i + \cdots$ & $- x_i x_\kappa - \lambda_{i\kappa} z^2 + \cdots$ \\
$x_i p_\kappa - y_\kappa q_i + \cdots$ & $x_i y_\kappa + \mu_{i\kappa} z^2 + \cdots$ \\
$y_i p_\kappa + y_\kappa p_i + \cdots$ & $y_i y_\kappa + \nu_{i\kappa} z^2 + \cdots$ \\
$\displaystyle \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \cdots$ & $- 2 z + \cdots$ \\
$z p_i + \cdots$ & $y_i z + \sigma_i z^2 + \cdots$ \\
$z q_i + \cdots$ & $- x_i z - \tau_i z^2 + \cdots$ \\
\hline
\end{tabular}~.
\end{center}
Here the $\lambda_i,\allowbreak{} \mu_i,\allowbreak{} \lambda_{i\kappa},\allowbreak{} \mu_{i\kappa},\allowbreak{} \nu_{i\kappa},\allowbreak{} \sigma_i,\allowbreak{} \tau_i$ are certain constants that remain undetermined, and throughout, the left out terms are of higher order in the $x_i, y_i, z$ than those written down.

Clearly, Table \hyperlink{lie-tg-II-en-Kap-25-Eq-14}{(14)} also works in reverse in general: for every characteristic function $W$ whose series expansion in the $x_i, y_i, z$ begins with terms of order zero, one, or two, it gives the terms of lowest order in the expansion of the corresponding infinitesimal contact transformation $Bf$. The only exceptions are the characteristic functions of the form $1 + \cdots,\allowbreak{} \; z + \cdots,\allowbreak{} \; z^2 + \cdots$. For to $1 + \cdots$ there corresponds an infinitesimal transformation of zeroth order of the form
\[
- r + \sum_{i=1}^n \alpha'_i p_i + \sum_{i=1}^n \beta'_i q_i + \cdots,
\]
and to $- 2 z + \cdots$ an infinitesimal transformation of first order of the form
\begin{gather*}
\sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \sum_{i,\,\kappa}^{1 \cdots n} \{ \alpha'_{i\kappa} (x_i q_\kappa + x_\kappa q_i) + \\
+ \beta'_{i\kappa} (x_i p_\kappa - y_\kappa q_i) + \gamma'_{i\kappa} (y_i p_\kappa + y_\kappa p_i) \} + \\
+ \sum_{i=1}^n (\delta'_i \cdot z p_i + \varepsilon'_i \cdot z q_i) + \cdots;
\end{gather*}
here the constants $\alpha'_i,\allowbreak{} \beta'_i,\allowbreak{} \alpha'_{i\kappa},\allowbreak{} \beta'_{i\kappa},\allowbreak{} \gamma'_{i\kappa},\allowbreak{} \delta'_i,\allowbreak{} \varepsilon'_i$ remain undetermined. To $z^2 + \cdots$, on the other hand, there corresponds an infinitesimal contact transformation of second order in the $x_i, y_i, z$.

\leavevmode \Folio{478}{Chapter 25}{lie-II-later}{\PrintNumber{478}{478}} Let us now apply these observations to the groups we seek. We will take up separately each of the four cases to be distinguished according to the four possible forms of the infinitesimal transformations of first order.

\textit{First case.} Every group in this case contains $2n + 1$ infinitesimal transformations of zeroth order of form \hyperlink{lie-tg-II-en-Kap-25-Eq-11}{(11)} and $n(2n + 1)$ of first order of form \hyperlink{lie-tg-II-en-Kap-25-Eq-I}{(I)}. To these infinitesimal transformations correspond the following characteristic functions:
\hypertarget{lie-tg-II-en-Kap-25-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \lambda_i z + \cdots, \quad y_i + \mu_i z + \cdots \\
(x_i + \alpha_i z)(x_\kappa + \alpha_\kappa z) + \lambda_{i\kappa} z^2 + \cdots, \quad (y_i + \beta_i z)(y_\kappa + \beta_\kappa z) + \nu_{i\kappa} z^2 + \cdots \\
(x_i + \alpha_i z)(y_\kappa + \beta_\kappa z) + \mu_{i\kappa} z^2 + \cdots \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
The observations we have just made show, moreover, that the group cannot contain a characteristic function of the form $z + \cdots$, and that it can no more contain one of the form
\[
\sum_{i=1}^n (\delta_i \cdot x_i z + \varepsilon_i \cdot y_i z) + \vartheta z^2 + \cdots
\]
in which the constants $\delta_1, \dots, \delta_n,\allowbreak{} \varepsilon_1, \dots, \varepsilon_n$ do not all vanish. Apart from those of form \hyperlink{lie-tg-II-en-Kap-25-Eq-15}{(15)}, then, the group contains no characteristic function whose series expansion begins with terms of order zero, one, or two. Only the presence or absence of a characteristic function of the form $z^2 + \cdots$ remains undecided for the time being.

If we combine the characteristic functions in the second and third lines of \hyperlink{lie-tg-II-en-Kap-25-Eq-15}{(15)} in pairs, we get, by \hyperlink{lie-tg-II-en-S-463}{p.~463} f., $n(2n + 1)$ functions of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
(x_i + \alpha_i z)(x_\kappa + \alpha_\kappa z) + \cdots, \quad (y_i + \beta_i z)(y_\kappa + \beta_\kappa z) + \cdots \\
(x_i + \alpha_i z)(y_\kappa + \beta_\kappa z) + \cdots,
\end{gathered}
\right. \Sic{2-K134} \end{equation}
which of course must also be contained in the group. Consequently we can set the $\lambda_{i\kappa},\allowbreak{} \mu_{i\kappa},\allowbreak{} \nu_{i\kappa}$ all equal to zero without loss of generality. To determine the $\lambda_i, \mu_i$, we combine
\[
x_i + \lambda_i z + \cdots, \quad y_i + \mu_i z + \cdots
\]
with the functions \hyperlink{lie-tg-II-en-Kap-25-Eq-16}{(16)} and find the characteristic functions
\[
x_i + \alpha_i z + \cdots, \quad y_i + \beta_i z + \cdots.
\]
But a characteristic function of the form $z + \cdots$ does not occur, so we conclude that $\lambda_i = \alpha_i$ and $\mu_i = \beta_i$.

\leavevmode \Folio{479}{Chapter 25}{lie-II-later}{\PrintNumber{479}{479}} In the first case, then, the characteristic functions of the infinitesimal transformations of order zero and one that occur have the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-Ip}{}
\begin{equation}\tag{I$'$}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \alpha_i z + \cdots, \quad y_i + \beta_i z + \cdots \\
(x_i + \alpha_i z)(x_\kappa + \alpha_\kappa z) + \cdots, \quad (y_i + \beta_i z)(y_\kappa + \beta_\kappa z) + \cdots \\
(x_i + \alpha_i z)(y_\kappa + \beta_\kappa z) + \cdots \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
None of the groups in question contains a characteristic function of the form $z + \cdots$. If a characteristic function were to occur whose series expansion begins with terms of second order and whose terms of lowest order cannot be linearly deduced from
\begin{gather*}
(x_i + \alpha_i z)(x_\kappa + \alpha_\kappa z), \quad (x_i + \alpha_i z)(y_\kappa + \beta_\kappa z), \quad (y_i + \beta_i z)(y_\kappa + \beta_\kappa z) \\
\range{i, \kappa = 1 \cdots n},
\end{gather*}
it would necessarily have to be possible to bring it to the form $z^2 + \cdots$.

In the \textit{second case} we see in exactly the same way that the infinitesimal transformations of order zero and one in the groups belonging to this case have the characteristic functions
\hypertarget{lie-tg-II-en-Kap-25-Eq-IIp}{}
\begin{equation}\tag{II$'$}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \alpha_i z + \cdots, \quad y_i + \beta_i z + \cdots, \quad z + \cdots \\
(x_i + \alpha_i z)(x_\kappa + \alpha_\kappa z) + \cdots, \quad (y_i + \beta_i z)(y_\kappa + \beta_\kappa z) + \cdots \\
(x_i + \alpha_i z)(y_\kappa + \beta_\kappa z) + \cdots \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Of the characteristic functions whose series expansions begin with other terms of second order, the only one that could be added is $z^2 + \cdots$.

In the \textit{third case} we find the characteristic functions
\begin{gather*}
1 + \cdots, \quad x_i + \lambda_i z + \cdots, \quad y_i + \mu_i z + \cdots \\
x_i x_\kappa + \lambda_{i\kappa} z^2 + \cdots, \quad x_i y_\kappa + \mu_{i\kappa} z^2 + \cdots, \quad y_i y_\kappa + \nu_{i\kappa} z^2 + \cdots \\
z x_i + \sigma_i z^2 + \cdots, \quad z y_i + \tau_i z^2 + \cdots \\
\range{i, \kappa = 1 \cdots n};
\end{gather*}
a function of the form $z + \cdots$ cannot occur. Yet if we combine the two characteristic functions $y_i + \mu_i z + \cdots$\Sic{2-K135} and $z x_i + \sigma_i z^2 + \cdots$, we get the function $z + \cdots$ after all. We have reached a contradiction, \textit{so there can be no groups of contact transformations at all that belong to the third case.}

Finally, in the \textit{fourth case}, the characteristic functions of the infinitesimal transformations of order zero and one that occur have the form \Folio{480}{Chapter 25}{lie-II-later}{\PrintNumber{480}{480}}
\begin{gather*}
1 + \cdots, \quad x_i + \lambda_i z + \cdots, \quad y_i + \mu_i z + \cdots, \quad z + \cdots \\
x_i x_\kappa + \lambda_{i\kappa} z^2 + \cdots, \quad x_i y_\kappa + \mu_{i\kappa} z^2 + \cdots, \quad y_i y_\kappa + \nu_{i\kappa} z^2 + \cdots \\
z x_i + \sigma_i z^2 + \cdots, \quad z y_i + \tau_i z^2 + \cdots \\
\range{i, \kappa = 1 \cdots n}.
\end{gather*}
Here, by combining the functions
\[
x_i + \lambda_i z + \cdots, \quad y_i + \mu_i z + \cdots, \quad z x_i + \sigma_i z^2 + \cdots, \quad z y_i + \tau_i z^2 + \cdots
\]
with $x_i y_i + \mu_{ii} z^2 + \cdots$, we see at once that we can set all the $\lambda_i,\allowbreak{} \mu_i,\allowbreak{} \sigma_i,\allowbreak{} \tau_i$ equal to zero. That we can also set the $\lambda_{i\kappa},\allowbreak{} \mu_{i\kappa},\allowbreak{} \nu_{i\kappa}$ equal to zero follows in the same way as on \hyperlink{lie-tg-II-en-S-478}{p.~478}. But now we find
\[
\{y_i z + \cdots, \quad x_i z + \cdots\} = z^2 + \cdots,
\]
so the following characteristic functions occur in the groups in this case:
\hypertarget{lie-tg-II-en-Kap-25-Eq-IVp}{}
\begin{equation}\tag{IV$'$}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \cdots, \quad y_i + \cdots, \quad z + \cdots \\
x_i x_\kappa + \cdots, \quad x_i y_\kappa + \cdots, \quad y_i y_\kappa + \cdots \\
z x_i + \cdots, \quad z y_i + \cdots, \quad z^2 + \cdots \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Apart from $z^2 + \cdots$, these are the characteristic functions of all the infinitesimal transformations of order zero and one that are present.

Three cases, then, remain to be distinguished, and in each of them we know the initial terms of all the characteristic functions that occur whose series expansions begin with terms of order zero, one, or two. There is one exception, however: whether the function $z^2 + \cdots$ occurs in the first two cases is still uncertain, whereas in the last case it certainly occurs.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{116}

In each of our three cases it is possible that still other characteristic functions may be added to those already present: besides $z^2 + \cdots$, there might also be functions whose series expansions begin with terms of third or higher order. But since we are dealing with finite continuous groups, by Vol.~I, Theorem~29, p.~192, for each of the groups we seek there must be a finite positive integer $s' \geqslant 1$ such that the group does contain infinitesimal transformations of order $s'$ or lower in the $x_i, y_i, z$, but none \Folio{481}{Chapter 25}{lie-II-later}{\PrintNumber{481}{481}} of order $(s' + 1)$ or higher. It follows at once that for each of the groups we seek there is a finite positive integer $s \geqslant 2$\Sic{2-K136} such that the group does contain characteristic functions whose series expansions begin with terms of order $s$ or lower, but none whose initial terms are of order $(s + 1)$ or higher in the $x, y, z$. The number $s$ is then obviously equal either to $s'$ or to $s' + 1$.

To determine the initial terms of any further characteristic functions, we now start from the fact that characteristic functions of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{gathered}
1 + \cdots \\
(x_i + \alpha_i z)(x_\kappa + \alpha_\kappa z) + \cdots, \quad (y_i + \beta_i z)(y_\kappa + \beta_\kappa z) + \cdots \\
(x_i + \alpha_i z)(y_\kappa + \beta_\kappa z) + \cdots \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
occur in each of the three cases we are about to discuss. Let $G$ be any group belonging to one of the three cases. If $s$ is the integer just defined for $G$, let
\hypertarget{lie-tg-II-en-Kap-25-Eq-18}{}
\begin{equation}\tag{18}
\psi^{(s)}(x_1, \dots, x_n, y_1, \dots, y_n, z) + \cdots
\end{equation}
be a characteristic function occurring in $G$ whose series expansion begins with terms of order $s$. Here $\psi^{(s)}$ denotes an entire homogeneous function of degree $s$ in its arguments, and the left out terms are of order $(s + 1)$ and higher.

For brevity we set
\begin{gather*}
x_i + \alpha_i z = x_i', \quad y_i + \beta_i z = y_i' \\
\range{i = 1 \cdots n},
\end{gather*}
so that the characteristic functions \hyperlink{lie-tg-II-en-Kap-25-Eq-17}{(17)} take the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-17p}{}
\begin{gather}
1 + \cdots, \quad x_i' x_\kappa' + \cdots, \quad x_i' y_\kappa' + \cdots, \quad y_i' y_\kappa' + \cdots \tag{17$'$} \\
\range{i, \kappa = 1 \cdots n} \notag,
\end{gather}
while $\psi^{(s)} + \cdots$ takes, say, the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-18p}{}
\begin{equation}\tag{18$'$}
\bar{\psi}^{(s)}(x_1', \dots, x_n', y_1', \dots, y_n', z) + \cdots.
\end{equation}

Introducing the $x', y'$ in place of the $x, y$ makes practically no difference to the calculation with characteristic functions. For if we have two characteristic functions
\[
F^{(\lambda)}(x, y, z) + \cdots, \quad F^{(\mu)}(x, y, z) + \cdots
\]
whose terms of lowest order, $F^{(\lambda)}$ and $F^{(\mu)}$, are of \Folio{482}{Chapter 25}{lie-II-later}{\PrintNumber{482}{482}} orders $\lambda$ and $\mu$, respectively, and we combine these two functions, we get, by \hyperlink{lie-tg-II-en-S-463}{p.~463} f., a characteristic function whose term of lowest order is of order $\lambda + \mu - 2$ and has the form
\[
\sum_{i=1}^n \left(\frac{\partial F^{(\lambda)}}{\partial y_i} \frac{\partial F^{(\mu)}}{\partial x_i} - \frac{\partial F^{(\lambda)}}{\partial x_i} \frac{\partial F^{(\mu)}}{\partial y_i}\right).
\]
But in $x_1', \dots, x_n',\allowbreak{} y_1', \dots, y_n',\allowbreak{} z$ this term of lowest order is written in just the same way, for it takes the form
\[
\sum_{i=1}^n \left(\frac{\partial F^{(\lambda)}}{\partial y_i'} \frac{\partial F^{(\mu)}}{\partial x_i'} - \frac{\partial F^{(\lambda)}}{\partial x_i'} \frac{\partial F^{(\mu)}}{\partial y_i'}\right).
\]
This is the form we will chiefly use in what follows.

Suppose, \textit{first}, that $\bar{\psi}^{(s)}(x',\allowbreak{} y',\allowbreak{} z)$ is not entirely independent of $x_1', \dots, x_n',\allowbreak{} y_1', \dots, y_n'$. We begin by getting rid of all the $y_i'$ by combining the function \hyperlink{lie-tg-II-en-Kap-25-Eq-18p}{$(18')$} sufficiently often with certain of the functions
\[
x_1^{\prime 2} + \cdots, \dots, x_n^{\prime 2} + \cdots.
\]
In this way we find a characteristic function belonging to the group $G$ of the form
\[
\chi^{(s)}(x_1', \dots, x_n', z) + \cdots,
\]
where $\chi^{(s)}$ is again an entire homogeneous function in its arguments and, by our assumption, neither vanishes identically nor is independent of all the $x_i'$. To remove all the $x_i'$ still present except for $x_1'$, we combine sufficiently often with suitable members of the functions
\[
x_1' y_\kappa' + \cdots \range{\kappa = 2 \cdots n}
\]
and so arrive at a characteristic function
\[
\omega^{(s)}(x_1', z) + \cdots,
\]
where $\omega^{(s)}$ is again homogeneous of degree $s$ and is sure to contain $x_1'$. If the highest power of $x_1'$ occurring in $\omega^{(s)}$ has exponent $m$, where $0 < m \leqslant s$, we combine the function $\omega^{(s)} + \cdots$ $m$ times in succession with $y_1^{\prime 2} + \cdots$ and thus find the characteristic function
\hypertarget{lie-tg-II-en-Kap-25-Eq-19}{}
\begin{equation}\tag{19}
y_1^{\prime m} \cdot z^{s-m} + \cdots,
\end{equation}
which of course is also contained in $G$. Combining with $x_1^{\prime 2} + \cdots$ just as many times now gives
\[
x_1^{\prime m} \cdot z^{s-m} + \cdots,
\]
\Folio{483}{Chapter 25}{lie-II-later}{\PrintNumber{483}{483}} and finally this characteristic function, combined with \hyperlink{lie-tg-II-en-Kap-25-Eq-19}{(19)}, gives
\[
x_1^{\prime m-1} \cdot y_1^{\prime m-1} \cdot z^{2s-2m} + \cdots,
\]
a function, then, whose series expansion begins with a term of order $(2s - 2)$. Here we must have $2s - 2 \leqslant s$, or, since $s > 1$, $s = 2$. The characteristic function \hyperlink{lie-tg-II-en-Kap-25-Eq-18p}{$(18')$} assumed above therefore begins with terms of second order that do not depend on $z$ alone. But we already know what characteristic functions of this kind can occur in $G$.

Suppose, \textit{second}\,---\,there is no third possibility\,---\,that $\overline{\psi}^{(s)}$ is independent of $x'_1, \dots, x'_n$, $y'_1, \dots, y'_n$, so that the characteristic function \hyperlink{lie-tg-II-en-Kap-25-Eq-18}{(18)} has the form
\[
z^s + \cdots.
\]
In this case we combine $z^s + \cdots$ with $1 + \cdots$ and find, by \hyperlink{lie-tg-II-en-S-464}{p.~464}, the function
\[
z^{s-1} + \cdots,
\]
which in turn, when combined with $z^s + \cdots$, gives the function
\[
z^{2s-2} + \cdots.
\]
Thus we must have $2s - 2 \leqslant s$, or $s = 2$. From this we conclude:

\textit{At most $z^2 + \cdots$ can be added to the characteristic functions already known, and in any event this occurs only if $z + \cdots$ occurs as well.}

Let us now consider the three cases one by one.

\textit{First case.} Since $z + \cdots$ does not occur, only the known functions \hyperlink{lie-tg-II-en-Kap-25-Eq-Ip}{(I$'$)} occur (see \hyperlink{lie-tg-II-en-S-479}{p.~479}).

\textit{Second case.} If, for brevity, we set
\[
x_i + \alpha_i z = x'_i, \quad y_i + \beta_i z = y'_i \range{i = 1 \cdots n},
\]
then every group $G$ in this case contains the following infinitesimal transformations of order zero and one in the $x', y', z$:
\hypertarget{lie-tg-II-en-Kap-25-Eq-IIpp}{}
\begin{equation}\tag{II$''$}
\left\{
\begin{gathered}
p'_i + \cdots, \quad q'_i + \cdots, \quad r + \cdots \\
x'_i q'_\kappa + x'_\kappa q'_i + \cdots, \quad x'_i p'_\kappa - y'_\kappa q'_i + \cdots, \quad y'_i p'_\kappa + y'_\kappa p'_i + \cdots \\
\sum_{\nu=1}^n (x'_\nu p'_\nu + y'_\nu q'_\nu) + 2 z r + \cdots \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
If, besides the characteristic functions \hyperlink{lie-tg-II-en-Kap-25-Eq-IIp}{(II$'$)} already known from \hyperlink{lie-tg-II-en-S-479}{p.~479}, $z^2 + \cdots$ also occurred, then $G$ would contain an infinitesimal transformation of second order: \Folio{484}{Chapter 25}{lie-II-later}{\PrintNumber{484}{484}}
\[
\sum_{i=1}^n (\xi_i^{(2)} p'_i + \eta_i^{(2)} q'_i) + z^2 r + \cdots,
\]
where the $\xi_i^{(2)}$, $\eta_i^{(2)}$ are entire homogeneous functions of degree two in $x'_1, \dots, x'_n$, $y'_1, \dots, y'_n$, $z$. Now if $z$ occurred in any one of the $2n$ functions $\xi_i^{(2)}$, $\eta_i^{(2)}$, then by combining with one of the transformations $p'_i + \cdots$, $q'_i + \cdots$, $r + \cdots$, we would get a transformation
\begin{gather*}
\sum_{i,\,\kappa}^{1 \cdots n} (\lambda_{i\kappa} x'_i p'_\kappa + \mu_{i\kappa} x'_i q'_\kappa + \nu_{i\kappa} y'_i p'_\kappa + \rho_{i\kappa} y'_i q'_\kappa) + \\
+ \sum_{i=1}^n (a_i z p'_i + b_i z q'_i) + 2 \varepsilon z r + \cdots
\end{gather*}
in which the $a_i$ and $b_i$ did not all vanish. But such a transformation is ruled out, since all the infinitesimal transformations of first order occurring in $G$ can be linearly deduced from the transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-IIpp}{(II$''$)} on \hyperlink{lie-tg-II-en-S-483}{p.~483} (at least as far as the terms of first order are concerned). If, on the other hand, the $\xi_i^{(2)}$, $\eta_i^{(2)}$ were all independent of $z$, then by combining with $r + \cdots$ we would get the transformation $z r + \cdots$, which likewise does not occur. Consequently $G$ cannot contain the characteristic function $z^2 + \cdots$, but only the functions \hyperlink{lie-tg-II-en-Kap-25-Eq-IIp}{(II$'$)} given on \hyperlink{lie-tg-II-en-S-479}{p.~479}.

\textit{Last case.} Every group $G$ in this case contains the characteristic functions
\begin{equation}\tag{IV$'$}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \cdots, \quad y_i + \cdots, \quad z + \cdots \\
x_i x_\kappa + \cdots, \quad x_i y_\kappa + \cdots, \quad y_i y_\kappa + \cdots \\
z x_i + \cdots, \quad z y_i + \cdots, \quad z^2 + \cdots \\
\range{i, \kappa = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
and no others. Now to the function $z^2 + \cdots$ there corresponds an infinitesimal transformation of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-20}{}
\begin{equation}\tag{20}
\sum_{i=1}^n (\xi_i^{(2)} p_i + \eta_i^{(2)} q_i) + z^2 r + \cdots,
\end{equation}
obviously the only infinitesimal transformation of second order occurring in $G$, whereas no transformations of third order occur at all. By $\xi_i^{(2)}$, $\eta_i^{(2)}$ we of course mean entire homogeneous functions of second degree in $x_1, \dots, x_n$, $y_1, \dots, y_n$, $z$.

If we combine the infinitesimal transformation \hyperlink{lie-tg-II-en-Kap-25-Eq-20}{(20)} with
\[
z p_\nu + \cdots, \quad y_\nu p_\nu + \cdots,
\]
we get infinitesimal transformations of the form \Folio{485}{Chapter 25}{lie-II-later}{\PrintNumber{485}{485}}
\hypertarget{lie-tg-II-en-Kap-25-Eq-21}{}
\begin{equation}\tag{21}
\left\{
\begin{gathered}
\sum_{i=1}^n z \frac{\partial \xi_i^{(2)}}{\partial x_\nu} p_i + \sum_{i=1}^n z \frac{\partial \eta_i^{(2)}}{\partial x_\nu} q_i - z^2 p_\nu + \cdots \\
\sum_{i=1}^n y_\nu \frac{\partial \xi_i^{(2)}}{\partial x_\nu} p_i + \sum_{i=1}^n y_\nu \frac{\partial \eta_i^{(2)}}{\partial x_\nu} q_i - \eta_\nu^{(2)} p_\nu + \cdots \\
\range{\nu = 1 \cdots n},
\end{gathered}
\right. \Sic{2-K138} \end{equation}
where the left out terms are of higher than second order. Now $G$ contains only one infinitesimal transformation of second order, namely \hyperlink{lie-tg-II-en-Kap-25-Eq-20}{(20)}, but the transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-21}{(21)}, which are also of second order, are not of form \hyperlink{lie-tg-II-en-Kap-25-Eq-20}{(20)}, so they must vanish identically. In particular, then, all terms of second order in \hyperlink{lie-tg-II-en-Kap-25-Eq-21}{(21)} must vanish too. If we set the terms of second order multiplying $p_\nu$ equal to zero, we get
\[
\frac{\partial \xi_\nu^{(2)}}{\partial x_\nu} = z, \quad y_\nu \frac{\partial \xi_\nu^{(2)}}{\partial x_\nu} = \eta_\nu^{(2)},
\]
and hence $\eta_\nu^{(2)} = y_\nu z$. Likewise, of course, $\xi_\nu^{(2)} = x_\nu z$, so that the infinitesimal transformation of second order \hyperlink{lie-tg-II-en-Kap-25-Eq-20}{(20)} takes the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-20p}{}
\begin{equation}\tag{20$'$}
\sum_{\nu=1}^n z (x_\nu p_\nu + y_\nu q_\nu) + z^2 r + \cdots.
\end{equation}

We now know, for all the groups we seek, the terms of lowest order in the characteristic functions and in the infinitesimal transformations that occur. In particular, we can already see how many parameters the groups we seek can have. For example, every group belonging to the first case contains exactly
\[
2n + 1 + n(2n + 1) = (n + 1)(2n + 1)
\]
independent infinitesimal transformations and therefore has
\[
(n + 1)(2n + 1)
\]
parameters. Every group belonging to the second case has
\[
\bigl((n + 1)(2n + 1) + 1\bigr)
\]
parameters. In the last case, finally, we find groups with
\[
(n + 2)(2n + 1) + 1 = (n + 1)(2n + 3)
\]
parameters.

It remains to set out the relations that hold between the infinitesimal transformations of the groups we seek, and then to determine the groups themselves.

\par\Needspace{5\baselineskip}
\Folio{486}{Chapter 25}{lie-II-later}{\PrintNumber{486}{486}}

\LiePar{lie-tg-II-en}{117}

\begin{center}
\textbf{First case.}
\end{center}

Here we are to determine all $(n + 1)(2n + 1)$-term groups of contact transformations that, in the neighbourhood of the system of values $x_i = y_i = z = 0$ in general position, contain $2n + 1$ infinitesimal transformations of zeroth order of form \hyperlink{lie-tg-II-en-Kap-25-Eq-11}{(11)} (see \hyperlink{lie-tg-II-en-S-470}{p.~470}) and $n(2n + 1)$ transformations of first order\Sic{2-K139} of form \hyperlink{lie-tg-II-en-Kap-25-Eq-I}{(I)} (see \hyperlink{lie-tg-II-en-S-473}{p.~473}).

It is convenient to introduce symbols for the infinitesimal transformations of the groups we seek that recall the initial terms of the corresponding characteristic functions
\begin{equation}\tag{I$'$}
\left\{
\begin{gathered}
1 + \cdots, \quad x_i + \alpha_i z + \cdots, \quad y_i + \beta_i z + \cdots \\
(x_i + \alpha_i z)(x_\kappa + \alpha_\kappa z) + \cdots, \quad (y_i + \beta_i z)(y_\kappa + \beta_\kappa z) + \cdots \\
(x_i + \alpha_i z)(y_\kappa + \beta_\kappa z) + \cdots \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
We therefore set
\hypertarget{lie-tg-II-en-Kap-25-Eq-22}{}
\begin{equation}\tag{22}
\left\{
\begin{gathered}
- r + \cdots = N, \quad - q_i + \cdots = X_i, \quad p_i + \cdots = Y_i \\
- (x_i + \alpha_i z) q_\kappa - (x_\kappa + \alpha_\kappa z) q_i + \cdots = X_{i\kappa} \\
(x_i + \alpha_i z) p_\kappa - (y_\kappa + \beta_\kappa z) q_i + \cdots = T_{i\kappa} \\
(y_i + \beta_i z) p_\kappa + (y_\kappa + \beta_\kappa z) p_i + \cdots = Y_{i\kappa} \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Besides being short, these symbols have the advantage of being very easy to remember.

Of course, we could also take $N$, $X_i$, $Y_i$, $X_{i\kappa}$, $T_{i\kappa}$, $Y_{i\kappa}$ as symbols for the characteristic functions \hyperlink{lie-tg-II-en-Kap-25-Eq-Ip}{(I$'$)} and work directly with these functions, but then we would have to use the sign $\{\quad\}$ in place of the sign $(\quad)$ throughout what follows. As for the sign $(\quad)$, see the remark on \hyperlink{lie-tg-II-en-S-406}{p.~406}.

If, as usual, we stipulate that $\varepsilon_{i\kappa}$ is to vanish when $i$ differs from $\kappa$, but that $\varepsilon_{ii}$ is to have the value $1$, we can write the relations between the infinitesimal transformations $X_{i\kappa}$, $T_{i\kappa}$, $Y_{i\kappa}$ as follows:
\hypertarget{lie-tg-II-en-Kap-25-Eq-23}{}
\begin{equation}\tag{23}
\left\{
\begin{gathered}
{}[X_{i\kappa}, X_{\nu\pi}] = 0, \quad [T_{i\kappa}, T_{\nu\pi}] = \varepsilon_{\kappa\nu} T_{i\pi} - \varepsilon_{\pi i} T_{\nu\kappa}, \quad [Y_{i\kappa}, Y_{\nu\pi}] = 0 \\
{}[T_{\nu\pi}, X_{i\kappa}] = \varepsilon_{\pi i} X_{\nu\kappa} + \varepsilon_{\pi\kappa} X_{\nu i}, \quad [Y_{i\kappa}, T_{\nu\pi}] = \varepsilon_{i\nu} Y_{\kappa\pi} + \varepsilon_{\kappa\nu} Y_{i\pi} \\
{}[Y_{\nu\pi}, X_{i\kappa}] = \varepsilon_{\nu i} T_{\kappa\pi} + \varepsilon_{\nu\kappa} T_{i\pi} + \varepsilon_{\pi i} T_{\kappa\nu} + \varepsilon_{\pi\kappa} T_{i\nu} \\
\range{i, \kappa, \nu, \pi = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
We should point out in particular that when $T_{ii}$ is combined with any $X_{\nu\pi}$, $T_{\nu\pi}$, $Y_{\nu\pi}$ in which one of the two indices has \Folio{487}{Chapter 25}{lie-II-later}{\PrintNumber{487}{487}} the value $i$, it reproduces it with one of the five factors $0, +1, -1, +2, -2$. We also draw attention to the formulas
\hypertarget{lie-tg-II-en-Kap-25-Eq-24}{}
\begin{equation}\tag{24}
\left\{
\begin{gathered}
\left[ X_{i\kappa},\; \sum_{\nu=1}^n T_{\nu\nu} \right] = - 2 X_{i\kappa}, \quad \left[ Y_{i\kappa},\; \sum_{\nu=1}^n T_{\nu\nu} \right] = 2 Y_{i\kappa} \\
\left[ T_{i\kappa},\; \sum_{\nu=1}^n T_{\nu\nu} \right] = 0,
\end{gathered}
\right.
\end{equation}
which hold for all values of $i$ and $\kappa$.

Further, $X_1$ and $T_{11}$ satisfy an equation of the form
\[
[X_1, T_{11}] = - X_1 + \sum_{i,\,\kappa}^{1 \cdots n} (\mathfrak{a}_{i\kappa} X_{i\kappa} + \mathfrak{b}_{i\kappa} T_{i\kappa} + \mathfrak{c}_{i\kappa} Y_{i\kappa}).
\]
If, then, we take
\[
X_1 - \sum_{i,\,\kappa}^{2 \cdots n} (\mathfrak{a}_{i\kappa} X_{i\kappa} + \mathfrak{b}_{i\kappa} T_{i\kappa} + \mathfrak{c}_{i\kappa} Y_{i\kappa})
\]
as the new $X_1$, we get a relation of the simpler form
\[
[X_1, T_{11}] = - X_1 + \sum_{\kappa=1}^n (\mathfrak{a}_\kappa X_{1\kappa} + \mathfrak{b}_\kappa T_{1\kappa} + \mathfrak{c}_\kappa T_{\kappa 1} + \mathfrak{d}_\kappa Y_{1\kappa}).
\]
Moreover, the identity
\[
\bigl[[X_1, T_{11}],\, T_{ii}\bigr] - \bigl[[X_1, T_{ii}],\, T_{11}\bigr] = 0 \range{i > 1}
\]
shows, when we substitute the value of $[X_1, T_{11}]$, that $[X_1, T_{ii}]$ now also contains only terms with at least one index $1$. In particular, then, we have
\[
\left[ X_1,\; \sum_{i=1}^n T_{ii} \right] = - X_1 + \sum_{\kappa=1}^n (\mathfrak{a}'_\kappa X_{1\kappa} + \mathfrak{b}'_\kappa T_{1\kappa} + \mathfrak{c}'_\kappa T_{\kappa 1} + \mathfrak{d}'_\kappa Y_{1\kappa}).
\]

To normalize $X_1$ completely, we set
\[
X'_1 = X_1 + \sum_{j=1}^n (\lambda_j X_{1j} + \mu_j T_{1j} + \nu_j T_{j1} + \pi_j Y_{1j})
\]
and, taking \hyperlink{lie-tg-II-en-Kap-25-Eq-24}{(24)} into account, get
\begin{gather*}
\left[ X'_1,\; \sum_{i=1}^n T_{ii} \right] = - X'_1 + \sum_{\kappa=1}^n \{ (\mathfrak{a}'_\kappa - \lambda_\kappa) X_{1\kappa} + (\mathfrak{d}'_\kappa + 3 \pi_\kappa) Y_{1\kappa} \} + \\
+ (\mathfrak{b}'_1 + \mathfrak{c}'_1 + \mu_1 + \nu_1) T_{11} + \sum_{\kappa=2}^n \{ (\mathfrak{b}'_\kappa + \mu_\kappa) T_{1\kappa} + (\mathfrak{c}'_\kappa + \nu_\kappa) T_{\kappa 1} \}.
\end{gather*}
\Folio{488}{Chapter 25}{lie-II-later}{\PrintNumber{488}{488}} If, then, we choose the $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \pi$ suitably and again write $X_1$ for $X_1'$, we have the relation
\[
\left[X_1, \sum_{i=1}^n T_{ii}\right] = - X_1.
\]
Now for $\kappa \geqslant 1$ we form the identity
\[
\left[\left[X_1, \sum_{i=1}^n T_{ii}\right], T_{\kappa\kappa}\right] - \left[[X_1, T_{\kappa\kappa}], \sum_{i=1}^n T_{ii}\right] = 0,
\]
which immediately takes the form
\[
[X_1, T_{\kappa\kappa}] + \left[[X_1, T_{\kappa\kappa}], \sum_{i=1}^n T_{ii}\right] = 0.
\]
Since $[X_1, T_{\kappa\kappa}]$ has the form
\[
[X_1, T_{\kappa\kappa}] = - \varepsilon_{1\kappa} X_1 + \sum_{j=1}^n \{ \mathfrak{a}_j^\kappa X_{1j} + \mathfrak{b}_j^\kappa T_{1j} + \mathfrak{c}_j^\kappa T_{j1} + \mathfrak{d}_j^\kappa Y_{1j} \},
\]
we get
\[
\sum_{j=1}^n \{ - \mathfrak{a}_j^\kappa X_{1j} + \mathfrak{b}_j^\kappa T_{1j} + \mathfrak{c}_j^\kappa T_{j1} + 3 \mathfrak{d}_j^\kappa Y_{1j} \} = 0,
\]
from which it follows at once that
\[
\mathfrak{b}_1^\kappa + \mathfrak{c}_1^\kappa = 0, \quad \mathfrak{a}_j^\kappa = \mathfrak{d}_j^\kappa = 0, \quad \mathfrak{b}_j^\kappa = \mathfrak{c}_j^\kappa = 0 \range{j > 1}, \Sic{2-K140} \]
and hence that
\[
[X_1, T_{\kappa\kappa}] = - \varepsilon_{1\kappa} X_1.
\]

The identity
\[
\bigl[[X_1, X_{11}],\, T_{11}\bigr] + 3 [X_1, X_{11}] = 0
\]
shows at once that $[X_1, X_{11}]$ vanishes. Further, it follows from
\[
\bigl[[X_1, T_{11}],\, X_{\kappa\kappa}\bigr] - \bigl[[X_1, X_{\kappa\kappa}],\, T_{11}\bigr] = 0 \range{\kappa > 1}
\]
that $[X_1, X_{\kappa\kappa}]$ contains only terms with at least one index $1$. Since we also have
\[
\bigl[[X_1, X_{\kappa\kappa}],\, T_{\kappa\kappa}\bigr] + 2 [X_1, X_{\kappa\kappa}] = 0
\]
and since $T_{\kappa\kappa}$ does not reproduce any of the terms occurring in $[X_1, X_{\kappa\kappa}]$ with the factor $- 2$, we must have $[X_1, X_{\kappa\kappa}] = 0$.

If we normalize $X_2, \dots, X_n$ in the same way as $X_1$, we get the relations
\hypertarget{lie-tg-II-en-Kap-25-Eq-A}{}
\begin{gather}
{}[X_i, X_{\kappa\kappa}] = 0, \quad [X_i, T_{\kappa\kappa}] = - \varepsilon_{i\kappa} X_\kappa \tag{A} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}

We normalize $Y_i$ so that $[X_i, Y_{ii}] = - 2 Y_i$. Now for arbitrary $i$ and $\kappa$ we have \Folio{489}{Chapter 25}{lie-II-later}{\PrintNumber{489}{489}}
\begin{align*}
&\bigl[[X_i, Y_{ii}],\, T_{\kappa\kappa}\bigr] - 2 \varepsilon_{i\kappa} [X_i, Y_{ii}] + \varepsilon_{i\kappa} [X_i, Y_{ii}] = 0 \\
&\bigl[[X_i, Y_{ii}],\, X_{\kappa\kappa}\bigr] - 4 \varepsilon_{i\kappa} [X_i, T_{ii}] = 0,
\end{align*}
and so we find
\[
[Y_i, T_{\kappa\kappa}] = \varepsilon_{i\kappa} Y_i, \quad [Y_i, X_{\kappa\kappa}] = 2 \varepsilon_{i\kappa} X_i.
\]
The identity
\[
\bigl[[Y_i, Y_{\kappa\kappa}],\, T_{\kappa\kappa}\bigr] - 2 [Y_i, Y_{\kappa\kappa}] - \varepsilon_{i\kappa} [Y_i, Y_{\kappa\kappa}] = 0
\]
immediately gives $[Y_i, Y_{ii}] = 0$ when $i = \kappa$. If, on the other hand, $i \neq \kappa$, it shows only that $[Y_i, Y_{\kappa\kappa}]$ has the form $\lambda_{i\kappa} Y_{\kappa\kappa}$, but the identity
\[
\bigl[[Y_i, Y_{\kappa\kappa}],\, X_{\kappa\kappa}\bigr] - 4 [Y_i, T_{\kappa\kappa}] = 0
\]
proves that $\lambda_{i\kappa}$ vanishes as well. Finally, from
\[
\bigl[[Y_i, X_{ii}],\, Y_{\kappa\kappa}\bigr] + 4 \varepsilon_{i\kappa} [Y_i, T_{ii}] = 0
\]
we also get
\[
[X_i, Y_{\kappa\kappa}] = - 2 \varepsilon_{i\kappa} Y_i.
\]
Taken together, then, we have
\hypertarget{lie-tg-II-en-Kap-25-Eq-B}{}
\begin{gather}
\left\{\begin{gathered}
{}[X_i, X_{\kappa\kappa}] = 0, \quad [X_i, T_{\kappa\kappa}] = - \varepsilon_{i\kappa} X_\kappa, \quad [X_i, Y_{\kappa\kappa}] = - 2 \varepsilon_{i\kappa} Y_i \\
{}[Y_i, Y_{\kappa\kappa}] = 0, \quad [Y_i, T_{\kappa\kappa}] = \varepsilon_{i\kappa} Y_i, \quad [Y_i, X_{\kappa\kappa}] = 2 \varepsilon_{i\kappa} X_i
\end{gathered}\right. \tag{B} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}

For $i \neq \kappa$ we form the identities
\begin{align*}
&\left[[X_i, X_{i\kappa}], \sum_{\nu=1}^n T_{\nu\nu}\right] + 3 [X_i, X_{i\kappa}] = 0 \\
&\left[[X_i, T_{i\kappa}], \sum_{\nu=1}^n T_{\nu\nu}\right] + [X_i, T_{i\kappa}] = 0.
\end{align*}
Now $[X_i, X_{i\kappa}]$ and $[X_i, T_{i\kappa}]$, when $i$ differs from $\kappa$, both contain only terms of the form $X_{\mu\pi},\allowbreak{} T_{\mu\pi},\allowbreak{} Y_{\mu\pi}$ ${\scriptstyle (\mu,\allowbreak{} \pi = 1 \allowbreak{}\cdots n)}$, and $\sum T_{\nu\nu}$ reproduces each of these terms with one of the factors $- 2, 0, + 2$. We conclude that $[X_i, X_{i\kappa}]$ and $[X_i, T_{i\kappa}]$ vanish for $i \neq \kappa$. But by \hyperlink{lie-tg-II-en-Kap-25-Eq-B}{(B)}, $[X_i, X_{ii}] = 0$ and $[X_i, T_{ii}] = - X_i$, so in general we get
\hypertarget{lie-tg-II-en-Kap-25-Eq-C}{}
\begin{gather}
{}[X_i, X_{i\kappa}] = 0, \quad [X_i, T_{i\kappa}] = - \varepsilon_{i\kappa} X_i \tag{C} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}
In exactly the same way we find
\hypertarget{lie-tg-II-en-Kap-25-Eq-D}{}
\begin{gather}
{}[Y_i, Y_{i\kappa}] = 0, \quad [Y_i, T_{\kappa i}] = \varepsilon_{i\kappa} Y_i \tag{D} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}
On the other hand, for $i \neq \kappa$ we have
\[
[X_i, T_{\kappa i}] = - X_\kappa + \sum_{\nu,\,j}^{1 \cdots n} \{ \mathfrak{a}''_{\nu j} X_{\nu j} + \mathfrak{b}''_{\nu j} T_{\nu j} + \mathfrak{c}''_{\nu j} Y_{\nu j} \}.
\]
\Folio{490}{Chapter 25}{lie-II-later}{\PrintNumber{490}{490}} But in view of relations \hyperlink{lie-tg-II-en-Kap-25-Eq-24}{(24)}, the identity
\[
\left[[X_i, T_{\kappa i}], \sum_{\pi=1}^n T_{\pi\pi}\right] + [X_i, T_{\kappa i}] = 0
\]
shows that all the $\mathfrak{a}''$, $\mathfrak{b}''$, $\mathfrak{c}''$ vanish, so that $[X_i, T_{\kappa i}] = - X_\kappa$. Now the identity
\[
\bigl[[X_i, T_{\kappa i}],\, Y_{\kappa\kappa}\bigr] + 2 [X_i, Y_{i\kappa}] = 0 \range{i \neq \kappa}
\]
also gives $[X_i, Y_{i\kappa}] = - Y_\kappa$ ${\scriptstyle (i \neq \kappa)}$. Combining this with the relations
\[
[X_i, T_{ii}] = - X_i \quad \text{and} \quad [X_i, Y_{ii}] = - 2 Y_i
\]
in formulas \hyperlink{lie-tg-II-en-Kap-25-Eq-B}{(B)}, we get in general
\hypertarget{lie-tg-II-en-Kap-25-Eq-E}{}
\begin{gather}
{}[X_i, T_{\kappa i}] = - X_\kappa, \quad [X_i, Y_{i\kappa}] = - \varepsilon_{i\kappa} Y_i - Y_\kappa \tag{E} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}
In the same way we evidently have
\hypertarget{lie-tg-II-en-Kap-25-Eq-F}{}
\begin{gather}
{}[Y_i, T_{i\kappa}] = Y_\kappa, \quad [Y_i, X_{i\kappa}] = X_\kappa + \varepsilon_{i\kappa} X_i \tag{F} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}

Now let $i$, $\kappa$, and $j$ be three distinct indices. Then
\begin{align*}
&\left[[X_i, X_{\kappa j}], \sum_{\nu=1}^n T_{\nu\nu}\right] + 3 [X_i, X_{\kappa j}] = 0 \\
&\left[[X_i, T_{\kappa j}], \sum_{\nu=1}^n T_{\nu\nu}\right] + [X_i, T_{\kappa j}] = 0 \\
&\left[[X_i, Y_{\kappa j}], \sum_{\nu=1}^n T_{\nu\nu}\right] - [X_i, Y_{\kappa j}] = 0.
\end{align*}
Under our assumptions, $[X_i, X_{\kappa j}]$, $[X_i, T_{\kappa j}]$, $[X_i, Y_{\kappa j}]$ contain only terms of the form $X_{\mu\pi}$, $T_{\mu\pi}$, $Y_{\mu\pi}$, and each of these terms is reproduced by $\sum T_{\nu\nu}$ with one of the factors $- 2$, $0$, $+ 2$. Thus $[X_i, X_{\kappa j}]$, $[X_i, T_{\kappa j}]$, $[X_i, Y_{\kappa j}]$ all vanish. The same of course holds for $[Y_i, X_{\kappa j}]$, $[Y_i, T_{\kappa j}]$, $[Y_i, Y_{\kappa j}]$ when $i, \kappa, j$ are distinct.

Putting the relations we have just found together with those we found earlier, \hyperlink{lie-tg-II-en-Kap-25-Eq-A}{(A)} to \hyperlink{lie-tg-II-en-Kap-25-Eq-F}{(F)}, we have
\hypertarget{lie-tg-II-en-Kap-25-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{gathered}
{}[X_i, X_{\kappa j}] = 0, \quad [Y_i, Y_{\kappa j}] = 0 \\
{}[X_i, T_{\kappa j}] = - \varepsilon_{ij} X_\kappa, \quad [Y_i, T_{\kappa j}] = \varepsilon_{i\kappa} Y_j \\
{}[X_i, Y_{\kappa j}] = - \varepsilon_{i\kappa} Y_j - \varepsilon_{ij} Y_\kappa, \quad [Y_i, X_{\kappa j}] = \varepsilon_{i\kappa} X_j + \varepsilon_{ij} X_\kappa \\
\range{i, \kappa, j = 1 \cdots n}.
\end{gathered}\right.
\end{equation}

\leavevmode \Folio{491}{Chapter 25}{lie-II-later}{\PrintNumber{491}{491}} The characteristic function corresponding to the infinitesimal transformation $[Y_1, X_1]$ has the form
\[
\{ y_1 + \beta_1 z + \cdots, \quad x_1 + \alpha_1 z + \cdots \} = 1 + \cdots,
\]
so
\begin{gather*}
{}[Y_1, X_1] = N + \sum_{i=1}^n (a_i X_i + b_i Y_i) + \\
+ \sum_{i,\,\kappa}^{1 \cdots n} \{ \lambda_{i\kappa} X_{i\kappa} + \mu_{i\kappa} T_{i\kappa} + \nu_{i\kappa} Y_{i\kappa} \}.
\end{gather*}
If we take the right-hand side as the new $N$, we get
\hypertarget{lie-tg-II-en-Kap-25-Eq-G}{}
\begin{equation}\tag{G}
[Y_1, X_1] = N.
\end{equation}

We note further that the characteristic function of the infinitesimal transformation $[X_i, X_\kappa]$ ${\scriptstyle (i \neq \kappa)}$ has the form
\[
\{ x_i + \alpha_i z + \cdots, \quad x_\kappa + \alpha_\kappa z + \cdots \} = 0 + \cdots,
\]
where the left out terms are of first and higher order in the $x, y, z$, so that
\[
[X_i, X_\kappa] = \sum_{j=1}^n (a'_j X_j + b'_j Y_j) + \sum_{\nu,\,j}^{1 \cdots n} \{ a_{\nu j} X_{\nu j} + b_{\nu j} T_{\nu j} + c_{\nu j} Y_{\nu j} \}.
\]
The identities
\[
\bigl[[X_i, X_\kappa],\, T_{ii}\bigr] + [X_i, X_\kappa] = 0, \quad \bigl[[X_i, X_\kappa],\, T_{\kappa\kappa}\bigr] + [X_i, X_\kappa] = 0
\]
now make it clear that the expression for $[X_i, X_\kappa]$ reduces to
\[
[X_i, X_\kappa] = \lambda_{i\kappa} X_{i\kappa},
\]
and the identity $\bigl[[X_i, X_\kappa],\, T_{i\kappa}\bigr] = 0$ shows that $\lambda_{i\kappa}$ vanishes too. Thus $[X_i, X_\kappa] = 0$, and of course $[Y_i, Y_\kappa] = 0$ as well. Moreover, from $\bigl[[Y_i, X_{ii}],\, Y_\kappa\bigr] = 0$ ${\scriptstyle (i \neq \kappa)}$ it follows that $[X_i, Y_\kappa] = 0$, so we have
\hypertarget{lie-tg-II-en-Kap-25-Eq-H}{}
\begin{gather}
{}[X_i, X_\kappa] = 0, \quad [X_i, Y_\kappa] = 0, \quad [Y_i, Y_\kappa] = 0 \tag{H} \\
\range{i, \kappa = 1 \cdots n; \; i \neq \kappa}. \notag
\end{gather}

To determine $[Y_i, X_i]$, we form the identity
\[
\bigl[[Y_1, T_{1i}],\, X_i\bigr] + [X_1, Y_1] + \bigl[[X_i, Y_1],\, T_{1i}\bigr] = 0 \range{i > 1},
\]
which, taking \hyperlink{lie-tg-II-en-Kap-25-Eq-G}{(G)} and \hyperlink{lie-tg-II-en-Kap-25-Eq-H}{(H)} into account, gives $[Y_i, X_i] = N$. We therefore have
\hypertarget{lie-tg-II-en-Kap-25-Eq-J}{}
\begin{gather}
{}[X_i, X_\kappa] = 0, \quad [Y_i, X_\kappa] = \varepsilon_{i\kappa} N, \quad [Y_i, Y_\kappa] = 0 \tag{J} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}

In the identities \Folio{492}{Chapter 25}{lie-II-later}{\PrintNumber{492}{492}}
\begin{align*}
&\bigl[[Y_1, X_1],\, X_{i\kappa}\bigr] - \varepsilon_{1i} [X_\kappa, X_1] - \varepsilon_{1\kappa} [X_i, X_1] = 0 \\
&\bigl[[Y_1, X_1],\, T_{i\kappa}\bigr] - \varepsilon_{1\kappa} [X_i, Y_1] - \varepsilon_{1i} [Y_\kappa, X_1] = 0 \\
&\bigl[[Y_1, X_1],\, Y_{i\kappa}\bigr] - \varepsilon_{1i} [Y_\kappa, Y_1] - \varepsilon_{1\kappa} [Y_i, Y_1] = 0,
\end{align*}
we can use \hyperlink{lie-tg-II-en-Kap-25-Eq-J}{(J)} to calculate the last two terms in each case, and we find
\hypertarget{lie-tg-II-en-Kap-25-Eq-K}{}
\begin{gather}
{}[N, X_{i\kappa}] = 0, \quad [N, T_{i\kappa}] = 0, \quad [N, Y_{i\kappa}] = 0 \tag{K} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}

Finally, we have
\[
[N, X_1] = \rho N + \sum_{i=1}^n (\sigma_i X_i + \tau_i Y_i) + \sum_{i,\,\kappa}^{1 \cdots n} (\rho_{i\kappa} X_{i\kappa} + \sigma_{i\kappa} T_{i\kappa} + \tau_{i\kappa} Y_{i\kappa}).
\]
The identities
\[
\bigl[[N, X_1],\, T_{11}\bigr] + [N, X_1] = 0, \quad \bigl[[N, X_1],\, T_{ii}\bigr] = 0 \range{i > 1},
\]
however, show that all the coefficients on the right vanish except $\sigma_1$. Thus
\[
[N, X_1] = \sigma X_1,
\]
and likewise
\[
[N, Y_1] = \tau Y_1.
\]
Now, forming the identities
\begin{align*}
&\bigl[[X_1, Y_1],\, N\bigr] + \bigl[[Y_1, N],\, X_1\bigr] + \bigl[[N, X_1],\, Y_1\bigr] = 0 \\
&\bigl[[N, X_1],\, Y_{11}\bigr] + 2 [N, Y_1] = 0,
\end{align*}
we get
\[
- \tau N - \sigma N = 0, \quad - 2 \sigma Y_1 + 2 \tau Y_1 = 0,
\]
so $\sigma$ and $\tau$ vanish as well, and in general we find
\hypertarget{lie-tg-II-en-Kap-25-Eq-L}{}
\begin{equation}\tag{L}
[N, X_i] = 0, \quad [N, Y_i] = 0 \range{i = 1 \cdots n}.
\end{equation}

Finally, putting relations \hyperlink{lie-tg-II-en-Kap-25-Eq-G}{(G)} to \hyperlink{lie-tg-II-en-Kap-25-Eq-L}{(L)} together, we get
\hypertarget{lie-tg-II-en-Kap-25-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
{}[N, X_{i\kappa}] = [N, T_{i\kappa}] = [N, Y_{i\kappa}] = 0 \\
{}[X_i, X_\kappa] = 0, \quad [Y_i, X_\kappa] = \varepsilon_{i\kappa} N, \quad [Y_i, Y_\kappa] = 0 \\
{}[N, X_i] = [N, Y_i] = 0 \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}\right.
\end{equation}

Notice that, after normalization, the infinitesimal transformation $N$ now has the form
\[
N = - r + \sum_{\nu=1}^n (\alpha'_\nu p_\nu + \beta'_\nu q_\nu) + \cdots,
\]
where the $\alpha'_\nu,\allowbreak{} \beta'_\nu$ denote constants and the left out terms are of higher order than zero. To determine the $\alpha'_\nu,\allowbreak{} \beta'_\nu$, \Folio{493}{Chapter 25}{lie-II-later}{\PrintNumber{493}{493}} we start from the fact that the expression $[N, T_{ii}]$ vanishes for every $i$. But now
\begin{align*}
{}[N, T_{ii}] &= [N, \quad (x_i + \alpha_i z) p_i - (y_i + \beta_i z) q_i + \cdots] \\
&= (\alpha'_i - \alpha_i) p_i - (\beta'_i - \beta_i) q_i + \cdots,
\end{align*}
and here the terms of zeroth order must obviously vanish on their own. Thus $\alpha'_i = \alpha_i$, $\beta'_i = \beta_i$, so that $N$ has the form
\[
N = - r + \sum_{\nu=1}^n (\alpha_\nu p_\nu + \beta_\nu q_\nu) + \cdots.
\]

By suitably normalizing the infinitesimal transformations of a group of the kind we seek here, we have brought all the relations between them into a simple canonical form. Now we must still try to bring the infinitesimal transformations themselves into as simple a form as possible by introducing suitable new variables.

The $2n + 1$ infinitesimal transformations of zeroth order
\begin{gather*}
X_i = - q_i + \cdots, \quad Y_i = p_i + \cdots, \quad N = - r + \sum_{\nu=1}^n (\alpha_\nu p_\nu + \beta_\nu q_\nu) + \cdots \\
\range{i = 1 \cdots n}
\end{gather*}
in the variables $x_1, \dots, x_n$, $y_1, \dots, y_n$, $z$ evidently generate a simply transitive $(2n + 1)$-term group. The simply transitive $(2n + 1)$-term group
\begin{gather*}
- (q'_i + x'_i r'), \quad p'_i, \quad - r' \\
\range{i = 1 \cdots n}
\end{gather*}
in the variables $x'_1, \dots, x'_n$, $y'_1, \dots, y'_n$, $z'$ is equally composed with this group. Thus by Vol.~I, Theorem~64, p.~340, there is a transformation between the variables $x, y, z$ and $x', y', z'$ of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-27}{}
\begin{equation}\tag{27}
\left\{
\begin{gathered}
x'_i = \mathsf{A}_i(x_1, \dots, x_n,\; y_1, \dots, y_n,\; z), \quad y'_i = \mathsf{B}_i(x_1, \dots, x_n,\; y_1, \dots, y_n,\; z) \\
z' = \Gamma(x_1, \dots, x_n,\; y_1, \dots, y_n,\; z) \\
\range{i = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
under which the equations
\hypertarget{lie-tg-II-en-Kap-25-Eq-28}{}
\begin{gather}
X_i = - (q'_i + x'_i r'), \quad Y_i = p'_i, \quad N = - r' \tag{28} \\
\range{i = 1 \cdots n} \notag
\end{gather}
hold. We will choose this transformation \hyperlink{lie-tg-II-en-Kap-25-Eq-27}{(27)} in particular so that $x'_1, \dots, x'_n,\allowbreak{} y'_1, \dots, y'_n,\allowbreak{} z'$ and $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$ \Folio{494}{Chapter 25}{lie-II-later}{\PrintNumber{494}{494}} vanish together, and so that the $x', y', z'$ are ordinary power series in the $x, y, z$ and, conversely, the $x, y, z$ are ordinary power series in the $x', y', z'$. It is easy to see that we can choose the transformation \hyperlink{lie-tg-II-en-Kap-25-Eq-27}{(27)} this way if we first use the theorem just cited to determine the most general transformation \hyperlink{lie-tg-II-en-Kap-25-Eq-27}{(27)} satisfying equations \hyperlink{lie-tg-II-en-Kap-25-Eq-28}{(28)} and then apply Theorem~12, p.~91 of Vol.~I.

Under the transformation \hyperlink{lie-tg-II-en-Kap-25-Eq-27}{(27)} the infinitesimal transformations $Y_{ii}$ and $X_{ii}$ take certain new forms
\begin{align*}
Y_{ii} &= \sum_{\nu=1}^n (\xi_{i\nu}(x', y', z') p'_\nu + \eta_{i\nu}(x', y', z') q'_\nu) + \zeta_i(x', y', z') r' \\
X_{ii} &= \sum_{\nu=1}^n (\Xi_{i\nu} p'_\nu + \mathsf{H}_{i\nu} q'_\nu) + \mathsf{Z}_i r',
\end{align*}
which must satisfy the relations
\begin{gather*}
\begin{aligned}
{}[Y_j, Y_{ii}] &= [N, Y_{ii}] = 0, & [X_j, Y_{ii}] &= - 2 \varepsilon_{ij} Y_i \\
{}[X_j, X_{ii}] &= [N, X_{ii}] = 0, & [Y_j, X_{ii}] &= 2 \varepsilon_{ij} X_i
\end{aligned} \\
\range{j = 1 \cdots n}.
\end{gather*}
These relations show that the $\xi, \eta, \zeta$ are independent of $x'_1, \dots, x'_n, z'$, the $\Xi, \mathsf{H}$ of $y'_1, \dots, y'_n$, and the $\Xi,\allowbreak{} \mathsf{H},\allowbreak{} \mathsf{Z}$ of $z'$. They also give the differential equations
\begin{gather*}
\frac{\partial \xi_{ii}}{\partial y'_i} = 2, \quad \frac{\partial \xi_{i\kappa}}{\partial y'_j} = 0, \quad \frac{\partial \eta_{i\kappa}}{\partial y'_j} = 0, \quad \frac{\partial \zeta_i}{\partial y'_j} = \xi_{ij} \\
\frac{\partial \mathsf{H}_{ii}}{\partial x'_i} = - 2, \quad \frac{\partial \Xi_{i\kappa}}{\partial x'_j} = 0, \quad \frac{\partial \mathsf{H}_{i\kappa}}{\partial x'_j} = 0, \\
\frac{\partial \mathsf{Z}_i}{\partial x'_j} = - 2 \varepsilon_{ij} x'_i, \quad \frac{\partial \mathsf{Z}_i}{\partial y'_j} = \Xi_{ij}.
\end{gather*}
Integrating them, we find
\begin{align*}
\frac{1}{2} Y_{ii} &= y'_i p'_i + \sum_{\kappa=1}^n (a_{i\kappa} p'_\kappa + b_{i\kappa} q'_\kappa) + \left( c_i + \sum_{\kappa=1}^n a_{i\kappa} y'_\kappa + \frac{1}{2} y_i^{\prime 2} \right) r' \\
- \frac{1}{2} X_{ii} &= x'_i q'_i + \sum_{\kappa=1}^n (\alpha_{i\kappa} p'_\kappa + \beta_{i\kappa} q'_\kappa) + \left( \gamma_i + \sum_{\kappa=1}^n \alpha_{i\kappa} y'_\kappa + \frac{1}{2} x_i^{\prime 2} \right) r',
\end{align*}
where the $a,\allowbreak{} b,\allowbreak{} c,\allowbreak{} \alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ denote constants. But the transformation \hyperlink{lie-tg-II-en-Kap-25-Eq-27}{(27)} is such that the $x', y', z'$ are ordinary power series in the $x, y, z$ and vanish along with the $x, y, z$, and, conversely, the $x, y, z$ are ordinary power series in the $x', y', z'$. Thus by Vol.~I, p.~197, \Folio{495}{Chapter 25}{lie-II-later}{\PrintNumber{495}{495}} Proposition~1, it transfers the infinitesimal transformations $Y_{ii}, X_{ii}$, which are of first order in the $x, y, z$, to infinitesimal transformations that are of first order in the $x', y', z'$. It follows at once that in the expressions found above for $Y_{ii}$ and $X_{ii}$ the constants $a_{i\kappa},\allowbreak{} b_{i\kappa},\allowbreak{} c_i,\allowbreak{} \alpha_{i\kappa},\allowbreak{} \beta_{i\kappa},\allowbreak{} \gamma_i$ are zero and that $Y_{ii}, X_{ii}$ have the simple form
\begin{align*}
\frac{1}{2} Y_{ii} &= y'_i p'_i + \frac{1}{2} y_i^{\prime 2} r' \\
- \frac{1}{2} X_{ii} &= x'_i q'_i + \frac{1}{2} x_i^{\prime 2} r'.
\end{align*}
At the same time, since $[Y_{ii},\allowbreak{} X_{ii}] = 4 T_{ii}$, we also have
\[
T_{ii} = x'_i p'_i - y'_i q'_i.
\]

To calculate $X_{i\kappa} \; {\scriptstyle (i \neq \kappa)}$ now, we note that we must have
\[
[T_{ii}, X_{i\kappa}] = X_{i\kappa}, \quad [T_{\kappa\kappa}, X_{i\kappa}] = X_{i\kappa}.
\]
If, then, $X_{i\kappa}$ has the form
\[
X_{i\kappa} = \sum_{\nu=1}^n (\xi_{i\kappa\nu} p'_\nu + \eta_{i\kappa\nu} q'_\nu) + \zeta_{i\kappa} r'
\]
and by $F$ we mean any one of the functions $\xi_{i\kappa\nu},\allowbreak{} \eta_{i\kappa\nu},\allowbreak{} \zeta_{i\kappa}$, then $F$ must satisfy the differential equations
\hypertarget{lie-tg-II-en-Kap-25-Eq-29}{}
\begin{equation}\tag{29}
x'_i \frac{\partial F}{\partial x'_i} - y'_i \frac{\partial F}{\partial y'_i} = F \; {\scriptstyle (\nu \neq i)}, \quad x'_\kappa \frac{\partial F}{\partial x'_\kappa} - y'_\kappa \frac{\partial F}{\partial y'_\kappa} = F \; {\scriptstyle (\nu \neq \kappa).}
\end{equation}
Further,
\[
[N, X_{i\kappa}] = [X_j, X_{i\kappa}] = 0, \quad [Y_i, X_{i\kappa}] = X_\kappa, \quad [Y_\kappa, X_{i\kappa}] = X_i,
\]
so we get
\begin{gather*}
\frac{\partial F}{\partial z'} = \frac{\partial \xi_{i\kappa\nu}}{\partial y'_j} = \frac{\partial \eta_{i\kappa\nu}}{\partial y'_j} = \frac{\partial \xi_{i\kappa\nu}}{\partial x'_j} = 0 \\
\frac{\partial \zeta_{i\kappa}}{\partial y'_j} = \xi_{i\kappa j}, \quad \frac{\partial \eta_{i\kappa\nu}}{\partial x'_i} = - \varepsilon_{\kappa\nu}, \quad \frac{\partial \eta_{i\kappa\nu}}{\partial x'_\kappa} = - \varepsilon_{i\nu}, \quad \frac{\partial \zeta_{i\kappa}}{\partial x'_i} = - x'_\kappa,
\end{gather*}
and using \hyperlink{lie-tg-II-en-Kap-25-Eq-29}{(29)},
\[
\xi_{i\kappa\nu} = 0, \quad \eta_{i\kappa\nu} = - \varepsilon_{\kappa\nu} x'_i - \varepsilon_{i\nu} x'_\kappa, \quad \zeta_{i\kappa} = - x'_i x'_\kappa,
\]
that is,
\[
- X_{i\kappa} = x'_i q'_\kappa + x'_\kappa q'_i + x'_i x'_\kappa r'.
\]
Finally, we also have
\begin{align*}
\frac{1}{2} [Y_{\kappa\kappa}, X_{i\kappa}] &= T_{i\kappa} = x'_i p'_\kappa - y'_\kappa q'_i \\
\frac{1}{2} [Y_{ii}, T_{i\kappa}] &= Y_{i\kappa} = y'_i p'_\kappa + y'_\kappa p'_i + y'_i y'_\kappa r'.
\end{align*}

Thus every group of contact transformations of the space $z, x_1, \dots, x_n$ with the properties stated at the beginning of this paragraph \Folio{496}{Chapter 25}{lie-II-later}{\PrintNumber{496}{496}} is similar, by a transformation of form \hyperlink{lie-tg-II-en-Kap-25-Eq-27}{(27)}, to the $(n + 1)(2n + 1)$-term group
\hypertarget{lie-tg-II-en-Kap-25-Eq-30}{}
\begin{equation}\tag{30}
\boxed{
\begin{gathered}
p_i, \quad q_i + x_i r, \quad r \\
x_i q_\kappa + x_\kappa q_i + x_i x_\kappa r, \quad x_i p_\kappa - y_\kappa q_i, \quad y_i p_\kappa + y_\kappa p_i + y_i y_\kappa r \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}
}.
\end{equation}

As Table \hyperlink{lie-tg-II-en-Kap-25-Eq-5}{(5)} on \hyperlink{lie-tg-II-en-S-465}{p.~465} shows, the infinitesimal transformations of the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} are all infinitesimal contact transformations of the space $z, x_1, \dots, x_n$. Apart from order and sign, their characteristic functions are as follows:
\hypertarget{lie-tg-II-en-Kap-25-Eq-31}{}
\begin{equation}\tag{31}
\boxed{
\begin{gathered}
1, \quad x_i, \quad y_i, \quad x_i x_\kappa, \quad x_i y_\kappa, \quad y_i y_\kappa \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}
}.
\end{equation}
The group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} is therefore a group of contact transformations of the space $z, x_1, \dots, x_n$.

From what we have said it is clear that the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} leaves the Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-25-Eq-32}{}
\begin{equation}\tag{32}
dz - \sum_{\nu=1}^n y_\nu dx_\nu = 0
\end{equation}
invariant. We claim that this is the only Pfaffian equation invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}.

Indeed, let
\hypertarget{lie-tg-II-en-Kap-25-Eq-33}{}
\begin{equation}\tag{33}
\mathsf{Z} dz + \sum_{\nu=1}^n (\Xi_\nu dx_\nu + \mathsf{H}_\nu dy_\nu) = 0
\end{equation}
be any Pfaffian equation that remains invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}, or, what amounts to the same thing, a Pfaffian equation that admits all infinitesimal transformations of form \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} (cf. Vol.~I, p.~530 f.).

If we think of \hyperlink{lie-tg-II-en-Kap-25-Eq-33}{(33)} as solved with respect to any one of the differentials it contains, we must of course get another Pfaffian equation admitting all the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} and hence, in particular, the transformations $r, p_1, \dots, p_n$. It is clear, then, that in the equation so solved all the coefficients are independent of $z, x_1, \dots, x_n$. So we can assume from the outset \Folio{497}{Chapter 25}{lie-II-later}{\PrintNumber{497}{497}} that the coefficients in the unsolved equation \hyperlink{lie-tg-II-en-Kap-25-Eq-33}{(33)} too depend only on $y_1, \dots, y_n$.

If $\mathsf{Z} = 0$, we have a Pfaffian equation of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-34}{}
\begin{equation}\tag{34}
\sum_{\nu=1}^n \Xi_\nu(y_1, \dots, y_n) dx_\nu + \sum_{\nu=1}^n \mathsf{H}_\nu(y_1, \dots, y_n) dy_\nu = 0.
\end{equation}
Let us think of it as solved with respect to one of the differentials $dx_\nu, dy_\nu$. Taking into account that the resulting Pfaffian equation admits the $n$ infinitesimal transformations $q_i + x_i r$, we see that all coefficients in the equation so solved are independent of $y_1, \dots, y_n$ and thus are mere constants. Consequently \hyperlink{lie-tg-II-en-Kap-25-Eq-34}{(34)} can be replaced by an equation of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-34p}{}
\begin{equation}\tag{34$'$}
\sum_{\nu=1}^n A_\nu dx_\nu + \sum_{\nu=1}^n B_\nu dy_\nu = 0,
\end{equation}
where the $A_\nu$ and $B_\nu$ denote constants. But \hyperlink{lie-tg-II-en-Kap-25-Eq-34p}{$(34')$} must also admit the $2n$ infinitesimal transformations
\[
x_i q_i + \frac{1}{2} x_i^2 r, \quad y_i p_i + \frac{1}{2} y_i^2 r \range{i = 1 \cdots n},
\]
so all $2n$ expressions
\[
B_i dx_i, \quad A_i dy_i \range{i = 1 \cdots n}
\]
must vanish by virtue of \hyperlink{lie-tg-II-en-Kap-25-Eq-34p}{$(34')$}, which is obviously possible only if all the $A_i$ and $B_i$ are zero. Thus the case $\mathsf{Z} = 0$ yields no Pfaffian equation at all invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}.

If, on the other hand, $\mathsf{Z} \neq 0$, we can set $\mathsf{Z} = 1$ and have an equation of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-35}{}
\begin{equation}\tag{35}
dz + \sum_{\nu=1}^n \Xi_\nu(y_1, \dots, y_n) dx_\nu + \sum_{\nu=1}^n \mathsf{H}_\nu(y_1, \dots, y_n) dy_\nu = 0.
\end{equation}
Now this admits the $2n$ infinitesimal transformations
\[
y_i p_i + \frac{1}{2} y_i^2 r \qquad x_i q_i + \frac{1}{2} x_i^2 r
\]
if and only if all the $2n$ expressions
\begin{gather*}
y_i dy_i + \Xi_i dy_i \\
x_i dx_i + \sum_{\nu=1}^n x_i \frac{\partial \Xi_\nu}{\partial y_i} dx_\nu + \mathsf{H}_i dx_i + \sum_{\nu=1}^n x_i \frac{\partial \mathsf{H}_\nu}{\partial y_i} dy_\nu
\end{gather*}
vanish by virtue of \hyperlink{lie-tg-II-en-Kap-25-Eq-35}{(35)}. It follows at once that
\begin{gather*}
y_i + \Xi_i = 0, \quad \mathsf{H}_i + x_i + x_i \frac{\partial \Xi_i}{\partial y_i} = 0 \\
\range{i = 1 \cdots n},
\end{gather*}
\Folio{498}{Chapter 25}{lie-II-later}{\PrintNumber{498}{498}} or, since $\Xi_i = - y_i$, that
\[
y_i + \Xi_i = 0, \quad \mathsf{H}_i = 0 \range{i = 1 \cdots n}.
\]

\textit{The equation}
\begin{equation}\tag{32}
dz - \sum_{i=1}^n y_i dx_i = 0
\end{equation}
\textit{really is, then, the only Pfaffian equation in the variables $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$ that remains invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}.}

From this we can at once draw an important conclusion.

For if $G$ is a group of contact transformations of the kind specified at the beginning of this paragraph (on \hyperlink{lie-tg-II-en-S-486}{p.~486}), then, as we saw on \hyperlink{lie-tg-II-en-S-493}{pp.~493} ff., there is a transformation of form \hyperlink{lie-tg-II-en-Kap-25-Eq-27}{(27)} under which $G$ becomes the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}. Now we know that the groups $G$ and \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} both leave the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-25-Eq-32}{(32)} invariant. But we have just proved that the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} leaves no Pfaffian equation other than \hyperlink{lie-tg-II-en-Kap-25-Eq-32}{(32)} invariant. We can therefore conclude that no other Pfaffian equation besides \hyperlink{lie-tg-II-en-Kap-25-Eq-32}{(32)} remains invariant under the group $G$ either. It follows at the same time that the transformation \hyperlink{lie-tg-II-en-Kap-25-Eq-27}{(27)} that transfers $G$ to the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} transfers the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-25-Eq-32}{(32)} into itself, and is therefore a contact transformation of the space $z, x_1, \dots, x_n$. In other words:

\textit{Every group of contact transformations of the space $z, x_1, \dots, x_n$ with the properties stated on \hyperlink{lie-tg-II-en-S-486}{p.~486} is similar to the group of contact transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} by a contact transformation of the space $z, x_1, \dots, x_n$.}

Finally, we will prove that the group of contact transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} is irreducible.

To this end we look for all complete systems in the variables $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$ that admit the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}.

If $A_1 f = 0,\allowbreak{} A_2 f = 0,\allowbreak{} \dots$ is such a complete system, let us think of it as solved with respect to as many differential quotients of $f$ as it contains independent equations. The complete system so solved must then in particular admit the $n + 1$ infinitesimal transformations $r, p_1, \dots, p_n$, so all its coefficients must be independent of $z, x_1, \dots, x_n$ (cf. Vol.~I, Theorem~20, p.~140). We can therefore assume from the outset that in the equations $A_1 f = 0,\allowbreak{} A_2 f = 0,\allowbreak{} \dots$ of the unsolved complete system, too, all the coefficients are independent of $z, x_1, \dots, x_n$.

\leavevmode \Folio{499}{Chapter 25}{lie-II-later}{\PrintNumber{499}{499}} Now let
\hypertarget{lie-tg-II-en-Kap-25-Eq-36}{}
\begin{equation}\tag{36}
\sum_{i=1}^n \left(\lambda_i(y_1, \dots, y_n) \frac{\partial f}{\partial x_i} + \mu_i(y_1, \dots, y_n) \frac{\partial f}{\partial y_i}\right) + \nu(y_1, \dots, y_n) \frac{\partial f}{\partial z} = 0
\end{equation}
be any equation of the complete system $A_1 f = 0, \dots$. Applying the infinitesimal transformations $y_i p_\kappa + y_\kappa p_i + y_i y_\kappa r$, we see that all equations of the form
\begin{gather*}
\mu_i \left(\frac{\partial f}{\partial x_\kappa} + y_\kappa \frac{\partial f}{\partial z}\right) + \mu_\kappa \left(\frac{\partial f}{\partial x_i} + y_i \frac{\partial f}{\partial z}\right) = 0 \\
\range{i, \kappa = 1 \cdots n}
\end{gather*}
also belong to the system. If the $\mu_i$ did not all vanish here, the system would obviously contain the $n$ equations
\[
\frac{\partial f}{\partial x_1} + y_1 \frac{\partial f}{\partial z} = 0, \dots, \frac{\partial f}{\partial x_n} + y_n \frac{\partial f}{\partial z} = 0.
\]
And because it must admit the $n$ infinitesimal transformations $x_i q_i + \frac{1}{2} x_i^2 r$, it would also contain the equations
\[
\frac{\partial f}{\partial y_1} = 0, \dots, \frac{\partial f}{\partial y_n} = 0.
\]
Finally, because it is a complete system, it would also contain the equation
\[
\left[\frac{\partial f}{\partial y_1}, \quad \frac{\partial f}{\partial x_1} + y_1 \frac{\partial f}{\partial z}\right] = \frac{\partial f}{\partial z} = 0.
\]
So it would have no solution apart from the uninformative solution $f = \mathrm{const.}$ and would not be a genuine complete system at all. The coefficients $\mu_1, \dots, \mu_n$ in equation \hyperlink{lie-tg-II-en-Kap-25-Eq-36}{(36)} must therefore all vanish; or, what amounts to the same thing, the complete system $A_1 f = 0, \dots$ does not involve the $n$ differential quotients
\[
\frac{\partial f}{\partial y_1}, \dots, \frac{\partial f}{\partial y_n}.
\]

From this we see that every complete system admitting the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} has the $n$ solutions $y_1, \dots, y_n$. But because it admits the infinitesimal transformations $x_i q_i + \frac{1}{2} x_i^2 r$, it must also have the $n$ solutions
\[
x_i \frac{\partial y_i}{\partial y_i} + \frac{1}{2} x_i^2 \frac{\partial y_i}{\partial z} = x_i \range{i = 1 \cdots n},
\]
and since it cannot have $2n + 1$ independent solutions, it must have the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-37}{}
\begin{equation}\tag{37}
\frac{\partial f}{\partial z} = 0.
\end{equation}
\Folio{500}{Chapter 25}{lie-II-later}{\PrintNumber{500}{500}} Moreover, we see at once that equation \hyperlink{lie-tg-II-en-Kap-25-Eq-37}{(37)} really does admit the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}.

\textit{Equation~\hyperlink{lie-tg-II-en-Kap-25-Eq-37}{(37)} is therefore the only complete system in the variables $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$ that remains invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}.}

By \hyperlink{lie-tg-II-en-Thm-60}{Theorem~60}, \hyperlink{lie-tg-II-en-S-377}{p.~377}, it is now clear that the group of contact transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} is irreducible, for the $2n$ independent solutions $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$ of the only complete system invariant under the group, \hyperlink{lie-tg-II-en-Kap-25-Eq-37}{(37)}, are evidently not pairwise in involution. This also proves that all groups of contact transformations with the properties stated on \hyperlink{lie-tg-II-en-S-486}{p.~486} are irreducible.

Taking our earlier developments into account, we can state the results of this paragraph as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{78}\EDNote{fn107}{500}{*)}{For convenience, we state this theorem and the following ones only for the system of values $x_i = y_i = z = 0$. If we want to state them for a system of values $x_i^0, y_i^0, z^0$ in general position, we need only replace $x_i, y_i, z$ everywhere by $x_i - x_i^0,y_i - y_i^0,z - z^0 - \sum_{\nu=1}^n y_\nu^0(x_\nu - x_\nu^0)$\Sic{2-K142}.} \textit{If a finite continuous group of contact transformations of the space $z, x_1, \dots, x_n$, whose infinitesimal transformations behave regularly in the neighbourhood of $x_i = y_i = z = 0$, contains $(n + 1)(2n + 1)$ infinitesimal transformations of the form}
\begin{gather*}
p_i + \cdots, \quad q_i + \cdots, \quad r + \cdots \\
(x_i + \alpha_i z) q_\kappa + (x_\kappa + \alpha_\kappa z) q_i + \cdots, \quad (y_i + \beta_i z) p_\kappa + (y_\kappa + \beta_\kappa z) p_i + \cdots \\
(x_i + \alpha_i z) p_\kappa - (y_\kappa + \beta_\kappa z) q_i + \cdots \\
\range{i, \kappa = 1 \cdots n}
\end{gather*}
\textit{but contains no infinitesimal transformation of first order in the $x, y, z$ of the form}
\[
\vartheta \left\{ \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right\} + \sum_{\nu=1}^n (\delta_\nu z p_\nu + \varepsilon_\nu z q_\nu) + \cdots,
\]
\textit{then it is $(n + 1)(2n + 1)$-term, is moreover irreducible, and is similar to the irreducible group of contact transformations}
\begin{equation}\tag{30}
\boxed{\begin{gathered}
p_i, \quad q_i + x_i r, \quad r \\
x_i q_\kappa + x_\kappa q_i + x_i x_\kappa r, \quad x_i p_\kappa - y_\kappa q_i, \quad y_i p_\kappa + y_\kappa p_i + y_i y_\kappa r \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}}
\end{equation}
\Folio{501}{Chapter 25}{lie-II-later}{\PrintNumber{501}{501}} \textit{by a contact transformation of the space $z, x_1, \dots, x_n$.}

We should add that the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}, as a group of point transformations of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, is imprimitive, though only in one way. It leaves equation \hyperlink{lie-tg-II-en-Kap-25-Eq-37}{(37)} invariant, after all, and so transforms the $2n$ variables $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$ by themselves. The group is even systatic, for it has an excellent infinitesimal transformation, namely $r$ (see Vol.~I, p.~510, Proposition~3).

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{118}

\begin{center}\textbf{Second case.}\end{center}

Here we are to determine all groups of contact transformations with $(n + 1)(2n + 1) + 1$ parameters that, in the neighbourhood of the system of values $x_i = y_i = z = 0$ in general position, contain $2n + 1$ infinitesimal transformations of zeroth order of form \hyperlink{lie-tg-II-en-Kap-25-Eq-11}{(11)} (see \hyperlink{lie-tg-II-en-S-470}{p.~470}) and $n(2n + 1) + 1$ transformations of first order of form \hyperlink{lie-tg-II-en-Kap-25-Eq-II}{(II)} (see \hyperlink{lie-tg-II-en-S-475}{p.~475}).

As in the preceding paragraph, we set
\hypertarget{lie-tg-II-en-Kap-25-Eq-38}{}
\begin{gather}
\left\{\begin{gathered}
- r + \cdots = N, \quad - q_i + \cdots = X_i, \quad p_i + \cdots = Y_i, \\
- (x_i + \alpha_i z) q_\kappa - (x_\kappa + \alpha_\kappa z) q_i + \cdots = X_{i\kappa} \\
(x_i + \alpha_i z) p_\kappa - (y_\kappa + \beta_\kappa z) q_i + \cdots = T_{i\kappa} \\
(y_i + \beta_i z) p_\kappa + (y_\kappa + \beta_\kappa z) p_i + \cdots = Y_{i\kappa}
\end{gathered}\right. \tag{38} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}
In addition, we denote the infinitesimal transformation
\[
\sum_{\nu=1}^n \{(x_\nu + \alpha_\nu z) p_\nu + (y_\nu + \beta_\nu z) q_\nu\} + 2 z \left\{ r - \sum_{\nu=1}^n (\alpha_\nu p_\nu + \beta_\nu q_\nu) \right\} + \cdots
\]
simply by $U$.

Besides relations \hyperlink{lie-tg-II-en-Kap-25-Eq-23}{(23)} on \hyperlink{lie-tg-II-en-S-486}{p.~486}, the infinitesimal transformations of first order $X_{i\kappa},\allowbreak{} T_{i\kappa},\allowbreak{} Y_{i\kappa},\allowbreak{} U$ satisfy the following:
\hypertarget{lie-tg-II-en-Kap-25-Eq-39}{}
\begin{gather}
{}[X_{i\kappa}, U] = [T_{i\kappa}, U] = [Y_{i\kappa}, U] = 0 \tag{39} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}

We normalize the $X_i$ and $Y_i$ so that the equations
\hypertarget{lie-tg-II-en-Kap-25-Eq-40}{}
\begin{gather}
{}[X_i, U] = X_i, \quad [Y_i, U] = Y_i \tag{40} \\
\range{i = 1 \cdots n} \notag
\end{gather}
hold. Next, letting $S_{\kappa j}$ denote any one of the transformations $X_{\kappa j},\allowbreak{} T_{\kappa j},\allowbreak{} Y_{\kappa j}$, we form the identity
\[
\bigl[[X_i, U],\, S_{\kappa j}\bigr] + \bigl[[U, S_{\kappa j}],\, X_i\bigr] + \bigl[[S_{\kappa j}, X_i],\, U\bigr] = 0.
\]
\Folio{502}{Chapter 25}{lie-II-later}{\PrintNumber{502}{502}} Here the second term vanishes identically, so we have
\[
[X_i, S_{\kappa j}] = - \bigl[[S_{\kappa j}, X_i],\, U\bigr].
\]
Now $[X_i, S_{\kappa j}]$ has the form
\[
\sum_{\nu=1}^n (\sigma_\nu X_\nu + \tau_\nu Y_\nu) + \sum_{i,\,\kappa}^{1 \cdots n} \{\lambda_{i\kappa} X_{i\kappa} + \mu_{i\kappa} T_{i\kappa} + \nu_{i\kappa} Y_{i\kappa}\} + \rho U,
\]
where we can calculate the coefficients $\sigma_\nu, \tau_\nu$. Thus
\[
- \bigl[[S_{\kappa j}, X_i],\, U\bigr] = \sum_{\nu=1}^n (\sigma_\nu X_\nu + \tau_\nu Y_\nu) = [X_i, S_{\kappa j}].
\]
In this way we find
\hypertarget{lie-tg-II-en-Kap-25-Eq-41}{}
\begin{gather}
\left\{\begin{aligned}
{}[X_i, X_{\kappa j}] &= 0, &\quad [X_i, T_{\kappa j}] &= - \varepsilon_{ij} X_\kappa, &\quad [X_i, Y_{\kappa j}] &= - \varepsilon_{i\kappa} Y_j - \varepsilon_{ij} Y_\kappa \\
{}[Y_i, Y_{\kappa j}] &= 0, &\quad [Y_i, T_{\kappa j}] &= \varepsilon_{i\kappa} Y_j, &\quad [Y_i, X_{\kappa j}] &= \varepsilon_{i\kappa} X_j + \varepsilon_{ij} X_\kappa
\end{aligned}\right. \tag{41} \\
\range{i, \kappa, j = 1 \cdots n}. \notag
\end{gather}

The identities
\begin{gather*}
\bigl[[X_i, X_\kappa],\, U\bigr] - 2[X_i, X_\kappa] = 0, \quad \bigl[[Y_i, X_\kappa],\, U\bigr] - 2[Y_i, X_\kappa] = 0 \\
\range{i \neq \kappa}
\end{gather*}
show that $[X_i, X_\kappa]$ and $[Y_i, X_\kappa]$, which both contain only terms involving $X_\nu,\allowbreak{} Y_\nu,\allowbreak{} X_{\nu\pi},\allowbreak{} T_{\nu\pi},\allowbreak{} Y_{\nu\pi},\allowbreak{} U$ (cf. \hyperlink{lie-tg-II-en-S-491}{p.~491}), vanish. Likewise $[Y_i, Y_\kappa] = 0$.

We normalize the transformation $N$, as on \hyperlink{lie-tg-II-en-S-491}{p.~491}, so that $[Y_1, X_1] = N$. Then the identity
\[
\bigl[[Y_1, T_{1i}],\, X_i\bigr] - [Y_1, X_1] = 0 \range{i > 1}
\]
proves at once that $[Y_i, X_i] = [Y_1, X_1] = N$. Next we form
\begin{align*}
&\bigl[[Y_1, X_1],\, U\bigr] - 2[Y_1, X_1] = 0 \\
&\bigl[[Y_1, X_1],\, S_{i\kappa}\bigr] + \bigl[[X_1, S_{i\kappa}],\, Y_1\bigr] + \bigl[[S_{i\kappa}, Y_1],\, X_1\bigr] = 0
\end{align*}
and find by calculation that the expression
\[
\bigl[[X_1, S_{i\kappa}],\, Y_1\bigr] + \bigl[[S_{i\kappa}, Y_1],\, X_1\bigr]
\]
always vanishes, so we get
\[
[N, U] = 2 N, \quad [N, S_{i\kappa}] = 0.
\]
Finally, from
\[
\bigl[[N, X_i],\, U\bigr] + \bigl[[X_i, U],\, N\bigr] + \bigl[[U, N],\, X_i\bigr] = 0
\]
we get the equation
\[
\bigl[[N, X_i],\, U\bigr] = 3[N, X_i],
\]
and so $[N, X_i] = 0$ and likewise $[N, Y_i] = 0$.

Thus we have \Folio{503}{Chapter 25}{lie-II-later}{\PrintNumber{503}{503}}
\hypertarget{lie-tg-II-en-Kap-25-Eq-42}{}
\begin{equation}\tag{42}
\left\{\begin{gathered}
{}[X_i, U] = X_i, \quad [Y_i, U] = Y_i, \quad [N, U] = 2N \\
{}[N, X_{i\kappa}] = 0, \quad [N, T_{i\kappa}] = 0, \quad [N, Y_{i\kappa}] = 0 \\
{}[X_i, X_\kappa] = 0, \quad [Y_i, X_\kappa] = \varepsilon_{i\kappa} N, \quad [Y_i, Y_\kappa] = 0 \\
{}[X_i, N] = [Y_i, N] = 0 \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}\right.
\end{equation}
All the relations between the infinitesimal transformations of the groups we seek have now been brought into canonical form.

The $(n + 1)(2n + 1)$ infinitesimal transformations $N,\allowbreak{} X_i,\allowbreak{} Y_i,\allowbreak{} X_{i\kappa},\allowbreak{} T_{i\kappa},\allowbreak{} Y_{i\kappa}$ evidently generate a subgroup which, by what we showed in the preceding paragraph, can be brought by a suitable contact transformation
\hypertarget{lie-tg-II-en-Kap-25-Eq-43}{}
\begin{gather}
x_i' = \mathsf{A}_i(x, y, z), \quad y_i' = \mathsf{B}_i(x, y, z), \quad z' = \Gamma(x, y, z) \tag{43} \\
\range{i = 1 \cdots n} \notag
\end{gather}
into the form
\begin{gather*}
N = - r', \quad X_i = - (q_i' + x_i' r'), \quad Y_i = p_i' \\
X_{i\kappa} = - (x_i' q_\kappa' + x_\kappa' q_i' + x_i' x_\kappa' r'), \quad Y_{i\kappa} = y_i' p_\kappa' + y_\kappa' p_i' + y_i' y_\kappa' r' \\
T_{i\kappa} = x_i' p_\kappa' - y_\kappa' q_i'.
\end{gather*}
We can assume here that the $x', y', z'$ vanish along with the $x, y, z$, and that the $x', y', z'$ are ordinary power series in the $x, y, z$ and the $x, y, z$ are ordinary power series in the $x', y', z'$.

Under the contact transformation \hyperlink{lie-tg-II-en-Kap-25-Eq-43}{(43)}, the infinitesimal transformation $U$ takes a certain new form
\[
U = \sum_{\nu=1}^n (\xi_\nu p_\nu' + \eta_\nu q_\nu') + \zeta r',
\]
which must satisfy the relations
\[
[Y_i, U] = Y_i, \quad [X_i, U] = X_i, \quad [N, U] = 2N, \quad [T_{ii}, U] = 0.
\]
For $\xi_\nu,\allowbreak{} \eta_\nu,\allowbreak{} \zeta$ we therefore get the differential equations
\begin{gather*}
\frac{\partial \xi_\nu}{\partial x_i'} = \varepsilon_{i\nu}, \quad \frac{\partial \eta_\nu}{\partial x_i'} = \frac{\partial \zeta}{\partial x_i'} = 0, \quad \frac{\partial \xi_\nu}{\partial z'} = \frac{\partial \eta_\nu}{\partial z'} = 0, \quad \frac{\partial \zeta}{\partial z'} = 2 \\
\frac{\partial \xi_\nu}{\partial y_i'} + x_i' \frac{\partial \xi_\nu}{\partial z'} = 0, \quad \frac{\partial \eta_\nu}{\partial y_i'} + x_i' \frac{\partial \eta_\nu}{\partial z'} = \varepsilon_{i\nu}, \quad \frac{\partial \zeta}{\partial y_i'} + x_i' \frac{\partial \zeta}{\partial z'} = \xi_i + x_i' \\
x_i' \frac{\partial \xi_\nu}{\partial x_i'} - y_i' \frac{\partial \xi_\nu}{\partial y_i'} = \varepsilon_{i\nu} \xi_\nu, \quad x_i' \frac{\partial \eta_\nu}{\partial x_i'} - y_i' \frac{\partial \eta_\nu}{\partial y_i'} = - \varepsilon_{i\nu} \eta_\nu;
\end{gather*}
integrating them, we find
\[
\xi_\nu = x_\nu', \quad \eta_\nu = y_\nu', \quad \zeta = 2(z' + c).
\]
\Folio{504}{Chapter 25}{lie-II-later}{\PrintNumber{504}{504}} But now $U$ must be an infinitesimal transformation of first order in the $x', y', z'$ as well (cf. \hyperlink{lie-tg-II-en-S-494}{p.~494} f.), so $c$ must vanish, and we get
\[
U = \sum_{\nu=1}^n (x_\nu' p_\nu' + y_\nu' q_\nu') + 2 z' r'.
\]
This expression obviously also satisfies all the other relations we found above between $U$ and the remaining infinitesimal transformations.

This proves that every group of contact transformations $G$ with the properties stated on \hyperlink{lie-tg-II-en-S-501}{p.~501} is similar to the group
\hypertarget{lie-tg-II-en-Kap-25-Eq-44}{}
\begin{equation}\tag{44}
\boxed{\begin{gathered}
p_i, \quad q_i + x_i r, \quad r, \quad \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \\
x_i q_\kappa + x_\kappa q_i + x_i x_\kappa r, \quad x_i p_\kappa - y_\kappa q_i, \quad y_i p_\kappa + y_\kappa p_i + y_i y_\kappa r \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}}
\end{equation}
by a contact transformation.

The group \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)} is a group of contact transformations, for it is generated entirely by infinitesimal contact transformations. Apart from order and numerical factors, the corresponding characteristic functions are as follows:
\hypertarget{lie-tg-II-en-Kap-25-Eq-45}{}
\begin{equation}\tag{45}
\boxed{\begin{gathered}
1, \quad x_i, \quad y_i, \quad z - \frac{1}{2}(x_1 y_1 + \cdots + x_n y_n), \quad x_i x_\kappa, \quad x_i y_\kappa, \quad y_i y_\kappa \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}}.
\end{equation}
The group \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)} is also irreducible: after all, it contains an irreducible subgroup, namely the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} on \hyperlink{lie-tg-II-en-S-500}{p.~500}.

This gives us the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{79}\textit{If a finite continuous group of contact transformations of the space $z, x_1, \dots, x_n$, whose infinitesimal transformations behave regularly in the neighbourhood of $x_i = y_i = z = 0$, contains $(n + 1)(2n + 1) + 1$ infinitesimal transformations of the form}
\begin{gather*}
p_i + \cdots, \quad q_i + \cdots, \quad r + \cdots \\
(x_i + \alpha_i z) q_\kappa + (x_\kappa + \alpha_\kappa z) q_i + \cdots, \quad (y_i + \beta_i z) p_\kappa + (y_\kappa + \beta_\kappa z) p_i + \cdots \\
(x_i + \alpha_i z) p_\kappa - (y_\kappa + \beta_\kappa z) q_i + \cdots \\
\sum_{\nu=1}^n \{ (x_\nu + \alpha_\nu z) p_\nu + (y_\nu + \beta_\nu z) q_\nu \} + 2z \left\{ r - \sum_{\nu=1}^n (\alpha_\nu p_\nu + \beta_\nu q_\nu) \right\} + \cdots \\
\range{i, \kappa = 1 \cdots n}
\end{gather*}
\Folio{505}{Chapter 25}{lie-II-later}{\PrintNumber{505}{505}} \textit{but contains no infinitesimal transformation of first order in the $x, y, z$ of the form}
\[
\sum_{\nu=1}^n (\delta_\nu \cdot z p_\nu + \varepsilon_\nu \cdot z q_\nu) + \cdots,
\]
\textit{then it has exactly $(n + 1)(2n + 1) + 1$ parameters, is moreover irreducible, and is similar to the irreducible group of contact transformations}
\begin{equation}\tag{44}
\boxed{\begin{gathered}
p_i, \quad q_i + x_i r, \quad r, \quad \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \\
x_i q_\kappa + x_\kappa q_i + x_i x_\kappa r, \quad x_i p_\kappa - y_\kappa q_i, \quad y_i p_\kappa + y_\kappa p_i + y_i y_\kappa r \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}}
\end{equation}
\textit{by a contact transformation of the space $z, x_1, \dots, x_n$.}

As a group of point transformations of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, the group \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)} is imprimitive, for like the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} on \hyperlink{lie-tg-II-en-S-500}{p.~500} it leaves the equation
\[
\frac{\partial f}{\partial z} = 0
\]
invariant. Of course, this is the only complete system in the variables $x, y, z$ that is invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)}. It goes without saying, too, that apart from the familiar equation $dz - y_1 dx_1 - \cdots - y_n dx_n = 0$, there is no other Pfaffian equation invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)}.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{119}

\begin{center}\textbf{Last case.}\end{center}

We seek all groups of contact transformations that have $(n + 1)(2n + 3)$ parameters and, in the neighbourhood of the system of values $x_i = y_i = z = 0$ in general position, contain $(2n + 1)$ infinitesimal transformations of zeroth order of form \hyperlink{lie-tg-II-en-Kap-25-Eq-11}{(11)} (see \hyperlink{lie-tg-II-en-S-470}{p.~470}), $(n + 1)(2n + 1)$ of first order of form \hyperlink{lie-tg-II-en-Kap-25-Eq-IV}{(IV)} (see \hyperlink{lie-tg-II-en-S-475}{p.~475}), and finally one of second order of the form
\[
\sum_{\nu=1}^n (z x_\nu p_\nu + z y_\nu q_\nu) + z^2 r + \cdots.
\]

Following the notation used in \hyperlink{lie-tg-II-en-Par-117}{\S\S~117} and 118, we set \Folio{506}{Chapter 25}{lie-II-later}{\PrintNumber{506}{506}}
\begin{gather*}
- r + \cdots = N, \quad - q_i + \cdots = X_i, \quad p_i + \cdots = Y_i \\
\sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \cdots = U \\
- (x_i q_\kappa + x_\kappa q_i) + \cdots = X_{i\kappa}, \quad y_i p_\kappa + y_\kappa p_i + \cdots = Y_{i\kappa} \\
x_i p_\kappa - y_\kappa q_i + \cdots = T_{i\kappa}
\end{gather*}
and recall (see \hyperlink{lie-tg-II-en-S-480}{p.~480}) that the characteristic functions corresponding to these infinitesimal transformations have the respective forms
\begin{gather*}
1 + \cdots, \quad x_i + \cdots, \quad y_i + \cdots, \quad - 2z + \cdots \\
x_i x_\kappa + \cdots, \quad y_i y_\kappa + \cdots, \quad x_i y_\kappa + \cdots.
\end{gather*}
We also introduce the notation
\begin{gather*}
- z q_i + \cdots = Z_{x_i}, \quad z p_i + \cdots = Z_{y_i}, \\
- \sum_{\nu=1}^n (z x_\nu p_\nu + z y_\nu q_\nu) - z^2 r + \cdots = V \\
\range{i = 1 \cdots n}.
\end{gather*}
The infinitesimal transformations $Z_{x_i}, Z_{y_i}$ and $V$ then have the characteristic functions
\[
z x_i + \cdots, \quad z y_i + \cdots, \quad z^2 + \cdots.
\]
Finally, we stipulate that $S_{i\kappa}$ denotes any one of the transformations $X_{i\kappa},\allowbreak{} T_{i\kappa},\allowbreak{} Y_{i\kappa}$ and $\mathfrak{Z}_i$ any one of the transformations $Z_{x_i}, Z_{y_i}$.

We can give certain relations between the infinitesimal transformations $S_{i\kappa},\allowbreak{} U,\allowbreak{} \mathfrak{Z}_j,\allowbreak{} V$ at once. If we look only at the form of the infinitesimal transformations, we get
\hypertarget{lie-tg-II-en-Kap-25-Eq-46}{}
\begin{equation}\tag{46}
\left\{\begin{gathered}
{}[X_{i\kappa}, V] = [T_{i\kappa}, V] = [Y_{i\kappa}, V] = 0 \\
{}[U, V] = 2V, \quad [Z_{x_i}, V] = [Z_{y_i}, V] = 0 \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}\right.
\end{equation}
If we also take into account the form of the characteristic functions, we get in addition
\hypertarget{lie-tg-II-en-Kap-25-Eq-47}{}
\begin{equation}\tag{47}
\left\{\begin{gathered}
{}[Z_{x_i}, X_{\kappa j}] = 0, \quad [Z_{y_i}, Y_{\kappa j}] = 0 \\
{}[Z_{x_i}, T_{\kappa j}] = - \varepsilon_{ij} Z_{x_\kappa}, \quad [Z_{y_i}, T_{\kappa j}] = \varepsilon_{i\kappa} Z_{y_j} \\
{}[Z_{x_i}, Y_{\kappa j}] = - \varepsilon_{i\kappa} Z_{y_j} - \varepsilon_{ij} Z_{y_\kappa}, \quad [Z_{y_i}, X_{\kappa j}] = \varepsilon_{i\kappa} Z_{x_j} + \varepsilon_{ij} Z_{x_\kappa} \\
{}[Z_{x_i}, Z_{x_\kappa}] = 0, \quad [Z_{y_i}, Z_{x_\kappa}] = \varepsilon_{i\kappa} V, \quad [Z_{y_i}, Z_{y_\kappa}] = 0 \\
\range{i, \kappa = 1 \cdots n},
\end{gathered}\right.
\end{equation}
as well as relations \hyperlink{lie-tg-II-en-Kap-25-Eq-23}{(23)} on \hyperlink{lie-tg-II-en-S-486}{p.~486}.

\leavevmode \Folio{507}{Chapter 25}{lie-II-later}{\PrintNumber{507}{507}} The expression $[S_{i\kappa}, U]$ has the form $\lambda_{i\kappa} V$. In the identity
\[
\bigl[[S_{i\kappa}, S_{\nu\pi}],\, U\bigr] + \bigl[[S_{\nu\pi}, U],\, S_{i\kappa}\bigr] + \bigl[[U, S_{i\kappa}],\, S_{\nu\pi}\bigr] = 0,
\]
the last two terms therefore vanish identically by relations \hyperlink{lie-tg-II-en-Kap-25-Eq-46}{(46)}, so we always have
\[
\bigl[[S_{i\kappa}, S_{\nu\pi}],\, U\bigr] = 0.
\]
But now formulas \hyperlink{lie-tg-II-en-Kap-25-Eq-23}{(23)}, cited just above, show that every transformation $S_{\rho\tau}$ can, with a suitable choice of the transformations $S_{i\kappa}$ and $S_{\nu\pi}$, be written in the form $[S_{i\kappa}, S_{\nu\pi}]$. Thus $[S_{\rho\tau}, U]$ is always zero. On the other hand, by relations \hyperlink{lie-tg-II-en-Kap-25-Eq-47}{(47)} it follows at once from the identity
\[
\bigl[[Z_{x_i}, T_{ii}],\, U\bigr] + \bigl[[U, Z_{x_i}],\, T_{ii}\bigr] = 0
\]
that
\[
[Z_{x_i}, U] = \bigl[[U, Z_{x_i}],\, T_{ii}\bigr].
\]
But $[Z_{x_i}, U] = - Z_{x_i} + \mu_i V$, so
\[
[Z_{x_i}, U] = [Z_{x_i}, T_{ii}] = - Z_{x_i},
\]
and likewise $[Z_{y_i}, U] = - Z_{y_i}$. Thus we have
\hypertarget{lie-tg-II-en-Kap-25-Eq-48}{}
\begin{equation}\tag{48}
\left\{\begin{gathered}
{}[X_{i\kappa}, U] = [T_{i\kappa}, U] = [Y_{i\kappa}, U] = 0 \\
{}[Z_{x_i}, U] = - Z_{x_i}, \quad [Z_{y_i}, U] = - Z_{y_i} \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}\right.
\end{equation}

We must now try to normalize the infinitesimal transformations $N, Y_i, X_i$ so that the relations linking them to the other infinitesimal transformations and to one another are as simple as possible.

We have
\[
[N, U] = 2N + \sum \beta_{i\kappa} S_{i\kappa} + \sum \gamma_i \mathfrak{Z}_i + \delta U + \varepsilon V;
\]
or if we introduce
\[
N + \frac{1}{2}\left(\sum \beta_{i\kappa} S_{i\kappa} + \delta U\right) + \frac{1}{3}\sum \gamma_i \mathfrak{Z}_i + \frac{1}{4}\varepsilon V
\]
as the new $N$, then
\[
[N, U] = 2N.
\]
Further, we have
\[
[N, V] = U + \alpha V,
\]
but the identity
\[
\bigl[[N, V],\, U\bigr] - 2[V, N] - 2[N, V] = 0
\]
shows that $\alpha$ vanishes. If, moreover, we form the identity
\[
\bigl[[N, S_{i\kappa}],\, U\bigr] - 2[N, S_{i\kappa}] = 0,
\]
we find that $[N, S_{i\kappa}]$, which has the form \Folio{508}{Chapter 25}{lie-II-later}{\PrintNumber{508}{508}}
\[
\sum \lambda_{\nu\pi} S_{\nu\pi} + \sum \mu_\pi \mathfrak{Z}_\pi + \rho U + \sigma V,
\]
is zero. In short, we get
\hypertarget{lie-tg-II-en-Kap-25-Eq-49}{}
\begin{equation}\tag{49}
\left\{
\begin{gathered}
{}[N, U] = 2 N, \quad [N, V] = U \\
{}[N, X_{i\kappa}] = [N, T_{i\kappa}] = [N, Y_{i\kappa}] = 0 \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right. \Sic{2-K143} \end{equation}

We normalize the $Y_i$, $X_i$ so that
\hypertarget{lie-tg-II-en-Kap-25-Eq-50}{}
\begin{equation}\tag{50}
\begin{gathered}
{}[N, Z_{x_i}] = - X_i, \quad [N, Z_{y_i}] = - Y_i \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
holds. Then in the identity
\[
\bigl[[N, \mathfrak{Z}_i],\, S_{\kappa j}\bigr] + \bigl[[\mathfrak{Z}_i, S_{\kappa j}],\, N\bigr] + \bigl[[S_{\kappa j}, N],\, \mathfrak{Z}_i\bigr] = 0
\]
we can always calculate the last two terms, and so find the values of $[X_i, S_{\kappa j}]$ and $[Y_i, S_{\kappa j}]$, namely
\hypertarget{lie-tg-II-en-Kap-25-Eq-51}{}
\begin{equation}\tag{51}
\left\{
\begin{gathered}
\begin{aligned}
{}[X_i, X_{\kappa j}] &= 0, & [X_i, T_{\kappa j}] &= - \varepsilon_{ij} X_\kappa, & [X_i, Y_{\kappa j}] &= - \varepsilon_{i\kappa} Y_j - \varepsilon_{ij} Y_\kappa \\
{}[Y_i, Y_{\kappa j}] &= 0, & [Y_i, T_{\kappa j}] &= \varepsilon_{i\kappa} Y_j, & [Y_i, X_{\kappa j}] &= \varepsilon_{i\kappa} X_j + \varepsilon_{ij} X_\kappa
\end{aligned} \\
\range{i, \kappa, j = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
In just the same way, the identities
\begin{gather*}
\bigl[[N, \mathfrak{Z}_i],\, V\bigr] + \bigl[[\mathfrak{Z}_i, V],\, N\bigr] + \bigl[[V, N],\, \mathfrak{Z}_i\bigr] = 0 \\
\bigl[[N, \mathfrak{Z}_i],\, U\bigr] + \bigl[[\mathfrak{Z}_i, U],\, N\bigr] + \bigl[[U, N],\, \mathfrak{Z}_i\bigr] = 0
\end{gather*}
give the relations
\hypertarget{lie-tg-II-en-Kap-25-Eq-52}{}
\begin{equation}\tag{52}
\left\{
\begin{gathered}
\begin{aligned}
{}[X_i, V] &= - Z_{x_i}, & [Y_i, V] &= - Z_{y_i} \\
{}[X_i, U] &= X_i, & [Y_i, U] &= Y_i
\end{aligned} \\
\range{i = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}

The identity
\[
\bigl[[Y_i, Z_{y_\kappa}],\, T_{jj}\bigr] + \varepsilon_{\kappa j} [Z_{y_\kappa}, Y_i] - \varepsilon_{ij} [Y_i, Z_{y_\kappa}] = 0
\]
shows that in
\[
[Y_i, Z_{y_\kappa}] = \sum \alpha'_{\nu\pi} S_{\nu\pi} + \sum \beta'_\nu \mathfrak{Z}_\nu + \gamma' U + \delta' V
\]
all but one term drop out. Namely,
\[
[Y_i, Z_{y_\kappa}] = \alpha'_{i\kappa} Y_{i\kappa}.
\]
Further, we have
\begin{gather*}
\bigl[[N, Z_{y_i}],\, Z_{x_\kappa}\bigr] - \varepsilon_{i\kappa} [N, V] + [X_\kappa, Z_{y_i}] = 0 \\
\bigl[[Y_i, Z_{y_\kappa}],\, X_{\kappa\kappa}\bigr] - 2 [Y_i, Z_{x_\kappa}] - 2 \varepsilon_{i\kappa} [X_\kappa, Z_{y_\kappa}] = 0,
\end{gather*}
and hence
\begin{align*}
- [Y_i, Z_{x_\kappa}] + [X_\kappa, Z_{y_i}] &= \varepsilon_{i\kappa} U \\
{}[Y_i, Z_{x_\kappa}] + \varepsilon_{i\kappa} [X_\kappa, Z_{y_i}] &= \alpha'_{i\kappa} (1 + \varepsilon_{i\kappa}) T_{\kappa i}.
\end{align*}
Solving these equations, we get \Folio{509}{Chapter 25}{lie-II-later}{\PrintNumber{509}{509}}
\begin{align*}
{}[Y_i, Z_{x_\kappa}] &= \alpha'_{i\kappa} T_{\kappa i} - \frac{1}{2} \varepsilon_{i\kappa} U \\
{}[X_\kappa, Z_{y_i}] &= \alpha'_{i\kappa} T_{\kappa i} + \frac{1}{2} \varepsilon_{i\kappa} U.
\end{align*}
Finally, we write down the identity
\[
\bigl[[X_\kappa, Z_{y_i}],\, X_{ii}\bigr] - 2 [X_\kappa, Z_{x_i}] = 0
\]
and find from it
\[
[X_\kappa, Z_{x_i}] = \alpha'_{i\kappa} X_{i\kappa}.
\]
We determine the quantity $\alpha'_{i\kappa}$ with the help of the identity
\[
\bigl[[Y_i, Z_{y_\kappa}],\, Z_{x_\kappa}\bigr] - [Y_i, V] - \bigl[[Y_i, Z_{x_\kappa}],\, Z_{y_\kappa}\bigr] = 0.
\]
Working it out gives
\[
\alpha'_{i\kappa} (1 + \varepsilon_{i\kappa}) Z_{y_i} + Z_{y_i} + \alpha'_{i\kappa} Z_{y_i} + \frac{1}{2} \varepsilon_{i\kappa} Z_{y_\kappa} = 0,
\]
so $\alpha'_{i\kappa} = - \frac{1}{2}$, whether $i$ is equal to $\kappa$ or not.

Putting all this together, we now have
\hypertarget{lie-tg-II-en-Kap-25-Eq-53}{}
\begin{equation}\tag{53}
\left\{
\begin{gathered}
\begin{aligned}
{}[X_i, Z_{x_\kappa}] &= - \frac{1}{2} X_{i\kappa}, & [X_i, Z_{y_\kappa}] &= - \frac{1}{2} T_{i\kappa} + \frac{1}{2} \varepsilon_{i\kappa} U \\
{}[Y_i, Z_{y_\kappa}] &= - \frac{1}{2} Y_{i\kappa}, & [Y_i, Z_{x_\kappa}] &= - \frac{1}{2} T_{\kappa i} - \frac{1}{2} \varepsilon_{i\kappa} U
\end{aligned} \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}

The identities
\[
\bigl[[N, X_i],\, U\bigr] - 3 [N, X_i] = 0, \quad \bigl[[N, Y_i],\, U\bigr] - 3 [N, Y_i] = 0
\]
give at once $[N, X_i] = [N, Y_i] = 0$. Finally,
\begin{align*}
&\bigl[[N, Z_{y_i}],\, X_\kappa\bigr] + \frac{1}{2} [T_{\kappa i} - \varepsilon_{i\kappa} U,\; N] = 0 \\
&\bigl[[N, Z_{y_i}],\, Y_\kappa\bigr] + \frac{1}{2} [Y_{i\kappa},\; N] = 0
\end{align*}
also gives $[Y_i, X_\kappa] = \varepsilon_{i\kappa} N$, $[Y_i, Y_\kappa] = 0$, and likewise we find $[X_i, X_\kappa] = 0$. Thus the relations
\hypertarget{lie-tg-II-en-Kap-25-Eq-54}{}
\begin{equation}\tag{54}
\left\{
\begin{gathered}
{}[X_i, X_\kappa] = 0, \quad [Y_i, X_\kappa] = \varepsilon_{i\kappa} N, \quad [Y_i, Y_\kappa] = 0 \\
{}[N, X_i] = 0, \quad [N, Y_i] = 0 \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
hold.

The relations between the infinitesimal transformations of the groups we seek are now in the simple form we wanted. It remains to bring the infinitesimal transformations themselves into as simple a form as possible by choosing the variables suitably.

The $(n + 1)(2n + 1) + 1$ infinitesimal transformations $N$, $X_i$, $Y_i$, $X_{i\kappa}$, $T_{i\kappa}$, $Y_{i\kappa}$, $U$ evidently generate by themselves a group of the kind considered in the preceding paragraph. Thus by \hyperlink{lie-tg-II-en-Thm-79}{Theorem~79}, \hyperlink{lie-tg-II-en-S-504}{p.~504}, we can bring this group by a contact transformation of the space $z, x_1, \dots, x_n$ into the form \Folio{510}{Chapter 25}{lie-II-later}{\PrintNumber{510}{510}}
\begin{gather*}
N = - r, \quad X_i = - (q_i + x_i r), \quad Y_i = p_i \\
X_{i\kappa} = - (x_i q_\kappa + x_\kappa q_i + x_i x_\kappa r), \quad Y_{i\kappa} = y_i p_\kappa + y_\kappa p_i + y_i y_\kappa r \\
T_{i\kappa} = x_i p_\kappa - y_\kappa q_i, \quad U = \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \\
\range{i, \kappa = 1 \cdots n}.
\end{gather*}
Here, as we know, the transformations $N$, $X_i$, $Y_i$, $X_{i\kappa}$, $T_{i\kappa}$, $Y_{i\kappa}$, $U$ are all infinitesimal contact transformations of the space $z, x_1, \dots, x_n$.

In the new variables $x, y, z$, the infinitesimal transformation $Z_{y_i}$ takes a new form
\[
Z_{y_i} = \sum_{\nu=1}^n (\xi_{i\nu} p_\nu + \eta_{i\nu} q_\nu) + \zeta_i r,
\]
which must satisfy the relations
\begin{align*}
&[N, Z_{y_i}] = - p_i, \quad [Y_j, Z_{y_i}] = - \frac{1}{2} (y_i p_j + y_j p_i + y_i y_j r) \\
&[X_j, Z_{y_i}] = - \frac{1}{2} (x_j p_i - y_i q_j) + \frac{1}{2} \varepsilon_{ij} \left\{ \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right\} \\
&[U, Z_{y_i}] = \sum_{\nu=1}^n (\xi_{i\nu} p_\nu + \eta_{i\nu} q_\nu) + \zeta_i r.
\end{align*}
We therefore get for the $\xi_{i\nu}$, $\eta_{i\nu}$, $\zeta_i$ the differential equations
\begin{gather*}
\frac{\partial \xi_{i\nu}}{\partial z} = \varepsilon_{i\nu}, \quad \frac{\partial \eta_{i\nu}}{\partial z} = \frac{\partial \zeta_i}{\partial z} = 0 \\
\frac{\partial \xi_{i\nu}}{\partial x_j} = - \frac{1}{2} (\varepsilon_{i\nu} y_j + \varepsilon_{j\nu} y_i), \quad \frac{\partial \eta_{i\nu}}{\partial x_j} = 0, \quad \frac{\partial \zeta_i}{\partial x_j} = - \frac{1}{2} y_i y_j \\
\frac{\partial \xi_{i\nu}}{\partial y_j} + x_j \frac{\partial \xi_{i\nu}}{\partial z} = \frac{1}{2} (\varepsilon_{i\nu} x_j - \varepsilon_{ij} x_\nu) \\
\frac{\partial \eta_{i\nu}}{\partial y_j} + x_j \frac{\partial \eta_{i\nu}}{\partial z} = - \frac{1}{2} (\varepsilon_{\nu j} y_i + \varepsilon_{ij} y_\nu) \\
\frac{\partial \zeta_i}{\partial y_j} + x_j \frac{\partial \zeta_i}{\partial z} - \xi_{ij} = - \varepsilon_{ij} z \\
\sum_{j=1}^n \left( x_j \frac{\partial \xi_{i\nu}}{\partial x_j} + y_j \frac{\partial \xi_{i\nu}}{\partial y_j} \right) + 2 z \frac{\partial \xi_{i\nu}}{\partial z} = 2 \xi_{i\nu} \\
\sum_{j=1}^n \left( x_j \frac{\partial \eta_{i\nu}}{\partial x_j} + y_j \frac{\partial \eta_{i\nu}}{\partial y_j} \right) + 2 z \frac{\partial \eta_{i\nu}}{\partial z} = 2 \eta_{i\nu} \\
\sum_{j=1}^n \left( x_j \frac{\partial \zeta_i}{\partial x_j} + y_j \frac{\partial \zeta_i}{\partial y_j} \right) + 2 z \frac{\partial \zeta_i}{\partial z} = 3 \zeta_i
\end{gather*}
\Folio{511}{Chapter 25}{lie-II-later}{\PrintNumber{511}{511}} and find
\begin{gather*}
\xi_{i\nu} = \varepsilon_{i\nu} \left( z - \frac{1}{2} \sum_{j=1}^n x_j y_j \right) - \frac{1}{2} x_\nu y_i \\
\eta_{i\nu} = - \frac{1}{2} y_i y_\nu, \quad \zeta_i = - \frac{1}{2} y_i \sum_{j=1}^n x_j y_j,
\end{gather*}
so that
\[
Z_{y_i} = \left( z - \frac{1}{2} \sum_{j=1}^n x_j y_j \right) p_i - \frac{1}{2} y_i \left( \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + \sum_{j=1}^n x_j y_j \cdot r \right).
\]

The transformation $Z_{y_i}$ is an infinitesimal contact transformation. For if we form the infinitesimal contact transformation having the expression
\[
\sum_{\nu=1}^n y_\nu \xi_{i\nu} - \zeta_i = y_i \left( z - \frac{1}{2} \sum_{j=1}^n x_j y_j \right)
\]
as its characteristic function, we get precisely the infinitesimal transformation $Z_{y_i}$. Of course, $\frac{1}{2}[Z_{y_i}, X_{ii}] = Z_{x_i}$ is also an infinitesimal contact transformation, and since $X_{ii}$ has the characteristic function $x_i^2$, the characteristic function of $Z_{x_i}$ has the following form:
\[
\frac{1}{2} \left\{ y_i \left( z - \frac{1}{2} \sum_{j=1}^n x_j y_j \right),\; x_i^2 \right\} = x_i \left( z - \frac{1}{2} \sum_{j=1}^n x_j y_j \right).
\]
Finally, $[Z_{y_i}, Z_{x_i}] = V$ is also an infinitesimal contact transformation, with the characteristic function
\[
\left\{ y_i \left( z - \frac{1}{2} \sum_{j=1}^n x_j y_j \right),\; x_i \left( z - \frac{1}{2} \sum_{j=1}^n x_j y_j \right) \right\} = \left( z - \frac{1}{2} \sum_{j=1}^n x_j y_j \right)^2.
\]

We see, then, that a suitable contact transformation of the space transfers the infinitesimal transformations of the groups of contact transformations we seek to infinitesimal contact transformations with the characteristic functions
\hypertarget{lie-tg-II-en-Kap-25-Eq-55}{}
\begin{equation}\tag{55}
\boxed{\begin{gathered}
1, \quad x_i, \quad y_i, \quad z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \\
x_i x_\kappa, \quad x_i y_\kappa, \quad y_i y_\kappa \\
x_i \left( z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \right), \quad y_i \left( z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \right), \quad \left( z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \right)^2 \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}}.
\end{equation}
\Folio{512}{Chapter 25}{lie-II-later}{\PrintNumber{512}{512}} Moreover, it is easy to check that the characteristic functions \hyperlink{lie-tg-II-en-Kap-25-Eq-55}{(55)} satisfy all the relations set out above, provided we replace the sign $(\;)$ by $\{\;\}$. The infinitesimal contact transformations corresponding to the functions \hyperlink{lie-tg-II-en-Kap-25-Eq-55}{(55)} therefore satisfy these relations as well.

The characteristic functions \hyperlink{lie-tg-II-en-Kap-25-Eq-55}{(55)} define a group of contact transformations of the space $z, x_1, \dots, x_n$ with $(n + 1)(2n + 3)$ parameters. This group is irreducible, for it contains two irreducible subgroups, the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} on \hyperlink{lie-tg-II-en-S-500}{p.~500} and the group \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)} on \hyperlink{lie-tg-II-en-S-504}{p.~504}. Thus we have the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{80}\textit{If a finite continuous group of contact transformations of the space $z, x_1, \dots, x_n$, whose infinitesimal transformations behave regularly in the neighbourhood of $x_i = y_i = z = 0$\Sic{2-K144}, contains $(n + 2)(2n + 1)$ infinitesimal transformations of the form}
\begin{gather*}
p_i + \cdots, \quad q_i + \cdots, \quad r + \cdots, \quad \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r + \cdots \\
x_i q_\kappa + x_\kappa q_i + \cdots, \quad x_i p_\kappa - y_\kappa q_i + \cdots, \quad y_i p_\kappa + y_\kappa p_i + \cdots \\
z p_i + \cdots, \quad z q_i + \cdots \\
\range{i, \kappa = 1 \cdots n},
\end{gather*}
\textit{then it is $(n + 1)(2n + 3)$-term and contains, besides the transformations given, one more of the form}
\[
\sum_{\nu=1}^n (z x_\nu p_\nu + z y_\nu q_\nu) + z^2 r + \cdots.
\]
\textit{It is moreover irreducible and is similar to the irreducible group of contact transformations}
\hypertarget{lie-tg-II-en-Kap-25-Eq-56}{}
\begin{equation}\tag{56}
\boxed{\begin{gathered}
p_i, \quad q_i + x_i r, \quad r, \quad \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \\
x_i q_\kappa + x_\kappa q_i + x_i x_\kappa r, \quad x_i p_\kappa - y_\kappa q_i, \quad y_i p_\kappa + y_\kappa p_i + y_i y_\kappa r \\
\left( z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \right) (p_i + y_i r) - \frac{1}{2} y_i \left( \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) \\
\left( z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \right) q_i + \frac{1}{2} x_i \left( \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) \\
\left( z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \right)^2 r - \left( z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \right) \left( \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \right) \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}}
\end{equation}
\Folio{513}{Chapter 25}{lie-II-later}{\PrintNumber{513}{513}} \textit{by a contact transformation of the space $z, x_1, \dots, x_n$. The characteristic functions of the infinitesimal contact transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)} have the form \hyperlink{lie-tg-II-en-Kap-25-Eq-55}{(55)}.}

Since equation
\[
\frac{\partial f}{\partial z} = 0
\]
is the only complete system in the variables $x, y, z$ admitting the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} on \hyperlink{lie-tg-II-en-S-500}{p.~500}, and since this equation evidently does not remain invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)}, we see \textit{that the group \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)}, as a group on the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, is primitive.} We should also mention that apart from the equation
\[
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\]
there is no Pfaffian equation that remains invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)}.

We have now completed the task we set ourselves on \hyperlink{lie-tg-II-en-S-470}{p.~470}: we have found all the groups of contact transformations defined there. We can therefore say:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{81}\textit{If we interpret the finite continuous group of contact transformations $G$ of the space $z, x_1, \dots, x_n$ as a group of point transformations of the $(2n + 1)$-times extended space $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$, and require that $G$, as a group on this latter space, first be transitive and second, when a point $z^0,\allowbreak{} x_1^0, \dots, x_n^0,\allowbreak{} y_1^0, \dots, y_n^0$ in general position is fixed, transform in as general a way as possible the $\infty^{2n-1}$ directions of the plane bundle of directions that the Pfaffian equation}
\[
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\]
\textit{associates to this point, we find the following: The group of contact transformations $G$ is irreducible and has either $(n + 1)(2n + 1)$ or $(n + 1)(2n + 1) + 1$ or, finally, $(n + 1)(2n + 3)$ parameters, and is similar to one of the three irreducible groups of contact transformations, \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} on \hyperlink{lie-tg-II-en-S-500}{p.~500}, \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)} on \hyperlink{lie-tg-II-en-S-504}{p.~504}, or \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)} on \hyperlink{lie-tg-II-en-S-512}{p.~512}, by a contact transformation of the space $z, x_1, \dots, x_n$.}

We will now look a little more closely at the groups of contact transformations we have found.

\par\Needspace{5\baselineskip}
\Folio{514}{Chapter 25}{lie-II-later}{\PrintNumber{514}{514}}

\LiePar{lie-tg-II-en}{120}

The three groups of contact transformations of the space $z, x_1, \dots, x_n$ that we have found are all irreducible. Under none of them, then, does a family of $\infty^{n+1}$ element-$M_n$'s of the space $z, x_1, \dots, x_n$ remain invariant if its elements $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$ satisfy no relation of the form
\[
\Omega(z,\; x_1, \dots, x_n,\; y_1, \dots, y_n) = 0
\]
(cf. \hyperlink{lie-tg-II-en-S-376}{p.~376}). On the other hand, there may very well be other families of element-$M_n$'s that remain invariant under our groups. In particular, we should like to know which of these families contain as few parameters as possible. We will settle this question completely, at least in the case where the invariant family of element-$M_n$'s consists entirely of $n$-times extended point manifolds of the form
\[
z = \Phi(x_1, \dots, x_n).
\]

If a family of point manifolds of the space $z, x_1, \dots, x_n$ admits the group of contact transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} on \hyperlink{lie-tg-II-en-S-500}{p.~500}, it admits in particular all the infinitesimal point transformations of the space $z, x_1, \dots, x_n$ contained in this group, and thus, among others, the following:
\hypertarget{lie-tg-II-en-Kap-25-Eq-57}{}
\begin{gather}
\frac{\partial f}{\partial z}, \quad x_i \frac{\partial f}{\partial z}, \quad x_i x_\kappa \frac{\partial f}{\partial z} \tag{57} \\
\range{i, \kappa = 1 \cdots n}. \notag
\end{gather}
If, then, $z = \Phi(x_1, \dots, x_n)$ is a manifold in the family, all the manifolds that come from $z = \Phi$ by executing the one-term groups \hyperlink{lie-tg-II-en-Kap-25-Eq-57}{(57)} must also belong to the family. Thus, besides $z = \Phi$, the family must contain all manifolds of the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-58}{}
\begin{equation}\tag{58}
z = \Phi(x_1, \dots, x_n) + a + \sum_{i=1}^n b_i x_i + \sum_{i=1}^n \sum_{\kappa=1}^i c_{i\kappa} x_i x_\kappa,
\end{equation}
where the $a,\allowbreak{} b_i,\allowbreak{} c_{i\kappa}$ are arbitrary parameters.

This proves that our group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} leaves no family of manifolds of the form
\[
z = \Phi(x_1, \dots, x_n,\; a_1,\; a_2, \dots)
\]
invariant in which the number of parameters $a_1, a_2, \dots$ is less than \Folio{515}{Chapter 25}{lie-II-later}{\PrintNumber{515}{515}}
\[
1 + n + \frac{n(n + 1)}{2} = \frac{(n + 1)(n + 2)}{2}.
\]
But perhaps there are invariant families with exactly $\frac{1}{2}(n + 1)(n + 2)$ parameters. We must find out.

If there is an invariant family with $\frac{1}{2}(n + 1)(n + 2)$ parameters, it must necessarily have form \hyperlink{lie-tg-II-en-Kap-25-Eq-58}{(58)}, with the function $\Phi$ independent of the parameters $a,\allowbreak{} b_i,\allowbreak{} c_{i\kappa}$. Now the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} contains, besides the infinitesimal point transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-57}{(57)}, the following:
\hypertarget{lie-tg-II-en-Kap-25-Eq-59}{}
\begin{equation}\tag{59}
\frac{\partial f}{\partial x_\mu}, \quad x_\nu \frac{\partial f}{\partial x_\mu} \range{\mu, \nu = 1 \cdots n}.
\end{equation}
But for the family \hyperlink{lie-tg-II-en-Kap-25-Eq-58}{(58)} to admit the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-59}{(59)}, it is necessary and sufficient, by Vol.~I, p.~467, that there be certain infinitesimal transformations $A_\mu f,\allowbreak{} A_{\nu\mu} f$ in the $\frac{1}{2}(n + 1)(n + 2)$ variables $a,\allowbreak{} b_i,\allowbreak{} c_{i\kappa}$ such that equation \hyperlink{lie-tg-II-en-Kap-25-Eq-58}{(58)}, in the variables $x_1, \dots, x_n,\allowbreak{} a,\allowbreak{} b_i,\allowbreak{} c_{i\kappa}$, admits the infinitesimal transformations
\[
\frac{\partial f}{\partial x_\mu} + A_\mu f, \quad x_\nu \frac{\partial f}{\partial x_\mu} + A_{\nu\mu} f.
\]
Taking into account that $\Phi$ does not depend on the $a,\allowbreak{} b_i,\allowbreak{} c_{i\kappa}$, we see first that the $A_\mu f$ and $A_{\nu\mu} f$ must give the $a,\allowbreak{} b_i,\allowbreak{} c_{i\kappa}$ infinitesimal increments depending linearly on the $a,\allowbreak{} b_i,\allowbreak{} c_{i\kappa}$. At the same time we see that the function $\Phi$ must satisfy conditions of the form
\begin{align*}
\frac{\partial \Phi}{\partial x_\mu} &= \alpha + \sum_{i=1}^n \beta_i x_i + \sum_{i=1}^n \sum_{\kappa=1}^i \gamma_{i\kappa} x_i x_\kappa \\
x_\nu \frac{\partial \Phi}{\partial x_\mu} &= \alpha' + \sum_{i=1}^n \beta'_i x_i + \sum_{i=1}^n \sum_{\kappa=1}^i \gamma'_{i\kappa} x_i x_\kappa,
\end{align*}
where the $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \alpha',\allowbreak{} \beta',\allowbreak{} \gamma'$ denote constants. Thus $\Phi$ itself has the form
\[
\Phi = \alpha'' + \sum_{i=1}^n \beta''_i x_i + \sum_{i=1}^n \sum_{\kappa=1}^i \gamma''_{i\kappa} x_i x_\kappa,
\]
and we find that any invariant family with $\frac{1}{2}(n + 1)(n + 2)$ parameters that may exist must have the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-60}{}
\begin{equation}\tag{60}
z = \mathfrak{a} + \sum_{i=1}^n \mathfrak{b}_i x_i + \sum_{i,\,\kappa}^{1 \cdots n} \mathfrak{c}_{i\kappa} x_i x_\kappa,
\end{equation}
where we may assume $\mathfrak{c}_{i\kappa} = \mathfrak{c}_{\kappa i}$. In any event, it is then certain that the family \hyperlink{lie-tg-II-en-Kap-25-Eq-60}{(60)} \Folio{516}{Chapter 25}{lie-II-later}{\PrintNumber{516}{516}} remains invariant under the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-57}{(57)} and \hyperlink{lie-tg-II-en-Kap-25-Eq-59}{(59)}.

Equation~\hyperlink{lie-tg-II-en-Kap-25-Eq-60}{(60)} with the parameters $\mathfrak{a},\allowbreak{} \mathfrak{b}_i,\allowbreak{} \mathfrak{c}_{i\kappa}$ gives the most general solution of the following system of differential equations:
\hypertarget{lie-tg-II-en-Kap-25-Eq-61}{}
\begin{equation}\tag{61}
\frac{\partial^3 z}{\partial x_i \partial x_\kappa \partial x_j} = 0 \range{i, \kappa, j = 1 \cdots n}.
\end{equation}
It follows that the system \hyperlink{lie-tg-II-en-Kap-25-Eq-61}{(61)} admits the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-57}{(57)} and \hyperlink{lie-tg-II-en-Kap-25-Eq-59}{(59)}. If, on the other hand, we want to know whether the family of manifolds \hyperlink{lie-tg-II-en-Kap-25-Eq-60}{(60)} also admits the remaining infinitesimal transformations
\hypertarget{lie-tg-II-en-Kap-25-Eq-62}{}
\begin{equation}\tag{62}
y_i \frac{\partial f}{\partial x_\kappa} + y_\kappa \frac{\partial f}{\partial x_i} + y_i y_\kappa \frac{\partial f}{\partial z} \range{i, \kappa = 1 \cdots n}
\end{equation}
of the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}, we need only investigate whether the system of differential equations \hyperlink{lie-tg-II-en-Kap-25-Eq-61}{(61)} admits these infinitesimal transformations. To this end we consider $z$ as a function of $x_1, \dots, x_n$, so that
\[
y_1 = \frac{\partial z}{\partial x_1}, \dots, y_n = \frac{\partial z}{\partial x_n},
\]
and we prolong the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-62}{(62)} by including the second and third differential quotients of $z$ (cf. \hyperlink{lie-tg-II-en-Kap-22}{Chap.~22}). We find that under the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-62}{(62)} the third differential quotients of $z$ acquire infinitesimal increments that vanish by virtue of equations \hyperlink{lie-tg-II-en-Kap-25-Eq-61}{(61)}. In other words, the system of equations \hyperlink{lie-tg-II-en-Kap-25-Eq-61}{(61)} admits the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-62}{(62)}. Since, by what we have already shown, it admits all the other infinitesimal transformations of the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}, it remains invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} as a whole. In exactly the same way we can see that the system of equations \hyperlink{lie-tg-II-en-Kap-25-Eq-61}{(61)} also remains invariant under our other two groups of contact transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)} and \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)}.

This proves the following important theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{82}\textit{The three irreducible groups of contact transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} on \hyperlink{lie-tg-II-en-S-500}{p.~500}, \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)} on \hyperlink{lie-tg-II-en-S-504}{p.~504}, and \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)} on \hyperlink{lie-tg-II-en-S-512}{p.~512} leave invariant no family}
\[
z = \Phi(x_1, \dots, x_n,\; a_1,\; a_2, \dots)
\]
\textit{of $n$-times extended point manifolds of the space $z, x_1, \dots, x_n$ with fewer than $\frac{1}{2}(n + 1)(n + 2)$ parameters, and only one family with exactly $\frac{1}{2}(n + 1)(n + 2)$ parameters, namely the family} \Folio{517}{Chapter 25}{lie-II-later}{\PrintNumber{517}{517}}
\begin{equation}\tag{60}
z = \mathfrak{a} + \sum_{i=1}^n \mathfrak{b}_i x_i + \sum_{i,\,\kappa}^{1 \cdots n} \mathfrak{c}_{i\kappa} x_i x_\kappa;
\end{equation}
\textit{it consists of all $n$-times extended manifolds of second order that have in common an infinitely far element in the space $z, x_1, \dots, x_n$.}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{121}

If we use a contact transformation of the space $z, x_1, \dots, x_n$ to introduce new variables into an irreducible group of contact transformations of that space, we naturally get another group of contact transformations that is irreducible. Now among the infinitely many different forms that the irreducible group of contact transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)} on \hyperlink{lie-tg-II-en-S-512}{p.~512} can take in this way, there is one of remarkable simplicity. We already saw this on \hyperlink{lie-tg-II-en-S-440}{p.~440} f. in the special case $n = 1$, but it holds for arbitrary $n$ as well.

To carry out the promised change of form of the group \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)}, let us first write this group as a group of homogeneous contact transformations in the $2n + 2$ variables $x'_1, \dots, x'_{n+1},\allowbreak{} p'_1, \dots, p'_{n+1}$. We therefore set
\begin{gather*}
x_1 = x'_1, \dots, x_n = x'_n, \quad z = x'_{n+1} \\
y_1 = -\frac{p'_1}{p'_{n+1}}, \dots, y_n = -\frac{p'_n}{p'_{n+1}},
\end{gather*}
express all the characteristic functions \hyperlink{lie-tg-II-en-Kap-25-Eq-55}{(55)} of the infinitesimal transformations of our group in terms of $x'_1, \dots, x'_{n+1},\allowbreak{} p'_1, \dots, p'_{n+1}$, and multiply each of the resulting functions by $p'_{n+1}$ (cf. \hyperlink{lie-tg-II-en-S-273}{p.~273}, Proposition~10). We introduce new variables $\mathfrak{x}_1, \dots, \mathfrak{x}_{n+1},\allowbreak{} \mathfrak{p}_1, \dots, \mathfrak{p}_{n+1}$ into the resulting group of homogeneous contact transformations by means of the homogeneous contact transformation
\hypertarget{lie-tg-II-en-Kap-25-Eq-63}{}
\begin{gather}
\left\{
\begin{gathered}
x'_i = 2\mathfrak{x}_i \sqrt{\frac{\mathfrak{p}_i}{\mathfrak{p}_{n+1}}}, \quad x'_{n+1} = \mathfrak{x}_{n+1} - \sum_{\nu=1}^n \mathfrak{x}_\nu \frac{\mathfrak{p}_\nu}{\mathfrak{p}_{n+1}} \\
p'_i = \sqrt{\mathfrak{p}_i \mathfrak{p}_{n+1}}, \quad p'_{n+1} = \mathfrak{p}_{n+1}
\end{gathered}
\right. \tag{63} \\
\range{i = 1 \cdots n}. \notag
\end{gather}
Our group then appears in the following remarkable form
\hypertarget{lie-tg-II-en-Kap-25-Eq-64}{}
\begin{equation}\tag{64}
\boxed{\begin{gathered}
\sqrt{\mathfrak{p}_i \mathfrak{p}_\kappa}, \quad \mathfrak{x}_i \sqrt{\mathfrak{p}_i \mathfrak{p}_\kappa}, \quad \mathfrak{x}_i \mathfrak{x}_\kappa \sqrt{\mathfrak{p}_i \mathfrak{p}_\kappa} \\
\range{i, \kappa = 1 \cdots n + 1}
\end{gathered}},
\end{equation}
which has the advantage of a certain symmetry.

\leavevmode \Folio{518}{Chapter 25}{lie-II-later}{\PrintNumber{518}{518}} We saw above that the group \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)} leaves invariant a family of $n$-times extended point manifolds of the space $z, x_1, \dots, x_n$, namely
\[
z = a + \sum_{i=1}^n b_i x_i + \frac{1}{4} \sum_{i,\,\kappa}^{1 \cdots n} c_{i\kappa} x_i x_\kappa.
\]
If we write this family as a family of element-$M_n$'s of the space $z, x_1, \dots, x_n$, using the homogeneous element coordinates $x_1', \dots, x_{n+1}',\; p_1', \dots, p_{n+1}'$ defined above, it takes the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-65}{}
\begin{equation}\tag{65}
\begin{gathered}
\left\{
\begin{aligned}
x_{n+1}' &= a + \sum_{i=1}^n b_i x_i' + \frac{1}{4} \sum_{i,\,\kappa}^{1 \cdots n} c_{i\kappa} x_i' x_\kappa' \\
\frac{-p_\nu'}{p_{n+1}'} &= b_\nu + \frac{1}{2} \sum_{\kappa=1}^n c_{\nu\kappa} x_\kappa'
\end{aligned}
\right. \\
\range{\nu = 1 \cdots n},
\end{gathered}
\end{equation}
where we have used the relation $c_{i\kappa} = c_{\kappa i}$. If we apply the homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-25-Eq-63}{(63)} to these equations, we get the equations
\hypertarget{lie-tg-II-en-Kap-25-Eq-66}{}
\begin{equation}\tag{66}
\begin{gathered}
\left\{
\begin{aligned}
\mathfrak{x}_{n+1} - \sum_{i=1}^n \mathfrak{x}_i \frac{\mathfrak{p}_i}{\mathfrak{p}_{n+1}} &= a + 2 \sum_{i=1}^n b_i \mathfrak{x}_i \sqrt{\frac{\mathfrak{p}_i}{\mathfrak{p}_{n+1}}} + \\
&\quad + \sum_{i,\,\kappa}^{1 \cdots n} c_{i\kappa} \mathfrak{x}_i \mathfrak{x}_\kappa \sqrt{\frac{\mathfrak{p}_i}{\mathfrak{p}_{n+1}}} \cdot \sqrt{\frac{\mathfrak{p}_\kappa}{\mathfrak{p}_{n+1}}} \\
-\sqrt{\frac{\mathfrak{p}_\nu}{\mathfrak{p}_{n+1}}} &= b_\nu + \sum_{\kappa=1}^n c_{\nu\kappa} \mathfrak{x}_\kappa \sqrt{\frac{\mathfrak{p}_\kappa}{\mathfrak{p}_{n+1}}}
\end{aligned}
\right. \\
\range{\nu = 1 \cdots n},
\end{gathered}
\end{equation}
which naturally represent a family of element-$M_n$'s of the space $\mathfrak{x}_1, \dots, \mathfrak{x}_{n+1}$ that remains invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-64}{(64)}. Since, moreover, eliminating the $\mathfrak{p}$ from the equations just written gives only one relation between the $\mathfrak{x}$, this family of element-$M_n$'s must again consist of $n$-times extended point manifolds.

There is no difficulty in giving the equation of this family of point manifolds; we can even put it in quite an elegant form.

For the first of equations \hyperlink{lie-tg-II-en-Kap-25-Eq-66}{(66)} can be replaced by the following:
\[
\mathfrak{x}_{n+1} = a + \sum_{i=1}^n b_i \mathfrak{x}_i \sqrt{\frac{\mathfrak{p}_i}{\mathfrak{p}_{n+1}}}.
\]
\Folio{519}{Chapter 25}{lie-II-later}{\PrintNumber{519}{519}} If we combine this with the remaining $n$ equations and eliminate the $\mathfrak{p}$, we get
\[
\begin{vmatrix}
c_{11}\mathfrak{x}_1 + 1 & c_{12}\mathfrak{x}_2 & \cdot & c_{1n}\mathfrak{x}_n & b_1 \\
c_{21}\mathfrak{x}_1 & c_{22}\mathfrak{x}_2 + 1 & \cdot & c_{2n}\mathfrak{x}_n & b_2 \\
\cdot & \cdot & \cdot & \cdot & \cdot \\
c_{n1}\mathfrak{x}_1 & c_{n2}\mathfrak{x}_2 & \cdot & c_{nn}\mathfrak{x}_n + 1 & b_n \\
b_1\mathfrak{x}_1 & b_2\mathfrak{x}_2 & \cdot & b_n\mathfrak{x}_n & a - \mathfrak{x}_{n+1}
\end{vmatrix} = 0.
\]
To make the left-hand side more symmetric, we set
\begin{gather*}
\frac{b_i}{\sqrt{a}} = \mathfrak{c}_{i,n+1}, \quad c_{i\kappa} - \mathfrak{c}_{i,n+1}\mathfrak{c}_{\kappa,n+1} = \mathfrak{c}_{i\kappa} \\
-\frac{1}{a} = \mathfrak{c}_{n+1,n+1}.
\end{gather*}
Our equation then becomes simply
\hypertarget{lie-tg-II-en-Kap-25-Eq-67}{}
\begin{equation}\tag{67}
\begin{vmatrix}
\mathfrak{c}_{11}\mathfrak{x}_1 + 1 & \mathfrak{c}_{12}\mathfrak{x}_2 & \cdot & \cdot & \mathfrak{c}_{1,n+1}\mathfrak{x}_{n+1} \\
\mathfrak{c}_{21}\mathfrak{x}_1 & \mathfrak{c}_{22}\mathfrak{x}_2 + 1 & \cdot & \cdot & \mathfrak{c}_{2,n+1}\mathfrak{x}_{n+1} \\
\cdot & \cdot & & \cdot & \cdot \\
\cdot & \cdot & \cdot & \cdot & \cdot \\
\mathfrak{c}_{n+1,1}\mathfrak{x}_1 & \mathfrak{c}_{n+1,2}\mathfrak{x}_2 & \cdot & \cdot & \mathfrak{c}_{n+1,n+1}\mathfrak{x}_{n+1} + 1
\end{vmatrix} = 0, \Sic{2-K145} \end{equation}
where $\mathfrak{c}_{i\kappa} = \mathfrak{c}_{\kappa i}$.

Equation~\hyperlink{lie-tg-II-en-Kap-25-Eq-67}{(67)} represents a family of $n$-times extended point manifolds of the space $\mathfrak{x}_1, \dots, \mathfrak{x}_{n+1}$ that depends on $\frac{1}{2}(n + 1)(n + 2)$ parameters and remains invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-64}{(64)} of homogeneous contact transformations of this space.

For the group \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)} of contact transformations, we left open whether it leaves invariant any families of element-$M_n$'s of the space $z, x_1, \dots, x_n$ that do not consist of $n$-times extended point manifolds of the space $z, x_1, \dots, x_n$. For the group \hyperlink{lie-tg-II-en-Kap-25-Eq-64}{(64)}, on the other hand, we can answer the corresponding question without difficulty. In fact, the following holds:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{83}\textit{Every family of element-$M_n$'s of the space $\mathfrak{x}_1, \dots, \mathfrak{x}_{n+1}$ that is invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-64}{(64)} of contact transformations consists of $n$-times extended point manifolds of this space.}

\emph{Proof}. By Proposition~3, \hyperlink{lie-tg-II-en-S-84}{p.~84}, and \hyperlink{lie-tg-II-en-S-108}{pp.~108} ff., every element-$M_n$ of the space $\mathfrak{x}_1, \dots, \mathfrak{x}_{n+1}$ can be defined by a number of equations in the $\mathfrak{x}$ alone. Let, then, \Folio{520}{Chapter 25}{lie-II-later}{\PrintNumber{520}{520}}
\[
\mathfrak{x}_\mu - \psi_\mu(\mathfrak{x}_{m+1}, \dots, \mathfrak{x}_{n+1}) = 0 \range{\mu = 1 \cdots m}
\]
be any element-$M_n$ belonging to a family of element-$M_n$'s invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-64}{(64)}. Then all the element-$M_n$'s of the form
\[
\mathfrak{x}_\mu - \psi_\mu(\mathfrak{x}_{m+1}, \dots, \mathfrak{x}_{n+1}) = a_\mu \range{\mu = 1 \cdots m}
\]
also belong to this family, since the family admits all the finite transformations of the $m$ one-term groups
\[
(\mathfrak{p}_\mu, f)_{\mathfrak{x}\mathfrak{p}} = \frac{\partial f}{\partial \mathfrak{x}_\mu} \range{\mu = 1 \cdots m}.
\]
It follows that every family of element-$M_n$'s invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-64}{(64)} contains at least as many parameters as equations in the $\mathfrak{x}$ alone are needed to represent it, and that these equations can be solved with respect to that many of the parameters that occur.

Let
\hypertarget{lie-tg-II-en-Kap-25-Eq-68}{}
\begin{equation}\tag{68}
\begin{gathered}
\varphi_\mu(\mathfrak{x}_1, \dots, \mathfrak{x}_{n+1},\; a_{m+1},\; a_{m+2}, \dots) = a_\mu \\
\range{\mu = 1 \cdots m}
\end{gathered}
\end{equation}
then be an invariant family of element-$M_n$'s, and suppose that equations \hyperlink{lie-tg-II-en-Kap-25-Eq-68}{(68)} can be solved with respect to $\mathfrak{x}_1, \dots, \mathfrak{x}_m$. The number $m$ is necessarily less than $n + 1$, since the totality of points of the space $\mathfrak{x}_1, \dots, \mathfrak{x}_{n+1}$ plainly does not remain invariant under the group \hyperlink{lie-tg-II-en-Kap-25-Eq-64}{(64)}.

Now, on the other hand, consider the family of $\infty^{n+1-m}$ plane $m$-times extended point manifolds
\hypertarget{lie-tg-II-en-Kap-25-Eq-69}{}
\begin{equation}\tag{69}
\mathfrak{x}_{m+1} = b_{m+1}, \dots, \mathfrak{x}_{n+1} = b_{n+1}.
\end{equation}
The group \hyperlink{lie-tg-II-en-Kap-25-Eq-64}{(64)} contains a subgroup that leaves each of these $\infty^{n+1-m}$ manifolds fixed, namely the subgroup
\hypertarget{lie-tg-II-en-Kap-25-Eq-70}{}
\begin{equation}\tag{70}
\begin{gathered}
\sqrt{\mathfrak{p}_i \mathfrak{p}_\kappa}, \quad \mathfrak{x}_i \sqrt{\mathfrak{p}_i \mathfrak{p}_\kappa}, \quad \mathfrak{x}_i \mathfrak{x}_\kappa \sqrt{\mathfrak{p}_i \mathfrak{p}_\kappa} \\
\range{i, \kappa = 1 \cdots m},
\end{gathered}
\end{equation}
which plays exactly the same role for each of these manifolds as the group \hyperlink{lie-tg-II-en-Kap-25-Eq-64}{(64)} does for the space $\mathfrak{x}_1, \dots, \mathfrak{x}_{n+1}$.

Naturally, the family of element-$M_n$'s \hyperlink{lie-tg-II-en-Kap-25-Eq-68}{(68)} also remains invariant under the subgroup \hyperlink{lie-tg-II-en-Kap-25-Eq-70}{(70)}. But in general each element-$M_n$ of the family \hyperlink{lie-tg-II-en-Kap-25-Eq-68}{(68)} cuts each plane point manifold of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-69}{(69)} in only one isolated point; and conversely, through every point of a plane manifold\Sic{2-K146} of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-69}{(69)} there always passes at least one element-$M_n$ of the family \hyperlink{lie-tg-II-en-Kap-25-Eq-68}{(68)}. Consequently, the subgroup \hyperlink{lie-tg-II-en-Kap-25-Eq-70}{(70)} must permute the points of each plane manifold of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-69}{(69)} among themselves. But this happens only \Folio{521}{Chapter 25}{lie-II-later}{\PrintNumber{521}{521}} when $m = 1$, for if $m > 1$, \hyperlink{lie-tg-II-en-Kap-25-Eq-70}{(70)} is an irreducible group of contact transformations of an $m$-times extended plane manifold of the form \hyperlink{lie-tg-II-en-Kap-25-Eq-69}{(69)} and does not leave the totality of points of this manifold invariant.

This proves our theorem.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{122}

In the special case $n = 1$, we have already determined the invariant subgroups of the three groups \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}, \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)}, and \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)} (see \hyperlink{lie-tg-II-en-S-434}{pp.~434} ff.). For arbitrary $n$, a very similar calculation gives the answer, so we will be content to set out the results of that calculation:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{84}\textit{Of the three irreducible groups of contact transformations \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)} on \hyperlink{lie-tg-II-en-S-500}{p.~500}, \hyperlink{lie-tg-II-en-Kap-25-Eq-44}{(44)} on \hyperlink{lie-tg-II-en-S-504}{p.~504}, and \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)} on \hyperlink{lie-tg-II-en-S-512}{p.~512} of the space $z, x_1, \dots, x_n$, the first contains two invariant subgroups, namely}
\[
p_i, \quad q_i + x_i r, \quad r \range{i = 1 \cdots n} \quad \text{\textit{and}} \quad r;
\]
\textit{the second contains four: first the group \hyperlink{lie-tg-II-en-Kap-25-Eq-30}{(30)}, and in addition the following three}
\begin{gather*}
p_i, \quad q_i + x_i r, \quad r, \quad \sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2zr \range{i = 1 \cdots n} \\
p_i, \quad q_i + x_i r, \quad r \range{i = 1 \cdots n} \\
r;
\end{gather*}
\textit{finally, the third contains no invariant subgroup at all and is therefore simple.}

The arguments of \hyperlink{lie-tg-II-en-Par-109}{\S~109}, \hyperlink{lie-tg-II-en-S-445}{pp.~445} ff., can also be extended without difficulty to the case of arbitrary $n$. We will, however, be as brief as possible about this.

If we regard the irreducible group \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)} of contact transformations on \hyperlink{lie-tg-II-en-S-512}{p.~512} as a group of point transformations of the space $x_1, \dots, x_n,\; y_1, \dots, y_n,\; z$ and use the point transformation
\hypertarget{lie-tg-II-en-Kap-25-Eq-71}{}
\begin{equation}\tag{71}
\begin{gathered}
x_i' = x_i, \quad y_i' = \frac{1}{2} y_i, \quad z' = z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
to introduce the new variables $x', y', z'$ into this group, we get the following group of point transformations of the space $x_1', \dots, x_n',\; y_1', \dots, y_n',\; z'$: \Folio{522}{Chapter 25}{lie-II-later}{\PrintNumber{522}{522}}
\hypertarget{lie-tg-II-en-Kap-25-Eq-72}{}
\begin{equation}\tag{72}
\boxed{
\begin{gathered}
p_i' - y_i' r', \quad q_i' + x_i' r', \quad r', \quad \sum_{\nu=1}^n (x_\nu' p_\nu' + y_\nu' q_\nu') + 2 z' r' \\
x_i' q_\kappa' + x_\kappa' q_i', \quad x_i' p_\kappa' - y_\kappa' q_i', \quad y_i' p_\kappa' + y_\kappa' p_i' \\
z' p_i' - y_i' \left( \sum_{\nu=1}^n (x_\nu' p_\nu' + y_\nu' q_\nu') + z' r' \right) \\
z' q_i' + x_i' \left( \sum_{\nu=1}^n (x_\nu' p_\nu' + y_\nu' q_\nu') + z' r' \right) \\
z' \left( \sum_{\nu=1}^n (x_\nu' p_\nu' + y_\nu' q_\nu') + z' r' \right) \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}
}.
\end{equation}
At the same time, the Pfaffian equation
\[
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\]
takes the form
\hypertarget{lie-tg-II-en-Kap-25-Eq-73}{}
\begin{equation}\tag{73}
dz' + \sum_{\nu=1}^n (x_\nu' dy_\nu' - y_\nu' dx_\nu') = 0
\end{equation}
in the new variables.

The group \hyperlink{lie-tg-II-en-Kap-25-Eq-72}{(72)}, which consists entirely of \textit{projective} transformations, naturally leaves the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-25-Eq-73}{(73)} invariant, but no other Pfaffian equation. It is also the largest continuous projective group of the space $x', y', z'$ that leaves equation \hyperlink{lie-tg-II-en-Kap-25-Eq-73}{(73)} invariant. The latter follows because the irreducible group \hyperlink{lie-tg-II-en-Kap-25-Eq-56}{(56)} of contact transformations is not contained in any larger finite continuous group of contact transformations. For if such a larger group existed, we would necessarily have found it in our earlier investigations.

If we extend the terminology customary in space of three dimensions to space of $2n + 1$ dimensions, we can say that the Pfaffian equation \hyperlink{lie-tg-II-en-Kap-25-Eq-73}{(73)} represents a \textit{linear complex} of the space $x_1', \dots, x_n',\; y_1', \dots, y_n',\; z'$. The group \hyperlink{lie-tg-II-en-Kap-25-Eq-72}{(72)} would then be called the projective group of the linear complex \hyperlink{lie-tg-II-en-Kap-25-Eq-73}{(73)}.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{523}{Chapter 26}{lie-II-later}{\PrintNumber{523}{523}}

\LieKapitel{lie-tg-II-en}{26}{Generalities on the Determination of Finite Continuous Groups of Contact Transformations of the Space $z, x_1, \dots, x_n$.}{Chapter 26. Generalities on the Determination of Finite Continuous Groups of Contact Transformations of the Space z, x1 ... xn.}

Up to now\,---\,in \hyperlink{lie-tg-II-en-Kap-23}{Chapter~23} as well as in the preceding chapter\,---\,in determining groups of contact transformations of the space $z, x_1, \dots, x_n$, we have mostly worked with the series expansions of the infinitesimal transformations of these groups and have used the series expansions of the corresponding characteristic functions more or less in passing. This procedure is not altogether satisfactory. First, the terms of lowest order in the series expansion of an infinitesimal contact transformation are by no means enough to characterize it as a contact transformation, so each time we must also take special account of the fact that we are dealing with infinitesimal contact transformations. Second, the characteristic function is decidedly the most natural analytic representation of an infinitesimal contact transformation, and so in calculations like those in \hyperlink{lie-tg-II-en-Kap-23}{Chaps.~23} and \hyperlink{lie-tg-II-en-Kap-25}{25} it seems desirable to work, as far as possible, with characteristic functions alone.

We can reach this desirable goal as soon as we can calculate with the series expansions of characteristic functions just as, by Vol.~I, Theorem~30, p.~193, we can calculate with the series expansions of infinitesimal transformations: that is, when we can find the initial terms in the series expansion of the characteristic function $\{UV\}$ from the initial terms in the series expansions of two characteristic functions $U$ and $V$.

We will first show that we really can calculate in this way with the series expansions of characteristic functions, provided we arrange the terms of the expansions in a suitable way. Then, by calculating with characteristic functions, we will first make some general remarks on how to determine groups of contact transformations of the space $z, x_1, \dots, x_n$, and second derive an important theorem that makes it extraordinarily easy to determine a large number of such groups.

Finally, we should mention that we will keep the notation of the preceding chapter in this one too. We \Folio{524}{Chapter 26}{lie-II-later}{\PrintNumber{524}{524}} accordingly choose as coordinates of the elements of the space $z, x_1, \dots, x_n$ the quantities $z,\allowbreak{} x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$, and thus by a contact transformation of the space $z, x_1, \dots, x_n$ we mean a transformation in the variables $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$ that leaves the Pfaffian equation
\hypertarget{lie-tg-II-en-Kap-26-Eq-1}{}
\begin{equation}\tag{1}
dz - y_1 dx_1 - \cdots - y_n dx_n = 0
\end{equation}
invariant.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{123}

Let $U(x, y, z)$ and $V(x, y, z)$ be two characteristic functions in the variables $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, with both $U$ and $V$ ordinary power series in $x, y, z$; as we saw on \hyperlink{lie-tg-II-en-S-462}{p.~462}, we can restrict ourselves to this case. What can we infer from the initial terms in the series expansions of $U$ and $V$ about the initial terms in the series expansion of the characteristic function
\begin{gather*}
\{UV\} = \sum_{\nu=1}^n \left[ \frac{\partial U}{\partial y_\nu} \left( \frac{\partial V}{\partial x_\nu} + y_\nu \frac{\partial V}{\partial z} \right) - \frac{\partial V}{\partial y_\nu} \left( \frac{\partial U}{\partial x_\nu} + y_\nu \frac{\partial U}{\partial z} \right) \right] - \\
- U \frac{\partial V}{\partial z} + V \frac{\partial U}{\partial z}?
\end{gather*}

If we arrange the series expansions of $U$ and $V$ in the usual way by powers of $x, y, z$, starting with the terms of lowest order in $x, y, z$ and following them with the terms of higher order in $x, y, z$ one after the other, then the initial terms of $\{UV\}$, that is, the terms of lowest order, are indeed determined in general by the initial terms of $U$ and $V$. But there are various exceptions, as we saw on \hyperlink{lie-tg-II-en-S-463}{p.~463} f. We must therefore try to see whether a different arrangement of the terms in the series expansions of $U$ and $V$ will give us a better result. To that end, we reason as follows:

In the usual arrangement of a power series in $x, y, z$, the series appears in the form
\[
\sum_{\kappa=0}^\infty  \alpha_\kappa(x_1, \dots, x_n, y_1, \dots, y_n, z),
\]
where $\alpha_\kappa$ denotes an entire homogeneous function of $\kappa$-th degree. Thus we group together just those terms of the series that are reproduced with the same integer factor when we carry out the operation \Folio{525}{Chapter 26}{lie-II-later}{\PrintNumber{525}{525}}
\hypertarget{lie-tg-II-en-Kap-26-Eq-2}{}
\begin{equation}\tag{2}
\sum_{i=1}^n \left( x_i \frac{\partial f}{\partial x_i} + y_i \frac{\partial f}{\partial y_i} \right) + z \frac{\partial f}{\partial z}.
\end{equation}
But we can see from the outset that arranging power series in this way is inappropriate for the series expansions of characteristic functions. After all, every characteristic function in $x, y, z$ defines an infinitesimal contact transformation of the space $z, x_1, \dots, x_n$, whereas the operation symbol \hyperlink{lie-tg-II-en-Kap-26-Eq-2}{(2)}, as the table on \hyperlink{lie-tg-II-en-S-465}{p.~465} shows, represents no infinitesimal contact transformation and therefore has nothing distinctive about it as far as contact transformations are concerned. By contrast, the operation symbol
\hypertarget{lie-tg-II-en-Kap-26-Eq-3}{}
\begin{equation}\tag{3}
\sum_{i=1}^n \left( x_i \frac{\partial f}{\partial x_i} + y_i \frac{\partial f}{\partial y_i} \right) + 2z \frac{\partial f}{\partial z} = Bf
\end{equation}
represents an infinitesimal contact transformation of the space $z, x_1, \dots, x_n$, namely one with the characteristic function
\hypertarget{lie-tg-II-en-Kap-26-Eq-4}{}
\begin{equation}\tag{4}
- 2z + \sum_{i=1}^n x_i y_i.
\end{equation}
It is therefore natural to try arranging the series expansions of characteristic functions by grouping together just those terms that are reproduced with the same integer factor under the operation $Bf$, and to see whether this works better. It will turn out that it does.

In an ordinary power series in $x, y, z$, we will call a term
\[
x_1^{\lambda_1} \cdots x_n^{\lambda_n} \cdot y_1^{\mu_1} \cdots y_n^{\mu_n} \cdot z^\nu
\]
\textit{a term of $\kappa$-th grade in $x, y, z$} if the operation $Bf$ reproduces it with the integer $\kappa$ as a factor, that is, if the integers $\lambda_1, \dots, \lambda_n,\allowbreak{} \mu_1, \dots, \mu_n,\allowbreak{} \nu$ satisfy the condition
\[
\lambda_1 + \cdots + \lambda_n + \mu_1 + \cdots + \mu_n + 2\nu = \kappa.
\]
We call an entire rational function in $x, y, z$ that contains only terms of $\kappa$-th grade an \textit{entire rational function of $\kappa$-th grade in $x, y, z$}. With this definition, we can represent every ordinary power series in $x, y, z$ in the form
\[
\sum_{\kappa=0}^\infty  g_\kappa(x_1, \dots, x_n, y_1, \dots, y_n, z),
\]
where $g_\kappa$ denotes an entire rational function of $\kappa$-th grade in $x, y, z$.

\leavevmode \Folio{526}{Chapter 26}{lie-II-later}{\PrintNumber{526}{526}} We will also say\EDNote{fn108}{526}{*)}{The \textit{concept} ``characteristic function of $m$-th grade in $x, y, z$'' is due to Lie. The \textit{term} ``grade''\deutsch{Stufe} was suggested by Engel.} ``\textit{the characteristic function $U(x, y, z)$ is of $m$-th grade in $x, y, z$}'' when its series expansion contains no term of the zeroth, first, $\cdots (m - 1)$-th grade in $x, y, z$, while not all its terms of $m$-th grade vanish. We can then write a characteristic function of $m$-th grade in $x, y, z$ as follows:
\[
g_m(x, y, z) + \cdots,
\]
where $g_m$ denotes a nonvanishing entire rational function of $m$-th grade, while the left out terms are all of $(m + 1)$-th or higher grade in $x, y, z$.

The general form of a characteristic function of grade zero in $x, y, z$ is therefore
\[
\mathfrak{A} + \cdots;
\]
the form of a function of first grade is
\[
\sum_{i=1}^n (\mathfrak{A}_i x_i + \mathfrak{B}_i y_i) + \cdots;
\]
every characteristic function of second grade in $x, y, z$ has the form
\[
\sum_{i,\,\kappa}^{1 \cdots n} (\mathfrak{A}_{i\kappa} x_i x_\kappa + \mathfrak{B}_{i\kappa} x_i y_\kappa + \mathfrak{C}_{i\kappa} y_i y_\kappa) + \mathfrak{D} z + \cdots.
\]
Here the $\mathfrak{A},\allowbreak{} \mathfrak{B},\allowbreak{} \mathfrak{C},\allowbreak{} \mathfrak{D}$ denote constants, and the left out terms are always of higher grade in $x, y, z$ than those written down.

Another way to picture the arrangement of the series expansion of a characteristic function $U(x, y, z)$ by the grade number of its terms is to think of $U(x, y, z)$ as written in the usual way as a power series in $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$ and $\sqrt{z}$, with only even powers of $\sqrt{z}$ occurring, of course.

We now return to the two characteristic functions $U(x, y, z)$ and $V(x, y, z)$, but this time we suppose that $U$ is of $\kappa$-th grade in $x, y, z$ and $V$ of the $m$-th. Thus let
\[
U = \alpha_\kappa(x, y, z) + \cdots, \quad V = \beta_m(x, y, z) + \cdots,
\]
where $\alpha_\kappa$ and $\beta_m$ are entire rational functions of the $\kappa$-th and $m$-th grades, respectively, \Folio{527}{Chapter 26}{lie-II-later}{\PrintNumber{527}{527}} in $x, y, z$, and the left out terms are in each case of higher grade than those written down.

If we bear in mind that each differentiation with respect to one of the variables $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n$\Sic{2-K147} lowers the grade number of a characteristic function by one, whereas each differentiation with respect to $z$ lowers it by two, and if we also note that multiplying two characteristic functions of the $l$-th and $p$-th grades gives one of grade $l + p$, we see at once that the characteristic function $\{UV\}$ has the form
\[
\{UV\} = \{\alpha_\kappa \beta_m\} + \cdots,
\]
where
\begin{gather*}
\{\alpha_\kappa \beta_m\} = \sum_{\nu=1}^n \left[ \frac{\partial \alpha_\kappa}{\partial y_\nu} \left( \frac{\partial \beta_m}{\partial x_\nu} + y_\nu \frac{\partial \beta_m}{\partial z} \right) - \frac{\partial \beta_m}{\partial y_\nu} \left( \frac{\partial \alpha_\kappa}{\partial x_\nu} + y_\nu \frac{\partial \alpha_\kappa}{\partial z} \right) \right] - \\
- \alpha_\kappa \frac{\partial \beta_m}{\partial z} + \beta_m \frac{\partial \alpha_\kappa}{\partial z}
\end{gather*}
is an entire rational function of $(\kappa + m - 2)$-th grade, and the left out terms in $x, y, z$ are of the $(\kappa + m - 1)$-th and higher grades.

This gives us the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{85}\textit{If $U(x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z)$ and $V(x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z)$ are the characteristic functions of two infinitesimal contact transformations of the space $z, x_1, \dots, x_n$, and if the series expansions of $U$ and $V$ in powers of $x, y, z$ begin with terms of the $\kappa$-th and $m$-th grades, respectively, in $x, y, z$, then the series expansion of the characteristic function $\{UV\}$ contains only terms of the $(\kappa + m - 2)$-th and higher grades in $x, y, z$. The terms of $(\kappa + m - 2)$-th grade that occur in $\{UV\}$ are completely determined by the terms of $\kappa$-th grade of $U$ and the terms of $m$-th grade of $V$. In particular, if the sum $\kappa + m - 2$ is negative, then the series expansion of $\{UV\}$ begins with terms of grade zero or higher.}

We must now examine what happens to the grade number of a characteristic function when we use a contact transformation of the space $z, x_1, \dots, x_n$ to introduce new variables in place of $x, y, z$.

Let $Af$ be an infinitesimal contact transformation of the space $z, x_1, \dots, x_n$, and let $U(x, y, z)$ be the corresponding characteristic function. If we apply to $Af$ a finite contact transformation
\hypertarget{lie-tg-II-en-Kap-26-Eq-5}{}
\begin{equation}\tag{5}
\begin{gathered}
\mathfrak{x}_i = \Xi_i(x, y, z), \quad \mathfrak{y}_i = \mathsf{H}_i(x, y, z), \quad \mathfrak{z} = \mathsf{Z}(x, y, z) \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
\Folio{528}{Chapter 26}{lie-II-later}{\PrintNumber{528}{528}} of the space $z, x_1, \dots, x_n$, we get an infinitesimal contact transformation $\mathfrak{A}f$ of the space $\mathfrak{z},\allowbreak{} \mathfrak{x}_1, \dots, \mathfrak{x}_n$, whose characteristic function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ is related to $U(x, y, z)$ by
\hypertarget{lie-tg-II-en-Kap-26-Eq-6}{}
\begin{equation}\tag{6}
\mathfrak{U}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) = \rho(x, y, z) \cdot U(x, y, z),
\end{equation}
where the function $\rho(x, y, z)$ is found from the identity
\hypertarget{lie-tg-II-en-Kap-26-Eq-7}{}
\begin{equation}\tag{7}
d\mathsf{Z} - \sum_{i=1}^n \mathsf{H}_i d\Xi_i = \rho \left( dz - \sum_{i=1}^n y_i dx_i \right)
\end{equation}
(see \hyperlink{lie-tg-II-en-Thm-45}{Theorem~45}, \hyperlink{lie-tg-II-en-S-276}{p.~276}).

To express the connection between the two characteristic functions $U(x, y, z)$ and $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ more conveniently, we will henceforth say\EDNote{fn109}{528}{*)}{At Engel's suggestion.} \textit{that the characteristic function $U(x, y, z)$ becomes, under the contact transformation} \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)}, \textit{the characteristic function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$} or \textit{that the contact transformation} \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} \textit{transfers the first characteristic function to the second}. This has the advantage that we need no longer speak at all of the infinitesimal contact transformations corresponding to our two characteristic functions. There is no danger of misunderstanding, so long as we keep in mind that we find the new characteristic function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ by using the contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} to introduce the new variables $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ into the expression $\rho(x,\allowbreak{} y,\allowbreak{} z) \cdot U(x,\allowbreak{} y,\allowbreak{} z)$.

Now suppose in particular that the characteristic function $U(x, y, z)$ is regular in a neighbourhood of the system of values $x_i = y_i = z = 0$ and is of $\kappa$-th grade in $x, y, z$, so that it has the form
\[
U(x, y, z) = \alpha_\kappa(x, y, z) + \cdots,
\]
where $\alpha_\kappa$ denotes an entire rational function of $\kappa$-th grade in $x, y, z$ that does not vanish identically, while the left out terms are of higher grade than the $\kappa$-th. On the other hand, in the contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)}, let $\Xi_i,\allowbreak{} \mathsf{H}_i,\allowbreak{} \mathsf{Z}$ be ordinary power series in $x, y, z$ that vanish at $x_\nu = y_\nu = z = 0$, and suppose conversely that $x, y, z$ can be written as ordinary power series in $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ that vanish at $\mathfrak{x}_\nu = \mathfrak{y}_\nu = \mathfrak{z} = 0$.

Under these assumptions the contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} transfers the characteristic function $U(x, y, z)$ to a characteristic function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ that, in a neighbourhood of $\mathfrak{x}_i = \mathfrak{y}_i = \mathfrak{z} = 0$, \Folio{529}{Chapter 26}{lie-II-later}{\PrintNumber{529}{529}} behaves regularly (cf. \hyperlink{lie-tg-II-en-S-462}{p.~462}) and is defined by equation \hyperlink{lie-tg-II-en-Kap-26-Eq-6}{(6)}. We will determine the grade of $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ and show how to find its terms of lowest grade from the terms of lowest grade of $U(x, y, z)$.

Under our assumptions, the contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} certainly has the following form:
\hypertarget{lie-tg-II-en-Kap-26-Eq-5p}{}
\begin{equation}\tag{5$'$}
\left\{
\begin{gathered}
\begin{aligned}
\mathfrak{x}_i &= \sum_{\nu=1}^n (a_{i\nu} x_\nu + b_{i\nu} y_\nu) + c_i z + \cdots \\
\mathfrak{y}_i &= \sum_{\nu=1}^n (\mathfrak{a}_{i\nu} x_\nu + \mathfrak{b}_{i\nu} y_\nu) + \mathfrak{c}_i z + \cdots \\
\mathfrak{z} &= \sum_{\nu=1}^n (\mathfrak{A}_\nu x_\nu + \mathfrak{B}_\nu y_\nu) + \mathfrak{C} z + \cdots
\end{aligned} \\
\range{i = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Here we have omitted all terms on the right-hand sides that are of higher than first order in $x, y, z$. It goes without saying that the functional determinant of the terms of first order on the right-hand sides of \hyperlink{lie-tg-II-en-Kap-26-Eq-5p}{$(5')$}, taken with respect to $x, y, z$, does not vanish. For only if it does not vanish can we also, conversely, write $x, y, z$ as ordinary power series in $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$.

If we substitute the expressions for $\Xi_i,\allowbreak{} \mathsf{H}_i,\allowbreak{} \mathsf{Z}$ given in \hyperlink{lie-tg-II-en-Kap-26-Eq-5p}{$(5')$} into identity \hyperlink{lie-tg-II-en-Kap-26-Eq-7}{(7)}, take into account that $\rho$ is in any case an ordinary power series in $x, y, z$ and so has the form $\rho(x,\allowbreak{} y,\allowbreak{} z) = \rho_0 + \cdots$, and finally compare the terms of zeroth order in $x, y, z$ on the two sides of \hyperlink{lie-tg-II-en-Kap-26-Eq-7}{(7)}, we find that all $\mathfrak{A}_\nu$ and $\mathfrak{B}_\nu$ vanish and that $\rho_0 = \mathfrak{C}$. In other words, the series expansion for $\mathfrak{z}$ contains only terms of second and higher grades in $x, y, z$. Accordingly, our contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} has the form
\hypertarget{lie-tg-II-en-Kap-26-Eq-5pp}{}
\begin{equation}\tag{5$''$}
\left\{
\begin{gathered}
\mathfrak{x}_i = \sum_{\nu=1}^n (a_{i\nu} x_\nu + b_{i\nu} y_\nu) + \cdots \\
\mathfrak{y}_i = \sum_{\nu=1}^n (\mathfrak{a}_{i\nu} x_\nu + \mathfrak{b}_{i\nu} y_\nu) + \cdots \\
\mathfrak{z} = \mathfrak{C} z + \sum_{\mu,\,\nu}^{1 \cdots n} (\delta_{\mu\nu} x_\mu x_\nu + \varepsilon_{\mu\nu} x_\mu y_\nu + \vartheta_{\mu\nu} y_\mu y_\nu) + \cdots \\
\range{i = 1 \cdots n},
\end{gathered}
\right. \Sic{2-K148} \end{equation}
\Folio{530}{Chapter 26}{lie-II-later}{\PrintNumber{530}{530}} where we have now written on the right-hand side only the terms of lowest grade in $x, y, z$. The constant $\mathfrak{C}$ must of course be nonzero, as must the $2n \times 2n$ determinant formed from the $(2n)^2$ quantities $a_{i\nu},\allowbreak{} b_{i\nu},\allowbreak{} \mathfrak{a}_{i\nu},\allowbreak{} \mathfrak{b}_{i\nu}$.

If we solve equations \hyperlink{lie-tg-II-en-Kap-26-Eq-5pp}{$(5'')$} with respect to $x, y, z$, we plainly get equations of the form
\hypertarget{lie-tg-II-en-Kap-26-Eq-5ppp}{}
\begin{equation}\tag{5$'''$}
\left\{
\begin{gathered}
x_i = \sum_{\nu=1}^n (a'_{i\nu} \mathfrak{x}_\nu + b'_{i\nu} \mathfrak{y}_\nu) + \cdots \\
y_i = \sum_{\nu=1}^n (\mathfrak{a}'_{i\nu} \mathfrak{x}_\nu + \mathfrak{b}'_{i\nu} \mathfrak{y}_\nu) + \cdots \\
z = \frac{1}{\mathfrak{C}} \mathfrak{z} + \sum_{\mu,\,\nu}^{1 \cdots n} (\delta'_{\mu\nu} \mathfrak{x}_\mu \mathfrak{x}_\nu + \varepsilon'_{\mu\nu} \mathfrak{x}_\mu \mathfrak{y}_\nu + \vartheta'_{\mu\nu} \mathfrak{y}_\mu \mathfrak{y}_\nu) + \cdots \\
\range{i = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
where only the terms of lowest grade in $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ are given on the right-hand sides. As is easy to see, the $a'_{i\nu},\allowbreak{} b'_{i\nu}, \dots, \vartheta'_{\mu\nu}$ are completely determined by the $a_{i\nu},\allowbreak{} b_{i\nu}, \dots, \vartheta_{\mu\nu},\allowbreak{} \mathfrak{C}$ and are found by solving the reduced transformation equations
\hypertarget{lie-tg-II-en-Kap-26-Eq-8}{}
\begin{equation}\tag{8}
\left\{
\begin{gathered}
\mathfrak{x}_i = \sum_{\nu=1}^n (a_{i\nu} x_\nu + b_{i\nu} y_\nu) \\
\mathfrak{y}_i = \sum_{\nu=1}^n (\mathfrak{a}_{i\nu} x_\nu + \mathfrak{b}_{i\nu} y_\nu) \\
\mathfrak{z} = \mathfrak{C} z + \sum_{\mu,\,\nu}^{1 \cdots n} (\delta_{\mu\nu} x_\mu x_\nu + \varepsilon_{\mu\nu} x_\mu y_\nu + \vartheta_{\mu\nu} y_\mu y_\nu)
\end{gathered}
\right.
\end{equation}
taken from \hyperlink{lie-tg-II-en-Kap-26-Eq-5pp}{$(5'')$} with respect to $x, y, z$.

From equation \hyperlink{lie-tg-II-en-Kap-26-Eq-6}{(6)} we now get
\[
\mathfrak{U}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) = (\mathfrak{C} + \cdots) \bigl(\alpha_\kappa(x, y, z) + \cdots\bigr),
\]
or, multiplying out the right-hand side,
\[
\mathfrak{U}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) = \mathfrak{C} \cdot \alpha_\kappa(x, y, z) + \cdots,
\]
where all the left out terms in $x, y, z$ are of higher grade than the $\kappa$-th. Finally, we still have to use \hyperlink{lie-tg-II-en-Kap-26-Eq-5ppp}{$(5''')$} to express $x, y, z$ in terms of $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$, and we get
\[
\mathfrak{U}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) = \bar{\alpha}_\kappa(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) + \cdots,
\]
where $\bar{\alpha}_\kappa$ denotes an entire rational function of $\kappa$-th grade in $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$, \Folio{531}{Chapter 26}{lie-II-later}{\PrintNumber{531}{531}} while the left out terms are of higher grade. We plainly find the entire rational function $\bar{\alpha}_\kappa(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ by using the reduced transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} to introduce $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ into the entire rational function $\mathfrak{C} \cdot \alpha_\kappa(x,\allowbreak{} y,\allowbreak{} z)$. This shows that $\bar{\alpha}_\kappa$ does not vanish identically.

Finally, we should mention that the reduced transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} is itself a contact transformation of the space $z, x_1, \dots, x_n$. For if we substitute the values of $\Xi_i,\allowbreak{} \mathsf{H}_i,\allowbreak{} \mathsf{Z}$ given by \hyperlink{lie-tg-II-en-Kap-26-Eq-5pp}{$(5'')$} into identity \hyperlink{lie-tg-II-en-Kap-26-Eq-7}{(7)} and bear in mind that the terms of first grade in $x, y, z$ must agree on the two sides, we find certain relations for the terms of first grade in the series expansion of $\rho(x, y, z)$. But we also see that equations \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} give a relation of the form
\hypertarget{lie-tg-II-en-Kap-26-Eq-9}{}
\begin{equation}\tag{9}
d\mathfrak{z} - \sum_{i=1}^n \mathfrak{y}_i d\mathfrak{x}_i = \mathfrak{C} \left( dz - \sum_{i=1}^n y_i dx_i \right).
\end{equation}
Thus equations \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} really do represent a contact transformation of the space $z, x_1, \dots, x_n$.

The preceding arguments prove that every characteristic function $U(x, y, z)$ of $\kappa$-th grade in $x, y, z$ becomes, under any contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} of the kind defined on \hyperlink{lie-tg-II-en-S-528}{p.~528}, a characteristic function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ that is itself of $\kappa$-th grade in $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$.

The terms of $\kappa$-th grade in the function $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ can also be defined very simply. For if we drop from $U(x, y, z)$ all terms of the $(\kappa + 1)$-th and higher grades in $x, y, z$, and from $\mathfrak{U}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ all terms of the $(\kappa + 1)$-th and higher grades in $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$, we get two reduced characteristic functions $\alpha_\kappa(x,\allowbreak{} y,\allowbreak{} z)$ and $\bar{\alpha}_\kappa(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$, both entire rational functions of $\kappa$-th grade in their arguments. We now get the reduced characteristic function $\bar{\alpha}_\kappa(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ by applying the reduced contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} to the reduced characteristic function $\alpha_\kappa(x,\allowbreak{} y,\allowbreak{} z)$. This reduced contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)}, in turn, comes from equations \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} by omitting from $\Xi_i, \mathsf{H}_i$ all terms of second and higher grades in $x, y, z$ and from $\mathsf{Z}$ all terms of third and higher grades.

To every contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} of the kind defined on \hyperlink{lie-tg-II-en-S-528}{p.~528} there corresponds a reduced contact transformation of the \Folio{532}{Chapter 26}{lie-II-later}{\PrintNumber{532}{532}} form \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)}, and conversely we can think of every contact transformation of the form \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} as coming from a contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} by shortening it. So if we want to know how the terms of lowest grade of a characteristic function $U(x, y, z)$ are transformed under the most general contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} of the kind defined on \hyperlink{lie-tg-II-en-S-528}{p.~528}, we need only examine how these terms of lowest grade behave under the most general contact transformation of the form \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)}.

The totality of contact transformations of the form \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} plainly constitutes a group $\Gamma$. This group $\Gamma$ need not be continuous, to be sure, but it certainly contains (see Vol.~I, Chap.~18) a continuous subgroup $\gamma$ generated by infinitesimal contact transformations. It is easy to see that $\gamma$ contains exactly $n(2n + 1) + 1$ independent infinitesimal transformations of the form
\hypertarget{lie-tg-II-en-Kap-26-Eq-10}{}
\begin{equation}\tag{10}
\left\{
\begin{gathered}
x_i q_\kappa + x_\kappa q_i + x_i x_\kappa r, \quad x_i p_\kappa - y_\kappa q_i, \quad y_i p_\kappa + y_\kappa p_i + y_i y_\kappa r \\
\sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2 z r \\
\range{i, \kappa = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
so that it is $\bigl(n(2n + 1) + 1\bigr)$-term. The characteristic functions corresponding to the infinitesimal contact transformations \hyperlink{lie-tg-II-en-Kap-26-Eq-10}{(10)} are all of second grade in $x, y, z$ and, if we disregard signs and numerical factors, are as follows:
\hypertarget{lie-tg-II-en-Kap-26-Eq-11}{}
\begin{equation}\tag{11}
\left\{
\begin{gathered}
x_i x_\kappa, \quad x_i y_\kappa, \quad y_i y_\kappa, \quad z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}

We can leave open whether the continuous group $\gamma$ generated by the infinitesimal transformations \hyperlink{lie-tg-II-en-Kap-26-Eq-10}{(10)} coincides with the group $\Gamma$ just defined.

If a characteristic function $U(x, y, z)$ has \textit{grade} $m$ in $x, y, z$, then the \textit{order} of the corresponding infinitesimal contact transformation
\hypertarget{lie-tg-II-en-Kap-26-Eq-A}{}
\begin{equation}\tag{A}
\sum_{i=1}^n \left( \xi_i(x, y, z) \frac{\partial f}{\partial x_i} + \eta_i(x, y, z) \frac{\partial f}{\partial y_i} \right) + \zeta(x, y, z) \frac{\partial f}{\partial z}
\end{equation}
is at most $m$, as we can see at once from the expressions
\[
\xi_i = \frac{\partial U}{\partial y_i}, \quad \eta_i = -\frac{\partial U}{\partial x_i} - y_i \frac{\partial U}{\partial z}, \quad \zeta = -U + \sum_{\nu=1}^n y_\nu \frac{\partial U}{\partial y_\nu}
\]
for $\xi, \eta, \zeta$. On the other hand, to every infinitesimal contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-A}{(A)} of the $m$-th \textit{order} in $x, y, z$ there corresponds a characteristic function \Folio{533}{Chapter 26}{lie-II-later}{\PrintNumber{533}{533}}
\[
\sum_{\nu=1}^n y_\nu \xi_\nu(x, y, z) - \zeta(x, y, z)
\]
whose \textit{grade} in $x, y, z$ is at least $m$ and at most $2m + 1$.

In particular, it follows that an infinitesimal contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-A}{(A)} is of first or higher order in $x, y, z$ if and only if it has a characteristic function of second or higher grade. So we can say:

\textit{For an infinitesimal contact transformation of the space $z, x_1, \dots, x_n$, considered as an infinitesimal point transformation of the space $x_1, \dots, x_n,\; y_1, \dots, y_n,\; z$, to leave the point $x_i = y_i = z = 0$ invariant, it is necessary and sufficient that its characteristic function be of second or higher grade in $x, y, z$.}

By \hyperlink{lie-tg-II-en-S-466}{p.~466}, the Pfaffian equation
\[
dz - \sum_{i=1}^n y_i dx_i = 0
\]
associates to the point $x_i = y_i = z = 0$ of the space $x_1, \dots, x_n,\; y_1, \dots, y_n,\; z$ a plane bundle of $\infty^{2n-1}$ directions, represented by the equation $z' = 0$ if we take $x_1', \dots, x_n',\; y_1', \dots, y_n',\; z'$ as homogeneous coordinates of the $\infty^{2n}$ directions through the point $x_i = y_i = z = 0$. Every infinitesimal contact transformation of the space $z, x_1, \dots, x_n$ that, as an infinitesimal point transformation of the space $x_i, y_i, z$, fixes the point $x_i = y_i = z = 0$ naturally also leaves the associated bundle $z' = 0$ fixed, but in general it transforms the individual directions $x_1', \dots, x_n',\; y_1', \dots, y_n'$ of this bundle. Let us look more closely at how it transforms these directions.

To a characteristic function $U(x, y, z)$ of fourth or higher grade in $x, y, z$ there corresponds an infinitesimal contact transformation of at least the second order in $x, y, z$. Considered as an infinitesimal point transformation of the space $x_i, y_i, z$, it leaves every individual direction $x_1', \dots, x_n',\; y_1', \dots, y_n',\; z'$ invariant, and hence every individual direction of the bundle $z' = 0$ as well (cf. \hyperlink{lie-tg-II-en-S-469}{p.~469}).

If the characteristic function $U(x, y, z)$ is of third grade in $x, y, z$, then it has the form
\[
\sum_{i=1}^n (\alpha_i x_i z + \beta_i y_i z) + \psi^{(3)}(x, y) + \cdots,
\]
where $\psi^{(3)}$ denotes an entire homogeneous function of third degree in $x_1, \dots, x_n,\; y_1, \dots, y_n$, and the left out terms in $x, y, z$ are of fourth and higher grades. Thus, if we omit all terms of second and higher orders, the corresponding infinitesimal contact transformation reads
\[
- \sum_{i=1}^n \alpha_i z q_i + \sum_{i=1}^n \beta_i z p_i + \cdots.
\]
\Folio{534}{Chapter 26}{lie-II-later}{\PrintNumber{534}{534}} But by \hyperlink{lie-tg-II-en-S-469}{p.~469} an infinitesimal transformation of this form likewise leaves every individual direction of the bundle $z' = 0$ fixed.

Finally, let the characteristic function $U(x, y, z)$ be of second grade in $x, y, z$, so that it has the form
\[
U(x, y, z) = g^{(2)}(x, y, z) + \cdots,
\]
where $g^{(2)}$ denotes an entire rational function of second grade, while the left out terms are of higher grade. In this case the infinitesimal contact transformation corresponding to $U$ plainly transforms the directions of the bundle $z' = 0$ in exactly the same way as the infinitesimal contact transformation with the following characteristic function:
\[
\mathfrak{U}(x, y, z) = g^{(2)}(x, y, z),
\]
which comes from $U$ by omitting all terms of higher than the second grade.

The characteristic function $\mathfrak{U}(x,\allowbreak{} y,\allowbreak{} z)$ is an entire rational function of second grade, so it can be linearly deduced from the $n(2n + 1) + 1$ functions
\begin{equation}\tag{11}
\left\{
\begin{gathered}
x_i x_\kappa, \quad x_i y_\kappa, \quad y_i y_\kappa, \quad z - \tfrac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
From this it follows in turn that the infinitesimal contact transformation with characteristic function $\mathfrak{U}(x,\allowbreak{} y,\allowbreak{} z)$ belongs to the $\bigl(n(2n + 1) + 1\bigr)$-term group of contact transformations
\begin{equation}\tag{10}
\left\{
\begin{gathered}
x_i q_\kappa + x_\kappa q_i + x_i x_\kappa r, \quad x_i p_\kappa - y_\kappa q_i, \quad y_i p_\kappa + y_\kappa p_i + y_i y_\kappa r \\
\sum_{\nu=1}^n (x_\nu p_\nu + y_\nu q_\nu) + 2zr \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Finally, we already know (see \hyperlink{lie-tg-II-en-S-466}{pp.~466} ff.) that under the infinitesimal contact transformations \hyperlink{lie-tg-II-en-Kap-26-Eq-10}{(10)} the $\infty^{2n-1}$ directions $x_1', \dots, x_n',\; y_1', \dots, y_n'$ of the bundle $z' = 0$ are transformed by certain infinitesimal transformations of the form
\hypertarget{lie-tg-II-en-Kap-26-Eq-10p}{}
\begin{equation}\tag{10$'$}
\left\{
\begin{gathered}
x_i' q_\kappa' + x_\kappa' q_i', \quad x_i' p_\kappa' - y_\kappa' q_i', \quad y_i' p_\kappa' + y_\kappa' p_i' \\
\sum_{\nu=1}^n x_\nu' p_\nu' + \sum_{\nu=1}^n y_\nu' q_\nu' \\
\range{i, \kappa = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
which in turn generate an $\bigl(n(2n + 1) + 1\bigr)$-term group in the variables $x_1', \dots, x_n', y_1', \dots, y_n'$.

\textit{Thus if a characteristic function $U(x, y, z)$ is of third or higher grade in $x, y, z$, the corresponding infinitesimal contact transformation leaves all $\infty^{2n-1}$ directions $x_1', \dots, x_n',\; y_1', \dots, y_n'$ of the bundle $z' = 0$ fixed. If, on the other hand, the characteristic function is of second grade in $x, y, z$, the corresponding infinitesimal contact transformation transforms the directions of the bundle $z' = 0$ by an infinitesimal transformation contained in the group \hyperlink{lie-tg-II-en-Kap-26-Eq-10p}{$(10')$}, which is completely determined by \Folio{535}{Chapter 26}{lie-II-later}{\PrintNumber{535}{535}} the terms of second grade in the characteristic function in question.}

We must not fail to mention that the functions of the form
\[
z - \tfrac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu + \cdots
\]
are the only characteristic functions of second grade whose corresponding infinitesimal contact transformations fix every individual direction of the bundle $z' = 0$.

\medskip We can also extend the concept ``characteristic function of $m$-th grade'' to characteristic functions that are ordinary power series in $x_1 - x_1^0,\allowbreak{} \allowbreak{}\dots, x_n - x_n^0,\; y_1 - y_1^0,\allowbreak{} \allowbreak{}\dots, y_n - y_n^0,\; z - z^0$. To do this we need only think of the functions in question as expanded in powers of the $2n + 1$ quantities
\begin{gather*}
x_i - x_i^0, \quad y_i - y_i^0, \quad z - z^0 - \sum_{\nu=1}^n y_\nu^0 (x_\nu - x_\nu^0) \\
\range{i = 1 \cdots n}
\end{gather*}
and call each term of the form
\[
\prod_{i=1}^n (x_i - x_i^0)^{\alpha_i} \cdot (y_i - y_i^0)^{\beta_i} \left( z - z^0 - \sum_{\nu=1}^n y_\nu^0 (x_\nu - x_\nu^0) \right)^{\gamma}
\]
a term of grade $\sum(\alpha_i + \beta_i) + 2\gamma$ in $x_i - x_i^0,\; y_i - y_i^0,\; z - z^0 - \sum y_\nu^0 (x_\nu - x_\nu^0)$. We then get a theorem analogous to \hyperlink{lie-tg-II-en-Thm-85}{Theorem~85}, \hyperlink{lie-tg-II-en-S-527}{p.~527}, for if we set
\[
x_i - x_i^0 = \bar{x}_i, \quad y_i - y_i^0 = \bar{y}_i, \quad z - z^0 - \sum_{\nu=1}^n y_\nu^0 (x_\nu - x_\nu^0) = \bar{z} \Sic{2-K150} \]
and take $U$ and $V$ to be ordinary power series in $\bar{x},\allowbreak{} \bar{y},\allowbreak{} \bar{z}$, we plainly have
\begin{gather*}
\{UV\} = \sum_{i=1}^n \left[ \frac{\partial U}{\partial \bar{y}_i} \left( \frac{\partial V}{\partial \bar{x}_i} + \bar{y}_i \frac{\partial V}{\partial \bar{z}} \right) - \frac{\partial V}{\partial \bar{y}_i} \left( \frac{\partial U}{\partial \bar{x}_i} + \bar{y}_i \frac{\partial U}{\partial \bar{z}} \right) \right] - \\
- U \frac{\partial V}{\partial \bar{z}} + V \frac{\partial U}{\partial \bar{z}}. \Sic{2-K151} \end{gather*}

We will not, however, make use of this more general interpretation of the concept of grade.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{124}

If $U_1(x,\allowbreak{} y,\allowbreak{} z), \dots, U_m(x,\allowbreak{} y,\allowbreak{} z)$ are characteristic functions and $c_1, \dots, c_m$ are arbitrary constants, we will say \textit{that the characteristic function} \Folio{536}{Chapter 26}{lie-II-later}{\PrintNumber{536}{536}}
\[
c_1 \cdot U_1(x, y, z) + \cdots + c_m \cdot U_m(x, y, z)
\]
\textit{ can be linearly deduced from the functions $U_1, \dots, U_m$;} this agrees with the wording we introduced in Vol.~I, p.~61, for infinitesimal transformations. Let us also recall once more that by combining two characteristic functions $U$ and $V$ we mean forming the characteristic function $\{UV\}$.

Finally, we must mention that for any three characteristic functions $U(x,\allowbreak{} y,\allowbreak{} z),\; V(x,\allowbreak{} y,\allowbreak{} z),\; W(x,\allowbreak{} y,\allowbreak{} z)$ the equation
\hypertarget{lie-tg-II-en-Kap-26-Eq-12}{}
\begin{equation}\tag{12}
\bigl\{\{UV\}W\bigr\} + \bigl\{\{VW\}U\bigr\} + \bigl\{\{WU\}V\bigr\} = 0
\end{equation}
always holds identically.

For if $Af$, $Bf$, and $Cf$ are the three infinitesimal contact transformations with characteristic functions $U$, $V$, $W$, and we set
\[
ABf - BAf = [A, B], \quad \text{\textit{etc.}},
\]
then, as we know, the identity
\[
\bigl[[A, B],\, C\bigr] + \bigl[[B, C],\, A\bigr] + \bigl[[C, A],\, B\bigr] \equiv 0
\]
holds. Now the left-hand side of this identity is the symbol of an infinitesimal contact transformation whose characteristic function, by \hyperlink{lie-tg-II-en-Thm-44}{Theorem~44}, \hyperlink{lie-tg-II-en-S-275}{p.~275}, is given by the left-hand side of equation \hyperlink{lie-tg-II-en-Kap-26-Eq-12}{(12)}. On the other hand, the characteristic function of an infinitesimal contact transformation whose symbol vanishes identically is itself identically zero (see \hyperlink{lie-tg-II-en-S-255}{p.~255}). Thus equation \hyperlink{lie-tg-II-en-Kap-26-Eq-12}{(12)} is an identity.

If $U$, $V$, and $W$ are all independent of $z$, identity \hyperlink{lie-tg-II-en-Kap-26-Eq-12}{(12)} plainly coincides with the Jacobi identity (see \hyperlink{lie-tg-II-en-S-171}{p.~171}).

After these preliminary remarks, we turn to the study of finite continuous groups of contact transformations of the space $z, x_1, \dots, x_n$.

\medskip If $r$ characteristic functions $U_1(x,\allowbreak{} y,\allowbreak{} z), \dots, U_r(x,\allowbreak{} y,\allowbreak{} z)$ are to determine an $r$-term group of contact transformations of the space $z, x_1, \dots, x_n$, that is, if the corresponding infinitesimal contact transformations are to generate an $r$-term group, then by \hyperlink{lie-tg-II-en-Thm-53}{Theorem~53}, \hyperlink{lie-tg-II-en-S-321}{p.~321}, it is necessary and sufficient, first, that none of the functions $U_1, \dots, U_r$ can be linearly deduced from the others and, second, that there be relations of the form \Folio{537}{Chapter 26}{lie-II-later}{\PrintNumber{537}{537}}
\hypertarget{lie-tg-II-en-Kap-26-Eq-13}{}
\begin{equation}\tag{13}
\{U_i U_\kappa\} = \sum_{\tau=1}^r c_{i\kappa\tau} U_\tau \range{i, \kappa = 1 \cdots r}.
\end{equation}
If these conditions are satisfied, we call the $r$-term group of contact transformations determined by $U_1, \dots, U_r$ simply \textit{the group $U_1, \dots, U_r$} (see \hyperlink{lie-tg-II-en-S-321}{p.~321}).

If $U_1, \dots, U_r$ determine an $r$-term group of contact transformations in the sense just stated, then the expression
\[
e_1 U_1 + \cdots + e_r U_r
\]
with the $r$ arbitrary parameters $e_1, \dots, e_r$ plainly gives the most general characteristic function contained in this group. On the other hand, if $V$ and $W$ are any two characteristic functions of the group in question, the characteristic function $\{VW\}$ formed by combining $V$ and $W$ always belongs to the group as well.

Let $U_1(x,\allowbreak{} y,\allowbreak{} z), \dots, U_r(x,\allowbreak{} y,\allowbreak{} z)$ be any $r$-term group of contact transformations of the space $z, x_1, \dots, x_n$. If we now introduce new variables $x', y', z'$ in place of $x, y, z$ by an arbitrary contact transformation
\begin{gather*}
x_i' = \Phi_i(x, y, z), \quad y_i' = \Psi_i(x, y, z), \quad z' = \mathsf{X}(x, y, z) \\
\range{i = 1 \cdots n}
\end{gather*}
of the space $z, x_1, \dots, x_n$, the $r$ characteristic functions $U_1(x,\allowbreak{} y,\allowbreak{} z), \dots, U_r(x,\allowbreak{} y,\allowbreak{} z)$ become certain new characteristic functions $V_1(x',\allowbreak{} y',\allowbreak{} z'), \dots, V_r(x',\allowbreak{} y',\allowbreak{} z')$, and the equations
\hypertarget{lie-tg-II-en-Kap-26-Eq-14}{}
\begin{equation}\tag{14}
V_\kappa(x', y', z') = \rho(x, y, z) \cdot U_\kappa(x, y, z) \range{\kappa = 1 \cdots r}
\end{equation}
hold, where the function $\rho(x, y, z)$ is found from the identity
\[
d\mathsf{X} - \sum_{i=1}^n \Psi_i d\Phi_i = \rho \left( dz - \sum_{i=1}^n y_i dx_i \right).
\]
At the same time, the characteristic function
\begin{gather*}
\{U_i U_\kappa\}_{xyz} = \sum_{\nu=1}^n \left[ \frac{\partial U_i}{\partial y_\nu} \left( \frac{\partial U_\kappa}{\partial x_\nu} + y_\nu \frac{\partial U_\kappa}{\partial z} \right) - \frac{\partial U_\kappa}{\partial y_\nu} \left( \frac{\partial U_i}{\partial x_\nu} + y_\nu \frac{\partial U_i}{\partial z} \right) \right] - \\
- U_i \frac{\partial U_\kappa}{\partial z} + U_\kappa \frac{\partial U_i}{\partial z}
\end{gather*}
plainly becomes the characteristic function
\begin{gather*}
\{V_i V_\kappa\}_{x'y'z'} = \sum_{\nu=1}^n \left[ \frac{\partial V_i}{\partial y_\nu'} \left( \frac{\partial V_\kappa}{\partial x_\nu'} + y_\nu' \frac{\partial V_\kappa}{\partial z'} \right) - \frac{\partial V_\kappa}{\partial y_\nu'} \left( \frac{\partial V_i}{\partial x_\nu'} + y_\nu' \frac{\partial V_i}{\partial z'} \right) \right] - \\
- V_i \frac{\partial V_\kappa}{\partial z'} + V_\kappa \frac{\partial V_i}{\partial z'}.
\end{gather*}
\Folio{538}{Chapter 26}{lie-II-later}{\PrintNumber{538}{538}} Thus we have
\[
\{ V_i V_\kappa \}_{x'y'z'} = \rho(x, y, z) \cdot \{ U_i U_\kappa \}_{xyz},
\]
or, by relations \hyperlink{lie-tg-II-en-Kap-26-Eq-13}{(13)} and \hyperlink{lie-tg-II-en-Kap-26-Eq-14}{(14)},
\[
\{ V_i V_\kappa \}_{x'y'z'} = \sum_{\tau=1}^r c_{i\kappa\tau} V_\tau(x', y', z') \range{i, \kappa = 1 \cdots r}.
\]

Thus relations \hyperlink{lie-tg-II-en-Kap-26-Eq-13}{(13)} are independent of the choice of variables, provided, of course, that we admit only changes of variables that are contact transformations of the space $z, x_1, \dots, x_n$.

Let us now expand the characteristic functions of the group $U_1, \dots, U_r$ in powers of $x_i - x_i^0,\allowbreak{} y_i - y_i^0,\allowbreak{} z - z^0$, where by $x_i^0, y_i^0, z^0$ we mean a system of values in general position (see Vol.~I, p.~203), and specifically one at which the $r$ functions $U_1(x,\allowbreak{} y,\allowbreak{} z), \dots, U_r(x,\allowbreak{} y,\allowbreak{} z)$ do not all vanish. For simplicity, however, as on \hyperlink{lie-tg-II-en-S-462}{p.~462}, we will use a suitable contact transformation to choose the variables from the outset so that the quantities $x_i^0, y_i^0, z^0$ all become zero.

\textit{In what follows, then, whenever we speak of groups of contact transformations in general, we always assume that the characteristic functions of these groups are ordinary power series in $x, y, z$ and do not all vanish at $x_i = y_i = z = 0$, where by $x_i = y_i = z = 0$ we always mean a system of values in general position.}

Since under these assumptions the characteristic functions of the group $U_1, \dots, U_r$ do not all vanish at $x_i = y_i = z = 0$, our group certainly contains a characteristic function that is of grade zero in $x, y, z$ and has the form
\[
1 + \cdots,
\]
where the left out terms in $x, y, z$ are of first or higher grade.

On the other hand, there is a finite positive integer $s$ associated with the group $U_1, \dots, U_r$, such that the group contains characteristic functions of $s$-th grade in $x, y, z$ but no characteristic function of $(s + 1)$-th or higher grade.

Indeed, the group $U_1, \dots, U_r$ is finite, so by Vol.~I, Theorem~29, p.~192, there is a finite positive number $s'$ such that in a neighbourhood of \Folio{539}{Chapter 26}{lie-II-later}{\PrintNumber{539}{539}} $x_i = y_i = z = 0$ the group contains no infinitesimal transformation whose series expansion in $x, y, z$ begins with terms of higher than the $s'$-th order. Now to every infinitesimal contact transformation whose series expansion in $x, y, z$ begins with terms of $l$-th order there corresponds a characteristic function of at most the $(2l + 1)$-th grade in $x, y, z$ (see \hyperlink{lie-tg-II-en-S-533}{p.~533}). Consequently, the group $U_1, \dots, U_r$ certainly contains no characteristic function whose grade number in $x, y, z$ is greater than $2s' + 1$. In other words, there really is a finite positive integer $s$ with the property defined above; $s$ is plainly $\leqslant 2s' + 1$.

It follows that every characteristic function $e_1 U_1 + \cdots + e_r U_r$ of the group $U_1, \dots, U_r$ is either of the $s$-th or of lower grade in $x, y, z$. Consequently, for each integer $\kappa$ satisfying the condition $0 \leqslant \kappa \leqslant s$, the group must contain a certain number, say $m_\kappa \geqslant 0$, of characteristic functions
\[
V_1^{(\kappa)}, \dots, V_{m_\kappa}^{(\kappa)}
\]
that are of $\kappa$-th grade in $x, y, z$ and out of which no characteristic function of $(\kappa + 1)$-th or higher grade can be linearly deduced. The sum of the $s + 1$ integers $m_0, m_1, \dots, m_s$ defined in this way is plainly equal to $r$; in particular, the number $m_0$ has the value $1$, and under our assumptions the number $m_s$ is greater than zero. We will leave open whether the numbers $m_1, \dots, m_{s-1}$, too, are all nonzero.

If for each $\kappa \leqslant s$ we choose in the group $U_1, \dots, U_r$ the $m_\kappa$ characteristic functions
\[
V_1^{(\kappa)}, \dots, V_{m_\kappa}^{(\kappa)}
\]
of the kind just described, our group appears in the form
\hypertarget{lie-tg-II-en-Kap-26-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
N = 1 + \cdots \\
V_{i_\kappa}^{(\kappa)} = v_{i_\kappa}^{(\kappa)}(x, y, z) + \cdots \range{i_\kappa = 1 \cdots m_\kappa} \\
\range{\kappa = 1 \cdots s}.
\end{gathered}
\right.
\end{equation}
Here the $v_{i_\kappa}^{(\kappa)}$ denote entire rational functions of $\kappa$-th grade in $x, y, z$, and the $m_\kappa$ entire rational functions $v_1^{(\kappa)}, \dots, v_{m_\kappa}^{(\kappa)}$ are always such that none of them can be linearly deduced from the others. In each case the left out terms are of higher grade in $x, y, z$ than those written down.

\leavevmode \Folio{540}{Chapter 26}{lie-II-later}{\PrintNumber{540}{540}} To the assumptions already made let us now add that our group $U_1, \dots, U_r$ of contact transformations is to be \textit{transitive} as a group of point transformations of the $(2n + 1)$-times extended space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$. Thus in a neighbourhood of the system of values $x_i = y_i = z = 0$ in general position it is to contain $2n + 1$ independent infinitesimal transformations of zeroth order out of which no infinitesimal transformation of first or higher order can be linearly deduced. Since every infinitesimal transformation of zeroth order in $x, y, z$ has a characteristic function of grade zero or one, our requirement plainly amounts to saying that the group is to contain $2n + 1$ characteristic functions of grade zero or one out of which no characteristic function of second or higher grade in $x, y, z$ can be linearly deduced. Consequently our group must contain $2n + 1$ characteristic functions of the form
\[
1 + \cdots, \quad x_i + \cdots, \quad y_i + \cdots \range{i = 1 \cdots n}.
\]
We can therefore say:

\textit{If the $r$-term group of contact transformations $U_1, \dots, U_r$ of the space $z, x_1, \dots, x_n$ is transitive as a group of point transformations of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, it contains $r$ characteristic functions of the form}
\hypertarget{lie-tg-II-en-Kap-26-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
N = 1 + \cdots, \quad X_i = x_i + \cdots, \quad Y_i = y_i + \cdots \\
V_{i_\kappa}^{(\kappa)} = v_{i_\kappa}^{(\kappa)}(x, y, z) + \cdots \\
\range{i = 1 \cdots n;\; i_\kappa = 1 \cdots m_\kappa;\; \kappa = 2 \cdots s}.
\end{gathered}
\right.
\end{equation}
The $v^{(\kappa)}(x,\allowbreak{} y,\allowbreak{} z)$ here hardly need explaining again. The sum $2n + 1 + m_2 + \cdots + m_s$ is of course equal to $r$.

Whereas before we left open whether the numbers $m_2, \dots, m_{s-1}$ are all nonzero, in the present case we can prove that not one of these numbers is zero. Of course, we need only consider the case $s > 2$.

Since $m_s$ is certainly greater than zero, there is at least one characteristic function of $s$-th grade in our group. We choose one, say
\[
V_1^{(s)} = v_1^{(s)}(x, y, z) + \cdots,
\]
and combine it with $X_1, \dots, X_n,\allowbreak{} Y_1, \dots, Y_n$. In this way we get the following $2n$ characteristic functions contained in our group: \Folio{541}{Chapter 26}{lie-II-later}{\PrintNumber{541}{541}}
\begin{align*}
\left\{ X_i V_1^{(s)} \right\} &= - \frac{\partial v_1^{(s)}}{\partial y_i} - x_i \frac{\partial v_1^{(s)}}{\partial z} + \cdots \\
\left\{ Y_i V_1^{(s)} \right\} &= \frac{\partial v_1^{(s)}}{\partial x_i} + y_i \frac{\partial v_1^{(s)}}{\partial z} - y_i \frac{\partial v_1^{(s)}}{\partial z} + \cdots,
\end{align*}
where the left out terms in $x, y, z$ are of the $s$-th and higher grades. Now if our group contained no characteristic function of $(s - 1)$-th grade, the entire rational functions of $(s - 1)$-th grade
\[
\frac{\partial v_1^{(s)}}{\partial x_i}, \quad \frac{\partial v_1^{(s)}}{\partial y_i} + x_i \frac{\partial v_1^{(s)}}{\partial z} \range{i = 1 \cdots n}
\]
would all have to vanish identically, so $v_1^{(s)}$ would have to be independent of all $x, y, z$. But that is impossible, for $v_1^{(s)}$ is an entire rational function of $s$-th grade and we may assume that $s$ is $> 2$. Thus our group contains at least one characteristic function of $(s - 1)$-th grade, and the number $m_{s-1}$ is certainly $> 0$. It follows in the same way that $m_{s-2} > 0$ as well, and so on. In short, we see that none of the numbers $m_2, \dots, m_{s-1}$ can vanish.

From now on, for ease of expression, we will simply call the $r$-term group of contact transformations determined by the $r$ characteristic functions \hyperlink{lie-tg-II-en-Kap-26-Eq-16}{(16)} the group $G$.

If we combine the $m_2$ characteristic functions of second grade
\[
V_j^{(2)} = v_j^{(2)}(x, y, z) + \cdots \range{j = 1 \cdots m_2}
\]
in pairs, then by \hyperlink{lie-tg-II-en-Thm-85}{Theorem~85}, \hyperlink{lie-tg-II-en-S-527}{p.~527}, we get
\hypertarget{lie-tg-II-en-Kap-26-Eq-17}{}
\begin{equation}\tag{17}
\begin{gathered}
\left\{ V_i^{(2)} V_j^{(2)} \right\} = \left\{ v_i^{(2)} v_j^{(2)} \right\} + \cdots \\
\range{i, j = 1 \cdots m_2},
\end{gathered}
\end{equation}
where $\left\{ v_i^{(2)} v_j^{(2)} \right\}$ is an entire rational function of second grade, while the left out terms are of third and higher grades. Now the functions \hyperlink{lie-tg-II-en-Kap-26-Eq-17}{(17)} must plainly be linearly deducible from the $r - 2n - 1$ functions
\hypertarget{lie-tg-II-en-Kap-26-Eq-18}{}
\begin{equation}\tag{18}
\left\{
\begin{gathered}
V_{i_\kappa}^{(\kappa)} = v_{i_\kappa}^{(\kappa)}(x, y, z) + \cdots \\
\range{i_\kappa = 1 \cdots m_\kappa;\; \kappa = 2 \cdots s}.
\end{gathered}
\right.
\end{equation}
It follows that each $\left\{ v_i^{(2)} v_j^{(2)} \right\}$ can be linearly deduced from $v_1^{(2)}, \dots, v_{m_2}^{(2)}$. In other words, the $m_2$ entire rational functions of second grade \Folio{542}{Chapter 26}{lie-II-later}{\PrintNumber{542}{542}}
\hypertarget{lie-tg-II-en-Kap-26-Eq-19}{}
\begin{equation}\tag{19}
\overline{V}_j^{(2)} = v_j^{(2)}(x, y, z) \range{j = 1 \cdots m_2},
\end{equation}
considered as characteristic functions, determine a group of contact transformations of the space $z, x_1, \dots, x_n$. This group, which we may call $g$, is plainly $m_2$-term and is a subgroup of the $(n(2n + 1) + 1)$-term group of contact transformations
\hypertarget{lie-tg-II-en-Kap-26-Eq-20}{}
\begin{equation}\tag{20}
\begin{gathered}
x_i x_\kappa, \quad x_i y_\kappa, \quad y_i y_\kappa, \quad z - \tfrac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\end{equation}

We see, then, that \textit{to every $r$-term group of contact transformations of the space $z, x_1, \dots, x_n$ that is transitive as a group of point transformations of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$\EDNote{fn110}{542}{*)}{Strictly speaking, we should also add that the characteristic functions of $G$ must all behave regularly in a neighbourhood of $x_i = y_i = z = 0$ and that $x_i = y_i = z = 0$ must be a point in general position; cf., however, what was said on \hyperlink{lie-tg-II-en-S-538}{p.~538}.} there corresponds a uniquely determined subgroup of the group of contact transformations} \hyperlink{lie-tg-II-en-Kap-26-Eq-20}{(20)}. The most general characteristic function of this subgroup is formed by the terms of second grade of the most general characteristic function of second grade contained in $G$.

The group $g$ has a very simple meaning.

We first note that the $r - 2n - 1$ characteristic functions \hyperlink{lie-tg-II-en-Kap-26-Eq-18}{(18)} also determine, by themselves, an $(r - 2n - 1)$-term group of contact transformations $G'$ contained in $G$ as a subgroup. Considered as a group of point transformations of the space $x_1, \dots, x_n,\allowbreak{} y_1, \dots, y_n,\allowbreak{} z$, $G'$ leaves the point $x_i = y_i = z = 0$ invariant. In fact, it is even the largest continuous subgroup contained in $G$ that leaves this point invariant, as follows at once from the remark on \hyperlink{lie-tg-II-en-S-533}{p.~533}. Now the Pfaffian equation
\[
dz - \sum_{\nu=1}^n y_\nu dx_\nu = 0
\]
assigns to the point $x_i = y_i = z = 0$ a certain plane bundle of $\infty^{2n-1}$ directions $x_1', \dots, x_n',\allowbreak{} y_1', \dots, y_n',\allowbreak{} z'$, represented by the equation $z' = 0$. This bundle naturally remains invariant under $G'$ as well, but in general its individual directions are permuted among themselves. Finally, if we recall that, by \hyperlink{lie-tg-II-en-S-533}{p.~533} f., every characteristic function of third or higher grade gives an infinitesimal \Folio{543}{Chapter 26}{lie-II-later}{\PrintNumber{543}{543}} contact transformation that, considered as an infinitesimal point transformation of the space $x_1, \dots, x_n,\; y_1, \dots, y_n,\; z$, leaves every individual direction of the bundle $z' = 0$ fixed, we see that the groups $G'$ and $g$ both transform the $\infty^{2n-1}$ directions of the bundle $z' = 0$ in exactly the same way.

\textit{Thus, if we interpret the group $G$ as a group of point transformations of the space $x_1, \dots, x_n,\; y_1, \dots, y_n,\; z$ and fix the point $x_i = y_i = z = 0$, then the remaining transformations of $G$ transform the $\infty^{2n-1}$ directions of the bundle $z' = 0$ in exactly the same way as the group $g$ does.}

Let us now introduce into the group $G$ new variables $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ in place of $x, y, z$ by a contact transformation
\begin{equation}\tag{5}
\begin{gathered}
\mathfrak{x}_i = \Xi_i(x, y, z), \quad \mathfrak{y}_i = \mathsf{H}_i(x, y, z), \quad \mathfrak{z} = \mathsf{Z}(x, y, z) \\
\range{i = 1 \cdots n}
\end{gathered}
\end{equation}
of the kind defined on \hyperlink{lie-tg-II-en-S-528}{p.~528}. Let $\mathfrak{G}$ be the group of contact transformations of the space $\mathfrak{z},\allowbreak{} \mathfrak{x}_1, \dots, \mathfrak{x}_n$ that we get in this way. We find its characteristic functions by applying the contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} to the characteristic functions \hyperlink{lie-tg-II-en-Kap-26-Eq-16}{(16)}, so by the arguments on \hyperlink{lie-tg-II-en-S-528}{pp.~528} ff. they have the form
\hypertarget{lie-tg-II-en-Kap-26-Eq-21}{}
\begin{equation}\tag{21}
\left\{
\begin{gathered}
\mathfrak{V}_{i_\kappa}^{(\kappa)} = \mathfrak{v}_{i_\kappa}^{(\kappa)}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) + \cdots \\
\range{i_\kappa = 1 \cdots m_\kappa; \; \kappa = 0, 1 \cdots s; \; m_0 = 1, m_1 = 2n},
\end{gathered}
\right.
\end{equation}
where $\mathfrak{v}_1^{(\kappa)}, \dots, \mathfrak{v}_{m_\kappa}^{(\kappa)}$ are entire rational functions of $\kappa$-th grade in $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$, none of which can be linearly deduced from the others.

If we actually want to calculate the entire rational function $\mathfrak{v}_{i_\kappa}^{(\kappa)}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$, we need only follow \hyperlink{lie-tg-II-en-S-531}{p.~531} and form the reduced contact transformation corresponding to \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)}:
\begin{equation}\tag{8}
\left\{
\begin{gathered}
\mathfrak{x}_i = \sum_{\nu=1}^n (a_{i\nu} x_\nu + b_{i\nu} y_\nu) \\
\mathfrak{y}_i = \sum_{\nu=1}^n (\mathfrak{a}_{i\nu} x_\nu + \mathfrak{b}_{i\nu} y_\nu) \\
\mathfrak{z} = \mathfrak{C} z + \sum_{\mu,\,\nu}^{1 \cdots n} (\delta_{\mu\nu} x_\mu x_\nu + \varepsilon_{\mu\nu} x_\mu y_\nu + \vartheta_{\mu\nu} y_\mu y_\nu) \\
\range{i = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
\Folio{544}{Chapter 26}{lie-II-later}{\PrintNumber{544}{544}} Then by \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} the equation
\[
\mathfrak{v}_{i_\kappa}^{(\kappa)}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) = \mathfrak{C} \cdot v_{i_\kappa}^{(\kappa)}(x, y, z)
\]
holds, so $\mathfrak{v}_{i_\kappa}^{(\kappa)}(\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z})$ is the characteristic function that $v_{i_\kappa}^{(\kappa)}(x, y, z)$ becomes under the reduced contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)}.

The group $\mathfrak{G}$, considered as a group of point transformations of the space $\mathfrak{x}_1, \dots, \mathfrak{x}_n,\; \mathfrak{y}_1, \dots, \mathfrak{y}_n,\; \mathfrak{z}$, is naturally transitive, so by \hyperlink{lie-tg-II-en-S-542}{p.~542} there is associated with it a certain subgroup $\mathfrak{g}$ of the group of contact transformations
\begin{gather*}
\mathfrak{x}_i \mathfrak{x}_\kappa, \quad \mathfrak{x}_i \mathfrak{y}_\kappa, \quad \mathfrak{y}_i \mathfrak{y}_\kappa, \quad \mathfrak{z} - \frac{1}{2} \sum_{\nu=1}^n \mathfrak{x}_\nu \mathfrak{y}_\nu \\
\range{i, \kappa = 1 \cdots n}.
\end{gather*}
This subgroup $\mathfrak{g}$ is plainly $m_2$-term and has the form
\[
\overline{\mathfrak{V}}_j^{(2)} = \mathfrak{v}_j^{(2)}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z}) \range{j = 1 \cdots m_2}.
\]

But if we recall the connection just explained between $v_j^{(2)}(x, y, z)$ and $\mathfrak{v}_j^{(2)}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$, we see at once that $\mathfrak{g}$ is similar to the group $g$ defined earlier under the reduced contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)}. So we can say:

\textit{If the two $r$-term groups of contact transformations $G$ and $\mathfrak{G}$ of the space $z, x_1, \dots, x_n$ are transitive when considered as groups of point transformations of the space $x_1, \dots, x_n,\; y_1, \dots, y_n,\; z$, and are similar under a contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)} of the kind defined on \hyperlink{lie-tg-II-en-S-528}{p.~528}, then the two subgroups $g$ and $\mathfrak{g}$ of the group \hyperlink{lie-tg-II-en-Kap-26-Eq-20}{(20)} of contact transformations associated with them as on \hyperlink{lie-tg-II-en-S-542}{p.~542} are similar under the reduced contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} corresponding to \hyperlink{lie-tg-II-en-Kap-26-Eq-5}{(5)}.}

The preceding arguments lead us to a natural classification of the groups of contact transformations of the space $z, x_1, \dots, x_n$ that are transitive as groups of point transformations of the space $x_1, \dots, x_n,\; y_1, \dots, y_n,\; z$. \textit{We put two such groups $G$ and $\mathfrak{G}$ in the same class whenever their associated subgroups $g$ and $\mathfrak{g}$ of the group \hyperlink{lie-tg-II-en-Kap-26-Eq-20}{(20)} of contact transformations are similar under a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)}. On the other hand, we put $G$ and $\mathfrak{G}$ in different classes if $g$ and $\mathfrak{g}$ are not similar under a contact transformation of the form \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)}.}

\leavevmode \Folio{545}{Chapter 26}{lie-II-later}{\PrintNumber{545}{545}} Let us not forget that the totality of contact transformations \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} forms a group in which \hyperlink{lie-tg-II-en-Kap-26-Eq-20}{(20)} is the largest continuous group (see \hyperlink{lie-tg-II-en-S-532}{p.~532}). If it turns out that the totality of contact transformations \hyperlink{lie-tg-II-en-Kap-26-Eq-8}{(8)} coincides with the totality of finite transformations of the group \hyperlink{lie-tg-II-en-Kap-26-Eq-20}{(20)}, our classification would simply mean that $G$ and $\mathfrak{G}$ belong to the same class if and only if the associated groups $g$ and $\mathfrak{g}$ are conjugate within the group \hyperlink{lie-tg-II-en-Kap-26-Eq-20}{(20)}.

We could now use the classification just set out of the groups of contact transformations of the space $z, x_1, \dots, x_n$ that are transitive as groups of point transformations of the space $x_1, \dots, x_n,\; y_1, \dots, y_n,\; z$, much as in Vol.~I, pp.~605 ff., to give a starting point for determining all these groups. We will not do that, however, and in the next two paragraphs we will deal only with a special case, though a very important one.

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{125}

If we combine the characteristic function of second grade
\[
Z = z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu + \cdots
\]
with the characteristic function of $m$-th grade
\[
W = w^{(m)}(x, y, z) + \cdots,
\]
where $w^{(m)}$ denotes an entire rational function of $m$-th grade, we get
\begin{align*}
\{ Z W \} &= \left\{ z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu,\; w^{(m)} \right\} + \cdots \\
&= - \frac{1}{2} \sum_{\nu=1}^n x_\nu \left( \frac{\partial w^{(m)}}{\partial x_\nu} + y_\nu \frac{\partial w^{(m)}}{\partial z} \right) - \\
&\quad - \frac{1}{2} \sum_{\nu=1}^n y_\nu \frac{\partial w^{(m)}}{\partial y_\nu} + w^{(m)} - \\
&\quad - \left( z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu \right) \frac{\partial w^{(m)}}{\partial z} + \cdots,
\end{align*}
or, using the relation
\[
\sum_{\nu=1}^n \left( x_\nu \frac{\partial w^{(m)}}{\partial x_\nu} + y_\nu \frac{\partial w^{(m)}}{\partial y_\nu} \right) + 2 z \frac{\partial w^{(m)}}{\partial z} = m \cdot w^{(m)},
\]
simply \Folio{546}{Chapter 26}{lie-II-later}{\PrintNumber{546}{546}}
\[
\{ Z W \} = \frac{2 - m}{2} \cdot w^{(m)}(x, y, z) + \cdots,
\]
where the left out terms are of the $(m + 1)$-th and higher grades. Hence the following holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{26}{1}\textit{If we combine the characteristic function}
\[
Z = z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu + \cdots
\]
\textit{with a characteristic function $W$ of $m$-th grade in $x, y, z$, then the resulting characteristic function $\{Z W\}$ is again of $m$-th grade\Sic{2-K154} in $x, y, z$, and its terms of $m$-th grade are found by multiplying the terms of $m$-th grade of $W$ by $\frac{1}{2}(2 - m)$.}

We will now apply this proposition to certain groups of contact transformations.

Let
\begin{gather*}
W_{i_\kappa}^{(\kappa)} = w_{i_\kappa}^{(\kappa)}(x, y, z) + \cdots \\
\range{\kappa = 0, 1 \cdots s;\; i_\kappa = 1 \cdots m_\kappa}
\end{gather*}
be any $(m_0 + m_1 + \cdots + m_s)$-term group of contact transformations of the space $z, x_1, \dots, x_n$ that contains, for each $\kappa \leqslant s$, exactly $m_\kappa$ characteristic functions $W_1^{(\kappa)}, \dots, W_{m_\kappa}^{(\kappa)}$ of $\kappa$-th grade out of which no function of $(\kappa + 1)$-th or higher grade can be linearly deduced. We do not require the numbers $m_0,\allowbreak{} m_1, \dots, m_{s-1}$ to be all nonzero, though $m_s$ must of course not vanish. We will, however, assume that among the $m_2$ characteristic functions of second grade in our group there is a function of the form
\[
Z = z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu + \cdots.
\]

Under these assumptions there are relations of the form
\hypertarget{lie-tg-II-en-Kap-26-Eq-22}{}
\begin{equation}\tag{22}
\left\{ Z W_j^{(s)} \right\} = \frac{2 - s}{2} \cdot W_j^{(s)} \range{j = 1 \cdots m_s}
\end{equation}
between $Z$ and the characteristic functions $W_1^{(s)}, \dots, W_{m_s}^{(s)}$ of $s$-th grade. There are also relations of the form \Folio{547}{Chapter 26}{lie-II-later}{\PrintNumber{547}{547}}
\[
\left\{ Z W_j^{(s-1)} \right\} = \frac{3 - s}{2} \cdot W_j^{(s-1)} + \sum_{\tau=1}^{m_s} C_{j\tau} W_\tau^{(s)}
\]
between $Z$ and the characteristic functions $W_1^{(s-1)}, \dots, W_{m_{s-1}}^{(s-1)}$ of $(s - 1)$-th grade, or, if we set
\[
\mathfrak{W}_j^{(s-1)} = W_j^{(s-1)} + \sum_{\tau=1}^{m_s} \lambda_{j\tau} W_\tau^{(s)},
\]
the following relations:
\[
\left\{ Z \mathfrak{W}_j^{(s-1)} \right\} = \frac{3 - s}{2} \cdot \mathfrak{W}_j^{(s-1)} + \sum_{\tau=1}^{m_s} \left( C_{j\tau} - \frac{1}{2} \lambda_{j\tau} \right) W_\tau^{(s)}.
\]
So if we choose $\lambda_{j\tau} = 2 C_{j\tau}$ and again write $W_j^{(s-1)}$ for $\mathfrak{W}_j^{(s-1)}$, we have simply
\[
\left\{ Z W_j^{(s-1)} \right\} = \frac{3 - s}{2} W_j^{(s-1)} \range{j = 1 \cdots m_{s-1}}.
\]
This normalizes all the characteristic functions of $(s - 1)$-th grade in our group (cf. Vol.~I, p.~610).

We can normalize the characteristic functions of $(s - 2)$-th grade in the same way. For if we set
\begin{gather*}
\mathfrak{W}_j^{(s-2)} = W_j^{(s-2)} + \sum_{\tau=1}^{m_{s-1}} \mathsf{K}_{j\tau} W_\tau^{(s-1)} + \sum_{\tau=1}^{m_s} \Lambda_{j\tau} W_\tau^{(s)} \\
\range{j = 1 \cdots m_{s-2}},
\end{gather*}
choose $\mathsf{K}$ and $\Lambda$ suitably, and finally write $W_j^{(s-2)}$ again for $\mathfrak{W}_j^{(s-2)}$, we get
\[
\left\{ Z W_j^{(s-2)} \right\} = \frac{4 - s}{2} W_j^{(s-2)} \range{j = 1 \cdots m_{s-2}}.
\]

If we go on in this way, we eventually reach the point where all the characteristic functions of our group are normalized, with the sole exception of $Z$ itself, and relations of the simple form
\hypertarget{lie-tg-II-en-Kap-26-Eq-23}{}
\begin{equation}\tag{23}
\begin{gathered}
\left\{ Z W_{i_\kappa}^{(\kappa)} \right\} = \frac{2 - \kappa}{2} W_{i_\kappa}^{(\kappa)} \\
\range{\kappa = 0, 1 \cdots s;\; i_\kappa = 1 \cdots m_\kappa}
\end{gathered}
\end{equation}
hold.

On the other hand, any two characteristic functions $W_{i_\kappa}^{(\kappa)}$ and $W_{j_l}^{(l)}$ of our group are now linked by a relation of the form \Folio{548}{Chapter 26}{lie-II-later}{\PrintNumber{548}{548}}
\hypertarget{lie-tg-II-en-Kap-26-Eq-24}{}
\begin{equation}\tag{24}
\left\{
\begin{gathered}
\begin{aligned}
\{ W_{i_\kappa}^{(\kappa)} W_{j_l}^{(l)} \} &= \sum_{\tau=1}^{m_{\kappa+l-2}} c_{i_\kappa j_l \tau} W_{\tau}^{(\kappa+l-2)} + \\
&\quad + \sum_{\pi=\kappa+l-1}^s \sum_{\tau_\pi=1}^{m_\pi} C_{i_\kappa j_l \tau_\pi}^{(\pi)} W_{\tau_\pi}^{(\pi)}
\end{aligned} \\
\range{i_\kappa = 1 \cdots m_\kappa;\; j_l = 1 \cdots m_l;\; \kappa, l = 0,\; 1 \cdots s},
\end{gathered}
\right.
\end{equation}
in which the $c_{i_\kappa j_l \tau}$ are completely determined by the terms of lowest grade of $W_{i_\kappa}^{(\kappa)}$ and $W_{j_l}^{(l)}$ and always vanish whenever $\kappa + l - 2 > s$ or $< 0$. To find the $C$ as well, we form the identity
\[
\Bigl\{ Z \bigl\{ W_{i_\kappa}^{(\kappa)} W_{j_l}^{(l)} \bigr\} \Bigr\} + \Bigl\{ W_{i_\kappa}^{(\kappa)} \bigl\{ W_{j_l}^{(l)} Z \bigr\} \Bigr\} + \Bigl\{ W_{j_l}^{(l)} \bigl\{ Z W_{i_\kappa}^{(\kappa)} \bigr\} \Bigr\} = 0,
\]
which, using relations \hyperlink{lie-tg-II-en-Kap-26-Eq-23}{(23)}, takes the form
\[
\Bigl\{ Z \bigl\{ W_{i_\kappa}^{(\kappa)} W_{j_l}^{(l)} \bigr\} \Bigr\} = \frac{4 - \kappa - l}{2} \bigl\{ W_{i_\kappa}^{(\kappa)} W_{j_l}^{(l)} \bigr\}.
\]
If in this identity we substitute expression \hyperlink{lie-tg-II-en-Kap-26-Eq-24}{(24)} for $\{ W_{i_\kappa}^{(\kappa)} W_{j_l}^{(l)} \}$, then, after dropping the terms with $W_{\tau}^{(\kappa+l-2)}$ that cancel, we get the relation
\[
\sum_{\pi=\kappa+l-1}^s \sum_{\tau_\pi=1}^{m_\pi} \frac{2 - \pi}{2} \cdot C_{i_\kappa j_l \tau_\pi}^{(\pi)} W_{\tau_\pi}^{(\pi)} = \frac{4 - \kappa - l}{2} \sum_{\pi=\kappa+l-1}^s \sum_{\tau_\pi=1}^{m_\pi} C_{i_\kappa j_l \tau_\pi}^{(\pi)} W_{\tau_\pi}^{(\pi)},
\]
which decomposes into the following relations:
\begin{gather*}
(2 + \pi - \kappa - l) C_{i_\kappa j_l \tau_\pi}^{(\pi)} = 0 \\
\range{\pi = \kappa + l - 1,\; \kappa + l,\; \dots, s}.
\end{gather*}
Thus the $C$ must all vanish.

To state this result conveniently, let us point out that to every group of contact transformations
\begin{gather*}
W_{i_\kappa}^{(\kappa)} = w_{i_\kappa}^{(\kappa)}(x, y, z) + \cdots \\
\range{\kappa = 0,\; 1 \cdots s;\; i_\kappa = 1 \cdots m_\kappa}
\end{gather*}
there corresponds a reduced group of contact transformations
\begin{gather*}
\overline{W}_{i_\kappa}^{(\kappa)} = w_{i_\kappa}^{(\kappa)}(x, y, z) \\
\range{\kappa = 0,\; 1 \cdots s;\; i_\kappa = 1 \cdots m_\kappa}
\end{gather*}
with the same number of terms, whose characteristic functions of $\kappa$-th grade come from the $m_\kappa$ functions $W_{i_\kappa}^{(\kappa)}$ of $\kappa$-th grade by omitting all terms \Folio{549}{Chapter 26}{lie-II-later}{\PrintNumber{549}{549}} of the $(\kappa + 1)$-th and higher grades. With this in mind, we can say:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-II-en}{26}{2}\textit{If an $(m_0 + m_1 + \cdots + m_s)$-term group of contact transformations of the space $z$, $x_1, \dots, x_n$ contains, for each $\kappa \leqslant s$, exactly $m_\kappa$ characteristic functions of $\kappa$-th grade}
\[
W_{i_\kappa}^{(\kappa)} = w_{i_\kappa}^{(\kappa)}(x, y, z) + \cdots \range{i_\kappa = 1 \cdots m_\kappa},
\]
\textit{out of which no function of $(\kappa + 1)$-th or higher grade can be linearly deduced, and if in particular it contains a characteristic function of second grade of the form}
\[
Z = z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu + \cdots,
\]
\textit{then it is equally composed with the reduced group of contact transformations}
\begin{gather*}
\overline{W}_{i_\kappa}^{(\kappa)} = w_{i_\kappa}^{(\kappa)}(x, y, z) \\
\range{\kappa = 0,\; 1 \cdots s;\; i_\kappa = 1 \cdots m_\kappa},
\end{gather*}
\textit{whose characteristic functions $\overline{W}_{i_\kappa}^{(\kappa)}$ of $\kappa$-th grade come from the functions $W_{i_\kappa}^{(\kappa)}$ by omitting all terms of the $(\kappa + 1)$-th and higher grades. At the same time, it is always possible to normalize the characteristic functions $W_{i_\kappa}^{(\kappa)}$ so that the same relations}
\begin{gather*}
\{ W_{i_\kappa}^{(\kappa)} W_{j_l}^{(l)} \} = \sum_{\tau=1}^{m_{\kappa+l-2}} c_{i_\kappa j_l \tau} W_{\tau}^{(\kappa+l-2)} \\
\range{\kappa, l = 0,\; 1 \cdots s;\; i_\kappa = 1 \cdots m_\kappa;\; j_l = 1 \cdots m_l}
\end{gather*}
\textit{hold between the $W_{i_\kappa}^{(\kappa)}$, with the same constants, as hold between the $\overline{W}_{i_\kappa}^{(\kappa)}$:}
\begin{gather*}
\{ \overline{W}_{i_\kappa}^{(\kappa)} \overline{W}_{j_l}^{(l)} \} = \sum_{\tau=1}^{m_{\kappa+l-2}} c_{i_\kappa j_l \tau} \overline{W}_{\tau}^{(\kappa+l-2)} \\
\range{\kappa, l = 0,\; 1 \cdots s;\; i_\kappa = 1 \cdots m_\kappa;\; j_l = 1 \cdots m_l}.
\end{gather*}

\par\Needspace{5\baselineskip}

\LiePar{lie-tg-II-en}{126}

We will now apply the results of the preceding paragraph to the special case in which the group of contact transformations of the space $z$, $x_1, \dots, x_n$ under consideration is transitive as a group of point transformations of the space $x_1, \dots, x_n$, $y_1, \dots, y_n$, $z$.

We are thus considering a $(2n + 1 + m_2 + \cdots + m_s)$-term group of contact transformations that contains $2n + 1$ characteristic functions of grade zero and one of the form \Folio{550}{Chapter 26}{lie-II-later}{\PrintNumber{550}{550}}
\begin{gather*}
N = 1 + \cdots, \quad X_i = x_i + \cdots, \quad Y_i = y_i + \cdots \\
\range{i = 1 \cdots n},
\end{gather*}
and in addition, for every $\kappa$ satisfying the condition $2 \leqslant \kappa \leqslant s$, exactly $m_\kappa$ characteristic functions of $\kappa$-th grade
\[
W_{i_\kappa}^{(\kappa)} = w_{i_\kappa}^{(\kappa)}(x, y, z) + \cdots \range{i_\kappa = 1 \cdots m_\kappa}
\]
out of which no function of $(\kappa + 1)$-th or higher grade can be linearly deduced. In particular, we naturally assume that among the characteristic functions of second grade in our group there is one of the form
\[
Z = z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu + \cdots.
\]
We may also mention that the numbers $m_2$, $m_3, \dots, m_s$ are all nonzero (cf. \hyperlink{lie-tg-II-en-S-540}{p.~540} f.).

On the strength of the arguments of the preceding paragraph, let us suppose from the outset that the characteristic functions $N$, $X_i$, $Y_i$, $W_{i_\kappa}^{(\kappa)}$ of our group are normalized so that exactly the same relations hold between them as between the characteristic functions
\begin{gather*}
\overline{N} = 1, \quad \overline{X}_i = x_i, \quad \overline{Y}_i = y_i \\
\overline{W}_{i_\kappa}^{(\kappa)} = w_{i_\kappa}^{(\kappa)}(x, y, z) \\
\range{i = 1 \cdots n,\; \kappa = 2 \cdots s;\; i_\kappa = 1 \cdots m_\kappa}
\end{gather*}
of the corresponding reduced group of contact transformations. Accordingly, the $2n + 2$ characteristic functions
\hypertarget{lie-tg-II-en-Kap-26-Eq-25}{}
\begin{equation}\tag{25}
\left\{
\begin{gathered}
N = 1 + \cdots, \quad X_i = x_i + \cdots, \quad Y_i = y_i + \cdots \\
Z = z - \frac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu + \cdots \\
\range{i = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
by themselves determine a $(2n + 2)$-term group of contact transformations whose composition is given by the relations
\hypertarget{lie-tg-II-en-Kap-26-Eq-26}{}
\begin{equation}\tag{26}
\left\{
\begin{gathered}
\{ X_i X_\kappa \} = 0, \quad \{ Y_i X_\kappa \} = \varepsilon_{i\kappa} N, \quad \{ Y_i Y_\kappa \} = 0 \\
\{ N X_i \} = 0, \quad \{ N Y_i \} = 0 \\
\{ Z N \} = N, \quad \{ Z X_i \} = \frac{1}{2} X_i, \quad \{ Z Y_i \} = \frac{1}{2} Y_i \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}

Following Proposition~10, \hyperlink{lie-tg-II-en-S-273}{p.~273}, we now write the group \hyperlink{lie-tg-II-en-Kap-26-Eq-25}{(25)} of contact transformations as a group of homogeneous \Folio{551}{Chapter 26}{lie-II-later}{\PrintNumber{551}{551}} contact transformations in the $2n + 2$ variables $\mathfrak{x}_1, \dots, \mathfrak{x}_{n+1}$, $\mathfrak{p}_1, \dots, \mathfrak{p}_{n+1}$. Thus we set
\hypertarget{lie-tg-II-en-Kap-26-Eq-27}{}
\begin{equation}\tag{27}
\left\{
\begin{aligned}
x_1 &= \mathfrak{x}_1, \dots, x_n = \mathfrak{x}_n, \quad z = \mathfrak{x}_{n+1} \\
y_1 &= - \frac{\mathfrak{p}_1}{\mathfrak{p}_{n+1}}, \dots, y_n = - \frac{\mathfrak{p}_n}{\mathfrak{p}_{n+1}}
\end{aligned}
\right.
\end{equation}
and also multiply each characteristic function \hyperlink{lie-tg-II-en-Kap-26-Eq-25}{(25)} by $- \mathfrak{p}_{n+1}$. In this way we get the $(2n + 2)$-term group of homogeneous contact transformations
\hypertarget{lie-tg-II-en-Kap-26-Eq-25p}{}
\begin{equation}\tag{25$'$}
\left\{
\begin{gathered}
\begin{aligned}
\mathfrak{X}_i(\mathfrak{x}, \mathfrak{p}) &= - \mathfrak{p}_{n+1} X_i, & \quad &\mathfrak{X}_{n+1}(\mathfrak{x}, \mathfrak{p}) = - \mathfrak{p}_{n+1} Z \\
\mathfrak{P}_i(\mathfrak{x}, \mathfrak{p}) &= - \mathfrak{p}_{n+1} Y_i, & \quad &\mathfrak{P}_{n+1} = - \mathfrak{p}_{n+1} N
\end{aligned} \\
\range{i = 1 \cdots n},
\end{gathered}
\right.
\end{equation}
whose composition, by the arguments on \hyperlink{lie-tg-II-en-S-274}{pp.~274} and \hyperlink{lie-tg-II-en-S-275}{275}, is defined by the relations
\hypertarget{lie-tg-II-en-Kap-26-Eq-26p}{}
\begin{equation}\tag{26$'$}
\left\{
\begin{gathered}
(\mathfrak{X}_i \mathfrak{X}_\kappa)_{\mathfrak{x}\mathfrak{p}} = 0, \quad (\mathfrak{P}_i \mathfrak{X}_\kappa)_{\mathfrak{x}\mathfrak{p}} = \varepsilon_{i\kappa} \mathfrak{P}_{n+1}, \quad (\mathfrak{P}_i \mathfrak{P}_\kappa)_{\mathfrak{x}\mathfrak{p}} = 0 \\
(\mathfrak{P}_{n+1} \mathfrak{X}_i)_{\mathfrak{x}\mathfrak{p}} = 0, \quad (\mathfrak{P}_{n+1} \mathfrak{P}_i)_{\mathfrak{x}\mathfrak{p}} = 0 \\
(\mathfrak{X}_{n+1} \mathfrak{P}_{n+1})_{\mathfrak{x}\mathfrak{p}} = \mathfrak{P}_{n+1}, \quad (\mathfrak{X}_{n+1} \mathfrak{X}_i)_{\mathfrak{x}\mathfrak{p}} = \frac{1}{2} \mathfrak{X}_i, \quad (\mathfrak{X}_{n+1} \mathfrak{P}_i)_{\mathfrak{x}\mathfrak{p}} = \frac{1}{2} \mathfrak{P}_i \\
\range{i, \kappa = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
Now notice that the $2n + 2$ functions
\begin{gather*}
\mathfrak{X}_i' = - \mathfrak{x}_i' \mathfrak{p}_{n+1}', \quad \mathfrak{X}_{n+1}' = - \mathfrak{x}_{n+1}' \mathfrak{p}_{n+1}' - \frac{1}{2} \sum_{\nu=1}^n \mathfrak{x}_\nu' \mathfrak{p}_\nu' \\
\mathfrak{P}_i' = \mathfrak{p}_i', \quad \mathfrak{P}_{n+1}' = - \mathfrak{p}_{n+1}' \\
\range{i = 1 \cdots n}
\end{gather*}
in turn satisfy relations of the form
\hypertarget{lie-tg-II-en-Kap-26-Eq-26pp}{}
\begin{equation}\tag{26$''$}
\left\{
\begin{gathered}
(\mathfrak{X}_i' \mathfrak{X}_\kappa')_{\mathfrak{x}'\mathfrak{p}'} = 0, \quad (\mathfrak{P}_i' \mathfrak{X}_\kappa')_{\mathfrak{x}'\mathfrak{p}'} = \varepsilon_{i\kappa} \mathfrak{P}_{n+1}', \quad (\mathfrak{P}_i' \mathfrak{P}_\kappa')_{\mathfrak{x}'\mathfrak{p}'} = 0 \\
(\mathfrak{P}_{n+1}' \mathfrak{X}_i')_{\mathfrak{x}'\mathfrak{p}'} = 0, \quad (\mathfrak{P}_{n+1}' \mathfrak{P}_i')_{\mathfrak{x}'\mathfrak{p}'} = 0 \\
(\mathfrak{X}_{n+1}' \mathfrak{P}_{n+1}')_{\mathfrak{x}'\mathfrak{p}'} = \mathfrak{P}_{n+1}', \quad (\mathfrak{X}_{n+1}' \mathfrak{X}_i')_{\mathfrak{x}'\mathfrak{p}'} = \frac{1}{2} \mathfrak{X}_i', \quad (\mathfrak{X}_{n+1}' \mathfrak{P}_i')_{\mathfrak{x}'\mathfrak{p}'} = \frac{1}{2} \mathfrak{P}_i' \\
\range{i, \kappa = 1 \cdots n}
\end{gathered}
\right.
\end{equation}
and therefore also determine a $(2n + 2)$-term group of homogeneous contact transformations. Notice further that $\mathfrak{X}_1, \dots, \mathfrak{X}_{n+1}$, $\mathfrak{P}_1, \dots, \mathfrak{P}_{n+1}$ are independent functions of $\mathfrak{x},\allowbreak{} \mathfrak{p}$, and that $\mathfrak{X}_1', \dots, \mathfrak{X}_{n+1}'$, $\mathfrak{P}_1', \dots, \mathfrak{P}_{n+1}'$ are likewise independent functions of $\mathfrak{x}',\allowbreak{} \mathfrak{p}'$. It follows at once (see \hyperlink{lie-tg-II-en-Thm-52}{Theorem~52}, \hyperlink{lie-tg-II-en-S-311}{p.~311}) that there is a homogeneous contact transformation between the variables $\mathfrak{x},\allowbreak{} \mathfrak{p}$ and $\mathfrak{x}',\allowbreak{} \mathfrak{p}'$ that transfers each of $\mathfrak{X}_1, \dots, \mathfrak{X}_{n+1}$, $\mathfrak{P}_1, \dots, \mathfrak{P}_{n+1}$ to its counterpart in $\mathfrak{X}_1', \dots, \mathfrak{X}_{n+1}'$, $\mathfrak{P}_1', \dots, \mathfrak{P}_{n+1}'$. The $2n + 2$ equations
\hypertarget{lie-tg-II-en-Kap-26-Eq-28}{}
\begin{equation}\tag{28}
\left\{
\begin{aligned}
\mathfrak{X}_1' &= \mathfrak{X}_1, \dots, \mathfrak{X}_{n+1}' = \mathfrak{X}_{n+1} \\
\mathfrak{P}_1' &= \mathfrak{P}_1, \dots, \mathfrak{P}_{n+1}' = \mathfrak{P}_{n+1}
\end{aligned}
\right.
\end{equation}
\Folio{552}{Chapter 26}{lie-II-later}{\PrintNumber{552}{552}} plainly determine this homogeneous contact transformation completely, since they can be solved with respect to $\mathfrak{x}',\allowbreak{} \mathfrak{p}'$ as well as with respect to $\mathfrak{x},\allowbreak{} \mathfrak{p}$.

To write the homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-28}{(28)} as a contact transformation of the space $z$, $x_1, \dots, x_n$, we must (cf. \hyperlink{lie-tg-II-en-S-139}{pp.~139} ff.) use equations \hyperlink{lie-tg-II-en-Kap-26-Eq-27}{(27)} and the equations
\begin{gather*}
\mathfrak{x}_1' = x_1', \dots, \mathfrak{x}_n' = x_n', \quad \mathfrak{x}_{n+1}' = z' \\
- \frac{\mathfrak{p}_1'}{\mathfrak{p}_{n+1}'} = y_1', \dots, - \frac{\mathfrak{p}_n'}{\mathfrak{p}_{n+1}'} = y_n'
\end{gather*}
to introduce the variables $z$, $x$, $y$, $z'$, $x'$, $y'$ in place of $\mathfrak{x}$, $\mathfrak{p}$, $\mathfrak{x}'$, $\mathfrak{p}'$. From equations \hyperlink{lie-tg-II-en-Kap-26-Eq-28}{(28)} we then get
\begin{gather*}
x_i' = \frac{X_i}{N}, \quad y_i' = \frac{Y_i}{N}, \quad z' - \frac{1}{2} \sum_{\nu=1}^n x_\nu' y_\nu' = \frac{Z}{N} \\
\range{i = 1 \cdots n},
\end{gather*}
which we can solve at once with respect to $x_1', \dots, x_n'$, $z'$, $y_1', \dots, y_n'$:
\hypertarget{lie-tg-II-en-Kap-26-Eq-29}{}
\begin{equation}\tag{29}
\left\{
\begin{gathered}
x_1' = \frac{X_1}{N}, \dots, x_n' = \frac{X_n}{N}, \quad z' = \frac{Z}{N} + \frac{1}{2} \sum_{\nu=1}^n \frac{X_\nu}{N} \frac{Y_\nu}{N} \\
y_1' = \frac{Y_1}{N}, \dots, y_n' = \frac{Y_n}{N}.
\end{gathered}
\right.
\end{equation}
Equations~\hyperlink{lie-tg-II-en-Kap-26-Eq-29}{(29)} naturally represent a contact transformation of the space $z$, $x_1, \dots, x_n$, and the relation they give is plainly
\[
dz' - \sum_{\nu=1}^n y_\nu' dx_\nu' = \frac{1}{N} \left( dz - \sum_{\nu=1}^n y_\nu dx_\nu \right).
\]

It follows from what we said above about the homogeneous contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-28}{(28)}, and is also immediately apparent, that under the contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-29}{(29)} the $(2n + 2)$-term group \hyperlink{lie-tg-II-en-Kap-26-Eq-25}{(25)} of contact transformations takes the simple form
\hypertarget{lie-tg-II-en-Kap-26-Eq-30}{}
\begin{equation}\tag{30}
\left\{
\begin{gathered}
\overline{N} = 1, \quad \overline{X}_i = x_i', \quad \overline{Y}_i = y_i' \\
\overline{Z} = z' - \frac{1}{2} \sum_{\nu=1}^n x_\nu' y_\nu' \\
\range{i = 1 \cdots n}.
\end{gathered}
\right.
\end{equation}
It remains to see what happens to the other characteristic functions $V_{i_\kappa}^{(\kappa)}$\Sic{2-K155} of our group under the contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-29}{(29)}.

We first note that the contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-29}{(29)} has the simple form \Folio{553}{Chapter 26}{lie-II-later}{\PrintNumber{553}{553}}
\begin{gather*}
x_i' = x_i + \cdots, \quad y_i' = y_i + \cdots, \quad z' = z + \cdots \\
\range{i = 1 \cdots n},
\end{gather*}
where on the right-hand sides the left out terms are always of higher grade in $x, y, z$ than those written down. It follows that, conversely, $x, y, z$ are also ordinary power series in $x', y', z'$, namely
\begin{gather*}
x_i = x_i' + \cdots, \quad y_i = y_i' + \cdots, \quad z = z' + \cdots \\
\range{i = 1 \cdots n}.
\end{gather*}
If we now apply the contact transformation \hyperlink{lie-tg-II-en-Kap-26-Eq-29}{(29)} to the characteristic function of $\kappa$-th grade
\[
V_{i_\kappa}^{(\kappa)} = v_{i_\kappa}^{(\kappa)}(x, y, z) + \cdots,
\]
then by \hyperlink{lie-tg-II-en-S-528}{pp.~528} ff. we get a characteristic function of the form
\[
\overline{V}_{i_\kappa}^{(\kappa)} = \frac{1}{N} V_{i_\kappa}^{(\kappa)} = v_{i_\kappa}^{(\kappa)}(x, y, z) + \cdots,
\]
where the left out terms are of $(\kappa + 1)$-th or higher grade in $x, y, z$. Plainly, $\overline{V}_{i_\kappa}^{(\kappa)}$ is also of $\kappa$-th grade in $x', y', z'$ and takes the simple form
\[
\overline{V}_{i_\kappa}^{(\kappa)} = v_{i_\kappa}^{(\kappa)}(x', y', z') + \cdots,
\]
where the left out terms are of the $(\kappa + 1)$-th and higher grades in $x', y', z'$.

Finally, we must note that there is a relation of the form
\[
\left\{ Z V_{i_\kappa}^{(\kappa)} \right\}_{x,y,z} = \frac{2 - \kappa}{2} V_{i_\kappa}^{(\kappa)}
\]
between $Z$ and $V_{i_\kappa}^{(\kappa)}$. There will therefore be a relation of the corresponding form
\[
\left\{ \overline{Z}\, \overline{V}_{i_\kappa}^{(\kappa)} \right\}_{x',y',z'} = \frac{2 - \kappa}{2} \overline{V}_{i_\kappa}^{(\kappa)}
\]
between $\overline{Z}$ and $\overline{V}_{i_\kappa}^{(\kappa)}$ (cf. \hyperlink{lie-tg-II-en-S-537}{p.~537} f.). Given the form of $\overline{Z}$, it follows that no term of $(\kappa + 1)$-th or higher grade in $x', y', z'$ can occur in the series expansion of $\overline{V}_{i_\kappa}^{(\kappa)}$. Rather, $\overline{V}_{i_\kappa}^{(\kappa)}$ must be an entire rational function of $\kappa$-th grade in $x', y', z'$:
\begin{gather*}
\overline{V}_{i_\kappa}^{(\kappa)} = v_{i_\kappa}^{(\kappa)}(x', y', z') \\
\range{\kappa = 2 \cdots s;\; i_\kappa = 1 \cdots m_\kappa}.
\end{gather*}

\leavevmode \Folio{554}{Chapter 26}{lie-II-later}{\PrintNumber{554}{554}} This gives us the following important theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-II-en}{86}\textit{Let $G$ be a finite continuous group of contact transformations of the space $z, x_1, \dots, x_n$, specifically one that is transitive as a group of point transformations of the space $x_1, \dots, x_n,\; y_1, \dots, y_n,\; z$. Thus in a neighbourhood of the system of values $x_i = y_i = z = 0$ in general position, $G$ contains $2n + 1$ characteristic functions of grade zero and one of the form}
\begin{gather*}
N = 1 + \cdots, \quad X_i = x_i + \cdots, \quad Y_i = y_i + \cdots \\
\range{i = 1 \cdots n}
\end{gather*}
\textit{and, in addition, for every $\kappa$ satisfying the condition $2 \leqslant \kappa \leqslant s$, exactly $m_\kappa > 0$ characteristic functions of $\kappa$-th grade of the form}
\[
V_{i_\kappa}^{(\kappa)} = v_{i_\kappa}^{(\kappa)}(x, y, z) + \cdots \range{i_\kappa = 1 \cdots m_\kappa}, \Sic{2-K156} \]
\textit{out of which no function of $(\kappa + 1)$-th or higher grade can be linearly deduced. Here $v_{i_\kappa}^{(\kappa)}$ denotes an entire rational function of $\kappa$-th grade in $x, y, z$, and the left out terms are of $(\kappa + 1)$-th or higher grade; the sum $2n + 1 + m_2 + \cdots + m_s$ is the number of terms of the group $G$. If now $G$ contains among its characteristic functions of second grade one in particular of the form}
\[
Z = z - \tfrac{1}{2} \sum_{\nu=1}^n x_\nu y_\nu + \cdots,
\]
\textit{then it is similar, under a contact transformation of the space $z, x_1, \dots, x_n$, to the reduced group of contact transformations}
\begin{gather*}
\overline{N} = 1, \quad \overline{X}_i = x_i, \quad \overline{Y}_i = y_i \\
\overline{V}_{i_\kappa}^{(\kappa)} = v_{i_\kappa}^{(\kappa)}(x, y, z) \\
\range{i = 1 \cdots n;\; \kappa = 2 \cdots s;\; i_\kappa = 1 \cdots m_\kappa}, \Sic{2-K157} \end{gather*}
\textit{whose characteristic functions of $m$-th grade come from the characteristic functions of $m$-th grade of $G$ by omitting all terms of the $(m + 1)$-th and higher grades.}

With the arguments of this chapter, and especially with the help of the preceding theorem, we could simplify the investigations of the previous chapter considerably. But we will be content to point this out. ---

\begin{center}
\rule{3cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-II-bilingual-lie-tg-II-en-S-[555]}]{Printed corrections}

\Folio{[555]}{Corrections}{lie-II-later}{\PrintNumber{[555]}{[555]}} \begin{center}
{\large\emph{Corrections.}}\\[0.4em]
\rule{1.2cm}{0.4pt}
\end{center}

\begin{center}
\emph{To Volume I.}
\end{center}

\noindent p.~17, line~17 from the bottom: for (1) read (2).

\noindent p.~159, line~14 from the top: for $Z_m f$ and \textit{$m$-gliedrige} ($m$-term) read $Z_l f$ and \textit{$l$-gliedrige} ($l$-term).

\noindent p.~193, line~9 from the bottom, read: $\dfrac{\partial f}{\partial x_j}$.

\noindent p.~241, line~11 from the bottom, read: \textit{Allgemeinen} (general).

\noindent p.~252, line~8 from the top: for $X_\kappa f$ read $X'_\kappa f$.

\noindent p.~291, line~18 from the top: delete the word \textit{offenbar} (obviously).

\noindent p.~402, line~6 from the bottom: for \textit{jetzt} (now) read \textit{da} (since).

\noindent p.~552, line~16 from the bottom: for \textit{doch} (yet) read \textit{jedoch} (however).

\noindent p.~606, line~4 from the top: for $T_\kappa^{(1)}$ read $T_j^{(1)}$.

\begin{center}
\emph{To Volume II.}
\end{center}

\noindent p.~\hyperlink{lie-tg-II-en-S-25}{25}, line~11 from the bottom: for \textit{Punkt} (point) read \textit{Fusspunkt} (foot of the perpendicular).

\noindent p.~\hyperlink{lie-tg-II-en-S-27}{27}, line~3 from the top: for $\dfrac{\partial X}{\partial x}$ read $\dfrac{\partial X}{\partial y}$.

\noindent p.~\hyperlink{lie-tg-II-en-S-96}{96}: in the first line of the formulas (18) add $= 0$.

\noindent p.~\hyperlink{lie-tg-II-en-S-141}{141}, line~22 from the top: for $\sigma(z, x, p)$ read $\rho(z, x, p)$.

\noindent p.~\hyperlink{lie-tg-II-en-S-177}{177}, line~2 from the top, read: \textit{transformationen} (transformations).

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

%% file: appendix.tex
\begingroup\selectlanguage{english}\raggedbottom
\makeatletter
\def\ps@apparatus{\def\@oddhead{\normalfont\sffamily\footnotesize\color{Ink}%
 \Go{\FrontKey}{\BookName}\enspace\ \Go{\GuideOne}{Contents}\enspace\ \Go{\NotesKey}{Notation}\enspace\ \Go{\GlossKey}{Glossary}\enspace\ \Go{lie-II-misprints}{Misprints}\enspace\ \Go{lie-II-translation}{Translation}\enspace\ \Go{lie-II-sources}{Sources}\hfil\thepage}%
 \let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\newgeometry{left=23mm,right=23mm,top=25mm,bottom=21mm,headheight=16pt,headsep=11pt}
\pagestyle{apparatus}
\frenchspacing\setlength{\parindent}{0pt}\setlength{\parskip}{1.2pt}\clubpenalty=8000\widowpenalty=8000
\newcommand{\DiffHead}{\par\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.19\linewidth][l]{German}\makebox[.19\linewidth][l]{English}\hfill\makebox[.605\linewidth][l]{}}\par\smallskip\Rule}
\newcommand{\DiffRow}[4]{\par\noindent\begin{minipage}{\linewidth}\vskip 4pt\parbox[t]{.18\linewidth}{\raggedright\strut #1\strut}\hspace{.01\linewidth}\parbox[t]{.18\linewidth}{\raggedright\strut #2\strut}\hfill\parbox[t]{.605\linewidth}{\raggedright\strut #3\enspace{\small #4}\strut}\vskip 4pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\Rag}{\rightskip=0pt plus 2.2em\relax}
\newcommand{\SignRow}[4]{\par\noindent\begin{minipage}{\linewidth}\vskip 6pt\noindent{\sffamily\bfseries\color{Ink}#1}\hfill{\small #4}\par\vskip 2pt\noindent\parbox[t]{.2\linewidth}{\raggedright\strut #2\strut}\hfill\parbox[t]{.785\linewidth}{\Rag\strut #3\strut}\vskip 3pt\end{minipage}\par\nointerlineskip\Rule}
\renewcommand{\TermLine}[5]{\par\addvspace{6pt}\Needspace{3\baselineskip}\noindent\hypertarget{#1}{}\RecordPage{#1}{\parfillskip=0pt\relax\textbf{\color{Ink}#2}\quad #3{\unskip\nobreak\hfil\penalty50\hskip1em\null\nobreak\hfil\mbox{#4}}\par}\nobreak{\raggedright\small\noindent#5\par}}
\newcommand{\TitleRow}[2]{\par\noindent\begin{minipage}{\linewidth}\vskip 2pt\parbox[t]{.36\linewidth}{\raggedright\strut #1\strut}\hfill\parbox[t]{.625\linewidth}{\Rag\strut\color{Ink}#2\strut}\vskip 1pt\end{minipage}\par}

\Book{lie-II-notation}{0}{Notation}
\Banner{EDITORIAL APPENDIX \enspace / \enspace VOLUME II}{Notation}
The German has the notation of the print. The English has that of Joël Merker's English translation of Volume~I (arXiv:1003.3202; Springer, 2015), so that the three volumes can be read as one work. The first table shows where the two differ. Then come the signs that Lie and Engel use in their own way. The numbers are pages of the print; DE opens the German and EN the English.\par
\Subhead{Where the English differs from the German}
\DiffHead
\DiffRow{$\varrho,\ \varkappa$}{$\rho,\ \kappa$}{The letters rho and kappa.}{\mbox{\Go{lie-tg-II-de-S-3}{DE~3}\enspace \Go{lie-tg-II-en-S-3}{EN~3}}\quad \mbox{\Go{lie-tg-II-de-S-37}{DE~37}\enspace \Go{lie-tg-II-en-S-37}{EN~37}}}
\DiffRow{$x_1 \cdots x_n$}{$x_1, \dots, x_n$}{Lists. In sums, products, ratios, determinants and ranges of indices the English has raised dots without commas: $x_1+\cdots+x_n$, $(i=1 \cdots n)$.}{\mbox{\Go{lie-tg-II-de-S-88}{DE~88}\enspace \Go{lie-tg-II-en-S-88}{EN~88}}}
\DiffRow{$\sum_1^n{}^i\,,\ \prod_1^n{}^i$}{$\sum_{i=1}^n\,,\ \prod_{i=1}^n$}{Sums and products over one index.}{\mbox{\Go{lie-tg-II-de-S-37}{DE~37}\enspace \Go{lie-tg-II-en-S-37}{EN~37}}\quad \mbox{\Go{lie-tg-II-de-S-535}{DE~535}\enspace \Go{lie-tg-II-en-S-535}{EN~535}}}
\DiffRow{$(AB)$}{$[A, B]$}{The bracket $ABf-BAf$ of two infinitesimal transformations, in this volume in Chapters 22 to 26. The brackets of functions, explained below, have the signs of the print in both languages.}{\mbox{\Go{lie-tg-II-de-S-406}{DE~406}\enspace \Go{lie-tg-II-en-S-406}{EN~406}}}
\DiffRow{$\leqq,\ \geqq$}{$\leqslant,\ \geqslant$}{Less than or equal to, greater than or equal to.}{\mbox{\Go{lie-tg-II-de-S-36}{DE~36}\enspace \Go{lie-tg-II-en-S-36}{EN~36}}}
\DiffRow{$1\mathbin{.}2$}{$1 \cdot 2$}{Multiplication. The print has the point on the line or raised, the English always raised.}{\mbox{\Go{lie-tg-II-de-S-26}{DE~26}\enspace \Go{lie-tg-II-en-S-26}{EN~26}}}
\DiffRow{$\mathrm{Const.},\ \mathrm{const.}$}{$\mathrm{const.}$}{A constant.}{\mbox{\Go{lie-tg-II-de-S-44}{DE~44}\enspace \Go{lie-tg-II-en-S-44}{EN~44}}}
\Subhead{Signs in the text}\Rule
\SignRow{Infinitesimal transformations}{$Xf$}{$Xf=\sum_{i=1}^n \xi_i(x)\,\frac{\partial f}{\partial x_i}$ is the symbol of the transformation that gives $x_i$ the increment $\xi_i\,\delta t$. For $\frac{\partial f}{\partial x},\ \frac{\partial f}{\partial y},\ \frac{\partial f}{\partial z}$ the letters $p,\ q,\ r$ are written, so that $xp+yq$ is an infinitesimal transformation.}{\mbox{\Go{lie-tg-II-de-S-406}{DE~406}\enspace \Go{lie-tg-II-en-S-406}{EN~406}}}
\SignRow{Groups in frames}{$\boxed{p,\ q,\ xp-yq}$}{The group generated by the infinitesimal transformations that stand in the frame.}{\mbox{\Go{lie-tg-II-de-S-419}{DE~419}\enspace \Go{lie-tg-II-en-S-419}{EN~419}}}
\SignRow{Constants of composition}{$c_{i\kappa s}$}{The constants in the relations $\{W_iW_\kappa\}=\sum_{s=1}^r c_{i\kappa s}W_s$ between the characteristic functions of a group. They determine its composition. Later: structure constants.}{\mbox{\Go{lie-tg-II-de-S-320}{DE~320}\enspace \Go{lie-tg-II-en-S-320}{EN~320}}}
\SignRow{Elements}{$x, y, y'$; $x, y, z, p, q$; $z,$ $x_1, \dots, x_n,$ $p_1, \dots, p_n$}{The coordinates of a line element of the plane, of a surface element of space, of an element of the space of $n+1$ dimensions: a point, and the direction of a straight line or plane through it.}{\mbox{\Go{lie-tg-II-de-S-4}{DE~4}\enspace \Go{lie-tg-II-en-S-4}{EN~4}}\quad \mbox{\Go{lie-tg-II-de-S-47}{DE~47}\enspace \Go{lie-tg-II-en-S-47}{EN~47}}\quad \mbox{\Go{lie-tg-II-de-S-104}{DE~104}\enspace \Go{lie-tg-II-en-S-104}{EN~104}}}
\SignRow{Bracket of two functions}{$(\varphi\psi),\ (\varphi\psi)_{xp}$}{$\sum_{\nu=1}^n\left(\frac{\partial\varphi}{\partial p_\nu}\frac{\partial\psi}{\partial x_\nu}-\frac{\partial\varphi}{\partial x_\nu}\frac{\partial\psi}{\partial p_\nu}\right)$, for functions of $x_1, \dots, x_n,\ p_1, \dots, p_n$. Later: Poisson bracket.}{\mbox{\Go{lie-tg-II-de-S-100}{DE~100}\enspace \Go{lie-tg-II-en-S-100}{EN~100}}}
\SignRow{Bracket of two functions of $z, x, p$}{$[\varphi\psi],\ [\varphi\psi]_{zxp}$}{$\sum_{\nu=1}^n\left\{\frac{\partial\varphi}{\partial p_\nu}\left(\frac{\partial\psi}{\partial x_\nu}+p_\nu\frac{\partial\psi}{\partial z}\right)-\frac{\partial\psi}{\partial p_\nu}\left(\frac{\partial\varphi}{\partial x_\nu}+p_\nu\frac{\partial\varphi}{\partial z}\right)\right\}$. If $z$ does not occur, it is the bracket $(\varphi\psi)$.}{\mbox{\Go{lie-tg-II-de-S-88}{DE~88}\enspace \Go{lie-tg-II-en-S-88}{EN~88}}\quad \mbox{\Go{lie-tg-II-de-S-100}{DE~100}\enspace \Go{lie-tg-II-en-S-100}{EN~100}}}
\SignRow{Bracket of two characteristic functions}{$\{UV\}$}{$[UV]-U\frac{\partial V}{\partial z}+V\frac{\partial U}{\partial z}$. It is the characteristic function of the bracket of the two infinitesimal contact transformations that have the characteristic functions $U$ and $V$.}{\mbox{\Go{lie-tg-II-de-S-320}{DE~320}\enspace \Go{lie-tg-II-en-S-320}{EN~320}}}
\SignRow{Bracket in a function group}{$|F\Phi|$}{$\sum_{i,\,\kappa}^{1 \cdots r} w_{i\kappa}(\varphi_1, \dots, \varphi_r)\,\frac{\partial F}{\partial\varphi_i}\frac{\partial\Phi}{\partial\varphi_\kappa}$, for functions $F$ and $\Phi$ of $\varphi_1, \dots, \varphi_r$.}{\mbox{\Go{lie-tg-II-de-S-235}{DE~235}\enspace \Go{lie-tg-II-en-S-235}{EN~235}}}
\SignRow{Characteristic function}{$W(z, x, p)$}{$W=p_1\xi_1+\cdots+p_n\xi_n-\zeta$ determines the infinitesimal contact transformation in which $z,\ x_i$ receive the increments $\zeta\,\delta t,\ \xi_i\,\delta t$.}{\mbox{\Go{lie-tg-II-de-S-253}{DE~253}\enspace \Go{lie-tg-II-en-S-253}{EN~253}}}
\SignRow{Number of members of a family}{$\infty^r$}{A family that depends on $r$ parameters has $\infty^r$ members.}{\mbox{\Go{lie-tg-II-de-S-12}{DE~12}\enspace \Go{lie-tg-II-en-S-12}{EN~12}}}
\SignRow{Ranges of indices}{$(i, \kappa=1 \cdots r)$}{The formula holds for each of these values, and each index runs through them by itself. In $\sum_{i,\,\kappa}^{1 \cdots r}$ the sum is taken over all of them.}{\mbox{\Go{lie-tg-II-de-S-37}{DE~37}\enspace \Go{lie-tg-II-en-S-37}{EN~37}}\quad \mbox{\Go{lie-tg-II-de-S-235}{DE~235}\enspace \Go{lie-tg-II-en-S-235}{EN~235}}}
\SignRow{Determinants}{$\sum \pm a_{11}a_{22}\cdots a_{nn}$}{The determinant that has these terms in its diagonal.}{\mbox{\Go{lie-tg-II-de-S-35}{DE~35}\enspace \Go{lie-tg-II-en-S-35}{EN~35}}}
\SignRow{Fraktur and sans serif}{$\mathfrak{x},\ \mathsf{M},\ \mathsf{Z}$}{Fraktur and sans serif letters are other quantities than the same letters in italics. A sans serif capital can also be a Greek one, such as $\mathsf{H}$ for eta and $\mathsf{Z}$ for zeta.}{\mbox{\Go{lie-tg-II-de-S-4}{DE~4}\enspace \Go{lie-tg-II-en-S-4}{EN~4}}\quad \mbox{\Go{lie-tg-II-de-S-170}{DE~170}\enspace \Go{lie-tg-II-en-S-170}{EN~170}}\quad \mbox{\Go{lie-tg-II-de-S-527}{DE~527}\enspace \Go{lie-tg-II-en-S-527}{EN~527}}}
\SignRow{Numbers of formulas and propositions}{$(8),\ (8')$}{The formulas are numbered anew in each chapter. A number without the name of a chapter belongs to the chapter in which it stands. Theorems are numbered through the whole volume, propositions within a chapter.}{\mbox{\Go{lie-tg-II-de-S-8}{DE~8}\enspace \Go{lie-tg-II-en-S-8}{EN~8}}}
\SignRow{Pages}{Vol.~I, p.~585}{References are to the pages of the print. Their numbers stand in the margin, and each opens the same page in the other language.}{}
\SignRow{Names and German words}{\textsc{Klein}, [\textsc{Typus}]}{Names of persons are in small capitals where the print spaces them. At the first use of a main term the German word follows in brackets.}{}
\SignRow{Notes}{*), **)}{Notes of Lie and Engel. What this edition has to say about a passage stands in the list of misprints and remarks.}{}
\SignRow{Doubled letters}{\dbl{m}}{A bar over a letter in the German doubles it, as in \emph{zusa\dbl{m}engeno\dbl{m}en}.}{\mbox{\Go{lie-tg-II-de-S-3}{DE~3}\enspace \Go{lie-tg-II-en-S-3}{EN~3}}}
\Subhead{Journals and proceedings}
\noindent The titles are shortened in the text as they are in the print.\par\smallskip
\TitleRow{Archiv for Mathematik, Archiv for Math.}{Archiv for Mathematik og Naturvidenskab, Christiania}
\TitleRow{Comptes rendus}{Comptes rendus hebdomadaires des séances de l'Académie des sciences, Paris}
\TitleRow{Göttinger Nachrichten, Gött. Nachr.}{Nachrichten von der Königlichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universität zu Göttingen}
\TitleRow{Math. Ann.}{Mathematische Annalen}
\TitleRow{Verhandlungen, Verh. d. Ges. d. W. zu Christiania}{Forhandlinger i Videnskabs-Selskabet i Christiania}

\clearpage\Book{lie-II-terms}{0}{German--English glossary}
\Banner{EDITORIAL APPENDIX \enspace / \enspace VOLUME II}{German--English glossary}
The terms are those of Merker's English of Volume~I; the chapter and section in which he uses each of them stand beside it. Terms that do not occur there come from other English works on the subject, which are named as well. A reference with \emph{Compare} shows the thing meant, and the word is ours. A few words without a source are formed after the German. The spelling of the German is that of the print. The full titles stand \Go{lie-II-works}{after the letter Z}.\par\medskip
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-A}{1}{A}{\large\bfseries\color{Ochre}A}\par\nobreak
\TermLine{lie-II-term-1}{\foreignlanguage{ngerman}{Abbildung, abbilden}}{representation, represent; map}{\small \mbox{\Go{lie-tg-II-de-S-454}{DE~454}\enspace \Go{lie-tg-II-en-S-454}{EN~454}}}{Points of one space assigned to figures of another, as the straight lines of space to the points of a manifold.\enspace {\color{Ink}\itshape Compare Eisenhart, \S{}~60, p.~242.}}
\TermLine{lie-II-term-2}{\foreignlanguage{ngerman}{Abschnitt}}{volume}{\small \mbox{\Go{lie-tg-II-de-S-35}{DE~35}\enspace \Go{lie-tg-II-en-S-35}{EN~35}}}{The three volumes are the three Abschnitte of the work.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~17, \S{}~81.}}
\TermLine{lie-II-term-3}{\foreignlanguage{ngerman}{Abtheilung}}{Part}{\small \mbox{\Go{lie-tg-II-de-S-V}{DE~V}\enspace \Go{lie-tg-II-en-S-V}{EN~V}}}{A volume is divided into Parts, a Part into chapters.\enspace {\color{Ink}\itshape Forsyth, Part IV, title page.}}
\TermLine{lie-II-term-4}{\foreignlanguage{ngerman}{abwickelbare Fläche}}{developable surface}{\small \mbox{\Go{lie-tg-II-de-S-69}{DE~69}\enspace \Go{lie-tg-II-en-S-69}{EN~69}}}{{\color{Ink}\itshape Forsyth, vol.~V, \S{}~93, p.~227.}}
\TermLine{lie-II-term-5}{\foreignlanguage{ngerman}{adjungirte Gruppe}}{adjoint group}{\small \mbox{\Go{lie-tg-II-de-S-301}{DE~301}\enspace \Go{lie-tg-II-en-S-301}{EN~301}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~16, introduction.}}
\TermLine{lie-II-term-6}{\foreignlanguage{ngerman}{ähnlich, Aehnlichkeit}}{similar, similarity}{\small \mbox{\Go{lie-tg-II-de-S-308}{DE~308}\enspace \Go{lie-tg-II-en-S-308}{EN~308}}}{Two groups are similar if a change of variables transfers one to the other.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~19, introduction.}}
\TermLine{lie-II-term-7}{\foreignlanguage{ngerman}{Aehnlichkeitstransformation}}{similitude}{\small \mbox{\Go{lie-tg-II-de-S-443}{DE~443}\enspace \Go{lie-tg-II-en-S-443}{EN~443}}}{A similarity in the sense of geometry, not the similarity of two groups.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~26, \S{}~136.}}
\TermLine{lie-II-term-8}{\foreignlanguage{ngerman}{allgemeine Lage}}{general position}{\small \mbox{\Go{lie-tg-II-de-S-396}{DE~396}\enspace \Go{lie-tg-II-en-S-396}{EN~396}}}{A point is in general position if it is no special point for the group in question.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~29.}}
\TermLine{lie-II-term-9}{\foreignlanguage{ngerman}{allgemeine lineare Gruppe}}{general linear group}{\small \mbox{\Go{lie-tg-II-de-S-399}{DE~399}\enspace \Go{lie-tg-II-en-S-399}{EN~399}}}{In Lie's terminology the full affine group, translations included. The general linear homogeneous group is what is now called $\mathrm{GL}(n)$.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~26, \S{}~135.}}
\TermLine{lie-II-term-10}{\foreignlanguage{ngerman}{allgemeine projective Gruppe}}{general projective group}{\small \mbox{\Go{lie-tg-II-de-S-307}{DE~307}\enspace \Go{lie-tg-II-en-S-307}{EN~307}}}{All collineations of the space.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~12, \S{}~55.}}
\TermLine{lie-II-term-11}{\foreignlanguage{ngerman}{Anfangsglieder}}{initial terms}{\small \mbox{\Go{lie-tg-II-de-S-410}{DE~410}\enspace \Go{lie-tg-II-en-S-410}{EN~410}}}{The terms of lowest order of a series expansion.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~24, \S{}~123.}}
\TermLine{lie-II-term-12}{\foreignlanguage{ngerman}{Auflösung, auflösen nach}}{solution, solve with respect to}{\small \mbox{\Go{lie-tg-II-de-S-8}{DE~8}\enspace \Go{lie-tg-II-en-S-8}{EN~8}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~21.}}
\TermLine{lie-II-term-13}{\foreignlanguage{ngerman}{ausführbare Operationen}}{executable operations}{\small \mbox{\Go{lie-tg-II-de-S-191}{DE~191}\enspace \Go{lie-tg-II-en-S-191}{EN~191}}}{Differentiation, elimination and the solution of equations, as against the integration of differential equations.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~22, introduction.}}
\TermLine{lie-II-term-14}{\foreignlanguage{ngerman}{ausgeartet}}{degenerate}{\small \mbox{\Go{lie-tg-II-de-S-455}{DE~455}\enspace \Go{lie-tg-II-en-S-455}{EN~455}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~12, \S{}~55.}}
\TermLine{lie-II-term-15}{\foreignlanguage{ngerman}{ausgezeichnet}}{excellent}{\small \mbox{\Go{lie-tg-II-de-S-435}{DE~435}\enspace \Go{lie-tg-II-en-S-435}{EN~435}}}{An excellent function of a function group is in involution with all functions of the group. An excellent infinitesimal transformation is interchangeable with all transformations of the group and so belongs to its centre. In the later literature also distinguished or singular.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~16, \S{}~77.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-B}{1}{B}{\large\bfseries\color{Ochre}B}\par\nobreak
\TermLine{lie-II-term-16}{\foreignlanguage{ngerman}{Bedingungsgleichung}}{condition-equation}{\small \mbox{\Go{lie-tg-II-de-S-77}{DE~77}\enspace \Go{lie-tg-II-en-S-77}{EN~77}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~20, \S{}~95.}}
\TermLine{lie-II-term-17}{\foreignlanguage{ngerman}{Berührungstransformation}}{contact transformation}{\small \mbox{\Go{lie-tg-II-de-S-6}{DE~6}\enspace \Go{lie-tg-II-en-S-6}{EN~6}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~23, \S{}~119.}}
\TermLine{lie-II-term-18}{\foreignlanguage{ngerman}{Bestimmungsstücke}}{determination pieces}{\small \mbox{\Go{lie-tg-II-de-S-77}{DE~77}\enspace \Go{lie-tg-II-en-S-77}{EN~77}}}{The quantities that determine a figure, as centre and radius a sphere.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~25, \S{}~127.}}
\TermLine{lie-II-term-19}{\foreignlanguage{ngerman}{Bewegung}}{movement}{\small \mbox{\Go{lie-tg-II-de-S-443}{DE~443}\enspace \Go{lie-tg-II-en-S-443}{EN~443}}}{The movements of a space form a group, the non-Euclidean movements too. Later: motions.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~1.}}
\TermLine{lie-II-term-20}{\foreignlanguage{ngerman}{Bildpunkt, Bildebene, Bildmannigfaltigkeit}}{image-point, image plane, image manifold}{\small \mbox{\Go{lie-tg-II-de-S-25}{DE~25}\enspace \Go{lie-tg-II-en-S-25}{EN~25}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~16, \S{}~78.}}
\TermLine{lie-II-term-21}{\foreignlanguage{ngerman}{Brennfläche}}{focal surface}{\small \mbox{\Go{lie-tg-II-de-S-70}{DE~70}\enspace \Go{lie-tg-II-en-S-70}{EN~70}}}{The points in which infinitely close straight lines of a family of $\infty^2$ cut each other.\enspace {\color{Ink}\itshape Compare Cayley, Collected Papers, vol.~XIII, no.~928, p.~228.}}
\TermLine{lie-II-term-22}{\foreignlanguage{ngerman}{Bündel}}{bundle}{\small \mbox{\Go{lie-tg-II-de-S-109}{DE~109}\enspace \Go{lie-tg-II-en-S-109}{EN~109}}}{The straight lines, planes or directions through a point.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~26, \S{}~140.}}
\TermLine{lie-II-term-23}{\foreignlanguage{ngerman}{Büschel}}{pencil}{\small \mbox{\Go{lie-tg-II-de-S-72}{DE~72}\enspace \Go{lie-tg-II-en-S-72}{EN~72}}}{A one-fold family: the planes through a straight line, the straight lines of a plane through a point.\enspace {\color{Ink}\itshape Compare Campbell, \S{}~257, p.~330.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-C}{1}{C}{\large\bfseries\color{Ochre}C}\par\nobreak
\TermLine{lie-II-term-24}{\foreignlanguage{ngerman}{charakteristische Function}}{characteristic function}{\small \mbox{\Go{lie-tg-II-de-S-252}{DE~252}\enspace \Go{lie-tg-II-en-S-252}{EN~252}}}{The function $W(z,x,p)$ that determines an infinitesimal contact transformation.\enspace {\color{Ink}\itshape Eisenhart, \S{}~62.}}
\TermLine{lie-II-term-25}{\foreignlanguage{ngerman}{Collineation}}{collineation}{\small \mbox{\Go{lie-tg-II-de-S-448}{DE~448}\enspace \Go{lie-tg-II-en-S-448}{EN~448}}}{A projective transformation of points.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~26, introduction.}}
\TermLine{lie-II-term-26}{\foreignlanguage{ngerman}{Complexgerade, Liniencomplex}}{straight line of the complex, line complex}{\small \mbox{\Go{lie-tg-II-de-S-447}{DE~447}\enspace \Go{lie-tg-II-en-S-447}{EN~447}}}{A family of $\infty^3$ straight lines of space.\enspace {\color{Ink}\itshape Campbell, \S{}~198, pp.~255--256.}}
\TermLine{lie-II-term-27}{\foreignlanguage{ngerman}{conforme Gruppe}}{conformal group}{\small \mbox{\Go{lie-tg-II-de-S-460}{DE~460}\enspace \Go{lie-tg-II-en-S-460}{EN~460}}}{{\color{Ink}\itshape Compare Campbell, pp.~31--32 and \S{}~305.}}
\TermLine{lie-II-term-28}{\foreignlanguage{ngerman}{continuirlich}}{continuous}{\small \mbox{\Go{lie-tg-II-de-S-292}{DE~292}\enspace \Go{lie-tg-II-en-S-292}{EN~292}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~9, \S{}~39.}}
\TermLine{lie-II-term-29}{\foreignlanguage{ngerman}{Coordinatenanfang}}{origin of coordinates}{\small \mbox{\Go{lie-tg-II-de-S-18}{DE~18}\enspace \Go{lie-tg-II-en-S-18}{EN~18}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~16, \S{}~79.}}
\TermLine{lie-II-term-30}{\foreignlanguage{ngerman}{Curvenschaar, Flächenschaar}}{family of curves, of surfaces}{\small \mbox{\Go{lie-tg-II-de-S-20}{DE~20}\enspace \Go{lie-tg-II-en-S-20}{EN~20}}}{{\color{Ink}\itshape Campbell, \S{}~239, p.~302 and \S{}~106, p.~134.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-D}{1}{D}{\large\bfseries\color{Ochre}D}\par\nobreak
\TermLine{lie-II-term-31}{\foreignlanguage{ngerman}{Definitionsgleichungen}}{defining equations}{\small \mbox{\Go{lie-tg-II-de-S-115}{DE~115}\enspace \Go{lie-tg-II-en-S-115}{EN~115}}}{The linear partial differential equations that the coefficients of the infinitesimal transformations of a group satisfy.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~11, \S{}~49.}}
\TermLine{lie-II-term-32}{\foreignlanguage{ngerman}{Differentialinvariante}}{differential invariant}{\small \mbox{\Go{lie-tg-II-de-S-260}{DE~260}\enspace \Go{lie-tg-II-en-S-260}{EN~260}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~25, \S{}~131.}}
\TermLine{lie-II-term-33}{\foreignlanguage{ngerman}{Differentialquotient}}{differential quotient}{\small \mbox{\Go{lie-tg-II-de-S-2}{DE~2}\enspace \Go{lie-tg-II-en-S-2}{EN~2}}}{Later: derivative.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~22.}}
\TermLine{lie-II-term-34}{\foreignlanguage{ngerman}{dualistisch}}{dualistic}{\small \mbox{\Go{lie-tg-II-de-S-307}{DE~307}\enspace \Go{lie-tg-II-en-S-307}{EN~307}}}{Of transformations that exchange points and planes, and of figures and groups that such a transformation transfers to each other.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~23, \S{}~119.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-E}{1}{E}{\large\bfseries\color{Ochre}E}\par\nobreak
\TermLine{lie-II-term-35}{\foreignlanguage{ngerman}{ebene Mannigfaltigkeit}}{plane manifold}{\small \mbox{\Go{lie-tg-II-de-S-520}{DE~520}\enspace \Go{lie-tg-II-en-S-520}{EN~520}}}{A linear subspace of the dimension indicated.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~27, \S{}~145.}}
\TermLine{lie-II-term-36}{\foreignlanguage{ngerman}{Ebenencoordinaten, Liniencoordinaten}}{plane coordinates, line coordinates}{\small \mbox{\Go{lie-tg-II-de-S-109}{DE~109}\enspace \Go{lie-tg-II-en-S-109}{EN~109}}}{{\color{Ink}\itshape Campbell, \S{}~152, p.~194 and \S{}~204, p.~263.}}
\TermLine{lie-II-term-37}{\foreignlanguage{ngerman}{eigentliche Berührungstransformation}}{proper contact transformation}{\small \mbox{\Go{lie-tg-II-de-S-25}{DE~25}\enspace \Go{lie-tg-II-en-S-25}{EN~25}}}{One that is not merely the prolongation of a point transformation.\enspace {\color{Ink}\itshape Compare Campbell, \S{}\S{}~178, 233.}}
\TermLine{lie-II-term-38}{\foreignlanguage{ngerman}{eindeutig umkehrbar}}{univalent invertible}{\small \mbox{\Go{lie-tg-II-de-S-142}{DE~142}\enspace \Go{lie-tg-II-en-S-142}{EN~142}}}{One to one.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~9, \S{}~44.}}
\TermLine{lie-II-term-39}{\foreignlanguage{ngerman}{einfach transitiv}}{simply transitive}{\small \mbox{\Go{lie-tg-II-de-S-296}{DE~296}\enspace \Go{lie-tg-II-en-S-296}{EN~296}}}{There is exactly one transformation of the group that transfers a point of general position to another.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~13, \S{}~58.}}
\TermLine{lie-II-term-40}{\foreignlanguage{ngerman}{einfache Gruppe}}{simple group}{\small \mbox{\Go{lie-tg-II-de-S-389}{DE~389}\enspace \Go{lie-tg-II-en-S-389}{EN~389}}}{A group without invariant subgroups.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~15, \S{}~74.}}
\TermLine{lie-II-term-41}{\foreignlanguage{ngerman}{Elementcoordinaten}}{element coordinates}{\small \mbox{\Go{lie-tg-II-de-S-14}{DE~14}\enspace \Go{lie-tg-II-en-S-14}{EN~14}}}{}
\TermLine{lie-II-term-42}{\foreignlanguage{ngerman}{Elementmannigfaltigkeit, Element-$M_q$}}{element manifold, element-$M_q$}{\small \mbox{\Go{lie-tg-II-de-S-54}{DE~54}\enspace \Go{lie-tg-II-en-S-54}{EN~54}}}{A manifold of $\infty^q$ elements, each in united position with the infinitely close ones. When $q$ is the largest possible number: a Legendrian submanifold.\enspace {\color{Ink}\itshape Campbell, \S{}~193.}}
\TermLine{lie-II-term-43}{\foreignlanguage{ngerman}{Elementstreifen}}{element strip}{\small \mbox{\Go{lie-tg-II-de-S-59}{DE~59}\enspace \Go{lie-tg-II-en-S-59}{EN~59}}}{$\infty^1$ elements, each in united position with the next.\enspace {\color{Ink}\itshape Compare Cohen, \S{}~48. Campbell, \S{}~222.}}
\TermLine{lie-II-term-44}{\foreignlanguage{ngerman}{Elementverein, Verein}}{union of elements, union}{\small \mbox{\Go{lie-tg-II-de-S-106}{DE~106}\enspace \Go{lie-tg-II-en-S-106}{EN~106}}}{Engel's word for element manifold.\enspace {\color{Ink}\itshape Cohen, \S{}~48.}}
\TermLine{lie-II-term-45}{\foreignlanguage{ngerman}{endliche continuirliche Gruppe}}{finite continuous group}{\small \mbox{\Go{lie-tg-II-de-S-292}{DE~292}\enspace \Go{lie-tg-II-en-S-292}{EN~292}}}{Finite refers to the number of parameters. Later: Lie group.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~9, \S{}~39.}}
\TermLine{lie-II-term-46}{\foreignlanguage{ngerman}{endliche Gleichungen}}{finite equations}{\small \mbox{\Go{lie-tg-II-de-S-308}{DE~308}\enspace \Go{lie-tg-II-en-S-308}{EN~308}}}{The equations $x_i'=f_i(x,a)$ of a group, as against its infinitesimal transformations.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~9, \S{}~43.}}
\TermLine{lie-II-term-47}{\foreignlanguage{ngerman}{endliche Transformation}}{finite transformation}{\small \mbox{\Go{lie-tg-II-de-S-256}{DE~256}\enspace \Go{lie-tg-II-en-S-256}{EN~256}}}{As against an infinitesimal one.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~27.}}
\TermLine{lie-II-term-48}{\foreignlanguage{ngerman}{Erweiterung, erweitern}}{prolongation, prolong}{\small \mbox{\Go{lie-tg-II-de-S-3}{DE~3}\enspace \Go{lie-tg-II-en-S-3}{EN~3}}}{The transformation of the derivatives, or of the elements, that a transformation of the points brings with it.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~25, introduction.}}
\TermLine{lie-II-term-49}{\foreignlanguage{ngerman}{Erzeugende}}{generatrix}{\small \mbox{\Go{lie-tg-II-de-S-56}{DE~56}\enspace \Go{lie-tg-II-en-S-56}{EN~56}}}{Of a ruled surface.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~14, \S{}~65.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-F}{1}{F}{\large\bfseries\color{Ochre}F}\par\nobreak
\TermLine{lie-II-term-50}{\foreignlanguage{ngerman}{$n$-fach ausgedehnt}}{$n$-times extended}{\small \mbox{\Go{lie-tg-II-de-S-103}{DE~103}\enspace \Go{lie-tg-II-en-S-103}{EN~103}}}{Of $n$ dimensions.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~13, \S{}~58.}}
\TermLine{lie-II-term-51}{\foreignlanguage{ngerman}{festhalten}}{fix}{\small \mbox{\Go{lie-tg-II-de-S-470}{DE~470}\enspace \Go{lie-tg-II-en-S-470}{EN~470}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~22, \S{}~107.}}
\TermLine{lie-II-term-52}{\foreignlanguage{ngerman}{Fläche zweiten Grades}}{surface of second degree}{\small \mbox{\Go{lie-tg-II-de-S-64}{DE~64}\enspace \Go{lie-tg-II-en-S-64}{EN~64}}}{Later: quadric.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~14, \S{}~65.}}
\TermLine{lie-II-term-53}{\foreignlanguage{ngerman}{Flächenelement}}{surface element}{\small \mbox{\Go{lie-tg-II-de-S-47}{DE~47}\enspace \Go{lie-tg-II-en-S-47}{EN~47}}}{A point of space together with a plane through it.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~25, \S{}~129.}}
\TermLine{lie-II-term-54}{\foreignlanguage{ngerman}{Fortschreitungsrichtung}}{direction of progress}{\small \mbox{\Go{lie-tg-II-de-S-72}{DE~72}\enspace \Go{lie-tg-II-en-S-72}{EN~72}}}{The direction in which an infinitesimal transformation moves a point.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~28.}}
\TermLine{lie-II-term-55}{\foreignlanguage{ngerman}{Functionaldeterminante}}{functional determinant}{\small \mbox{\Go{lie-tg-II-de-S-93}{DE~93}\enspace \Go{lie-tg-II-en-S-93}{EN~93}}}{Later: Jacobian determinant.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~26, \S{}~134.}}
\TermLine{lie-II-term-56}{\foreignlanguage{ngerman}{Functionengruppe}}{function group}{\small \mbox{\Go{lie-tg-II-de-S-177}{DE~177}\enspace \Go{lie-tg-II-en-S-177}{EN~177}}}{Functions of $x,p$ such that the bracket of any two of them is a function of the same functions. It is $r$-term if it has $r$ independent functions.\enspace {\color{Ink}\itshape Eisenhart, \S{}~69.}}
\TermLine{lie-II-term-57}{\foreignlanguage{ngerman}{Fundamentalsatz, Hauptsatz}}{fundamental theorem, main theorem}{\small \mbox{\Go{lie-tg-II-de-S-293}{DE~293}\enspace \Go{lie-tg-II-en-S-293}{EN~293}}}{The three fundamental theorems of the theory of groups.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~17, \S{}~81.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-G}{1}{G}{\large\bfseries\color{Ochre}G}\par\nobreak
\TermLine{lie-II-term-58}{\foreignlanguage{ngerman}{ganze Function}}{entire function, entire rational function}{\small \mbox{\Go{lie-tg-II-de-S-151}{DE~151}\enspace \Go{lie-tg-II-en-S-151}{EN~151}}}{Mostly a polynomial.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~11, \S{}~52.}}
\TermLine{lie-II-term-59}{\foreignlanguage{ngerman}{gemeinsame Lösung}}{joint solution}{\small \mbox{\Go{lie-tg-II-de-S-121}{DE~121}\enspace \Go{lie-tg-II-en-S-121}{EN~121}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~22 and ch.~13, \S{}~58.}}
\TermLine{lie-II-term-60}{\foreignlanguage{ngerman}{gerade Linie, Gerade}}{straight line}{\small \mbox{\Go{lie-tg-II-de-S-4}{DE~4}\enspace \Go{lie-tg-II-en-S-4}{EN~4}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~16, \S{}~78.}}
\TermLine{lie-II-term-61}{\foreignlanguage{ngerman}{gestatten, zulassen}}{admit}{\small \mbox{\Go{lie-tg-II-de-S-40}{DE~40}\enspace \Go{lie-tg-II-en-S-40}{EN~40}}}{An equation admits a transformation that leaves it invariant.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~27.}}
\TermLine{lie-II-term-62}{\foreignlanguage{ngerman}{gewundene Curve}}{twisted curve}{\small \mbox{\Go{lie-tg-II-de-S-451}{DE~451}\enspace \Go{lie-tg-II-en-S-451}{EN~451}}}{A curve of space that lies in no plane.\enspace {\color{Ink}\itshape Cayley, Collected Papers, vol.~XI, no.~785, p.~490. Campbell, \S{}~212, p.~270.}}
\TermLine{lie-II-term-63}{\foreignlanguage{ngerman}{gleichberechtigt}}{conjugate}{\small \mbox{\Go{lie-tg-II-de-S-453}{DE~453}\enspace \Go{lie-tg-II-en-S-453}{EN~453}}}{Of subgroups and infinitesimal transformations that a transformation of the group transfers to each other. Of variables: on an equal footing.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~16, \S{}~78.}}
\TermLine{lie-II-term-64}{\foreignlanguage{ngerman}{gleichzusammengesetzt}}{equally composed}{\small \mbox{\Go{lie-tg-II-de-S-302}{DE~302}\enspace \Go{lie-tg-II-en-S-302}{EN~302}}}{Groups with the same composition. Later: groups with isomorphic Lie algebras.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~17, \S{}~80.}}
\TermLine{lie-II-term-65}{\foreignlanguage{ngerman}{Gliederzahl}}{number of terms}{\small \mbox{\Go{lie-tg-II-de-S-185}{DE~185}\enspace \Go{lie-tg-II-en-S-185}{EN~185}}}{The number of independent members of a group or a system.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~15, \S{}~75.}}
\TermLine{lie-II-term-66}{\foreignlanguage{ngerman}{$r$-gliedrige Gruppe}}{$r$-term group}{\small \mbox{\Go{lie-tg-II-de-S-293}{DE~293}\enspace \Go{lie-tg-II-en-S-293}{EN~293}}}{A group with $r$ essential parameters. Later: $r$-parameter group.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~27.}}
\TermLine{lie-II-term-67}{\foreignlanguage{ngerman}{$q$-gliedriges vollständiges System}}{$q$-term complete system}{\small \mbox{\Go{lie-tg-II-de-S-124}{DE~124}\enspace \Go{lie-tg-II-en-S-124}{EN~124}}}{With $q$ independent equations.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~22.}}
\TermLine{lie-II-term-68}{\foreignlanguage{ngerman}{grösste Untergruppe}}{largest subgroup}{\small \mbox{\Go{lie-tg-II-de-S-377}{DE~377}\enspace \Go{lie-tg-II-en-S-377}{EN~377}}}{The largest one that has the property stated.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~20, \S{}~96.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-H}{1}{H}{\large\bfseries\color{Ochre}H}\par\nobreak
\TermLine{lie-II-term-69}{\foreignlanguage{ngerman}{Haupttangentencurve}}{asymptotic curve}{\small \mbox{\Go{lie-tg-II-de-S-76}{DE~76}\enspace \Go{lie-tg-II-en-S-76}{EN~76}}}{{\color{Ink}\itshape Compare Forsyth, vol.~V, \S{}~100, p.~244.}}
\TermLine{lie-II-term-70}{\foreignlanguage{ngerman}{holoedrisch isomorph}}{holoedrically isomorphic}{\small \mbox{\Go{lie-tg-II-de-S-142}{DE~142}\enspace \Go{lie-tg-II-en-S-142}{EN~142}}}{Later: isomorphic.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~17, \S{}~80.}}
\TermLine{lie-II-term-71}{\foreignlanguage{ngerman}{homogene Berührungstransformation}}{homogeneous contact transformation}{\small \mbox{\Go{lie-tg-II-de-S-135}{DE~135}\enspace \Go{lie-tg-II-en-S-135}{EN~135}}}{It leaves $\sum p_i\,dx_i$ invariant.\enspace {\color{Ink}\itshape Eisenhart, \S{}~59.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-I}{1}{I}{\large\bfseries\color{Ochre}I}\par\nobreak
\TermLine{lie-II-term-72}{\foreignlanguage{ngerman}{identische Transformation}}{identity transformation}{\small \mbox{\Go{lie-tg-II-de-S-255}{DE~255}\enspace \Go{lie-tg-II-en-S-255}{EN~255}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~9, \S{}~39.}}
\TermLine{lie-II-term-73}{\foreignlanguage{ngerman}{imprimitiv}}{imprimitive}{\small \mbox{\Go{lie-tg-II-de-S-306}{DE~306}\enspace \Go{lie-tg-II-en-S-306}{EN~306}}}{A group is imprimitive if it leaves a decomposition of the space into manifolds invariant.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~13, \S{}~60.}}
\TermLine{lie-II-term-74}{\foreignlanguage{ngerman}{in Ruhe bleiben}}{stay at rest}{\small \mbox{\Go{lie-tg-II-de-S-264}{DE~264}\enspace \Go{lie-tg-II-en-S-264}{EN~264}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~11, \S{}~53.}}
\TermLine{lie-II-term-75}{\foreignlanguage{ngerman}{Inbegriff}}{totality; taken together}{\small \mbox{\Go{lie-tg-II-de-S-4}{DE~4}\enspace \Go{lie-tg-II-en-S-4}{EN~4}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~29.}}
\TermLine{lie-II-term-76}{\foreignlanguage{ngerman}{infinitesimale Transformation}}{infinitesimal transformation}{\small \mbox{\Go{lie-tg-II-de-S-37}{DE~37}\enspace \Go{lie-tg-II-en-S-37}{EN~37}}}{Later: vector field, element of the Lie algebra.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~27.}}
\TermLine{lie-II-term-77}{\foreignlanguage{ngerman}{Integrabilitätsbedingungen}}{integrability conditions}{\small \mbox{\Go{lie-tg-II-de-S-388}{DE~388}\enspace \Go{lie-tg-II-en-S-388}{EN~388}}}{{\color{Ink}\itshape Forsyth, vol.~V, \S{}\S{}~160--161, p.~413.}}
\TermLine{lie-II-term-78}{\foreignlanguage{ngerman}{integrable Gruppe}}{integrable group}{\small \mbox{\Go{lie-tg-II-de-S-31}{DE~31}\enspace \Go{lie-tg-II-en-S-31}{EN~31}}}{Later: solvable group.\enspace {\color{Ink}\itshape Eisenhart, \S{}\S{}~36, 42.}}
\TermLine{lie-II-term-79}{\foreignlanguage{ngerman}{Integralcurve}}{integral curve}{\small \mbox{\Go{lie-tg-II-de-S-19}{DE~19}\enspace \Go{lie-tg-II-en-S-19}{EN~19}}}{{\color{Ink}\itshape Cohen, \S{}~4. Merker, vol.~I, ch.~6, \S{}~29.}}
\TermLine{lie-II-term-80}{\foreignlanguage{ngerman}{Integralfläche}}{integral surface}{\small \mbox{\Go{lie-tg-II-de-S-72}{DE~72}\enspace \Go{lie-tg-II-en-S-72}{EN~72}}}{{\color{Ink}\itshape Forsyth, vol.~V, \S{}~91, p.~222.}}
\TermLine{lie-II-term-81}{\foreignlanguage{ngerman}{Integrationsconstante}}{integration constant}{\small \mbox{\Go{lie-tg-II-de-S-32}{DE~32}\enspace \Go{lie-tg-II-en-S-32}{EN~32}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~21.}}
\TermLine{lie-II-term-82}{\foreignlanguage{ngerman}{intransitiv}}{intransitive}{\small \mbox{\Go{lie-tg-II-de-S-305}{DE~305}\enspace \Go{lie-tg-II-en-S-305}{EN~305}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~13, \S{}~58.}}
\TermLine{lie-II-term-83}{\foreignlanguage{ngerman}{invariant verknüpft}}{invariantly linked}{\small \mbox{\Go{lie-tg-II-de-S-392}{DE~392}\enspace \Go{lie-tg-II-en-S-392}{EN~392}}}{Of two systems, when each transformation that leaves one invariant also leaves the other invariant.}
\TermLine{lie-II-term-84}{\foreignlanguage{ngerman}{Invariante}}{invariant}{\small \mbox{\Go{lie-tg-II-de-S-178}{DE~178}\enspace \Go{lie-tg-II-en-S-178}{EN~178}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~27.}}
\TermLine{lie-II-term-85}{\foreignlanguage{ngerman}{invariante Untergruppe}}{invariant subgroup}{\small \mbox{\Go{lie-tg-II-de-S-303}{DE~303}\enspace \Go{lie-tg-II-en-S-303}{EN~303}}}{Later: normal subgroup.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~15, \S{}~74.}}
\TermLine{lie-II-term-86}{\foreignlanguage{ngerman}{Involution, in Involution liegen}}{involution, be in involution}{\small \mbox{\Go{lie-tg-II-de-S-97}{DE~97}\enspace \Go{lie-tg-II-en-S-97}{EN~97}}}{Two functions are in involution if their bracket vanishes identically.\enspace {\color{Ink}\itshape Eisenhart, \S{}~61.}}
\TermLine{lie-II-term-87}{\foreignlanguage{ngerman}{Involutionsbeziehung}}{relation of involution}{\small \mbox{\Go{lie-tg-II-de-S-392}{DE~392}\enspace \Go{lie-tg-II-en-S-392}{EN~392}}}{{\color{Ink}\itshape Compare Eisenhart, \S{}~61, p.~250.}}
\TermLine{lie-II-term-88}{\foreignlanguage{ngerman}{Involutionssystem}}{involution system}{\small \mbox{\Go{lie-tg-II-de-S-97}{DE~97}\enspace \Go{lie-tg-II-en-S-97}{EN~97}}}{Independent functions that are in involution by pairs.\enspace {\color{Ink}\itshape Campbell, \S{}~188.}}
\TermLine{lie-II-term-89}{\foreignlanguage{ngerman}{irreducibel, reducibel}}{irreducible, reducible}{\small \mbox{\Go{lie-tg-II-de-S-391}{DE~391}\enspace \Go{lie-tg-II-en-S-391}{EN~391}}}{A group of contact transformations is reducible if a contact transformation transfers it to a group of prolonged point transformations.\enspace {\color{Ink}\itshape Campbell, \S{}~233.}}
\TermLine{lie-II-term-90}{\foreignlanguage{ngerman}{Isomorphismus}}{isomorphism}{\small \mbox{\Go{lie-tg-II-de-S-330}{DE~330}\enspace \Go{lie-tg-II-en-S-330}{EN~330}}}{Holoedric: one to one. Meroedric: many to one.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~17, \S{}~80.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-J}{1}{J}{\large\bfseries\color{Ochre}J}\par\nobreak
\TermLine{lie-II-term-91}{\foreignlanguage{ngerman}{Jacobische Identität}}{Jacobi identity}{\small \mbox{\Go{lie-tg-II-de-S-173}{DE~173}\enspace \Go{lie-tg-II-en-S-173}{EN~173}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~26.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-K}{1}{K}{\large\bfseries\color{Ochre}K}\par\nobreak
\TermLine{lie-II-term-92}{\foreignlanguage{ngerman}{kanonische Form}}{canonical form}{\small \mbox{\Go{lie-tg-II-de-S-198}{DE~198}\enspace \Go{lie-tg-II-en-S-198}{EN~198}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~9, \S{}~46.}}
\TermLine{lie-II-term-93}{\foreignlanguage{ngerman}{Kegelschnitt}}{conic section}{\small \mbox{\Go{lie-tg-II-de-S-18}{DE~18}\enspace \Go{lie-tg-II-en-S-18}{EN~18}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~12, \S{}~55.}}
\TermLine{lie-II-term-94}{\foreignlanguage{ngerman}{Klammerausdruck, Klammersymbol}}{bracket expression, bracket symbol}{\small \mbox{\Go{lie-tg-II-de-S-89}{DE~89}\enspace \Go{lie-tg-II-en-S-89}{EN~89}}}{Lie has several brackets. See the notation.\enspace {\color{Ink}\itshape Compare Eisenhart, \S{}\S{}~1, 61. Merker, vol.~I, ch.~26, \S{}~142.}}
\TermLine{lie-II-term-95}{\foreignlanguage{ngerman}{Klammeroperation}}{bracket operation}{\small \mbox{\Go{lie-tg-II-de-S-180}{DE~180}\enspace \Go{lie-tg-II-en-S-180}{EN~180}}}{To form the bracket of two transformations or functions.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~26, \S{}~142.}}
\TermLine{lie-II-term-96}{\foreignlanguage{ngerman}{Kreispunkte}}{circular points}{\small \mbox{\Go{lie-tg-II-de-S-441}{DE~441}\enspace \Go{lie-tg-II-en-S-441}{EN~441}}}{The two infinitely far points common to all circles of a plane.\enspace {\color{Ink}\itshape Cayley, Collected Papers, vol.~VI, no.~414, p.~470.}}
\TermLine{lie-II-term-97}{\foreignlanguage{ngerman}{krumme Fläche}}{curved surface}{\small \mbox{\Go{lie-tg-II-de-S-454}{DE~454}\enspace \Go{lie-tg-II-en-S-454}{EN~454}}}{A surface that is no plane.}
\TermLine{lie-II-term-98}{\foreignlanguage{ngerman}{Krümmungslinien}}{lines of curvature}{\small \mbox{\Go{lie-tg-II-de-S-76}{DE~76}\enspace \Go{lie-tg-II-en-S-76}{EN~76}}}{{\color{Ink}\itshape Campbell, \S{}~207.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-L}{1}{L}{\large\bfseries\color{Ochre}L}\par\nobreak
\TermLine{lie-II-term-99}{\foreignlanguage{ngerman}{Legendresche Transformation}}{Legendre transformation}{\small \mbox{\Go{lie-tg-II-de-S-115}{DE~115}\enspace \Go{lie-tg-II-en-S-115}{EN~115}}}{{\color{Ink}\itshape Forsyth, vol.~V, p.~223.}}
\TermLine{lie-II-term-100}{\foreignlanguage{ngerman}{linear ableitbar}}{linearly deduced}{\small \mbox{\Go{lie-tg-II-de-S-262}{DE~262}\enspace \Go{lie-tg-II-en-S-262}{EN~262}}}{Written as a linear combination with constant coefficients.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~11, \S{}~51.}}
\TermLine{lie-II-term-101}{\foreignlanguage{ngerman}{lineare homogene Gruppe}}{linear homogeneous group}{\small \mbox{\Go{lie-tg-II-de-S-307}{DE~307}\enspace \Go{lie-tg-II-en-S-307}{EN~307}}}{Linear transformations without translations.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~15, \S{}~75.}}
\TermLine{lie-II-term-102}{\foreignlanguage{ngerman}{linearer Complex}}{linear complex}{\small \mbox{\Go{lie-tg-II-de-S-447}{DE~447}\enspace \Go{lie-tg-II-en-S-447}{EN~447}}}{A linear equation between line coordinates.\enspace {\color{Ink}\itshape Campbell, \S{}\S{}~198--201. Eisenhart, \S{}~46.}}
\TermLine{lie-II-term-103}{\foreignlanguage{ngerman}{Linienelement}}{line element}{\small \mbox{\Go{lie-tg-II-de-S-4}{DE~4}\enspace \Go{lie-tg-II-en-S-4}{EN~4}}}{A point of the plane together with a straight line through it.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~25, \S{}~127.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-M}{1}{M}{\large\bfseries\color{Ochre}M}\par\nobreak
\TermLine{lie-II-term-104}{\foreignlanguage{ngerman}{Mannigfaltigkeit}}{manifold}{\small \mbox{\Go{lie-tg-II-de-S-103}{DE~103}\enspace \Go{lie-tg-II-en-S-103}{EN~103}}}{A set of points or other figures given by equations. It need not be smooth.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~29.}}
\TermLine{lie-II-term-105}{\foreignlanguage{ngerman}{Mannigfaltigkeitslehre}}{theory of manifolds}{\small \mbox{\Go{lie-tg-II-de-S-102}{DE~102}\enspace \Go{lie-tg-II-en-S-102}{EN~102}}}{The geometry of $n$ dimensions.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~28.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-N}{1}{N}{\large\bfseries\color{Ochre}N}\par\nobreak
\TermLine{lie-II-term-106}{\foreignlanguage{ngerman}{nach einander ausführen}}{execute one after the other}{\small \mbox{\Go{lie-tg-II-de-S-299}{DE~299}\enspace \Go{lie-tg-II-en-S-299}{EN~299}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~9, \S{}~40.}}
\TermLine{lie-II-term-107}{\foreignlanguage{ngerman}{normiren}}{normalize}{\small \mbox{\Go{lie-tg-II-de-S-488}{DE~488}\enspace \Go{lie-tg-II-en-S-488}{EN~488}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~28, \S{}~105.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-O}{1}{O}{\large\bfseries\color{Ochre}O}\par\nobreak
\TermLine{lie-II-term-108}{\foreignlanguage{ngerman}{Ordnung einer Transformation}}{order}{\small \mbox{\Go{lie-tg-II-de-S-411}{DE~411}\enspace \Go{lie-tg-II-en-S-411}{EN~411}}}{The degree of the first terms in the expansion about a point.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~11, \S{}~51.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-P}{1}{P}{\large\bfseries\color{Ochre}P}\par\nobreak
\TermLine{lie-II-term-109}{\foreignlanguage{ngerman}{paarweise invers}}{inverse by pairs}{\small \mbox{\Go{lie-tg-II-de-S-132}{DE~132}\enspace \Go{lie-tg-II-en-S-132}{EN~132}}}{The inverse of each transformation belongs to the family.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~9, \S{}~45.}}
\TermLine{lie-II-term-110}{\foreignlanguage{ngerman}{Paragraph}}{paragraph}{\small \mbox{\Go{lie-tg-II-de-S-12}{DE~12}\enspace \Go{lie-tg-II-en-S-12}{EN~12}}}{Written \S.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~29.}}
\TermLine{lie-II-term-111}{\foreignlanguage{ngerman}{Parametergruppe}}{parameter group}{\small \mbox{\Go{lie-tg-II-de-S-384}{DE~384}\enspace \Go{lie-tg-II-en-S-384}{EN~384}}}{The group that acts on its own parameters. The first and the second belong to the multiplication from the two sides.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~21, \S{}~100.}}
\TermLine{lie-II-term-112}{\foreignlanguage{ngerman}{partielle Differentialgleichung erster Ordnung}}{partial differential equation of first order}{\small \mbox{\Go{lie-tg-II-de-S-1}{DE~1}\enspace \Go{lie-tg-II-en-S-1}{EN~1}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~22.}}
\TermLine{lie-II-term-113}{\foreignlanguage{ngerman}{Pfaffsche Gleichung}}{Pfaffian equation}{\small \mbox{\Go{lie-tg-II-de-S-40}{DE~40}\enspace \Go{lie-tg-II-en-S-40}{EN~40}}}{A linear equation between differentials.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~25, \S{}~128.}}
\TermLine{lie-II-term-114}{\foreignlanguage{ngerman}{Pfaffscher Ausdruck}}{Pfaffian expression}{\small \mbox{\Go{lie-tg-II-de-S-40}{DE~40}\enspace \Go{lie-tg-II-en-S-40}{EN~40}}}{Later: a differential form of degree one.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~25, \S{}~128.}}
\TermLine{lie-II-term-115}{\foreignlanguage{ngerman}{Pfaffsches Problem}}{Pfaff's problem}{\small \mbox{\Go{lie-tg-II-de-S-135}{DE~135}\enspace \Go{lie-tg-II-en-S-135}{EN~135}}}{To bring a Pfaffian expression to a normal form.\enspace {\color{Ink}\itshape Campbell, \S{}~234. Forsyth, vol.~V, p.~54.}}
\TermLine{lie-II-term-116}{\foreignlanguage{ngerman}{Poissonsches Theorem}}{Poisson's theorem}{\small \mbox{\Go{lie-tg-II-de-S-196}{DE~196}\enspace \Go{lie-tg-II-en-S-196}{EN~196}}}{The bracket of two integrals is an integral.\enspace {\color{Ink}\itshape Forsyth, vol.~V, \S{}~52.}}
\TermLine{lie-II-term-117}{\foreignlanguage{ngerman}{Polargruppe}}{polar group}{\small \mbox{\Go{lie-tg-II-de-S-185}{DE~185}\enspace \Go{lie-tg-II-en-S-185}{EN~185}}}{The reciprocal function group.\enspace {\color{Ink}\itshape Eisenhart, \S{}~69. Forsyth, vol.~V, \S\S{}~138--139.}}
\TermLine{lie-II-term-118}{\foreignlanguage{ngerman}{Potenzreihe}}{power series}{\small \mbox{\Go{lie-tg-II-de-S-404}{DE~404}\enspace \Go{lie-tg-II-en-S-404}{EN~404}}}{„Gewöhnliche Potenzreihe“, ordinary power series: with whole positive powers.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~21.}}
\TermLine{lie-II-term-119}{\foreignlanguage{ngerman}{primitiv}}{primitive}{\small \mbox{\Go{lie-tg-II-de-S-322}{DE~322}\enspace \Go{lie-tg-II-en-S-322}{EN~322}}}{Not imprimitive.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~13, \S{}~60.}}
\TermLine{lie-II-term-120}{\foreignlanguage{ngerman}{projective Gruppe}}{projective group}{\small \mbox{\Go{lie-tg-II-de-S-307}{DE~307}\enspace \Go{lie-tg-II-en-S-307}{EN~307}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~12, \S{}~55.}}
\TermLine{lie-II-term-121}{\foreignlanguage{ngerman}{Punktfigur, Punktgebilde}}{point figure}{\small \mbox{\Go{lie-tg-II-de-S-14}{DE~14}\enspace \Go{lie-tg-II-en-S-14}{EN~14}}}{As against a figure of elements.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~27, \S{}~146.}}
\TermLine{lie-II-term-122}{\foreignlanguage{ngerman}{Punktmannigfaltigkeit}}{point manifold}{\small \mbox{\Go{lie-tg-II-de-S-54}{DE~54}\enspace \Go{lie-tg-II-en-S-54}{EN~54}}}{As against an element manifold.\enspace {\color{Ink}\itshape Compare Campbell, \S{}~193.}}
\TermLine{lie-II-term-123}{\foreignlanguage{ngerman}{Punktraum}}{point space}{\small \mbox{\Go{lie-tg-II-de-S-142}{DE~142}\enspace \Go{lie-tg-II-en-S-142}{EN~142}}}{{\color{Ink}\itshape Compare Campbell, \S{}~152, p.~194.}}
\TermLine{lie-II-term-124}{\foreignlanguage{ngerman}{Punkttransformation}}{point transformation}{\small \mbox{\Go{lie-tg-II-de-S-5}{DE~5}\enspace \Go{lie-tg-II-en-S-5}{EN~5}}}{As against a contact transformation.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~12, \S{}~55.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-Q}{1}{Q}{\large\bfseries\color{Ochre}Q}\par\nobreak
\TermLine{lie-II-term-125}{\foreignlanguage{ngerman}{Quadratur}}{quadrature}{\small \mbox{\Go{lie-tg-II-de-S-128}{DE~128}\enspace \Go{lie-tg-II-en-S-128}{EN~128}}}{The integration of a given function.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~25, \S{}~133.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-R}{1}{R}{\large\bfseries\color{Ochre}R}\par\nobreak
\TermLine{lie-II-term-126}{\foreignlanguage{ngerman}{Raumcurve}}{space curve}{\small \mbox{\Go{lie-tg-II-de-S-451}{DE~451}\enspace \Go{lie-tg-II-en-S-451}{EN~451}}}{{\color{Ink}\itshape Compare Campbell, \S{}~212.}}
\TermLine{lie-II-term-127}{\foreignlanguage{ngerman}{Reciprocitätsverhältniss}}{relationship of reciprocity}{\small \mbox{\Go{lie-tg-II-de-S-184}{DE~184}\enspace \Go{lie-tg-II-en-S-184}{EN~184}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~20, \S{}~96.}}
\TermLine{lie-II-term-128}{\foreignlanguage{ngerman}{reciproke Functionengruppe}}{reciprocal function group}{\small \mbox{\Go{lie-tg-II-de-S-185}{DE~185}\enspace \Go{lie-tg-II-en-S-185}{EN~185}}}{All functions that are in involution with those of the first group.\enspace {\color{Ink}\itshape Eisenhart, \S{}~69. Forsyth, vol.~V, \S\S{}~138--139.}}
\TermLine{lie-II-term-129}{\foreignlanguage{ngerman}{reciproke Polaren, Polarsystem}}{reciprocal polars, polar system}{\small \mbox{\Go{lie-tg-II-de-S-25}{DE~25}\enspace \Go{lie-tg-II-en-S-25}{EN~25}}}{{\color{Ink}\itshape Campbell, \S{}~211, p.~269. Cohen, \S{}~49, p.~180.}}
\TermLine{lie-II-term-130}{\foreignlanguage{ngerman}{regulär, sich regulär verhalten}}{regular, behave regularly}{\small \mbox{\Go{lie-tg-II-de-S-402}{DE~402}\enspace \Go{lie-tg-II-en-S-402}{EN~402}}}{Analytic in a neighbourhood of the point.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~21.}}
\TermLine{lie-II-term-131}{\foreignlanguage{ngerman}{Reihenentwickelung}}{series expansion}{\small \mbox{\Go{lie-tg-II-de-S-280}{DE~280}\enspace \Go{lie-tg-II-en-S-280}{EN~280}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~11, \S{}~51.}}
\TermLine{lie-II-term-132}{\foreignlanguage{ngerman}{$r$-reihige Determinante}}{$r \times r$ determinant}{\small \mbox{\Go{lie-tg-II-de-S-6}{DE~6}\enspace \Go{lie-tg-II-en-S-6}{EN~6}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~29.}}
\TermLine{lie-II-term-133}{\foreignlanguage{ngerman}{Repräsentant}}{representative}{\small \mbox{\Go{lie-tg-II-de-S-354}{DE~354}\enspace \Go{lie-tg-II-en-S-354}{EN~354}}}{Of a type.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~16, \S{}~79.}}
\TermLine{lie-II-term-134}{\foreignlanguage{ngerman}{Rückkehrkante}}{edge of regression}{\small \mbox{\Go{lie-tg-II-de-S-455}{DE~455}\enspace \Go{lie-tg-II-en-S-455}{EN~455}}}{Of a developable surface.}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-S}{1}{S}{\large\bfseries\color{Ochre}S}\par\nobreak
\TermLine{lie-II-term-135}{\foreignlanguage{ngerman}{Satz}}{proposition}{\small \mbox{\Go{lie-tg-II-de-S-5}{DE~5}\enspace \Go{lie-tg-II-en-S-5}{EN~5}}}{The numbered statements headed „Satz“ are called propositions. Compare Theorem.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~23.}}
\TermLine{lie-II-term-136}{\foreignlanguage{ngerman}{Schaar}}{family}{\small \mbox{\Go{lie-tg-II-de-S-13}{DE~13}\enspace \Go{lie-tg-II-en-S-13}{EN~13}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~8, \S{}~37.}}
\TermLine{lie-II-term-137}{\foreignlanguage{ngerman}{schneiden}}{cut, cut each other}{\small \mbox{\Go{lie-tg-II-de-S-70}{DE~70}\enspace \Go{lie-tg-II-en-S-70}{EN~70}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~8, \S{}~38.}}
\TermLine{lie-II-term-138}{\foreignlanguage{ngerman}{sich berühren}}{touch}{\small \mbox{\Go{lie-tg-II-de-S-4}{DE~4}\enspace \Go{lie-tg-II-en-S-4}{EN~4}}}{Of curves, surfaces and element manifolds.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~28.}}
\TermLine{lie-II-term-139}{\foreignlanguage{ngerman}{simultanes System}}{simultaneous system}{\small \mbox{\Go{lie-tg-II-de-S-72}{DE~72}\enspace \Go{lie-tg-II-en-S-72}{EN~72}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~21.}}
\TermLine{lie-II-term-140}{\foreignlanguage{ngerman}{singuläre Lösung}}{singular solution}{\small \mbox{\Go{lie-tg-II-de-S-17}{DE~17}\enspace \Go{lie-tg-II-en-S-17}{EN~17}}}{{\color{Ink}\itshape Cohen, \S{}~21, pp.~66--67.}}
\TermLine{lie-II-term-141}{\foreignlanguage{ngerman}{specielle lineare Gruppe}}{special linear group}{\small \mbox{\Go{lie-tg-II-de-S-399}{DE~399}\enspace \Go{lie-tg-II-en-S-399}{EN~399}}}{Volumes are preserved. The special linear homogeneous group is what is now called $\mathrm{SL}(n)$.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~26, \S{}~135.}}
\TermLine{lie-II-term-142}{\foreignlanguage{ngerman}{stehen lassen, stehen bleiben}}{leave fixed, stay fixed}{\small \mbox{\Go{lie-tg-II-de-S-264}{DE~264}\enspace \Go{lie-tg-II-en-S-264}{EN~264}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~27, \S{}~145.}}
\TermLine{lie-II-term-143}{\foreignlanguage{ngerman}{Stufe, Stufenzahl}}{grade, grade number}{\small \mbox{\Go{lie-tg-II-de-S-525}{DE~525}\enspace \Go{lie-tg-II-en-S-525}{EN~525}}}{In the characteristic functions $z$ counts twice, $x$ and $y$ once. Later: weight.\enspace {\color{Ink}\itshape Compare Banagl, Definition 2.22, p.~130.}}
\TermLine{lie-II-term-144}{\foreignlanguage{ngerman}{Symbol}}{symbol}{\small \mbox{\Go{lie-tg-II-de-S-39}{DE~39}\enspace \Go{lie-tg-II-en-S-39}{EN~39}}}{$Xf=\sum_{i=1}^n \xi_i\,\frac{\partial f}{\partial x_i}$ is the symbol of an infinitesimal transformation.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~7, \S{}~30.}}
\TermLine{lie-II-term-145}{\foreignlanguage{ngerman}{systatisch, asystatisch}}{systatic, asystatic}{\small \mbox{\Go{lie-tg-II-de-S-444}{DE~444}\enspace \Go{lie-tg-II-en-S-444}{EN~444}}}{A group is systatic if the transformations that leave a point of general position invariant leave every point of a whole manifold through it invariant.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~24, \S{}~121.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-T}{1}{T}{\large\bfseries\color{Ochre}T}\par\nobreak
\TermLine{lie-II-term-146}{\foreignlanguage{ngerman}{Tangentialebene}}{tangent plane}{\small \mbox{\Go{lie-tg-II-de-S-47}{DE~47}\enspace \Go{lie-tg-II-en-S-47}{EN~47}}}{{\color{Ink}\itshape Campbell, \S{}~33, p.~28.}}
\TermLine{lie-II-term-147}{\foreignlanguage{ngerman}{Theorem}}{theorem}{\small \mbox{\Go{lie-tg-II-de-S-11}{DE~11}\enspace \Go{lie-tg-II-en-S-11}{EN~11}}}{The principal results. Theorems and propositions are numbered separately.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~7, \S{}~30.}}
\TermLine{lie-II-term-148}{\foreignlanguage{ngerman}{totale Differentialgleichungen}}{total differential equations}{\small \mbox{\Go{lie-tg-II-de-S-73}{DE~73}\enspace \Go{lie-tg-II-en-S-73}{EN~73}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~25.}}
\TermLine{lie-II-term-149}{\foreignlanguage{ngerman}{Transformationsgruppe}}{transformation group}{\small \mbox{\Go{lie-tg-II-de-S-265}{DE~265}\enspace \Go{lie-tg-II-en-S-265}{EN~265}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~9, \S{}~40.}}
\TermLine{lie-II-term-150}{\foreignlanguage{ngerman}{transitiv}}{transitive}{\small \mbox{\Go{lie-tg-II-de-S-305}{DE~305}\enspace \Go{lie-tg-II-en-S-305}{EN~305}}}{Each point of general position can be transferred to each other one.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~13, \S{}~58.}}
\TermLine{lie-II-term-151}{\foreignlanguage{ngerman}{Typus}}{type}{\small \mbox{\Go{lie-tg-II-de-S-205}{DE~205}\enspace \Go{lie-tg-II-en-S-205}{EN~205}}}{Similar groups, or conjugate subgroups, form a type.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~16, \S{}~79.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-U}{1}{U}{\large\bfseries\color{Ochre}U}\par\nobreak
\TermLine{lie-II-term-152}{\foreignlanguage{ngerman}{überführen}}{transfer to}{\small \mbox{\Go{lie-tg-II-de-S-2}{DE~2}\enspace \Go{lie-tg-II-en-S-2}{EN~2}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~29.}}
\TermLine{lie-II-term-153}{\foreignlanguage{ngerman}{umfassen}}{embrace}{\small \mbox{\Go{lie-tg-II-de-S-372}{DE~372}\enspace \Go{lie-tg-II-en-S-372}{EN~372}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~7, \S{}~31.}}
\TermLine{lie-II-term-154}{\foreignlanguage{ngerman}{Umgebung}}{neighbourhood}{\small \mbox{\Go{lie-tg-II-de-S-381}{DE~381}\enspace \Go{lie-tg-II-en-S-381}{EN~381}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~5, introduction.}}
\TermLine{lie-II-term-155}{\foreignlanguage{ngerman}{Umhüllungsfigur, Umhüllungsmannigfaltigkeit}}{enveloping figure, enveloping manifold}{\small \mbox{\Go{lie-tg-II-de-S-67}{DE~67}\enspace \Go{lie-tg-II-en-S-67}{EN~67}}}{Later: envelope.\enspace {\color{Ink}\itshape Compare Campbell, \S{}~192.}}
\TermLine{lie-II-term-156}{\foreignlanguage{ngerman}{unabhängig}}{independent}{\small \mbox{\Go{lie-tg-II-de-S-6}{DE~6}\enspace \Go{lie-tg-II-en-S-6}{EN~6}}}{Of infinitesimal transformations: linearly independent with constant coefficients.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~21.}}
\TermLine{lie-II-term-157}{\foreignlanguage{ngerman}{unbeschränkt integrabel}}{unrestrictedly integrable}{\small \mbox{\Go{lie-tg-II-de-S-74}{DE~74}\enspace \Go{lie-tg-II-en-S-74}{EN~74}}}{Later: completely integrable.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~25.}}
\TermLine{lie-II-term-158}{\foreignlanguage{ngerman}{unendlich benachbart}}{infinitely close}{\small \mbox{\Go{lie-tg-II-de-S-2}{DE~2}\enspace \Go{lie-tg-II-en-S-2}{EN~2}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~24, \S{}\S{}~115, 121.}}
\TermLine{lie-II-term-159}{\foreignlanguage{ngerman}{unendlich fern}}{infinitely far}{\small \mbox{\Go{lie-tg-II-de-S-449}{DE~449}\enspace \Go{lie-tg-II-en-S-449}{EN~449}}}{At infinity.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~26, \S{}~135.}}
\TermLine{lie-II-term-160}{\foreignlanguage{ngerman}{unendliche Gruppe}}{infinite group}{\small \mbox{\Go{lie-tg-II-de-S-289}{DE~289}\enspace \Go{lie-tg-II-en-S-289}{EN~289}}}{A group that depends on arbitrary functions. Later: Lie pseudogroup.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~25, \S{}~133.}}
\TermLine{lie-II-term-161}{\foreignlanguage{ngerman}{Unterdeterminante}}{subdeterminant}{\small \mbox{\Go{lie-tg-II-de-S-166}{DE~166}\enspace \Go{lie-tg-II-en-S-166}{EN~166}}}{Later: minor.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~14, \S{}~64.}}
\TermLine{lie-II-term-162}{\foreignlanguage{ngerman}{Untergruppe}}{subgroup}{\small \mbox{\Go{lie-tg-II-de-S-181}{DE~181}\enspace \Go{lie-tg-II-en-S-181}{EN~181}}}{Of transformation groups and of function groups.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~12, \S{}~54.}}
\TermLine{lie-II-term-163}{\foreignlanguage{ngerman}{unvollständige Berührungstransformation}}{incomplete contact transformation}{\small \mbox{\Go{lie-tg-II-de-S-153}{DE~153}\enspace \Go{lie-tg-II-en-S-153}{EN~153}}}{{\color{Ink}\itshape Compare Lie, trans. Delphenich, \S{}~5, no.~15, Theorem IV, pp.~24--25.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-V}{1}{V}{\large\bfseries\color{Ochre}V}\par\nobreak
\TermLine{lie-II-term-164}{\foreignlanguage{ngerman}{vereinigte Lage, vereinigt liegen}}{united position}{\small \mbox{\Go{lie-tg-II-de-S-21}{DE~21}\enspace \Go{lie-tg-II-en-S-21}{EN~21}}}{The element $(z,x,p)$ is in united position with $(z+dz,x+dx,p+dp)$ if $dz-\sum_{i=1}^n p_i\,dx_i=0$.\enspace {\color{Ink}\itshape Compare Campbell, \S{}~152.}}
\TermLine{lie-II-term-165}{\foreignlanguage{ngerman}{verkürzt}}{reduced}{\small \mbox{\Go{lie-tg-II-de-S-550}{DE~550}\enspace \Go{lie-tg-II-en-S-550}{EN~550}}}{With only the terms of lowest order; or, for an imprimitive group, the group in which the manifolds of the invariant decomposition are transformed.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~13, \S{}~60 and ch.~17, \S{}~83.}}
\TermLine{lie-II-term-166}{\foreignlanguage{ngerman}{vertauschbar}}{interchangeable}{\small \mbox{\Go{lie-tg-II-de-S-266}{DE~266}\enspace \Go{lie-tg-II-en-S-266}{EN~266}}}{Later: commuting.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~15, \S{}~73.}}
\TermLine{lie-II-term-167}{\foreignlanguage{ngerman}{vertauschen}}{exchange, permute}{\small \mbox{\Go{lie-tg-II-de-S-150}{DE~150}\enspace \Go{lie-tg-II-en-S-150}{EN~150}}}{With „unter einander“: permute.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~29.}}
\TermLine{lie-II-term-168}{\foreignlanguage{ngerman}{vollständige Lösung}}{complete solution}{\small \mbox{\Go{lie-tg-II-de-S-102}{DE~102}\enspace \Go{lie-tg-II-en-S-102}{EN~102}}}{Later: complete integral.\enspace {\color{Ink}\itshape Compare Campbell, \S{}~157. Forsyth, vol.~V, \S{}~73.}}
\TermLine{lie-II-term-169}{\foreignlanguage{ngerman}{vollständiges System}}{complete system}{\small \mbox{\Go{lie-tg-II-de-S-124}{DE~124}\enspace \Go{lie-tg-II-en-S-124}{EN~124}}}{Of linear homogeneous partial differential equations of first order.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~22.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-W}{1}{W}{\large\bfseries\color{Ochre}W}\par\nobreak
\TermLine{lie-II-term-170}{\foreignlanguage{ngerman}{Werthsystem}}{system of values}{\small \mbox{\Go{lie-tg-II-de-S-4}{DE~4}\enspace \Go{lie-tg-II-en-S-4}{EN~4}}}{Values given to the variables.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~5, \S{}~21.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-II-letter-Z}{1}{Z}{\large\bfseries\color{Ochre}Z}\par\nobreak
\TermLine{lie-II-term-171}{\foreignlanguage{ngerman}{zerlegen, Zerlegung}}{decompose, decomposition}{\small \mbox{\Go{lie-tg-II-de-S-49}{DE~49}\enspace \Go{lie-tg-II-en-S-49}{EN~49}}}{Of a space into the manifolds of an invariant family.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~6, \S{}~28.}}
\TermLine{lie-II-term-172}{\foreignlanguage{ngerman}{zuordnen}}{associate to}{\small \mbox{\Go{lie-tg-II-de-S-29}{DE~29}\enspace \Go{lie-tg-II-en-S-29}{EN~29}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~5, introduction.}}
\TermLine{lie-II-term-173}{\foreignlanguage{ngerman}{Zusammensetzung}}{composition}{\small \mbox{\Go{lie-tg-II-de-S-IV}{DE~IV}\enspace \Go{lie-tg-II-en-S-IV}{EN~IV}}}{The constants $c_{iks}$ in $[X_i, X_k]=\sum_{s=1}^r c_{iks}X_sf$, later structure constants. Groups with the same constants have the same composition.\enspace {\color{Ink}\itshape Merker, vol.~I, ch.~17, introduction.}}
\TermLine{lie-II-term-174}{\foreignlanguage{ngerman}{Zuwachs, Increment}}{increment, increase}{\small \mbox{\Go{lie-tg-II-de-S-89}{DE~89}\enspace \Go{lie-tg-II-en-S-89}{EN~89}}}{{\color{Ink}\itshape Merker, vol.~I, ch.~7, \S{}~30.}}
\par\addvspace{12pt}\Needspace{7\baselineskip}\Dest{lie-II-works}\Subhead{Works cited in the glossary}
\begingroup\small
\par\addvspace{3pt}\noindent Markus Banagl. \emph{Intersection Spaces, Spatial Homology Truncation, and String Theory}. Lecture Notes in Mathematics 1997. Springer, 2010.\par
\par\addvspace{3pt}\noindent John Edward Campbell. \emph{Introductory Treatise on Lie's Theory of Finite Continuous Transformation Groups}. Clarendon Press, 1903.\par
\par\addvspace{3pt}\noindent Arthur Cayley. \emph{The Collected Mathematical Papers}. 13 vols. Cambridge University Press, 1889--1897.\par
\par\addvspace{3pt}\noindent Abraham Cohen. \emph{An Introduction to the Lie Theory of One-Parameter Groups, with Applications to the Solution of Differential Equations}. D.\,C. Heath, 1911.\par
\par\addvspace{3pt}\noindent Luther Pfahler Eisenhart. \emph{Continuous Groups of Transformations}. Princeton University Press, 1933.\par
\par\addvspace{3pt}\noindent Andrew Russell Forsyth. \emph{Theory of Differential Equations}, part IV: \emph{Partial Differential Equations}, vols.~V and~VI. Cambridge University Press, 1906.\par
\par\addvspace{3pt}\noindent Sophus Lie. \emph{Foundations of an Invariant Theory of Contact Transformations}, translated by D.\,H. Delphenich from \emph{Mathematische Annalen} 8 (1875), pp.~215--303. \href{https://neo-classical-physics.info/uploads/3/0/6/5/3065888/lie_-_contact_transformations.pdf}{Online}.\par
\par\addvspace{3pt}\noindent Joël Merker. \emph{Theory of Transformation Groups, by S.~Lie and F.~Engel (Vol.~I, 1888). Modern Presentation and English Translation}. \href{https://arxiv.org/abs/1003.3202}{arXiv:1003.3202}; Springer, 2015. Chapters and sections are those of the English text.\par
\endgroup

\clearpage\Book{lie-II-misprints}{0}{Misprints and remarks}
\Banner{EDITORIAL APPENDIX \enspace / \enspace VOLUME II}{Misprints and remarks}
The German keeps what is printed, and the English has what is meant. A small circle in the text leads to this list, which gives the page of the print, its reading and the reading that is meant, both in the notation of the print. For places marked \emph{German} the slip concerns only the German wording, and the English has no circle. Every entry was looked up in the scan. The right reading comes from a calculation, from the same formula elsewhere in the book or from the context; where it is not plain, the last column gives the reason. Lie and Engel corrected 9 of these places themselves, in the lists on \Go{lie-tg-II-en-S-[555]}{p.~[555]} and in Volume~III, p.~[831]. Mistakes of the mathematics that go beyond a misprint stand under \Go{lie-II-remarks}{Remarks on single passages}.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.075\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\hspace{.012\linewidth}\makebox[.31\linewidth][l]{Read}\hfill\makebox[.27\linewidth][l]{Note}}\par\smallskip\Rule
\Mis{2-K001}{12}{\foreignlanguage{ngerman}{$dy_1-y_1'\,dx_1'$}}{\foreignlanguage{ngerman}{$dy_1-y_1'\,dx_1$}}{as in the display before it}
\Mis{2-R1.5}{13}{\foreignlanguage{ngerman}{erfüllen; so muss}}{\foreignlanguage{ngerman}{erfüllen, so muss}}{\emph{German}}
\Mis{2-K003}{21}{\foreignlanguage{ngerman}{um eine Grösse von der Ordnung des $\Delta t$}}{\foreignlanguage{ngerman}{höchstens um eine Grösse von der Ordnung des $\Delta t$}}{$\dfrac{dx}{dt}$ and $\dfrac{dy}{dt}$ may both vanish, as for the elements of a single point\vrule width0pt depth7.5pt\relax }
\Mis{2-R1.8}{25}{\foreignlanguage{ngerman}{in den Punkt des Lothes}}{\foreignlanguage{ngerman}{in den Fusspunkt des Lothes}}{as on \Go{lie-tg-II-en-S-18}{p.~18}; corrected by the authors, \Go{lie-tg-II-en-S-[555]}{p.~[555]}}
\Mis{2-K004}{26}{\foreignlanguage{ngerman}{Berührungsformation}}{\foreignlanguage{ngerman}{Berührungstransformation}}{the syllable “trans” is missing}
\Mis{2-K005}{27}{\foreignlanguage{ngerman}{$\dfrac{\partial Y}{\partial y}-P\dfrac{\partial X}{\partial x}=\varrho$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\dfrac{\partial Y}{\partial y}-P\dfrac{\partial X}{\partial y}=\varrho$\vrule width0pt depth7.5pt\relax }}{the second equation of (29); corrected by the authors, \Go{lie-tg-II-en-S-[555]}{p.~[555]}}
\Mis{2-K006}{29}{\foreignlanguage{ngerman}{Ausdruck (31) für $y_1'$}}{\foreignlanguage{ngerman}{Ausdruck (32) für $y_1'$}}{(31) gives $x_1$ and $y_1$}
\Mis{2-K009}{33}{\foreignlanguage{ngerman}{nach $x,\,y_1,\,y_1'$}}{\foreignlanguage{ngerman}{nach $x_1,\,y_1,\,y_1'$}}{(37) is solved for the new variables}
\Mis{2-R1.11}{39}{\foreignlanguage{ngerman}{zuordnen, fallen}}{\foreignlanguage{ngerman}{zuordnet, fallen}}{\emph{German}}
\Mis{2-K011}{43}{\foreignlanguage{ngerman}{zu den Gleichungen (11)}}{\foreignlanguage{ngerman}{zu den Gleichungen (13)}}{the system that results contains the equations $U=0$ as well}
\Mis{2-R1.13}{45}{\foreignlanguage{ngerman}{dass heisst}}{\foreignlanguage{ngerman}{das heisst}}{\emph{German}}
\Mis{2-K013}{57}{\foreignlanguage{ngerman}{$\Phi_1=0,\ \Phi_2=0$}}{\foreignlanguage{ngerman}{$\Psi_1=0,\ \Psi_2=0$}}{the two relations of this paragraph}
\Mis{2-K014}{58}{\foreignlanguage{ngerman}{$\Delta=0,\ U=0$}}{\foreignlanguage{ngerman}{$D=0,\ U=0$}}{so in the proposition on \Go{lie-tg-II-en-S-59}{p.~59}; corrected by the authors in Vol.~III, p.~[831]}
\Mis{2-K015}{64}{\foreignlanguage{ngerman}{$y-a_1=0$}}{\foreignlanguage{ngerman}{$y-b_1=0$}}{$\Omega_2=y-y_1$ and $y_1=b_1$}
\Mis{2-K016}{65}{\foreignlanguage{ngerman}{um eine Grösse von der Ordnung des $\Delta t$}}{\foreignlanguage{ngerman}{höchstens um eine Grösse von der Ordnung des $\Delta t$}}{as on \Go{lie-tg-II-en-S-21}{p.~21}: $\dfrac{dx}{dt},\allowbreak \dfrac{dy}{dt},\allowbreak \dfrac{dz}{dt}$ may all vanish\vrule width0pt depth7.5pt\relax }
\Mis{2-R1.15}{66}{\foreignlanguage{ngerman}{unendlich benachbarter Punkt}}{\foreignlanguage{ngerman}{unendlich benachbarte Punkt}}{\emph{German}}
\Mis{2-K017}{70}{\foreignlanguage{ngerman}{$x^0,\,y^0,\,z^0$}}{\foreignlanguage{ngerman}{$x_1^0,\,y_1^0,\,z_1^0$}}{the parameters of the family}
\Mis{2-R1.17}{77}{\foreignlanguage{ngerman}{$d\gamma_1^2-dr^2$}}{\foreignlanguage{ngerman}{$d\gamma_1^2-dr_1^2$}}{on the left side; the condition for the transformed spheres}
\Mis{2-K018}{79}{\foreignlanguage{ngerman}{$\dfrac{\partial\Omega_{q+1}}{\partial z}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\dfrac{\partial\overline{\Omega}_{q+1}}{\partial z}$\vrule width0pt depth7.5pt\relax }}{in (3$'$), first line; a bar is missing}
\Mis{2-R2.2}{83}{\foreignlanguage{ngerman}{$p_{\alpha_1}\cdots p_{\alpha_n}$}}{\foreignlanguage{ngerman}{$p_{\alpha_1}\cdots p_{\alpha_q}$}}{the arguments of $W$ in (5)}
\Mis{2-K019}{84}{\foreignlanguage{ngerman}{$p_\alpha\cdots p_{\alpha_q}$}}{\foreignlanguage{ngerman}{$p_{\alpha_1}\cdots p_{\alpha_q}$}}{the first index is missing}
\Mis{2-K021}{93}{\foreignlanguage{ngerman}{$\left[p_{\alpha_\varkappa}-\dfrac{\partial W}{\partial p_{\alpha_\varkappa}},\ p_{\alpha_{\mathfrak k}}-\dfrac{\partial W}{\partial p_{\alpha_{\mathfrak k}}}\right]$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\left[p_{\alpha_\varkappa}-\dfrac{\partial W}{\partial x_{\alpha_\varkappa}},\ p_{\alpha_{\mathfrak k}}-\dfrac{\partial W}{\partial x_{\alpha_{\mathfrak k}}}\right]$\vrule width0pt depth7.5pt\relax }}{as in (14)}
\Mis{2-K022}{96}{\foreignlanguage{ngerman}{$dz-p_1dx_n-\cdots$}}{\foreignlanguage{ngerman}{$dz-p_1dx_1-\cdots$}}{the first term belongs to $x_1$}
\Mis{2-K023}{96}{\foreignlanguage{ngerman}{$\Phi_1=0,\cdots\Phi_{n+1}$}}{\foreignlanguage{ngerman}{$\Phi_1=0,\cdots\Phi_{n+1}=0$}}{$=0$ is missing at the end}
\Mis{2-K024}{96}{\foreignlanguage{ngerman}{$\cdots+x_{\alpha_n}\dfrac{\partial W}{\partial x_{\alpha_n}}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\cdots+x_{\alpha_n}\dfrac{\partial W}{\partial x_{\alpha_n}}=0$\vrule width0pt depth7.5pt\relax }}{in (18), first line; corrected by the authors, \Go{lie-tg-II-en-S-[555]}{p.~[555]}}
\Mis{2-K025}{97}{\foreignlanguage{ngerman}{$\Phi_m(z,x_1\cdots x_n,p_1\cdots p_m)$}}{\foreignlanguage{ngerman}{$\Phi_m(z,x_1\cdots x_n,p_1\cdots p_n)$}}{as in the first of these functions}
\Mis{2-K026}{99}{\foreignlanguage{ngerman}{Berührungstransformationen (Göttinger}}{\foreignlanguage{ngerman}{Berührungstransformationen“ (Göttinger}}{the closing quotation mark is missing}
\Mis{2-K027}{99}{\foreignlanguage{ngerman}{$[z,X_i]=\sum_1^n{}^\nu\cdots$}}{\foreignlanguage{ngerman}{$[z,X_i]=-\sum_1^n{}^\nu\cdots$}}{in (22), by the definition of the bracket}
\Mis{2-K028}{106}{\foreignlanguage{ngerman}{des $n$-fach ausgedehnten Raumes $z,x_1\cdots x_n$}}{\foreignlanguage{ngerman}{des $(n+1)$-fach ausgedehnten Raumes $z,x_1\cdots x_n$}}{$z,x_1, \dots, x_n$ are $n+1$ coordinates}
\Mis{2-K029}{106}{\foreignlanguage{ngerman}{$n-l+1$}}{\foreignlanguage{ngerman}{$2n-l+1$}}{an $M_l$ in the space of the $\infty^{2n+1}$ elements}
\Mis{2-K030}{107}{\foreignlanguage{ngerman}{$t=t_0$}}{\foreignlanguage{ngerman}{$t=t^0$}}{the same value of $t$ is written $t^0$ and $t_0$ here and on pp.~\Go{lie-tg-II-en-S-107}{107} and \Go{lie-tg-II-en-S-108}{108}}
\Mis{2-K031}{109}{\foreignlanguage{ngerman}{$\infty^{n-1}$}}{\foreignlanguage{ngerman}{$\infty^{n}$}}{the planes through a point; they have $n$ coordinates}
\Mis{2-K034}{111}{\foreignlanguage{ngerman}{nun. wissen}}{\foreignlanguage{ngerman}{nun wissen}}{\emph{German}}
\Mis{2-R2.12}{115}{\foreignlanguage{ngerman}{$n=3$, $q=2$}}{\foreignlanguage{ngerman}{$n=2$, $q=2$}}{also $n=2$, $q=1$ for Ampère; Legendre transforms surfaces of ordinary space}
\Mis{2-K037}{119}{\foreignlanguage{ngerman}{$X_{\alpha_1}\cdots X_{\alpha_q},\ \allowbreak P_{\alpha_{q+1}}\cdots P_{\alpha_n}$}}{\foreignlanguage{ngerman}{$P_{\alpha_1}\cdots P_{\alpha_q},\ \allowbreak X_{\alpha_{q+1}}\cdots X_{\alpha_n}$}}{by the identity before it}
\Mis{2-K038}{122}{\foreignlanguage{ngerman}{$[P_i,Z)$}}{\foreignlanguage{ngerman}{$[P_i,Z]$}}{a parenthesis for a bracket}
\Mis{2-R2.14}{127}{\foreignlanguage{ngerman}{S.~92}}{\foreignlanguage{ngerman}{S.~91}}{Theorem 10 stands on \Go{lie-tg-II-en-S-91}{p.~91}}
\Mis{2-K039}{138}{\foreignlanguage{ngerman}{$\sum_1{}^iP_i(x,p)$}}{\foreignlanguage{ngerman}{$\sum_1^n{}^iP_i(x,p)$}}{the upper limit is missing}
\Mis{2-K040}{141}{\foreignlanguage{ngerman}{$\varrho=\dfrac{q_{n+1}}{q'_{n+1}}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\sigma=\dfrac{q_{n+1}}{q'_{n+1}}$\vrule width0pt depth7.5pt\relax }}{the factor is $\sigma$ in (36) and at the end of the paragraph, where it is compared with $\rho$; so also in (38). The authors, \Go{lie-tg-II-en-S-[555]}{p.~[555]}, put $\rho$ into (36) instead}
\Mis{2-K041}{141}{\foreignlanguage{ngerman}{$q'_i=\dfrac{q_{n+1}}{\varrho}\cdot\Pi_i$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$q'_i=-\dfrac{q_{n+1}}{\sigma}\cdot\Pi_i$\vrule width0pt depth7.5pt\relax }}{by (37)}
\Mis{2-K043}{148}{\foreignlanguage{ngerman}{eine jede der Zahlen $1,2\cdots n$}}{\foreignlanguage{ngerman}{eine jede der Zahlen $1,2\cdots 2n$}}{$m=2n$ in the formulas of \Go{lie-tg-II-en-S-83}{p.~83}; for transformations $q\leqslant n$, as \Go{lie-tg-II-en-S-150}{p.~150} shows}
\Mis{2-K044}{148}{\foreignlanguage{ngerman}{$\Omega_n$}}{\foreignlanguage{ngerman}{$\Omega_q$}}{in the last row of (M)}
\Mis{2-K045}{150}{\foreignlanguage{ngerman}{$\dfrac{\partial\Omega_1}{\partial x_n}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\dfrac{\partial\Omega_q}{\partial x_n}$\vrule width0pt depth7.5pt\relax }}{last entry of the second determinant}
\Mis{2-K046}{153}{\foreignlanguage{ngerman}{Gleichung (5)}}{\foreignlanguage{ngerman}{die Gleichung nach (5)}}{(5) is the transformation itself}
\Mis{2-K047}{154}{\foreignlanguage{ngerman}{$q_{n+1}'=q_{n+1}\cdot\varrho$, $q_i'=-q_{n+1}\cdot\varrho\,P_i$}}{\foreignlanguage{ngerman}{$q_{n+1}'=\dfrac{q_{n+1}}{\varrho}$, $q_i'=-\dfrac{q_{n+1}}{\varrho}\,P_i$\vrule width0pt depth7.5pt\relax }}{by (6); so also in (38) of Chap.~5}
\Mis{2-K048}{156}{\foreignlanguage{ngerman}{$\Omega_1=0$, $\Omega_q=0$}}{\foreignlanguage{ngerman}{$\Omega_1=0,\cdots\Omega_q=0$}}{the dots are missing}
\Mis{2-K049}{157}{\foreignlanguage{ngerman}{$dz'-p_1dx_1'-\cdots$}}{\foreignlanguage{ngerman}{$dz'-p_1'dx_1'-\cdots$}}{a prime is missing}
\Mis{2-K051}{163}{\foreignlanguage{ngerman}{$z-F(x_1\cdots x_n)$}}{\foreignlanguage{ngerman}{$z-F(x_1\cdots x_n)=0$}}{in (13)}
\Mis{2-K052}{163}{\foreignlanguage{ngerman}{$\dfrac{\partial F}{\partial x_1'},\allowbreak \cdots\dfrac{\partial F}{\partial x_n'}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\dfrac{\partial\Phi}{\partial x_1'},\allowbreak \cdots\dfrac{\partial\Phi}{\partial x_n'}$\vrule width0pt depth7.5pt\relax }}{in (13$'$)}
\Mis{2-K053}{164}{\foreignlanguage{ngerman}{$\dfrac{\partial X_{q+1}}{\partial x_{q+1}}+p_{q+1}\dfrac{\partial X_{q+1}}{\partial z}\cdots$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\left(\dfrac{\partial X_{q+1}}{\partial x_{q+1}}+p_{q+1}\dfrac{\partial X_{q+1}}{\partial z}\right)\cdots$\vrule width0pt depth7.5pt\relax }}{parentheses are missing, as in (22)}
\Mis{2-K054}{167}{\foreignlanguage{ngerman}{$(\varkappa=1\cdots q)$}}{\foreignlanguage{ngerman}{$(\varkappa=1\cdots n)$}}{in (26)}
\Mis{2-K055}{167}{\foreignlanguage{ngerman}{$(n-q)$-fach}}{\foreignlanguage{ngerman}{$(n+1-q)$-fach}}{$q$ equations in a space of $n+1$ dimensions; so also on \Go{lie-tg-II-en-S-168}{p.~168}}
\Mis{2-K056}{167}{\foreignlanguage{ngerman}{$\Psi(z',x',p')$}}{\foreignlanguage{ngerman}{$\Psi(z',x',p')=0$}}{$=0$ is missing}
\Mis{2-K057}{168}{\foreignlanguage{ngerman}{$(n-q)$-fach}}{\foreignlanguage{ngerman}{$(n+1-q)$-fach}}{twice in this proposition}
\Mis{2-K058}{177}{\foreignlanguage{ngerman}{$x'_1\cdots x_n$}}{\foreignlanguage{ngerman}{$x'_1\cdots x'_n$}}{a prime is missing}
\Mis{2-A177}{177}{\foreignlanguage{ngerman}{für homogene Berührungstransformation durchführen}}{\foreignlanguage{ngerman}{für homogene Berührungstransformationen durchführen}}{corrected by the authors, \Go{lie-tg-II-en-S-[555]}{p.~[555]}; \emph{German}}
\Mis{2-K059}{179}{\foreignlanguage{ngerman}{$(i,\varkappa=1\cdots m)$}}{\foreignlanguage{ngerman}{$(i,\varkappa=1\cdots r)$}}{there are $r$ functions $F$}
\Mis{2-K061}{191}{\foreignlanguage{ngerman}{$i,\varkappa=1\cdots r$}}{\foreignlanguage{ngerman}{$i,\varkappa=1\cdots r-1$}}{the $r$th function is $V$}
\Mis{2-K063}{194}{\foreignlanguage{ngerman}{einen der beiden Werthe: $0$ oder $1$}}{\foreignlanguage{ngerman}{einen der Werthe: $0$, $1$ oder $-1$}}{$(X_iP_i)=-1$}
\Mis{2-K067}{204}{\foreignlanguage{ngerman}{$v_1\cdots v_r$}}{\foreignlanguage{ngerman}{$w_1\cdots w_r$}}{so the second group is called throughout}
\Mis{2-K068}{205}{\foreignlanguage{ngerman}{$q<r$ und $\leqq n$}}{\foreignlanguage{ngerman}{$q\leqq r$ und $\leqq 2n-r$}}{$q=r$ for an involution system; the form with $m$ pairs needs $m+q\leqslant n$, where $2m+q=r$}
\Mis{2-K069}{205}{\foreignlanguage{ngerman}{dàss}}{\foreignlanguage{ngerman}{dass}}{\emph{German}}
\Mis{2-K070}{208}{\foreignlanguage{ngerman}{$i=1\cdots m;\ \varkappa=1\cdots m+q$}}{\foreignlanguage{ngerman}{$i=1\cdots m+q;\ \varkappa=1\cdots m$}}{here and in the next display}
\Mis{2-K071}{209}{\foreignlanguage{ngerman}{$X_1\cdots X_m$, $P_1\cdots P_{m+q}$}}{\foreignlanguage{ngerman}{$X_1\cdots X_{m+q}$, $P_1\cdots P_m$}}{likewise $Y_1, \dots, Y_{m+q}$, $Q_1, \dots, Q_m$}
\Mis{2-S2.211}{211}{\foreignlanguage{ngerman}{$V'_{r+1}\cdots V'_{r_1}$ $V''_{r_1+1}\cdots$}}{\foreignlanguage{ngerman}{$V'_{r+1}\cdots V'_{r_1},\ \allowbreak V''_{r_1+1}\cdots$}}{a comma is missing at the end of a line; \emph{German}}
\Mis{2-K072}{211}{\foreignlanguage{ngerman}{$V''_{r_2+1}\cdots V^{(l)}_{r_l}$}}{\foreignlanguage{ngerman}{$V'''_{r_2+1}\cdots V^{(l)}_{r_l}$}}{the third row has three primes}
\Mis{2-K073}{211}{\foreignlanguage{ngerman}{Da näm-}}{\foreignlanguage{ngerman}{Da nämlich}}{at the end of a line; \emph{German}}
\Mis{2-K074}{212}{\foreignlanguage{ngerman}{$(V_iV'_\varkappa)_{nq}$}}{\foreignlanguage{ngerman}{$(V_iV'_\varkappa)_{yq}$}}{in (5)}
\Mis{2-K077}{221}{\foreignlanguage{ngerman}{$p_1\cdots p_r$}}{\foreignlanguage{ngerman}{$p_1\cdots p_n$}}{there are $n$ variables $p$}
\Mis{2-K078}{227}{\foreignlanguage{ngerman}{$q<r$}}{\foreignlanguage{ngerman}{$q\leqq r$}}{$q=r$ for an involution system}
\Mis{2-K079}{230}{\foreignlanguage{ngerman}{$U_{r_2+1}''\cdots U_{r_3}'''$}}{\foreignlanguage{ngerman}{$U_{r_2+1}'''\cdots U_{r_3}'''$}}{the third row has three primes}
\Mis{2-K080}{230}{\foreignlanguage{ngerman}{$r_l>r$}}{\foreignlanguage{ngerman}{$r_l\geqq r$}}{$l$ can be zero}
\Mis{2-K081}{239}{\foreignlanguage{ngerman}{$|P_1X_1|=1=|P_1\Omega|=0$}}{\foreignlanguage{ngerman}{$|P_1X_1|=1=|\Omega X_1|=0$}}{$P_1\equiv\Omega$ is put into $|P_1X_1|$}
\Mis{2-R3.18}{240}{\foreignlanguage{ngerman}{das das vollständige}}{\foreignlanguage{ngerman}{dass das vollständige}}{\emph{German}}
\Mis{2-R3.19}{240}{\foreignlanguage{ngerman}{$|P_1P_2|=|P_1X_2|=|X_1X_2|=0$}}{\foreignlanguage{ngerman}{$|P_1P_2|=|P_1X_2|=|X_1P_2|=|X_1X_2|=0$}}{in (18); (19) uses the relation that is missing}
\Mis{2-K082}{240}{\foreignlanguage{ngerman}{$|P_iP_\varkappa|,\ \allowbreak |X_iX_\varkappa|\ (i,\varkappa=1\cdots r)$}}{\foreignlanguage{ngerman}{$|P_iP_j|,\ \allowbreak |X_\pi X_\varkappa|\ (i,j=1\cdots m+q;\ \pi,\varkappa=1\cdots m)$}}{in (20); corrected by the authors in Vol.~III, p.~[831]}
\Mis{2-K083}{242}{\foreignlanguage{ngerman}{welche die Gleichungen (21) identisch erfüllen}}{\foreignlanguage{ngerman}{welche die Gleichungen (22) identisch erfüllen}}{(22) are the conditions for the $w_{i\kappa}$}
\Mis{2-K084}{246}{\foreignlanguage{ngerman}{$(X_1F)\dfrac{\partial F}{\partial\varphi_\varkappa}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$(X_1\varphi_\varkappa)\dfrac{\partial F}{\partial\varphi_\varkappa}$\vrule width0pt depth7.5pt\relax }}{in (31)}
\Mis{2-K085}{248}{\foreignlanguage{ngerman}{$i,\varkappa=l\cdots r$}}{\foreignlanguage{ngerman}{$i,\varkappa=1\cdots r$}}{the letter $l$ for the number 1}
\Mis{2-K086}{256}{\foreignlanguage{ngerman}{$\equiv W(z,x,p)=0$}}{\foreignlanguage{ngerman}{$\equiv-W(z,x,p)=0$}}{by (6)}
\Mis{2-R4.1}{265}{\foreignlanguage{ngerman}{der zugehörigen Polargruppen}}{\foreignlanguage{ngerman}{der zugehörigen Polargruppe}}{a function group has one polar group}
\Mis{2-R4.3}{275}{\foreignlanguage{ngerman}{Abhandlungen des}}{\foreignlanguage{ngerman}{Abhandlungen der}}{wrong gender of the article}
\Mis{2-K088}{276}{\foreignlanguage{ngerman}{$z,\ x',\ p'$}}{\foreignlanguage{ngerman}{$z',\ x',\ p'$}}{the new variables have primes}
\Mis{2-S2.282}{282}{\foreignlanguage{ngerman}{hervorgehen. auf dieselben}}{\foreignlanguage{ngerman}{hervorgehen; auf dieselben}}{\emph{German}}
\Mis{2-K089}{284}{\foreignlanguage{ngerman}{gestaltet}}{\foreignlanguage{ngerman}{gestattet}}{“shaped” for “admits”}
\Mis{2-K090}{287}{\foreignlanguage{ngerman}{$(Uf)_{xp}-U\dfrac{\partial f}{\partial z}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$[Uf]-U\dfrac{\partial f}{\partial z}$\vrule width0pt depth7.5pt\relax }}{by (8) of Chap.~14: the term $\sum p_i\dfrac{\partial U}{\partial p_i}\cdot\dfrac{\partial f}{\partial z}$ is missing; so in all formulas of this section on \Go{lie-tg-II-en-S-287}{pp.~287} to 291\vrule width0pt depth7.5pt\relax }
\Mis{2-K091}{288}{\foreignlanguage{ngerman}{$p'_i=P_i(x,p)$}}{\foreignlanguage{ngerman}{$\bar p_i=P_i(x,p)$}}{as in the equations that follow}
\Mis{2-K092}{289}{\foreignlanguage{ngerman}{$(Uf)_{xp}-U\dfrac{\partial f}{\partial z}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$[Uf]-U\dfrac{\partial f}{\partial z}$\vrule width0pt depth7.5pt\relax }}{as on \Go{lie-tg-II-en-S-287}{p.~287}}
\Mis{2-K093}{289}{\foreignlanguage{ngerman}{$(Uf)_{xp}-U\dfrac{\partial f}{\partial z}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$[Uf]-U\dfrac{\partial f}{\partial z}$\vrule width0pt depth7.5pt\relax }}{as on \Go{lie-tg-II-en-S-287}{p.~287}}
\Mis{2-K094}{291}{\foreignlanguage{ngerman}{$(\Phi,f)_{xp}-\Phi\dfrac{\partial f}{\partial z}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$[\Phi,f]-\Phi\dfrac{\partial f}{\partial z}$\vrule width0pt depth7.5pt\relax }}{in (9), as on \Go{lie-tg-II-en-S-287}{p.~287}}
\Mis{2-K095}{291}{\foreignlanguage{ngerman}{grösser als $2$; $(\varkappa>2)$}}{\foreignlanguage{ngerman}{grösser als $1$; $(\varkappa>1)$}}{the quantities begin with $X_2$, $P_2$}
\Mis{2-K097}{302}{\foreignlanguage{ngerman}{$(K_iK_j)=\sum_1^rc_{ijs}K_s$}}{\foreignlanguage{ngerman}{$(K'_iK'_j)=\sum_1^r{}^sc_{ijs}K'_s$}}{the primes are missing, and the index of summation}
\Mis{2-S2.314}{314}{\foreignlanguage{ngerman}{$p_1\cdot\cdot\, p_n$}}{\foreignlanguage{ngerman}{$p_1\cdots p_n$}}{the first dot has not printed; \emph{German}}
\Mis{2-K098}{323}{\foreignlanguage{ngerman}{$[V_\varkappa f]_{\bar z\bar x\bar p}-V_\varkappa\dfrac{\partial f}{\partial\bar z}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$[V_jf]_{\bar z\bar x\bar p}-V_j\dfrac{\partial f}{\partial\bar z}$\vrule width0pt depth7.5pt\relax }}{$j$ is the index of summation}
\Mis{2-K099}{326}{\foreignlanguage{ngerman}{die charakteristische Function $z$}}{\foreignlanguage{ngerman}{die charakteristische Function $-z$}}{by (16); the group is the same}
\Mis{2-K100}{328}{\foreignlanguage{ngerman}{$(\varkappa=1\cdots r$}}{\foreignlanguage{ngerman}{$(\varkappa=1\cdots r)$}}{the parenthesis is not closed}
\Mis{2-R4.13}{333}{\foreignlanguage{ngerman}{(1)}}{\foreignlanguage{ngerman}{(3)}}{the number of these equations in this chapter}
\Mis{2-K102}{360}{\foreignlanguage{ngerman}{$\dfrac{\partial f}{\partial H_s},\ \allowbreak \dfrac{\partial f}{\partial\mathfrak H_s}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\dfrac{\partial f}{\partial H_\varkappa},\ \allowbreak \dfrac{\partial f}{\partial\mathfrak H_\varkappa}$\vrule width0pt depth7.5pt\relax }}{the second index of $c_{i\kappa s}$ belongs to the derivative}
\Mis{2-K103}{365}{\foreignlanguage{ngerman}{$x_1p_2$}}{\foreignlanguage{ngerman}{$-x_1p_2$}}{only then do the brackets of \Go{lie-tg-II-en-S-363}{p.~363} hold; the group is the same}
\Mis{2-K104}{374}{\foreignlanguage{ngerman}{$X_1f+L_1f,\ \cdots\ X_rf+L_rf$}}{\foreignlanguage{ngerman}{$U_1f+L_1f,\ \cdots\ U_rf+L_rf$}}{so the group in the $u$ is called}
\Mis{2-R5.8}{374}{\foreignlanguage{ngerman}{$\bar\lambda_{\varkappa i}(\mathfrak u_1\cdots\mathfrak u_n)$}}{\foreignlanguage{ngerman}{$\bar v_{\varkappa i}(\mathfrak u_1\cdots\mathfrak u_n)$}}{$U_\kappa f$ has the coefficients $v_{\kappa i}$}
\Mis{2-R5.10}{377}{\foreignlanguage{ngerman}{$(r-n)$-gliedrigen}}{\foreignlanguage{ngerman}{$(r-n-1)$-gliedrigen}}{the group leaves one of $\infty^{n+1}$ element-$M_n$ invariant}
\Mis{2-K105}{378}{\foreignlanguage{ngerman}{$p_i\dfrac{\partial X_i}{\partial z}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$p_\nu\dfrac{\partial X_i}{\partial z}$\vrule width0pt depth7.5pt\relax }}{differentiation with respect to $x_\nu$, and $\dfrac{\partial z}{\partial x_\nu}=p_\nu$\vrule width0pt depth7.5pt\relax }
\Mis{2-K108}{387}{\foreignlanguage{ngerman}{$c'_{i\varkappa s}$}}{\foreignlanguage{ngerman}{$c'_{\varkappa js}$}}{twice here and once two displays later}
\Mis{2-K109}{390}{\foreignlanguage{ngerman}{$v\dfrac{\partial u}{\partial z}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$y\dfrac{\partial u}{\partial z}$\vrule width0pt depth7.5pt\relax }}{in (1)}
\Mis{2-K110}{392}{\foreignlanguage{ngerman}{$\gamma(x,z,y)$}}{\foreignlanguage{ngerman}{$\beta(x,z,y)$}}{in (3$'$); $\gamma$ is the coefficient of $\dfrac{\partial f}{\partial z}$\vrule width0pt depth7.5pt\relax }
\Mis{2-K111}{396}{\foreignlanguage{ngerman}{$\dfrac{\partial\xi_\varkappa}{\partial x'},\ \allowbreak \dfrac{\partial\xi_\varkappa}{\partial z'},\ \allowbreak \dfrac{\partial\xi_\varkappa}{\partial y'}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\dfrac{\partial\xi_\varkappa}{\partial x},\ \allowbreak \dfrac{\partial\xi_\varkappa}{\partial z},\ \allowbreak \dfrac{\partial\xi_\varkappa}{\partial y}$\vrule width0pt depth7.5pt\relax }}{$\xi_\kappa$ does not contain $x',z',y'$}
\Mis{2-K112}{403}{\foreignlanguage{ngerman}{$z=\gamma\bar x+\delta z+\nu$}}{\foreignlanguage{ngerman}{$z=\gamma\bar x+\delta\bar z+\nu$}}{in (10)}
\Mis{2-K113}{403}{\foreignlanguage{ngerman}{$Bf=\mathfrak x(x,z,\bar y)\dfrac{\partial f}{\partial\bar x}+\mathfrak z(\bar x,z,\bar y)\dfrac{\partial f}{\partial z}+\mathfrak y(x,z,\bar y)\dfrac{\partial f}{\partial\bar y}=Bf$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$Bf=\mathfrak x(\bar x,\bar z,\bar y)\dfrac{\partial f}{\partial\bar x}+\mathfrak z(\bar x,\bar z,\bar y)\dfrac{\partial f}{\partial\bar z}+\mathfrak y(\bar x,\bar z,\bar y)\dfrac{\partial f}{\partial\bar y}=\bar Bf$\vrule width0pt depth7.5pt\relax }}{several bars are missing}
\Mis{2-K115}{403}{\foreignlanguage{ngerman}{$\bar x,z,\bar y$}}{\foreignlanguage{ngerman}{$\bar x,\bar z,\bar y$}}{the bar over $z$ is missing}
\Mis{2-K116}{406}{\foreignlanguage{ngerman}{$Af$ und $Bf$}}{\foreignlanguage{ngerman}{$A_1f$ und $A_2f$}}{so named just above}
\Mis{2-K117}{409}{\foreignlanguage{ngerman}{wenn $\mathfrak G$ die Form}}{\foreignlanguage{ngerman}{wenn $\overline{\mathfrak G}$ die Form}}{$(\mathfrak A)$ and $(\mathfrak B)$ are the two forms of $\overline{\mathfrak G}$}
\Mis{2-K118}{415}{\foreignlanguage{ngerman}{$\beta_1$, $\gamma_1$}}{\foreignlanguage{ngerman}{$\beta_2$, $\gamma_2$}}{here and in $B=-\beta_1$, $3C=-\gamma_1$}
\Mis{2-K119}{420}{\foreignlanguage{ngerman}{$\eta(x,z)q$}}{\foreignlanguage{ngerman}{$\eta(x,z)r$}}{$r=\dfrac{\partial f}{\partial z}$\vrule width0pt depth7.5pt\relax }
\Mis{2-K120}{422}{\foreignlanguage{ngerman}{von der zweiten und von höherer Ordnung}}{\foreignlanguage{ngerman}{von der ersten und von höherer Ordnung}}{as in (21$'$)}
\Mis{2-K121}{427}{\foreignlanguage{ngerman}{$\xi_2p+\eta_2p+z^2r$}}{\foreignlanguage{ngerman}{$\xi_2p+\eta_2q+z^2r$}}{$\eta_2$ is the coefficient of $q$}
\Mis{2-K122}{430}{\foreignlanguage{ngerman}{$((RV)U)-2(VR)-2(RV)$}}{\foreignlanguage{ngerman}{$((RV)U)-2(VR)-2(RV)=0$}}{the right side is missing}
\Mis{2-R5.11}{433}{\foreignlanguage{ngerman}{deren Glieder}}{\foreignlanguage{ngerman}{deren Glieder erster Ordnung}}{as in the theorems before it; corrected by the authors in Vol.~III, p.~[831]}
\Mis{2-K123}{435}{\foreignlanguage{ngerman}{nicht die Form (3)}}{\foreignlanguage{ngerman}{nicht die Form (2)}}{$p+r$ does not have the form (3); a transformation (2) takes the form (3) when a multiple of $r$, which belongs to $g$, is subtracted}
\Mis{2-K124}{437}{\foreignlanguage{ngerman}{$\dfrac{d^2y}{dx^2}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$\dfrac{d^2z}{dx^2}$\vrule width0pt depth7.5pt\relax }}{$z$ is the function of $x$}
\Mis{2-K125}{438}{\foreignlanguage{ngerman}{$z'''$}}{\foreignlanguage{ngerman}{$-3z'''$}}{the value of the determinant; the conclusion stands}
\Mis{2-K126}{440}{\foreignlanguage{ngerman}{$1,\ \allowbreak \mathfrak z\sqrt{\mathfrak y},\ \allowbreak \sqrt{\mathfrak y}$}}{\foreignlanguage{ngerman}{$1,\ \allowbreak \mathfrak x\sqrt{\mathfrak y},\ \allowbreak \sqrt{\mathfrak y}$}}{in (9); corrected by the authors in Vol.~III, p.~[831]}
\Mis{2-K128}{447}{\foreignlanguage{ngerman}{$x_1-x_2,\ y_1-y_2,\ z_1-z_2$}}{\foreignlanguage{ngerman}{$x_2-x_1,\ y_2-y_1,\ z_2-z_1$}}{to agree in sign with the other three and with the next display}
\Mis{2-K130}{464}{\foreignlanguage{ngerman}{$1,\ \allowbreak x_i,\ \allowbreak y_i,\ \allowbreak x_ix_\varkappa,\ \allowbreak x_iy_\varkappa,\ \allowbreak y_iy_\varkappa,\ \allowbreak z^2$}}{\foreignlanguage{ngerman}{$1,\ \allowbreak x_i,\ \allowbreak y_i,\ \allowbreak z,\ \allowbreak x_ix_\varkappa,\ \allowbreak x_iy_\varkappa,\ \allowbreak y_iy_\varkappa,\ \allowbreak x_iz,\ \allowbreak y_iz,\ \allowbreak z^2$}}{as in the table (5) that follows}
\Mis{2-K131}{470}{\foreignlanguage{ngerman}{$\infty^{n-1}$ Richtungen}}{\foreignlanguage{ngerman}{$\infty^{2n-1}$ Richtungen}}{as in the propositions before and after it}
\Mis{2-K132}{472}{\foreignlanguage{ngerman}{$\cdots-\alpha''_{ii}zq_i$}}{\foreignlanguage{ngerman}{$\cdots-\alpha''_{ii}zq_i+\cdots$}}{only the terms of first order are written down}
\Mis{2-K134}{478}{\foreignlanguage{ngerman}{$(x_i+\alpha_\varkappa z)(y_\varkappa+\beta_\varkappa z)$}}{\foreignlanguage{ngerman}{$(x_i+\alpha_iz)(y_\varkappa+\beta_\varkappa z)$}}{in (16)}
\Mis{2-K135}{479}{\foreignlanguage{ngerman}{$y_i+\mu_iz^2+\cdots$}}{\foreignlanguage{ngerman}{$y_i+\mu_iz+\cdots$}}{as in the list of functions just above}
\Mis{2-K136}{481}{\foreignlanguage{ngerman}{$s>2$}}{\foreignlanguage{ngerman}{$s\geqq2$}}{the value found is $s=2$}
\Mis{2-K138}{485}{\foreignlanguage{ngerman}{$\cdots p_\nu+\cdots q_\nu$ in the four sums}}{\foreignlanguage{ngerman}{$\cdots p_i+\cdots q_i$}}{in (21)}
\Mis{2-K139}{486}{\foreignlanguage{ngerman}{$2n+1$ Transformationen erster Ordnung}}{\foreignlanguage{ngerman}{$n(2n+1)$ Transformationen erster Ordnung}}{their number; with the other $2n+1$ they make $(n+1)(2n+1)$}
\Mis{2-K140}{488}{\foreignlanguage{ngerman}{$\mathfrak a_j^\varkappa=\mathfrak b_j^\varkappa=\mathfrak c_j^\varkappa=\mathfrak d_j^\varkappa=0$}}{\foreignlanguage{ngerman}{$\mathfrak a_j^\varkappa=\mathfrak d_j^\varkappa=0$, and $\mathfrak b_j^\varkappa=\mathfrak c_j^\varkappa=0$ for $j>1$}}{for $j=1$ only the sum is determined; the result is the same}
\Mis{2-K142}{500}{\foreignlanguage{ngerman}{$z-z^0$}}{\foreignlanguage{ngerman}{$z-z^0-\sum_1^n{}^\nu y_\nu^0(x_\nu-x_\nu^0)$}}{as on \Go{lie-tg-II-en-S-535}{p.~535}; the terms of first order must leave $dz-\sum y_\nu dx_\nu=0$ invariant}
\Mis{2-K143}{508}{\foreignlanguage{ngerman}{$(NV)=2U$}}{\foreignlanguage{ngerman}{$(NV)=U$}}{in (49)}
\Mis{2-K144}{512}{\foreignlanguage{ngerman}{$x_i=y_i=z$}}{\foreignlanguage{ngerman}{$x_i=y_i=z=0$}}{$=0$ is missing}
\Mis{2-K145}{519}{\foreignlanguage{ngerman}{$\mathfrak c_{n+2,2}$}}{\foreignlanguage{ngerman}{$\mathfrak c_{n+1,2}$}}{in (67)}
\Mis{2-K146}{520}{\foreignlanguage{ngerman}{geht jeder Punkt … mindestens durch eine Element-$M_n$}}{\foreignlanguage{ngerman}{geht durch jeden Punkt … mindestens eine Element-$M_n$}}{the element-$M_n$ goes through the point}
\Mis{2-K147}{527}{\foreignlanguage{ngerman}{$x_1\cdots y_n,\ y_1\cdots y_n$}}{\foreignlanguage{ngerman}{$x_1\cdots x_n,\ y_1\cdots y_n$}}{the $x$ end with $x_n$}
\Mis{2-K148}{529}{\foreignlanguage{ngerman}{$\sum_1^n{}^i$}}{\foreignlanguage{ngerman}{$\sum_1^n{}^\nu$}}{in (5$''$), second line}
\Mis{2-K150}{535}{\foreignlanguage{ngerman}{$z-z_0$}}{\foreignlanguage{ngerman}{$z-z^0$}}{the index stands above, as in $x_i^0$}
\Mis{2-K151}{535}{\foreignlanguage{ngerman}{$-V\dfrac{\partial U}{\partial\bar z}$\vrule width0pt depth7.5pt\relax }}{\foreignlanguage{ngerman}{$+V\dfrac{\partial U}{\partial\bar z}$\vrule width0pt depth7.5pt\relax }}{as in the old variables; corrected by the authors in Vol.~III, p.~[831]}
\Mis{2-R6.13}{541}{\foreignlanguage{ngerman}{mindestens eine charakteristische $(s-1)$-ter Stufe}}{\foreignlanguage{ngerman}{mindestens eine charakteristische Function $(s-1)$-ter Stufe}}{a word is missing; \emph{German}}
\Mis{2-K156}{554}{\foreignlanguage{ngerman}{$i_\varkappa=1\cdots m$}}{\foreignlanguage{ngerman}{$i_\varkappa=1\cdots m_\varkappa$}}{as in the last display of the theorem}
\Mis{2-K157}{554}{\foreignlanguage{ngerman}{$N=1$}}{\foreignlanguage{ngerman}{$\overline N=1$}}{as in (30)}
\par\bigskip\Dest{lie-II-remarks}\Subhead{Remarks on single passages}
\Remark{2-K020}{86}{One case is missing here: the elements of the plane $z=0$ itself, given by $z=p_1=p_2=0$, also form an element-$M_2$ of this kind. Page 84 had named it. The same exception, $z=p_1=\cdots =p_n=0$, belongs to the statements on pp.~\Go{lie-tg-II-en-S-110}{110} and \Go{lie-tg-II-en-S-111}{111}, where every system of $n+1$ equations that contains $z=0$ is given a form in which only the ratios of the $p$ occur.}
\Remark{2-R2.21}{120}{The relation $[P_i,P_\kappa]=0$, proved in (7$'$), belongs here as well. It is used on \Go{lie-tg-II-en-S-123}{p.~123}, where (8) is cited.}
\Remark{2-K050}{160}{That $D^0$ vanishes identically shows directly only that those $n$-rowed determinants vanish which contain one column from each of the $n$ pairs. The others vanish as well because $X_1, \dots, X_n$ are in involution: $n$ independent rows in involution always have a nonvanishing determinant of the kind named (\Go{lie-tg-II-en-S-95}{pp.~95} f.).}
\Remark{2-K064}{200}{Here and in the same relations on pp.~\Go{lie-tg-II-en-S-202}{202}, \Go{lie-tg-II-en-S-220}{220}, \Go{lie-tg-II-en-S-238}{238}, \Go{lie-tg-II-en-S-243}{243} and \Go{lie-tg-II-en-S-244}{244}, $(P_iX_\kappa)=0$ holds only for $i\neq\kappa$. The formula $\bigl(\frac{P_i}{P_\kappa}X_i\bigr)=\frac1{P_\kappa}$ on \Go{lie-tg-II-en-S-216}{p.~216} also requires $i\neq\kappa$.}
\Remark{2-R3.7}{206}{This proposition is not true in general. The group $p_1,x_1,x_2,x_3$ contains the subgroup $x_1,\ x_1x_2+x_3$, an involution system. In every canonical form of the group two functions in involution include a function of $x_2,x_3$ alone, the excellent functions of the group, and the subgroup contains none.}
\Remark{2-K106}{385}{In $\xi_{\kappa j}$ and $\pi_{\kappa j}$ the index $j$ runs from $1$ to $n$.}
\Remark{2-K127}{446}{If the plane is parallel to the $z_1$-axis, this point lies infinitely far. In a plane $x_1=\mathrm{const.}$ there are no straight lines of the family (19); there the $\infty^1$ parallel straight lines on which $x_1$ is constant and $z_1+x_1y_1$ is constant have to be added, which satisfy (20) as well.}
\Remark{2-K129}{464}{For $\mu=\nu$ the expression (4) vanishes as well, since $\alpha_\mu=az^\mu$ and $\beta_\nu=bz^\nu$ give $(\mu-\nu)\,ab\,z^{\mu+\nu-1}$. The expansion of $\{W_1W_2\}$ then begins with a term of higher order.}
\Remark{2-K154}{546}{For $m=2$ the factor $\frac12(2-m)$ is zero. The bracket $\{ZW\}$ is then of a higher grade or vanishes identically.}
\Remark{2-K155}{552}{The functions $V_{i_\kappa}^{(\kappa)}$ are those called $W_{i_\kappa}^{(\kappa)}$ on \Go{lie-tg-II-en-S-550}{p.~550}.}

\clearpage\Book{lie-II-translation}{0}{How the English was made}
\Banner{EDITORIAL APPENDIX \enspace / \enspace VOLUME II}{How the English was made}
\Subhead{Why a new translation}
\noindent The first English of this volume, made by AI in December 2026, was accurate, but it followed the German sentence and was often stiff. We know of no other English translation of Volumes~II and~III. So the whole text was translated again from the German on 24~December 2026, by OpenAI's GPT-6.2 Sol at reasoning effort max. For the two volumes, some 307,000 words, that cost 11 dollars. We say here how it was done, so that others can do the same with a book they care about, in any language.\par

\Subhead{Terms and notation}
\noindent Both are those of Joël Merker's English translation of Volume~I (arXiv:1003.3202; Springer, 2015): \emph{$r$-term group}, \emph{composition}, \emph{equally composed}, \emph{excellent}, $[X_i, X_k]$. The three volumes can thus be read as one work. The \Go{lie-II-terms}{glossary} names the places. The sentences are not his. This is a separate translation, and Merker has neither made nor reviewed it.\par

\Subhead{What the translator was told}
\noindent The readers are mathematicians who do not read German, and they will rely on every sentence as if it were the authors'. So every sentence is translated in full, and nothing is added, no explanation and no modern name. A mistake of the original is translated as it stands, and reported; the right reading was put in afterwards. Technical words follow a glossary. The displayed formulas were taken out by a program and put back afterwards; it also compared the formulas inside the sentences with the German.\par\smallskip
\noindent About the voice the instructions say, among other things:\par\smallskip
\begingroup\leftskip=.05\linewidth\rightskip=.05\linewidth plus 1fil\itshape\color{Ink}
\noindent Imagine that he is speaking today. He is the same person, with the same temper, the same pace and the same jokes, and he uses the English that people use now: a reader of today takes in every sentence at first reading.\par\smallskip
\noindent Keep the original imagery. Be exactly as formal as the author intended to sound: if the English sounds more formal than the author would have sounded to their audience then, it is too formal; if it sounds less formal, it is not formal enough.\par\smallskip
\noindent In proofs his voice is the pace: how he begins, how fast he moves, what he calls trivial, how he stops.\par\smallskip
\noindent You are not playing him, and you are not removing him. Dry stays dry, proud stays proud, angry stays angry, a commandment stays a commandment, and what he felt while he wrote a sentence can be felt in yours.\par\endgroup

\Subhead{How it was checked}
\noindent Six readers, each Claude Opus 5.6 at effort high, compared all of the new English of this volume with the German, paragraph by paragraph; thirteen more did the same for Volume~III. To test them, 133 changes of meaning had been hidden in their copies. They found 131. After their remarks 33 places of this volume were changed.\par\smallskip
\noindent The terms of Volume~I were put in after that. All sentences this had touched, 1,867 in this volume, were then read once more for their language, by six other readers, Claude Opus 5.6 at effort medium. They found all 48 planted errors, and 44 places of this volume were mended.\par\smallskip
\noindent The translator and the readers were also asked to note whatever looked wrong in the print. Claude Opus 5.6 at effort max worked these notes out one by one, by calculation or from the context, with the scan beside them. This gave the \Go{lie-II-misprints}{list} of 144 misprints and 10 remarks. The one with the farthest reach concerns Proposition~7 of Chapter~9 (\pg{206}).\par

\par\Needspace{17\baselineskip}\Subhead{Some sentences before and after}
\newcommand{\Three}[4]{\par\addvspace{7pt}\noindent\begin{minipage}{\linewidth}\footnotesize{\sffamily #1}\par\vskip 3pt
\noindent\parbox[t]{.315\linewidth}{\Rag\foreignlanguage{ngerman}{#2}\strut}\hfill\parbox[t]{.315\linewidth}{\Rag #3\strut}\hfill\parbox[t]{.315\linewidth}{\Rag #4\strut}\par\vskip 4pt\Rule\end{minipage}\par}
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.3425\linewidth][l]{German}\makebox[.3425\linewidth][l]{First English}This edition}\par\smallskip\Rule
\Three{\Go{lie-tg-II-en-S-III}{p.~III}}{Ursprünglich war beabsichtigt, den zweiten und den dritten Abschnitt der Theorie der Transformationsgruppen in einem Bande zu vereinigen (s.~S.~VII der Vorrede zum ersten Abschnitt); schliesslich hat sich das doch als unthunlich herausgestellt, deshalb erscheint hiermit der zweite Abschnitt als ein besonderer Band; der dritte und letzte Abschnitt wird erst später folgen.}{The original intention was to unite the second and third volumes of the Theory of Transformation Groups in a single volume (see p.~VII of the preface to the first volume); in the end, however, this proved inadvisable. Accordingly the second volume now appears as a separate book; the third and last volume will follow later.}{The original plan was to bring out the second and third volumes of the Theorie der Transformationsgruppen as one (see p.~VII of the preface to the first volume); in the end, however, this proved impracticable, so the second now appears on its own. The third and last volume will not follow until later.}
\Three{\Go{lie-tg-II-en-S-6}{p.~6}}{Wir werden zeigen, dass eine solche Vermuthung der Wahrheit \textit{nicht} entspricht, dass es vielmehr ausser den erweiterten Punkttransformationen \hyperlink{lie-tg-II-de-Kap-1-Eq-4}{(4)} noch unbegränzt viele Transformationen in $x, y, y'$ giebt, welche jene Pfaffsche Gleichung invariant lassen.}{We shall show that such a conjecture does \textit{not} correspond to the truth, that rather, besides the prolonged point transformations (4), there exist still an unlimited number of transformations in $x, y, y'$ which leave invariant that Pfaffian equation.}{We will show that this conjecture is \textit{not} true: besides the prolonged point transformations \hyperlink{lie-tg-II-en-Kap-1-Eq-4}{(4)}, there are in fact infinitely many other transformations in $x, y, y'$ that leave that Pfaffian equation invariant.}
\Three{\Go{lie-tg-II-en-S-250}{p.~250}}{Es wird sich zeigen, dass auf diese Weise eine ebenso grosse Vereinfachung erzielt wird, wie im ersten Abschnitt bei den Untersuchungen über Punkttransformationen.}{It will be seen that in this way we achieve a simplification as great as that in the first volume in the investigations on point transformations.}{We will see that this simplifies our work just as much as it did in the first volume, when we studied point transformations.}

\Subhead{For another language}
\noindent Start from the file \texttt{de.tex}, which holds the German of this volume. Build a glossary from works in your language, with the one here as a guide, and settle first the words that have more than one meaning (\emph{gliedrig}, \emph{Ordnung}, \emph{ausgezeichnet}, \emph{gleichberechtigt}). Translate the running text in large parts, here about 7,000 words each, with headings and notes. Keep the formulas, the page marks and the marks of the misprints as they are, and have the result read beside the original. The instructions in full, with the costs and with what did not work, are in the file \texttt{how\_it\_was\_made.yaml} that comes with this edition and stands in the \href{https://github.com/KokunoYumeto/lie-engel-transformationsgruppen}{repository}. An \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/blob/main/editions/METHOD.md}{account of the method} says how to go about another book.\par

\clearpage\Book{lie-II-sources}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \enspace / \enspace VOLUME II}{Text, sources and credits}
\noindent Sophus Lie, with the collaboration of Friedrich Engel: \emph{Theorie der Transformationsgruppen}, vol.~II. Leipzig, B.\,G. Teubner, 1890. \href{https://archive.org/details/theotransformation02liesrich}{Scan of the print} at the Internet Archive.\par\smallskip
\noindent The edition contains the whole volume in both languages: title page, preface, table of contents, the 26 chapters and the page of corrections.\par

\Subhead{Reading the text}
\noindent The contents in front give the page of each chapter in both languages. The numbers in the margin are the page numbers of the print, in square brackets where the print has none; each opens the same page in the other language. The numbers of chapters, sections, propositions, theorems, formulas and pages to which the text refers are links. References to the other volumes give the pages of their German editions. The corrections that the authors printed at the end of the volume stand there in both languages; in the English text they are carried out.\par

\Subhead{Who did what}
\begingroup\small
\noindent \emph{German text.} Gemini 4 Neon at extra-high effort transcribed the scan. GPT-6.2 Sol at reasoning effort ultra checked selected readings against the print, and GPT-6.3 Astra at maximum effort edited the text and set it. Then Claude Opus 5.6 at effort max compared every word with the machine-read text of the scan, and four readers, Claude Opus 5.6 at effort high, read 48 random pages of the two volumes beside the scan; they found all of the 22 errors that had been planted there.\par\smallskip
\noindent \emph{English text.} GPT-6.2 Sol at reasoning effort max translated the running text on 24~December 2026. The headings and the words inside displayed formulas come from the first English, made by GPT-6.2 Sol at reasoning effort ultra, with work by Claude Opus 5.5 at effort high on pp.~1--7 and 404--406; that English stands in the history of the repository. The readers were Claude Opus 5.6, at effort high for the comparison with the German and at effort medium for the last reading. Claude Opus 5.6 at effort max put in the terms and the notation of Volume~I, worked out the misprints and remarks, and made this appendix; its glossary goes back to that of the first version, by GPT-6.2 Sol and GPT-6.3 Astra.\par\smallskip
\noindent Editable sources and earlier versions are in the \href{https://github.com/KokunoYumeto/lie-engel-transformationsgruppen}{repository of the edition}.\par\endgroup

\Subhead{Rights}
\begingroup\small
\noindent Sophus Lie died in 1899, Friedrich Engel in 1941. The work is in the public domain in the European Union and in the United States. Where we hold rights in the AI-produced transcription, translation, corrections and typesetting, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. This edition is published for educational, non-profit purposes, and we claim no rights that we do not hold. The works cited here keep their own terms. If you hold rights in something printed here and object to it, please open an issue in the repository, and we will take it down.\par\endgroup
\par\clearpage\restoregeometry\endgroup